%% file: main.tex
\documentclass[11pt,a4paper,oneside,openany,leqno]{book}
\input{enriques_style}
\begin{document}
\frenchspacing
\input{enriques_front}
\clearpage\begingroup\markboth{}{}\setcounter{section}{0}\setcounter{footnote}{0}\setcounter{equation}{0}\setcounter{table}{0}\setcounter{chapter}{0}\gdef\CurEntry{1}%
  \renewcommand{\Here}{orig}\renewcommand{\Other}{en}\renewcommand{\CommentWord}{Commento}\marks\PgMarks{}\marks\PlaceMarks{}\Drop{part-orig}{0}{Part I. Original text (Italian)}\input{enriques_original}\clearpage\endgroup
\clearpage\begingroup\markboth{}{}\setcounter{section}{0}\setcounter{footnote}{0}\setcounter{equation}{0}\setcounter{table}{0}\setcounter{chapter}{0}\gdef\CurEntry{1}%
  \renewcommand{\Here}{en}\renewcommand{\Other}{orig}\renewcommand{\CommentWord}{Commentary}\marks\PgMarks{}\marks\PlaceMarks{}\Drop{part-en}{0}{Part II. English translation}\input{enriques_english}\clearpage\endgroup
\clearpage\begingroup\markboth{}{}\setcounter{section}{0}\setcounter{footnote}{0}\setcounter{equation}{0}\setcounter{table}{0}\setcounter{chapter}{0}\gdef\CurEntry{1}%
  \renewcommand{\Here}{comm}\renewcommand{\Other}{orig}\renewcommand{\CommentWord}{Commentary}\marks\PgMarks{}\marks\PlaceMarks{}\Drop{part-comm}{0}{Part III. Commentary}\input{enriques_commentary_1}\clearpage\endgroup
\input{enriques_appendix}
\end{document}

%% file: enriques_style.tex
\usepackage[english]{babel}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[sc]{mathpazo}
\AtBeginDocument{\DeclareFontShape{T1}{pplx}{b}{sc}{<->ssub*pplx/m/sc}{}}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{microtype}
\usepackage[left=29mm,right=29mm,top=24mm,bottom=25mm,headheight=25pt,headsep=8mm]{geometry}
\babelprovide[import]{italian}
\usepackage{array,longtable,booktabs}
\usepackage{ragged2e,enumitem,etoolbox,needspace}
\usepackage{xurl}
\usepackage{xcolor,graphicx}
\usepackage{fancyhdr,titlesec}
\usepackage[unicode,pdfencoding=auto,psdextra,hyperfootnotes=false,colorlinks=true]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage]{zref}
\input{glyphtounicode}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}

\hypersetup{linkcolor=Sea,urlcolor=Sea,citecolor=Sea,hypertexnames=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,pdfdisplaydoctitle=true,pdfstartview=FitH,
pdftitle={Federigo Enriques, Le superficie algebriche (1949). AI-transcribed Italian text with an AI translation into English and a commentary},
pdfsubject={The Italian text of 1949, an English translation and a commentary. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Federigo Enriques}}
\pdftrailerid{}
\allowdisplaybreaks[2]
\AtBeginDocument{%
\setlength{\abovedisplayskip}{9pt plus3pt minus3pt}\setlength{\belowdisplayskip}{9pt plus3pt minus3pt}%
\setlength{\abovedisplayshortskip}{5pt plus2pt minus2pt}\setlength{\belowdisplayshortskip}{7pt plus2pt minus2pt}}
\setlist{nosep,leftmargin=2.4em}
\AtBeginDocument{\renewcommand{\pagenumbering}[1]{}}
\AtBeginDocument{\lineskiplimit=0pt\normallineskiplimit=0pt\lineskip=2.6pt\normallineskip=2.6pt}          
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}

\newcommand{\Here}{orig}
\newcommand{\Other}{en}
\newcommand{\CommentWord}{Commentary}
\gdef\CurEntry{1}
\newmarks\PgMarks          
\newmarks\PlaceMarks       
\gdef\OpenAt{}\newcommand{\Opens}[1]{\gdef\OpenAt{#1}}          
\newcommand{\Entry}[2]{\clearpage\gdef\CurEntry{#2}\AtKey{#1-entry-#2}\marks\PgMarks{}\marks\PlaceMarks{entry-#2}}
\newcommand{\OpenMark}{\ifx\OpenAt\@empty\else\def\TagLift{0pt}\PgTag{\OpenAt}\gdef\OpenAt{}\fi}
\newcommand{\HeadMark}{\ifx\OpenAt\@empty\else\llap{\raisebox{12pt}[0pt][0pt]{\hypertarget{\Here-old:\OpenAt}{}\zref@labelbyprops{\Here-old:\OpenAt}{abspage}}\normalfont\sffamily\fontsize{8}{9}\selectfont\Go{\Other-old:\OpenAt}{\OpenAt}\kern9pt}\marks\PgMarks{\OpenAt}\gdef\OpenAt{}\fi}          

\newcounter{DepositFloat}
\AtBeginEnvironment{longtable}{\stepcounter{DepositFloat}}\AtBeginEnvironment{table}{\stepcounter{DepositFloat}}

\newcommand{\HereIs}[1]{\pdfstrcmp{\Here}{#1}=0 }
\newcommand{\PartName}{\ifnum\HereIs{orig}Italian\else\ifnum\HereIs{en}English\else Commentary\fi\fi}
\newcommand{\HeadMarks}{%
  \edef\HPg{\firstmarks\PgMarks}\ifx\HPg\@empty\edef\HPg{\topmarks\PgMarks}\fi
  \edef\HPl{\firstmarks\PlaceMarks}\ifx\HPl\@empty\edef\HPl{\topmarks\PlaceMarks}\fi
  \ifx\HPl\@empty\edef\HPl{entry-\CurEntry}\fi}
\newcommand{\PartLink}[2]{\ifnum\HereIs{#1}{\bfseries #2}\else
  \ifnum\pdfstrcmp{#1}{comm}=0 \ifnum\CurEntry<4 \Go{part-comm}{#2}\else\Go{comm-\HPl}{#2}\fi
  \else\ifnum\HereIs{comm}\Go{#1-\HPl}{#2}\else\ifx\HPg\@empty\Go{#1-entry-\CurEntry}{#2}\else\Go{#1-old:\HPg}{#2}\fi\fi\fi\fi}
\newcommand{\ReadHeader}{\HeadMarks\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Enriques}\quad\PartName
 \edef\HeadL{\leftmark}\edef\HeadR{\rightmark}\ifx\HeadL\@empty\else\enspace\textcolor{Hairline}{/}\enspace\nouppercase{\leftmark}\fi\ifx\HeadR\@empty\else, \rightmark\fi
 \hfil\Go{contents}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\PartLink{orig}{IT}\enspace\PartLink{en}{EN}\enspace\PartLink{comm}{C}}}
\newcommand{\GuideName}{Editorial appendix}
\newcommand{\GuideHeader}{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Enriques}\quad\GuideName\hfil
 \Go{contents}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\qquad\Go{part-orig}{IT}\enspace\Go{part-en}{EN}\enspace\Go{part-comm}{C}}}
\fancypagestyle{plain}{\fancyhf{}\fancyhead[C]{\ReadHeader}\fancyfoot[C]{\normalfont\sffamily\small\color{Ink}\thepage}}
\fancypagestyle{guide}{\fancyhf{}\fancyhead[C]{\GuideHeader}\fancyfoot[C]{\normalfont\sffamily\small\color{Ink}\thepage}}
\fancypagestyle{bare}{\fancyhf{}}

\newcommand{\Pg}[1]{\ifhmode\def\TagLift{-9.5pt}\vadjust{\PgTag{#1}}\else\def\TagLift{4pt}\PgTag{#1}\nobreak\fi\ignorespaces}
\newcommand{\PgTag}[1]{\vbox to0pt{\vskip\TagLift
    \hbox to0pt{\hss\normalfont\sffamily\fontsize{8}{9}\selectfont\raisebox{10pt}[0pt][0pt]{\hypertarget{\Here-old:#1}{}\zref@labelbyprops{\Here-old:#1}{abspage}}\Go{\Other-old:#1}{#1}\kern9pt}\vss}\marks\PgMarks{#1}}
\newcommand{\PgRow}[1]{\def\TagLift{12pt}\PgTag{#1}}          

\newcommand{\AtRight}[1]{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfill\mbox{#1}\parfillskip=0pt\finalhyphendemerits=0\relax}
\newcommand{\SecLink}[1]{\AtRight{\normalfont\sffamily\scriptsize\Go{comm-#1}{\CommentWord}}}
\newcommand{\ChapterWord}{\ifnum\HereIs{orig}Capitolo\else Chapter\fi}
\newcommand{\Chapter}[4]{\Entry{\Here}{#1}\bookmark[dest=\Here-entry-#1,level=1]{#2. #4}\markboth{\ChapterWord\ #2}{}\thispagestyle{plain}%
  {\vspace*{9mm}\OpenMark\centering\interlinepenalty=10000 {\large\scshape\ChapterWord\ #2.\par}\vspace{6mm}{\Large\ifnum\HereIs{orig}\else\bfseries\fi #3\par}\vspace{7mm}\nobreak}\@afterindentfalse\@afterheading\ignorespaces}
\newcommand{\Front}{\@ifstar{\FrontS{\normalsize}}{\FrontS{\Large}}}
\newcommand{\FrontS}[4]{\Entry{\Here}{#2}\bookmark[dest=\Here-entry-#2,level=1]{#4}\markboth{#4}{}\thispagestyle{plain}{\vspace*{9mm}\OpenMark\centering#1 #3\par\vspace{7mm}\nobreak}\@afterindentfalse\@afterheading\ignorespaces}
\newcommand{\Sec}[4]{\par\Needspace{6\baselineskip}\addvspace{2.3ex plus 1ex minus .3ex}\markright{\S\,#2}\marks\PlaceMarks{#1}%
  \noindent\HeadMark\AtKey{\Here-#1}\bookmark[dest=\Here-#1,level=2]{#2. #4}{\normalfont\large\bfseries\hangindent=1.7em\hangafter=1\interlinepenalty=10000 #2.\enspace#3\SecLink{#1}\par}\nobreak\vskip .8ex\@afterindentfalse\@afterheading\ignorespaces}
\newcommand{\Keepline}[1]{\par\Needspace{5\baselineskip}\addvspace{1.2ex}{\centering #1\par}\nobreak\vskip .6ex\@afterheading}          

\newcommand{\NoteNumber}[1]{(\textsuperscript{\normalfont\upshape#1})}
\newcommand{\NoteSign}[2]{\mbox{\normalfont\upshape\Go{\Here-fn:#2}{\NoteNumber{#1}}}}
\newcommand{\NoteFoot}[3]{\begingroup\let\@makefntext\NoteLayout\def\NoteHead{\Go{\Here-fm:#2}{\NoteNumber{#1}}}\footnotetext{\Hy@raisedlink{\hypertarget{\Here-fn:#2}{}}#3}\endgroup}
\newcommand{\NoteLayout}[1]{\parindent 1.2em\noindent\hspace*{1.2em}\NoteHead\ #1}
\newcommand{\Note}[3]{\unskip\nobreakspace\ifcsname fm@\Here @#2\endcsname\else\global\@namedef{fm@\Here @#2}{}\Hy@raisedlink{\hypertarget{\Here-fm:#2}{}}\fi\NoteSign{#1}{#2}\NoteFoot{#1}{#2}{#3}}
\newcommand{\NoteText}[3]{\NoteFoot{#1}{#2}{#3}}
\newcommand{\NoteMark}[2]{\ifmmode\;\else\unskip\nobreakspace\fi\ifcsname fm@\Here @#2\endcsname\else\global\@namedef{fm@\Here @#2}{}\text{\Hy@raisedlink{\hypertarget{\Here-fm:#2}{}}}\fi\text{\NoteSign{#1}{#2}}}
\newcommand{\NP}{\par}          
\newcommand{\Goon}[1]{\noindent\ignorespaces}   

\newcommand{\Qed}[1]{{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\mbox{\normalfont #1}\parfillskip=0pt\finalhyphendemerits=0\par}}
\newcommand{\Signed}[2]{\par\nobreak\vskip 4pt\noindent\hfill\textsc{#1}\par\nobreak\noindent #2\par}
\newcommand{\Dots}{\ensuremath{\mathinner{\ldotp\ldotp\ldotp\ldotp}}}          

\newcommand{\Lang}[2]{{\ifcsname l@#1\endcsname\language\csname l@#1\endcsname\relax\lefthyphenmin=2\relax\righthyphenmin=2\relax\fi#2}}
\newcommand{\Division}[1]{\ifcsname l@#1\endcsname\language\csname l@#1\endcsname\relax\lefthyphenmin=2\relax\righthyphenmin=2\relax\fi}

\newcommand{\Ring}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}
\newcommand{\Sic}[1]{\mbox{\raisebox{14pt}[0pt][0pt]{\hypertarget{\Here-sic-#1}{}}\hyperlink{mis-#1}{\Ring}}}

\newcommand{\BookPages}[3]{\par\nobreak\vskip-4pt\noindent\AtKey{comm-#1}\marks\PlaceMarks{#1}{\sffamily\footnotesize\color{Ink}#3\enspace\textcolor{Hairline}{/}\enspace\Go{orig-#1}{Italian p.~#2}\enspace\textcolor{Hairline}{/}\enspace\Go{en-#1}{English p.~#2}\par}\nobreak\vskip 6pt\@afterheading}
\newcommand{\ChapterEnglish}[1]{\begin{center}\vspace*{-7mm}{\large\itshape #1\par}\end{center}\vspace{3mm}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{03C7}{\ensuremath{\chi}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\newtheorem{theorem}{Theorem}[chapter]

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\renewcommand{\thechapter}{\Roman{chapter}}
\renewcommand{\thesection}{\arabic{section}}
\titleformat{\chapter}[display]{\normalfont\filcenter}{\large\scshape Chapter \thechapter.}{7mm}{\Large\bfseries}
\titleformat{name=\chapter,numberless}[display]{\normalfont\filcenter}{}{0pt}{\Large\bfseries}
\titlespacing*{\chapter}{0pt}{12mm}{9mm}
\titleformat{\section}{\normalfont\Large\bfseries}{\thesection.}{.5em}{}
\titleformat{name=\section,numberless}{\normalfont\Large\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{3.4ex plus1.2ex minus.4ex}{1.5ex plus.3ex}
\titleformat{\subsection}{\normalfont\bfseries\large}{\thesubsection.}{.5em}{}
\titleformat{name=\subsection,numberless}{\normalfont\bfseries\large}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{2.4ex plus1ex minus.4ex}{.9ex plus.3ex}
\renewcommand{\chaptermark}[1]{\markboth{Chapter \thechapter}{}}
\renewcommand{\sectionmark}[1]{\markright{\S\,\thesection}}
\renewcommand{\toclevel@chapter}{1}\renewcommand{\toclevel@section}{2}\renewcommand{\toclevel@subsection}{3}

\newcommand{\ReadingChoice}[3]{\par\vskip 8pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\newlength{\PageCol}\newlength{\CommCol}
\newcommand{\CHead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{Italian}\makebox[\PageCol][r]{English}\makebox[\CommCol][r]{Commentary}}\par\vskip 5pt\Rule}
\newcommand{\CRow}[5]{\par\nointerlineskip\vskip 2.5pt\noindent\hbox to\linewidth{\vtop{\hsize=11mm\raggedright\noindent\sffamily\bfseries\strut\textcolor{Ochre}{#2}\par}%
\parbox[t]{\dimexpr\linewidth-13mm-2\PageCol-\CommCol\relax}{\small\raggedright\Go{orig-entry-#1}{\strut#3}\par\vskip 1pt\Go{en-entry-#1}{\itshape\strut#4}}%
\hfil\makebox[\PageCol][r]{\sffamily\small\Go{orig-entry-#1}{\PageFor{orig-entry-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-entry-#1}{\PageFor{en-entry-#1}}}\makebox[\CommCol][r]{\sffamily\small\ifnum#5=1 \Go{comm-entry-#1}{\PageFor{comm-entry-#1}}\fi}}\par\nointerlineskip\vskip 1.5pt\Rule}
\newcommand{\SHead}{\noindent\hbox to\linewidth{\sffamily\scriptsize\bfseries\color{Ink}\hspace{7.8mm}\makebox[.37\linewidth][l]{Italian}\hfil\makebox[.37\linewidth][l]{English}\hfil\makebox[8mm][r]{IT}\makebox[8.5mm][r]{EN}\makebox[9.5mm][r]{C}}\par}
\newcommand{\SGroup}[3]{\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent{\sffamily\small\bfseries\color{Ochre}#2}\par\nobreak\vskip 2pt\Rule\nobreak\vskip 2pt}
\newcommand{\SRow}[4]{\noindent\hbox to\linewidth{\footnotesize\makebox[6mm][r]{\sffamily #2.}\hspace{1.8mm}\parbox[t]{.37\linewidth}{\raggedright\hyphenpenalty=5000\Go{orig-#1}{\strut\Division{italian}#3\strut}}\hfil\parbox[t]{.37\linewidth}{\raggedright\hyphenpenalty=5000\Go{en-#1}{\strut#4\strut}}\hfil
 \makebox[8mm][r]{\sffamily\Go{orig-#1}{\PageFor{orig-#1}}}\makebox[8.5mm][r]{\sffamily\Go{en-#1}{\PageFor{en-#1}}}\makebox[9.5mm][r]{\sffamily\Go{comm-#1}{\PageFor{comm-#1}}}}\par\vskip 1.2pt}

\newcommand{\TermHead}{\noindent\hbox to\linewidth{\footnotesize\sffamily\bfseries\color{Ochre}\makebox[.335\linewidth][l]{Italian}\makebox[.325\linewidth][l]{English}\makebox[.06\linewidth][r]{Print}\hfil\makebox[.25\linewidth][l]{Reference}}\par\smallskip\Rule}
\newcommand{\Term}[6]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 2pt\footnotesize
 \parbox[t]{.318\linewidth}{\raggedright\hangindent=1em\hangafter=1\foreignlanguage{italian}{\Go{orig-old:#3}{\strut #1}}\strut}\hspace{.017\linewidth}%
 \parbox[t]{.318\linewidth}{\raggedright\hangindent=1em\hangafter=1\Go{en-old:#3}{\strut #2}\strut}\hspace{.007\linewidth}%
 \makebox[.06\linewidth][r]{\sffamily\strut #3}\hfill\parbox[t]{.25\linewidth}{\raggedright\scriptsize\strut\ifx\relax#4\relax #6\else\Go{work-#4}{#5}, #6\fi\strut}\vskip 2pt\end{minipage}\par\nointerlineskip\Rule\penalty0}
\newcommand{\Work}[2]{\par\addvspace{2.5pt}\noindent\hangindent=1.2em\hangafter=1\AtKey{work-#1}#2\par}
\newcommand{\Pp}[1]{\mbox{p.~#1\kern3.5pt{\scriptsize\Go{orig-old:#1}{IT}\kern2.5pt\Go{en-old:#1}{EN}}}}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #1}\hfill{\sffamily\footnotesize #2}\par\vskip 3pt #3\par\vskip 6pt\Rule\end{minipage}\par}
\newcommand{\MisUnit}[1]{\par\addvspace{10pt}\Needspace{4.6\baselineskip}\noindent{\sffamily\small\bfseries\color{Ochre}#1}\par\nobreak\vskip 2pt\Rule\nobreak\vskip 4pt}
\newcommand{\MisCols}[5]{\noindent\parbox[t]{.045\linewidth}{\raggedright\small\sffamily\leavevmode\strut\textcolor{Ochre}{#1}}\hfill\parbox[t]{.05\linewidth}{\raggedright\small\sffamily\strut#2}\hfill\parbox[t]{.265\linewidth}{\raggedright\small\strut#3\strut}\hfill\parbox[t]{.265\linewidth}{\raggedright\small\strut#4\strut}\hfill\parbox[t]{.305\linewidth}{\raggedright\footnotesize\strut#5\strut}\par}
\newcommand{\MisItem}[6]{\MisCols{\raisebox{12pt}[0pt][0pt]{\hypertarget{mis-#1}{}}#1}{\Go{orig-old:#2}{#2}}{\Go{orig-sic-#1}{\textcolor{Ink}{#4}}}{\Go{#3}{\textcolor{Ink}{#5}}}{#6}\vskip 3pt\goodbreak}
\makeatother

%% file: enriques_front.tex
\newgeometry{left=32mm,right=32mm,top=22mm,bottom=20mm,headheight=0pt,headsep=0pt}\thispagestyle{bare}\parindent=0pt
\Drop{cover}{0}{Le superficie algebriche}
\noindent\Series{EDITION IN ITALIAN AND ENGLISH, WITH COMMENTARY}\hfill{\sffamily\small\color{Sea}1949}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Federigo Enriques}\par
\vskip 6mm
\noindent{\fontsize{31}{36}\selectfont\color{Ink}Le superficie algebriche\par}
\vskip 4mm
\noindent{\Large\color{Ink}Algebraic Surfaces}\par
\vskip 7mm\Rule\vskip 6mm
\noindent{\large\raggedright The last book of Federigo Enriques (1871--1946), his treatise on algebraic surfaces, published in Bologna by Nicola Zanichelli in 1949 with a preface by Guido Castelnuovo.\par}
\vskip 8mm
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{part-orig}{AI-transcribed original text}{Italian, as printed in 1949}
\ReadingChoice{part-en}{English translation}{AI translation of the whole book}
\ReadingChoice{part-comm}{Commentary}{AI-written commentary in English, section by section}
\vskip 8mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{contents}{Prefaces and chapters}\par\smallskip
\Go{sections}{All 144 sections}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Italian--English glossary}\par\smallskip
\Go{symbols}{Notation in the book}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent{\raggedright Maxim Leyenson scanned the book and gave us the scan. Without it this edition would not exist.\par}
\vskip 5mm\Rule\vskip 4mm
\noindent{\small\raggedright Published on Hexagon with the authorization of Zanichelli editore, Bologna. Generated under the coordination of Floris Alderliefste.\par}
\clearpage\newgeometry{left=28mm,right=28mm,top=17mm,bottom=14mm,headheight=0pt,headsep=0pt}
\thispagestyle{bare}
\Drop{contents}{0}{Contents}
\Banner{CONTENTS}{Prefaces and chapters}
\CHead
\CRow{1}{}{Prefazione di G. Castelnuovo}{Preface by G. Castelnuovo}{0}
\CRow{2}{}{Prefazione}{Preface}{0}
\CRow{4}{}{Introduzione}{Introduction}{1}
\CRow{5}{I}{Sistemi lineari di curve}{Linear systems of curves}{1}
\CRow{6}{II}{Sistemi covarianti e invarianti}{Covariant and invariant systems}{1}
\CRow{7}{III}{Le superficie aggiunte}{Adjoint surfaces}{1}
\CRow{8}{IV}{Il genere numerico e il teorema di Riemann--Roch per le superficie}{The arithmetic genus and the Riemann--Roch theorem for surfaces}{1}
\CRow{9}{V}{Invarianti numerici e piani multipli}{Numerical invariants and multiple planes}{1}
\CRow{10}{VI}{Superficie regolari: minimo dei generi e condizioni di razionalità}{Regular surfaces: the least values of the genera and the conditions for rationality}{1}
\CRow{11}{VII}{Classificazione delle superficie di genere lineare $p^{(1)}=1$}{Classification of the surfaces of linear genus $p^{(1)}=1$}{1}
\CRow{12}{VIII}{Superficie regolari canoniche e pluricanoniche}{Regular canonical and pluricanonical surfaces}{1}
\CRow{13}{IX}{Superficie irregolari e sistemi continui di curve disequivalenti}{Irregular surfaces and continuous systems of inequivalent curves}{1}
\CRow{14}{X}{Le superficie di genere geometrico nullo}{Surfaces of geometric genus zero}{1}
\CRow{15}{XI}{Classificazione generale delle superficie}{General classification of surfaces}{1}
\vskip 10pt
{\small\raggedright The numbers in the left margin of the texts are the pages of the print, and each leads to the same page in the other language. The link beside the heading of a section opens the commentary on it. The letters at the top of a page lead to the same place in Italian (IT), in English (EN) and in the commentary (C). A small circle\,\Ring\ stands at a misprint and leads to the list of them.\par}
\vfill
\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{contents}{Contents}\quad\Go{sections}{Sections}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par
\clearpage\newgeometry{left=24mm,right=24mm,top=26mm,bottom=20mm,headheight=25pt,headsep=8mm}\setlength{\headwidth}{\textwidth}
\pagestyle{guide}\renewcommand{\GuideName}{Contents}
\Drop{sections}{0}{All sections}
\Banner{CONTENTS}{All sections}
\noindent{\small The sections of the Introduction and of the eleven chapters, with their headings in both languages. The numbers at the right are PDF pages: Italian (IT), English (EN), commentary (C).\par}
\vskip 4pt
\SHead
\SGroup{4}{Introduction}{}
\SRow{sec.intro.1}{1}{Richiamo di nozioni elementari}{Review of elementary notions}
\SRow{sec.intro.2}{2}{Trasformazioni razionali}{Rational transformations}
\SRow{sec.intro.3}{3}{Superficie negli iperspazi: scioglimento delle singolarità}{Surfaces in hyperspace: resolving the singularities}
\SRow{sec.intro.4}{4}{Superficie dotate di singolarità normali}{Surfaces with normal singularities}
\SRow{sec.intro.5}{5}{Nota}{Note}
\SGroup{5}{I.\enspace Linear systems of curves}{}
\SRow{sec.I.1}{1}{Fasci lineari}{Linear pencils}
\SRow{sec.I.2}{2}{Fasci irrazionali}{Irrational pencils}
\SRow{sec.I.3}{3}{Sistemi lineari}{Linear systems}
\SRow{sec.I.4}{4}{Proprietà caratteristica dei sistemi lineari}{The characteristic property of linear systems}
\SRow{sec.I.5}{5}{Estensione dei teoremi di Bertini}{Extension of Bertini's theorems}
\SRow{sec.I.6}{6}{Superficie immagini di sistemi lineari}{Surfaces as images of linear systems}
\SRow{sec.I.7}{7}{Curve equivalenti e sistemi lineari completi}{Equivalent curves and complete linear systems}
\SRow{sec.I.8}{8}{Somma e differenza di sistemi lineari: teorema del resto}{Sum and difference of linear systems: the residue theorem}
\SRow{sec.I.9}{9}{Superficie immagine del sistema somma}{The image surface of a sum of systems}
\SRow{sec.I.10}{10}{Caratteri virtuali}{Virtual characters}
\SRow{sec.I.11}{11}{Curve eccezionali}{Exceptional curves}
\SRow{sec.I.12}{12}{Nota sulle curve eccezionali riducibili}{Note on reducible exceptional curves}
\SRow{sec.I.13}{13}{Serie caratteristica virtuale}{The virtual characteristic series}
\SGroup{6}{II.\enspace Covariant and invariant systems}{}
\SRow{sec.II.1}{1}{Curve jacobiane}{Jacobian curves}
\SRow{sec.II.2}{2}{Sistema jacobiano}{The Jacobian system}
\SRow{sec.II.3}{3}{Teorema fondamentale}{The fundamental theorem}
\SRow{sec.II.4}{4}{Curve canoniche}{Canonical curves}
\SRow{sec.II.5}{5}{Proprietà delle curve canoniche}{Properties of the canonical curves}
\SRow{sec.II.6}{6}{Genere superficiale e genere lineare}{Surface genus and linear genus}
\SRow{sec.II.7}{7}{Le curve eccezionali come parti fisse del sistema canonico}{The exceptional curves as fixed parts of the canonical system}
\SRow{sec.II.8}{8}{Curve bicanoniche e pluricanoniche}{Bicanonical and pluricanonical curves}
\SRow{sec.II.9}{9}{Nota storica}{Historical note}
\SGroup{7}{III.\enspace Adjoint surfaces}{}
\SRow{sec.III.1}{1}{Superficie d’ordine $n-3$ aggiunte ad una superficie d’ordine $n$ priva di punti multipli propri}{Surfaces of order $n-3$ adjoint to a surface of order $n$ without proper multiple points}
\SRow{sec.III.2}{2}{Superficie aggiunte d’ordine qualsiasi}{Adjoint surfaces of any order}
\SRow{sec.III.3}{3}{Superficie rigate}{Ruled surfaces}
\SRow{sec.III.4}{4}{Proprietà caratteristica delle curve canoniche e delle curve aggiunte ad un sistema lineare}{The characteristic property of the canonical curves and of the curves adjoint to a linear system}
\SRow{sec.III.5}{5}{Punti multipli isolati}{Isolated multiple points}
\SRow{sec.III.6}{6}{Aggiunte e subaggiunte}{Adjoints and subadjoints}
\SRow{sec.III.7}{7}{Punti multipli di prima specie}{Multiple points of the first kind}
\SRow{sec.III.8}{8}{Piani doppi}{Double planes}
\SRow{sec.III.9}{9}{Il genere delle curve fondamentali e l’influenza sulle aggiunte}{The genus of the fundamental curves and its influence on the adjoints}
\SRow{sec.III.10}{10}{Singolarità puntuali di specie superiore}{Point singularities of higher kind}
\SRow{sec.III.11}{11}{Curve bicanoniche e superficie biaggiunte}{Bicanonical curves and biadjoint surfaces}
\SRow{sec.III.12}{12}{Superficie di genere $p=0$ e di bigenere $P>0$}{Surfaces of genus $p=0$ and bigenus $P>0$}
\SRow{sec.III.13}{13}{Criteri d’equivalenza}{Criteria of equivalence}
\SGroup{8}{IV.\enspace The arithmetic genus and the Riemann--Roch theorem for surfaces}{}
\SRow{sec.IV.1}{1}{Introduzione}{Introduction}
\SRow{sec.IV.2}{2}{Condizioni imposte ad una superficie dal passaggio per una curva: formule di postulazione}{The conditions imposed on a surface by passing through a curve: postulation formulas}
\SRow{sec.IV.3}{3}{Dimensione dei sistemi di superficie aggiunte ad una data}{The dimension of the systems of surfaces adjoint to a given one}
\SRow{sec.IV.4}{4}{Il genere numerico}{The arithmetic genus}
\SRow{sec.IV.5}{5}{Complementi}{Supplements}
\SRow{sec.IV.6}{6}{Nota sulle condizioni di regolarità di una superficie}{Note on the conditions for a surface to be regular}
\SRow{sec.IV.7}{7}{Esempi di superficie irregolari}{Examples of irregular surfaces}
\SRow{sec.IV.8}{8}{Il teorema di Riemann-Roch per le superficie: sistemi più ampi del sistema canonico}{The Riemann--Roch theorem for surfaces: systems larger than the canonical system}
\SRow{sec.IV.9}{9}{Eliminazione delle curve eccezionali}{Elimination of the exceptional curves}
\SRow{sec.IV.10}{10}{Integrità della serie segata da un sistema lineare piccolo sulle curve di un sistema grande}{Completeness of the series that a small linear system cuts out on the curves of a large system}
\SRow{sec.IV.11}{11}{Il teorema di Riemann-Roch per i sistemi lineari qualunque}{The Riemann--Roch theorem for arbitrary linear systems}
\SRow{sec.IV.12}{12}{Deficienza della serie caratteristica}{The deficiency of the characteristic series}
\SRow{sec.IV.13}{13}{Nota storica}{Historical note}
\SRow{sec.IV.14}{14}{Curve virtuali}{Virtual curves}
\SRow{sec.IV.15}{15}{Sistemi lineari regolari e sovrabbondanti}{Regular and superabundant linear systems}
\SRow{sec.IV.16}{16}{Precisazioni sulla regolarità del sistema aggiunto ad una curva sopra una superficie regolare}{More precise results on the regularity of the system adjoint to a curve on a regular surface}
\SRow{sec.IV.17}{17}{Segue: il sistema aggiunto ad una curva connessa formata di componenti multiple sopra una superficie regolare}{Continued: the system adjoint to a connected curve with multiple components on a regular surface}
\SRow{sec.IV.18}{18}{Sulla riducibilità del sistema canonico}{On the reducibility of the canonical system}
\SRow{sec.IV.19}{19}{Sulla regolarità del sistema bicanonico}{On the regularity of the bicanonical system}
\SRow{sec.IV.20}{20}{Nota sulla irriducibilità del sistema bicanonico}{Note on the irreducibility of the bicanonical system}
\SRow{sec.IV.21}{21}{Generi di una superficie spezzata}{The genera of a reducible surface}
\SGroup{9}{V.\enspace Numerical invariants and multiple planes}{}
\SRow{sec.V.1}{1}{L’invariante di Zeuthen-Segre}{The Zeuthen--Segre invariant}
\SRow{sec.V.2}{2}{Fascio irrazionale}{Irrational pencil}
\SRow{sec.V.3}{3}{Espressione dell’invariante di Zeuthen-Segre per mezzo dei generi}{The Zeuthen--Segre invariant expressed by the genera}
\SRow{sec.V.4}{4}{Curve cuspidate di una rete}{The cuspidal curves of a net}
\SRow{sec.V.5}{5}{Notizia storica}{Historical note}
\SRow{sec.V.6}{6}{Caratteri di una rete e piani multipli}{The characters of a net, and multiple planes}
\SRow{sec.V.7}{7}{Corrispondenza $(1,n)$ fra due superficie: piani doppi}{$(1,n)$ correspondence between two surfaces: double planes}
\SRow{sec.V.8}{8}{Formule di corrispondenza}{Correspondence formulas}
\SRow{sec.V.9}{9}{Teorema d’esistenza}{Existence theorem}
\SRow{sec.V.10}{10}{Complementi: forme limiti della curva di diramazione secondo Chisini}{Supplements: limiting forms of the branch curve, after Chisini}
\SRow{sec.V.11}{11}{I moduli di una classe di superficie algebriche}{The moduli of a class of algebraic surfaces}
\SRow{sec.V.12}{12}{Digressione sulla integrità della serie caratteristica d’un sistema completo di curve piane dotate di nodi e di cuspidi}{Digression on the completeness of the characteristic series of a complete system of plane curves with nodes and cusps}
\SRow{sec.V.13}{13}{I moduli delle superficie regolari di genere $p > 3$}{The moduli of the regular surfaces of genus $p > 3$}
\SRow{sec.V.14}{14}{Nota storica e complementi}{Historical note and supplements}
\SGroup{10}{VI.\enspace Regular surfaces: the least values of the genera and the conditions for rationality}{}
\SRow{sec.VI.1}{1}{Limite inferiore del genere lineare}{Lower bound for the linear genus}
\SRow{sec.VI.2}{2}{Il bigenere e i plurigeneri}{The bigenus and the plurigenera}
\SRow{sec.VI.3}{3}{Esempi: piani doppi di genere lineare $p^{(1)} = 1$}{Examples: double planes of linear genus $p^{(1)} = 1$}
\SRow{sec.VI.4}{4}{Condizioni di razionalità di una superficie}{Conditions for a surface to be rational}
\SGroup{11}{VII.\enspace Classification of the surfaces of linear genus $p^{(1)}=1$}{}
\SRow{sec.VII.1}{1}{Superficie di genere zero e bigenere 1, con curva bicanonica d’ordine zero}{Surfaces of genus zero and bigenus 1, with a bicanonical curve of order zero}
\SRow{sec.VII.2}{2}{Le superficie con tutti i generi uguali ad 1}{The surfaces with all genera equal to 1}
\SRow{sec.VII.3}{3}{Notizia storica}{Historical note}
\SRow{sec.VII.4}{4}{Superficie di genere lineare $p^{(1)}=1$ con $P>1$}{Surfaces of linear genus $p^{(1)}=1$ with $P>1$}
\SGroup{12}{VIII.\enspace Regular canonical and pluricanonical surfaces}{}
\SRow{sec.VIII.1}{1}{Introduzione}{Introduction}
\SRow{sec.VIII.2}{2}{Superficie canoniche di genere $p=4$ e genere lineare $p^{(1)}=6,5$}{Canonical surfaces of genus $p=4$ and linear genus $p^{(1)}=6,5$}
\SRow{sec.VIII.3}{3}{Superficie con $p=4$ e $p^{(1)}=7$}{Surfaces with $p=4$ and $p^{(1)}=7$}
\SRow{sec.VIII.4}{4}{Superficie con $p=4$ e $p^{(1)}=8$}{Surfaces with $p=4$ and $p^{(1)}=8$}
\SRow{sec.VIII.5}{5}{Superficie con $p = 4$ e $p^{(1)} = 9$}{Surfaces with $p = 4$ and $p^{(1)} = 9$}
\SRow{sec.VIII.6}{6}{Superficie con $p = 4$ e $p^{(1)} > 9$}{Surfaces with $p = 4$ and $p^{(1)} > 9$}
\SRow{sec.VIII.7}{7}{Superficie canoniche con $p=5$ e $p^{(1)}=9$}{Canonical surfaces with $p=5$ and $p^{(1)}=9$}
\SRow{sec.VIII.8}{8}{Superficie con $p = 5$ e $p^{(1)} = 10$}{Surfaces with $p = 5$ and $p^{(1)} = 10$}
\SRow{sec.VIII.9}{9}{Le superficie sopra una varietà a 3 o più dimensioni}{The surfaces on a variety of 3 or more dimensions}
\SRow{sec.VIII.10}{10}{Esempii di superficie canoniche iperspaziali}{Examples of canonical surfaces in hyperspace}
\SRow{sec.VIII.11}{11}{Minimo valore del genere lineare rispetto al genere superficiale}{The least value of the linear genus in relation to the surface genus}
\SRow{sec.VIII.12}{12}{Limite superiore del genere lineare $p^{(1)}$ rispetto al genere superficiale}{Upper bound for the linear genus $p^{(1)}$ in relation to the surface genus}
\SRow{sec.VIII.13}{13}{Sistemi canonici appartenenti ad un’involuzione}{Canonical systems that belong to an involution}
\SRow{sec.VIII.14}{14}{Superficie di genere lineare $p^{(1)}=2$: primo caso $p=2$}{Surfaces of linear genus $p^{(1)}=2$: first case, $p=2$}
\SRow{sec.VIII.15}{15}{Superficie con $p^{(1)}=2$ e $p=1$ ($P=3$, $P_3=5$)}{Surfaces with $p^{(1)}=2$ and $p=1$ ($P=3$, $P_3=5$)}
\SRow{sec.VIII.16}{16}{Superficie con $p^{(1)} = 2$ e $p = 0$ ($P = 2,\ P_3 = 4$)}{Surfaces with $p^{(1)} = 2$ and $p = 0$ ($P = 2,\ P_3 = 4$)}
\SRow{sec.VIII.17}{17}{Superficie di genere lineare $p^{(1)} = 3$: primo caso $p = 3$}{Surfaces of linear genus $p^{(1)} = 3$: first case, $p = 3$}
\SRow{sec.VIII.18}{18}{Superficie con $p^{(1)} = 3$ e $p = 2$ ($P = 5$)}{Surfaces with $p^{(1)} = 3$ and $p = 2$ ($P = 5$)}
\SRow{sec.VIII.19}{19}{Superficie con $p^{(1)} = 3$ e $p = 1$ ($P = 4$)}{Surfaces with $p^{(1)} = 3$ and $p = 1$ ($P = 4$)}
\SRow{sec.VIII.20}{20}{Superficie con $p = 0$ e $p^{(1)} = 3$}{Surfaces with $p = 0$ and $p^{(1)} = 3$}
\SRow{sec.VIII.21}{21}{Superficie pluricanoniche semplici e multiple}{Simple and multiple pluricanonical surfaces}
\SGroup{13}{IX.\enspace Irregular surfaces and continuous systems of inequivalent curves}{}
\SRow{sec.IX.1}{1}{Introduzione}{Introduction}
\SRow{sec.IX.2}{2}{Condizione aritmetica perchè una curva, sopra una superficie d’irregolarità geometrica $q$, appartenga ad una serie continua $\infty^q$ di curve disequivalenti}{The arithmetic condition for a curve on a surface of geometric irregularity $q$ to belong to a continuous series $\infty^q$ of inequivalent curves}
\SRow{sec.IX.3}{3}{La varietà di Picard corrispondente ad una superficie irregolare}{The Picard variety of an irregular surface}
\SRow{sec.IX.4}{4}{Proprietà caratteristica delle superficie algebriche irregolari: teorema fondamentale per $p_g=0$}{The characteristic property of irregular algebraic surfaces: the fundamental theorem for $p_g=0$}
\SRow{sec.IX.5}{5}{Teorema fondamentale per $p_g>0$}{The fundamental theorem for $p_g>0$}
\SRow{sec.IX.6}{6}{Storia della teoria dei sistemi continui}{History of the theory of continuous systems}
\SRow{sec.IX.7}{7}{Su diversi tentativi di dimostrazione e d’estensione del teorema fondamentale}{On various attempts to prove the fundamental theorem and to extend it}
\SRow{sec.IX.8}{8}{Il sistema paracanonico}{The paracanonical system}
\SRow{sec.IX.9}{9}{Digressione sulle varietà abeliane}{Digression on abelian varieties}
\SRow{sec.IX.10}{10}{Segue: il genere delle varietà abeliane}{Continued: the genus of abelian varieties}
\SRow{sec.IX.11}{11}{Fascio irrazionale sopra le superficie di genere geometrico nullo}{The irrational pencil on surfaces of geometric genus zero}
\SRow{sec.IX.12}{12}{Nota sulle superficie di irregolarità uno}{Note on surfaces of irregularity one}
\SGroup{14}{X.\enspace Surfaces of geometric genus zero}{}
\SRow{sec.X.1}{1}{Introduzione}{Introduction}
\SRow{sec.X.2}{2}{Le superficie contenenti un sistema di curve di genere $\pi$ e di grado $n>2\pi-2$}{The surfaces that contain a system of curves of genus $\pi$ and degree $n>2\pi-2$}
\SRow{sec.X.3}{3}{Lemma sulle curve riducibili di un fascio}{Lemma on the reducible curves of a pencil}
\SRow{sec.X.4}{4}{Superficie di genere $p_g=0$ con $p_a<-1$}{Surfaces of genus $p_g=0$ with $p_a<-1$}
\SRow{sec.X.5}{5}{Superficie $F$ con $p_g=0$ e $p_a=-1$, possedenti un fascio ellittico di curve $K$ di genere $\pi>1$: lemma I}{Surfaces $F$ with $p_g=0$ and $p_a=-1$ that have an elliptic pencil of curves $K$ of genus $\pi>1$: Lemma~I}
\SRow{sec.X.6}{6}{Lemma II: disegno della dimostrazione}{Lemma~II: outline of the proof}
\SRow{sec.X.7}{7}{Primo caso: il genere $\pi$ delle curve $K$ sia pari}{First case: the genus $\pi$ of the curves $K$ is even}
\SRow{sec.X.8}{8}{Secondo caso: il genere $\pi$ delle curve $K$ sia dispari}{Second case: the genus $\pi$ of the curves $K$ is odd}
\SRow{sec.X.9}{9}{Lemma III}{Lemma~III}
\SRow{sec.X.10}{10}{Conclusione: le superficie $F$ posseggono anche un fascio lineare di curve ellittiche}{Conclusion: the surfaces $F$ also have a linear pencil of elliptic curves}
\SRow{sec.X.11}{11}{Superficie di generi $p_g=0$ e $p_a=-1$ con un fascio ellittico di curve di genere $\pi=1$}{Surfaces of genera $p_g=0$ and $p_a=-1$ with an elliptic pencil of curves of genus $\pi=1$}
\SRow{sec.X.12}{12}{Superficie ellittiche}{Elliptic surfaces}
\SRow{sec.X.13}{13}{Costruzione delle superficie ellittiche di genere $p_g=0$}{Construction of the elliptic surfaces of genus $p_g=0$}
\SRow{sec.X.14}{14}{Superficie coi plurigeneri nulli: caratterizzazione delle rigate}{Surfaces whose plurigenera are zero: characterization of the ruled surfaces}
\SRow{sec.X.15}{15}{Nota storica}{Historical note}
\SRow{sec.X.16}{16}{Superficie con curve pluricanoniche d’ordine zero: tipi con curve ellittiche $K$ di modulo generale}{Surfaces with pluricanonical curves of order zero: types with elliptic curves $K$ of general modulus}
\SRow{sec.X.17}{17}{Segue: Caso armonico}{Continued: the harmonic case}
\SRow{sec.X.18}{18}{Caso equianarmonico}{The equianharmonic case}
\SRow{sec.X.19}{19}{Riassunto}{Summary}
\SGroup{15}{XI.\enspace General classification of surfaces}{}
\SRow{sec.XI.1}{1}{Introduzione}{Introduction}
\SRow{sec.XI.2}{2}{Superficie che ammettono una serie continua di trasformazioni birazionali in se stesse: casi che conducono alle rigate}{Surfaces that admit a continuous series of birational transformations into themselves: the cases that lead to ruled surfaces}
\SRow{sec.XI.3}{3}{Superficie ellittiche e iperellittiche}{Elliptic and hyperelliptic surfaces}
\SRow{sec.XI.4}{4}{Caratterizzazione delle superficie ellittiche e iperellittiche mediante i valori dei generi}{Characterization of the elliptic and hyperelliptic surfaces by the values of the genera}
\SRow{sec.XI.5}{5}{Superficie coi generi $p_g=1$ e $p^{(1)}=1$}{Surfaces with the genera $p_g=1$ and $p^{(1)}=1$}
\SRow{sec.XI.6}{6}{Nota sulla teoria geometrica delle superficie iperellittiche}{Note on the geometric theory of hyperelliptic surfaces}
\SRow{sec.XI.7}{7}{Classificazione generale delle superficie algebriche}{General classification of the algebraic surfaces}
\SRow{sec.XI.8}{8}{Superficie di genere numerico negativo}{Surfaces of negative arithmetic genus}
\SRow{sec.XI.9}{9}{Riassunto della classificazione precisata}{Summary of the refined classification}
\clearpage\restoregeometry\setlength{\headwidth}{\textwidth}\renewcommand{\GuideName}{Editorial appendix}\pagestyle{plain}\parindent=1.3em

%% file: enriques_original.tex
\Division{italian}%
\par\begingroup\linespread{0.968}\selectfont
\Front*{1}{[Prefazione di \textsc{G.~Castelnuovo}]}{Prefazione di G.~Castelnuovo}
\Pg{V}\textit{Il volume che vede oggi la luce, contiene, rielaborata e ordinata, la parte maggiore dell’opera matematica di Federigo Enriques, vale a dire la teoria delle superficie algebriche, alla quale il suo nome resterà sempre legato. Questa opera iniziata subito dopo la laurea nel \textup{1893} e proseguita per oltre mezzo secolo fino alla morte, con brevi interruzioni quando problemi di filosofia e di storia della scienza occupavano il suo spirito universale, si trova dispersa in una cinquantina di Note e Memorie pubblicate in varie raccolte.}

\textit{A far risaltare l’alto valore dell’opera, che ha aperto un vasto e fecondo campo quasi inesplorato quando l’Enriques cominciò le sue ricerche, gioverà il presente volume. Il quale permetterà ai cultori della geometria algebrica, e in particolare agli studenti universitari, di orientarsi nell’ampio territorio.}

\textit{Il compianto Autore aveva già sentito il bisogno di una sistemazione della geometria sopra le superficie algebriche dopo la sua chiamata all’Università di Roma, dove Egli poteva dedicarsi ai soli corsi superiori di matematica e dove maggiore era il numero degli allievi. Valendosi della collaborazione di Luigi Campedelli, allora suo e mio assistente, oggi professore all’Università di Firenze, Egli raccolse la parte generale della teoria in un volume litografato, che uscì nel \textup{1932}; mentre una seconda parte riguardante categorie particolari di superficie fu pubblicata a stampa, due anni dopo, dal Seminario matematico dell’Università di Roma, col concorso dello stesso collaboratore.}

\textit{Esauriti in pochi anni questi due volumi, l’Autore dovette pensare ad una seconda edizione; e durante gli ozi, cui fu costretto dalle leggi razziali e poi dalla guerra e dalle persecuzioni, Egli meditò una rielaborazione di tutta l’opera col proposito di semplificare o mettere al riparo da critiche alcune dimostrazioni, di condurre a termine od estendere classificazioni di tipi particolari di superficie, e di tener conto dei più recenti risultati a cui Egli stesso od altri ricercatori erano arrivati.}

\textit{Il manoscritto era fortunatamente compiuto quando la morte colse Federigo Enriques nella piena lucidità dello spirito.}

\leavevmode \Pg{VI}\textit{L’Autore si era riservato di procedere a talune correzioni definitive sulle bozze di stampa, ma purtroppo la sorte non gli concesse il tempo per questo compito. Se lo assunsero con la finezza del loro ingegno, col ricordo degli insegnamenti del maestro, con affetto di figli, gli ultimi discepoli Pompilj e Franchetta. Ed io che li ho assistiti nei loro dubbi su qualche punto oscuro o meno soddisfacente del testo, posso dire che il compito era arduo ed avrebbe richiesto, per essere interamente assolto, ricerche non di mesi ma di anni. L’Autore stesso ha cura di avvertire fin dalla prefazione che il trattato, più che esporre una dottrina già statica e cristallizzata, aspira a suscitare nel lettore il desiderio di portare complementi e perfezionamenti a varie teorie. E dove il terreno è meno solido l’Autore mette sull’avviso lo studioso.}

\textit{Di questi punti ancora fluidi quello che presenta la difficoltà più ardua ed il maggiore interesse nella teoria generale delle superficie forma il soggetto del Cap.~IX, ove si tratta dei sistemi continui di curve algebriche (non contenuti in sistemi lineari) che esistono sopra ogni superficie irregolare. Una geniale intuizione ha condotto l’Enriques nel \textup{1904} ad enunciare e stabilire questa proprietà caratteristica delle superficie irregolari; su di essa si sono appoggiate successive fondamentali ricerche. Però un’attenta critica ha fatto vedere, vari anni dopo, che la dimostrazione dell’Enriques non è soddisfacente. La proprietà è vera, almeno sotto qualche restrizione, come risulta dalle ricerche per via trascendente di Enrico Poincaré. Ma tutti i tentativi compiuti posteriormente dall’Enriques e da altri per dimostrarla mediante considerazioni algebrico-geometriche si sono urtati contro difficoltà sinora insuperate. Ciò è esplicitamente dichiarato nel suddetto Cap.~IX, nel quale l’Autore dà anche suggerimenti sopra una via da tentare per giungere alla meta. Debbo confessare che non vedo come quella via possa tradursi in un procedimento irreprensibile.}

\textit{Ad altri dubbi di ben minore rilievo può dar luogo qualche punto dei Capp. VII, VIII e X dove si tratta di classificazione e costruzione di tipi molto particolari di superficie. Qui giova ricordare che le ricerche fondamentali dell’Enriques si possono suddividere in due gruppi:}

\textit{\textup{a)} teoria generale delle superficie algebriche, e in particolare determinazione dei caratteri invarianti per trasformazioni birazionali: sostanzialmente, i \textup{generi;}}

\textit{\textup{b)} classificazione delle superficie dei primi generi.}

\textit{Questo secondo gruppo ha condotto l’Autore alla scoperta di famiglie molto interessanti ed impreviste di superficie, ed ha fornito anche modelli concettuali che hanno suggerito la scoperta di proprietà riposte appartenenti alla teoria generale. È noto però a tutti i ricercatori quali insidie si nascondano nelle classificazioni molto minuziose, dove facilmente sfuggono alcuni casi riposti, ed altri, ritenuti in \Pg{VII}un primo momento realizzabili, si rivelano inesistenti di fronte ad un esame più scrupoloso.}

\textit{Qui dunque si presenta, come l’Autore stesso suggerisce, un primo campo di indagine per lo studioso, il quale, dopo essersi reso familiare con le discussioni delicate che l’argomento comporta, sarà poi messo in grado di affrontare le difficoltà più gravi della teoria generale, difficoltà che non riguardano soltanto la questione a cui sopra abbiamo alluso, ma s’incontrano ogni qual volta si vogliano mettere in chiara luce i legami fra la trattazione algebrica e la trascendente (o la topologica) delle superficie algebriche. Naturalmente per queste ultime ricerche lo studioso dovrà prima approfondire la teoria trascendente leggendo i trattati di Picard-Simart, di Lefschetz, Zariski, Hodge, la Memoria citata di Poincaré, e gli importanti lavori algebrico-trascendenti del Severi ove si trovano esposte ricerche che esorbitano dal programma del presente volume.}

\textit{Verrà presto il continuatore dell’opera delle scuole italiana e francese, il quale riesca a dare alla teoria delle superficie algebriche la perfezione che ha raggiunto la teoria delle curve algebriche? Lo spero ma ne dubito.}

\textit{A nutrire i miei dubbi m’induce l’osservazione che la matematica ha preso nel secolo attuale un indirizzo ben diverso da quello che dominava nel secolo scorso. La fantasia, la intuizione che guidavano la ricerca di allora sono oggi guardate con sospetto per il terrore degli errori a cui possono condurre. Le teorie sorgevano per rispondere al bisogno che il matematico provava di delineare e precisare degli oggetti del pensiero che erano già, in forma vaga, presenti alla sua mente. Era l’esplorazione di un ampio territorio intravisto da una cima lontana. Si costruirono così nel secolo scorso quei gioielli che si chiamano teoria delle funzioni analitiche, delle funzioni ellittiche, abeliane, superficie ad area minima, superficie cubiche\Dots{} Oggi più che il terreno da esplorare interessa la via che vi conduce, e questa via ora vien seminata di ostacoli artificiali, ora si libra tra le nuvole.}

\textit{Che questa tendenza non sia una manifestazione di breve durata si è indotti a credere dal paragone col fenomeno analogo che si verifica nelle arti plastiche e nella musica. Anche qui la fantasia è bandita quale sopravvivenza dell’epoca romantica, anche qui il contenuto dell’opera d’arte interessa meno della tecnica o dei mezzi d’espressione che l’artista impiega. Vari critici illustri pensano che ciò rappresenti una decadenza dell’arte e ne traggono foschi presagi sull’avvenire della nostra civiltà.}

\textit{Sarebbe temerario estendere questi giudizi pessimisti all’evoluzione che va subendo la matematica. Tuttavia quando si paragoni il cinquantennio che sta per chiudersi col periodo corrispondente del secolo scorso \Pg{VIII}in cui fiorivano nomi quali Gauss, Abel, Jacobi, Cauchy e tanti altri grandissimi, non si possono celare preoccupazioni sul futuro della nostra scienza.}

\textit{Un giorno però, prossimo o lontano, rinascerà l’amore per le grandi teorie di cui i nostri maestri del secolo XIX gettarono le basi. E quel giorno il trattato di Federigo Enriques sarà letto e meditato come il resoconto di un’esplorazione in un territorio dove molte gemme sono già state raccolte e molte altre attendono chi sia degno di scoprirle.}

\Signed{G.~Castelnuovo}{Roma, Gennaio 1949.}
\par\endgroup

\Opens{IX}\Front{2}{PREFAZIONE}{Prefazione}

\textit{In questo trattato ci proponiamo di esporre la teoria delle superficie algebriche, particolarmente riguardata nel suo aspetto algebrico-geometrico, quale si è venuta maturando, durante un cinquantennio, in ispecie nella scuola geometrica italiana. Per lunghi anni abbiamo elaborato tale esposizione, rivedendo e talora rifacendo, o almeno riordinando, le dimostrazioni più antiche, in guisa da conferire alla teoria stessa l’assetto più rigoroso e più semplice.} \NP{} \textit{Quest’opera di revisione e di ordinamento si è svolta anzitutto attraverso i corsi delle lezioni da noi tenute nella Università di Roma, che sono state raccolte, in una prima redazione, da Luigi Campedelli, oggi professore all’Università di Firenze, cui ci piace attestare ancora una volta la nostra gratitudine. Le lezioni di Enriques-Campedelli furono pubblicate in due volumi; la prima parte, col titolo «\,Lezioni sulla teoria delle superficie algebriche, raccolte dal Dott. Luigi Campedelli\,», in edizione litografica presso la Casa Cedam di Padova, nel \textup{1932} e la seconda parte nel \textup{1934}, col titolo «\,Sulla classificazione delle superficie algebriche, particolarmente di genere zero, lezioni raccolte dal Dott. Luigi Campedelli\,», nei Rendiconti del Seminario Matematico della R. Università di Roma.} \NP{} \textit{Questi volumi rimangono anche oggi il fondamento del nostro lavoro di sistemazione della teoria che tuttavia si è proseguito di poi, sia dalla cattedra universitaria, sia nel riposo degli ultimi anni, dopo l’ottobre \textup{1938}.}

\textit{Abbiamo ripreso l’esposizione del Campedelli, correggendo talvolta o semplificando qualche punto, ma soprattutto dando alla teoria stessa una più ampia estensione con l’usufruire dei contributi recati alla scienza da alcuni giovani geometri. Fra questi ci è caro ricordare i nomi di altri nostri discepoli che, dopo il Collega fiorentino, ci hanno aiutato in questa ricostruzione, approfondendo alcuni punti o invitandoci a rimeditarli colla discussione delle nostre idee e delle nostre spiegazioni: sono il Prof. Giuseppe Pompilj ---~presto partito per le armi~--- e il Dott. Alfredo Franchetta (due giovani speranze della nostra scienza), che si troveranno citati nel corso di queste Lezioni; ai quali vogliamo attestare pubblicamente il nostro animo grato.}

\leavevmode \Pg{X}\textit{Non abbiamo da spiegare più lungamente il disegno dell’opera, che già appare dall’indice generale della materia. Ma c’importa rilevare che abbiamo cercato, non soltanto di dare alle teorie esposte un assetto logico, sì anche (come in opere anteriori) di porgere una prospettiva storica del loro divenire. In tal guisa vuolsi offrire al lettore, non già il dono di qualcosa di perfetto che si lasci contemplare dal di fuori, anzi la veduta di un acquisto e di un progresso di cui deve comprendere le ragioni, e che egli è invitato a riguadagnare da sè e per sè, trovando nel libro un istrumento di lavoro. Appunto perciò il cammino induttivo della scienza, che muove da esempi e casi particolari, e talvolta anche gli errori che occorse superare e correggere, vengono messi particolarmente in rilievo.}

\textit{Aggiungiamo che per quel che concerne la conoscenza di teorie preliminari (curve algebriche, superficie razionali), ci riferiamo particolarmente all’esposizione datane in altre nostre lezioni, che furono raccolte nei quattro volumi di Enriques-Chisini «\,Teoria geometrica delle equazioni e delle funzioni algebriche\,»\Note{1}{s005L-1}{\textup{Bologna, Zanichelli 1915, 1918, 1924, 1934.}} e in quello di Fabio Conforto su «\,Le superficie razionali\,», anch’esso redatto sulle nostre lezioni\Note{2}{s005L-2}{\textup{Bologna, Zanichelli, 1939.}}.}

\textit{Il testo che offriamo al lettore è stato composto ed ha trovato la sua forma definitiva entro il mese di aprile del \textup{1942}, quando la persecuzione fascista vietava, nel nostro paese, anche le più innocenti pubblicazioni matematiche, e d’altronde la pubblicazione all’estero dava luogo a difficoltà che dovemmo in appresso sperimentare. In esso erano indicate alcune note, in ispecie note da noi (come corrispondente) inviate all’Accademia delle Scienze di Madrid, che non abbiamo potuto sapere se abbiano effettivamente trovato posto in quegli atti accademici.}

\textit{Oggi, usciti fuori dal periodo burrascoso della guerra, nel momento di passare il manoscritto alla tipografia, ci riesce ancor difficile di prendere esatta nozione della letteratura scientifica degli ultimi tre anni, e d’altra parte gli impegni di nuovi lavori ci vietano di ritornare sul lavoro fatto per riesaminarlo al lume di alcuni studi che, più o meno approssimativamente, siamo venuti a conoscere soltanto più tardi. Perciò conserviamo al testo delle presenti lezioni la forma datagli, come si è detto, nel \textup{1942}, salvo a completare qualche notizia bibliografica e ad indicare, con qualche nota, le lacune che richiederebbero un nuovo esame.}

\Signed{F.~Enriques}{Roma, Settembre 1945.}

\Opens{1}\Front{4}{INTRODUZIONE}{Introduzione}

\Sec{sec.intro.1}{1}{Richiamo di nozioni elementari.}{Richiamo di nozioni elementari}

In queste lezioni ci riferiamo, in generale, ad una superficie algebrica dello spazio ordinario, supponendola irriducibile. La superficie $f$ verrà definita da un’equazione in coordinate cartesiane
\[ f(x,y,z)=0 \] ovvero in coordinate omogenee
\[ f(x_1,x_2,x_3,x_4)=0: \] $f$ designa nel primo caso un polinomio nelle variabili $x,y,z$, e nel secondo caso un polinomio omogeneo ovvero una forma.

Assumiamo come noti gli elementi della teoria proiettiva delle superficie, che includono le nozioni di ordine, classe, superficie polari, ecc.\Note{1}{s008R-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Teoria geometrica delle equazioni e delle funzioni algebriche.} Libro III, vol.~II. Bologna, Zanichelli, 1918.}. E richiamiamo alcune proprietà di cui si farà uso nel seguito.

Un \textit{punto} $O$ della superficie $f$, che sia d’ordine $n$, è \textit{semplice} per essa se le rette uscenti da $O$ segano la superficie in $n-1$ punti fuori di $O$. L’intorno di un punto semplice della superficie si può rappresentare in modo semplice su un piano in un ordine di approssimazione alto come si vuole, cioè dove si tenga conto degli infinitesimi di ordine $1,2,\ldots$, ecc. In primo luogo è chiaro che nel primo ordine di approssimazione la superficie può essere sostituita dal piano ivi tangente; ma se si vuol tenere conto del secondo ordine, supponendo gli assi cartesiani scelti in modo opportuno, si sostituirà invece col paraboloide osculatore dello stesso ordine $z=\varphi_2(xy)$, che si lascia proiettare univocamente sul piano $(x,y)$ dal punto all’infinito dell’asse $z$. E così si dica successivamente per l’intorno del terzo ordine ecc. Pertanto, essendo data sulla superficie una curva che abbia in $O$ una singolarità qualsiasi, si potrà \Pg{2}ritenere questa singolarità formata di punti multipli infinitamente vicini, proprio come accade nel piano\Note{1}{s009L-1}{Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro IV, vol.~II.}.

I punti singolari o multipli per la superficie $f$ sono definiti come segue: un \textit{punto $O$ multiplo d’ordine $r$} $(r>1)$ è tale che le rette per $O$ segano la superficie in $n-r$ punti residui. Vi è luogo a distinguere le \textit{curve multiple} e i \textit{punti multipli isolati}, senza escludere la considerazione di punti multipli notevoli appartenenti ad una curva multipla, che si presentano come una sovrapposizione dei due casi, e su cui avremo luogo di dare nel seguito qualche delucidazione. Una curva multipla d’ordine $r$ si può ritenere in generale come l’intersezione di $r$ superficie o \textit{falde} differenzialmente distinte in un punto generico della curva, in corrispondenza agli $r$ piani tangenti in esso. Invece un punto multiplo isolato appare di regola conico, dove le rette aventi $r+1$ intersezioni riunite con la superficie, formano un cono d’ordine $r$, generalmente irriducibile.

Ma si possono avere delle particolarizzazioni. Così due o più falde della superficie lungo una curva multipla possono toccarsi o anche fondersi in una \textit{falda d’ordine superiore}: il più semplice esempio è offerto dalla curva doppia cuspidale. D’altra parte il cono tangente in un punto $r$-plo isolato può spezzarsi o anche ridursi ad un piano contato $r$ volte: l’esempio più semplice è offerto dal punto doppio uniplanare.

Per dominare tutte le complicazioni cui possono dar luogo le singolarità della superficie, conviene definire i \textit{punti multipli infinitamente vicini} e le \textit{curve} (\textit{proprie} o \textit{infinitesime}) da questi costituite, come si fa per mezzo dei rami di curve uscenti da un punto\Note{2}{s009L-2}{Cfr.~\textsc{Enriques-Chisini}, Op. cit. Libro IV, cap.~IV.}. In quest’ordine di idee un punto uniplanare appare come un punto doppio cui sono infinitamente vicini tre punti doppi in direzioni distinte. Il più semplice esempio di una curva (retta) doppia infinitesima, infinitamente vicina ad un punto multiplo isolato, è il \textit{tacnodo}: cioè un punto doppio $O$ tale che le sezioni piane per $O$ hanno accanto ad $O$ un altro punto doppio infinitamente vicino. Ma noi non vogliamo indugiarci su questo argomento, per cui rimandiamo alle citate lezioni di \textsc{Enriques-Chisini}.

\Sec{sec.intro.2}{2}{Trasformazioni razionali.}{Trasformazioni razionali}

Si definisce una trasformazione razionale dello spazio cui appartiene la superficie $f$ ponendo le coordinate $X,Y,Z$, funzioni razionali delle $x,y,z$:
\[ X=\frac{\varphi_1(xyz)}{\varphi_0(xyz)}\qquad Y=\frac{\varphi_2(xyz)}{\varphi_0(xyz)}\qquad Z=\frac{\varphi_3(xyz)}{\varphi_0(xyz)}, \tag*{(1)} \] \Pg{3}dove le $\varphi$ sono dei polinomi che possiamo supporre dello stesso ordine. Per mezzo di questa trasformazione, che supponiamo non degenere, ad ogni punto generico dello spazio $(xyz)$ corrisponde un punto dello spazio $(XYZ)$, e viceversa ad un punto $(XYZ)$ corrisponde in generale un certo numero finito $n$ $(\geq 1)$ di punti $(xyz)$, i quali si ottengono risolvendo le equazioni (1), in cui le $XYZ$ vengano assunte come date e le $xyz$ come incognite: per $n>1$ i gruppi di punti così ottenuti formeranno, nello spazio $(xyz)$, una involuzione $I_n$ d’ordine $n$, cioè una serie di gruppi di $n$ punti tale che ogni punto appartenga in generale ad un gruppo.

Ora la trasformazione (1) porterà generalmente gli $\infty^2$ punti della superficie $f(x,y,z)=0$ in $\infty^2$ punti distinti, costituenti una superficie $F(X,Y,Z)=0$ trasformata della $f$. Ad un punto generico di $f$ corrisponderà dunque \textit{un} punto di $F$, e viceversa ad un punto generico di $F$ corrisponderà di regola \textit{un} punto di $f$, la trasformazione riuscendo univocamente invertibile per i punti della superficie $F$\Note{1}{s009R-1}{Di qui la distinzione fra trasformazione birazionale intercedente fra due superficie e trasformazione birazionale o cremoniana, estendibile allo spazio che le contiene.}. Questa invertibilità e le circostanze particolari in cui essa cessa di sussistere, esigono una spiegazione. Invero abbiamo visto che la trasformazione (1), considerata fra i due spazi $(xyz)$ $(XYZ)$, non è in generale univocamente invertibile, anzi conduce dai punti $(XYZ)$ ai gruppi di $n$ punti di una involuzione $I_n$ nello spazio $(xyz)$. Ma se la $f$ viene scelta in modo generale entro questo spazio, essa non apparterrà all’involuzione $I_n$, cosicchè ad un punto di $f$ saranno coniugati, in $I_n$, $n-1$ punti fuori della superficie, e quindi ad un punto generico di $F$ verranno a corrispondere per la (1) un punto di $f$ ed $n-1$ punti fuori di essa, descrivendo la superficie ad essa coniugata rispetto ad $I_n$.

Soltanto nel caso che appartenga all’involuzione $I_n$, ovvero ad un’involuzione parzialmente contenuta in essa, la trasformata di $F\Sic{1}$ si ridurrà ad una superficie multipla, in corrispondenza $[1,n]$ o $[1,m]$ $(m<n)$ con $f$. \NP{} Ora, riferendoci al caso generale, in cui $f$ e $F$ sieno in corrispondenza biunivoca, conviene pur rilevare che la trasformazione (1) ammette, in generale, delle eccezioni\Note{2}{s009R-2}{Si tengano presenti le considerazioni analoghe relative alla trasformazione delle curve: Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro V, vol.~III.}. Invero le formule della trasformazione diventano indeterminate in tutti quei punti $(xyz)$ per cui si annullino insieme le $\varphi$ (cioè per i punti base del sistema trasformante individuato dalle superficie $\varphi_0=0,\ \varphi_1=0,\ \varphi_2=0,\ \varphi_3=0$). Una eccezione di questo genere può aver luogo anzitutto \Pg{4}in un punto semplice di $f$; allora questo si trasforma in generale in una retta o in una curva di $F$, curva trasformata di un punto semplice, che si chiamerà \textit{curva eccezionale} della superficie $F$.

Invece può darsi che un punto base del sistema trasformante delle $\varphi$ cada in un punto singolare di $f$. E se si ha una curva multipla di $f$ su cui si annullino, contemporaneamente, le $\varphi$, questa si trasformerà generalmente in una curva semplice, ad ogni punto $r$-plo della curva corrispondendo $r$ punti distinti, in relazione alle $r$ falde di $f$ che passano per esso. Se invece un punto base delle $\varphi$ cade in un punto multiplo isolato $O$ della $f$, questo si trasforma generalmente in una curva i cui punti rispondono ai punti infinitamente vicini ad $O$.

Queste affermazioni cadono in difetto quando intervengono punti e curve multipli infinitamente vicini ai punti singolari considerati. In questi casi l’effetto generale della trasformazione è di trasformare in punti multipli propri i punti multipli infinitamente vicini del primo ordine, e in generale di semplificare la singolarità, riducendo da $r$ ad $r-1$ l’intorno dei punti considerati, almeno quando si supponga che le superficie $\varphi$, passanti per un punto $O$, non abbiano alcuna tangente fissa in comune.

Tuttavia la trasformazione che riesce a semplificare le singolarità di una superficie introduce in generale delle nuove singolarità, perchè vi saranno in generale $\infty^1$ coppie di punti della $f$ dove le $X,Y,Z$ riprenderanno lo stesso valore, sicchè ad essi risponderanno punti di una curva doppia di $F$.

Ciò risulta, in sostanza, da un facile computo di costanti. Se le $X,Y,Z$, debbono riprendere lo stesso valore nei punti $(x,y,z)$ e $(x',y',z')$, dovranno sussistere le 5 equazioni in 6 incognite:
\[ \begin{aligned} &\varphi_1(xyz)\varphi_0(x'y'z')-\varphi_1(x'y'z')\varphi_0(xyz)=0\\ &\varphi_2(xyz)\varphi_0(x'y'z')-\varphi_2(x'y'z')\varphi_0(xyz)=0\\ &\varphi_3(xyz)\varphi_0(x'y'z')-\varphi_3(x'y'z')\varphi_0(xyz)=0\\ &f(xyz)=0\\ &f(x'y'z')=0, \end{aligned} \] le quali ammetteranno in generale $\infty^1$ soluzioni $(xyzx'y'z')$, fuori delle $\infty^2$ soluzioni triviali\NoteText{1}{s010L-1}{Le prime tre equazioni definiscono tre ipersuperficie dello spazio $S_6$, che hanno a comune lo $S_3$ $(x=x',y=y',z=z')$ e, fuori di questo, una certa varietà a tre dimensioni $V$; la $V$ viene intersecata dalle varietà cilindriche $f(xyz)=0$ e $f(x'y'z')=0$ secondo una curva.}
\[ x=x'\qquad y=y'\qquad z=z'\NoteMark{1}{s010L-1}. \]

In casi particolari si potranno avere $\infty^1$ gruppi di più che due punti di $f$ cui rispondono i punti d’una curva multipla di $F$. Ma \Pg{5}potranno anche aversi curve di $f$ su cui le $XYZ$ restino costanti, cui rispondono punti multipli isolati di $F$. E col complicarsi delle singolarità di $f$, e con l’intervento di altre circostanze particolari, non si può escludere la genesi di singolarità più elevate per la $F$.

\Sec{sec.intro.3}{3}{Superficie negli iperspazi: scioglimento delle singolarità.}{Superficie negli iperspazi: scioglimento delle singolarità}

La trasformazione dello spazio ordinario che sopra abbiamo considerato si può estendere definendo una trasformazione che porti la superficie $f$ in uno spazio $S_r$ a più dimensioni: \[ X_1=\frac{\varphi_1(xyz)}{\varphi_0(xyz)}\qquad X_2=\frac{\varphi_2(xyz)}{\varphi_0(xyz)}\ldots\qquad X_r=\frac{\varphi_r(xyz)}{\varphi_0(xyz)}; \] la superficie $f(xyz)=0$ si trasformerà in una superficie $F$ dello spazio $S_r$ quale è definita dalle formule scritte, e che d’altra parte può anche definirsi in vari modi come intersezione parziale di varietà dell’iperspazio\Note{1}{s010R-1}{Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro I, \S\ 23.}. \NP{} Anche per questa trasformazione si ripetono in gran parte le cose dette per una trasformazione dello spazio $S_3$; che in generale la trasformazione riesce biunivoca per i punti delle due superficie (e non per gli spazi che le contengono), e che una curva multipla ordinaria di $f$, che sia base per il sistema trasformante delle superficie $\varphi$, si scioglie in generale diventando luogo degli $r$ punti semplici che rispondono ai punti $r$-pli di $f$ che la costituiscono; e similmente si dica dei punti multipli isolati che si mutano in curve, ecc.

Ma qui, almeno per $r\geq5$, non si producono in generale nuovi punti singolari per la $F$, chè appunto per $r\geq5$ non esistono in generale coppie di punti di $f$ ove le $X_1,X_2,\ldots,X_r$ riprendano lo stesso valore, mentre per $r=4$ si ha in generale un numero finito di tali coppie che dà luogo ad altrettanti punti doppi per la $F$.

S’intuisce per tal modo che si riuscirà sempre a sciogliere le singolarità di una superficie $f$ e a trasformarla in un’altra dello spazio $S_r$ affatto priva di singolarità, cioè dotata soltanto di punti semplici. Ma questa riduzione che riesce facile per le superficie dotate soltanto di curve e di punti multipli ordinari (curve multiple a falde distinte, e punti multipli isolati a cono osculatore affatto generale) esige un esame più minuto quando la $f$ possegga singolarità infinitamente vicine, comunque complicate. L’analisi che occorre a tal uopo si può decomporre tuttavia in due parti: un’analisi nel senso della geometria differenziale, dove si tratta di sciogliere le singolarità definite nell’intorno di un punto $O$ di una curva dello spazio ordinario ed in cui è lecito giovarsi di trasformazioni birazionali o cremoniane \Pg{6}dell’intero spazio $S_3$; e successivamente un esame critico delle nuove singolarità che possono venir prodotte dalla trasformazione stessa. Ma quest’ultimo passo, che importa difficoltà minuziose quando si tratti della riduzione delle singolarità con trasformazioni birazionali dello $S_3$\Note{1}{s011L-1}{Problema risoluto da \textsc{O.~Chisini}, in Memorie Acc. Bologna, 1921.}, si può evitare mercè una semplice osservazione di \textsc{B.~Levi}: infatti, se la superficie $f(xyz) = 0$ viene trasformata in un’altra $F(XYZ) = 0$, la superficie dello spazio a 6 dimensioni luogo dei punti $(x, y, z, X, Y, Z)$ possiederà soltanto delle singolarità che rispondono alle singolarità comuni alle $f$ e $F$.

Non è nostro proposito fermarci qui a spiegare la riduzione delle singolarità delle superficie quale si è ottenuta rigorosamente anzitutto da \textsc{B.~Levi}, e ci limiteremo ad enunciare il risultato fondamentale cui si perviene, rimandando per la dimostrazione alle principali memorie che la contengono e la svolgono in differenti maniere\Note{2}{s011L-2}{\textsc{B.~Levi}, \textit{Risoluzione delle singolarità puntuali delle superficie algebriche.} Atti Acc. Torino, 1897 (cfr.~Ann. di Mat. 1897). \NP{} \textsc{O.~Chisini}, \textit{La risoluzione delle singolarità delle superficie mediante trasformazioni birazionali dello spazio.} Memorie Acc. Bologna, 1921. \NP{} \textsc{G.~Albanese}, \textit{Trasformazione birazionale di una superficie algebrica qualunque in un’altra priva di punti multipli.} Circ. Mat. Palermo, 1924. \NP{} \textsc{R. J. Walker}, \textit{\Lang{english}{Reduction of singularities of an algebraic surface.}} Annals of Math., 1935. \NP{} \textsc{O.~Zariski}, \textit{\Lang{english}{The reduction of the singularities of an algebraic surface.}} Ann. of Math., 1939. Cfr.~Annals of Math., 1941.}.

\textit{Una superficie $f$ dotata di singolarità qualsiansi si può sempre trasformare birazionalmente in un’altra priva di singolarità, appartenente ad uno spazio a cinque dimensioni.}

\Sec{sec.intro.4}{4}{Superficie dotate di singolarità normali.}{Superficie dotate di singolarità normali}

Data una superficie con singolarità qualsiansi si cominci anzitutto a trasformarla in una $F$ dello spazio $S_5$ affatto priva di punti multipli. La $F$, proiettata successivamente da due punti sullo spazio ordinario, ci darà in questo un’immagine $\Phi$ della superficie data. Si tratta di esaminare quali saranno le singolarità di $\Phi$ quando la proiezione di $F$ sia fatta da due punti generici. Vogliamo dimostrare che la $\Phi$ possiederà soltanto una curva doppia nodale (piani tangenti generalmente distinti), dotata di punti tripli che sono pure tripli per la superficie.

È chiaro anzitutto che questo è il tipo delle \textit{singolarità normali}, che avrà in generale una superficie dello spazio ordinario, ottenuta come proiezione di una superficie dello spazio a più dimensioni, priva di punti singolari; ciò risulta da un semplice computo di \Pg{7}costanti. Si osservi infatti che le corde di una superficie dello spazio $S_r$ sono sempre $\infty^4$ e quindi per $r = 5$ vi è un numero finito di corde passanti per un punto, mentre per $r = 4$ ve ne sono $\infty^1$. Quindi, proiettando la $F$ da un punto generico dello $S_5$, la superficie proiezione $F'$ acquisterà, in corrispondenza delle corde della $F$ passanti per il centro, un numero finito di punti doppi; proiettando poi la $F'$ da un punto generico dello $S_4$, la superficie proiezione acquisterà una curva doppia (apparente) sulla quale andranno a cadere i punti doppi della $F'$. In altre parole, per due punti dello $S_5$, o per la retta che li congiunge, passerà una serie $\infty^1$ di piani che incontrano la $F$ in due punti e un numero finito di piani che la incontrano in tre punti, sicchè la proiezione di $F$, fatta da quei centri, possiederà appunto una curva doppia nodale dotata di punti tripli, tripli insieme per la curva doppia e per la superficie.

Tuttavia si può dubitare che, per una particolare superficie dello $S_5$, sia pure priva di punti multipli, la proiezione fatta da due punti generici dello $S_5$ venga ad acquistare singolarità più elevate, cioè: una curva multipla anzichè doppia, ovvero dei punti multipli più che tripli per la curva doppia. Per escludere il primo dubbio basta notare che le $\infty^4$ corde di una superficie di uno spazio qualunque a più di tre dimensioni non possono essere trisecanti, poichè altrimenti anche le corde di una curva gobba sezione iperpiana della superficie sarebbero trisecanti, il che è impossibile\Note{1}{s011R-1}{Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro III, cap.~IV, \S~43, vol.~II, pag.~289.}. Da ciò segue che per un punto generico dello $S_5$ non possono passare trisecanti della $F$, e che quando la $F$ sia proiettata da un punto generico in una $F'$ dello $S_4$, per un punto generico di questo non può passare che un numero finito di trisecanti.

Resta da dimostrare che scegliendo in modo generico i centri di proiezione nello $S_5$, non può accadere che i piani trisecanti per i detti centri incontrino la superficie $F$ in più che tre punti e quindi la curva doppia della proiezione $\Phi$ possegga, in luogo di punti tripli, punti di molteplicità più elevata\Note{2}{s011R-2}{Cfr.~\textsc{F.~Enriques}, \textit{Sulle singolarità che nascono per proiezione di una superficie o varietà algebrica}, in Scritti matematici offerti a \textsc{Luigi Berzolari}, Pavia, 1936, pag.~351.}. Perciò basta escludere che tutti i piani cui s’imponga d’incontrare la superficie in tre punti vengano a incontrarla di conseguenza in quattro o più punti. Infatti, se ogni piano trisecante la $F$ risulti quadrisecante, lo stesso accadrà per ogni curva gobba sezione iperpiana di $F$ (la quale non può appartenere ad un $S_3$) e quindi anche la proiezione di questa fatta da un suo punto sullo $S_3$ dovrà dare una curva di cui ogni corda risulta trisecante, ciò che abbiamo già ricordato esser impossibile.

\leavevmode \Pg{8}In tal guisa viene rigorosamente dimostrato un teorema fondamentale già riconosciuto dal \textsc{Noether} (1888):

\textit{Una superficie con singolarità qualsiansi può sempre trasformarsi in un’altra dello spazio ordinario dotata soltanto di singolarità normali, cioè di una curva doppia nodale che possiede in generale un numero finito di punti tripli, i quali sono pure tripli per la superficie.} \NP{} La detta curva doppia potrà possedere anche un numero finito di punti doppi (\textit{incroci}) provenienti dalle corde della superficie di $S_4$ proiettata sullo $S_3$ che siano doppie per il cono delle corde proiettanti.

Giova anche ricordare che sulla detta \textit{curva nodale} vi sarà in generale un numero finito di \textit{punti cuspidali} (pinch-points) nei quali le due falde lineari della superficie si fondono in una falda del secondo ordine, e che riescono punti base semplici per le curve intersezioni variabili delle superficie polari.

Nel seguito, dovendo svolgere una teoria delle superficie in cui si ricercano le proprietà invarianti per trasformazioni birazionali, potremo sempre riferirci ad una superficie modello priva di singolarità dello spazio a 5 dimensioni, ovvero ad una superficie dello spazio ordinario dotata delle singolarità normali, di cui nel precedente enunciato. In quest’ultimo caso un punto biplanare della curva doppia dovrà ritenersi come la sovrapposizione di due punti semplici, i cui intorni corrispondono alle due falde, così come nella teoria invariantiva delle curve un nodo viene considerato come la sovrapposizione di due punti appartenenti ai due rami.

\Sec{sec.intro.5}{5}{Nota.}{Nota}

Ciò che si è detto in ordine alla trasformazione di una superficie in un’altra dello spazio ordinario, dotata di singolarità normali, può precisarsi nel senso che: è lecito supporre che la \textit{trasformata di una qualsiasi superficie sia dotata di curva doppia irriducibile}, la quale possegga, come si è detto, un certo numero di punti tripli, tripli egualmente per la superficie e per la sua curva nodale.

Esporremo la dimostrazione di questa proprietà\Note{1}{s012L-1}{Cfr.~\textsc{A.~Franchetta}, \textit{Sulla curva doppia della proiezione di una superficie generale dello $S_4$ da un punto generico su uno $S_3$.} Rendic. R. Acc. d’Italia, 1941, v. anche i Rend. dell’Acc. dei Lincei, s. VIII, vol.~II, fasc. 3, 1947.} ammettendo noti i principii della teoria dei sistemi lineari, che vengono esposti nei primi paragrafi di queste lezioni.

A tal uopo conviene partire da una superficie priva di singolarità nello spazio $S_5$, o meglio da una $F$ che sia proiezione generica di questa nello $S_4$, e perciò dotata soltanto di punti doppi impropri \Pg{9}\textit{ordinarii}, ciascuno dei quali può ritenersi come una singolarità apparente, rappresentando una coppia di punti sovrapposti \textit{distinti}. Conviene esaminare le singolarità di una superficie $\Phi$ dello spazio ordinario, proiezione della $F$ da un punto generico $O$ dello $S_4$: in quali casi possa accadere che la curva doppia di $\Phi$ riesca sempre riducibile al variare del centro di proiezione $O$.

Questo esame conduce a stabilire che: se una superficie $F$, dotata di punti doppi impropri ordinarii nello $S_4$, viene proiettata da un punto generico in una $\Phi$ dello $S_3$, la cui curva doppia sia riducibile, la $F$ è una proiezione della superficie di Veronese (superficie del quarto ordine di $S_5$ rappresentata sul piano del sistema $\infty^5$ delle coniche).

Per giungere a questo risultato conviene premettere il seguente:

\textit{Lemma}: non esistono superficie dello $S_4$ possedenti $\infty^3$ coppie di piani tangenti, incidenti secondo una retta, in modo che le rette che congiungono i loro punti di contatto riempiano tutto lo spazio.

Sia $P$ un punto generico di $F$ e $\pi$ il piano ivi tangente. Per ipotesi esistono $\infty^1$ piani tangenti ad $F$ ed incidenti $\pi$ in rette; i loro punti di contatto formano una curva, eventualmente riducibile, di cui consideriamo una componente $C$. Sia $Q$ un punto di essa, e $Q'$ il punto infinitamente vicino a $Q$ su $C$. I piani tangenti ad $F$ in $Q$ e $Q'$ segano $\pi$ in rette; quindi ciascuno di essi giace in un $S_3$ con $\pi$. Ma il piano tangente in $Q'$ contiene $Q$, quindi i detti piani determinano con $\pi$ un unico $S_3$, il quale è tangente ad $F$ in tutti i punti di $C$. Al variare di $P$, la curva $C$ descrive un sistema (almeno) $\infty^1$; e se, come si è supposto, la superficie $F$ non appartiene ad un $S_3$, ognuna di queste curve $C$, dovendo stare nello $S_3$ da essa determinato, e nello $S_3$ determinato dalla curva infinitamente vicina, è contenuta in un piano (potendosi ridurre, in particolare, ad una retta); i piani di due curve $C$ infinitamente vicine stanno in un $S_3$. Si conclude che una superficie per cui valga l’ipotesi ammessa, è rigata, o contiene $\infty^1$ curve piane i cui piani formano una sviluppabile. Nel primo caso le rette che congiungono i punti di contatto di due piani incidenti in rette sono le generatrici della rigata; nel secondo sono le rette dei piani della sviluppabile; in nessuno dei casi esse riempiono lo $S_4$. \NP{} Ciò posto si abbia in $S_4$ una superficie $F$, dotata soltanto di un numero finito di punti doppi impropri ordinari, la cui proiezione $\Phi$ fatta da un punto generico $O$ possegga una curva doppia riducibile; diciamo anzitutto che questa curva deve essere connessa, cioè formata di due o più parti aventi qualche punto comune. Invero le curve doppie apparenti
\[ C = \Sigma K \] che rispondono agli insiemi di codeste parti $K$, formano un sistema \Pg{10}razionale (o almeno unirazionale) i cui elementi corrispondono ai punti $O$ dello spazio $S_4$, e perciò le $C$ appartengono ad un sistema lineare di curve su $F$\Note{1}{s013L-1}{Teorema stabilito per le serie razionali di gruppi di punti sopra una curva ed esteso alle varietà da \textsc{Enriques}. Cfr.~\textsc{Enriques-Chisini}, op. cit., Libro V, cap.~I, \S~9, vol.~III, pag.~78 (cfr. pag.~485).}. Se tale sistema è irriducibile, le $C$ riducibili che ne fan parte debbono essere connesse\Note{2}{s013L-2}{Principio di degenerazione. Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro V, cap.~III, \S~36, vol.~III, pag.~405.}; se invece tutte le $C$ del detto sistema lineare sono riducibili esse vengono composte con le curve $K$ di un fascio, non aventi fra loro intersezioni variabili.

Ma questo caso non può presentarsi perchè due curve $K$ contenenti due coppie di punti di $F$ come $AA_1$ e $AA_2$ hanno certo (in $A$) un punto comune; e si avverta che esse non possono coincidere in una medesima curva poichè al variare di $A_2$ questa verrebbe a contenere tutti i punti della superficie.

Pertanto si è condotti ad esaminare se e come la superficie $\Phi$, proiezione di $F$ da un punto generico $O$, possa avere una curva doppia composta di due o più parti fra loro connesse.

Un punto di connessione di tali parti potrà essere:

$1^\circ)$ un semplice incrocio, cioè un punto doppio comune a due rami semplici, che pertanto risulterà un tacnodo per la superficie, ovvero

$2^\circ)$ un punto triplo, per cui passino tre rami della curva doppia, due dei quali possono a priori anche appartenere ad una medesima componente irriducibile.

$1^\circ)$ Un punto $\bar{P}$ comune a due rami semplici della curva doppia $\bar{C}$ di $\Phi$ sarà in generale proiezione di due punti $P$ e $P'$ allineati col centro $O$ di $S_4$, e si vede tosto che i piani tangenti ad $F$ in $P$ e $P'$ appartengono allo stesso iperpiano che ha per traccia il piano tangente a $\Phi$ in $\bar{P}$, e che quindi sono incidenti secondo una retta. Ma siccome il punto doppio $\bar{P}$ di $\bar{C}$ viene supposto esistere per ogni posizione del centro $O$, la superficie $F$ dovrebbe possedere $\infty^3$ coppie di piani tangenti incidenti e le rette che congiungono i punti di contatto di queste coppie di piani dovrebbero riempire tutto lo spazio; ciò è assurdo per il lemma premesso.

Un esame speciale esige il caso in cui i punti $P$ e $P'$ siano infinitamente vicini, cadendo dunque nei punti che una tangente per $O$ ha comuni con la superficie $F$. In questo caso il punto $\bar{P}$, incrocio dei due rami della curva doppia di $\Phi$, sarà sempre un tacnodo per $\Phi$, per modo che ogni piano per $\bar{P}$ segherà $\Phi$ in una curva avente ancora un punto doppio infinitamente vicino a $\bar{P}$. Segue di qui che \Pg{11}l’iperpiano proiettante da $O$ il piano tacnodale di $\Phi$ deve segare $F$ secondo una curva che ha quattro intersezioni con ogni piano per la tangente $P\,P'$ e quindi possiede $P$ e $P'$ come punti doppi; salvo ad esaminare i casi particolari in cui la molteplicità effettiva di $P$ diventi superiore alla molteplicità virtuale 2, abbassandosi invece la molteplicità di $P'$. L’ipotesi a cui si riferisce il nostro discorso importa che, movendosi $O$ nello spazio $S_4$, si abbia sempre per esso una tangente, diciamo $p$, incontrante $F$ in due punti infinitamente vicini, che sarebbero doppi per la sezione con l’iperpiano tangente in $P$; quindi, ognuno degli $\infty^3$ iperpiani tangenti ad $F$ dovrebbe toccare la superficie in due punti $P$ e $P'$ infinitamente vicini. Ma è facile vedere che questa proprietà non può competere ad una superficie $F$ di $S_4$; infatti una proiezione generica di questa sullo $S_3$ sarebbe tale che ogni suo piano tangente sarebbe tangente ad essa anche in un punto infinitamente vicino, e perciò risulterebbe essere una sviluppabile; allora anche la superficie di $S_4$ di cui essa è proiezione dovrebbe essere sviluppabile, e tuttavia una sviluppabile di $S_4$ possiede soltanto $\infty^1\Sic{2}$ e non $\infty^3$ iperpiani che la toccano in due punti infinitamente vicini.

La conclusione di questo discorso è di dimostrare impossibile l’ipotesi che abbiamo fatto, cioè che la proiezione della nostra superficie $F$ da un punto generico $O$ di $S_4$ sia una $\Phi$ la cui curva doppia si componga di due componenti che si incrociano in un punto $\bar{P}$, immagine di due punti infinitamente vicini $P$ e $P'$ di $F$. Senonchè occorre esaminare il caso particolare a cui si è innanzi accennato: che in luogo di un iperpiano tangente in $P$ la cui intersezione con $F$ abbia due punti doppi $P$ e $P'$, s’incontri un iperpiano tangente la cui sezione abbia in $P$ un punto triplo e in $P'$ un punto semplice, ovvero soltanto in $P$ un punto quadruplo. Dei due casi che qui si presentano il primo non dà luogo ad eccezione nel ragionamento precedente, perchè dovranno aversi ancora $\infty^3$ iperpiani tangenti ad $F$ che la tocchino pure (virtualmente) in un punto infinitamente vicino. Invece occorre fermarsi un momento sulla seconda ipotesi, in cui si avrebbero a priori non più $\infty^3$, ma $\infty^2$ iperpiani secanti la $F$ secondo curve dotate di un punto quadruplo. Di fatto questa ipotesi non può presentarsi perchè una superficie dello $S_4$ tale che per ogni punto di esso si abbia un iperpiano tangente che la seghi secondo una curva dotata di punto quadruplo, una tale superficie ---~diciamo~--- non può appartenere allo $S_4$, ma giace interamente in uno spazio $S_3$. Giacchè le curve sezioni iperpiane di essa sono tali che il piano osculatore in un punto qualsiasi ha con la curva stessa un contatto quadripunto, e perciò sono curve piane. \NP{} $2^\circ)$ Un punto $\bar{P}$ che sia triplo per la curva doppia $C\Sic{3}$ di $\Phi$ e punto di connessione di componenti irriducibili di questa, può essere: \NP{}\leavevmode \Pg{12}$a)$ punto semplice comune a tre componenti irriducibili di $\bar{C}$; ovvero

$b)$ punto semplice per una componente irriducibile di $\bar{C}$, e doppio per un’altra.

$a)$ Nell’ipotesi $a)$ il punto $\bar{P}$ sarà proiezione di tre punti di $F$, diciamo $P_1$, $P_2$, $P_3$; e le componenti $\bar{K}_1$, $\bar{K}_2$, $\bar{K}_3$ della $C\Sic{4}$ per cui $\bar{P}$ è punto triplo saranno proiezioni di tre curve, rispettivamente $K_1$, $K_2$, $K_3$, per cui si può ritenere che la prima passi per i punti $P_2$ e $P_3$; la seconda per $P_1$ e $P_3$ e la terza per $P_1$ e $P_2$. \NP{} Ricordiamo che la superficie $\Phi$ proiezione di $F$ deve avere una singolarità simile a $\bar{P}$, comunque il centro di proiezione $O$ vari nello $S_4$, e in particolare se esso si faccia muovere sulla retta $P_1P_2P_3$. Ora, in corrispondenza a tale variazione di $O$, potrà accadere che le curve doppie apparenti $K_1K_2K_3$ su $F$ restino fisse, oppure variino con $O$. Se una di esse, per es. $K_1$, resta fissa, si deduce che essa è una conica: infatti, per essere sempre la curva $\bar{K}_1\Sic{5}$ proiettata nella medesima curva, bisogna che ogni retta congiungente un punto di $\bar{K}_1$ con un punto della retta $P_2P_3$ incontri in un altro punto $K_1$, e quindi la $K_1$ risulta appartenente ad un piano per la retta $P_2P_3$; una curva piana che si proietti come questa in una curva doppia (e non di molteplicità superiore) dev’essere una conica, e perciò la superficie $F$, possedendo $\infty^2$ coniche, dovrà essere proiezione di una superficie di Veronese. \NP{} Conviene ora esaminare l’ipotesi che la curva $K_1$ varii al variare di $O$ sulla retta $P_2P_3$. In tal caso, per una conveniente posizione di $O$, la $K_1$ verrà a passare anche per il punto $P_1$ di codesta retta, e si avrà corrispondentemente una superficie $\Phi$ dotata di un punto triplo particolare $\bar{P}$, nel quale due falde, per es. quelle corrispondenti agli intorni di $P_1$ e $P_2$, riescono fra loro tangenti. Ma ciò importa che i piani tangenti ad $F$ in $P_1$ e $P_2$ s’incontrino secondo una retta. Nelle nostre ipotesi dunque la $F$ verrà ad avere $\infty^3$ coppie di piani tangenti incidenti fra loro, in modo che le rette che congiungono i punti di contatto di queste coppie di piani riempiono lo spazio $S_4$; e ciò è escluso dal lemma.

$b)$ Esaminiamo ora l’ipotesi in cui il punto triplo $\bar{P}$ di $\Phi$ sia semplice per una componente $\bar{K}_1$ e doppio per una componente $\bar{K}_2$ della curva doppia. Le $\bar{K}_1$ e $\bar{K}_2$ saranno proiezioni di due curve doppie apparenti $K_1$ e $K_2$ di $F$, di cui la prima potrà supporsi passare semplicemente per $P_2$ e $P_3$, mentre la seconda passerà semplicemente per $P_2$ e $P_3$ e doppiamente per $P_1$. Ora, facendo variare il centro di proiezione $O$ sulla retta $P_1P_2P_3$, potrà accadere che la curva $K_1$ resti fissa ovvero che varii con $O$. Se resta fissa si conclude come prima che è una curva piana, e quindi una conica, donde segue che la $\Phi$ è proiezione d’una superficie di Veronese. Se invece la $K_1$ varia con \Pg{13}$O$, per una qualche posizione di questo, essa viene a passare anche per $P_1$: la singolarità che la $\Phi$ presenta in $\bar{P}$ risulta ora un punto triplo in cui almeno due falde si toccano, e perciò i piani tangenti ad $F$ in due punti come $P_1$ e $P_2$ risulteranno incontrarsi secondo una retta: la $F$ possiede $\infty^3$ coppie di piani tangenti incidenti e si ricade nel caso già escluso.

Da tutto ciò che precede risulta che \textit{la proiezione nello spazio $S_3$ di una superficie dello $S_5$ priva di singolarità possiede in generale una curva doppia irriducibile; fa eccezione soltanto il caso di una superficie di Veronese che di fatto si proietta nella superficie di Steiner, dotata di tre rette doppie passanti per un punto triplo.}

\Opens{15}\Chapter{5}{I}{SISTEMI LINEARI DI CURVE}{Sistemi lineari di curve}

\Sec{sec.I.1}{1}{Fasci lineari.}{Fasci lineari}

Sia $F$ una superficie che, per semplicità di discorso, supporremo appartenere allo spazio ordinario ed essere dotata delle singolarità normali definite nella precedente introduzione.

Consideriamo una funzione razionale $t$ del punto variabile su $F$ che non si riduca ad una costante:
\[ t = \frac{\varphi(xyz)}{\psi(xyz)}. \tag*{(1)} \]

Per ogni valore determinato $t = t_0$ esisteranno punti di $F$ in cui la $t$ assume questo valore: il loro luogo $C$ si dirà una \textit{curva di livello} della funzione razionale $t$ sopra $F$. Al variare di $t$ si avrà su $F$ una semplice infinità di curve di livello che si dice costituire un \textit{fascio lineare}. Tra le $C$ del fascio figura la \textit{curva degli zeri}, cioè la curva $\varphi = 0$ che risponde a $t = 0$, e la \textit{curva dei poli}, cioè la $\psi = 0$ per cui $t = \infty$.

Nel caso che queste due curve abbiano una parte in comune $K$, la $K$ su cui $t$ assume forma indeterminata, può ritenersi come componente fissa delle $C$, ovvero togliersi da tutte le $C$.

Le definizioni date innanzi sono perfettamente analoghe a quelle che si riferiscono alle curve ed alle serie $g_n^1$ su di esse, e danno luogo ad osservazioni simili. Il fascio delle $C$ definito dalla (1) è dato ugualmente dalla funzione razionale
\[ \tau = \frac{\alpha t + \beta}{\gamma t + \delta}; \] la sostituzione razionale ha il solo effetto di cambiare il valore di $t$ che corrisponde ad ogni singola curva $C$; pertanto tutte le $C$ figurano ugualmente nel fascio e così la curva degli zeri come quella dei poli non hanno per esso alcun significato particolare. Dato il \Pg{16}fascio, una funzione razionale che vi corrisponde resta determinata dalla scelta arbitraria delle curve $\tau=0$ e $\tau=\infty$, ed insieme della curva unità $\tau=1$, questa scelta determinando la sostituzione precedente. Se per due funzioni $t$ e $\tau$ coincidono la curva degli zeri e dei poli, esse differiscono per una costante moltiplicativa.

Notiamo inoltre che la funzione razionale (1) è definita soltanto rispetto \textit{al modulo $F$}. Così due diverse funzioni $\frac{\varphi}{\psi}$ e $\frac{\varphi_1}{\psi_1}$ dovranno ritenersi identiche sopra $F$ quando sia per tutti i punti di $F$:
\[ \frac{\varphi}{\psi}=\frac{\varphi_1}{\psi_1}; \] cioè
\[ \varphi\psi_1-\psi\varphi_1\equiv 0 \qquad (\mathrm{mod.}\ F) \tag*{(2)} \] ossia
\[ \varphi\psi_1-\psi\varphi_1=AF, \] dove $A$ rappresenta un polinomio.

Le curve $C$ di un fascio lineare hanno tutte lo stesso ordine; se per una di esse l’ordine si riduce apparentemente, vuol dire che la curva si è spezzata e contiene una parte all’infinito. Per eliminare la riduzione apparente, quando non si voglia ricorrere ad una trasformazione proiettiva della superficie, basta far uso di coordinate omogenee $x_1, x_2, x_3, x_4$. Così ad esempio nella (1), se il polinomio $\varphi$ era di grado inferiore a $\psi$, passando a coordinate omogenee, $\varphi$ viene moltiplicato per una conveniente potenza di $x_4$ e diventa quindi manifesto che la curva degli zeri viene a contenere anche la sezione di $F$ col piano all’$\infty$ ($x_4=0$) contato un certo numero di volte.

La definizione di fascio lineare di curve $C$ ha un semplice significato proiettivo: invero l’equazione
\[ \varphi(xyz)-t\psi(xyz)=0 \tag*{(3)} \] rappresenta un fascio di superficie le quali segano la $F$ lungo le curve $C$; e la (2) dice che \textit{lo stesso fascio di curve può essere segato sulla $F$ da diversi fasci di superficie.}

Il fascio delle superficie (3) avrà una curva base $\Gamma$ la quale in generale non apparterrà ad $F$ ed incontrerà $F$ in un numero finito di punti. Questi \textit{punti base del fascio lineare} di curve $C$ sono punti di indeterminazione essenziale per la funzione razionale (1).

Infatti la funzione, che in un punto base assume la forma $\frac{0}{0}$, possiede ivi una singolarità non eliminabile: se invero si cerchi di definire ivi codesto valore con considerazioni di limite, il valore così definito per continuità sarà diverso quando ci si avvicini al punto base sopra curve $C$ diverse.

\leavevmode \Pg{17}Un punto base per le curve $C$ di un fascio lineare potrà avere per le $C$ una certa molteplicità $i>1$ e in tal caso si dirà un \textit{punto base $i$-plo del fascio.}

Infine potrà accadere che la curva base $\Gamma$ del fascio (3) ovvero una parte $K$ di essa, se è riducibile, giaccia sopra $F$; allora (come già si è detto) $K$ si potrà considerare come componente fissa delle curve $C$ del fascio (\textit{riducibile}), ma si può anche prescindere da $K$ e ritenere il fascio delle $C$ come costituito dalle sole intersezioni variabili della $F$ colle superficie (3).

\Sec{sec.I.2}{2}{Fasci irrazionali.}{Fasci irrazionali}

Un fascio lineare di curve $C$ sopra $F$ viene caratterizzato geometricamente dalle proprietà seguenti:

1) è una serie (algebrica) $\infty^1$ d’\textit{indice} 1, cioè tale che per ogni punto generico di $F$ passi una $C$;

2) tale serie è \textit{razionale}, cioè può porsi in corrispondenza biunivoca algebrica con una retta punteggiata o con la serie dei valori di un parametro $t$.

Infatti la $t$ così definita riesce una funzione univoca e perciò razionale dei punti di $F$ e le curve $C$ sono per essa curve di livello.

Se si chiama \textit{fascio} una serie di curve $C$ che sia d’indice 1, cioè goda della proprietà 1) si può dire dunque che \textit{ogni fascio razionale è lineare.}

Ma possono aversi sopra una superficie anche dei \textit{fasci irrazionali}, le cui curve costituiscono gli elementi di un ente algebrico non razionale, avente un certo genere $p>0$. Così per esempio le generatrici di una rigata (le cui sezioni piane sono) di genere $p$, formano appunto un fascio irrazionale di rette.

Si può costruire un esempio di superficie che abbia un fascio irrazionale di curve di genere $p$, intersecando con una varietà qualsiasi dello $S_4$ un cono di seconda specie costituito dai piani dello $S_4$ stesso che proiettano da una retta i punti di una curva di genere $p$.

Conviene rilevare che un \textit{fascio di curve, appartenente alla superficie $F$, è certo razionale se possiede un punto base in un punto semplice per la superficie.}

Infatti se il punto base $O$ è semplice per le curve $C$ di un fascio, la serie delle $C$ si trova in corrispondenza biunivoca col fascio delle tangenti in $O$. E se invece il punto è $i$-plo per le $C$ ($i>1$) allora le $C$ corrispondono in generale ai gruppi di un’involuzione d’ordine $i$ nel fascio delle tangenti anzidette, e questa involuzione è razionale (teorema di Lüroth)\Note{1}{s016R-1}{Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro II, cap.~I, \S\ 3, vol I, pag.~167.}.

\leavevmode \Pg{18}Tuttavia questo ragionamento può cadere in difetto se le curve $C$ abbiano in $O$ tangenti fisse, cioè posseggano come punti base, non soltanto $O$, ma anche altri punti ad esso infinitamente vicini. Per eliminare l’eccezione basta osservare che procedendo sopra un ramo di una $C$ fino ad un ordine $r$ convenientemente elevato si troverà un primo punto $O_r$, appartenente all’intorno $r$-mo di $O$, suscettibile di descrivere liberamente l’intorno del punto base $O_{r-1}$, che, come l’intorno di $O$, costituisce un ente razionale: se $O_{r-1}$ è un punto base semplice, le curve $C$ corrispondono biunivocamente ai punti $O_r$ del detto intorno; se $O_{r-1}$ è $i$-plo e gli succedono più punti liberi, $O_r$, le $C$ rispondono ai gruppi di un’involuzione descritta da questi gruppi di punti.

\Sec{sec.I.3}{3}{Sistemi lineari.}{Sistemi lineari}

La definizione del fascio lineare di curve sopra $F$ si può generalizzare considerando i \textit{sistemi lineari di dimensione $r>1$}.

Un sistema lineare $\infty^r$ di curve $C$ viene segato sopra $F$ da un sistema lineare di superficie (o di ipersuperficie)
\[ \lambda_0\varphi_0+\lambda_1\varphi_1+\ldots+\lambda_R\varphi_R=0; \tag*{(1)} \] la \textit{dimensione} $r$ riesce minore di $R$ quando nel sistema (1) vi sono $\infty^h$ superficie che contengono come parte la $F$, e allora $r=R-h-1$.

Per i sistemi lineari più volte infiniti $|C|$, come pel fascio, si definiscono le curve \textit{componenti fisse} delle $C$ e i \textit{punti base} di $|C|$; un punto base è un punto comune a tutte le $C$, dove si annullano contemporaneamente le $\varphi$. \NP{} Un sistema lineare $|C|$ si può definire in modo intrinseco indipendentemente dal carattere proiettivo della superficie, così come si è fatto per il fascio lineare. Perciò si considerino $r$ funzioni razionali del punto variabile di $F$ le quali abbiano tutte la stessa curva polare e che supporremo rappresentate da
\[ t_1=\frac{\varphi_1}{\varphi_0}\qquad t_2=\frac{\varphi_2}{\varphi_0}\qquad \ldots \qquad t_r=\frac{\varphi_r}{\varphi_0}, \] ammettendo per semplicità di discorso che esse siano linearmente indipendenti sopra $F$, sicchè \textit{non sia possibile} trovare $r+1$ costanti (non tutte nulle) $a_0, a_1, \ldots, a_r$, per cui si abbia identicamente
\[ a_0\varphi_0+a_1\varphi_1+\ldots+a_r\varphi_r\equiv 0 \qquad (\mathrm{mod.}\ F). \]

Allora la curva di livello della funzione
\[ t_0=\lambda_1t_1+\lambda_2t_2+\ldots+\lambda_rt_r \] descrive il sistema lineare $|C|$ di dimensione $r$.

In questo sembra assumere una posizione speciale la curva polare $\varphi_0$; ma si può scegliere come tale una curva qualunque del \Pg{19}sistema, giacchè ad uno stesso sistema $|C|$ rispondono infiniti sistemi lineari di funzioni che si deducono l’uno dall’altro con sostituzioni lineari.

La dimensione $r$ del sistema lineare $|C|$ riesce definita geometricamente dalla proprietà che segue: \textit{per $r$ punti generici della superficie passa una ed una sola curva del sistema.}

Un sistema lineare $C\Sic{6}$ si dirà \textit{irriducibile} se la curva generica $C$ di esso è irriducibile. Per un sistema lineare irriducibile $|C|$ si dirà \textit{genere effettivo} il genere della sua curva generica, e \textit{grado effettivo} il numero delle intersezioni variabili di due $C$ generiche. Per $r=1$ il grado è nullo, poichè ogni punto comune a due curve del fascio è un punto base che appartiene a tutte le $C$. \NP{} Fra la dimensione $r$ e il grado $n$ di un sistema lineare $|C|$ sussiste la diseguaglianza $r\leq n+1$; infatti la serie segata sopra una qualunque $C$ di $|C|$ dalle rimanenti curve del sistema, fuori dei punti base, è una $g_n^{r-1}$, per cui si ha $r-1\leq n$.

La serie lineare $g_n^{r-1}$, definita sopra una curva generica $C$, ha fondamentale importanza nello studio del sistema lineare e dicesi \textit{serie caratteristica} di $|C|$\Note{1}{s018R-1}{La serie caratteristica di un sistema lineare è stata introdotta da \textsc{C.~Segre} e \textsc{G.~Castelnuovo} intorno al 1890. La denominazione di \textit{serie caratteristica} è stata adoperata per la prima volta da \textsc{G.~Castelnuovo} nelle: «\,\textit{Ricerche generali sopra i sistemi lineari di curve piane}\,». Memorie dell’Acc. di Torino, s. II, t.~XLII, 1891, riprodotta a pag.~137 e segg. delle «\,Memorie scelte\,», Zanichelli, Bologna, 1937.}.

Il grado effettivo di un sistema lineare di curve, resta anche definito per un sistema di curve riducibili che sia privo di parti fisse. Ora si può dimostrare che il grado vale $n>0$ a meno che il sistema stesso non sia un fascio lineare, ovvero le sue curve siano composte con quelle di un fascio (razionale o no).

Infatti se $n=0$ tutte le curve $C$ del sistema che passano per un punto generico dovranno coincidere in una sola (dimensione $r=1$); oppure dovranno avere in comune una curva $K$, e l’insieme delle $K$ costituirà un fascio, razionale o no, con cui le $C$ vengono composte.

\Sec{sec.I.4}{4}{Proprietà caratteristica dei sistemi lineari.}{Proprietà caratteristica dei sistemi lineari}

Abbiamo rilevato che, essendo $|C|$ un sistema lineare di dimensione $r$ sopra la superficie $F$, per $r$ punti generici di $F$ passa una ed una sola curva $C$. Questa proprietà è caratteristica per $r>1$\Note{2}{s018R-2}{\textsc{F.~Enriques}, \textit{Una questione sulla linearità ecc.} Atti Acc. Lincei, 1893. Cfr.~\textsc{C.~Segre}, \textit{Introduzione alla geometria sopra un ente algebrico semplicemente infinito.} Ann. di Mat., s. II, t.~22 (1894).}, \Pg{20}mentre si è visto che per $r=1$ possono aversi anche fasci non lineari.

La dimostrazione del teorema si dà come segue.

Pongasi per semplicità di discorso che le curve del sistema $|C|$ siano irriducibili, e si consideri dapprima il caso $r=2$. Le $\infty^2$ curve si segano a due a due nei gruppi di un’involuzione $I_n$ di ordine $n$ uguale al grado di $|C|$. Si assumano questi gruppi come elementi (punti) di una nuova superficie $F'$; allora si avrà su $F'$ un sistema $\infty^2$ di curve $C'$ trasformato di $|C|$, che si segano a due a due in un punto. Le curve $C'$ che passano per un punto $A'$ formano un fascio dotato di un punto base, e perciò razionale (cfr.~\S\ precedente). Accanto a questo fascio se ne consideri un altro con un punto base $B'$. I due fasci di $C'$ coi centri $A'$ e $B'$ si possono riferire rispettivamente a due fasci di rette $A$ e $B$ nel piano, per mezzo di proiettività che facciano corrispondere ugualmente alla curva $C'$, congiungente $A'$ e $B'$, la retta $AB$. Da questo riferimento risulta una corrispondenza biunivoca fra i punti di $F'$ e i punti del piano, dove alle rette del piano corrispondono le curve $C'$ e ai fasci di rette i fasci di $C'$; ciò porta che le $C'$ sopra $F'$ e quindi anche le $C$ sopra $F$, formino un sistema lineare (\textit{rete}). Il teorema essendo così stabilito per le reti si estenderà al caso dei sistemi lineari $\infty^3$, e così in generale, passando dalla dimensione $r$ alla dimensione $r+1$. Se $|C|$ è un sistema $\infty^3$ di curve, tale che per tre punti generici passi una $C$, le $C$ passanti per un punto fisso $A$ formeranno una rete. Ora le reti definite da due punti base $A$ e $B$ potranno riferirsi proiettivamente a due stelle di piani $A'$ e $B'$ dello spazio ordinario, in modo che alle $C$ del fascio comune alle due reti rispondano ugualmente gli stessi piani comuni alle due stelle. Da ciò risulta una corrispondenza biunivoca (omografica) fra il sistema delle $C$ e i piani dello spazio $S_3$, dove ai piani di un fascio corrisponderanno le $C$ di un fascio, e ai piani di una stella le $C$ di una rete; ciò porta che il sistema $|C|$ è un sistema lineare, c. d. d.

\Sec{sec.I.5}{5}{Estensione dei teoremi di Bertini.}{Estensione dei teoremi di Bertini}

\textsc{E.~Bertini} ha dato per i sistemi lineari di curve piane due teoremi fondamentali\Note{1}{s020L-1}{Rendic. Istituto Lombardo, 1880.}: il primo dice che le curve di un sistema lineare non possono avere punti doppi o multipli variabili che non appartengano ad una componente fissa; il secondo ---~che è un corollario del primo~--- afferma che qualora le parti variabili di un sistema lineare siano riducibili esse si compongono con le curve di un fascio.

\leavevmode \Pg{21}Questi teoremi si estendono facilmente ai sistemi lineari di curve appartenenti ad una superficie qualunque\Note{1}{s020R-1}{Cfr.~\textsc{F.~Enriques}, \textit{Ricerche di Geometria ecc.} Memorie Acc. di Torino, 1893 e \textit{Introduzione alla geometria sopra una superficie algebrica.} Società Italiana delle Scienze (detta dei XL), 1896. Il teorema della riducibilità è già osservato in Noether, Math. Ann., VIII, 1874.}.

Quando si segua la dimostrazione indicata nelle lezioni di \textsc{Enriques-Chisini}\Note{2}{s020R-2}{Op. cit., Libro II, cap.~I, \S\ 5, vol.~I, pag.~180.}, l’estensione riesce immediata.

Se la curva generica $C$ del sistema lineare $|C|$ possiede un punto doppio o multiplo variabile $O$, la curva $C$ ha almeno due intersezioni riunite in $O$ con ogni curva infinitamente vicina, e quindi con le curve di tutti i fasci a cui essa appartiene: ciò significa che $O$ è punto base ovvero un punto appartenente ad una curva $K$ componente fissa delle $C$.

Enunciamo dunque che: \textit{le curve di un sistema lineare sopra una superficie non possono avere punti doppi, o multipli variabili} (fuori dei punti base) \textit{che non appartengano ad una componente fissa.}

Il secondo teorema di Bertini segue come corollario.

Le curve $C$ di $|C|$ (non aventi componenti fisse) siano riducibili, per esempio in due parti (variabili) $K$ e $K'$. Se $K$ e $K'$ non appartengono ad un medesimo fascio, con cui siano composte le curve $C$, vi saranno per un punto generico $O$, almeno una curva $K$ ed una curva $K'$, distinta dalla $K$; per conseguenza le $K$ e $K'$ dovranno incontrarsi almeno in un punto variabile, e le $C$ dovranno avere almeno un punto doppio suscettibile di variare liberamente sopra la superficie, il che è assurdo. Invero se i punti comuni alle $K$ e $K'$ che compongono una $C$ cadessero sempre in punti base del sistema $|C|$, tutte le $K$ e tutte le $K'$ passerebbero per quei punti fissi e non avrebbero intersezioni variabili. Non può accadere neppure che le curve complementari $K$ e $K'$ s’incontrino in punti di una curva fissa, perchè questa risulterebbe una componente fissa delle $C$, che si è supposto non esistere.

Enunciamo dunque: \textit{se la curva generica di un sistema lineare $|C|$ sopra $F$ è riducibile:}

1) \textit{$C$ contiene una parte fissa, tolta la quale rimane un sistema irriducibile,} oppure

2) \textit{le curve $C$ sono composte con $r>1$ curve variabili in un fascio, razionale o no} (e sopra questo, concepito come ente $\infty^1$, formano una $g_r$), o infine

3) \textit{le $C$ sono composte come nel caso 2) con le curve di un fascio, ed inoltre con curve fisse che a queste si aggiungono.}

Nei casi 2) e 3) rientrano tutti i sistemi lineari di dimensione $r>1$, e di grado $n=0$ (cfr.~\S\ 3).

\Opens{22}%
\Sec{sec.I.6}{6}{Superficie immagini di sistemi lineari.}{Superficie immagini di sistemi lineari}

Si consideri un sistema lineare $|C|$ irriducibile di dimensione $r \geq 3$ e perciò di grado $n > 0$. Riferendo proiettivamente $|C|$ al sistema degli iperpiani di uno spazio $S_r$ si dà luogo ad una trasformazione della nostra superficie $F$ in una $F'$ d’ordine $n$, su cui le trasformate delle $C$ vengono segate dagli iperpiani. Infatti le $C$ si possono ritenere astrattamente come gli elementi (iperpiani) di uno spazio $S_r$ e quindi la proiettività indicata fa corrispondere al sistema lineare $\infty^{r-1}$ delle $C$ passanti per un punto $P$, una stella di iperpiani passanti per un punto $P'$ dello $S_r$ e, al variare di $P$ su $F$ il punto $P'$ varia descrivendo una superficie $F'$.

La corrispondenza univoca fra $F$ ed $F'$ è, in generale, univocamente invertibile, perchè alla stella di centro $P'$ corrisponderà un sistema lineare di curve $C$ dotato di un punto base (variabile) $P$ e questo sistema non avrà in generale altri punti base, conseguenti dall’esistenza di $P$.

In verità non si può escludere che le condizioni di passaggio delle $C$ per un punto generico di $F$ portino di conseguenza il passaggio per altri punti $P_1P_2\ldots P_{m-1}$; allora i gruppi analoghi a $PP_1\ldots P_{m-1}$ formeranno sopra $F$ un’\textit{involuzione di ordine $m$ a cui apparterranno le $C$}; e la superficie $F'$ dello $S_r$ determinata innanzi risulterà una superficie d’ordine $\dfrac{n}{m}$, da considerarsi come multipla d’ordine $m$.

Che effettivamente l’appartenenza ad un’involuzione costituisca una circostanza particolare per un sistema lineare $|C|$ di dimensione $r \geq 3$, risulta da un semplice computo di costanti, perchè vi sono almeno 3 curve passanti per $P$ e linearmente indipendenti, ed in generale non vi è ragione perchè una di queste passi per l’intersezione delle altre due. Invece un sistema lineare $\infty^2$ (cioè una rete) appartiene sempre ad un’involuzione d’ordine $n$, ove sia di grado $n > 1$; poichè per un punto $P$ passano soltanto due $C$ linearmente indipendenti e tutte le altre $C$ per $P$ formano un fascio, che ha come punti base le loro intersezioni. Così, dunque, una rete $|C|$ di grado $n$ conduce ad un \textit{piano multiplo d’ordine $n$}, dove le $C$ hanno per immagini le rette $n$-ple e su cui assume importanza speciale la \textit{curva di diramazione}, luogo dei punti del piano a cui corrispondono gruppi dell’involuzione dotati di un punto doppio.

Si può dare un esempio di un sistema lineare $|C|$ di dimensione $r \geq 3$ appartenente ad un’involuzione, considerando il sistema delle $C$ intersezioni della superficie $F$ con i coni di un certo ordine $n$ che abbiano il vertice in un punto fisso dello spazio; il sistema $|C|$ apparterrà ora ad un’involuzione d’ordine $m$ e sarà di grado $mn\Sic{7}$, designando con $m$ l’ordine della superficie $F$. \NP{}\leavevmode \Pg{23}Volendo \textit{escludere l’appartenenza ad un’involuzione} di un sistema $|C|$ diremo in breve che esso è un \textit{sistema semplice}.

Ritornando in generale alla trasformazione della superficie $F$ cui dà luogo un sistema lineare $|C|$ di dimensione $r \geq 3$, noteremo che la corrispondenza proiettiva di cui sopra si è discorso si traduce nelle formule come segue: se il sistema $|C|$ è rappresentato da
\[ \lambda_0\varphi_0 + \lambda_1\varphi_1 + \ldots + \lambda_r\varphi_r = 0, \] si dovrà prendere le coordinate dei punti dello $S_r$:
\[ X_0 \equiv \varphi_0 \quad X_1 \equiv \varphi_1 \quad \ldots \quad X_r \equiv \varphi_r. \]

Concluderemo enunciando un teorema che estende alle superficie una nota considerazione relativa alle curve e alle serie lineari sopra di esse:

\textit{la geometria delle trasformazioni birazionali sopra le superficie, quando si ricerchino le relazioni invariantive con un sistema lineare semplice $\infty^3$ almeno, si rispecchia nella geometria proiettiva della superficie immagine del sistema.}

Così la relazione di due sistemi lineari $|C|$ e $|K|$ (semplici $\infty^3$ almeno) sopra $F$, di cui il primo contenga il secondo, si rispecchia nel fatto che la superficie immagine di $|K|$ può ritenersi come proiezione della superficie immagine di $|C|$ da un certo spazio lineare. Questo, in generale, segherà la detta superficie in un gruppo di punti, se $|K|$ è dedotto da $|C|$ con l’imposizione di quei punti base, ed invece segherà la superficie secondo una $L$ se $|K|$ sia contenuto parzialmente in $|C|$ per modo che aggiungendo alle $K$ la curva fissa $L$ si ottengano delle curve $C$.

Per quel che concerne i punti base gioverà tener presente le osservazioni che seguono. Se $O$ è, sopra la superficie $F$, un punto base $i$-plo di $|C|$ (semplice per $F$), esso sarà fondamentale per la trasformazione che muta la $F$ nella $\Phi$, avente come sezioni iperpiane le $C$; e se le $C$ non hanno alcuna tangente fissa in $O$, ad $O$ corrisponderà su $\Phi$ \textit{una curva eccezionale} di ordine $i$. Se invece $O$, essendo base $i$-plo per $|C|$ con $i \geq 1$, le $C$ abbiano una tangente fissa in $O$ (cioè un punto base semplice $O_1$ infinitamente vicino ad $O$), senza contatto più elevato, si potrà dire ancora che ad $O$ corrisponde su $\Phi$ una curva eccezionale d’ordine $i$, ma questa, in generale, si comporrà di una curva di ordine $i-1$, i cui punti rispondono ai punti variabili nell’intorno del primo ordine di $O$, e d’una retta immagine dell’intorno di $O_1$ (i cui punti appartengono all’intorno del secondo ordine di $O$). In particolare se $i=1$ l’intero intorno del punto semplice $O$ avrà per immagine su $\Phi$ l’intorno di un punto doppio conico, cui si aggiungerà la retta eccezionale immagine di $O_1$ (si pensi, ad esempio, alla rappresentazione piana del cono quadrico).

\leavevmode \Pg{24}\textsc{Nota.} -- In generale se il punto semplice $O$ della superficie $F$ costituisce una singolarità comunque complicata per le curve $C$ di $|C|$, si può sciogliere questa singolarità trasformando la $F$ in una superficie $\Phi$ su cui l’intorno del punto $O$ (preso nella sua integrità) verrà rappresentato da una curva eccezionale composta di tante parti quanti sono i rami (lineari o meno) che costituiscono la singolarità delle $C$ in $O$; e la connessione di queste parti rispecchierà la composizione della detta singolarità mediante punti multipli o semplici infinitamente vicini, e le loro relazioni di prossimità\Note{1}{s022L-1}{\textsc{Enriques-Chisini}, Op. cit., Libro IV, vol.~II, pag.~327 e segg.} in una maniera che ha formato oggetto dell’analisi di \textsc{E.\Sic{8} Barber} e di \textsc{O.~Zariski}\Note{2}{s022L-2}{Cfr.~\textsc{Barber} e \textsc{Zariski}, \textit{\Lang{english}{Reducible exceptional curves of the first Kind.}} American Journal of Mathematik\Sic{9}, 1935 (pag.~119). \textsc{P.~Du Val}, American Journal of Math., 1936.}. Ma avremo occasione di ritornare sull’argomento.

\Sec{sec.I.7}{7}{Curve equivalenti e sistemi lineari completi.}{Curve equivalenti e sistemi lineari completi}

Le considerazioni che seguono estendono passo a passo ai sistemi lineari di curve sopra una superficie ciò che si dice per i gruppi di punti equivalenti e per le serie lineari complete appartenenti ad una curva\Note{3}{s022L-3}{Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro V, vol.~III (1924).}.

Sopra la superficie $F$ due curve (dello stesso ordine) si dicono \textit{equivalenti} quando appartengono ad un medesimo sistema lineare di dimensione $r \geq 0$: se esse sono distinte vuol dire che appartengono ad un fascio lineare; la considerazione dei sistemi di dimensione zero, significa che una curva deve ritenersi equivalente a sè stessa.

L’equivalenza di due curve $C$ e $K$ si esprimerà scrivendo
\[ C \equiv K \qquad \text{o anche} \qquad C = K. \]

Due curve equivalenti $C$ e $K$ possono sempre considerarsi come curva degli zeri e curva dei poli di una funzione razionale $t$ sopra $F$; le due curve vengono scambiate fra loro ove si sostituisca alla funzione $t$ la $\dfrac{1}{t}$.

La relazione di equivalenza fra curve sopra una superficie gode delle tre proprietà fondamentali dell’uguaglianza:
\begin{enumerate}
\item[1)] la proprietà \textit{riflessiva}, espressa da $C \equiv C$,
\item[2)] la proprietà \textit{simmetrica}, se $C \equiv K$ anche $K \equiv C$,
\item[3)] la proprietà \textit{transitiva}, se $C \equiv K$ e $K \equiv L$ anche $C \equiv L$. \end{enumerate}

Per dimostrare quest’ultima proprietà si costruisca una funzione razionale $t$ avente come curva degli zeri $K$ e come curva dei poli \Pg{25}$C$, e poi una funzione razionale $\tau$ che abbia $K$ come curva degli zeri ed $L$ come curva dei poli; allora la funzione $\dfrac{\tau}{t}$ avrà come curva degli zeri $C$ e come curva dei poli $L$. Ciò prova appunto che $C$ ed $L$ sono equivalenti.

Dalle proprietà anzidette risulta il teorema fondamentale:

\textit{Sopra una superficie $F$ la totalità delle curve equivalenti ad una data curva $C$ costituisce un sistema lineare che dicesi completo.}

Questo sistema si ottiene come insieme delle curve di livello della funzione razionale che risulta combinando linearmente le funzioni razionali indipendenti, per cui la $C$ è curva dei poli.

Il sistema \textit{completo} $C$ così definito sarà in generale \textit{privo di punti base}, ed in ogni caso s’intenderà, salvo avviso contrario, \textit{virtualmente} privo di punti base, ai sensi che verranno precisati più tardi; ma si può anche definire il sistema completo relativamente ad un \textit{gruppo di punti base assegnati} sopra la $C$. Si noti che, trasformando la superficie in guisa che i punti base della $C$ diventino curve (eccezionali), si dovrà ritenere che la trasformata di $C$ sia spogliata di queste curve che altrimenti apparirebbero come componenti fisse del sistema trasformato. E così la nozione del sistema completo relativamente ad un gruppo di punti base si riconduce in generale a quello del sistema completo senza punti base, sopra una superficie trasformata.

Comunque sia, il sistema completo irriducibile, con o senza punti base, resta definito a partire da un sistema lineare ($\infty^2$ almeno) contenuto in esso, come il sistema più ampio dello stesso grado, che contiene il dato.

Dalla proprietà transitiva dell’equivalenza segue che il sistema lineare completo $|C|$, con o senza punti base assegnati, viene definito ugualmente a partire da una qualunque delle sue curve.

È ovvio che il sistema completo $|C|$ si può costruire come segue.

Si costruisca anzitutto un sistema lineare qualunque che contenga (totalmente) $C$ e poi si ampli successivamente questo sistema, finchè è possibile; siccome la dimensione non può superare il grado aumentato di un’unità, si perverrà in tal guisa ad un sistema $|C|$ che non sarà contenuto in un altro sistema lineare più ampio dello stesso ordine, e questo sarà il sistema lineare completo definito dalla $C$. Pertanto, comunque si proceda alla costruzione dei sistemi via via più ampi di cui si è discorso, si riuscirà infine allo stesso sistema lineare completo.

Al concetto di sistema lineare completo risponde il concetto di \textit{superficie normale}, superficie di uno spazio $S_r$ che non può ottenersi come proiezione di un’altra dello stesso ordine appartenente ad uno spazio superiore: essere la superficie normale significa che il \Pg{26}sistema (irriducibile) delle sue sezioni iperpiane è completo, e viceversa.

Ecco dunque il significato proiettivo del teorema dei sistemi completi. Si consideri, per esempio nello spazio ordinario, una superficie $F$ di un certo ordine $n$; potrà accadere che la $F$ si ottenga come proiezione di due superficie dello stesso ordine dello $S_4$, $F_1$ ed $F'_1$, le proiezioni essendo fatte rispettivamente da due punti $O$ ed $O'$. Ora se $F_1$ ed $F'_1$ sono superficie normali, risulteranno fra loro proiettive, cioè proiettivamente identiche. Se ciò non è, vuol dire che $F_1$ potrà ritenersi proiezione di una superficie $F_2$ dello $S_5$ ed $F'_1$ proiezione di una $F'_2$ dello $S_5$, e così via; procedendo in un modo qualunque da una superficie ad un’altra dello spazio superiore, si arriverà in ultimo ad una superficie $F_r$ dello spazio $S_{r+3}$ che sarà normale; e questa $F_r$ resterà sempre proiettivamente definita, comunque si arrivi ad essa attraverso serie diverse di superficie ($F_1, F_2, \ldots,$ o $F'_1, F'_2, \ldots$) che si deducono per proiezione l’una dall’altra.

Esempi relativi alle superficie normali s’incontrano già nella teoria delle superficie razionali\Note{1}{s023L-1}{Cfr.~\textsc{Enriques-Conforto}, \textit{Le superficie razionali}, Bologna, 1939 (1945).}.

Così una superficie $F_5$ del 5\textsuperscript{o} ordine dello spazio ordinario, a sezioni piane ellittiche, dotata di curva doppia del 5\textsuperscript{o} ordine appartenente ad un cono quadrico ed avente un punto triplo, triplo anche per la superficie, nel vertice di detto cono, si può ritenere proiezione di più superficie $F_5$ dello stesso ordine dello spazio $S_4$, non proiettive fra loro; ma queste sono proiezioni di un’unica superficie normale dello $S_5$, proiettivamente definita. Queste asserzioni si giustificano partendo dalla rappresentazione piana della $F_5$ mercè un sistema lineare $\infty^3$ di cubiche $C_3$ con 4 punti base semplici $A_1A_2A_3A_4$.

Infatti un tale sistema $\infty^3$ è contenuto in $\infty^1$ sistemi lineari $\infty^4$ di $C_3$ cogli stessi punti base $A_1A_2A_3A_4$, i quali sono, nel piano, omograficamente (e anche birazionalmente) distinti e perciò rappresentano superficie $F_5$ di $S_4$, non proiettive fra loro. Invece la superficie normale di $S_5$ di cui queste $F_5$ sono proiezioni (da un punto esterno) viene proiettivamente definita dal sistema completo delle $C_3$ per $A_1A_2A_3A_4$.

\Sec{sec.I.8}{8}{Somma e differenza di sistemi lineari: teorema del resto.}{Somma e differenza di sistemi lineari: teorema del resto}

Curve composte con curve equivalenti, cioè \textit{somme di curve equivalenti, sono equivalenti.}

Infatti siano $C_1$ e $C_2$, $K_1$ e $K_2$ due coppie di curve equivalenti, e si assuma la $t$ funzione razionale che abbia $C_1$ come curva polare \Pg{27}e $C_2$ come curva degli zeri; e $\tau$ funzione razionale che abbia $K_1$ come curva polare e $K_2$ come curva degli zeri; allora la funzione $\tau t$ avrà come curva polare $C_1+K_1$ e come curva degli zeri $C_2+K_2$. Così dall’essere
\[ C_1 \equiv C_2,\qquad K_1 \equiv K_2 \] si deduce
\[ C_1+K_1 \equiv C_2+K_2. \]

Risulta di qui che, dati due sistemi lineari qualunque $|C|$ e $|K|$, esiste un ben determinato sistema completo $|C+K|$, che contiene totalmente le curve composte $C+K$; questo si dirà il \textit{sistema completo somma} di $|C|$ e $|K|$.

Conviene notare che se $|C|$ e $|K|$ sono sistemi lineari irriducibili di dimensione maggiore di zero, non coincidenti in un medesimo fascio, il sistema completo $|C+K|$ è irriducibile. Aggiungasi che se i sistemi irriducibili $|C|$ e $|K|$ posseggono dei punti base assegnati, questi sono sempre base per $|C+K|$. C’è qui una ovvia conseguenza della estensione del teorema di Bertini. In particolare è irriducibile il doppio e in generale il sistema $|sC|$ multiplo secondo $s$ del sistema $|C|$, tranne il caso che $|C|$ sia un fascio.

Essendo ancora $|C|$ e $|K|$ due sistemi non coincidenti in uno stesso fascio si considerino le curve composte $C+K$; abbiamo detto che esse sono contenute nel sistema completo $|C+K|$; ma in generale potranno essere contenuti\Sic{10} anche in sistemi di dimensione inferiore, e in particolare vi sarà un \textit{sistema somma minima} dei due dati. \NP{} Per esempio si assuma una superficie $F$ d’ordine $n$ dello spazio ordinario, priva di singolarità; per un punto $O$ di essa passano $\infty^2$ piani che segano una rete completa; il doppio minimo di questa è il sistema $\infty^5$ segato dai coni quadrici col vertice in $O$; ma questo sistema che ha il punto base $O$ doppio non è completo, essendo contenuto nel sistema $\infty^6$ segato sulla $F$ dalle quadriche che la toccano in $O$.

La \textit{sottrazione} di due sistemi lineari, di cui uno contiene parzialmente l’altro, si definisce come \textit{operazione inversa della somma} e precisamente come segue.

Sia $|C|$ un sistema lineare di cui faccia parte la curva spezzata $C \equiv L+K$; allora dicesi sistema \textit{residuo} della curva $K$ rispetto a $|C|$, il sistema di tutte le curve $L$ che insieme a $K$ costituiscono una curva di $|C|$. In forza delle proprietà delle curve equivalenti si può affermare che:

se una curva particolare $C=L+K$ del sistema completo $|C|$ contiene parzialmente una $K$, ogni altra curva equivalente a $K$ fa parte di una $C$. E quindi si ha il \textit{teorema del resto}: \textit{il sistema \Pg{28}lineare $|L|$ residuo di una $K$ rispetto ad un sistema $|C|$, è pure residuo di ogni altra curva equivalente a $K$.}

Insomma il \textit{sistema lineare completo differenza} di $|C|$ e $|K|$:
\[ |L| = |C-K|, \] è definito dalla relazione
\[ |C| = |L+K|. \]

\textsc{Nota.} -- Il teorema enunciato ammette un complemento proiettivo che dimostreremo più avanti. \textit{Vedremo infatti che sopra una superficie $F$ dello spazio ordinario con singolarità normali, le superficie (aggiunte) di un dato ordine che passano per la curva doppia segano, fuori di questa, un sistema lineare completo.}

In particolare, sopra una superficie dello spazio ordinario, priva di singolarità, le superficie $\varphi$ di un dato ordine segano un sistema completo.

Se, riferendoci al caso generale, si conducono le $\varphi$ d’un certo ordine passanti per una curva $C$ di $F$, e si considerano le intersezioni residue $K$ di queste superficie aggiunte con $F$, \textit{ogni curva $C$ del sistema completo $|C|$ risulterà ugualmente residua di ogni $K$}, rispetto al sistema segato dalle $\varphi$ (fuori della curva doppia), e reciprocamente ogni $K$ è residua di ogni $C$.

Questa è la forma del \textit{Restsatz} di \textsc{M.~Noether}\Note{1}{s024L-1}{\textit{Mathematische Annalen}, Bd.~VIII. Cfr. per le curve: \textsc{Brill} e \textsc{Noether}, \textit{Math. Ann.}, Bd.~VII; \textsc{Enriques-Chisini}, Op. cit., Libro V.}, che analogamente a ciò che si dice per la geometria sopra una curva (osservazione di \textsc{G.~Castelnuovo}, 1890) contiene due affermazioni distinte: la prima relativa alla sottrazione dei sistemi completi, l’altra che ne reca un complemento proiettivo, concernente l’integrità del sistema segato sopra una superficie $F$ dello spazio $S_3$ dalle sue aggiunte $\varphi$ di un dato ordine.

Conviene ora osservare che, mentre l’operazione della somma conduce in generale, come si è detto, da sistemi lineari irriducibili a sistemi irriducibili, ciò non ha più luogo per la sottrazione: quando si sottragga da un sistema irriducibile $|C|$ una curva $K$ (irriducibile o no) il sistema completo residuo $|C-K|$ può risultare riducibile. Un semplice esempio si ha considerando un fascio lineare $|L|$ che, per semplicità, supponiamo privo di punti base, ed un sistema lineare $|K|$: se si somma $|K|$ a $|2L|$ si ottiene un sistema $|C|=|K+2L|$. E sottraendo da questo $|K|$, si ha il sistema doppio di $|L|$, sistema riducibile composto con le curve del fascio $|L|$.

Può anche accadere che sottraendo una $K$ dal sistema \Pg{29}irriducibile $|C|$, si ottenga un sistema lineare che contenga una parte fissa $K'$, il cui distacco dalle $C$ sia una conseguenza del distacco della $K$; e similmente può anche accadere che sottraendo una curva $K$ da $|C|$ il sistema residuo $|L|$ abbia come conseguenza qualche nuovo punto base $O$ oltre ai punti base di $|C|$ che non appartengono a $K$. Questo caso si riconduce al precedente con una trasformazione della superficie che muti $O$ in una curva eccezionale, perchè sulla superficie trasformata codesta curva apparirà come parte fissa di $|L|$.

\textit{Osservazione.} -- La definizione del sistema $|L|=|C-K|$ è legata ad un presupposto d’esistenza, poichè la differenza assume significato effettivo soltanto se il sistema $|C|$ contiene parzialmente $|K|$. Ma nel seguito gioverà anche parlare di \textit{curve virtuali} che risultano definite dalla sottrazione, anche quando questa sia effettivamente impossibile. Perciò si riterrà la relazione simbolica
\[ |C-K| = |L-M| \] come equivalente alla
\[ |C+M| = |K+L|. \]

Le curve virtuali vengono definite come i numeri negativi nella teoria degli operatori di Peano, cioè come possibili addendi. Sommare la curva virtuale $C-K$ ad un sistema $|D|$, vorrà dire sommargli $C$ e sottrarne $K$, ciò che risulterà in generale possibile per sistemi sufficientemente ampi. In ogni caso l’equivalenza delle curve virtuali $C-K$ e $L-M$ significa l’equivalenza dei sistemi lineari
\[ |D+C-K| = |D+L-M|, \] essendo
\[ |D+(C-K)| = |D+C-K|. \]

Tuttavia si può dare un concetto più ristretto delle curve virtuali come curve non aventi esistenza effettiva ma di cui esiste il doppio ovvero un multiplo, siccome avremo luogo di vedere nel seguito. E questo concetto piuttosto che ai numeri negativi risponde a quello degli \textit{ideali}, che s’incontrano nella teoria dei corpi algebrici.

\textit{Notizia.} -- L’idea, se non il nome, delle «\,curve virtuali\,», cioè l’idea che la curva $C-K$, definita mercè il sistema lineare differenza di due altri, risponda ad un ente matematico dotato di una certa realtà, anche quando la sottrazione non conduca ad una curva effettiva, si è affacciata ad \textsc{Enriques} in rapporto alle curve canoniche: essa costituisce anzi il motivo principale del nuovo sviluppo dato alla teoria nel passaggio dalle \textit{Ricerche} del 1893 alla \textit{Introduzione} del 1896, dove si ricerca in sostanza il più largo significato che assume l’invarianza delle dette curve canoniche, anche quando il \Pg{30}genere $p=0$. Della curva differenza, $C-K$, l’A. definisce i caratteri virtuali, grado e genere (cfr.~\S~10), e rileva che, pur mancando, può avere un doppio dotato di esistenza effettiva. La locuzione «\,virtuale\,», applicata alla curva oltrechè ai suoi caratteri (che così venivan designati da \textsc{Enriques}), si trova in una Nota di \textsc{Severi}, \textit{Sulle curve algebriche virtuali appartenenti ad una superficie algebrica} (Rendic. Istituto Lombardo, 1905). L’interpretazion topologica delle curve virtuali come cicli a due dimensioni è stata avvertita da \textsc{S.~Lefschetz}.

\Sec{sec.I.9}{9}{Superficie immagine del sistema somma.}{Superficie immagine del sistema somma}

Si abbiano sulla superficie $F$ due sistemi lineari irriducibili $|C|$ e $|K|$ rispettivamente di dimensione $r$ e $s$, dove sia $r \geq 1$, ed $s \geq 1$. Si può costruire in generale una superficie trasformata $\Phi$, immagine del sistema somma $|C+K|$, entro uno spazio ad $R$ dimensioni, dove riesce $R > r+s$; il sistema somma di cui si parla può essere il sistema somma minimo o anche, se si vuole, il sistema completo.

Comunque sia, ci saranno nello $S_r\Sic{11}$, due serie lineari di spazi rispettivamente ad $R-r-1$ dimensioni e ad $R-s-1$ dimensioni secanti le $K$ e le $C$, per modo che gli $\infty^r$ iperpiani passanti per uno $S_{R-r-1}$ della prima serie segheranno le $C$, contenendo gli $S_{R-s-1}$ a cui esse appartengono, e reciprocamente si dica per gli iperpiani che passano per uno $S_{R-s-1}$ della seconda serie. \NP{} Si fissi uno $S_{R-r-1}$ della prima serie secante una curva $C\Sic{12}$ di $|C|$ e un $S_{R-s-1}$ della seconda, secante una curva $K$ di $|K|$; questi saranno contenuti in un iperpiano dello $S_R$, ed avranno perciò in comune un $S_{R-r-s-1}$; proiettando da questo sopra un $S_{r+s}$ si otterrà in tale spazio un’immagine $F$ della superficie data che conterrà una particolare $K$ sezione di un $S_{s-1}$ e una particolare $C$ sezione di un $S_{r-1}$ e dove gli iperpiani per lo $S_{s-1}$ segano le $\infty^r$ curve $C$, e gli iperpiani per lo $S_{r-1}$ le $\infty^s K$.

Prendiamo in particolare $r=2$, $s=1$: saremo condotti ad una superficie dello spazio ordinario su cui la rete delle curve $C$ viene segata dai piani per un punto $O$, e il fascio delle $K$ dai piani per una retta $a$ (non passante per $O$) e la superficie così ottenuta sarà certo in corrispondenza biunivoca con quella da cui siano\Sic{13} partiti, se $|C|$ e $|K|$ non appartengono ad una medesima involuzione.

La costruzione della superficie $F$ si potrà ottenere anche direttamente, ponendo una corrispondenza proiettiva fra la rete $|C|$ e la stella di piani $O$, e fra il fascio $|K|$ e il fascio di piani $a$. Alla $\overline{K}$ che si aggiunge alle $C$ della rete viene così a corrispondere l’intorno del punto multiplo $O$, che sarà precisamente $i$-plo, ove si designi \Pg{31}con $i$ il numero delle intersezioni di una $C$ e di una $K$; invero l’intorno di $O$ dovrà avere (come $\overline{K}$) $i$ punti a comune con una sezione piana $C$. Invece alla $\overline{C}$, che si aggiunge alle $K$ del fascio, corrisponderà la retta $a$ multipla per $F$, che sarà precisamente $n$-pla, designando con $n$ il grado di $|C|$. Il piano $Oa$ segherà la superficie $F$ fuori di $a$ secondo $i$ rette eccezionali, uscenti da $O$. La superficie $F$ sarà dunque d’ordine $n+i$ e si vede che essa è l’immagine di un particolare sistema $\infty^3$ contenuto in $|C+K|$, che possiede $i$ punti base nei punti comuni a $C$ e $K$: sono questi punti che danno origine alle rette eccezionali per $O$ di cui s’è detto sopra.

Se ora si vuole costruire sulla $F$ il sistema somma della rete $|C|$ e del fascio $|K|$, è chiaro che converrà ricorrere al sistema delle superficie che si ottengono sommando un piano per $O$ e un piano per $a$, e perciò al sistema lineare $\infty^5$ delle quadriche per $O$ ed $a$: si otterrà così il minimo sistema somma $|C+K|$.

\Sec{sec.I.10}{10}{Caratteri virtuali.}{Caratteri virtuali}

Siano $|C_1|$ e $|C_2|$ due sistemi lineari irriducibili sopra la superficie $F$, e si designino rispettivamente con $n_1$ ed $n_2$ i loro gradi effettivi, con $\pi_1$ e $\pi_2$ i loro generi, e con $i$ il numero delle intersezioni variabili di una $C_1$ con una $C_2$. Il \textit{grado del sistema} $|C_1+C_2|$ sarà il numero delle intersezioni
\[ (C_1+C_2)^2 = C_1^2+C_2^2+2C_1C_2, \] e quindi varrà
\[ n = n_1+n_2+2i. \]

Il \textit{genere del sistema somma} varrà
\[ \pi = \pi_1+\pi_2+i-1, \] tale essendo l’espressione del genere di una curva che viene a spezzarsi in due parti, espressione determinata dal \textsc{Noether} secondo l’esigenza della continuità\Note{1}{s025R-1}{Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro V, vol.~III, pag.~399.}.

Queste formule conducono a definire \textit{il grado e il genere virtuale di una curva $C$} sopra $F$, indipendentemente dalla possibilità di estendere il sistema lineare $\infty^0$ da essa determinato. A tale scopo si associ alla $C$ un sistema irriducibile $|K|$ tale che il sistema $|C+K|$ risulti irriducibile; ciò può farsi facilmente mandando per $C$ le superficie di un ordine abbastanza alto e prendendo come curve $K$ le curve residue. Ora designando con $n$ il grado della $C$ che si tratta \Pg{32}di definire, con $m$ il grado di $K$ e con $i$ il numero delle intersezioni di una $C$ con una $K$, il grado di $|C+K|$ verrà dato da
\[ N=n+m+2i, \] da cui si ricava
\[ n=N-m-2i. \]

\textit{Il grado virtuale della $C$} così definito \textit{è indipendente dalla scelta del sistema ausiliario $|K|$ che si è associato ad essa.} Invero sieno $|K_1|$ e $|K_2|$ due sistemi ausiliari soddisfacenti alle condizioni poste, coi gradi $m_1$ ed $m_2$, e siano $i_1$ e $i_2$ i numeri delle intersezioni $CK_1$ e $CK_2$, $j$ il numero delle intersezioni variabili di una $K_1$ ed una $K_2$.

Si potranno confrontare il grado $n_1$ definito rispetto a $|K_1|$, il grado $n_2$ definito rispetto a $|K_2|$, valutando il grado del sistema
\[ |(C+K_1)+K_2|=|(C+K_2)+K_1|=|C+(K_1+K_2)|. \]

Si avrà dunque
\[ \begin{aligned} N&=(n_1+m_1+2i_1)+m_2+(2j+2i_2)\\ &=(n_2+m_2+2i_2)+m_1+(2j+2i_1), \end{aligned} \] da cui segue
\[ n_1=n_2. \]

In modo affatto simile si può definire il \textit{genere virtuale} $\pi$ di una curva isolata $C$, e questo carattere conserva un significato anche quando la $C$ sia una curva multipla, o una curva riducibile contenente qualche parte multipla.

Aggiungiamo che la definizione dei \textit{caratteri} (grado e genere) virtuali si estende anche al caso di una \textit{curva virtuale} $C-K$ definita come differenza indipendentemente dalla sua effettiva esistenza (\S~8). Basta all’uopo sommare a $C-K$ una curva $L$ per modo che $|M|=|C-K+L|$ sia un sistema lineare irriducibile, e valutare quindi i caratteri della differenza $|M-L|$, i quali risultano indipendenti da $|L|$.

Ritornando alle curve effettive, notiamo ora che la nozione dei caratteri virtuali di una curva $C$ dà luogo ad alcune osservazioni che tendono ad attribuire a codesti caratteri un significato invariante rispetto a trasformazioni birazionali della superficie.

Si trasformi la $F$ in un’altra superficie $\bar F$ in modo che ad un punto $O$ della curva $C$ corrisponda una curva eccezionale $o$ di $\bar F$; allora come trasformata della $C$ si potrà riguardare la curva composta $\bar C+o$ ovvero soltanto la $\bar C$, tralasciando la $o$ che corrisponde ad un punto fondamentale della trasformazione. La scelta che così può farsi risponde ad un diverso modo di considerare il punto $O$ sopra \Pg{33}la curva $C$: se la $C$ sia suscettibile di appartenere ad un sistema lineare irriducibile di dimensione $>0$ col punto base $O$, il trasformato di questo sistema sarà il sistema ugualmente irriducibile $|\bar C|$, in cui la $o$ non figura come parte fissa. Ma se invece $|C|$ possa estendersi in guisa da non possedere più il punto base $O$, il trasformato di esso conterrà in particolare il sistema $o+|\bar C|$, dove la $o$ figura come parte fissa. In altre parole la curva eccezionale $o$ corrispondente ad $O$ dovrà ritenersi o meno come componente della curva trasformata di $C$, secondo che s’intenda di considerare la $C$ come curva di un sistema lineare non avente o avente $O$ come punto base. La circostanza che un sistema $|C|$ senza un punto base $O$ esista effettivamente può ritenersi come accidentale rispetto alla considerazione di cui sopra. Il \textit{grado virtuale} della $C$, avuto riguardo alle possibili trasformazioni dei punti di essa in curve eccezionali, si definirà dunque \textit{in generale} supponendo che esso \textit{non} abbia \textit{punti base}, ovvero dichiarando quali \textit{punti base} s’intendono assegnati sopra la curva, all’infuori dei quali ogni altro punto di $|C|$ che risulti \textit{punto base} per un $|C|$ effettivamente costruito deve ritenersi \textit{virtualmente inesistente}. Aggiungasi che se la $C$ possiede un punto multiplo (semplice per la superficie), di molteplicità $\geq i$, questo può assumersi virtualmente come $i$-plo per la curva $C$, anche se in effetto possegga una molteplicità superiore, e se pur questa resulti la molteplicità effettiva del più ampio sistema $|C|$ cui sia imposto di possedere quel punto come $i$-plo.

In particolare dunque, se sopra la superficie $F$ la curva $C$ possiede un punto $i$-plo che non voglia ritenersi come punto base assegnato pel sistema $|C|$, esso dovrà considerarsi \textit{virtualmente inesistente}, e perciò il \textit{genere virtuale} della $C$ si otterrà aggiungendo al genere effettivo $\pi$, $\dfrac{i(i-1)}{2}$, che è precisamente il numero di cui diminuisce il genere di una curva irriducibile che venga ad acquistare un punto $i$-plo.

Similmente il \textit{grado virtuale} della $C$ si valuterà aggiungendo $i^2$ al numero effettivo delle intersezioni di due $C$ fuori di questo, poichè appunto di $i^2$ viene a diminuire il numero delle intersezioni di due curve quando esse acquistino un punto $i$-plo comune.

\Sec{sec.I.11}{11}{Curve eccezionali.}{Curve eccezionali}

Da ciò che si è detto innanzi, l’intorno di un punto (semplice) della superficie $F$, quando sia punto base per un sistema lineare di curve, può ritenersi come una \textit{curva infinitesima} che, per una trasformazione della superficie si muta in una curva propriamente detta (curva eccezionale). Reciprocamente una curva eccezionale è una \Pg{34}curva tracciata sulla superficie $F$ che possa mutarsi nell’intorno di un punto semplice.

Volendo esaminare più da vicino le curve eccezionali stabiliremo anzitutto questa distinzione:

una curva \textit{irriducibile} $\omega$ sopra la superficie $F$ si dirà \textit{curva eccezionale di $1^{\mathrm a}$ specie} se è suscettibile di trasformarsi in un punto semplice per mezzo di un sistema lineare $|C|$ che non abbia punti base su $\omega$. Ed invece si dirà \textit{curva eccezionale di $2^{\mathrm a}$ specie} una curva $\omega$ trasformabile in un punto mediante un sistema lineare $|C|$ che abbia qualche punto base su di essa. \NP{} Esempio di curve eccezionali di prima specie sono le 27 rette appartenenti ad una superficie cubica generale $F_3$. Infatti si può rappresentare la $F_3$ sopra il piano in modo che ad una qualunque di codeste rette risponda l’intorno di uno dei 6 punti base del sistema di cubiche rappresentative. Invece nel piano non vi sono curve eccezionali di prima specie. Ma le rette, le coniche e in generale le curve piane fondamentali per una trasformazione cremoniana costituiscono curve eccezionali di seconda specie: si trasformerà una retta in un punto per mezzo di una rete omaloidica (per esempio di coniche) avente due punti base sopra la retta; e si traformerà\Sic{14} una conica in un punto assumendo per esempio una rete omaloidica di cubiche con un punto base doppio e quattro punti base semplici sopra la conica.

Già da questi esempi risulta che la distinzione fra le curve eccezionali di prima e di seconda specie ha soltanto carattere proiettivo o gode di una \textit{invarianza relativa} a trasformazioni prive di punti base: infatti una \textit{curva eccezionale di seconda specie} $\omega$ appartenente ad una superficie $F$ \textit{può sempre mutarsi in una curva eccezionale di prima specie} su una superficie trasformata $\Phi$. A tal uopo si consideri il sistema lineare trasformante $|C|$ che muta $\omega$ in un punto; esso ha per ipotesi un certo numero $s$ di punti base, con certe molteplicità $i_1,i_2,\ldots,i_s$ sopra $\omega$, e il numero delle intersezioni con $\omega$ uguaglia precisamente la somma $i_1+i_2+\ldots+i_s$. Ora, se si somma a $|C|$ un sistema lineare $|L|$ privo di punti base, e per cui la $\omega$ non sia curva fondamentale, il sistema $|C+L|$ varrà a trasformare $\omega$ in una curva, la quale sarà fondamentale per il sistema trasformato di $|C|$ (senza punti base sopra di esso) e risulterà quindi una curva eccezionale di prima specie.

Cerchiamo di valutare il genere e il grado di una curva eccezionale irriducibile di prima specie $\omega$, riferendoci al punto semplice $O$ il cui intorno corrisponde alla $\omega$ sopra una superficie trasformata. Assunto su quella un sistema lineare qualsiasi $|C|$ per cui $O$ non sia punto base, l’imposizione del punto base $O$ diminuisce di uno il grado di $|C|$; inoltre le $C$ per $O$ hanno un punto a comune con \Pg{35}l’intorno di $O$ stesso. Perciò designando con $n$ e $\pi$ il grado e il genere di $|C|$ e con $\nu$ e $\varrho$ il grado e il genere della curva infinitesima che costituisce l’intorno di $O$, ossia della curva eccezionale $\omega$, avremo
\[ \begin{aligned} n&=n-1+\nu+2\cdot1\\ \pi&=\pi+\varrho+1-1, \end{aligned} \] e quindi
\[ \nu=-1\qquad\text{e}\qquad\varrho=0. \] La formula $\varrho=0$ risulta del resto a priori essendo razionale l’intorno di $O$.

Naturalmente lo stesso computo si può ripetere sulla superficie $\Phi$, trasformata di $F$, che contiene la $\omega$. Qui si ha un sistema $|C|$ per cui $\omega$ è \textit{curva fondamentale} (senza intersezioni colle $C$ variabili) e le $C$ passanti per un punto di $\omega$ si spezzano nella $\omega$ e in una curva residua $C_1$ unisecante la $\omega$: scrivendo il grado e il genere di $|C|=|\omega+C_1|$ si ritrovano le formule precedenti. \NP{} Enunciamo dunque che: \textit{una curva eccezionale irriducibile di $1^{\mathrm a}$ specie ha il genere virtuale $\varrho=0$ e il grado virtuale $\nu=-1$.}

Passando ora alle curve eccezionali di $2^{\mathrm a}$ specie, basta ricordare che una siffatta curva $\omega$ si lascia trasformare in una curva eccezionale di $1^{\mathrm a}$ specie, qualora si tolgano da essa dei punti da ritenere come punti base assegnati di un sistema trasformante $|C|$; perciò \textit{il genere e il grado virtuali di una curva eccezionale di $2^{\mathrm a}$ specie varranno}
\[ \varrho=0\qquad\text{e}\qquad\nu\geq0. \]

Per esempio il grado delle generatrici d’una rigata vale
\[ \nu=0; \] il grado d’una retta del piano vale
\[ \nu=1, \] quello d’una conica
\[ \nu=4,\ \text{ecc.} \]

Notiamo ora che l’esigenza che il \textit{genere} virtuale di una \textit{curva eccezionale sia} $\varrho=0$, porta che una \textit{curva eccezionale irriducibile} di $1^{\mathrm a}$ specie $\omega$ \textit{non} può avere \textit{punti doppi} o multipli. Infatti il genere virtuale $\varrho$ viene valutato calcolando il genere del sistema somma $|C|=|C_1+\omega|$ e perciò un eventuale punto doppio della componente $\omega$, non essendo punto base per $|C|$, deve ritenersi come inesistente, ed allora, essendo già $\varrho=0$, la curva $\omega$ risulterebbe riducibile.

Anticipando alcune nozioni che saranno acquisite nel seguito vogliamo dire qui che le curve eccezionali vengono definite dai loro \Pg{36}caratteri virtuali trovati innanzi. Se $\omega$ è una curva irriducibile di genere $\varrho=0$ e di grado $\nu=-1$ sopra la superficie $F$, essa potrà trasformarsi in un punto semplice, operando come segue. Si assuma sopra $F$, in modo affatto generale, un sistema lineare $\infty^3|C|$ privo di punti base su $F$, di un certo genere $\pi$ e di un certo grado $n$, le cui curve seghino in $i$ punti la $\omega$. Sommando $\omega$ a $|C|$ si ottiene un sistema $|C+\omega|$ di curve $(i-1)$ secanti la $\omega$, che sarà di grado $n+2i-1$ e di genere $\pi+i-1$, di modo che la differenza fra il grado e il doppio del genere $n-2\pi$, viene aumentata di una unità. E, come riconosceremo nel seguito, questo aumento ha un significato effettivo, perchè l’addizione di $\omega$ riesce effettivamente ad estendere il sistema $|C|$, risultando la dimensione del sistema irriducibile $|C+\omega|$ maggiore di quella di $|C|$. Ciò posto, si può procedere sommando ancora al sistema ottenuto la $\omega$ e così di seguito, fino a che non si arrivi ad un sistema $|C+i\omega|$ privo di punti base su $F$ per cui la $\omega$ riesce fondamentale. Mediante questo sistema la superficie $F$ si lascia trasformare in una $\Phi$ in cui ad $\omega$ corrisponde l’intorno di un punto semplice $O$. In conclusione la $\omega$ è una curva eccezionale di $1^{\mathrm a}$ specie.

Il procedimento di trasformazione qui adoperato conduce al risultato seguente:

se la superficie $F$ contiene un certo numero $s$ di curve eccezionali che seghino rispettivamente le $C$ in $i_1,i_2,\ldots,i_s$ punti, dove sia
\[ i_1+i_2+\ldots+i_s>2\pi-2-n \] si costruirà sopra $F$ un sistema lineare irriducibile di grado $N$ e di genere $\Pi$ per cui
\[ N>2\Pi-2. \]

Vedremo nel seguito che l’esistenza di sistemi i cui caratteri danno luogo ad una tale disuguaglianza vale a definire una particolare famiglia di superficie, che anzi essa caratterizza la famiglia delle superficie razionali e di quelle riferibili a rigate; sopra una superficie che non appartenga a codesta famiglia particolare, per ogni sistema lineare di genere $\pi$ e di grado $n$ sussiste la disuguaglianza fondamentale
\[ n\leq2\pi-2. \]

Conseguenza delle cose dette sarà che: \textit{una superficie non appartenente alla famiglia delle rigate potrà sempre trasformarsi in un’altra priva affatto di curve eccezionali.}

In pari tempo si riconoscerà che «\,una superficie che contenga curve eccezionali di $2^{\mathrm a}$ specie appartiene alla famiglia delle rigate\,».

Infatti si trasformi dapprima, come si è detto, una curva \Pg{37}eccezionale di $2^{\mathrm a}$ specie in una curva $\omega$ di genere $\varrho=0$ e di grado $\nu\geq0$. Qui, per essere $\nu\geq0$, il procedimento di addizione della $\omega$ ad un sistena\Sic{15} $|C|$ non ha mai termine perchè cresce, o almeno non diminuisce, il numero delle intersezioni delle curve del sistema con la $\omega$, sicchè certo si arriverà ad un sistema lineare di genere $\Pi$ e di grado $N$, per cui
\[ N>2\Pi-2. \]

\Sec{sec.I.12}{12}{Nota sulle curve eccezionali riducibili.}{Nota sulle curve eccezionali riducibili}

Quando si trasforma una superficie $F$ in un’altra $\Phi$ per mezzo di un sistema lineare $|C|$ che abbia su $F$ dei punti base distinti $O,O_1,O_2,\ldots$ le curve eccezionali che rispondono a questi punti, e che sono in pari tempo fondamentali per lo stesso sistema $|L|$ (trasformato delle sezioni piane di $F$), sono curve irriducibili fra loro sconnesse. Ma che cosa accade quando i punti $O,O_1,O_2,\ldots$ diventano infinitamente vicini?

Pongasi che i detti punti $O,O_1,O_2,\ldots$ abbiano per $|C|$ certe molteplicità $i,i_1,i_2,\ldots$ dove sia $i>i_1>i_2\ldots$ e le differenze $i-i_1,\ i_1-i_2,\ldots$ sieno grandi quanto occorre. A codesti punti rispondono in generale su $\Phi$ delle curve eccezionali, $\Omega,\Omega_1,\Omega_2,\ldots$ risp. degli ordini $i,i_1,i_2,\ldots$. Ma se il punto $O_1$ diventa infinitamente vicino ad $O$, la curva $\Omega$ d’ordine $i$ viene a spezzarsi in due parti $\omega$ e $\omega_1(=\Omega_1)$, la prima, d’ordine $i-i_1$, corrispondente all’intorno del punto $O$ privato di $O_1$ e la seconda, d’ordine $i_1$, limite della curva eccezionale corrispondente ad $O_1$.

In generale se più punti $O_1O_2\ldots$ diventano infinitamente vicini ad un punto proprio $O$, succedendosi su uno o più rami, lineari o superlineari, la curva eccezionale che risponde al punto $O$ si spezzerà in più parti fra loro connesse, comprendenti le curve eccezionali che nascono dai punti successivi. Si può precisare la cosa riferendoci al caso caratteristico in cui $O,O_1,O_2,\ldots$ si succedano sopra un unico ramo, e incominciando dagli esempi più semplici. Se $O,O_1,O_2,\ldots,O_s$ si succedono sopra un ramo lineare, la curva eccezionale d’ordine $i$ che risponde ad $O$ diventa una curva composta d’ordine $(i-i_1)+(i_1-i_2)+\ldots+(i_{s-1}-i_s)+i_s$:
\[ \Omega=\omega+\omega_1+\omega_2+\ldots+\omega_s, \] mentre le curve nascenti da $O_1O_2\ldots$ diventano
\[ \begin{aligned} \Omega_1&=\omega_1+\omega_2+\ldots+\omega_3\Sic{16}\\ \ldotp\quad&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\\ \Omega_{s-1}&=\omega_{s-1}+\omega_s\\ \Omega_s&=\omega_s. \end{aligned} \] \Pg{38}E, secondo il principio di continuità, queste curve composte dovranno ritenersi come curve eccezionali, laddove le parti di esse (ad es. $\omega_1\omega_2\ldots\omega_{s-1}$) non costituiranno \textit{intere} curve eccezionali, bensì soltanto \textit{componenti} di esse. Invero la componente $\omega$ si troverà in corrispondenza biunivoca, non già coll’intorno di $O$ (preso nella sua interezza), bensì con quest’intorno privato del punto $O_1$, e così $\omega_1$ si troverà in corrispondenza coll’intorno di $O_1$ privato del punto $O_2$, ecc. Potremo passare dalla superficie $F$ alla $\Phi$ mediante più trasformazioni successive da $F$ a $F_1$, da $F_1$ a $F_2$, $\ldots$, da $F_{s-1}$ a $F_s=\Phi$; la prima di queste trasformazioni muterà $O$ in una curva $\omega$, la seconda muterà un punto $O_1$ di $\omega$ in una curva $\omega_1$, la terza muterà un punto $O_2$ di $\omega_1$ (diverso dal punto comune ad $\omega$ e $\omega_1$) in una curva $\omega_2$, ecc. Perciò ciascuna $\omega_i$ (per $i<s$) si troverà connessa in un punto colla successiva $\omega_{i+1}$ e il suo grado (che è $-1$ sopra $F_i$) diventerà $-1-1=-2$ sopra $F_{i+1}$ e su $\Phi$. Per conseguenza la \textit{curva eccezionale composta} $\Omega=\omega+\omega_1+\ldots+\omega_s$, corrispondente ad una serie di \textit{punti} $O\,O_1\ldots O_s$ \textit{infinitamente vicini, succedentisi su un ramo lineare}, avrà il \textit{genere}
\[ \varrho=0+0+\ldots+0+(s-1)-(s-1)=0 \] e il \textit{grado}
\[ \nu=-2-2\ldots-2-1+2(s-1)=-1. \] Insomma si ritrovano così i caratteri delle curve eccezionali irriducibili di cui le curve composte $\Omega,\Omega_1,\Omega_2,\ldots,\Omega_s$ appariscono come curve limiti.

Questa coincidenza di caratteri dovrà prodursi ancora quando i punti $O,O_1,O_2,\ldots,O_s$ vengano a succedersi sopra un ramo superlineare, ma nella definizione delle curve limiti andiamo incontro ad una sorpresa: le componenti delle curve $\Omega_i$ diventano in generale curve multiple!

Riferiamoci, per semplicità, al caso di tre punti $O,O_1,O_2$, succedentisi sopra un ramo cuspidale: questo caso si può trattare ritenendo il ramo cuspidale come limite di un ramo lineare, dove $O_2$, variabile nell’intorno di $O_1$, assuma la posizione del suo punto satellite. Qui appare che la curva d’ordine $i-i_1$, trasformata dell’intorno di $O$ (privato di $O_1$), viene a ridursi ad una curva $\omega$ d’ordine $i-i_1-i_2$ e alla curva $\omega_2$, d’ordine $i_2$, rispondente all’intorno di $O_2$; per conseguenza quest’ultima curva viene a comparire due volte in
\[ \omega+\omega_1+2\omega_2. \]

Per comprendere più chiaramente le ragioni di ciò che qui accade si effettuino tre trasformazioni successive della superficie $F$, \Pg{39}mutando anzitutto $O$ in $\omega$, e poi ancora un punto $O_1$ di $\omega$ in $\omega_1$, e finalmente il punto $O_2$ comune ad $\omega$ e $\omega_1$ in $\omega_2$: la posizione del punto $O_2$ così definita risponde al punto satellite di $O_1$ sopra la superficie $F$. Ma poichè $O_2$ è punto doppio per la curva $\omega+\omega_1$, la curva eccezionale trasformata $\omega_1\Sic{17}$ dovrà contarsi come doppia, in accordo a ciò che si è detto innanzi. Le molteplicità delle curve eccezionali composte che rispondono ai punti successivi di un ramo superlineare sono state determinate da \textsc{E.\Sic{18} Barber} e \textsc{O.~Zariski}\Note{1}{s029R-1}{\textsc{Barber} e \textsc{Zariski}, l. c. Ann.\Sic{19} Journ. of Math., 1935.}, rilevando anche l’ordine delle connessioni di queste curve e illustrando così, sotto un nuovo aspetto, la teoria delle singolarità di \textsc{Enriques}\NoteMark{2}{s029R-2}\Sic{20}. Noi ci limiteremo a riportare la regola generale seguente: \textit{la curva eccezionale composta $\Omega$, che risponde ad una serie di punti $O_1,\ldots,O_s$ infinitamente vicini ad un punto proprio $O$, succedentisi sopra un ramo superlineare, comprende $s+1$ componenti, e la componente $\omega_i^{h_i}$, che occupa il posto $i$, vi figura colla molteplicità $h_i$ eguale all’ordine minimo del ramo uscente da $O$\Note{2}{s029R-2}{Quando si parla di un ramo uscente dal punto $O_1$ (ovvero da $O_2$ ecc.) s’intende di aver prima eseguita la trasformazione che muta $O_1$ in un punto proprio.} che contiene gli $i$ punti $O_1,O_2,\ldots,O_i$.} \NP{} La stessa regola si applica alle curve eccezionali composte $\Omega_1,\Omega_2,\ldots,\Omega_s$\Note{3}{s029R-3}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni ecc.}, Libro I\Sic{21}, vol.~II.}. Inoltre la curva $\omega_i$ viene \textit{connessa}, non sempre alla successiva $\omega_{i+1}$, bensì ---~in generale~--- alla curva $\omega_{i+t}$ \textit{che le succede dopo $t$ posti}, in corrispondenza alla circostanza che \textit{i punti $O_{i+1}\ldots O_{i+t}$ siano prossimi ad $O_i$} (come risulta anche evidente dall’ispezione dello schema grafico del ramo $O_{i+1}\ldots O_{i+t}$). Aggiungasi che la detta curva $\omega_i$ riesce di \textit{grado} $-1-t$, come appare da ciò che essa rappresenta l’intorno di un punto $O_i$ da cui sono tolti $t$ punti prossimi. Tenuto conto delle molteplicità che spettano alle curve $\omega_i$ in $\Omega_i$, le curve eccezionali composte $\Omega,\Omega_1,\ldots,\Omega_s$ risultano sempre di grado $\nu=-1$ e di genere $\varrho=0$ come le curve eccezionali irriducibili di cui sono limiti.

Infine rileveremo che l’insieme delle curve eccezionali irriducibili sconnesse fra loro, di cui qui si considera il limite in seguito all’avvicinarsi di $O_1,O_2,\ldots$ ad $O$, tende ad una curva
\[ \Omega+\Omega_1+\ldots+\Omega_s \] che risulta composta con le $\omega,\omega_1,\omega_2,\ldots,\omega_s$, contate ciascuna con una molteplicità che è la somma delle molteplicità che essa possiede per riguardo alle $\Omega_i$ di cui fa parte. Vedremo più avanti il significato di quest’osservazione.

\Opens{40}%
\Sec{sec.I.13}{13}{Serie caratteristica virtuale.}{Serie caratteristica virtuale}

Abbiamo spiegato come si determinino i caratteri virtuali, e in particolare il grado $n$ di una curva $C$ tracciata sopra la superficie $F$ anche se questa sia una \textit{curva isolata}, non contenuta in un sistema $|C|$ di dimensione $r>0$. Il procedimento che conduce a valutare $n$\Note{1}{s030L-1}{Cfr.~\textsc{F.~Enriques}, \textit{Introduzione ecc.}, 1896: nn. 15 e 16.}, conduce altresì a definire, per $n>0$, la serie caratteristica di $C$, anche indipendentemente dalla circostanza che essa appartenga ad un sistema più ampio\Note{2}{s030L-2}{\textsc{F.~Severi}, \textit{Osservazioni sui sistemi continui di curve.} Atti Acc. Torino, 1904.}.

Infatti si associ a $C$ un sistema lineare irriducibile $|K|$, tale che $|C+K|$ riesca irriducibile: la serie caratteristica di $C$ verrà definita dalle curve di $|C+K|$ che passano per le intersezioni di una $C$ con una $K$. Questa serie invero riesce indipendente dalla scelta di $|K|$, come si vede paragonando le serie definite in relazione a due sistemi $|C+K|$ e $|C+L|$ ed al sistema $|C+K+L|$. Si noti che, come avremo occasione di spiegare nel seguito, sarà sempre lecito scegliere $|K|$ in modo che le curve di $|C+K|$ seghino sopra $C$ una serie completa, e così si ottenga sulla $C$ la intera \textit{serie caratteristica virtuale}.

L’importanza di questa serie si manifesta sopratutto nello studio dei sistemi continui di curve $C$ non costituiti di curve equivalenti; allora la serie caratteristica virtuale della $C$ viene segata (tutta o in parte) dalle curve del sistema ad essa infinitamente vicine. \NP{} \textsc{Nota.} -- In questa maniera la serie caratteristica di una $C$ appartenente ad un sistema continuo si è presentata implicitamente a \textsc{G.~Castelnuovo}, siccome appare da una sua comunicazione epistolare ad \textsc{Enriques}\Note{3}{s030L-3}{Cfr.~Rendic. Circolo Matematico di Palermo, 25 dic. 1898 (n.~4).}. In seguito il \textsc{Castelnuovo} stesso ebbe a rilevare esplicitamente il significato di essa, in rapporto alla superficie (iperellittica) che rappresenta le coppie di punti di una curva del genere due, e attrasse su tale esempio l’attenzione di \textsc{Severi}; che fu indotto quindi alla definizione esposta innanzi, siccome egli stesso accenna in una nota a piè della prima pagina del suo lavoro.

\Opens{41}\Chapter{6}{II}{SISTEMI COVARIANTI E INVARIANTI}{Sistemi covarianti e invarianti}

\Sec{sec.II.1}{1}{Curve jacobiane.}{Curve jacobiane}

Sopra la superficie $F$, che possiamo supporre priva di qualsiasi singolarità in un iperspazio, consideriamo un sistema lineare irriducibile $|C|$ di dimensione 2, cioè una \textit{rete}. Il luogo dei punti della superficie che sono doppi per una curva della rete, è una linea algebrica $C_j$, che diremo \textit{jacobiana} della rete. La $C_j$ si può anche definire come luogo dei punti di contatto di due curve della rete; infatti il fascio da queste determinato contiene una curva che ha un punto doppio nel punto di contatto. Nel piano la jacobiana di una rete di curve dell’ordine $n\ (>1)$ è una curva dell’ordine $3n-3$; ed un punto base $i$-plo della rete ha in generale per questa la molteplicità $3i-1$; così un punto base semplice $O$ è, in generale, doppio per la jacobiana, ma se le curve della rete hanno in $O$ una tangente fissa la jacobiana ha in essa un punto triplo, con quella tangente fissa\Note{1}{s030R-1}{Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro III, vol.~II, cap.~I, \S~5.}. Queste proprietà si conservano inalterate anche per le reti date sopra una qualunque superficie $F$, giacchè la determinazione delle molteplicità d’un punto base $O$ per la jacobiana di una rete $|C|$ dipende soltanto dai caratteri differenziali delle curve $C$ considerate e della superficie che le contiene, la quale, in un ordine d’approssimazione grande quanto si vuole, si può approssimare con un paraboloide osculatore nel punto $O$, che a sua volta si lascia rappresentare punto per punto sul piano. Per le curve jacobiane delle reti estratte da un più ampio sistema lineare $|C|$ sussiste il seguente teorema:

\textit{Le jacobiane delle reti contenute in un medesimo sistema lineare irriducibile $|C|$ di dimensione $r>2$ sono equivalenti.}

Estragghiamo da $|C|$ due reti qualsiansi e confrontiamo le loro jacobiane, supponendo anzitutto che le due reti abbiano a comune \Pg{42}un fascio, e perciò appartengano insieme ad un sistema lineare $\infty^3$\Note{1}{s031L-1}{Questo sistema viene determinato dal fascio comune e da due curve prese rispettivamente nelle due reti, fuori di esso.}. Un punto generico $P$ della superficie $F$ è doppio per una curva $\overline{C}$ del sistema $\infty^3$ anzidetto, e la $\overline{C}$, insieme col fascio comune alle due reti, determina una rete di curve $C$ la cui jacobiana passa per $P$. Si vede in tal guisa che le jacobiane delle $\infty^1$ reti di curve $C$ contenute nel sistema $\infty^3$ ed aventi un fascio comune, formano un fascio (per ogni punto di $F$ ne passa una); ma questo fascio è certo lineare perchè è razionale, trovandosi in corrispondenza biunivoca col fascio delle reti di un sistema lineare $\infty^3$ che hanno a comune un fascio\Note{2}{s031L-2}{Insieme da assimilarsi ad un fascio di piani dello $S_3$.}. Ora se si assumono entro $|C|$ (supposto di dimensione $r>3$) due reti di curve aventi a comune una curva $\overline{C}$, si può costruire una rete ausiliaria che contenga $\overline{C}$ ed abbia un fascio a comune con ciascuna delle due reti: la jacobiana della rete ausiliaria risulterà equivalente alla jacobiana delle due reti; e, per la proprietà transitiva dell’equivalenza, queste saranno dunque equivalenti fra loro.

Infine se si hanno entro $|C|$ due reti senza curva comune (il sistema $|C|$ avendo la dimensione $r>4$), si potranno paragonare le loro jacobiane costruendo una rete ausiliaria che abbia a comune una curva con ciascuna di esse. Le jacobiane delle due reti risulteranno quindi equivalenti, c. d. d.

\Sec{sec.II.2}{2}{Sistema jacobiano.}{Sistema jacobiano}

Da ciò che si è dimostrato innanzi segue che:

\textit{Le jacobiane delle reti di curve contenute in un sistema lineare irriducibile $|C|$ sopra la superficie $F$ appartengono ad un medesimo sistema lineare completo che si dirà il sistema jacobiano $|C_j|$ di $|C|$.} La dimensione di $|C|$ viene supposta per ora $\geq 2$.

La definizione che precede è senz’altro perfetta quando il sistema $|C|$ non abbia punti base, dove s’intenda che il sistema delle jacobiane $C_j$ dovrà completarsi senza l’imposizione di alcun punto base. Se invece $|C|$ abbia un \textit{punto base $i$-plo}, s’intenderà che questo venga assegnato come \textit{punto di molteplicità $3i-1$} al sistema completo $|C_j|$, poichè, come abbiamo detto, $3i-1$ è in generale la molteplicità della jacobiana di una rete contenuta in $|C|$.

Ciò vale anche se i punti base sono infinitamente vicini, così, per esempio, se $|C|$ possiede un punto base semplice con la tangente fissa, cioè due punti base semplici $O,O_1$, infinitamente vicini, \Pg{43}le jacobiane delle reti contenute in esso avranno effettivamente in $O$ un punto triplo con la tangente fissa $OO_1$\Note{1}{s031R-1}{Cfr.~\S~1.}, ma il sistema di queste curve sarà contenuto generalmente in un sistema più ampio con due punti base doppi $O$ e $O_1$, che costituirà il nostro sistema jacobiano completo $|C_j|$. Se anche l’ampliamento non sia effettivamente possibile, la singolarità costituita da un punto triplo e da un punto semplice infinitamente vicino dovrà ritenersi virtualmente come costituita dai due punti doppi $O$ ed $O_1$. Abbiamo supposto sin qui che il sistema $|C|$ fosse irriducibile, ma è chiaro come la definizione debba estendersi al caso in cui $|C|$ contenga una parte fissa $K$ (che supporremo semplice). Qui ogni punto della $K$ appare come un punto base con tangente fissa per una rete qualunque contenuta in $|C|$, perciò la curva $K$ si staccherà 3 volte dalle jacobiane di tutte le reti contenute in $|C|$. Essa dovrà aggiungersi 3 volte a codeste jacobiane e il sistema riducibile così definito sarà contenuto in generale nel più ampio sistema irriducibile completo $|C_j|$. \NP{} A dir vero viene così dimostrato che la $K$ si stacca \textit{almeno} tre volte dalle jacobiane delle reti di $|C|$. Per riconoscere che di fatto non si stacca più di tre volte, si potrà ricondurre la cosa dalla superficie al piano sostituendo ad $F$ un conveniente paraboloide osculatore in un punto della curva $K$ o anche una superficie razionale che abbia un contatto assai elevato con la $F$ lungo tutta la curva $K$\Note{2}{s031R-2}{Cfr.~\textsc{Enriques-Chisini}, Libro XV\Sic{22}, cap.~IV, \S~39, vol.~II, pag.~634 e seg.}. Si riconosce così che una curva $K$ la quale si aggiunga come \textit{componente fissa} di una \textit{rete} di curve irriducibili $C$, figura \textit{tre volte nella jacobiana} di questa rete; essa non può comparirvi più di 3 volte, a meno che non sia una parte della jacobiana di $|C|$.

\textsc{Nota.} -- Si può dare una verifica analitica diretta del teorema a cui siamo pervenuti. Per far ciò occorre sapere come un sistema lineare completo venga segato sopra una superficie $F$ (con singolarità normali) dello spazio ordinario, cioè che «\,le superficie $\varphi$ aggiunte ad $f$, ossia passanti semplicemente per la curva doppia di $f$, segano su $f$ sistemi completi\,»\Note{3}{s031R-3}{Cfr. la nota al \S~4 e il cap.~III.}. Per semplicità di discorso supporremo che $f$ sia una superficie d’ordine $n$, affatto priva di singolarità, cosicchè le intersezioni complete di essa con la totalità delle superficie di un dato ordine $m$ formino un sistema completo.

Data su $f$ una rete di curve irriducibili $|C|$ che non siano intersezioni complete, a cui si aggiunga una componente fissa $K$, si può sempre supporre che la rete $|C|$ sia residua di una curva $L$ non contenente la $K$ come parte, in modo che le $C+L$ siano intersezioni \Pg{44}complete con superficie $\varphi_i$ d’ordine $m$. Quindi la rete $|K+C|$ è contenuta parzialmente nella rete rappresentata da un’equazione del tipo:
\[ \varphi(x_1x_2x_3x_4)[\lambda_1\varphi_1(x_1x_2x_3x_4)+\lambda_2\varphi_2(x_1x_2x_3x_4)+\lambda_3\varphi_3(x_1x_2x_3x_4)]=0, \] dove secondo le nostre ipotesi le $\varphi_1,\varphi_2,\varphi_3$, non si annulleranno simultaneamente sulla $K$, che invece fa parte della $\varphi=0$ il cui ordine verrà indicato con $s$. Ora si tratta di scrivere l’equazione della jacobiana della rete così rappresentata, e di riconoscere che la curva $\varphi=0$, ed in particolare la $K$ che ne costituisce una parte, figura in essa 3 volte come componente. I punti della jacobiana sono punti di contatto di una superficie del sistema segante la rete, e della $f$. Scrivendo le condizioni per il contatto si ottiene un sistema di equazioni lineari, per la cui compatibilità deve annullarsi il determinante
\[ D(x_1x_2x_3x_4)= \begin{vmatrix} \dfrac{\partial(\varphi\varphi_1)}{\partial x_1} & \dfrac{\partial(\varphi\varphi_2)}{\partial x_1} & \dfrac{\partial(\varphi\varphi_3)}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \dfrac{\partial(\varphi\varphi_1)}{\partial x_2} & \dfrac{\partial(\varphi\varphi_2)}{\partial x_2} & \dfrac{\partial(\varphi\varphi_3)}{\partial x_2} & \dfrac{\partial f}{\partial x_2} \\[11pt] \dfrac{\partial(\varphi\varphi_1)}{\partial x_3} & \dfrac{\partial(\varphi\varphi_2)}{\partial x_3} & \dfrac{\partial(\varphi\varphi_3)}{\partial x_3} & \dfrac{\partial f}{\partial x_3} \\[11pt] \dfrac{\partial(\varphi\varphi_1)}{\partial x_4} & \dfrac{\partial(\varphi\varphi_2)}{\partial x_4} & \dfrac{(\partial\varphi\varphi_3)}{\partial x_4}\Sic{23} & \dfrac{\partial f}{\partial x_4} \end{vmatrix} =0 \]

Ora dopo avere eseguite le derivate di $\varphi\varphi_1,\varphi\varphi_2,\varphi\varphi_3$, si è condotti a scomporre il determinante $D$ in una somma di determinanti: tralasciando quei determinanti che risultino identicamente nulli, gli altri presentano il fattore comune $\varphi^2$, tolto il quale rimangono quattro determinanti di cui uno contiene ancora il fattore $\varphi$. A noi occorre dimostrare che la somma degli altri 3 determinanti si annulla (semplicemente) nei punti della curva comune $\varphi=0$. Infatti questa somma si trasforma facilmente in un determinante unico. Scriviamo:
\begin{gather*} \Phi=\varphi_1
\begin{vmatrix} \dfrac{\partial\varphi}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \dfrac{\partial\varphi}{\partial x_2} & \dfrac{\partial\varphi_2}{\partial x_2} & \dfrac{\partial\varphi_3}{\partial x_2} & \dfrac{\partial f}{\partial x_2} \\[11pt] \dfrac{\partial\varphi}{\partial x_3} & \dfrac{\partial\varphi_2}{\partial x_3} & \dfrac{\partial\varphi_3}{\partial x_3} & \dfrac{\partial f}{\partial x_3} \\[11pt] \dfrac{\partial\varphi}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial f}{\partial x_4} \end{vmatrix} \\[12pt] \noalign{\PgRow{45}} +\varphi_2 \begin{vmatrix} \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_2} & \dfrac{\partial\varphi}{\partial x_2} & \dfrac{\partial\varphi_3}{\partial x_2} & \dfrac{\partial f}{\partial x_2} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_3} & \dfrac{\partial\varphi}{\partial x_3} & \dfrac{\partial\varphi_3}{\partial x_3} & \dfrac{\partial f}{\partial x_3} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial f}{\partial x_4} \end{vmatrix} \\[12pt] +\varphi_3 \begin{vmatrix} \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_2} & \dfrac{\partial\varphi_2}{\partial x_2} & \dfrac{\partial\varphi}{\partial x_2} & \dfrac{\partial f}{\partial x_2} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_3} & \dfrac{\partial\varphi_2}{\partial x_3} & \dfrac{\partial\varphi}{\partial x_3} & \dfrac{\partial f}{\partial x_3} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi}{\partial x_4} & \dfrac{\partial f}{\partial x_4} \end{vmatrix}; \end{gather*} scambiando nel primo determinante la $1^{\mathrm a}$ colonna con la $3^{\mathrm a}$ e nel secondo la $2^{\mathrm a}$ con la $3^{\mathrm a}$, tenuto conto dei segni, appare qui lo sviluppo del determinante del $5^{\mathrm o}$ ordine: \[ \Phi= \begin{vmatrix} \varphi_1 & \varphi_2 & \varphi_3 & 0 & 0 \\[11pt] \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial\varphi}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_2} & \dfrac{\partial\varphi_2}{\partial x_2} & \dfrac{\partial\varphi_3}{\partial x_2} & \dfrac{\partial\varphi}{\partial x_2} & \dfrac{\partial f}{\partial x_2} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_3} & \dfrac{\partial\varphi_2}{\partial x_3} & \dfrac{\partial\varphi_3}{\partial x_3} & \dfrac{\partial\varphi}{\partial x_3} & \dfrac{\partial f}{\partial x_3} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial\varphi}{\partial x_4} & \dfrac{\partial f}{\partial x_4} \end{vmatrix}. \]

Sottraendo alla $1^{\mathrm a}$ riga moltiplicata per $m$ la $2^{\mathrm a}$ moltiplicata per $x_1$, la $3^{\mathrm a}$ per $x_2$, la $4^{\mathrm a}$ per $x_3$, la $5^{\mathrm a}$ per $x_4$ col tener conto del teorema d’Eulero, si potrà sostituire ad essa la
\[ 0,\ 0,\ 0,\ -s\varphi,\ -nf \] poichè con $n,m,s$ abbiamo designato rispettivamente gli ordini di $f$, delle $\varphi_i$ e della $\varphi$.

È chiaro che il determinante in cui figura questa linea si annulla quando siano simultaneamente $\varphi=0$ e $f=0$, perchè annullandosi codesti termini la prima riga diventa identicamente nulla, c. d. d.

\leavevmode \Pg{46}Aggiungiamo che la $K$ non può staccarsi più di tre volte dalla jacobiana della rete; o almeno, se ciò accade, la $K$ fa parte della jacobiana della rete spogliata della parte fissa $K$. \NP{} Infatti un successivo staccamento di $K$ dipenderebbe da un contatto fra la superficie $f$ e la $\Phi$ lungo tutta la curva $K$. Ora supponiamo che in un punto $P$ di questa curva coincidano i piani tangenti alla $f$ ed alla $\Phi$. Dovrà aversi
\[ \varrho\frac{\partial f}{\partial x_i}=\frac{\partial\Phi}{\partial x_i}, \qquad (i=1,2,3,4). \] Calcoliamoci la $\dfrac{\partial\Phi}{\partial x_i}$. Possiamo derivare per colonne; in tal modo la derivata verrà espressa come una somma di determinanti ottenuti sostituendo in una delle colonne le derivate rispetto a $x_i$. Ora è chiaro che trovandoci in un punto in cui $\varphi=0,f=0$, i determinanti che si ottengono derivando le prime tre colonne sono zero. Quindi resta:
\[ \begin{aligned} m\left(\frac{\partial\Phi}{\partial x_i}\right)_P &= \begin{vmatrix} 0 & 0 & 0 & -s\dfrac{\partial\varphi}{\partial x_i} & 0 \\[11pt] \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial^2\varphi}{\partial x_1\partial x_i} & \dfrac{\partial f}{\partial x_1} \\[11pt] \cdots & \cdots & \cdots & \cdots & \cdots \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial^2\varphi}{\partial x_4\partial x_i} & \dfrac{\partial f}{\partial x_4} \end{vmatrix} \\[12pt] &+ \begin{vmatrix} 0 & 0 & 0 & 0 & -n\dfrac{\partial f}{\partial x_i} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial\varphi}{\partial x_1} & \dfrac{\partial^2 f}{\partial x_1\partial x_i} \\[11pt] \cdots & \cdots & \cdots & \cdots & \cdots \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial\varphi}{\partial x_4} & \dfrac{\partial^2 f}{\partial x_4\partial x_i} \end{vmatrix}. \end{aligned} \]

Sviluppando i due determinanti secondo la prima riga si ha:
\begin{gather*} m\left(\frac{\partial\Phi}{\partial x_i}\right)_P =\varrho m\left(\frac{\partial f}{\partial x_i}\right)_P \\[ 10pt] =s\frac{\partial\varphi}{\partial x_i} \begin{vmatrix} \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \cdots & \cdots & \cdots & \cdots \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial f}{\partial x_4} \end{vmatrix}\;+\Sic{24} \\[10pt] \noalign{\PgRow{47}} -n\frac{\partial f}{\partial x_i} \begin{vmatrix} \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial\varphi}{\partial x_1} \\[11pt] \cdots & \cdots & \cdots & \cdots \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial\varphi}{\partial x_4} \end{vmatrix} \qquad (i=1,2,3,4). \end{gather*} Indicando brevemente il primo determinante del secondo membro con $A$, il secondo con $B$, questa equazione si può scrivere \[ m\varrho\frac{\partial f}{\partial x_i} =s\frac{\partial\varphi}{\partial x_i}A -n\frac{\partial f}{\partial x_i}B, \qquad (i=1,2,3,4), \] che a priori offre due possibilità:

1) $\dfrac{\partial f}{\partial x_i}=\lambda\dfrac{\partial\varphi}{\partial x_i}$, ossia le superficie $f=0$ e $\varphi=0$ si toccano, ciò che è contro le ipotesi; ovvero

2) $A=0$ e allora, come si riconosce subito dalla struttura del determinante $A$, il punto $P$ si trova sulla jacobiana della rete.

Il procedimento algebrico che qui abbiamo sviluppato si lascia illustrare da alcune semplici considerazioni geometriche che ci limiteremo ad accennare, riferendoci al caso più semplice in cui la $f$ sia una superficie d’ordine $n$ priva di singolarità nello spazio ordinario, le $\varphi_1,\varphi_2,\varphi_3$ siano tre superficie linearmente indipendenti d’ordine $m>n$ e la $\varphi$ sia una superficie d’ordine $s$.

Osserviamo che la superficie $f$ presa insieme con una superficie $\psi$ d’ordine $m-n$ si può combinare linearmente con le $\varphi_1,\varphi_2,\varphi_3$; si costruirà quindi la superficie jacobiana del sistema lineare $\infty^3$ così determinato, cioè il luogo dei punti doppi delle superficie del sistema, che sarà una superficie $D$ d’ordine $(4m-4)$\Note{1}{s033R-1}{Si ha qui un’estensione immediata della jacobiana di una rete di curve piane. Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro III, cap.~I, \S~5, vol.~II, pag.~31.}. Ora la $D$ segherà $f$ in una curva d’ordine $(4m-4)n$ che riuscirà composta della jacobiana della rete delle curve $|C|$ segate da
\[ \lambda_1\varphi_1+\lambda_2\varphi_2+\lambda_3\varphi_3=0 \] e della curva $L$ intersezione di $f$ e $\psi$; siccome quest’ultima è d’ordine $n(m-n)$, così la jacobiana della rete $|C|$ risulterà d’ordine $n(3m+n-4)$.

Ciò posto si aggiunga alla rete
\[ \lambda_1\varphi_1+\lambda_2\varphi_2+\lambda_3\varphi_3=0 \] una superficie $\varphi$ d’ordine $s$, secante $f$ in una curva $K$ d’ordine $ns$; aggiungendo la $\varphi$ anche ad $f$ si avrà un sistema lineare $\infty^3$ di \Pg{48}superficie d’ordine $m+s$ in cui la $\varphi$ figura come parte fissa. Perciò questa $\varphi$ si staccherà 4 volte dalla jacobiana $D$ del sistema; la sua intersezione con $f$ (d’ordine $ns$), figurerà una volta nella curva intersezione di $f$ con $\psi+\varphi$, e quindi comparirà 3 volte nella curva jacobiana della rete $|K+C|$, che è ora d’ordine
\[ n[3(m+s)+n-4]. \]

\Sec{sec.II.3}{3}{Teorema fondamentale.}{Teorema fondamentale}

Dalle osservazioni che precedono segue il

\textsc{Teorema fondamentale:} \textit{Dati sopra la superficie $F$ due sistemi lineari irriducibili $|C|$ ed $|L|$, che supponiamo sempre virtualmente privi di punti base e di dimensione non minore di $2$, il sistema jacobiano $|C+L|_j$ della loro somma viene espresso da}
\[ |C+L|_j=|C_j+3L|=|3C+L_j|. \]

Infatti nel sistema $|C+L|$ è contenuto il sistema $|C|+L$ con una curva fissa $L$, ed il sistema $C+|L|$ con una curva fissa $C$, i cui sistemi jacobiani completi sono rispettivamente i sistemi
\[ |C_j+3L|\quad\text{ed}\quad |L_j+3C|, \] che coincidono dunque nel sistema $|C+L|_j$.

In base al teorema fondamentale si può definire ora il sistema completo jacobiano di un sistema lineare $|C|$ che abbia meno di due dimensioni, riducendosi dunque ad un fascio, od anche ad una curva isolata $C$. Invero basterà sommare alla $C$ un sistema ausiliario $|L|$, $\infty^2$ almeno, ed assumere
\[ |C_j|=|3C+L_j-3L|. \]

Il teorema fondamentale si estende così agli jacobiani di sistemi lineari comunque riducibili. Occorre soltanto un’avvertenza relativa al caso in cui si considerino sistemi lineari $|C|$ ed $|L|$ con \textit{punti base assegnati} sopra la superficie $F$. Se $|C|$ possiede un punto base $i$-plo $O$ che non sia base per $|L|$, ed $|L|$ possiede un punto base $s$-plo $O'$ che non sia base per $|C|$, il sistema jacobiano $|C+L|_j$ avrà in $O$ la molteplicità (virtuale) $3i-1$, ed in $O'$ la molteplicità $3s-1$, ed invece $O$ avrà la molteplicità $3i$ per $|3C+L_j|$ ed $O'$ la molteplicità $3s$ per $|3L+C_j|$; quindi l’equivalenza tra i due sistemi $|C_j+3L|$ e $|3C+L_j|$ sussisterà soltanto quando si aggiungano ai due sistemi rispettivamente gli intorni dei punti $O$ ed $O'$\Sic{25}. Si avrà cioè:
\[ |3C+L_j+O|=|3L+C_j+O'|; \] \Pg{49}e l’equivalenza così precisata ha il senso che risulta dalle nostre convenzioni: quando si muti la superficie $F$, trasformando $O$ ed $O'$ in curve eccezionali, queste vanno sommate rispettivamente ai trasformati dei due sistemi $|C_j+3L|$ ed $|L_j+3C|$\Sic{26}.

Dopo di ciò ritorniamo al caso, cui generalmente ci riferiremo nel seguito, in cui si tratta di \textit{sistemi completi virtualmente privi di punti base} sopra la superficie $F$. L’equivalenza $|C_j+3L|=|L_j+3C|$ si può ricondurre alla \[ |C_j-3C|=|L_j-3L|=|K|, \] che in parole significa: \textit{se la jacobiana $|C_j|$ di un sistema $|C|$ contiene il triplo di questo, anche la jacobiana $|L_j|$ di un altro qualsiasi sistema $|L|$ conterrà il triplo di $|L|$ e il sistema $|K|$ ottenuto dalla sottrazione risulterà indipendente dal sistema da cui si parte.} Questo sistema $|K|$ si definirà come \textit{sistema canonico} (\textit{impuro}) della superficie $F$.

Ma l’equivalenza simbolica che abbiamo scritto non perde di significato se anche $|C_j|$ non contenga $|3C|$, cioè nell’ipotesi che il sistema differenza $|C_j-3C|$ abbia soltanto un’esistenza virtuale. In ogni caso il significato dell’equivalenza fra sistemi virtuali è dato qui dalla relazione che esprime il teorema fondamentale sugli jacobiani; non c’è che una semplice differenza di linguaggio.

Conviene anche ricondurre l’equivalenza dei sistemi virtuali sopra indicata ad una forma più semplice. Perciò si definirà il \textit{sistema lineare $|C'|$ aggiunto a $|C|$}, mediante la relazione
\[ |C'|=|C_j-2C|, \] avvertendo che $|C'|$ (a differenza di $|K|$) avrà in generale un’\textit{esistenza effettiva} per i sistemi $|C|$ tracciati sopra una superficie qualunque: ciò si verifica già nel piano per i sistemi lineari di curve d’ordine $m$ e di genere $\pi>0$, poichè le $C'$ sono allora le curve di ordine $m-3$ passanti $i-1$ volte per ogni punto base $i$-plo di $|C|$; e la cosa si verificherà nel seguito per i sistemi lineari il cui genere superi un certo limite.

Con l’introduzione del sistema aggiunto, il sistema canonico viene dato da:
\[ |K|=|C'-C|=|L'-L|\quad .\,.\,.\,. \] e l’equivalenza di sistemi effettivi o virtuali così espressa significa
\[ |C'+L|=|L'+C| \] che è la \textit{relazione fondamentale per i sistemi aggiunti} (privi di punt\Sic{27} base), semplice trasformata della relazione data di sopra per i sistemi jacobiani.

\Opens{50}%
\Sec{sec.II.4}{4}{Curve canoniche.}{Curve canoniche}

Abbiamo veduto come a partire da un sistema lineare $|C|$ dato sopra una superficie $F$ si costruisca il sistema lineare aggiunto $|C'|$ e quindi il sistema canonico $|K|=|C'-C|$ che potrà avere una esistenza effettiva o virtuale e si è riconosciuto che quest’ultimo sistema riesce indipendente dalla scelta del sistema $|C|$, supposto privo di punti base su $F$. Anche nel caso che $|C|$ possegga un punto base $i$-plo $O$ semplice per $F$, il sistema $|C'-C|$ potrà ritenersi ancora identico a $|K|$, se si prescinda dalla curva infinitesima costituente l’intorno di $O$, che, essendo $(i-1)$-plo per $|C'|$, dovrebbe sommarsi alle $K$. L’indipendenza di $|K|$ dalla scelta di $|C|$ significa che il sistema canonico $|K|$ ha significato invariante per trasformazioni birazionali della superficie.

Per spiegare meglio la cosa, si considerino due superficie dello spazio ordinario $F$ e $\Phi$, rispettivamente d’ordine $n$ e $m$, dotate di singolarità normali, e si supponga che fra di esse interceda una corrispondenza birazionale, aggiungendo dapprima l’ipotesi che questa non abbia punti fondamentali nè sull’una nè sull’altra superficie. Le sezioni piane della superficie $F$ formeranno un sistema lineare $|C|$ il cui trasformato non ha punti base su $\Phi$, e le sezioni piane $L$ di $\Phi$ formeranno del pari un sistema lineare su $\Phi$ il cui trasformato non ha punti base su $F$. Ora si potrà costruire il sistema canonico $|K|$ su $F$ sia a partire dal sistema $|C|$ delle sezioni piane, sia a partire dal sistema $|L|$, e si avrà
\[ |K|=|C'-C|=|L'-L|; \] lo stesso sistema si costruirà su $\Phi$, sia a partire dal sistema $|L|$ dalle\Sic{28} sezioni piane, sia a partire dal sistema $|C|$, avendosi ancora \[ |K|=|L'-L|=|C'-C|. \] Dunque le curve del sistema canonico $|K|$ costruite su $F$ a partire dal sistema delle sezioni piane, si trasformano nelle curve del sistema canonico di $\Phi$ costruito a partire dal sistema $|L|$ delle sezioni piane. Resta a vedere che cosa importi codesta costruzione.

Si può costruire sopra $F$ il sistema canonico, costruendo anzitutto il sistema jacobiano di $|C|$. A tale scopo osserveremo che una stella di sezioni piane di $F$, avente come centro un punto qualunque $O$ dello spazio, costituisce una rete la cui jacobiana è l’intersezione di $F$ con la superficie polare di $O$, d’ordine $n-1$, intersezione ulteriore di essa fuori della curva nodale.

Le jacobiane delle reti contenute nel sistema $|C|$ delle sezioni piane formeranno così un sistema lineare $\infty^3$ segato su $F$ dalle polari, fuori della curva nodale; ma questo sistema avrà come punti \Pg{51}base semplici i punti cuspidali sulla detta curva nodale. Che questi punti debbano essere ritenuti come «\,punti semplici\,» della superficie e perciò, secondo le nostre convenzioni, debbano esser tolti per ottenere il sistema jacobiano completo $|C_j|$, si può facilmente riconoscere. Invero, se ci riferiamo ad una superficie trasformata su cui la curva nodale di $F$ venga rappresentata dalla curva delle coppie neutre rispetto al sistema $|C|$, i punti cuspidali daranno su tale curva punti base di contatto per una rete di $C$ e quindi punti base doppi per un fascio di $C$: si tratta dunque di punti che appartengono semplicemente alle jacobiane di tutte le reti contenute nel sistema $\infty^3$ delle $C$.

Ciò posto, il sistema jacobiano completo $|C_j|$ privo, almeno virtualmente, di punti base, conterrà l’intero sistema delle curve sezioni di $F$ con le superficie di ordine $n-1$ passanti per la sua curva doppia (superficie \textit{aggiunte}). Se ora da queste superficie si tolgono 3 piani, avremo che le superficie d’ordine $n-4$ (supposte esistenti) passanti per la curva doppia di $F$, segano su $F$ curve canoniche.

In modo simile le superficie aggiunte d’ordine $m-4$, passanti per la curva doppia di $\Phi$, segheranno su $\Phi$ curve canoniche.

Quindi l’invarianza del sistema canonico per trasformazioni birazionali significherà che «\,le curve sezioni di $F$ con le superficie aggiunte d’ordine $n-4$, si mutano, per la trasformazione birazionale, in curve equivalenti alle sezioni di $\Phi$ con le sue superficie aggiunte d’ordine $m-4$\,».

Il teorema assume una forma più espressiva ove si anticipi un risultato che verrà stabilito nel seguente capitolo, cioè che «\,le superficie aggiunte di un ordine qualunque, e in particolare quelle di ordine $n-4$, segano sopra la superficie $F$ d’ordine $n$ un sistema lineare completo\,», cioè, in questo caso, l’intero sistema canonico $|K|$.

Avremo pertanto: \textit{le curve} (canoniche) \textit{intersezioni della superficie $F$ con le sue aggiunte d’ordine $n-4$} (fuori della curva nodale) \textit{si mutano, per una trasformazione birazionale, nelle sezioni di $\Phi$ con le sue superficie aggiunte d’ordine $m-4$.}

A dir vero si è supposto che la corrispondenza birazionale fra $F$ e $\Phi$ sia senza eccezioni, cioè che il sistema $|L|$ non abbia punti base su $F$, e $|C|$ non abbia punti base su $\Phi$. Ma se, per esempio, $|L|$ abbia un punto base $i$-plo $O$ sopra $F$, il teorema sussisterà ancora con questa modificazione, che: la \textit{curva eccezionale} $\omega$ corrispondente al punto $O$ di $F$ si sommerà alle trasformate delle $|K|$, figurando come \textit{parte fissa del sistema canonico impuro costituito dalle sezioni di $\Phi$ con le sue superficie aggiunte d’ordine $m-4$.}

\textsc{Nota.} -- Si è supposto che la $F$ e la $\Phi$ siano dotate soltanto di singolarità normali (cioè di curva doppia con punti tripli); ma il \Pg{52}teorema si estende anche se venga meno questa restrizione, purchè si definiscano le \textit{superficie aggiunte} ad una data in relazione alle singolarità più elevate che essa possegga. Basta qui accennare che una curva $i$-pla ordinaria di $F$ dovrà essere $(i-1)$-pla per le superficie aggiunte, ed un punto conico d’ordine $s$, fuori della curva multipla, dovrà avere in generale per codeste aggiunte la molteplicità $s-2$. Ma di ciò più avanti.

\Sec{sec.II.5}{5}{Proprietà delle curve canoniche.}{Proprietà delle curve canoniche}

Le curve canoniche sopra una superficie $F$ (dico le curve canoniche \textit{impure}, sezioni della $F$ d’ordine $n$ colle superficie aggiunte d’ordine $n-4$, fuori della curva doppia) godono di una proprietà che qui vogliamo esplicitamente riconoscere, e che, nelle condizioni più semplici, vale anche a caratterizzarle, siccome vedremo nel seguente capitolo.

Si consideri su $F$ un sistema lineare irriducibile privo di punti base, $|C|$, di dimensione $r\geq 2$, di genere $\pi$ e di grado $n$. La jacobiana di una rete di curve $C$ sega su una $C$ il gruppo dei $2n+2\pi-2$ punti doppi della $g_n^1$ caratteristica, e questo appartiene alla serie somma delle serie canonica e del doppio della $g_n^1$. Togliendo $2C$ da $|C_j|$, si avranno curve $C'$ aggiunte a $|C|$ secanti su $C$ gruppi canonici; e togliendo ancora una $C$ si avrà che le curve canoniche $K$ segano su $C$ gruppi residui della serie caratteristica.

Enunceremo dunque che:

\textit{Le curve aggiunte $C'$ segano sopra le curve del sistema $|C|$ gruppi canonici. Le curve canoniche $K$ segano sopra le curve $C$ gruppi residui della serie caratteristica.}

Segue di qui che le aggiunte $C'$ segano una curva $C$, di genere virtuale $\pi$ in $2\pi-2$ punti, e le curve canoniche $K$, effettive o virtuali, la segano in
\[ i=2\pi-2-n \] punti.

\textit{Questa eguaglianza sussiste per qualunque curva $C$, anche isolata, irriducibile o riducibile,} riferendoci sempre ai caratteri virtuali, definiti nel supposto che la $C$ non abbia punti base assegnati su $F$. Infatti si sommi alla $C$ una conveniente curva $L$ di genere $\varrho$ e grado $\nu$ che la incontri in $s$ punti, per modo che il sistema lineare completo $|C+L|$ sia irriducibile e di dimensione $>2$; basterà assumere come sistema $|L|$ il sistema segato dalle superficie d’ordine abbastanza alto passanti per $C$. Ora le curve $C'+L$ appartenenti al sistema $|(C+L)'|$ segheranno una $C+L$ in
\[ 2(\pi+\varrho+s-1)-2 \] \Pg{53}punti; togliendo le intersezioni di esse con $L$, che sono $2\varrho-2+s$, e poi le $s$ intersezioni con $L$, resulterà
\[ (CC')=2\pi-2. \] Similmente il numero virtuale delle intersezioni di $C$ e $K$ vale sempre $(CK)=2\pi-2-n$.

\textsc{Nota.} -- Aggiungiamo che per una curva irriducibile $C$, senza punti multipli su $F$, il gruppo segato su di essa da un’aggiunta $C'$ sarà sempre un gruppo canonico, e il gruppo segato da una $K$ sarà residuo della serie caratteristica (effettiva o virtuale). Basterà dimostrare l’asserto per una curva $C$ che faccia parte di una curva composta $C+L$, appartenente ad una rete irriducibile. Riprendendo il ragionamento fatto innanzi si troverà ora che una curva di
\[ |C_j|=|(C+L)_j-3L| \] sega su $C$ un gruppo appartenente alla serie somma della serie canonica e del doppio della serie caratteristica virtuale della $C$ stessa.

\Sec{sec.II.6}{6}{Genere superficiale e genere lineare.}{Genere superficiale e genere lineare}

L’invarianza del sistema canonico per trasformazioni birazionali della superficie porta che i caratteri di questo abbiano del pari un significato invariantivo rispetto a tali trasformazioni. Tuttavia occorre distinguere:

1) \textit{invarianti assoluti}, che non mutano per qualsiasi trasformazione, e

2) \textit{invarianti relativi} che conservano lo stesso valore per trasformazioni birazionali senza eccezione, ma si alterano per trasformazioni dotate di punti fondamentali, che mutino un punto (semplice) della superficie in una curva eccezionale dell’altra.

La dimensione del sistema canonico, o meglio il numero delle curve canoniche linearmente indipendenti, ci dà appunto un invariante assoluto, che dicesi \textit{genere geometrico superficiale} ($p$ o $p_g$), o semplicemente «\,genere\,», della superficie.

Quando si sia dimostrato che il sistema canonico completo viene segato sopra una superficie $F$ d’ordine $n$ dello spazio ordinario dalle sue aggiunte $\varphi_{n-4}$ d’ordine $n-4$ (cfr.~Cap.~III), si ha che il genere di una superficie generale d’ordine $n$ (che è il numero delle $\varphi_{n-4}$ linearmente indipendenti) vale
\[ p=\frac{(n-3)(n-2)(n-1)}{6}. \]

\leavevmode \Pg{54}Quindi il genere del piano, delle quadriche e delle superficie cubiche, varrà
\[ p=0. \] Ciò si verifica direttamente per il piano osservando che, in esso, il sistema $|C|$ delle curve generali d’ordine $n\geq 3$ contiene il suo aggiunto $|C'|$, costituito dalle curve d’ordine $n-3$; così, essendo $|C|$ più ampio di $|C'|$, non può accadere che $|C'|$ contenga $|C|$: $C'-C$ non ha esistenza effettiva, che vuol dire $p=0$.

Dall’essere nullo il genere del piano segue che tutte le \textit{superficie razionali} (rappresentabili punto per punto sul piano) hanno parimente il \textit{genere zero}. Fra queste ci sono appunto le quadriche e le cubiche (almeno quelle che non sono coni) dette innanzi.

Un’altra famiglia di superficie aventi il \textit{genere} (geometrico) \textit{nullo} sono \textit{le rigate}, e quindi anche le loro trasformate. L’asserzione si giustifica osservando che una generatrice di una rigata $F$ non può avere sistema aggiunto, poichè questo dovrebbe segare sulla generatrice la serie canonica. In generale il sistema $|C'|$ aggiunto ad un sistema lineare $|C|$ sopra la rigata non può contenere $|C|$ perchè le $C$ segando le generatrici in $n$ punti, le $C'$ le segano in $n-2$ punti (cfr.~Cap.~III, \S~3).

Ritornando alle superficie qualunque, di genere $p\geq 0$, il genere delle curve canoniche (effettive o virtuali) fornisce un invariante relativo, detto \textit{genere lineare} $p^{(1)}$ o anche genere lineare \textit{relativo}, che diminuisce di 1 per ogni punto della superficie $F$ che venga cambiato in una curva eccezionale e viceversa cresce di 1 per ogni curva eccezionale che si muti in un punto. Infatti abbiamo veduto che, quando un punto $O$ della superficie $F$ si muta in una curva eccezionale $\omega$ di $\Phi$, questa $\omega$ si aggiunge alle $\bar{K}$ trasformate delle curve canoniche $K$; ora una curva siffatta non è connessa colle dette $K$, cioè ha con esse un numero virtuale d’intersezioni nullo, poichè il punto $O$ non è ---~almeno virtualmente~--- punto base di $|K|$, non avendo il detto sistema $|K|$ alcun punto base assegnato sopra $F$. Pertanto sommando alle $\bar{K}$ la $\omega$ di genere zero e di grado $-1$, sconnessa con esse, il genere di codeste curve diminuisce di 1.

Qui si palesa l’opportunità di considerare, almeno per le superficie di genere $p>0$ dove il sistema canonico ha un’esistenza effettiva, accanto al genere lineare relativo $p^{(1)}$, anche il genere del \textit{sistema canonico puro}, spogliato delle sue componenti fisse eccezionali, che sarà poi il genere delle curve canoniche sopra una superficie trasformata priva di curve eccezionali, siccome verrà precisato nel seguente \S~7; otterremo così un invariante assoluto, che denomineremo \textit{genere lineare assoluto} della superficie data. Il suo valore sarà
\[ \bar{p}^{(1)}=p^{(1)}+\sigma \] \Pg{55}designando con $\sigma$ il numero delle curve eccezionali appartenenti alla superficie.

Ci riserviamo di precisare, nel prossimo paragrafo, che queste curve sono sempre curve eccezionali di 1\textsuperscript{a} specie (almeno per $p>0$) non connesse fra loro, esaminando in particolare il caso delle curve eccezionali riducibili.

Come il genere del sistema canonico anche il grado di esso fornisce un invariante relativo della superficie, che possiamo indicare con $p^{(2)}$. Quando, per una trasformazione della superficie $F$, viene a sommarsi alle $\bar{K}$ una curva eccezionale $\omega$ di grado $-1$ non connessa alle $K$, il $p^{(2)}$ diminuisce pure di 1. Ed anche qui, accanto al grado del sistema canonico impuro, possiamo definire il grado del sistema canonico puro, che costituirà un invariante assoluto, definito almeno per le superficie di genere $p>0$. Ma il $p^{(2)}$ non ci dà un nuovo carattere invariante in confronto al genere lineare. Infatti \textit{sussiste fra il genere e il grado del sistema canonico impuro la relazione} \[ p^{(2)}=p^{(1)}-1. \] Per dimostrarla basta osservare che il sistema aggiunto al sistema canonico $|K|$ è
\[ |K'|=|2K|; \] quindi il numero delle intersezioni di $K$ con $2K$ vale $2p^{(1)}-2$ e perciò
\[ (KK)=p^{(1)}-1. \] Nel caso $p>0$ (e in tutti i casi in cui si potranno definire i caratteri assoluti di cui si discorre, cioè quando la superficie sia trasformabile in altra priva di curve eccezionali) \textit{la relazione precedente sussiste ancora fra il genere e il grado del sistema canonico puro, che sono}
\[ p^{(1)}+\sigma\quad\text{e}\quad p^{(2)}+\sigma. \]

\textsc{Nota.} -- Risulterà più avanti che le sole superficie per cui non è possibile definire il genere lineare assoluto (riferendosi ad una trasformata priva di curve eccezionali) sono quelle che appartengono alla famiglia delle rigate (razionali o no). Tuttavia anche per queste si giunge a costruire un invariante assoluto, quale è dato~--- secondo \textsc{Castelnuovo}\Note{1}{s037R-1}{\textit{Sul genere lineare di una superficie e sulla classificazione a cui esso dà luogo.} Rendic. Acc. Lincei, vol.~VI, 1897. «\,Memorie scelte\,»; pag.~443.} -- dal massimo del genere lineare relativo, in confronto a tutte le possibili trasformate della superficie data.

Qui riesce opportuno di calcolare il genere lineare del piano e delle rigate irrazionali di genere $p$ ($>0$), che rispondono appunto a quel massimo.

\leavevmode \Pg{56}Il genere lineare del piano si calcolerà riferendosi ad un sistema lineare di quartiche piane $|C|$, di genere $\pi=3$ e di grado $n=16$: il genere $\pi'=0$ del sistema aggiunto, che è la rete delle rette, viene espresso dalla formula
\[ \pi'=\pi+p^{(1)}+2\pi-2-n-1. \] Facendo qui $\pi=3$, $n=16$, $\pi'=0$, si ricava che il genere lineare del piano vale
\[ p^{(1)}=10. \]

Passiamo a considerare una rigata d’ordine $m$ e di genere $p>0$. Il sistema doppio delle sezioni piane (segato dalle quadriche) ha il genere
\[ \pi=2p+m-1 \] e il grado
\[ n=4m. \]

Il sistema aggiunto ad esso è costituito da gruppi di $m+2p-2$ rette\Note{1}{s038L-1}{Ciò può verificarsi in varie guise; rimandiamo al Cap.~III.}, e quindi ha il genere
\[ \pi'=-(m+2p-2)+1=-m-2p+3. \]

Quindi dalla formula
\[ \pi'=\pi+p^{(1)}+2\pi-2-n-1, \] si ricava che: \textit{il genere lineare delle rigate di genere $p>0$} vale
\[ p^{(1)}=-8(p-1)+1. \]

\Sec{sec.II.7}{7}{Le curve eccezionali come parti fisse del sistema canonico.}{Le curve eccezionali come parti fisse del sistema canonico}

Giova ritornare a precisare in qualche punto ciò che si riferisce alle curve eccezionali appartenenti ad una superficie di genere $p>0$, e alla loro appartenenza, come parti fisse, al sistema canonico $|K|$.

Che una curva eccezionale di prima specie, $\omega$, sulla superficie $F$, appartenga come componente fissa al sistema $|K|$ risulta direttamente dal fatto che essa ha il genere $\varrho=0$ e il grado $\nu=-1$. Infatti la $\omega$ deve essere intersecata dalle $K$ in
\[ 2\varrho-2-\nu=-1 \] punti; siccome questo numero (virtuale) è negativo la $\omega$ deve far parte di ogni $K$. Si può dire di più: sulla superficie $F$, di genere $p>0$, non possono aversi due curve eccezionali irriducibili di prima specie connesse fra loro, cioè aventi qualche punto comune. Infatti, se \Pg{57}si abbiano due tali curve, $\omega$ e $\omega'$, di genere 0 e di grado $-1$, con $i(\geq 1)$ punti comuni, esse dovranno figurare come parti fisse, da contare un certo numero finito di volte, in tutte le curve canoniche $K$. Ma, se la prima si stacchi $r$ volte e la seconda $s$ volte, il numero delle intersezioni di $\omega$ e $\omega'$ colle curve residue varrà risp.
\[ \begin{aligned} (K\omega)-r(\omega\omega)-s(\omega\omega')&=-1+r-si,\\ (K\omega')-s(\omega'\omega')-r(\omega\omega')&=-1+s-ri. \end{aligned} \] Ora, di questi due numeri, la cui somma è negativa, uno almeno è negativo, sicchè la corrispondente curva, $\omega$ o $\omega'$, dovrebbe staccarsi ulteriormente dalle $K$, contro il supposto.

Collo stesso ragionamento si prova che la superficie $F$, di genere $p>0$, non può contenere una curva eccezionale di seconda specie $\omega$. All’uopo giova riferirci ad una superficie $\Phi$, trasformata di $F$, su cui la $\omega$ diventi una curva di grado $\nu\geq 0$, conservando sempre il genere $\varrho=0$. Su questa superficie la $\omega$ dovrà avere comune con una curva canonica $K$ il numero virtuale di punti
\[ 2\varrho-2-\nu=-2-\nu \] che è negativo; la $\omega$ si stacca dunque come parte fissa dalle $K$; ma dovrebbe staccarsi infinite volte, ciò che è assurdo. Invero se si supponga che si stacchi $s$ volte, il numero delle intersezioni colle curve residue varrà
\[ (K\omega)-s(\omega\omega)=-2-(s+1)\nu \] che è sempre un numero negativo.

Riassumeremo i risultati ottenuti enunciando il teorema:

\textit{Sopra una superficie di genere $p>0$, si può avere tutt’al più un numero finito di curve eccezionali irriducibili di prima specie, non connesse fra loro, e non si hanno mai curve eccezionali di seconda specie.}

Si avverta che quando si abbiano soltanto curve eccezionali di 1\textsuperscript{a} specie irriducibili, ciascuna di queste, $\omega$, si stacca semplicemente dal sistema canonico, restando fondamentale per il sistema residuo $|K-\omega|$. Tuttavia non si può escludere che la $\omega$ si stacchi ulteriormente da $|K-\omega|$, figurando due volte come parte fissa di $|K|$. Ciò significa che trasformando la $\omega$ in un punto $O$, questo risulterà un \textit{punto base comune} a tutte le curve del \textit{sistema canonico trasformato}. Siccome però questo punto base non è assegnato, deve ritenersi virtualmente inesistente, così anche la $\omega$ sulla superficie data dovrà ritenersi ancora come facente \textit{parte delle curve canoniche pure} che si ottengono staccando una volta le curve eccezionali che costituiscono parti fisse del \textit{sistema canonico impuro}. \NP{} \textsc{Nota I.} -- Una menzione particolare merita il caso in cui si abbiano \textit{curve eccezionali riducibili, provenienti da punti base infinitamente \Pg{58}vicini} di una superficie trasformata. Qui la\Sic{29} \textit{molteplicità delle curve eccezionali} come parti fisse del sistema canonico impuro si lasciano determinare in base al principio di continuità, giacchè sappiamo che il caso di cui si tratta nasce come limite quando i punti base di un sistema trasformante si avvicinino tra loro indefinitamente. Ricordando l’osservazione con cui si chiude il \S~12 del precedente Cap., rileviamo ora che essa ha il seguente significato: \textit{Ogni componente $\omega_i$ di una curva eccezionale riducibile} \[ \Omega=\omega+\omega_1+h_2\omega_2+\ldots+h_i\omega_i+\ldots+h_s\omega_s \] \textit{si stacca dal sistema canonico impuro tante volte quant’è la somma delle molteplicità con cui essa figura nelle curve eccezionali di cui fa parte}\Note{1}{s039L-1}{\textsc{A.~Franchetta}, \textit{Sulle curve eccezionali riducibili di prima specie.} Boll. dell’Unione Mat. It., Bologna, 1940.}.

Per esempio, se si ha una curva eccezionale composta di tre componenti, ciascuna connessa con la successiva, in corrispondenza a tre punti infinitamente vicini succedentisi sopra un ramo lineare, codeste componenti danno luogo a tre curve eccezionali composte \[ \omega+\omega_1+\omega_2,\qquad \omega_1+\omega_2,\qquad \omega_2; \] allora la $\omega$ figurerà come parte fissa semplice del sistema canonico $|K|$, la $\omega_1$ vi figurerà contata due volte, e la $\omega_2$ tre volte.

Se invece le tre componenti anzidette provengono da punti successivi sopra un ramo cuspidale (sicchè la $\omega$ e la $\omega_1$ siano connesse con la $\omega_2$ e non fra loro) si avranno tre curve eccezionali
\[ \omega+\omega_1+2\omega_2,\qquad \omega_1+\omega_2,\qquad \omega_2; \] quindi la $\omega$ figurerà ancora semplicemente come parte fissa del sistema canonico $|K|$, la $\omega_1$ vi figurerà doppiamente, e la $\omega_2$ come curva quadrupla.

Il teorema che una superficie $F$ di genere $p>0$ possiede in generale soltanto curve eccezionali di 1\textsuperscript{a} specie irriducibili non connesse fra loro, fa apparire evidente che la $F$ stessa potrà trasformarsi in altra superficie affatto priva di curve eccezionali, siccome \textsc{Enriques} ha indicato nella sua «\,Introduzione\,» del 1896. Ma la dimostrazione rigorosa di ciò si fa nel modo più semplice con \textsc{Castelnuovo-Enriques} (1901), ricorrendo al così detto teorema di Riemann-Roch per le superficie, in condizioni più larghe che comprendono (come già si è accennato) tutte le superficie non appartenenti alla famiglia delle rigate. E perciò ne rimandiamo a più avanti lo sviluppo. Qui vogliamo soltanto notare che il caso in cui si \Pg{59}abbia una curva eccezionale composta di $s$ parti, non dà luogo ad alcuna difficoltà, perchè una sua componente costituisce una curva eccezionale irriducibile, che potrà sempre eliminarsi, riducendosi così da $s$ ad $s-1$.

\textsc{Nota II.} -- Rileviamo più esplicitamente ciò che è incluso nella proprietà caratteristica delle curve canoniche di segare sopra una curva $C$ di grado $n$ e di genere $\pi$ un gruppo di $2\pi-2-n$ punti. Appunto per tale proprietà la differenza
\[ 2\pi-2-n \] (che è in generale positiva, ma che deve considerarsi anche se virtualmente negativa) appare un carattere additivo per i sistemi di curve $|C|$ sopra la superficie; e la proprietà additiva di essa si può riconoscere anche direttamente dalle formule che danno il grado e il genere delle curve composte, indipendentemente dal significato effettivo o virtuale che qui lo rende evidente. Ciò posto si può affermare che: \textit{Sopra una superficie di genere $p>0$ una curva irriducibile $C$ di grado $n$ e genere $\pi$ per cui}
\[ n>2\pi-2 \] \textit{può essere soltanto una curva eccezionale di prima specie:}
\[ \pi=0,\qquad n=-1. \] Infatti se $2\pi-2-n$ è minore di zero, la $C$ deve staccarsi da tutte le curve canoniche $K$; ma se si suppone che si stacchi $s$ volte, il numero delle intersezioni di $C$ con le curve residue sarà
\[ 2\pi-2-(s+1)n \] e perciò sempre negativo, a meno che sia $n=-1$, e di conseguenza $\pi=0$.

Questo teorema si estende al caso di curve comunque composte, osservando che una somma di caratteri negativi o nulli $n_i-(2\pi_i-2)$ non può mai dare un numero positivo. Ma si va incontro ad una analisi un po’ delicata nel caso delle curve eccezionali composte. Si evita la difficoltà riferendoci ad una superficie trasformata priva di curve eccezionali. Ecco il risultato: \textit{Sopra una superficie di genere $p>0$ non esistono curve (comunque composte) di genere $\pi$ e grado $n>2\pi-2$, all’infuori di quelle che si ottengono sommando a curve con $n\leq 2\pi-2$ delle curve eccezionali sconnesse} (aventi con esse un numero virtuale nullo di punti comuni).

In particolare si deduce che una curva eccezionale di prima specie, comunque composta, appartenente ad una superficie di genere $p>0$, \Pg{60}viene caratterizzata come «\,curva connessa di genere $\varrho=0$ e grado $\nu=-1$\,»\Note{1}{s040L-1}{Con una piccola restrizione, cioè escludendo il caso che la curva appartenga ad un fascio lineare di curve razionali (con qualche componente fissa), il teorema si estende a tutte le superficie ($p\geq 0$). Cfr.~\textsc{A.~Franchetta}, \textit{Sulla caratterizzazione delle curve eccezionali ecc.} Boll. Unione Mat. It., 1941.}.

\textsc{Esercizio.} -- Lo studioso è invitato a sciogliere il seguente paradosso: si parta da una superficie del 4\textsuperscript{o} ordine (di genere $p=1$) $F_4$ contenente una retta $a$; si considererà su $F_4$ una cubica $C$, sezione piana per $a$ e si eseguirà una trasformazione di $F_4$ in una superficie $\Phi$, per mezzo di un sistema lineare con un punto base $O$ sopra $C$. Avremo così, su $\Phi$ una curva ellittica $C$ cui viene sommata una curva eccezionale $\omega$ che la incontra in un punto. Ora si consideri la somma
\[ C+2\omega; \] essa è una curva di genere virtuale $\varrho=0$ e di grado $\nu=-1$, eppure non è una curva eccezionale!

\Sec{sec.II.8}{8}{Curve bicanoniche e pluricanoniche.}{Curve bicanoniche e pluricanoniche}

Abbiamo veduto che l’esistenza virtuale del sistema canonico
\[ |K|=|C'-C| \] costruito a partire da un sistema $|C|$ senza punti base sopra una superficie $F$, importa l’esistenza di caratteri numerici quali sono il $p^{(1)}$ e il $p^{(2)}$ che vengono definiti indipendentemente dall’esistenza effettiva di $|K|$. Ma la considerazione di un sistema canonico virtuale che non abbia esistenza effettiva assume un significato più concreto quando accada che il sistema inesistente dia luogo ad un doppio o ad un multiplo effettivamente esistenti che si lasciano definire direttamente dalla relazione
\[ |2K|=|2C'-2C| \] ovvero
\[ |iK|=|iC'-iC|, \] giacchè il teorema fondamentale per gli aggiunti dà in ogni caso
\[ |iC'-iC|=|iL'-iL|. \] Notiamo anche che il sistema bicanonico si può definire per sottrazione del sistema $|C|$ dal suo secondo aggiunto
\[ |(C+C')'|=|C+C''|=|2C'|;\qquad |2K|=|C''-C| \]

Il più semplice esempio di una superficie di genere $p=0$, cui appartiene una curva bicanonica (d’ordine zero), ed anche il primo \Pg{61}che si è presentato, viene offerto dalla superficie del sesto ordine $F_6$ che passa doppiamente per gli spigoli di un tetraedro, sulla quale avremo occasione di ritornare nel seguito. Le sezioni piane della $F_6$ sono sestiche $C$ di genere 4; le curve aggiunte ad esse sono sestiche gobbe $C'$ segate dalle superficie cubiche che passano semplicemente per gli spigoli del detto tetraedro; le curve $C$ e $C'$ sono disequivalenti; ma i loro doppi sono equivalenti, cioè
\[ |2C'|=|2C|; \] infatti il sistema completo $|2C|=|2C'|$ viene segato sopra $F_6$ dalle superficie del 6\textsuperscript{o} ordine, che hanno ugualmente come doppi gli spigoli del nostro tetraedro.

La $F_6$ non contiene curve eccezionali, ma se essa si trasformi in una superficie $\Phi$ per modo che un suo punto $O$ si muti in una curva $\omega$, la curva eccezionale $\omega$ contata due volte costituirà da sola la curva bicanonica di $\Phi$.

I caratteri del sistema bicanonico e similmente quelli dei sistemi pluricanonici forniscono degli invarianti della superficie $F$. Anzitutto la dimensione del sistema bicanonico, o meglio questa dimensione aumentata di un’unità, cioè il \textit{numero delle curve bicanoniche linearmente indipendenti}, costituisce un invariante assoluto che si denominerà il \textit{bigenere} $P=P_2$. Invece il genere e il grado del sistema bicanonico forniranno degli invarianti relativi della superficie. Ma è chiaro che questi caratteri si esprimeranno per mezzo del genere lineare (relativo) $p^{(1)}$.

Infatti, designando con $|K|$ il sistema canonico virtuale di genere $p^{(1)}$ e di grado $p^{(2)}=p^{(1)}-1$, il genere del sistema bicanonico $|2K|$ verrà dato da
\[ 2p^{(1)}+p^{(2)}-1=3p^{(1)}-2 \] e il suo grado sarà
\[ 4p^{(2)}=4(p^{(1)}-1). \]

In modo analogo il sistema $i$-canonico della superficie $F$, comunque abbiano o no esistenza effettiva i sistemi pluricanonici d’ordine inferiore, ci darà: un invariante assoluto che è lo $i$-genere $P_i$, cioè il numero delle curve $i$-canoniche linearmente indipendenti, e degli invarianti relativi che ne esprimono il genere e il grado. Ma questi dipendono dal genere lineare $p^{(1)}$ della superficie; precisamente il genere del sistema $i$-canonico vale
\[ \frac{i(i+1)}{2}(p^{(1)}-1)+1, \] e il suo grado
\[ i^2(p^{(1)}-1). \]

\leavevmode \Pg{62}Le considerazioni svolte nel paragrafo precedente intorno alle curve eccezionali sopra una superficie di genere $p>0$, si estendono ora alle superficie di genere $p=0$ il cui bigenere sia $P>0$, o, in generale, che abbiano un $P_i>0$. Infatti l’esistenza effettiva delle curve bicanoniche o $i$-canoniche di $|iK|=|K_i|$, porta sempre che una curva di genere $\pi$ e grado $n$ con $n>2\pi-2$ debba staccarsi come parte fissa dalle $K_i$. In particolare figureranno come parti fisse delle $K_i$ le curve eccezionali di prima specie, ciascuna contata in generale $i$ volte. E come nel caso $p>0$, non potranno esservi sopra la superficie che curve eccezionali di 1\textsuperscript{a} specie non connesse fra loro. Non ci soffermiamo a discorrere particolarmente delle curve eccezionali composte che non danno luogo ad osservazioni nuove.

Rileviamo soltanto che, in conseguenza di ciò che si è detto per le superficie con un plurigenere $P_i>0$ (anche quando sia $p=0$) risulterà sempre definito il \textit{genere lineare assoluto} che del resto vale $p^{(1)}+\sigma$, designando con $p^{(1)}$ il genere lineare relativo, e con $\sigma$ il numero delle curve eccezionali. D’altronde la superficie con $p=0$ e con qualche plurigenere diverso da zero, potrà trasformarsi in un’altra priva di curve eccezionali, e il genere lineare di questa ci darà appunto il genere lineare assoluto.

\par\begingroup\linespread{0.968}\selectfont
\Sec{sec.II.9}{9}{Nota storica.}{Nota storica}

Il genere di una superficie algebrica $F$ si è presentato per la prima volta ad \textsc{A.~Clebsch}\Note{1}{s041L-1}{\textit{\Lang{french}{Comptes-rendus de l’Académie des Sciences de Paris}}, 1868.} come «\,numero degli integrali doppi di prima specie (cioè sempre finiti) appartenenti ad $F$\,». Se si suppone la $F$ d’ordine $n$, nello spazio ordinario, gli integrandi algebrici di prima specie si formano a partire dalle superficie aggiunte $\varphi_{n-4}$, d’ordine $n-4$, come gli integrandi di prima specie di una curva piana d’ordine $n$ si formano a partire dalle curve aggiunte d’ordine $n-3$. Appare quindi che codeste $\varphi$ o meglio le curve (canoniche) sezioni di esse con $F$, fuori della curva doppia, hanno carattere invariante per trasformazioni birazionali della superficie. La loro invarianza ha ricevuto una prima dimostrazione algebrica da \textsc{M.~Noether}\Note{2}{s041L-2}{\textit{\Lang{ngerman}{Zur Theorie des eindeutigen Entsprechens algebraischer Gebilde.}} Math. Annalen Bd.~2 (1869), Bd.~8 (1874).}. Quindi lo stesso \textsc{Noether} ha notato che il sistema canonico $|K|$ fornisce, oltre il genere $p$ (dimensione aumentata di una unità) anche un secondo carattere invariante della superficie, che è il genere delle $K$, cioè il genere lineare $p^{(1)}$, definito almeno per $p>0$, e da lui designato come «\,Kurvengeschlecht\,» in opposizione \Pg{63}a «\,Flächengeschlecht\,». Quanto al grado $p^{(2)}$ del sistema canonico egli ha veduto che si esprime per il $p^{(1)}$ colla formula
\[ p^{(2)}=p^{(1)}-1, \] conseguenza della proprietà fondamentale delle $K$ di segare sulla curva generica d’un sistema lineare $|C|$ gruppi residui della serie caratteristica. La formula indicata, che \textsc{Noether} riteneva sempre valida per i caratteri effettivi, sussiste invero, senza eccezione, per i caratteri virtuali, definiti da \textsc{Enriques}.

\textsc{F.~Enriques}, riprendendo dopo un ventennio lo studio generale delle superficie algebriche dal punto di vista delle trasformazioni birazionali\Note{1}{s041R-1}{\textit{Ricerche di geometria sulle superficie algebriche.} Memorie della R. Accademia delle Scienze di Torino, 1893.}, si volge anzitutto a riconoscere fino a che punto la proprietà fondamentale delle curve canoniche $K$, supposta sussistere per rapporto ad un particolare sistema $|C|$, valga a caratterizzare le dette $K$: ciò avviene invero (salvo un’eccezione) se $|C|$ è un sistema lineare irriducibile $\infty^2$ almeno, privo di curve fondamentali proprie (abbassanti il genere delle curve residue). Da ciò l’autore trae una dimostrazione geometrica dell’invarianza delle $K$ rispetto a trasformazioni birazionali; una trasformazione birazionale della superficie venendo scomposta in trasformazioni successive, ciascuna delle quali conserva le sezioni piane d’una stella. Questi ed altri argomenti trattati nelle citate «\,Ricerche\,» (che avremo occasione di richiamare nel seguito), vengono ripresi da \textsc{F.~Enriques}, nella «\,\textit{Introduzione alla Geometria sopra le superficie algebriche}\,» del 1896\Note{2}{s041R-2}{Memorie della Società Italiana delle Scienze (detta dei XL) serie III, t.~X, 1896.}. Per quanto concerne il sistema canonico $|K|$ la cosa più importante è l’estensione del teorema d’invarianza al caso $p_g=0$, in cui $|K|$ non ha più effettiva esistenza. Già nelle «\,Ricerche\,» l’autore aveva considerato il sistema $|C'|$ \textit{aggiunto} ad un sistema $|C|$, che ---~per $p>0$~--- si presenta come la somma $|C'| = |C+K|$. Ora egli approfondisce lo studio di questo sistema indipendentemente dall’esistenza di $|K|$ (cioè per $p=0$). Le curve $C'$ aggiunte a $|C|$ sopra una superficie $F$ (come le curve d’ordine $n-3$ aggiunte ad una curva piana d’ordine $n$) segano su una $C$ generica gruppi canonici. Ma questa proprietà da sola non vale a caratterizzarle, se $|C|$ possegga delle curve fondamentali proprie; si riesce tuttavia a definirle in ogni caso, per modo che sia soddisfatta in ordine a due sistemi lineari qualsiansi (privi di punti base), la condizione funzionale \[ |C+D'|=|C'+D|. \]

\leavevmode \Pg{64}Questa \textit{proprietà fondamentale dell’aggiunzione} contiene in sè, per $p>0$, l’invarianza del sistema canonico:
\[ |K|=|C'-C|=|D'-D|, \] e costituisce la generalizzazione dello stesso teorema d’invarianza, che appare ancora significativo nel caso in cui $|K|$, definito come una differenza (e perciò a priori come \textit{virtuale}), non abbia una effettiva esistenza. Il significato di cui si tratta viene rilevato da \textsc{Enriques} sotto più aspetti:

1) La relazione fondamentale fra i sistemi aggiunti conduce a definire univocamente i \textit{caratteri virtuali} del sistema canonico $p^{(1)}$ e $p^{(2)}$, indipendentemente dalla sua esistenza; e fra di essi intercede, come si è detto, la relazione
\[ p^{(2)}=p^{(1)}-1. \]

2) Può accadere che, pur non essendo $|C|$ contenuto in $|C'|$, il doppio o un multiplo di esso $|sC|$ sia contenuto in $|sC'|$; vuol dire che \textit{una curva canonica virtuale, che non ha esistenza effettiva, può dar luogo ad un sistema multiplo effettivamente esistente.}

Abbiamo già accennato agli esempi che illustrano tale possibilità. Vedremo più avanti l’utilità che presentano, particolarmente nei problemi di classificazione, i nuovi caratteri dipendenti dalle dimensioni dei sistemi multipli del sistema canonico, cioè il \textit{bigenere} e i \textit{plurigeneri}.

Alla teoria degli invarianti così disegnata da \textsc{Enriques} doveva portare un notevole progresso metodologico l’idea, affacciatasi qualche anno dopo allo stesso autore\Note{1}{s042L-1}{Esposta in un corso di lezioni all’Università di Bologna dell’anno 1897-98. Cfr. il \textit{Programma} pubblicato nel Bollettino di bibliografia e storia delle Matematiche, n.~13 (1899). \NP{} Per le superficie cfr.~\textit{Intorno ai fondamenti della geometria sopra le superficie algebriche.} Atti Accademia di Torino, 37, pag.~19 (1901).} di definire semplicemente i sistemi aggiunti e il sistema canonico, per mezzo degli jacobiani. L’idea è così semplice, la sua attuazione così facile, la sua portata così generale per riguardo alla teoria delle varietà ad un numero qualunque di dimensioni, che è potuto sembrare a qualcuno (e non soltanto a matematici passati per la scuola d’\textsc{Enriques}) trattarsi di cosa appartenente al patrimonio comune dei geometri e che dovrebbe esser nota da tempo almeno per ciò che concerne le curve. Ma chi rilegga le esposizioni della geometria sopra una curva di \textsc{C.~Segre} e di \textsc{E.~Bertini} del 1894\Note{2}{s042L-2}{\textsc{C.~Segre}, \textit{Introduzione alla Geometria sopra un ente algebrico semplicemente infinito.} Ann. di Mat., serie II, t.~22. \NP{} \textsc{E.~Bertini}, \textit{La geometria delle serie lineari sopra una curva piana secondo il metodo algebrico.} Annali di Matematica, s. II, t.~22.} non vi trova in realtà altra \Pg{65}dimostrazione dell’invarianza della serie canonica sopra una curva che quella di \textsc{Brill} e \textsc{Noether} legata al teorema di \textsc{Riemann-Roch}, per cui codesta serie è l’unica $g_{2p-2}^{p-1}$ appartenente ad una curva di genere $p$\Note{1}{s042R-1}{Cfr.~\textsc{C.~Segre}, l. c., n.~75; \textsc{Bertini}, l. c., n.~21 \textit{b}) e \textit{g}).}. E se così non fosse, se a quell’epoca fosse stata conosciuta la definizione della serie canonica e la dimostrazione della sua invarianza che si basa sulla proprietà delle serie jacobiane delle $g_n$, sarebbe invero incomprensibile lo sviluppo più laborioso della teoria delle curve canoniche d’una superficie, dato da \textsc{Enriques} nelle «\,Ricerche\,» del 1893 e nell’«\,Indroduzione\Sic{30}\,» del 1896.

Aggiungiamo che l’idea dei sistemi jacobiani può essere attuata in diversi modi e così dà luogo a talune varianti nell’esposizione di altri autori.

La forma qui adottata poco lontana del resto da quella che appare nei «\,Fondamenti\,», corrisponde allo sviluppo della teoria delle curve esposto nelle «\,Lezioni\,» di \textsc{Enriques-Chisini}\Note{2}{s042R-2}{Vol.~III. Vedasi anche, per il trattamento analitico: \textsc{F.~Enriques}, \textit{Sul teorema d’invarianza della serie canonica $g_{2p-2}^{p-1}$ ecc.} Memorie R. Accademia di Bologna, 1914.} e ---~se non erriamo~--- raggiunge il massimo di semplicità.
\par\endgroup

\Opens{67}\Chapter{7}{III}{LE SUPERFICIE AGGIUNTE}{Le superficie aggiunte}

Abbiamo veduto che sopra una superficie $F$ le curve $C'$ aggiunte ad un sistema lineare irreducibile $|C|$ segano su queste gruppi canonici. Ora si vuol riconoscere se, e fino a qual punto, tale proprietà valga a caratterizzare le curve $C'$. La questione si collega ad un’altra di carattere proiettivo: come le curve aggiunte al sistema delle sezioni piane $C$ vengano segate sopra la superficie $F$, presa nello spazio ordinario, mediante certe superficie, che diremo \textit{aggiunte} ad essa, definite dalle condizioni di passare $i-1$ volte per ogni curva $i$-pla di $F$ e da un conveniente comportamento nei punti, multipli isolati di $F$.

\Sec{sec.III.1}{1}{Superficie d’ordine $n-3$ aggiunte ad una superficie d’ordine $n$ priva di punti multipli propri.}{Superficie d’ordine n-3 aggiunte ad una superficie d’ordine n priva di punti multipli propri}

Si consideri una superficie $F$ d’un certo ordine $n$, nello spazio ordinario, e si designino con $C$ le sue sezioni piane. La $F$ può possedere due specie di singolarità:

1) una o più curve multiple, p. es. una curva doppia che risponde, sopra una trasformata di $F$, ad un luogo di coppie di punti, neutre per il sistema lineare trasformato di $|C|$, ovvero una curva $i$-pla rispondente ad un luogo di gruppi neutri di $i$ punti ecc.;

2) dei punti multipli particolarmente notevoli, sia punti isolati, sia punti della curva multipla, la cui singolarità non risulti dal passaggio per essi di codesta curva.

Per quel che riguarda la curva multipla ci riferiremo di regola, per semplicità di discorso, al caso di curve multiple ordinarie, e talvolta anche di una curva nodale; ma sarà agevole persuadersi che ciò che diremo vale egualmente per qualunque curva di singolarità straordinaria, quando si tenga conto delle curve multiple infinitamente vicine che la definiscono.

\leavevmode \Pg{68}Per ciò che concerne le singolarità puntuali notevoli, di cui occorre tener conto nelle considerazioni di questo capitolo, preciseremo la distinzione ricorrendo al seguente criterio: un punto multiplo $O$ di $F$ si dirà \textit{improprio} se il genere di una sezione piana per $O$ uguaglia il genere delle sezioni con piani che non passano per $O$; invece si dirà \textit{punto multiplo proprio} un punto singolare di $F$ che \textit{abbassa il genere delle sezioni piane.}

Se ci riferiamo ad una superficie trasformata di $F$ su cui alla curva multipla risponda un luogo di gruppi di punti neutri per $|C|$, ad un punto multiplo improprio $O$ di $F$ corrisponderà in generale un gruppo \textit{neutro} $G$ di punti (presentanti una sola condizione alle $C$ che debbono contenerli); così p. es. ad un punto che sia triplo per la superficie $F$ e per la sua curva doppia corrisponde in generale una terna neutra di punti; ad un punto $(i+1)$-plo per $F$ e per una sua curva $i$-pla un gruppo neutro di $i+1$ punti ecc.

Può darsi tuttavia che, per una trasformazione di $F$, il punto $O$ dia luogo ad una curva $\theta$ fondamentale per il sistema $|C|$, la quale può esser composta in generale di tante parti eccezionali sconnesse quanti sono i punti del gruppo $G$ di cui si è discorso innanzi; e convien notare che questa formazione della $\theta$ è indicata, in modo caratteristico, dalla proprietà di essere \textit{curva fondamentale impropria}, non abbassante il genere delle $C$. Infatti tale proprietà porta che ciascuna parte connessa di $\theta$ sia di genere zero ed abbia un solo punto a comune con una curva residua rispetto a $|C|$ (o ad un suo multiplo), e così questa parte viene caratterizzata come una curva eccezionale. \NP{} Ciò premesso si consideri una superficie $F$ che \textit{non sia rigata}, le cui sezioni piane $C$ sieno di ordine $n$ e di genere $\pi>1$; e sopra $F$ una curva $L$ che seghi le $C$ secondo gruppi canonici. In un piano generico il gruppo di punti segato da $L$ apparterrà ad una curva $\varphi_{n-3}$ d’ordine $n-3$, aggiunta alla sezione piana $C$ di $F$, costituendo l’intersezione completa di questa fuori dei punti multipli (dove un punto $i$-plo di $C$ assorbe $i(i-1)$ intersezioni); la $C$ non può avere altre intersezioni colla $\varphi_{n-3}$ fuori di $L$, a meno che sia riducibile.

Si assuma nello spazio una retta generica $a$ e, in ogni piano per essa, la $\varphi_{n-3}$ aggiunta alla sezione piana determinata dal gruppo dei punti in cui la $L$ incontra il piano; al variare del piano stesso per $a$, la $\varphi_{n-3}$ descriverà una superficie $\Phi$, passante $i-1$ volte per ogni curva $i$-pla di $F$\Note{1}{s044L-1}{L’affermazione si può verificare analiticamente riducendosi al caso di una superficie descritta dalla traslazione normale di una curva piana con un punto $s$-plo ($s=i-1$) dove è evidente che il punto $s$-plo descrive una retta $s$-pla.}, che a priori potrà supporsi d’ordine $n-3+h$, contenendo la retta $a$ come $h$-pla. \NP{}\leavevmode \Pg{69}Ora se $h>0$, l’intersezione totale della $F$ con la $\Phi$ dovrà contenere i punti comuni ad $a$ e ad $F$, che sono fuori di $L$ (e della curva multipla). Se $A$ è uno di questi punti, ci sarà almeno un piano, tangente a $\Phi$ in $A$, la cui sezione con $F$ sarà intersecata dalla $\varphi_{n-3}$ aggiunta nel punto $A$ fuori del gruppo canonico che sta su $L$, e perciò risulta riducibile. Ma per un noto teorema di \textsc{Kronecker-Castelnuovo}\Note{1}{s044R-1}{Cfr.~\textsc{Enriques-Conforto}, Op. cit., Libro II, cap.~II, \S~7, pag.~273.} la superficie $F$, avendo allora $\infty^2$ sezioni piane riducibili dovrebbe essere una superficie di \textsc{Steiner} a sezioni piane di genere zero, ciò che contraddice alle nostre ipotesi. Si conclude che le curve $L$ secanti sulle sezioni piane $C$ gruppi canonici sono intersezioni di $F$, fuori della curva multipla, con superficie aggiunte $\Phi_{n-3}$ d’ordine $n-3$. Quindi le curve $C'$ aggiunte a $|C|$ dovranno essere contenute (totalmente o parzialmente) nel sistema $|L|$. Ora le $C'$ e le $L$ sono curve dello stesso ordine $2\pi-2$, cioè hanno lo stesso numero d’intersezioni colle $C$, e perciò non possono differire che per curve fondamentali di $|C|$; ciò significa che il sistema $|C'|$ (ove sia meno ampio di $|L|$) dovrà dedursi da $|L|$ per l’imposizione di qualche punto base, che cade in un punto multiplo $O$ della $F$; ma le $C'$ non sono assoggettate ad avere alcun punto base in un punto multiplo improprio $O$, perchè anche le aggiunte alle sezioni piane $C$, per $O$, che sono ancora di genere $\pi$, incontrano queste sezioni in $2\pi-2$ punti (almeno virtualmente) fuori di $O$.

Ciò che si è detto può chiarirsi riferendosi ad una superficie trasformata di $F$, su cui al punto $O$ corrisponda un gruppo neutro di punti semplici, $G$: qui il sistema $|C'_1|$ aggiunto a $|C_1|$ (che è dedotto da $|C|$ coll’imposizione di punti semplici) non differisce da $|C'|$. Enunceremo dunque il teorema:

\textit{Sopra una superficie $F$, d’ordine $n$, dello spazio ordinario, non rigata e priva di punti multipli propri, le curve aggiunte alle sezioni piane $C$ sono caratterizzate dalla proprietà di segare gruppi canonici sulle dette $C$; ed il sistema completo di queste aggiunte viene segato su $F$ dalle superficie $\Phi_{n-3}$ d’ordine $n-3$ (aggiunte ad essa) passanti $i-1$ volte per ogni curva $i$-pla di $F$.}

\Sec{sec.III.2}{2}{Superficie aggiunte d’ordine qualsiasi.}{Superficie aggiunte d’ordine qualsiasi}

Questo risultato si estende alle curve $L$ che segano sulle sezioni piane $C$ di $F$ gruppi appartenenti alla serie somma o differenza della serie canonica e di un multiplo, secondo un numero intero qualsiasi $r$, della serie caratteristica: nelle condizioni anzidette ($F$ non rigata e priva di punti multipli propri) le $L$ vengono segate su $F$ (fuori della curva multipla) da superficie $\Phi_{n-3+r}$, d’ordine $n-3+r$, aggiunte \Pg{70}ad essa. Sia dapprima $r>0$. Basta ripetere il ragionamento precedente, con una sola avvertenza: quando sia $r\geq3$ per il gruppo $\varphi$ segato da $L$ su un piano per la retta $a$ passano infinite curve $\varphi_{n-3+r}$ aggiunte alla sezione $C$ di questo, le quali formano un sistema lineare di dimensione $\dfrac{(r-1)(r-2)}{2}$; e conviene determinare una di queste curve assegnandone, per es., un conveniente numero di punti, su $a$ e poi un certo numero di tangenti e di curve osculatrici. Se poi $r<0$, si sommi alla curva $L$ la curva $H$ segata su $F$ da una generica superficie $\Psi$ d’ordine $|r|$. La curva $L+H$ sega allora sulle sezioni piane di $F$ gruppi della serie canonica e pertanto esiste una $\Phi_{n-3}$, aggiunta ad $F$, che passa per essa. Ma la detta $\Phi_{n-3}$, avendo in comune con $\Psi$ la curva $H$, d’ordine $|r|n > |r|(n-3)$ si spezza nella $\Psi$ stessa e in una $\Phi_{n-3+r}$ ancora aggiunta ad $F$, e passante per $L$. \NP{} Dalle considerazioni precedenti segue, in particolare:

\textit{Sopra una superficie d’ordine $n$ dello spazio ordinario, non rigata e non possedente punti multipli propri, le superficie $\Phi_{n-4}$ passanti $i-1$ volte per ogni curva $i$-pla di $F$} (cioè \textit{aggiunte} ad essa) \textit{segano il sistema completo $|K|$ delle curve canoniche} (\textit{impure}), come già si era annunciato al Cap.~II, \S~4; \textit{e in generale le $\Phi_{n-4+r}$ con $r>0$ segano completamente su $F$ il sistema aggiunto al sistema $r$-plo delle sezioni piane, che di regola è segato solo in parte dal sistema di tutte le superficie d’ordine $r$.}

\textit{Inoltre questo sistema $|(rC)'|=|C'+(r-1)C|=|K+rC|$ è caratterizzato dalla proprietà delle sue curve di segare sulle sezioni piane $C$ di $F$ gruppi appartenenti alla serie somma della serie canonica e dello $r$-plo\Sic{31} della serie caratteristica.}

\Sec{sec.III.3}{3}{Superficie rigate.}{Superficie rigate}

Il teorema precedente è stato stabilito sulla base di due ipotesi restrittive:

1) che la $F$ non sia rigata nè una superficie di Steiner, e che

2) non possegga punti multipli propri.

Vediamo subito che la restrizione di non essere rigata è veramente essenziale. Se la $F$ è una \textit{superficie rigata d’ordine $n$ e di genere $\pi>0$} (che per semplicità di discorso assumeremo dotata soltanto di curva doppia) \textit{non esistono curve $C'$ aggiunte alle sezioni piane $C$, nè superficie aggiunte $\Phi_{n-3}$, ma si hanno gruppi di $2\pi-2$ generatrici secanti le $C$ secondo gruppi canonici.}

Infatti, introducendo il sistema canonico virtuale $|K|$, potremo scrivere
\[ |C'|=|C+K|; \] \Pg{71}le $C$ sono unisecanti le generatrici, le $K$ le segano in $-2$ punti\Note{1}{s045R-1}{Le curve del sistema $|2C+K|$, essendo spezzate in $2\pi-2+n$ generatrici, le segano in zero punti; quindi le curve $K$ segano le generatrici in $-2$ punti.}, quindi le $C'$ dovrebbero segare le generatrici in
\[ 1-2=-1 \] punti, quindi dovrebbero contenerle, ciò che costituisce un assurdo.

D’altra parte si vede pure che non possono esistere superficie $\Phi_{n-3}$ d’ordine $n-3$, passanti per la curva doppia di $F$, giacchè questa curva incontra le generatrici in $n-2$ punti.

Si può aggiungere che, sulla rigata $F$, esistono pure gruppi di $2\pi-2+(r-1)n$ generatrici secanti sulle sezioni piane $C$ gruppi della serie somma della serie canonica e dello $r$-plo\Sic{32} della serie caratteristica, ma tranne per $r=2$, codesti gruppi non costituiscono curve aggiunte ad $|rC|$ e non sono intersezioni di superficie aggiunte $\Phi_{n-4+r}$, giacchè le curve di $|(rC)'|$ debbono incontrare le generatrici di $F$ in $r-2$ punti (e non in zero).

Invece, per $r\geq2$, \textit{le superficie $\Phi_{n-4+r}$ passanti per la curva doppia, segano sulla rigata curve aggiunte al sistema $r$-plo delle sezioni piane.} Ciò si prova osservando che codeste curve debbono segare gruppi canonici sulle curve di $|rC|$, almeno su quelle segate sopra $F$ da superficie generali d’ordine $r$, $\Phi_r$. Infatti sopra una $\Phi_r$ le curve intersezioni delle $\Phi_{n-4+r}=\Phi_{r+n-4}$ risultano aggiunte alle intersezioni della $F$.

Che poi il \textit{sistema segato sulla rigata $F$ dalle $\Phi_{n-4+r}$ sia sempre completo}, risulterà dimostrato nel seguito, quando apprenderemo a valutarne la dimensione.

\Sec{sec.III.4}{4}{Proprietà caratteristica delle curve canoniche e delle curve aggiunte ad un sistema lineare.}{Proprietà caratteristica delle curve canoniche e delle curve aggiunte ad un sistema lineare}

Volendo enunciare i risultati ottenuti sotto forma invariantiva, dovremo riferirci ad una superficie $F$ e ad un sistema lineare irriducibile $|C|$ sopra di essa, e caratterizzare rispetto a $|C|$ le curve canoniche e le curve aggiunte alle $C$. Ma prima di esporre questo enunciato conviene liberarci da una restrizione superflua. Invero noi abbiamo supposto che il sistema $|C|$ sia, non soltanto irriducibile, bensì anche \textit{semplice di dimensione $r\geq3$}, sicchè $\infty^3 C$ possano apparire come le sezioni piane d’una superficie trasformata.

Possiamo affrancarci da questa restrizione.

Se $|C|$ sia (o contenga) una rete di curve irriducibili di genere \Pg{72}$\pi$ e grado $n$, possiamo supporre che questa venga segata sopra una superficie $F$, d’ordine $m>n$, dai piani d’una stella, col centro in un punto $s$-plo $O$ $(m=n+s)$. \NP{} Allora, a partire da una curva $L$ che seghi gruppi canonici sopra le $C$, ed in relazione ad un fascio di piani il cui asse $a$ passi per $O$, si costruirà, come innanzi, una superficie aggiunta $\Phi_{m-3}$ secante su $F$ la $L$, la quale passerà $i-1$ volte per ogni curva $i$-pla di $F$, ed avrà la molteplicità $s-1$ nel suo punto $s$-plo $O$; risulterà quindi $L=C'$. \NP{} La possibilità di codesta costruzione riposa però su due ipotesi:

1) che non esistano $\infty^1$ sezioni piane per $O$ riducibili;

2) che la $F$ non possegga punti multipli propri (anche infinitamente vicino ad $O$) ovvero rette multiple per $O$, le quali potrebbero riuscire di minore molteplicità per la $\Phi_{m-3}$ che abbiamo costruita.

Guardando la cosa sotto l’aspetto invariantivo le due restrizioni si possono assommare in una sola domandando che: la rete delle $C$ non debba contenere $\infty^1$ curve riducibili. Invero la presenza d’una curva fondamentale per un sistema lineare $\infty^r|C|$, significa che ad esso appartengono $\infty^{r-1}$ curve riducibili.

Ciò posto enunceremo il seguente teorema:

\textit{Se sopra una superficie $F$ è dato un sistema lineare irriducibile $|C|$, di dimensione $r>1$, che non contenga $\infty^{r-1}$ curve spezzate, le curve $C'$ aggiunte ad esso sono caratterizzate dalla proprietà di segare gruppi canonici sulle $C$. E le curve canoniche di $F$ vengono definite dalla proprietà di segare sulle $C$ gruppi residui della serie caratteristica.}

Anche le curve aggiunte ad un sistema multiplo di $|C|$ possono definirsi dai gruppi che segano sulle $C$; la cosa è chiara senza che importi insistere su questo punto.

\Sec{sec.III.5}{5}{Punti multipli isolati.}{Punti multipli isolati}

Ritorniamo alla considerazione proiettiva delle sezioni piane d’una superficie dello spazio ordinario.

Vogliamo esaminare fino a qual punto i risultati ottenuti si estendano al caso in cui la superficie $F$ possegga dei punti multipli propri abbassanti il genere delle sezioni per essi. Per semplicità di discorso basterà riferirci alle curve $C'$ aggiunte al sistema delle sezioni piane $C$. Si tratta dunque di esaminare fino a che punto queste curve vengano caratterizzate dalla semplice proprietà di segare gruppi canonici sopra le sezioni piane $C$ di $F$. Sulla superficie $F$ d’ordine $n$ proiettivamente considerata, una curva $L$ secante le $C$ in gruppi canonici risulta ancora, come si è visto innanzi, intersezione di una $\Phi_{n-3}$, d’ordine $n-3$, passante $i-1$ volte per \Pg{73}ogni curva $i$-pla di $F$. Ma il sistema $|L|$ può non coincidere con $|C'|$ pur contenendo quest’ultimo parzialmente: in ogni caso si avrà $|L|=|C'+\theta|$ designando $\theta$ una curva, o un insieme di curve fondamentali proprie di $|C|$. E, discorrendo proiettivamente, le superficie $\Phi_{n-3}$ secanti le $C'$ si distingueranno dalle $\Phi_{n-3}$ secanti le $L$ (soggette soltanto a passare $i-1$ volte per ogni curva $i$-pla di $F$) per la condizione di passare ulteriormente per alcuni punti multipli di $F$.

Per chiarire come sia la cosa, supponiamo che $F$ possegga un punto $s$-plo \textit{isolato}, cioè fuori della curva multipla. Si considerino i piani dello spazio passanti per un punto $P$; le sezioni di questi piani formano una rete di $|C|$, e, dal punto di vista proiettivo, la jacobiana della rete viene segata dalla superficie polare di $P$, d’ordine $n-1$, la quale passa in generale $i-1$ volte per ogni curva $i$-pla di $F$ e similmente con molteplicità $s-1$ per il punto $s$-plo $O$. Si badi però che l’intorno del punto $s$-plo $O$ corrisponde (sopra una superficie trasformata) ad una curva $\theta$ fondamentale per $|C|$, la quale fa parte (contata in generale una volta) della jacobiana $C_j$\Note{1}{s046R-1}{Per ipotesi la $\theta$ non ha intersezioni variabili con le $C$. Si prenda su $\theta$ un punto generico $A$; le $C$ costrette a passare per $A$ si spezzano nella $\theta$ e nelle residue curve $C_1$ di un fascio; fra queste c’è una $C_1$ passante per $A$, che insieme a $\theta$ costituisce una curva della rete che ha un punto doppio in $A$.}. Per conseguenza, ad ottenere una intera curva jacobiana converrà sommare all’intersezione della polare suddetta l’intorno del punto $O$, quindi il sistema $|C_j|$ è in realtà segato dalle superficie d’ordine $n-1$ passanti $i-1$ volte per ogni curva $i$-pla della superficie $F$ e con molteplicità $s-2$ per il punto $s$-plo $O$. Ne segue che \textit{le curve $C'$ aggiunte alle sezioni piane verranno segate dalle superficie $\Phi_{n-3}$ soggette alle condizioni di passare $i-1$ volte per ogni curva $i$-pla di $F$, e di passare $s-2$ volte per il punto $s$-plo isolato.}

Lo stesso ragionamento può ripetersi per un punto $s$-plo proprio appartenente alla curva multipla di $F$: il punto $s$-plo è (in generale e almeno) $(s-2)$-plo per le superficie che segano su $F$ le aggiunte $C'$ alle sezioni piane.

\Sec{sec.III.6}{6}{Aggiunte e subaggiunte.}{Aggiunte e subaggiunte}

L’analisi precedente, relativa ad una superficie $F$ con punti multipli propri conduce a distinguere per queste:

1) le superficie soggette a passare $i-1$ volte per ogni curva $i$-pla di $F$, e

2) le superficie che, oltre a passare $i-1$ volte per ogni curva $i$-pla di $F$, sono anche soggette a particolari condizioni di passaggio \Pg{74}per i punti multipli propri di essa, in guisa che (per un ordine comunque alto) dieno come intersezioni le curve aggiunte ad un multiplo delle sezioni piane.

Riservando a queste ultime il nome di \textit{superficie aggiunte}, daremo alle prime il nome di \textit{superficie subaggiunte}, e quindi diremo \textit{curve subaggiunte} alle sezioni piane $C$ le curve definite dal segare gruppi canonici sulle $C$. Ciò posto si avrà luogo di ricercare, per ogni particolare specie di punti multipli propri, le condizioni ulteriori che essi impongono alle superficie subaggiunte perchè diventino aggiunte. A questo proposito giova osservare che le condizioni relative ad un punto multiplo, per le aggiunte di un dato ordine, potranno risultare in parte dipendenti dalle altre condizioni imposte dalle curve multiple o da altri punti multipli; ma si può ammettere fin d’ora (e sarà più precisamente chiarito in seguito) che ciò non accade per le superficie d’ordine abbastanza elevato. In ogni modo valutando il numero di codeste condizioni senza tener conto delle eventuali dipendenze di cui si è discorso, avremo un numero che risulterà sempre lo stesso\Note{1}{s047L-1}{Quando s’impone alle superficie $\varphi$ d’ordine abbastanza alto di possedere una data singolarità puntuale, $O$, si è condotti ad imporre alle $\varphi$ una certa molteplicità nel punto $O$ e in un numero finito di punti infinitamente vicini ad $O$ appartenenti ai suoi intorni successivi, come conseguenza della quale le $\varphi$ acquisteranno eventualmente le assegnate molteplicità in curve infinitesime di codesti intorni. Così il numero delle condizioni imposte alle $\varphi$ risulterà indipendente dall’ordine di esse.} per le superficie aggiunte di qualunque ordine. Se esso risponde effettivamente al numero delle $\Phi_{n-4}$ aggiunte d’ordine $n-4$, esprimerà la \textit{diminuzione del genere} di $F$ portata da codesto punto multiplo. Comunque, dicendo che il punto multiplo diminuisce di tanto il genere della superficie, ci riferiremo alla \textit{diminuzione virtuale} di codesto genere, di cui rileveremo più avanti il significato, riconoscendo che l’espressione virtuale del genere fornisce un altro carattere invariante della superficie (il suo \textit{genere numerico}), che può riuscire minore del genere (\textit{geometrico}) introdotto innanzi.

Col linguaggio che abbiamo introdotto diremo che:

\textit{Un punto $s$-plo proprio $O$ della superficie $F$} (appartenente o no alla curva multipla) \textit{è} (in generale e almeno) \textit{$(s-2)$-plo per le superficie aggiunte.}

Nel caso più semplice in cui $O$ sia isolato con cono osculatore di genere $\dfrac{(s-1)(s-2)}{2}$, la molteplicità di $O$ per le superficie aggiunte è precisamente $s-2$, mentre non si ha alcuna condizione di passaggio per le subaggiunte; perciò si può dire che esso impone a priori \Pg{75}$\dfrac{s(s-1)(s-2)}{6}$ condizioni lineari alle superficie aggiunte d’ordine $n-4$, e così \textit{diminuisce} di $\dfrac{s(s-1)(s-2)}{6}$ \textit{il suo genere.}

In particolare un \textit{punto doppio conico non influisce sul genere} della superficie.

\textit{Esempi.} -- La superficie $F_4$ del 4\textsuperscript{o} ordine senza singolarità è di genere (superficiale) $p=1$, possedendo \textit{una} curva canonica d’ordine zero, sezione della superficie aggiunta d’ordine $n-4=0$. Se la $F_4$ acquista un punto triplo, il suo genere diminuisce di 1, diventando dunque $p=0$; d’accordo col fatto che la $F_4$ con punto triplo è razionale.

La $F_4$ con un punto doppio conico è ancora di genere 1 e perciò certo non razionale. Ma vi sono superficie razionali del 4\textsuperscript{o} ordine con un (solo) punto doppio\Note{1}{s047R-1}{Superficie determinate da \textsc{M.~Nöther}. Cfr.~\textsc{Enriques-Conforto}, Op. cit., Libro I, cap.~VIII.}: il primo tipo di esse è la $F_4$ dotata d’un tacnodo. Da questo esempio appare già che «\,punti doppi di specie particolare (fra quelle con cono osculatore ridotto ad un piano doppio) possono diminuire il genere della superficie\,»: donde si trae argomento ad un’analisi approfondita.

La superficie $F_5$ del 5\textsuperscript{o} ordine $(n=5)$ senza singolarità ha il genere $p=4$, possedendo $\infty^3$ curve canoniche che sono le sezioni dei piani dello spazio (aggiunti ad $F_5$). Se la $F_5$ acquista un punto quadruplo $(s=4)$ il suo genere diminuisce di $\dfrac{s(s-1)(s-2)}{6}=4$, d’accordo col fatto che essa diventa razionale.

La $F_5$ con retta doppia $a$ è di genere $p=2$, possedendo come curve canoniche le $\infty^1$ cubiche sezioni dei piani (aggiunti) passanti per $a$. Se essa acquista un punto triplo $O$ fuori di $a$, il suo genere si riduce ad 1. In questo caso c’è \textit{un} piano aggiunto, cioè il piano $Oa$, che sega $F_5$ secondo la \textit{curva canonica impura} costituita da \textit{tre rette} per $O$. Queste rette sono \textit{eccezionali} per $F_5$; infatti si può riconoscere che le quadriche per $O$ ed $a$ segano su $F_5$ un sistema lineare $|C|$ di genere 5 e di grado 8, mercè cui la $F_5$ si trasforma in una $F_8$ di $S_5$ contenente una cubica piana $C_3$, immagine del punto $O$, mentre le tre rette della curva canonica impura si trasformano in tre punti allineati della $C_3$ semplici per la superficie $F_8$: e proiettando la $F_8$ dalla retta che contiene questi tre punti della $C_3$ si riottiene la $F_5$. Siccome le sezioni iperpiane della $F_8$ sono curve canoniche di genere 5 nello $S_4$, il sistema di esse risulta aggiunto di se stesso, e si ha così la verifica che il genere della superficie è eguale ad 1.

\Opens{76}%
\Sec{sec.III.7}{7}{Punti multipli di prima specie.}{Punti multipli di prima specie}

Volendo ricercare più da vicino le condizioni imposte alle superficie aggiunte da un punto singolare della $F$, converrà distinguere anzitutto i \textit{punti multipli di prima specie} da quelli di specie superiore. Diremo di «\,prima specie\,» un punto singolare $O$ di $F$, che supponiamo abbassare il genere delle sezioni piane $C$, quando vicino ad esso non vi sia alcun altro punto multiplo abbassante il genere delle $C$ per $O$. Sopra una conveniente trasformata di $F$ il punto $O$ diventa una curva $\theta$ fondamentale pel sistema $|C|$, e ciò che caratterizza la $\theta$ come \textit{curva fondamentale di prima specie} è che «\,non vi è alcuna parte di essa che costituisca una curva fondamentale del sistema residuo $|C-\theta|$\,».

Le condizioni imposte alle \textit{superficie aggiunte $\Phi$ da un punto multiplo di prima specie $O$} della $F$ si esprimono semplicemente dicendo che: \textit{le $\Phi$ debbono essere segate dai piani per $O$ secondo curve che sommate ad una retta per $O$ diventino aggiunte alle sezioni di $F$.}

La dimostrazione si fa nel modo più semplice riferendosi alle $\Phi_{n-4}$ d’ordine $n-4$, e supponendo che la rete delle $C$ sezioni di $F$ coi piani per $O$ non contenga $\infty^1$ curve riducibili. Perchè allora riesce evidente che le $\Phi_{n-4}$ sopra indicate segano sulle $C$ gruppi residui della serie caratteristica, proprietà che ---~nelle ipotesi fatte~--- vale a definire le curve canoniche. Il ragionamento si ripete analogamente per le $\Phi_{n-4+r}$ con $r>0$, anche se manchino le $\Phi_{n-4}$.

\textit{Esempi.} -- Sia una superficie $F$ dotata di un \textit{tacnodo} $O$, cioè di un punto $O$ tale che le sezioni piane per esso abbiano due punti doppi infinitamente vicini in $O$\Note{1}{s048L-1}{Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro IV.}. Applicando il criterio precedente si vede che le sezioni piane delle $\Phi_{n-4}$ per $O$, prese insieme ad una retta per $O$, debbono costituire curve aggiunte alle sezioni di $F$. Ciò porta che \textit{le dette aggiunte debbono passare semplicemente per il tacnodo $O$.} \NP{} Se invece si ha un \textit{oscnodo}, cioè un punto $O$ tale che le sezioni piane per esso abbiano tre punti doppi infinitamente vicini in $O$, si trova in modo simile che \textit{le aggiunte debbono passare semplicemente per l’oscnodo e toccare ivi il piano tangente ad $F$.}

\textit{Esercizio.} -- Sia $F_5$ una superficie del 5\textsuperscript{o} ordine dotata d’una retta doppia $a$ e d’un tacnodo $O$. Le aggiunte d’ordine $n-4=1$ a questa superficie si riducono al piano $Oa$, sicchè risulta $p=1$. \Pg{77}L’intersezione della $F_5$ col piano $Oa$ (fuori di $a$) sarà costituita da due curve eccezionali: una conica e la retta $b$, che si toccano in $O$.

Si verificheranno queste affermazioni trasformando la $F_5$ in una $F_4$ del 4\textsuperscript{o} ordine senza singolarità, contenente una retta $a'$: la quale superficie (su cui il sistema delle sezioni piane è l’aggiunto di se stesso) è di genere $p=1$ e possiede una curva canonica d’ordine zero. \NP{} Si effettuerà la trasformazione anzidetta per mezzo di una speciale trasformazione quadratica di prima specie dello spazio, definita dal sistema omaloidico delle quadriche che passano per due rette incidenti e toccano in un punto di una di esse un dato piano: le rette base saranno la $a$ e la retta $b$ intersezione del piano tacnodale in $O$ col piano $Oa$, e il piano tacnodale in $O$ sarà il piano tangente fisso di cui si è discorso. Per effetto di questa trasformazione la superficie $F_5$ diverrà una $F_4$ del 4\textsuperscript{o} ordine e la quartica ulteriore intersezione del piano tacnodale di $F_5$, fuori della retta $b$, si muterà in una retta $a'$ di $F_4$. La conica eccezionale di $F_5$ si trasformerà in un punto $O'$ di $F_4$ e la retta eccezionale $b$ in un punto $B$; le trasformate delle sezioni piane di $F_5$ saranno curve $C_7$ d’ordine 7, intersezioni ulteriori della $F_4$ colle quadriche per $a'$, aventi un punto base doppio in $O'$ e un punto base semplice in $B$.

Se si assume ad arbitrio una superficie $F_4$, contenente una retta $a'$, e su $F_4$ un punto generico $O'$ (appartenente ad una cubica $K$ sezione piana per $a'$) si può, viceversa, trasformare la $F_4$ in una $F_5$ dotata di retta doppia e di tacnodo. A tal uopo giova adoperare il sistema omaloidico delle quadriche che passano per $a'$ e per la retta $b'$ tangente in $O'$ alla cubica $K$, e toccano in $O'$ la $F_4$. Qui occorre osservare che l’imposizione di un punto doppio $O'$ alle curve $C_4\Sic{33}$ intersezioni parziali delle quadriche per la retta $a'$, porta di conseguenza anche un punto base semplice nel tangenziale di $O'$ su $K$. Così il sistema completo delle $C_4\Sic{34}$ senza punti base, che è di genere 6, di dimensione 6 e di grado 10, dà luogo ad un sistema sovrabbondante con un punto base doppio e uno semplice, di genere 5, di grado 5 e di dimensione 3.

\Sec{sec.III.8}{8}{Piani doppi.}{Piani doppi}

Facciamo una breve digressione per fermarci sopra una famiglia notevole di superficie, che viene illustrata dalle considerazioni precedenti. Si consideri la superficie $F$ definita dall’equazione $z^2=f(xy)$, dove $f$ è una curva d’ordine pari $2n$: la $F$, per proiezione dal punto all’infinito $O$ dell’asse $z$, viene rappresentata sul \textit{piano doppio con curva di diramazione $f$.} Una $f$ d’ordine pari, assunta ad arbitrio, riguardata di fronte alle trasformazioni birazionali del piano, \Pg{78}definisce una classe di superficie cui appartiene $F$; se la $f$ è d’ordine dispari si aggiunge ad essa, come linea di diramazione, la retta all’infinito del piano\Note{1}{s049L-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}, Libro V, \S~12, vol.~III, pag.~90.}.

La superficie $F$ è d’ordine $2n$ e, se la $f$ è priva di singolarità, possiede un solo punto multiplo proprio nel punto $O$. L’analisi di questa singolarità si riconduce all’analisi della singolarità che il punto all’infinito dell’asse $z$ presenta per la curva iperellittica sezione di un piano parallelo a codesto asse, per esempio della curva iperellittica $z^2=f(x)$, con $f$ d’ordine $2n$. Si sa\Note{2}{s049L-2}{Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro V, \S~12 nota, vol.~III, pag.~93.} che tale curva possiede in $O$ un punto $(2n-2)$-plo a cui sono vicini e fronteggianti $n-1$ punti doppi su un ramo d’ordine $n-1$ tangente alla retta all’infinito del piano.

Quindi la superficie $F$ possiede in $O$ un punto singolare $(2n-2)$-plo definito dalla proprietà che ogni sezione piana per esso debba avere $n-1$ punti doppi prossimi ad $O$.

Ciò posto consideriamo le superficie aggiunte alla $F$ dell’ordine $2n-4$. Queste sono coni (e più propriamente cilindri) di vertice $O$, poichè sommando un piano vengono a dare come sezioni delle curve aggiunte alle sezioni di $F$; ma di più tali coni sono soggetti alla condizione di contenere i punti doppi di $F$ vicini ad $O$, e perciò da essi si stacca il piano all’infinito contato $n-1$ volte. Concludiamo che le superficie d’ordine $2n-4$ aggiunte alla $z^2=f(xy)$ constano del piano all’infinito contato $n-1$ volte e dei coni d’ordine $n-3$ col vertice $O$. \textit{Il piano all’infinito sega la $F$ secondo $2n$ rette eccezionali. Le curve canoniche del piano doppio che ha per curva di diramazione una curva generale d’ordine $2n$ sono rappresentate su questo dalle curve $C_{n-3}$ d’ordine $n-3$. Il genere del piano doppio vale}
\[ p=\frac{n(n-3)}{2}+1=\frac{(n-1)(n-2)}{2}. \]

Ora si noti che un punto quadruplo della curva di diramazione $f$ è un tacnodo per la superficie $z^2=f(xy)$, essendo piano tacnodale il piano $z=0$, dove le rette per l’origine hanno quattro intersezioni colla superficie. Ne deduciamo che: \textit{un punto quadruplo della curva di diramazione diminuisce di 1 il genere del piano doppio.}

Similmente un punto sestuplo della curva di diramazione dà luogo ad un oscnodo di $F$ e perciò risulta doppio per le $C_{n-3}$ canoniche; in generale un \textit{punto $2i$-plo della curva di diramazione è $(i-1)$-plo per le $C_{n-3}$ canoniche e così diminuisce di $\dfrac{i(i-1)}{2}$ il genere del piano doppio.}

\leavevmode \Pg{79}Un punto multiplo $A$ di $f$, \textit{d’ordine dispari $2i+1$}, deve \textit{ritenersi}, in generale, come \textit{d’ordine $2i$}, in quanto le trasformazioni birazionali del piano, aventi in $O\Sic{35}$ un punto fondamentale, mutano l’intorno di questo punto in una linea che fa parte della trasformata della curva di diramazione. Ma, per lo stesso motivo, un punto multiplo di $f$ d’ordine dispari $2s+1$, che cada infinitamente vicino ad $A$, dovrà ritenersi come $(2s+2)$-plo; e così, in particolare, se si abbiano due punti multipli infinitamente vicini $A$ e $A_1$, dello stesso ordine dispari $2i+1$, le $C_{n-3}$ canoniche dovranno passare $i$ volte \Sic{36}$A$ per (anzichè $i-1$) e $i-1$ volte per $A_1$. Il primo esempio si ha per $i=1$: \textit{la singolarità $[3,3]$, così definita, diminuisce di 1 il genere del piano doppio}, così come accade per un punto 4-plo. Nel \S~10 ritroveremo questo risultato esaminando il punto doppio singolare che ad essa corrisponde per la superficie $F$.

\textit{Notizia storica.} -- La nozione dei piani doppi risale ad \textsc{A.~Clebsch} «\,\Lang{ngerman}{Ueber den Zusammenhang einer Klasse von Flächenabbildungen mit der Zweitheilung der Abelschen Funktionen}\,»\Note{1}{s049R-1}{Math. Annalen, Bd.~III, 1861\Sic{37}. Cfr. anche: Crelle’s Journal, 63.}, il quale ha rappresentato sul piano semplice i piani doppi con curva di diramazione d’ordine 2 e 4 (quest’ultimo proveniente ---~secondo \textsc{Geiser}~--- da una proiezione della superficie cubica) e quelli con sestica di diramazione dotata d’un punto quadruplo provenienti, per proiezione, da una superficie del 4\textsuperscript{o} ordine con retta doppia. Quindi (1878) \textsc{M.~Noether}\Note{2}{s049R-2}{\textit{\Lang{ngerman}{Ueber die Einzweideutigen Ebenentransformationen.}} Sitzungsberichte d. Phys-med. Societät zu Erlangen, 10.} ricercava sistematicamente tutti i piani doppi razionali, riducendoli a tre tipi birazionalmente distinti, che~--- mediante una trasformazione $(1,2)$ di \textsc{R. De Paolis}~--- danno luogo ai tipi delle involuzioni di \textsc{E.~Bertini}. Il terzo tipo di Noether è il piano doppio con sestica di diramazione dotata di due punti tripli infinitamente vicini.

Più tardi (1896) \textsc{Enriques}, intraprendendo lo studio di varie classi di piani doppi non razionali\Note{3}{s049R-3}{In particolare nella memoria \textit{Sui piani doppi di genere uno.} Memorie della Società It. d. Scienze (detta dei XL), 1896. \NP{} La teoria dei piani doppi razionali e delle involuzioni piane del 2\textsuperscript{o} ordine, elaborata e sistemata nell’insegnamento di \textsc{Enriques}, viene esposta nelle \textit{Lezioni} di \textsc{Enriques-Campedelli} (cap.~5, \S\S~57-63) e nel trattato su \textit{Le superficie razionali} di \textsc{Enriques-Conforto} (Libro II, cap.~IV e V).}, indicava esplicitamente come si ottengano sul piano doppio le immagini delle curve canoniche e pluricanoniche (cfr.~Cap.~III, \S~11 e cap.~V, \S~7).

\Opens{80}%
\Sec{sec.III.9}{9}{Il genere delle curve fondamentali e l’influenza sulle aggiunte.}{Il genere delle curve fondamentali e l’influenza sulle aggiunte}

Riprendiamo a considerare i punti multipli di prima specie della superficie $F$, cui rispondano \textit{curve fondamentali irriducibili} del sistema $|C|$ delle sezioni piane. Una siffatta curva fondamentale $\theta$ possiede un genere $\varrho$ e un grado $-s$ (virtuali); $s$ indicherà ---~come vedremo~--- la molteplicità del punto $O$ per $F$, $\varrho$ il genere del cono osculatore (semplice o multiplo) in $O$ (tenuto conto delle tangenti ai rami della curva doppia che passano per $O$, e ritenute come virtualmente inesistenti le altre eventuali generatrici doppie di codesto cono).

Sappiamo che, per la presenza del punto multiplo $O$, il sistema $|C'|$ aggiunto al sistema delle sezioni piane $C$ differisce dal sistema subaggiunto $|L|$ per lo staccamento della $\theta$ contata un certo numero di volte, e ci proponiamo di ricercare questo numero $x$ per cui sarà $|L|=|C'+x\theta|$.

Esprimendo che la $\theta$ è curva fondamentale, senza intersezioni colle curve di $|C|=|C_1+\theta|$ avremo
\[ (\theta C_1)+(\theta\theta)=0 \] e quindi
\[ (\theta C_1)=s: \] il numero $s$, essenzialmente positivo, è il numero delle intersezioni di $\theta$ con le curve $C_1$ residue di essa rispetto a $|C|$, cioè, in generale, la molteplicità del punto $O$ per $F$, come si è accennato innanzi. Ciò posto, per determinare il numero $x$ sopra definito potremo partire da $|C'|$ e cercare di ampliarlo successivamente col sommarvi $\theta$, finchè sia possibile.

È certo che questo ampliamento successivo tocca ad un limite quando il numero delle intersezioni di $\theta$ colle curve sommande diventi nullo o negativo. Dunque dovremo avere:
\[ (\theta C')+x(\theta\theta)\geq 0. \]

Scriviamo
\[ \begin{aligned} |C|&=|C_1+\theta|,\quad |C'|=|C_1+\theta'|\\ (\theta C')&=(\theta C_1)+(\theta\theta')=s+2\varrho-2; \end{aligned} \] la diseguaglianza precedente diviene
\[ 2\varrho-2-(x-1)s\geq 0, \] che fissa un limite superiore al valore di $x$:
\[ x\leq 1+\frac{2\varrho-2}{s}. \]

\leavevmode \Pg{81}Dalla diseguaglianza precedente ricaviamo anzitutto che, se $\varrho=0$ anche $x=0$. Dunque le curve fondamentali irriducibili di prima specie e di genere zero d’un sistema lineare $|C|$ non influiscono sulla definizione delle curve aggiunte. O, sotto forma proiettiva: \textit{un punto multiplo di prima specie a cono osculatore} (semplice o multiplo) \textit{irriducibile di genere (virtuale) zero non influisce sul genere della superficie.}

In questa classe di punti multipli rientra anzitutto il punto doppio conico, di cui si è parlato innanzi, e poi un punto triplo che sia semplice per la curva doppia di $F$, ecc. Se nella diseguaglianza precedente facciamo $\varrho=1$, risulta $x\leq 1$. Qui si può sempre prendere $x=1$. Infatti riferiamoci ad una $F$ dotata di curva doppia sopra la quale si trovi un punto $s$-plo per cui passino $\dfrac{(s-1)(s-2)}{2}-1$ rami di codesta curva; il punto $s$-plo $O$ di cui si discorre risponde appunto ad una curva fondamentale di genere $\varrho=1$. Ora il cono osculatore ad $F$ in $O$ è un cono d’ordine $s$ che ammette un cono aggiunto d’ordine $s-3$; ciò significa che le superficie subaggiunte (d’ordine assai elevato), soggette a passare per la curva doppia, avranno in $O$ la molteplicità $s-3$, mentre le aggiunte debbono avere in esso la molteplicità $s-2$.

Nel caso dei punti multipli con $\varrho=1$, rientra anche il \textit{tacnodo}, dove la curva irriducibile $\theta$ si riduce all’intorno di $O$ sul piano tacnodale contato due volte. Infatti la $\theta$ appare qui rappresentata sul fascio doppio delle tangenti con quattro rette di diramazione che rispondono alle sezioni piane cuspidali uscenti dal tacnodo. Si ritrova così il risultato stabilito nel precedente paragrafo, che il tacnodo diminuisce di 1 il genere della superficie.

In modo simile si vede che l’\textit{oscnodo} risponde ad una curva fondamentale $\theta$ di genere $\varrho=2$, e qui il valore del numero $x$ risulta $x=2$, d’accordo con ciò che si è veduto: l’oscnodo diminuisce di 3 il genere della superficie.

Ora riferendosi al caso di una curva fondamentale di prima specie irriducibile di genere $\varrho$ qualunque, si può chiedere se il sistema $|C'|$ possa sempre ampliarsi successivamente col sommarvi $\theta$, finchè $x$ soddisfi alla diseguaglianza precedente, come si verifica nel caso di un punto multiplo isolato. La risposta è negativa: il limite superiore di $x$ non è sempre un massimo effettivamente raggiunto. Per vederlo basta un esempio. Si supponga che $F$ possegga una curva doppia passante con sei rami per un punto sestuplo $O$ il cui cono osculatore risulterà dunque di genere $\varrho=4$. In generale le tangenti a codesti rami non apparterranno ad un cono quadrico e quindi una superficie subaggiunta ad $F$ dovrà avere in $O$ la molteplicità 3, avendo ivi un cono osculatore del 3\textsuperscript{o} ordine aggiunto al cono \Pg{82}osculatore di $F$. Il punto $O$ avrà per le superficie aggiunte la molteplicità $4$, sicchè il sistema aggiunto alle sezioni piane si deduce dal più ampio sistema subaggiunto con lo staccamento di una sola curva $\theta$ rispondente all’intorno di $O$, ed il valore $1$ è inferiore al limite che viene indicato per $x$ dalla diseguaglianza precedente:
\[ 6-(x-1)6\geq 0, \] che dà per il massimo valore di $x$, $x=2$.

\Sec{sec.III.10}{10}{Singolarità puntuali di specie superiore.}{Singolarità puntuali di specie superiore}

L’analisi delle singolarità puntuali di specie superiore e dell’influenza che esse hanno sul genere della superficie, si riconduce alla definizione dei punti multipli che possono cadere infinitamente vicini ad un punto singolare proprio, e che non siano definiti dal passaggio di curve singolari, proprie o infinitesime.

Se s’immagina completamente sciolta la singolarità puntuale posseduta da una superficie $F$ in un punto $O$, il sistema delle sezioni piane di $F$, o egualmente un suo multiplo (che possiamo assumere di dimensione grande quanto si vuole) ci darà sulla trasformata di $F$ un sistema lineare $|C|$ dotato di una curva fondamentale, che risponde all’intorno del punto $O$. Se la singolarità di $O$ è di prima specie, codesta curva fondamentale è similmente di prima specie, sicchè staccandola da $|C|$ nessuna parte di essa rimane fondamentale per il sistema residuo. Invece si definirà come \textit{curva fondamentale di seconda specie} (corrispondente ad un punto multiplo $O$ di seconda specie) una curva fondamentale che contiene alcune parti costituenti curve fondamentali di prima specie per il sistema residuo. E così, in generale, si definiranno induttivamente le curve fondamentali di \textit{specie $s$}, riducendone il concetto a quello delle curve di specie $s-1$.

Da questa definizione risulta che il problema di determinare l’influenza sul genere della superficie $F$ di un punto multiplo di specie $s$, si riconduce all’analogo problema relativo a singolarità di specie $s-1$, e così la determinazione delle condizioni che una curva fondamentale del sistema $|C|$ impone alle curve subaggiunte che debbano essere aggiunte a $|C|$, si fa dipendere dalla determinazione analoga nei riguardi del sistema che si ottiene da $|C|$ staccando codesta curva.

Riferiamoci, per semplicità, al caso di una curva fondamentale di seconda specie del sistema $|C|$.

Sopra la superficie $F$ che ha per sezioni piane le $C$ abbiamo un punto multiplo $O$ a cui sono infinitamente vicini, nell’intorno del \Pg{83}primo ordine, alcuni punti multipli (propri) $O_1, O_2, \ldots\ldotp$. Sopra una superficie trasformata, al punto $O$ corrisponderà una curva $\theta$ fondamentale per $|C|$; ad $O_1$ una curva fondamentale $\theta_1$, ecc. Ora è interessante notare che le curve $\theta_1, \theta_2, \ldots\ldotp$ compaiono necessariamente come parti della curva fondamentale $\theta$, sicchè si avrà in generale
\[ \theta=\theta_0+\theta_1+\theta_2+\ldots\ldotp \]

Infatti la trasformazione a cui si è sottoposta la superficie $F$ si può effettuare per gradi assumendo anzitutto un sistema trasformante di superficie col punto base semplice $O$, sicchè l’intorno di $O$ si muti in una curva $\theta_0$ (semplice o multipla) a cui apparterranno i punti singolari $O_1, O_2, \ldots\ldotp$; e poi trasformando successivamente ciascuno dei punti $O_1, O_2, \ldots\ldotp$ in una curva che risulterà generalmente connessa con la $\theta_0$. In forza di queste connessioni quando si stacca da $|C|$ la curva $\theta_0$ si vengono a staccare conseguentemente anche le $\theta_1, \theta_2, \ldots\ldotp$ le quali sono del pari curve fondamentali (senza intersezioni con le $C$). In altre parole la somma
\[ \theta=\theta_0+\theta_1+\ldots\ldotp \] costituisce una curva fondamentale \textit{monovalente} per $|C|$, il cui staccamento da $|C|$ importa una sola condizione. Invece il sistema residuo $(C-\theta)$ possiederà ancora le curve fondamentali $\theta_1, \theta_2, \ldots\ldotp$, sicchè potrà dirsi che le curve
\[ \theta_0+2\theta_1+\theta_2+\ldots\ldotp \] e
\[ \theta_0+\theta_1+2\theta_2+\ldots\ldotp \] ecc., saranno curve fondamentali \textit{bivalenti} di $|C|$, il cui staccamento da $|C|$ importa \textit{due condizioni}.

Consideriamo per esempio il caso di un \textit{punto doppio uniplanare} (isolato). Questo è un punto doppio $O$ in cui il cono osculatore si riduce ad un piano contato due volte; le rette per $O$ in codesto piano hanno in generale un contatto tripunto con la superficie, salvo tre rette con contatto quadripunto che definiscono tre punti doppi $O_1, O_2, O_3$, infinitamente vicini ad $O$\Note{1}{s051R-1}{Cfr. per es. \textsc{Enriques-Chisini}, Op. Cit., Libro IV.}. Supporremo per semplicità che la superficie $F$ a cui appartiene il punto uniplanare $O$ sia una superficie cubica $F_3$, e quindi illustreremo le cose dette riferendoci alla sua rappresentazione piana.

Come sistema rappresentativo di $F_3$ si può prendere nel piano un sistema lineare $\infty^3$ di cubiche $C_3$ passanti per tre punti base in linea retta $O_1, O_2, O_3$ e per altri tre punti infinitamente vicini a \Pg{84}questi $O'_1, O'_2, O'_3$, dove la retta a cui appartengono $O_1, O_2, O_3$ corrisponde al punto uniplanare $O$ e alla parte $\theta_0$ del suo intorno. Trasformiamo il nostro sistema di $C_3$ con una trasformazione cremoniana dal\Sic{38} 4\textsuperscript{o} ordine, assumendo come rete trasformante una rete di quartiche con un punto base triplo, tre punti base semplici $O_1, O_2, O_3$ ed altri tre punti base semplici. Il sistema $|C_3|$ si trasformerà in un altro sistema di curve $|C_9|$, con un punto base sestuplo $P$, tre punti tripli $A_1, A_2, A_3$ allineati, altri tre punti doppi $B_1, B_2, B_3$, e tre punti semplici $O_1, O_2, O_3$ che apparterranno rispettivamente alle rette $PB_1, PB_2, PB_3$. La retta $A_1A_2A_3$ contata due volte rappresenta la curva $\theta_0$, mentre le $PB_1, PB_2, PB_3$ sono le immagini di $\theta_1, \theta_2, \theta_3$. Appare tosto che il gruppo di rette $\theta_0+\theta_1+\theta_2+\theta_3$ costituisce una curva fondamentale monovalente per il sistema $|C|$, giacchè staccando la retta $\theta_0$ si staccano di conseguenza anche le rette $\theta_1, \theta_2, \theta_3$ che la incontrano ciascuna in un punto fuori dei punti base, e conseguentemente la nominata retta $A_1A_2A_3$ si stacca una seconda volta; quindi il sistema residuo della $\theta=\theta_0+\theta_1+\theta_2+\theta_3$ viene costituito dalle quartiche $C_4$ che passano tre volte per $P$, semplicemente per $B_1, B_2, B_3$ e ancora semplicemente per $A_1, A_2, A_3$. Per questo sistema residuo la $\theta_0$ non è più retta fondamentale; invece sono ancora rette fondamentali le rette $PB_1, PB_2, PB_3$.

L’analisi della singolarità di 2\textsuperscript{a} specie che una superficie $F$ possiede in un \textit{punto uniplanare ordinario $O$}, permette di riconoscere che codesto punto \textit{non ha influenza sulle superficie aggiunte o sul genere}.

Infatti si consideri il sistema $|C|$ delle sezioni piane di $F$ (a cui eventualmente si potrà sostituire un suo multiplo). Le $C_1$ sezioni piane per $O$ formano un sistema lineare che possiede soltanto le curve fondamentali di 1\textsuperscript{a} specie e di genere zero $\theta_1, \theta_2, \theta_3$ corrispondenti ai punti doppi $O_1, O_2, O_3$, infinitamente vicini ad $O$. Perciò questi punti doppi non influiscono sulle curve canoniche che restano definite dalla proprietà di segare sulle $C_1$ gruppi residui della serie caratteristica, cioè tali che appartengano ad una curva d’ordine $n-3$ aggiunta ad una $C_1$, costituita da una $\varphi_{n-4}$ e da una retta per $O$. Dunque le curve aggiunte alle $C_1$ sono segate dalle superficie aggiunte $\Phi_{n-3}$ che passano semplicemente per $O$ e, sommando la curva $\theta$ che rappresenta l’intorno di questa\Sic{39}, le curve $C'$ aggiunte alle sezioni piane di $F$ verranno segate da $\Phi_{n-3}$ che non sono più soggette a passare per $O$. \NP{} Mentre il punto doppio uniplanare ordinario $O$ non influisce sul genere di una superficie $F$, possono darsi particolarizzazioni di questa singolarità che portano un’influenza sul genere. Si è visto già che ciò accade per il tacnodo, caratterizzato dalla proprietà che \Pg{85}le rette tangenti per $O$ abbiano con $F$ un contatto quadripunto, e perciò abbassante di due, anzichè di uno, il genere delle sezioni piane per esso. Ma più meraviglioso è il caso di un punto uniplanare $O$ che abbassi soltanto di $1$ il genere delle sezioni piane per esso, e che possegga infinitamente vicino un tacnodo $O_1$, per modo che il genere delle sezioni piane per $OO_1$ risulti abbassato di $3$ anzichè di $2$. In questo caso il sistema $|C_1|$ delle sezioni piane per $O$ possiede una curva fondamentale $\theta$ di genere $1$, che ha per immagine il tacnodo $O_1$, e questa porta che le superficie $\Phi_{n-4}$ debbono passare semplicemente per $O_1$, ossia, per effetto di scaricamento, per $O$. Si deduce quindi che \textit{un punto doppio uniplanare}, abbassante soltanto di $1$ il genere delle sezioni piane per esso, \textit{a cui sia infinitamente vicino un tacnodo diminuisce di $1$ il genere della superficie}.

\textit{Nota.} -- Noether ha indicato due tipi di superficie del quarto ordine che riescono razionali per il possesso della singolarità sopra indicata\Note{1}{s052R-1}{Cfr.~\textsc{Enriques-Conforto}, \textit{Le superficie razionali}, Op. cit., pag.~196 e 204.} e la razionalità di queste superficie è d’accordo col fatto che l’anzidetto punto singolare diminuisce di $1$ il genere della superficie del 4\textsuperscript{o} ordine, e così lo riduce a zero. I due tipi di superficie di Noether danno luogo ad una rappresentazione piana rispettivamente:

1) col sistema rappresentativo di $\infty^3$ curve $C_7$ del 7\textsuperscript{o} ordine aventi un punto base triplo e $9$ punti base doppi sopra una cubica fondamentale; e

2) col sistema rappresentativo di $\infty^3$ curve $C_9$ del 9\textsuperscript{o} ordine aventi $8$ punti base tripli, uno doppio e uno semplice, sopra una cubica fondamentale.

In ambedue i casi la cubica fondamentale del sistema rappresentativo, costituisce una $\theta$ di 2\textsuperscript{a} specie che è fondamentale anche per il sistema residuo.

Ed appare dalla rappresentazione indicata che codesta $\theta$ costituisce sopra la superficie $F_4$, ovvero sopra una trasformata in cui la singolarità venga sciolta senza introdurre nuove curve eccezionali, una curva di genere $1$ e di grado $-1$: infatti la cubica piana da cui si tolgano $10$ punti base è precisamente una curva di grado $-1$\Note{2}{s052R-2}{Qui occorre avvertire che il tipo 2) delle superficie di Noether presenta una complicazione proiettiva, consistente in ciò che il piano tacnodale di $O_1$ passa per $O$, sicchè le sezioni piane per $OO_1$ contengono un terzo punto doppio fisso allineato con $OO_1$ e si spezzano nella retta $OO_1$ e in una cubica di genere $1$ per cui essa è tangente di flesso. Per effetto di tale circostanza l’analisi della singolarità dev’esser fatta ricorrendo, invece che al sistema delle sezioni piane, ad un sistema di intersezioni con superficie d’ordine più elevato. Cfr.~\textsc{Enriques-Conforto}, Op. cit., pagg.~206-7.}.

\leavevmode \Pg{86}A questo riguardo l’analisi della singolarità offerta dalle superficie $F_4$ di Noether si estende alle singolarità consimili di una superficie qualunque: \textit{la singolarità di 2\textsuperscript{a} specie costituita da un punto doppio con infinitamente vicino un tacnodo risponde in generale ad una curva fondamentale di genere $1$ e di grado $-1$ per il sistema lineare $|C|$ delle sezioni piane della superficie}\Note{1}{s053L-1}{Cfr.~D.~\textsc{Pedoe}, \textit{\Lang{english}{On the canonical System of certain algebraic Surfaces.}} Proc. Phil. Soc. Cambridge, vol.~33 (1937).}.

La dimostrazione diretta dell’asserto (indipendente dalla possibilità di approssimare la superficie data con una $F_4$ avente la medesima singolarità) si può dare: anzitutto mostrando che una curva fondamentale di genere $1$ e di grado $-1$ di un sistema lineare $|C|$ produce la detta singolarità sopra una superficie che abbia $\infty^3$ $C$ come sezioni piane; e viceversa partendo da una $F$ che possegga la detta singolarità, che venga sciolta, e calcolando i caratteri della curva fondamentale che ad essa risponde.

Si assuma che la $\theta$ sia una curva fondamentale per un sistema $|C|$ di genere $\pi$ e grado $n$, curva che abbia a sua volta il genere $\varrho=1$ e il grado $\nu=-1$; appare tosto che il numero delle intersezioni \[ (C-\theta)\theta=C\theta-\theta\theta=-\nu=1, \] cioè le curve del sistema residuo $|C_1|=|C-\theta|$ hanno \textit{una} intersezione, necessariamente fissa, con la $\theta$ ($C_1\theta=1$). Per conseguenza il genere $x$ di $|C_1|$ verrà dato dalla equazione
\[ \pi=x+1+1-1=x+1, \] cioè
\[ x=\pi-1 \] ed il suo grado (virtuale) si calcolerà dalla formula
\[ n=CC=(C_1+\theta)(C_1+\theta)=C_1C_1+\theta\theta+2 \] che dà
\[ C_1C_1=n-1 \] (invece il grado effettivo di $|C_1|$, essendovi un punto base su $\theta$, sarà $n-2$).

Ciò posto sopra la superficie $F$ che ha come sezioni piane $\infty^3$ $C$, la $\theta$ avrà per immagine un punto $O$, che abbassa di $1$ il genere delle sezioni piane per esso e quindi è doppio per $F$; e vicino ad $O$ vi sarà un punto singolare $O_1$ che abbassa di due il genere delle sezioni (piane o superficiali) per esso, e quindi è un tacnodo.

Viceversa, se si parte da una superficie $F$ che possegga un punto doppio $O$ con infinitamente vicino un tacnodo $O_1$, al punto $O$ \Pg{87}risponderà sopra una conveniente trasformata di $F$, una curva $\theta$ fondamentale per il sistema delle sezioni piane $C$, che a priori si comporrà di due parti $\theta_0$ e $\theta_1$, la prima di genere zero corrispondente all’intorno del 1\textsuperscript{o} ordine di $O$ (escluso il tacnodo), l’altra di genere $1$ corrispondente all’intorno di $O_1$: la curva
\[ \theta=\theta_0+\theta_1 \] fondamentale per $|C|$, e necessariamente connessa, rappresenterà l’intorno completo del punto $O$.

Ora si può valutare il genere $\varrho$ e il grado $-\nu\Sic{40}$ della curva $\theta$. Esprimendo che il distacco di essa dal sistema $|C|$ di genere $\pi$ abbassa di $1$ il genere della $C$, avremo
\[ \begin{aligned} |C|&=|C_1+\theta|\\ \pi&=(\pi-1)+\varrho+x-1, \end{aligned} \] dove $x\geq 1$ designa il numero dei punti, di connessione delle $C$ spezzate, comuni a $\theta$ e $C_1$; e di qui si deduce
\[ x=1 \qquad \text{e} \qquad \varrho=1. \]

Quindi, calcolando il numero delle intersezioni $\theta C_1$ in funzione del grado di $\theta$, si avrà
\[ C_1\theta=(C-\theta)\theta=-\theta\theta=-\nu=1. \]

Dopo ciò valutiamo il grado $-\nu_1$ di $\theta_1$ scrivendo che il passaggio delle sezioni $C_1$ di $F$ per $O_1$ abbassa di $2$ il loro genere; avremo
\[ \begin{aligned} |C_1|&=|C_2+\theta_1|\\ \pi-1&=\pi-3+1+y-1 \end{aligned} \] dove $y$ designa il numero delle intersezioni
\[ C_2\theta_1=(C_1-\theta_1)\theta_1=-\theta_1\theta_1=\nu_1, \] e di qui si ricava
\[ \nu_1=y=2. \]

Ora, designando con $-\nu_0$ il grado della $\theta_0$ si avrà
\[ -\nu\Sic{41}=-\nu_0-\nu_1+2=-1, \] e quindi
\[ \begin{aligned} \nu_0+\nu_1&=3,\\ \nu_0&=1. \end{aligned} \]

In conclusione la curva $\theta_0$ di genere $0$ e grado $-1$, resulta una curva eccezionale che può mutarsi in un punto semplice della curva $\theta_1$ di genere $1$, la quale diventa così una $\theta$ di grado
\[ \nu=-1 \] (conservando il genere $\varrho=1$).

\leavevmode \Pg{88}La singolarità costituita da un punto doppio a cui è vicino un tacnodo s’incontra nello studio dei piani doppi, quando la curva di diramazione possieda due punti tripli infinitamente vicini $O, O_1$, o come si dice, un punto $[3,3]$. In questo caso si consideri per esempio il sistema delle curve $C$ aventi un certo genere $\pi$ che è rappresentato sul piano doppio dal sistema $\infty^5$ delle coniche; le coniche passanti per $O$ rappresentano curve $C_1$ di genere $\pi-1$, ma quelle per $O$ ed $O_1$ rappresentano curve di genere $\pi-3$. Dunque il punto $O$ è un punto doppio della superficie $z^2=f(xy)$ che abbassa soltanto di $1$ il genere delle sezioni (piane o superficiali) per esso, mentre il punto $O_1$ ad esso vicino abbassa ulteriormente di due il genere di codeste sezioni, e perciò è un tacnodo. Così ritroviamo che: \textit{un punto $[3,3]$ appartenente alla curva di diramazione d’ordine $2n$ di un piano doppio} deve ritenersi come un punto base, semplice per le curve d’ordine $n-3$ immagini delle curve canoniche (cfr.~\S~7\Sic{42}) e quindi \textit{diminuisce di $1$ il genere del piano doppio}.

Le due superficie \textit{razionali} del 4\textsuperscript{o} ordine di Noether che sopra abbiamo ricordato vengono proiettate dal loro punto singolare in un piano doppio, con curva di diramazione del 6\textsuperscript{o} ordine, la quale possiede rispettivamente per i due tipi un punto quadruplo, e un punto $[3,3]$: così viene confermato che la singolarità di quelle superficie diminuisce di $1$ il genere delle superficie del 4\textsuperscript{o} ordine.

\textit{Esercizi.}

$1^{\mathrm{o}})$ Si riconosca che la singolarità (isolata) costituita da due punti tripli infinitamente vicini $OO_1$ impone alle aggiunte due punti base semplici e perciò ha sul genere della superficie la stessa influenza che due punti tripli distinti.

Quindi si calcoli il genere d’una superficie $F_5$ del 5\textsuperscript{o} ordine con retta doppia e due punti tripli infinitamente vicini $OO_1$ fuori della retta: si troverà
\[ p=0. \]

Questa deduzione è d’accordo col fatto che la $F_5$ è razionale, possedendo un fascio di quartiche sezioni piane razionali per $OO_1$.

Si può ottenere la rappresentazione piana della $F_5$ sopra indicata valendosi di una trasformazione quadratica di 2\textsuperscript{a} specie, mediante il sistema omaloidico delle quadriche passanti per la retta doppia di $F_5$ e per altri tre punti di essa, due dei quali siano i punti tripli infinitamente vicini $O$ ed $O_1$. In tal guisa la $F_5$ si trasformerà in una superficie del 4\textsuperscript{o} ordine $F_4$ con retta doppia.

$2^{\mathrm{o}})$ Si assuma una superficie $F_4$ del 4\textsuperscript{o} ordine, priva di singolarità, contenente una retta $a$: il sistema lineare delle sezioni piane sommato al doppio del fascio delle cubiche $K_3$ sezioni per $a$, dà un sistema lineare di curve $C$ di genere $3+1+1+(3-1)$ \Pg{89}${}+(3-1)=9$ di cui si trova facilmente che il grado è $16$, e la dimensione è eguale a $9$. Si imponga alle $C$ di possedere un punto triplo in un punto $P$ di $F_4$ fuori di $a$, che sia un flesso per la $K_3$ passante per esso. Si ottiene così un sistema lineare $\infty^3$ di curve di genere $6$ e di grado $7$, che possiede la curva fondamentale $K_3$, di genere $1$ e di grado $-1$. Per mezzo di questo sistema la $F_4$ si lascia trasformare in una superficie $F_7$ del 7\textsuperscript{o} ordine possedente una retta quadrupla, una retta tripla (che riduce a $6$ il genere delle sezioni piane) e un punto doppio con infinitamente vicino un tacnodo: si ritrova così, per la $F_7$, il genere della $F_4$ che è $p=1$. C’è una superficie aggiunta d’ordine $7-4=3$, che si riduce al piano contenente le rette quadrupla e tripla contato due volte e al piano proiettante dalla retta quadrupla il punto doppio isolato, che sega $F_7$ secondo una cubica eccezionale.

Ricercare la trasformazione inversa della $F_7$ nella $F_4$.

\textit{Nota.} -- In ciò che precede abbiamo fatto alcune osservazioni in rapporto ad esempi interessanti, ma non riteniamo, in alcun modo, di avere esaurito la teoria delle curve fondamentali dei sistemi lineari, nelle sue relazioni colle singolarità. Occorre perciò esaminare e meditare una serie di esempi più copiosa, e riconoscere le complicazioni cui danno luogo. Per approfondire tale ordine di questioni, invitiamo lo studioso a considerare talune, pure assai semplici, singolarità che possono appartenere alla curva di diramazione di un piano doppio: punti quadrupli infinitamente vicini, serie di $4$ o $6$ ecc. punti tripli infinitamente vicini, serie di punti tripli infinitamente vicini a punti quadrupli ecc. Si tratta di definire questi casi caratterizzando la curva fondamentale per il sistema delle sezioni piane della superficie $F$, che risponde ai detti punti singolari, e le circostanze cui dà luogo il suo staccamento\Note{1}{s054R-1}{Cfr.: A.~\textsc{Franchetta}, \textit{Sui punti doppi isolati delle superficie algebriche.} Rend. Acc. Lincei, 1945. Note I e II.}.

\Sec{sec.III.11}{11}{Curve bicanoniche e superficie biaggiunte.}{Curve bicanoniche e superficie biaggiunte}

Data nello spazio ordinario una superficie $F$ di un certo ordine $n$ abbiamo appreso a costruire su di essa le curve canoniche come intersezioni di superficie $\Phi_{n-4}$ d’ordine $n-4$ aggiunte ad $F$, e più in generale le curve aggiunte al sistema $r$-plo delle sezioni piane $C$ di $F$, mediante le superficie aggiunte $\Phi_{n-4+r}$, le quali segano sempre su $F$ un sistema lineare completo. Ora sarà facile determinare sopra $F$ le curve bicanoniche ed anche le curve seconde aggiunte al \Pg{90}sistema $r$-plo di $|C|$, valendosi perciò di \textit{superficie biaggiunte} ad $F$, $\psi_{2n-8}$ e $\psi_{2n-8+r}$, rispettivamente d’ordine $2n-8$ e $2n-8+r$.

Riferiamoci per semplicità di discorso al caso del genere $p>0$, in cui esistono effettivamente le aggiunte $\Phi_{n-4}$ e le curve canoniche loro sezioni. Il comportamento delle superficie biaggiunte $\psi_{2n-8}$ in relazione alle singolarità di $F$ viene definito di regola dal comportamento di due $\Phi_{n-4}$ che, prese insieme, compongono appunto una $\psi_{2n-8}$. Tuttavia occorre definire più precisamente questo comportamento, come facciamo con le osservazioni che seguono.

Se la $F$ possiede soltanto una curva doppia e non punti multipli propri, le $\Phi_{n-4}$ passano semplicemente per codesta curva e le $\psi_{2n-8}$ passano per essa doppiamente: il sistema lineare segato da queste $\psi_{2n-8}$ è completo perchè si deduce dal sistema segato dalle aggiunte $\Phi_{2n-8}$ (che già sappiamo essere completo) staccando l’intorno della curva doppia.

Ma se la $F$ possegga una curva di molteplicità $i>2$ le superficie biaggiunte $\psi_{2n-8}$ (e similmente le $\psi_{2n-8+r}$) saranno soggette a passare per codesta curva, non già con la molteplicità $2i-2$, ma con la molteplicità $i$, avendo un conveniente contatto con le falde della superficie $F$ lungo di essa; per esempio se $i=3$ le $\psi$ possiederanno la curva tripla di $F$ come tripla e toccheranno semplicemente le falde di $F$. Infatti ad una superficie $\psi$ che passi quattro volte per una curva tripla di $F$ si può sempre sostituire una combinazione lineare di $\psi$ e di $F$ che passi tre volte per questa curva, toccando le falde di $F$. Delle $\psi$ che così vengono sottoposte a condizioni meno restrittive si può dire che segano certo su $F$ un sistema lineare segato dalle aggiunte dello stesso ordine, staccando, un certo numero di volte l’intorno della curva multipla. Invece le $\psi$ passanti quattro volte per una curva tripla di $F$ non daranno in generale un sistema completo.

Similmente un punto isolato $s$-plo della superficie $F(s>2)$ che è in generale $(s-2)$-plo per le superficie aggiunte $\Phi$, dovrà essere multiplo per le superficie biaggiunte $\psi$, non già con la molteplicità $2s-4$, ma con la molteplicità $s$, aggiungendo la condizione di toccare la $F$ nel punto stesso $s-4$ volte.

Così se $O$ è un punto triplo isolato di $F$ le $\psi$ sono soggette a passare doppiamente per esso. Se invece $O$ è un punto quadruplo, le $\psi$ sono soggette soltanto ad avere in esso un punto quadruplo; ma se $O$ è un punto quintuplo di $F$, esso dovrà essere soltanto quintuplo per le $\psi$, che però dovranno avere in esso lo stesso cono osculatore.

Un’attenzione particolare deve essere rivolta al comportamento delle superficie biaggiunte in un tacnodo della superficie $F$. A primo aspetto si potrebbe ritenere che un tal punto, essendo semplice per le superficie aggiunte $\Phi_{n-4}$, debba essere doppio per le $\psi_{2n-8}$, \Pg{91}come per le superficie composte di due $\Phi_{n-4}$. Ma si rifletta al modo come viene stabilito il comportamento delle superficie $\Phi_{n-4}$ in un tacnodo $O$: una sezione piana per $O$ possiede due punti doppi infinitamente vicini $O$ ed $O_1$, e la sezione di una $\Phi_{n-4}$ è tale che insieme ad una retta per $O$ deve costituire un’aggiunta $\varphi_{n-4}\Sic{43}$ alla sezione di $F$. Perciò la $\Phi_{n-4}$ è soggetta a priori a passare per il punto $O_1$ infinitamente vicino ad $O$, e soltanto per effetto di \textit{scaricamento} viene a passare per il punto proprio $O$. Similmente un piano per $O$ verrà segato da una superficie biaggiunta $\psi_{2n-8}$ secondo una curva che a priori sarà soggetta a passare doppiamente per $O_1$, e, per scaricamento, verrà a passare semplicemente per $O$ ed $O_1$. Quindi \textit{le condizioni che un tacnodo impone alle superficie biaggiunte consistono soltanto nel passare per questo punto e toccare ivi il piano tacnodale}: così il tacnodo \textit{diminuisce il bigenere di tre}. Queste condizioni si possono anche verificare rilevando che esse importano per le curve bicanoniche sezioni delle $\psi_{2n-8}$ la proprietà caratteristica di segare sopra la curva generica di un sistema lineare $|C|$ (per esempio della rete delle sezioni piane per $O$) gruppi di punti appartenenti alla serie doppia della residua della serie caratteristica.

Rivolgiamo ora la nostra attenzione al caso della singolarità noetheriana costituita da un punto doppio $O$ con un tacnodo infinitamente vicino $O_1$. Anche qui il passaggio delle $\Phi_{n-4}$ per $O$ è una conseguenza del principio di scaricamento delle singolarità: a priori le $\Phi_{n-4}$ dovrebbero passare per il punto infinitamente vicino $O_1$. Quindi le $\psi_{2n-8}$ soggette a passare due volte per $O_1$ verranno effettivamente determinate dalla condizione di passare per i due punti infinitamente vicini $O$ ed $O_1$. Dunque: \textit{un punto doppio con tacnodo infinitamente vicino impone in genere alle superficie biaggiunte di passare semplicemente per i due punti infinitamente vicini, $O$ ed $O_1$}, e quindi \textit{diminuisce il bigenere della superficie soltanto di due}. È facile verificare questi risultati riferendoci ad un piano doppio con curva di diramazione $f(xy)=0$ d’un certo ordine $2n$, cioè alla superficie $z^2=f(xy)$. Abbiamo visto che un punto quadruplo della $f=0$ è un tacnodo per la superficie $F$, e, nel piano, le curve canoniche di $F$ sono rappresentate da curve d’ordine $n-3$ passanti semplicemente per $O$. Ora le curve d’ordine $2n-6$ passanti doppiamente per $O$ rappresenteranno curve bicanoniche di $F$, per quanto il sistema di codeste curve non sia, in generale, completo\Note{1}{s055R-1}{Un sistema lineare completo di curve $|C|$ sopra il piano doppio rappresenta, sulla superficie $F$, non già un sistema completo, bensì un sistema di curve appartenenti all’involuzione $I$ le cui coppie corrispondono ai punti del piano doppio; e questo si lascia in generale estendere in un più ampio sistema le cui curve non appartengono più all’involuzione $I$. Ciò si vede già nel caso del piano doppio con curva di diramazione del 4\textsuperscript{o} ordine $f_4=0$ che si ottiene per proiezione del\Sic{44} punto all’infinito $O$ dell’asse $z$ della superficie del 4\textsuperscript{o} ordine $F_4$ di equazione $z^2=f_4(xy)$, che ha in $O$ un tacnodo con piano tacnodale all’infinito. Qui le $\infty^5$ coniche del piano sono immagini delle curve segate su $F_4$ dai coni quadrici per $O$, curve iperellittiche che appartengono all’involuzione $I$. Ma il sistema $\infty^5$ di tali curve è contenuto nel sistema lineare completo $\infty^6$ che viene segato sopra $F_4$ dalle quadriche toccanti in $O$ il piano tacnodale. \NP{} Per quel che concerne la possibilità di estendere il sistema delle curve bicanoniche che hanno per immagine sul piano doppio delle curve d’ordine $2n-6$, la questione dipende dal comportamento delle superficie biaggiunte nel punto all’infinito dell’asse $z$, dove la $F$ presenta una nota singolarità. Basti dire che in generale le $\psi_{2n-8}\Sic{45}$ avranno in quel punto molteplicità $2n-2$ ed un conveniente contatto con la superficie. Appare di qui che, mentre le curve canoniche di una superficie rappresentabile sul piano doppio appartengono sempre all’involuzione le cui coppie rispondono ai punti di questo piano, lo stesso non accade in generale per le curve bicanoniche (Cfr.~Cap.~V, \S~7).}. Così si riesce a verificare che un tacnodo diminuisce di $3$ il bigenere di $F$.

\leavevmode \Pg{92}Di qui si passa al caso della singolarità noetheriana che risponde a un punto $[3,3]$ della curva di diramazione $f$. Il punto $[3,3]$ è da ritenersi come un punto doppio $O$, cui sia infinitamente vicino un punto 4-plo $O_1$. Le immagini delle curve bicanoniche vengono dunque assoggettate a passare doppiamente per $O_1$, ossia ---~per effetto di scaricamento~--- le immagini delle curve bicanoniche dovranno passare semplicemente per $O$ e $O_1$, e quindi \textit{un punto $[3,3]$ della curva di diramazione del piano doppio diminuisce di $2$ il bigenere della superficie.}

\Sec{sec.III.12}{12}{Superficie di genere $p=0$ e di bigenere $P>0$.}{Superficie di genere p=0 e di bigenere P>0}

Le cose dette permettono facilmente di costruire esempi di superficie di genere $p=0$ e di bigenere $P>0$, le quali perciò sono certo non razionali.

Il primo esempio si è presentato ad \textsc{Enriques} nel 1896\Note{1}{s056L-1}{\textit{Introduzione ecc.}, l. c.}. È la superficie del 6\textsuperscript{o} ordine $F_6$ che passa doppiamente per gli spigoli di un tetraedro. Prendendo questo tetraedro come fondamentale per un sistema di coordinate proiettive, la $F_6$ viene rappresentata da un’equazione della forma:
\[ F_6=\varphi(x_2x_3x_4,\ x_3x_4x_1,\ x_4x_1x_2,\ x_1x_2x_3)+x_1x_2x_3x_4f(x_1x_2x_3x_4)=0 \] dove $f$ e $\varphi$ sono forme quadratiche rispettivamente nelle $x_1x_2x_3x_4$ e nei prodotti di terne di queste variabili. Del resto la $F_6$ appartiene al sistema lineare doppio di quello costituito dalle superficie cubiche che passano semplicemente per gli spigoli del tetraedro.

\leavevmode \Pg{93}La $F_6$ è di genere $p=0$, perchè non esistono quadriche aggiunte ad essa, cioè passanti per gli spigoli del tetraedro. Ma il bigenere della $F_6$ vale $P=1$, perchè esiste una superficie biaggiunta ad essa dell’ordine $2\cdot6-8=4$, cioè il nostro tetraedro. Questa $\psi_4$ sega sopra $F_6$ \textit{una curva bicanonica d’ordine zero.} Il sistema lineare $|C|$ delle sezioni piane di $F_6$ è di genere $\pi=4$ e di grado $n=2\pi-2=6$; la sua serie caratteristica è una $g_6$ completa e non speciale, il cui doppio dà il doppio della serie canonica. Il sistema $|C'|$ aggiunto a $|C|$ viene segato su $F_6$ dalle superficie cubiche $\Phi_3$ passanti semplicemente per gli spigoli del tetraedro; esso è, come $|C|$, un sistema di sestiche di genere 4 e di grado 6. E c’è questo di notevole, che i doppi dei due sistemi $|C|$ e $|C'|$ coincidono:
\[ |2C|=|2C'|; \] questa coincidenza esprime il significato concreto dell’esistenza del sistema bicanonico d’ordine zero $|2C'-2C|$.

Siccome poi
\[ |(2C)''|=|2C'|=|C+C''| \] si deduce che
\[ |C''-C|=|2C'-2C|=|2C-2C| \] e quindi
\[ |C''|=|C|; \] in parole: il sistema delle sezioni piane di $F_6$ è a sua volta l’aggiunto del suo sistema aggiunto, segato dalle superficie $\Phi_3$ che passano per gli spigoli del tetraedro.

Valutiamo il genere lineare $p^{(1)}$ della $F_6$ calcolando il genere virtuale delle curve di $|C'-C|$ secondo il \S~10 del Cap.~I. Designando con $\pi$ e $n$ il genere e il grado di $|C|$, con $x$ e $y$ il genere e il grado della curva virtuale $K=C'-C$ d’ordine zero, che ha $i=0$ intersezioni con le $C$, scriveremo il genere e il grado di $|C+K|=|C'|$:
\[ \begin{aligned} \pi'&=\pi+x+0-1=\pi\\ n'&=n+y+2\cdot0=n, \end{aligned} \] da cui
\[ x=1,\qquad y=0: \] il genere lineare della $F_6$ vale $p^{(1)}=1$.

Un secondo esempio di superficie di genere $p=0$ e di bigenere $P>0$ è stato indicato dal \textsc{Castelnuovo}, ancora nel 1896\Note{1}{s056R-1}{G.~\textsc{Castelnuovo}, \textit{Sulle superficie di genere zero.} Memorie della Soc. It. delle Scienze (detta dei XL), serie III, t.~10, 1896.}. È la superficie del settimo ordine $F_7$ che passa tre volte per una retta $r$, due volte per una conica $\Gamma$ (non incidente ad $r$) ed inoltre possiede tre tacnodi i cui piani tacnodali passano per $r$.

\leavevmode \Pg{94}Una tale superficie (irriducibile) esiste di fatto e si può costruire come segue: si assuma anzitutto una superficie cubica $F_3$ che passi semplicemente per la retta $r$ e per la conica $\Gamma$ e si considerino tre piani $\alpha_1\alpha_2\alpha_3$ passanti per la retta $r$ e tangenti alla $F_3$ rispettivamente nei punti $A_1,A_2,A_3$ (fuori di $r$). È facile vedere che esiste una superficie irriducibile del 4\textsuperscript{o} ordine $F_4$ passante doppiamente per la conica $\Gamma$ e tangente ai piani $\alpha_1\alpha_2\alpha_3$ rispettivamente nei punti $A_1,A_2,A_3$: questa superficie presa insieme coi tre piani $\alpha_1\alpha_2\alpha_3$ costituisce una particolare $F_7$ riducibile che passa due volte per la conica $\Gamma$, tre volte per la retta $r$, e possiede i tacnodi $A_1,A_2,A_3$ con i piani tacnodali $\alpha_1\alpha_2\alpha_3$. Ma una seconda superficie spezzata soddisfacente alle medesime condizioni si ha sommando alla $F_3$ contata due volte un piano per la retta $r$; quindi, facendo fascio delle due $F_7$ spezzate, si otterrà una $F_7$ irriducibile dotata delle singolarità sopra indicate.

Non vi sono superficie $\Phi_3$ aggiunte ad $F_7$: invero una $\Phi_3$ dovendo passare per la conica $\Gamma$ e doppiamente per la retta $r$ che non è incidente ad essa, dovrà a priori spezzarsi, contenendo come parte il piano di $\Gamma$. Ma la quadrica residua è assoggettata anzitutto a passare doppiamente per $r$ e quindi deve spezzarsi in due piani per $r$, e deve inoltre passare per i tacnodi $A_1,A_2,A_3$; ciò importa tre condizioni impossibili a soddisfare. Si conclude che il genere di $F_7$ vale
\[ p=0. \]

Ora determiniamo le superficie $\psi_{2\cdot7-8}=\psi_6$ biaggiunte alla $F_7$. Fra queste si troveranno certo le superficie composte del piano di $\Gamma$ contato due volte e di quattro piani per la retta $r$, tre dei quali assoggettati a passare per i tacnodi $A_1,A_2,A_3$ e perciò coincidenti con i piani $\alpha_1\alpha_2\alpha_3$; così si ottengono $\infty^1$ superficie biaggiunte $\psi_6$ che contengono come parte variabile un piano generico per $r$ e segano sulla $F_7$ $\infty^1$ quartiche bicanoniche di genere 1, formanti un fascio senza punti base. È chiaro che questo sistema bicanonico di grado zero non può essere ampliato, e perciò la condizione imposta alle superficie biaggiunte $\psi_6$ di passare triplamente per la retta $r$ e toccare le falde della $F_7$ per essa, porta qui, come conseguenza, che la $\psi_6$ possegga la $r$ come retta quadrupla.

Riassumendo diremo che: \textit{la superficie $F_7$ di Castelnuovo ha il genere $p=0$ e il bigenere $P=2$, contenendo un fascio di quartiche piane bicanoniche di genere $1$ e grado $0$.} \NP{} È facile determinare il genere lineare della $F_7$, cioè il genere (virtuale) $p^{(1)}$ delle sue curve canoniche virtuali $K$; infatti essendo il grado di $|K|$ uguale a $p^{(1)}-1$, il genere e il grado di $|2K|$ saranno rispettivamente
\[ 3p^{(1)}-2\qquad \text{e}\qquad 4p^{(1)}-4. \]

\leavevmode \Pg{95}Dall’essere $3p^{(1)}-2=1$ e $4p^{(1)}-4=0$ si ricava ugualmente che il \textit{genere lineare} vale $p^{(1)}=1$.

Per lunghi anni non si sono presentati altri esempi di superficie di genere $p=0$ e di bigenere $P>0$, e specialmente rimaneva senza risposta la domanda se tra tali superficie ne esistano di quelle per cui il genere lineare $p^{(1)}>1$, possedenti un sistema bicanonico irriducibile di dimensione $>1$. A questa domanda rispondono ora gli esempi effettivamente costruiti, simultaneamente e indipendentemente l’uno dall’altro, da L.~\textsc{Godeaux}\Note{1}{s057R-1}{Cfr.~L.~\textsc{Godeaux}, \textit{\Lang{french}{Sur une surface algébrique de genre zéro et de bigenre deux.}} Rend. Acc. dei Lincei, vol.~XIV, 1931.} e da L.~\textsc{Campedelli}\Note{2}{s057R-2}{L.~\textsc{Campedelli}, \textit{Sui piani doppi con curva di diramazione del decimo ordine,} Ibidem, vol.~XV, 1932.} nel 1931-32.

Ci limiteremo a riferire l’esempio costruito dal Campedelli che si riferisce ad un piano doppio con curva di diramazione d’ordine 10, dotata di 6 punti $[3,3]$ (coppia di punti tripli infinitamente vicini). Si può costruire effettivamente una siffatta curva $f_{10}$, almeno come curva composta di tre coniche a due a due bitangenti e di una quartica $f_4$ che le tocchi nei loro 6 punti di contatto. Invero si otterranno 3 coniche mutuamente bitangenti prendendo p. es. due cerchi concentrici (che si toccano nei punti ciclici del piano), ed un’ellisse che tocchi il cerchio minore negli estremi di un diametro ed il maggiore negli estremi del diametro perpendicolare. I 6 punti di contatto delle coniche così ottenute offrono 12 condizioni lineari ad una quartica. Prendendo insieme una di queste quartiche con le tre coniche a costituire la curva di diramazione $f_{10}$ di un piano doppio, avremo che:

$1^\circ)$ non esiste sul piano doppio alcuna curva canonica, che sarebbe una conica passante per i 6 punti singolari della $f_{10}$, mentre nell’esempio costruito si vede che codesti 6 punti non appartengono ad una conica (cerchio); quindi il genere del piano doppio vale
\[ p=0; \]

$2^\circ)$ esiste una rete di quartiche che, come la quartica $f_4$ componente della $f_{10}$ di diramazione, passano per i 12 punti tripli di questa: esse rappresentano $\infty^2$ curve bicanoniche della superficie, appartenenti all’involuzione le cui coppie hanno per immagini i punti del piano, e si può vedere che formano il sistema bicanonico completo, sicchè il bigenere della supeficie\Sic{46} vale \[ P=3. \]

\textit{Nota.} -- La dimostrazione che $P=3$, e non $P>3$ risulterà più avanti dalla espressione del $P$ per mezzo del genere lineare che dà qui $P=p+p^{(1)}=p^{(1)}=3$, dove il valore del $p^{(1)}$ risulta \Pg{96}direttamente osservando che la conica doppia virtuale costituente la curva canonica, possederebbe 8 punti di diramazione: 6 nei punti tripli di $f_{10}$ ed altri due fuori. Se non si vuol ricorrere alla curva canonica virtuale basta anche osservare che il grado del sistema bicanonico è il doppio del grado del sistema delle quartiche, sicchè si ha
\[ 4(p^{(1)}-1)=2\cdot4=8,\qquad p^{(1)}=3. \] Se non si vuol far uso della relazione fra il bigenere ed il genere lineare si può tuttavia dimostrare direttamente che, per la nostra superficie, la rete delle quartiche doppie immagini delle curve bicanoniche è completa. Perciò basterà osservare che la $f_4$, componente della curva di diramazione, fa parte di una sola curva bicanonica, costituita dalla curva stessa contata due volte, e che le $\infty^2$ quartiche per i punti tripli di $f_{10}$ segano su codesta $f_4$ una $g_4$ completa e non speciale: invero se questa serie fosse la serie canonica di $f_4$ i 12 punti tripli della $f_{10}$ verrebbero ad appartenere ad una cubica, ciò che facilmente si vede costituire un assurdo.

\Sec{sec.III.13}{13}{Criteri d’equivalenza.}{Criteri d’equivalenza}

La costruzione delle superficie sub-aggiunte ed aggiunte ad una superficie $F$ non rigata dello spazio ordinario contiene un \textit{criterio di equivalenza}: due curve $L$ ed $M$ che seghino sopra le sezioni piane $C$ di $F$ gruppi della serie somma (o differenza) della serie canonica di $C$ e di un multiplo della serie caratteristica, sono equivalenti, a meno di curve fondamentali del sistema $|C|$; sono senz’altro equivalenti se $|C|$ non possegga curve fondamentali proprie. E si può osservare che l’equivalenza delle due curve $L$ ed $M$ può essere inferita dalla sola condizione di segare gruppi equivalenti sopra le $C$, anche se la serie cui essi appartengono non sia la somma della serie canonica e d’un multiplo della serie caratteristica, quando il sistema $|C|$ non abbia, come si è detto, curve fondamentali proprie.

Infatti, conducendo per $L$ una superficie aggiunta ad $F$, d’ordine abbastanza elevato, si avrà come intersezione ulteriore una curva $D$. Ora $L+D$ ed $M+D$ segano su una $C$ gruppi equivalenti della serie somma della serie canonica e di un multiplo della serie caratteristica; perciò sono equivalenti, e quindi risultano anche equivalenti $L$ ed $M$.

I criteri di equivalenza si possono sviluppare indipendentemente dalla teoria delle superficie aggiunte e subaggiunte, come ha fatto, in una maniera interessante, F.~\textsc{Severi}\Note{1}{s058L-1}{Cfr.~F.~\textsc{Severi}, \textit{Il teorema d’Abel sulle superficie algebriche.} Ann. di Mat., (3), 12, 1905. \textit{Osservazioni varie di geometria sopra una superficie algebrica.} Atti Ist. Veneto, 65, parte II, 1906. \textit{Alcune relazioni di equivalenza ecc.} Ibidem, 70, 1911.}. Esponiamo brevemente \Pg{97}questi sviluppi. Anzitutto si abbia sopra una superficie $F$ un \textit{fascio} lineare di curve $C$ dotato di almeno un \textit{punto base semplice} $O$ e \textit{privo di curve riducibili.} Allora \textit{se due curve $K_0$ e $K_\infty$ non passanti per $O$ segano sulle $C$ gruppi di punti equivalenti, esse sono equivalenti.}

Infatti sopra una qualunque $C$ del fascio possiamo assumere i gruppi segati da $K_0$ e $K_\infty$ come gruppo degli zeri e dei poli di una funzione razionale $\varphi$, che rimane determinata a meno di una costante moltiplicativa, e possiamo anche determinare questa costante imponendo alla $\varphi$ di assumere il valore 1 nel punto $O$.

Al variare della $C$ nel suo fascio, la $\varphi$ ci dà una funzione razionale dei punti della superficie che ha come curva degli zeri la $K_0$ e come curva dei poli la $K_\infty$, sicchè queste curve risultano equivalenti, c. d. d. Perchè la deduzione sia rigorosa occorre tuttavia dimostrare che la $K_0$ esaurisce la curva degli zeri della nostra funzione, e così la $K_\infty$ ne esaurisce la curva dei poli. A tal uopo si osservi che nell’ipotesi opposta, si dovrebbe aggiungere alla $K_0$ una curva che, non avendo intersezioni variabili con le $C$ irriducibili del fascio, dovrebbe comporsi con una o più $C$; ma allora, sopra una tale $C$, il punto $O$ verrebbe a costituire un punto d’indeterminazione della funzione, dove essa avrebbe contemporaneamente i valori zero ed 1, e ciò è impossibile, non appartenendo $O$ nè al gruppo degli zeri nè al gruppo dei poli che determinano sopra la $C$ la funzione razionale subordinata. \NP{} Il precedente criterio d’equivalenza si può generalizzare. \textit{Sia $|C|$ un fascio di curve, razionale o irrazionale, privo di curve riducibili: due curve $K_0$ e $K_\infty$ che seghino sopra le $C$ gruppi equivalenti, sono tra loro equivalenti a meno di curve del fascio}, cioè si ha
\[ K_0+\Sigma C\equiv K_\infty+\Sigma'C. \]

Per dimostrare questo \textit{secondo criterio d’equivalenza}, procederemo come innanzi a costruire una funzione razionale $\varphi$ avente la $K_0$ e la $K_\infty$ rispettivamente come curva di zeri e come curva di poli. Sappiamo che la $\varphi$ è definita a meno di una costante moltiplicativa sopra ogni $C$ del fascio, e (designando con $t$ il parametro delle $C$ di questo fascio) otteniamo in tal guisa una funzione dei punti della superficie, $\lambda(t)\varphi$, dove occorre determinare $\lambda$. A questo scopo non occorre determinare un punto sopra ogni $C$, come si faceva nella dimostrazione del primo criterio, ma basta determinare su di essa un gruppo di un certo numero $m$ di punti, formato dalle intersezioni che la $C$ stessa ha con una curva $L$ ausiliaria tracciata sulla superficie; si darà allora la somma dei valori
\[ \lambda\varphi_1+\lambda\varphi_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+\lambda\varphi_m \] \Pg{98}che la $\varphi$ assume nei punti di codesto gruppo. Più semplicemente basterà assumere in luogo della $\varphi$ la funzione
\[ f=\frac{\varphi}{\varphi_1+\varphi_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+\varphi_m}, \] che è una funzione razionale dei punti della superficie, indipendente da $\lambda$.

È ovvio che la $K_0$ fa parte della curva degli zeri di $f$ e la $K_\infty$ fa parte della curva dei poli, ma queste curve non sono così esaurite: alla $K_0$ occorre sommare un gruppo $\Sigma C$ formato delle $C$ che passano per i punti d’intersezione di $L$ con $K_\infty$; infatti, sopra queste $C$ il denominatore di $f$ diventa $\infty$ e quindi $f$ è nullo dapertutto. Similmente, alla $K_\infty$ conviene sommare un gruppo $\Sigma'C$ formato dalle $C$ che passano per le intersezioni di $L$ con $K_0$, come si vede scambiando l’ufficio delle curve $K_0$ e $K_\infty$ col sostituire ad $f$, $\frac{1}{f}$.

Avremo dunque
\[ K_0+\Sigma C\equiv K_\infty+\Sigma'C. \] Che effettivamente la $K_0+\Sigma C$ esaurisca la curva degli zeri di $f$ (e analogamente per la $K_\infty+\Sigma'C$), si prova osservando che codesta curva degli zeri non può contenere fuori di $K_0$ che un certo numero di curve senza intersezioni variabili con le $C$, e perciò un gruppo di $C$ (irriducibili); ma sopra una $C$ non può aversi identicamente $f=0$ se non quando diventi infinita la somma $\varphi_1+\varphi_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+\varphi_m$ e quindi una delle $\varphi_i$, ciò che significa che la $C$ stessa deve passare per un punto comune ad $L$ e $K_\infty$.

Aggiungiamo due osservazioni. La prima è che quando il fascio delle curve $C$ sia razionale, le $C$ di essa\Sic{47} sono equivalenti, e perciò esiste una differenza $\Sigma C-\Sigma'C$ costituita da un gruppo di un certo numero $s$ di curve $C$ da prendere positivamente o negativamente, sicchè si avrà \[ K_0\equiv K_\infty-sC \] ovvero
\[ K_\infty\equiv K_0+sC. \]

E se in particolare il fascio delle $C$ è dotato di punti base si ha senz’altro l’equivalenza
\[ K_0\equiv K_\infty \] quando l’equivalenza tra i due gruppi $(CK_0)$ e $(CK_\infty)$ sussista tenendo conto anche dei punti che cadono nei punti base.

Infatti, dall’essere, per esempio,
\[ K_0\equiv K_\infty-sC \] \Pg{99}segue
\[ (CK_0)\equiv(CK_\infty)-s(CC); \] ma è pure
\[ (CK_0)\equiv(CK_\infty), \] e quindi, se il gruppo $(CC)$ non è nullo, deve essere $s=0$.

Passiamo al \textit{terzo criterio d’equivalenza: se sopra una superficie $F$ è dato un sistema $\infty^1$ d’indice}\Note{1}{s059R-1}{S’intende che per un punto generico della superficie passino $\nu$ curve del sistema.} \textit{$\nu>1$ di curve tutte irriducibili, due curve $K_0$ e $K_\infty$ che seghino le $C$ in gruppi equivalenti, sono equivalenti.}

Per dimostrarlo si costruirà come innanzi sopra ogni curva $C$ una funzione razionale $\varphi$ che abbia i suoi zeri nelle intersezioni con la $K_0$ e i suoi poli nelle intersezioni con la $K_\infty$, la quale resta determinata a meno di una costante moltiplicativa $\lambda$. Quindi si assumerà sopra $F$ una curva ausiliaria $L$ avente un certo numero $m$ d’intersezioni con le $C$, e ---~per ogni $C$~--- si considererà la somma dei valori che la $\varphi$ prende in codesti $m$ punti:
\[ \varphi_1+\varphi_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+\varphi_m. \] In tal guisa sopra ogni $C$ riesce determinata la funzione razionale
\[ f=\frac{\varphi}{\varphi_1+\varphi_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+\varphi_m}. \] Dopo ciò determineremo una funzione razionale $\psi$ dei punti della superficie $F$ attribuendo ad essa in un punto $P$ la somma dei valori $f_1,f_2,\ \ldotp\,\ldotp\,\ldotp\,\ldotp\ f_\nu$ che la $f$ riceve sopra le $\nu$ curve $C$ passanti per $P$:
\[ \psi=f_1+f_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+f_\nu. \] Possiamo indicare gli anzidetti valori delle $f_i$ valendoci di un indice superiore; ed allora scriveremo
\[ f_i=\frac{\varphi^{(i)}}{\varphi_1^{(i)}+\ldotp\,\ldotp\,\ldotp\,\ldotp+\varphi_m^{(i)}}. \]

La funzione razionale $\psi$ si annulla evidentemente sulla curva $K_0$, dove tutte le $\varphi^{(i)}$ sono eguali a zero e\Sic{48} suoi poli debbono cadere necessariamente nella $K_\infty$; ma non è a priori evidente che tutti i punti della $K_\infty$ siano poli per la funzione razionale $\psi$, poichè una somma di infiniti non è sempre infinita. Quello che possiamo affermare è che la curva $\overline{K}_0$ degli zeri di $\psi$ è del tipo $\overline{K}_0=K_0+A$, mentre, detta $\overline{K}_\infty$ la curva dei poli, si ha $K_\infty=\overline{K}_\infty+B$. Segando le curve $\overline{K}_0$ e $\overline{K}_\infty$ con la generica $C$, si ha \[ (K_0,C)+(A,C)\equiv(K_\infty,C)-(B,C) \] \Pg{100}Ma è per ipotesi $(K_0,C)\equiv(K_\infty,C)$, e quindi le curve $A$ e $B$ non avrebbero intersezioni con la generica curva $C$, mentre le nostre ipotesi escludono l’esistenza di curve siffatte. Concludendo, si ha
\[ \overline{K}_0=K_0,\quad \overline{K}_\infty=K_\infty \] e risulta così dimostrata l’equivalenza delle curve $K_0$ e $K_\infty$.

\textit{Osservazione.} -- In ciò che precede si è trattato dei criterii che permettono di riconoscere l’equivalenza di due curve (isolate) sopra la superficie $F$. Altri criterii più significativi si hanno in relazione ad una serie continua (almeno $\infty^1$) di curve $|C|$, che venga data su $F$. Il primo criterio di questo genere è stato stabilito da \textsc{Enriques} nel 1895. Una \textit{serie razionale} di curve $|C|$ è sempre costituita di \textit{curve equivalenti}, cioè contenuta in un sistema lineare. La proprietà si dimostra come per le serie razionali di gruppi di punti sopra una curva\Note{1}{s060L-1}{Cfr.~\textsc{Enriques-Chisini}, Op. cit., Libro V, cap.~I, nota al \S~10, vol.~III, pag.~73 (e pag.~485).}, quando non si voglia ricondurre a tal caso, mercè i criterii dati innanzi. Un secondo criterio notevole viene messo in luce da \textsc{Severi} (1905)\Note{2}{s060L-2}{\textit{Osservazioni ecc.}, l. c.}. Si può affermare, in generale, che \textit{una serie $\infty^1$} (almeno) \textit{di curve $C$ è costituita di curve equivalenti, se le $C$ segano gruppi equivalenti sopra una sola curva generica di un sistema continuo $\{D\}$ d’indice $\nu>1$.}

Infatti la condizione perchè una serie $\infty^1$ di gruppi di punti sopra una curva sia costituita di gruppi equivalenti (cioè sia contenuta in una serie lineare) si può esprimere, con Castelnuovo, mediante un criterio numerativo, ove figura il numero dei punti doppi della serie stessa (che deve avere il valore massimo)\Note{3}{s060L-3}{Cfr.~\textsc{Enriques-Chisini}, op. cit., Libro V, cap.~IV, 42 (vol.~III, pag.~482).}. Ora, se questo criterio è soddisfatto dai gruppi sezioni delle $C$ con una $D$, per ragioni di continuità sarà anche verificato per rapporto alle altre $D$, e così si viene ricondotti al terzo criterio, dato innanzi.

Aggiungiamo che il criterio d’equivalenza delle serie $\infty^1$ di gruppi di punti sopra una curva, che sopra abbiamo ricordato essere stato stabilito dal \textsc{Castelnuovo}, si estende pure alle superficie, come ha mostrato R. \textsc{Torelli}. Questi scrive una diseguaglianza cui soddisfa il numero $d$ delle curve dotate di punto doppio, appartenenti ad una serie $\infty^1$; (dove compare l’invariante di Zeuthen-Segre della superficie: cfr. cap.~V); il massimo di tale numero $d$ risponde al caso in cui la detta serie sia costituita di curve equivalenti\Note{4}{s060L-4}{Cfr.~R. \textsc{Torelli}, \textit{Sui sistemi algebrici di curve appartenenti ad una superficie algebrica.} Atti R. Accademia delle Scienze, Torino, 1907.}.

\Opens{101}\Chapter{8}{IV}{IL GENERE NUMERICO E IL TEOREMA DI RIEMANN-ROCH PER LE SUPERFICIE}{Il genere numerico e il teorema di Riemann-Roch per le superficie}

\Sec{sec.IV.1}{1}{Introduzione.}{Introduzione}

Per intendere il senso degli sviluppi che seguono conviene richiamare i problemi che s’incontrano nella teoria delle curve, e che trovano qui la loro naturale estensione\Note{1}{s060R-1}{Cfr. p. es. \textsc{Enriques-Chisini}, Op. cit. Libro V, vol.~III.}.

Dopo avere definito le serie lineari sopra una curva e le operazioni elementari che le concernono, e dopo avere riconosciuto l’invarianza della serie canonica, si affaccia la domanda di valutare quale sia la dimensione $r$ della serie completa determinata sopra una curva di genere $p$ da un gruppo di $n$ punti. La prima risposta che qui si ottiene, cioè $r\geq n-p$, viene data dal calcolo della dimensione del sistema delle curve, d’ordine abbastanza elevato, aggiunte alla curva piana $C$ d’ordine $m$ e di genere $p$. Attesochè il sistema di queste aggiunte $\varphi_{m-3+s}$ sega sempre su $C$ (qualunque sia $s$, positivo o negativo) una serie completa, e per $s$ abbastanza alto i punti doppi della $C$ offrono alle curve d’ordine $m-3+s$ che debbono contenerle\Sic{49} \[ d=\frac{(m-1)(m-2)}{2}-p \] condizioni lineari indipendenti, la serie di grado $n=2p-2+sm$ segata su $C$ da codeste aggiunte risulta di dimensione
\[ n-p. \]

È chiaro quindi che una qualsiasi serie segata sopra $C$ dalle $\varphi_{m-3+s}$ passanti per un gruppo $G$ di punti che imponga ad esse condizioni tutte indipendenti avrà la dimensione uguale al grado diminuito del genere $p$. Questi risultati vengono poi precisati nel senso che la serie canonica, di grado $2p-2$, segata su $C$ dalle \Pg{102}aggiunte $\varphi_{m-3}$, ha sempre la dimensione $p-1$, quale risulta dal numero delle condizioni offerte dai punti doppi di $C$ alle curve d’ordine $m-3$ che debbono contenerle\Sic{50}, queste condizioni riuscendo fra loro indipendenti. Infine il teorema di Riemann-Roch propriamente detto risponde nel modo più generale alla questione di valutare la dimensione della serie completa determinata su $C$ da un gruppo di $n$ punti: designando con $i$ ($\geq 0$) l’indice di specialità del gruppo, cioè il numero dei gruppi canonici, linearmente indipendenti, che lo contengono, la dimensione della detta serie risulta esattamente \[ r=n-p+i. \] Ora, volendo estendere quest’ordine di problemi alle superficie, saremo indotti anzitutto a cercare per la superficie $F$ d’ordine $n$ dello spazio ordinario, quale sia la dimensione del sistema lineare segato dalle superficie aggiunte $\Phi_{n-3+s}$, per $s$ abbastanza alto, e porre in relazione il risultato ottenuto col calcolo del genere superficiale di $F$, di cui si avrà in tal guisa un’espressione virtuale. Seguendo questa via saremo indotti a valutare la dimensione dei sistemi lineari che si presentano come aggiunti di altri sistemi, stabilendo così un «\,teorema di Riemann-Roch per i sistemi aggiunti\,», e poi ad esaminare il caso di un sistema lineare qualunque, che non si presenti più come aggiunto di un altro.

Per valutare la dimensione del sistema delle $\Phi_{n-3+s}$ aggiunte ad una superficie $F$, occorre richiamare le cosidette formule di postulazione di Cayley (1870) e di Noether (1871), che esprimono il numero delle condizioni lineari indipendenti imposte da una curva alle superficie d’ordine abbastanza elevato che debbano passare per essa, una o più volte.

\Sec{sec.IV.2}{2}{Condizioni imposte ad una superficie dal passaggio per una curva: formule di postulazione.}{Condizioni imposte ad una superficie dal passaggio per una curva: formule di postulazione}

Si consideri nello spazio ordinario una curva gobba (irriducibile) $C$ di un certo ordine $m$ e di un certo genere $p$, che sia priva di punti multipli; le superficie $\Phi$ di un ordine $n$ qualunque segano sopra $C$ una serie lineare $g_{mn}^{r}$, di ordine $mn$, la cui dimensione designiamo con $r$. Se la serie è completa e non speciale si può scrivere
\[ r=mn-p. \]

In tale ipotesi si trova subito la postulazione della curva $C$ rispetto alle superficie d’ordine $n$, cioè il numero delle condizioni lineari indipendenti che la $C$ offre alle $\Phi$ che debbono contenerle\Sic{51}; infatti il numero di queste condizioni sarà \[ r+1=mn-p+1. \]

\leavevmode \Pg{103}La nostra domanda riceverebbe così la più semplice risposta, senonchè due cause possono modificare in senso opposto il risultato accennato: la serie $g_{mn}^{r}$ può essere speciale, e quindi di dimensione $r>mn-p$, e può essere deficiente, cioè avere una dimensione minore della serie completa. Per effetto della prima circostanza la postulazione di $C$ per le $\Phi$ può riuscire $>mn-p+1$, e per effetto della seconda può riuscire minore. Ma delle due cause perturbatrici una si elimina senz’altro riferendoci a superficie $\Phi$ d’ordine $n$ abbastanza alto; giacchè basta prendere $n$ in modo che sia
\[ mn>2p-2. \] Quindi si può affermare che per le superficie $\Phi$ di ordine $n$ abbastanza alto, la curva gobba $C$, d’ordine $n\Sic{52}$ e genere $p$, ha una postulazione $\leq nm-p+1$; ciò significa che per la $C$ passano \textit{almeno} \[ \frac{(n+3)(n+2)(n+1)}{6}-nm+p-1 \] superficie $\Phi$ linearmente indipendenti.

Si può precisare il risultato ottenuto, dimostrando che per $n$ abbastanza alto, $n\geq m-2$, la detta serie $g_{mn}^{r}$ risulta completa\Note{1}{s061R-1}{La dimostrazione che segue è di \textsc{G.~Castelnuovo}, \textit{Sui multipli di una serie lineare di gruppi di punti appartenente ad una curva algebrica.} Rend. Circolo Mat. di Palermo, t.~VII, 1893. Riprodotto in “\,Memorie Scelte\,„ pag.~95.}. A tale scopo si proietti la curva $C$ sopra un piano da un punto generico $O$ dello spazio: si avrà così una curva d’ordine $m$ con $d=\frac{(m-1)(m-2)}{2}-p$ punti doppi, sopra la quale le curve aggiunte d’ordine $\geq m-2$ segheranno una serie completa e non speciale. Segue di qui che i coni d’ordine $m-2$ (o maggiore) aventi il vertice in $O$ e contenenti le $d$ corde di $C$ che passano per $O$, segheranno sopra $C$, fuori dei punti d’appoggio di tali corde, una serie completa. A fortiori le superficie d’ordine $n\geq m-2$ passanti per gli stessi punti segneranno su $C$ fuori di questi una serie completa. Questa serie si amplia se si estende il sistema delle superficie anzidette riferendosi alle\Sic{53} totalità delle superficie $\Phi_n$ d’ordine $n$ dello spazio. Ora, per dimostrare che queste segano su $C$ una serie completa basterà riconoscere che il gruppo $G$ dei $2d$ punti d’appoggio della $C$ con le corde di essa per $O$, offre alle $\Phi_n$ condizioni lineari indipendenti, cosicchè l’addizione dei punti di $G$ conduce da una serie (non speciale) completa di dimensione \[ mn-2d-p \] ad una serie completa di dimensione
\[ mn-p. \]

\leavevmode \Pg{104}A tal uopo, riferendoci per semplicità di discorso al caso $n=m-2$, basterà costruire una superficie d’ordine $m-2$ che passi per $2d-1$ punti di $G$ e non per il rimanente; una tale superficie si otterrà sommando ad un cono d’ordine $m-3$ che passi per $d-1$ corde di $C$ uscenti da $O$, e non per la rimanente, un piano che passi per uno dei due punti d’appoggio della rimanente corda, e non per l’altro. L’esistenza del cono d’ordine $m-3$ anzidetto, risulta dal noto teorema che i punti doppi di una curva piana d’ordine $m$ (proiezione della $C$) offrono condizioni indipendenti alle curve d’ordine $m-3$ che debbano essere aggiunte ad essa.

Concludiamo pertanto: \textit{una curva gobba irriducibile d’ordine $m$ e genere $p$, senza punti multipli, offre}
\[ mn-p+1 \] \textit{condizioni lineari alle superficie d’ordine $n\geq m-2$ che debbono contenerla.}

Il calcolo della postulazione di una curva, che sopra abbiamo indicato, si estende, con lievi modificazioni, al caso di curve gobbe dotate di punti multipli, ed anche riducibili. Consideriamo dapprima il caso più importante per noi in cui si tratti di una \textit{curva $C$} (d’ordine $m$ e genere $p$) \textit{che sia dotata di un certo numero $t$ di punti tripli,} con tangenti non appartenenti allo stesso piano, e che vogliamo supporre ancora irriducibile. Qui si dimostra anzitutto che i $t$ punti nominati impongono $4t$ condizioni lineari indipendenti alle superficie $\Phi$ d’ordine $n$ abbastanza elevato che debbano possederli come punti doppi, e poi che le $\Phi$, passanti doppiamente per i $t$ punti tripli di $C$, segano su $C$ (fuori di questi) una serie completa (non speciale), diguisachè \textit{la postulazione della curva $C$ per le $\Phi$ d’ordine $n$ abbastanza alto risulta}
\[ 4t+nm-6t-p+1=nm-2t-p+1. \]

La prima asserzione è evidente, poichè l’assegnazione d’un punto doppio di posizione assegnata porta $4$ condizioni lineari a cui la superficie deve soddisfare; la seconda asserzione si giustifica collo stesso ragionamento svolto per le curve $C$ senza punti multipli.

In modo simile si ottiene la postulazione di $C$ nel caso in cui la \textit{$C$ possegga un certo numero $\tau$ di punti doppi} (nodali): qui conviene pure far passare anzitutto le $\Phi$ anche per questi $\tau$ punti, ciò che importa $\tau$ condizioni lineari e diminuisce di $2\tau$ il numero delle intersezioni colla $C$; così \textit{la postulazione} della $C$ per le $\Phi$ d’ordine $n$ risulta
\[ \tau+nm-2t-2\tau-p+1=nm-2t-\tau-p+1. \]

\leavevmode \Pg{105}Infine vogliamo estendere questa formula al caso in cui la curva $C$ si spezzi in più parti, rispettivamente d’ordine $m_1, m_2, \Dots$ e di genere $p_1, p_2, \Dots$

Per semplicità di discorso riferiamoci al caso in cui si abbiano due sole componenti $C_1$ e $C_2$, le quali potranno essere connesse attraverso semplici incroci, cioè punti doppi della curva composta $C=C_1+C_2$, o anche attraverso qualcuno dei punti tripli della $C$ che sia doppio per una delle componenti e semplice per l’altra. Osserviamo anzitutto che le superficie $\Phi$, d’ordine $n$ abbastanza elevato, passanti doppiamente per i punti tripli di $C$ e semplicemente per i suoi punti doppi segheranno serie complete (non speciali) tanto su $C_1$ che su $C_2$; invero si lascino cadere per le $\Phi$ le condizioni relative al passaggio per i punti doppi o tripli di $C_2$; le $\overline{\Phi}$ così ottenute segheranno su $C_1$ una serie completa; ma si può sempre supporre che per un gruppo di questa serie passi un sistema così ampio di superficie $\overline{\Phi}$ che si possa sempre soddisfare alle condizioni omesse e trovare quindi una $\Phi$ che passi per quel gruppo. Diciamo di più: non solo le serie segate dalle $\Phi$ sopra $C_1$ e $C_2$ sono ciascuna completa per proprio conto, ma anche la serie che si ha sulla curva spezzata riesce completa, potendosi associare ad un gruppo qualunque della serie data su $C_1$ un gruppo su $C_2$; in altre parole quando si considerano le $\Phi$ passanti per un gruppo della serie su $C_1$ e per un altro gruppo associato della serie sopra $C_2$, presi l’uno e l’altro in modo arbitrario, non accade che queste $\Phi$ debbano contenere di conseguenza l’una o l’altra delle due curve. Per vederlo, collo stesso procedimento usato nel caso della $C$ irriducibile, possiamo riportarci al piano, invocando la proposizione che «\,sopra una curva piana riducibile le curve aggiunte d’ordine assai elevato segano sempre una serie completa\,».

Abbiamo così stabilito che per le superficie $\Phi$ d’ordine abbastanza elevato, passanti come si è detto per i punti di connessione delle componenti di $C$, la postulazione della curva $C$ è uguale alla somma delle postulazioni delle sue componenti. Resta soltanto da valutare queste postulazioni. A tal uopo indichiamo con $m_1$ ed $m_2$ gli ordini e con $p_1$ e $p_2$ i generi delle dette componenti. Se si prescinde dai punti fissi assegnati alle $\Phi$, gli ordini delle due serie segate su $C_1$ e su $C_2$ sarebbero rispettivamente $nm_1$ ed $nm_2$ e le dimensioni $nm_1-p_1$ ed $nm_2-p_2$. Ma un punto doppio della $C=C_1+C_2$ diminuisce di $1$ la dimensione del sistema delle $\Phi$ e diminuisce complessivamente di $2$ la somma degli ordini delle due serie segate su $C_1$ e su $C_2$, tanto se questo punto è un punto doppio per una delle componenti irriducibili di $C$, quanto se è un punto semplice comune ad entrambe. Similmente un punto triplo della curva composta $C$, dovendo essere \Pg{106}doppio per le $\Phi$, diminuisce di $4$ la dimensione del sistema delle $\Phi$, e diminuisce complessivamente di $6$ la somma degli ordini delle serie da esso segate su $C_1$ e su $C_2$, tanto se è un punto doppio per una e semplice per l’altra, quanto se è un punto triplo per una di esse. Insomma si riconosce in tal guisa che i $t$ punti tripli della curva $C$ ed i $\tau$ punti doppi di essa, hanno la stessa influenza che nel caso della curva $C$ irriducibile. Quindi la postulazione della $C$ verrà espressa dalla stessa formula scritta innanzi, in cui intervengono i $t$ punti tripli della $C$ e i suoi $\tau$ punti doppi, dove si facciano le modificazioni che qui indichiamo. Al posto della serie d’ordine $x=mn-6t-2\tau$ segata dalle $\Phi$ sulla curva irriducibile $C$, si dovranno considerare le due serie segate sopra $C_1$ e $C_2$, di cui designiamo gli ordini con $x_1$ e $x_2$; e, al posto della dimensione $x-p$ di quella serie, si avrà la somma delle dimensioni delle due serie date su $C_1$ e $C_2$, cioè
\[ x_1-p_1+x_2-p_2. \] Ma, mentre nel caso precedente la postulazione di $C$ veniva data da $x-p+1$, ora questa postulazione si otterrà sommando le postulazioni di $C_1$ e $C_2$ e sarà quindi
\[ x_1-p_1+1+x_2-p_2+1=x-(p_1+p_2)+2. \]

In conclusione la postulazione della curva $C=C_1+C_2$, per le superficie d’ordine $n$ abbastanza elevato, verrà espressa da
\[ mn-2t-\tau-(p_1+p_2)+2. \]

Questa formula si riconduce a quella che abbiamo scritto per le $C$ irriducibili se, al posto dei generi $p_1$ e $p_2$ delle componenti $C_1$ e $C_2$ di $C$, s’introduca il genere $p$ della curva composta, calcolato, secondo Noether, nell’ipotesi che le componenti non abbiano punti di connessione\Note{1}{s064L-1}{Invece questi punti sono stati tolti imponendoli come punti base alle $\Phi$.}:
\[ p=p_1+p_2-1. \]

Enunciamo il risultato generale a cui si perviene nel caso di \textit{una curva d’ordine $m$ composta di $h$ curve irriducibili di generi $p_1, p_2, \Dots p_h$, la quale sia dotata di $t$ punti tripli (a tangenti generiche) e di $\tau$ punti doppi; la postulazione della curva per le superficie d’ordine $n$ abbastanza elevato è}
\[ nm-2t-\tau-p+1 \] \textit{dove}
\[ p=p_1+p_2+\Dots+p_h-h+1 \] \textit{designa il genere della curva composta nell’ipotesi che le sue parti non siano fra loro connesse.}

\Opens{107}%
\Sec{sec.IV.3}{3}{Dimensione dei sistemi di superficie aggiunte ad una data.}{Dimensione dei sistemi di superficie aggiunte ad una data}

Riferiamoci ad una superficie $F$ di un certo ordine $n$, appartenente allo spazio ordinario, e dotata di singolarità normali: curva doppia nodale con punti tripli a tangenti non complanari e, se si vuole, anche doppi\Note{1}{s064R-1}{A priori si può supporre che la data superficie $F$ possegga una curva doppia irriducibile priva d’incroci: $\tau=0$ (Cfr.~\textit{Introduzione, ecc.}, \S\ 5). Tuttavia può essere utile sviluppare le formule anche nel caso $\tau>0$.}. Valutiamo il numero $N_m$ delle superficie linearmente indipendenti aggiunte ad $F$, di un ordine $m=n-4+s$ abbastanza elevato. Designando ancora queste superficie con $\Phi_m$ e indicando con $d$ l’ordine della curva doppia di $F$, con $\varrho$ il suo genere, con $t$ il numero dei punti tripli e con $\tau$ il numero dei punti doppi, avremo che il numero $N_m$ delle $\Phi_m$ sarà
\[ N_m=\binom{m+3}{3}-(dm-2t-\tau-\varrho+1); \] quindi la differenza $N_m-N_{m-1}$ sarà data da \[ N_m-N_{m-1}=\binom{m+2}{2}-d. \]

Il significato di questa relazione è che \textit{le superficie aggiunte $\Phi_m$ d’un ordine abbastanza elevato segano sopra un piano il sistema lineare completo delle curve aggiunte $\varphi_m$ alla sezione di $F$.}

Infatti si può dedurre la dimensione $N_{m-1}-1$ del sistema $\lvert\Phi_{m-1}\rvert$ dalla dimensione $N_m-1$ del sistema delle $\Phi_m$, staccando da queste un piano; e lo staccamento del piano importa precisamente $r+1$ condizioni lineari quando sia $r$ la dimensione del sistema segato dalle $\Phi_m$. In questo caso dunque si trova.
\[ \begin{aligned} r+1&=\binom{m+2}{2}-d,\\ r&=\frac{m(m+3)}{2}-d, \end{aligned} \] che è la dimensione del sistema completo delle $\varphi_m$ aggiunte alla sezione piana di $F$.

Nel seguito diremo che il numero $N_m$ definito dalla formula scritta innanzi esprime in ogni caso il \textit{numero virtuale delle superficie $\Phi_m$ aggiunte ad $F$}: sappiamo che per $m$ abbastanza alto il numero virtuale è uguale al numero effettivo delle $\Phi_m$, invece per i valori più bassi di $m$ ci potrà essere una differenza. Tuttavia è importante osservare che: \textit{per $m\geq n-4$ il numero effettivo delle superficie aggiunte ad $F$ è sempre $\geq N_m$.}

\leavevmode \Pg{108}Per dimostrarlo, partiamo da un valore dell’ordine $m$ tale che il numero effettivo delle $\Phi_m$ sia uguale al numero virtuale $N_m$, e che sia $m\geq n-3$.

Dal numero delle $\Phi_m$ aggiunte ad $F$ si deduce il numero delle $\Phi_{m-1}$ sottraendo la dimensione $r$ del sistema segato dalle $\Phi_m$ sopra un piano, aumentata di un’unità. Se questo sistema è il sistema completo delle $\varphi_m$ aggiunte alla sezione piana, il numero effettivo delle- $\Phi_{m-1}$ risulta ancora uguale al numero virtuale; se, invece c’è una differenza, bisogna dunque che il sistema delle $\varphi_m$ sezioni delle $\Phi_m$ sopra un piano non sia completo, e allora \[ r<\frac{m(m+3)}{2}-d, \] e quindi il numero effettivo delle $\Phi_{m-1}$ riesce maggiore di $N_{m-1}$. Questo ragionamento si può applicare finchè sia $m\geq n-3$, perchè in questa ipotesi il sistema completo delle curve aggiunte alla sezione piana di $F$, d’ordine $n$, è regolare, cioè ha la dimensione $\frac{m(m+3)}{2}-d$ e non maggiore, i punti doppi della curva sezione di $F$ imponendo condizioni indipendenti alle curve $\varphi_m$ che debbono passare per essi. Invece se si prende $m=n-4$ il sistema delle $\varphi_{n-4}$ aggiunte alla sezione di $F$ riesce sovrabbondante e così il ragionamento precedente non è più applicabile.

Chiameremo \textit{genere numerico} o \textit{aritmetico} $p_a$, della superficie $F$, il numero virtuale delle curve canoniche linearmente indipendenti, ossia il numero $N_{n-4}$ delle superficie aggiunte $\Phi_{n-4}$; il genere superficiale della stessa $F$ che abbiano\Sic{54} definito nel precedente capitolo, verrà distinto, ove occorra, dal genere numerico designandolo come \textit{genere geometrico}: $p_g$.

Per quanto abbiamo visto sopra si può affermare che: \textit{il genere numerico della superficie $F$ è in ogni caso minore o uguale del genere geometrico:}
\[ p_a\leq p_g. \]

Rileveremo fra poco l’invarianza del genere numerico rispetto a trasformazioni birazionali della superficie $F$. Intanto scriviamo il valore di questo carattere per mezzo delle formule di postulazione sopra stabilite:
\[ p_a=\binom{n-1}{3}-(n-4)d+2t+\tau+\varrho-1. \]

Per conseguenza il numero delle superficie $\Phi_{n-4+s}$ aggiunte ad $F$, che sono linearmente indipendenti, si potrà esprimere come \Pg{109}segue:
\[ \begin{aligned} N_{n-4+s}&=\binom{n-1+s}{3}-(n-4+s)d+2t+\tau+\varrho-1\\ &=p_a+\binom{n-1+s}{3}-\binom{n-1}{3}-sd. \end{aligned} \]

Quindi il sistema lineare costituito dalle intersezioni di queste aggiunte $\Phi_{n-4+s}$ con $F$ avrà in generale la dimensione:
\[ N_{n-4+s}-1-\binom{s-1}{3} =p_a+\binom{n-1+s}{3}-\binom{n-1}{3}-\binom{s-1}{3}-sd-1, \] essendo $\binom{s-1}{3}$ (che si annulla per $s=1,2,3$) il numero delle superficie linearmente indipendenti d’ordine $s-4(\geq 0)$, ossia la dimensione del sistema delle superficie $\Phi_{n-4+s}$ che passano per una medesima intersezione con la superficie $F$ d’ordine $n$. La dimensione del sistema delle sezioni delle $\Phi_{n-4+s}$, che sopra abbiamo scritta, si lascia esprimere in una forma molto semplice, introducendo il genere $\pi_s$ delle curve segate su $F$ dalle superficie d’ordine $s$. Calcoliamo anzitutto questo $\pi_s$ per mezzo del genere $\pi$ ($=\pi_1$) delle sezioni piane di $s\Sic{55}$; avremo \[ \pi_s=s\pi+\frac{s(s-1)}{2}n-s+1, \] e, sostituendo per $\pi$ il suo valore
\[ \pi=\frac{(n-1)(n-2)}{2}-d, \] risulterà
\[ \begin{aligned} \pi_s&=s\left[\frac{(n-1)(n-2)}{2}-d\right]+\frac{s(s-1)}{2}n-s+1\\ &=\frac{s(n-1)(n-2)}{2}+\frac{s(s-1)}{2}n-s+1-sd. \end{aligned} \]

Ma si ha
\[ \begin{aligned} \frac{s(n-1)(n-2)}{2}-\frac{s(s-1)}{2}n\Sic{56}-s+1&{}\\ &=\binom{n-1+s}{3}-\binom{n-1}{3}-\binom{s-1}{3}, \end{aligned} \] quindi
\[ N_{n-4+s}-1-\binom{s-1}{3}=p_a+\pi_s-1. \]

Concludiamo che \textit{il sistema lineare segato sopra $F$ dalle superficie $\Phi_{n-4+s}$ d’ordine $n-4+s$, che è il sistema aggiunto a quello \Pg{110}$|C_s|$ segato dalle superficie d’ordine $s$, per $s$ abbastanza alto, ha la dimensione}
\[ p_a+\pi_s-1, \] avendo designato con $\pi_s$ il genere di $|C_s|$, $s$-plo del sistema delle sezioni piane.

\Sec{sec.IV.4}{4}{Il genere numerico.}{Il genere numerico}

Riferiamoci sempre ad una superficie $F$ dello spazio ordinario, avente un certo ordine $n$ e singolarità normali. Ci proponiamo di valutare la dimensione del sistema $|C'|$ aggiunto ad un sistema lineare irriducibile $|C|$, appartenente alla $F$. Ricordiamo anzitutto che le curve aggiunte $C'$ segano sopra una $C$ gruppi canonici; staccando la $C$ da $|C'|$ si ha il sistema canonico $|K|$ di dimensione $p_g-1$, quindi, per il gruppo canonico d’intersezione di una $C'$ con una $C$, dovranno passare $\infty^{p_g}$ curve $C'$. Segue di qui che la dimensione del sistema $|C'|$ è data in ogni caso da
\[ r=p_g+\pi-1-\delta(C) \] dove $\delta(C)$ designa la deficienza della serie segata dalle $C'$ su una $C$; si ha in particolare $\delta(C)=0$ e
\[ r=p_g+\pi-1 \] se $|C'|$ sega sopra la $C$ la serie completa $g^{\pi-1}_{2\pi-2}$.

A priori la deficienza $\delta(C)$ dipende dalla scelta del sistema $|C|$; ma possiamo riconoscere una disuguaglianza fondamentale a cui dà luogo la considerazione della somma di due sistemi lineari irriducibili ($\infty^1$ almeno)\Note{1}{s066L-1}{Se si tratta di due fasci è inteso che siano distinti sicchè $|C+L|$ risulti pure irriducibile.}, $|C|$ e $|L|$.

Si ha infatti
\[ \delta(C)\leq\delta(C+L). \]

Supporremo per semplicità che i sistemi $|C|$ ed $|L|$ siano privi di punti base sopra la superficie $F$. Partiamo dalla relazione fondamentale
\[ |(L+C)'|=|L+C'|=|L'+C|. \]

In base a questa relazione il sistema $|C'|$ si otterrà da $|(L+C)'|$, staccando la curva $L$, e ciò importa un numero di condizioni lineari che è dato dalla dimensione della serie segata da $|(L+C)'|$ su $L$, aumentata di una unità.

\leavevmode \Pg{111}Ora la serie indicata su $L$ è la somma delle serie canonica $(LL')$ e dalla\Sic{57} serie segata da $|C|$, la quale è certamente d’ordine maggiore di zero, essendo i sistemi $|C|$ ed $|L|$ ambedue di dimensione maggiore o uguale a uno. \NP{} Ciò posto, designiamo con $\pi$ il genere di $|C|$, con $\varrho$ il genere di $|L|$, e con $i$ il numero delle intersezioni $(LC)$. Allora il genere di $|L+C|$, sarà
\[ \pi'=\pi+\varrho+i-1, \] e quindi la dimensione di $|(L+C)'|$ sarà
\[ p_g+\pi'-1-\delta(L+C)=p_g+\pi+\varrho+i-2-\delta(L+C). \]

Invece la dimensione di $|C'|$ vale
\[ p_g+\pi-1-\delta(C). \]

La differenza fra le due dimensioni è indicata, come si è detto, dalla dimensione della serie non speciale $g$ segnata da $|(L+C)'|$ su $|L|$\Sic{58}, accresciuta di un’unità. Se la serie $g$ è completa e quindi di dimensione
\[ 2\varrho-2+i-\varrho=\varrho+i-2, \] risulta senz’altro
\[ \delta(C)=\delta(L+C); \] se invece la $g$ è deficiente, la deficienza di essa esprime la differenza $\delta(L+C)-\delta(C)$. In ogni caso si ha:
\[ \delta(C)\leq\delta(L+C). \]

Il ragionamento sussiste ancora nel caso in cui i due sistemi $|C|$ ed $|L|$ abbiano dei punti base sopra $F$. I punti base comuni ai due sistemi, o i punti base di $|C|$ che non appartengono ad $|L|$, non hanno a priori alcuna influenza. Se c’è un punto base di $|L|$ che non appartenga a $|C|$ e perciò, almeno virtualmente, neppure a $|C'|$, l’intorno del punto (considerato come curva infinitesima) andrebbe sommato a $|C'|$, ciò che non ne accresce la dimensione; così la conclusione precedente s’estende anche a questo caso.

Osserviamo di più che l’ipotesi fatta su $|L|$\Sic{59} di appartenere ad un sistema irriducibile $\infty^1$ almeno, contiene più del necessario: in realtà la $L$ potrà essere anche una curva isolata e composta di più parti $L_1, L_2, \ldots$, purchè nessuna di queste sia fondamentale per il sistema $|C|$ e semprechè sommando a $|C|$ le $L_1, L_2, \Dots$ successivamente si ottengano sistemi lineari irriducibili di dimensione superiore. Infatti si potrà staccare la $L$ da $|(L+C)'|$ staccando successivamente le sue parti $L_1, L_2 \ldots$, e se queste non sono fondamentali per $|C|$, le serie segate su di esse, di cui ci occorre la dimensione, saranno sempre non speciali, contenendo in sè la serie canonica.

\leavevmode \Pg{112}Ora ricordiamo che si è calcolato la dimensione del sistema segato sopra $F$ dalle superficie aggiunte per $s$ abbastanza elevato; questo sistema, che è l’aggiunto del sistema $s$-plo delle sezioni piane, converrà qui designare con $|L_s\Sic{60}|$. Indicando con $\pi_s$ il genere di $|L_s|$, si è trovato che la dimensione del sistema $|L'_s|$ vale
\[ p_a+\pi_s-1. \]

D’altra parte essa si esprime in funzione del genere geometrico $p_g$ e della deficienza della serie segata da $|L'_s|$ su $L_s$, valendo
\[ p_g+\pi_s-1-\delta(L_s) \]

Di qui si deduce che
\[ \delta(L_s)=p_g-p_a, \] essendo $s$, come si è detto, un numero abbastanza elevato.

Ciò posto si consideri su $F$ un qualunque sistema irriducibile, $\infty^1$ almeno, $|C|$, di un certo genere $\pi$, che supporremo al solito privo di punti base. È chiaro che per $s$ abbastanza elevato vi sono superficie d’ordine $s$ passanti per una $C$, e quindi $|C|$ è contenuto in $|L_s|$, che anzi si presenta come la somma di $|C|$ e di un altro sistema irriducibile $|M|=|L_s-C|$.

Pertanto se ne deduce che
\[ \delta(C)\leq\delta(L_s). \]

Questa conclusione si estende facilmente al caso in cui $|C|$ sia dotato di punti base, con certe molteplicità $i_1, i_2, \ldots$. Infatti, riferendoci ad un valore di $s$ abbastanza alto, si potrà sempre imporre al sistema $|L_s|$ di possedere gli stessi punti base di $|C|$ con le stesse molteplicità, costruendo così un sistema $|\bar{L}_s|$ che contenga $|C|$, e tale anzi che il residuo $|M|=|\bar{L}_s-C|$ sia un sistema lineare irriducibile. Ora è lecito supporre che i punti base di $|\bar{L}_s|$ impongano $\frac{i(i-1)}{2}$ condizioni lineari indipendenti alle curve aggiunte $L'_s$ che debbano passare per un punto $i$-plo con la molteplicità $i-1$. Avremo così un sistema lineare $|\bar{L}_s|$ con gli stessi punti base di $|C|$ per cui risulta ancora
\[ \delta(\bar{L}_s)=p_g-p_a. \] E si dedurrà come innanzi
\[ \delta(C)\leq\delta(\bar{L}_s). \]

In tal guisa abbiamo dimostrato che: \textit{sopra la superficie $F$ la deficienza della serie} (canonica) \textit{che il sistema aggiunto ad un sistema lineare irriducibile $|C|$ sega sopra una $C$ generica ha un valore massimo, \Pg{113}che costituisce un carattere intrinseco della superficie e che eguaglia la differenza $p_g-p_a$ fra il genere geometrico e il genere numerico di essa.} Questo \textit{massimo} è raggiunto per una classe di sistemi lineari appartenenti ad $F$, che comprende in ogni caso i \textit{sistemi abbastanza grandi}, cioè tali che contengano in sè un multiplo d’ordine assai elevato d’un altro sistema irriducibile. Anzi questa classe è definita in guisa che «\,ogni sistema lineare irriducibile \textit{maggiore} di un altro di essa (cioè che lo contenga parzialmente) appartiene alla classe medesima\,».

A priori potrà aversi soltanto una seconda classe ristretta di sistemi lineari $|C|$, per cui la deficienza della serie (canonica) segata su $C$ da $|C'|$ resti inferiore al massimo.

Da quel che si è detto risulta che \textit{il genere numerico $p_a$ di una superficie}, definito direttamente dalle formule di postulazione (sulla superficie data o su una trasformata con singolarità normali) costituisce un carattere \textit{invariante per trasformazioni birazionali} della superficie stessa, non soltanto nel caso in cui si abbia $p_a=p_g$, sì anche quando sia $p_a<p_g$.

Converrà tuttavia distinguere i due casi designando come \textit{superficie regolari} quelle per cui $p_a=p_g$, ed \textit{irregolari} (di irregolarità $p_g-p_a$) quelle per cui $p_a<p_g$.

Per le une e per le altre superficie il risultato ottenuto contiene l’estensione (dalle serie sopra una curva ai sistemi sopra una superficie) del teorema di Riemann-Roch, per ora limitatamente ai sistemi lineari $|C'|$ che sono aggiunti ad altri sistemi irriducibili $|C|$ (di genere $\pi$ e grado $n$). La dimensione di $|C'|$, o almeno un limite inferiore di essa, viene calcolata per mezzo del genere di $|C|$ dalla formula:
\[ r'\geq p_a+\pi-1. \]

Ma è facile esprimere la stessa $r'$ pei caratteri, genere $\pi'$ e grado $n'$, del sistema $|C'|$. Infatti~--- designando con $p^{(1)}$ il genere lineare (relativo) della superficie $F$, e supponendo, per semplicità di discorso, che $|C|$ e $|C'|=|C+K|$ siano privi di punti base su $F$ si avrà
\[ \begin{aligned} \pi'&=\pi+p^{(1)}+2\pi-2-n-1=3\pi-3-n+p^{(1)}\\ n'&=n+(p^{(1)}-1)+4\pi-4-2n=4\pi-5-n+p^{(1)}, \end{aligned} \] e quindi
\[ \pi-1=n'-\pi'+1. \]

Così la dimensione del sistema $|C'|$ sarà
\[ r'\geq p_a+n'-\pi'+1, \] \Pg{114}e similmente, se $|C|$ stesso sia l’aggiunto di un altro sistema irriducibile, la sua dimensione varrà
\[ r\geq p_a+n-\pi+1. \]

Vedremo più avanti come questa \textit{diseguaglianza fondamentale}, che costituisce il \textit{teorema di Riemann-Roch per i sistemi lineari aggiunti}, si estenda, con una piccola modificazione, a tutti i sistemi lineari appartenenti ad una superficie di genere numerico $p_a$. Quindi diremo \textit{regolare} ogni sistema lineare completo non speciale la cui dimensione sia espressa dall’\textit{eguaglianza} precedente, e \textit{sovrabbondante} un sistema per cui valga propriamente la \textit{diseguaglianza}.

\Sec{sec.IV.5}{5}{Complementi.}{Complementi}

Negli sviluppi che precedono ci siamo riferiti ad una superficie $F$ dello spazio ordinario, dotata di singolarità normali: in questa ipotesi abbiamo determinato la postulazione delle superficie aggiunte che sono soggette a passare semplicemente per la curva doppia di $F$. Ma non vi è alcuna difficoltà ad estendere le nostre considerazioni, contemplando anche superficie con singolarità più elevate. Se si vuol seguire la via indicata nei precedenti paragrafi, si sarà condotti anzitutto ad estendere le formule di postulazione, determinando (con Noether) il numero delle condizioni che una curva, d’ordine $m$ e genere $p$, impone alle superficie d’ordine $n$ abbastanza alto che debbano contenerla come $s$-pla, che è\Note{1}{s068L-1}{Cfr. anche \textsc{L.~Campedelli}, \textit{Sulla postulazione di una curva $i$-pla.} (Rend. Circolo Matematico di Palermo, to. 55, 1931).}:
\[ \frac{s(s+1)}{6}[(3n-4s+4)m-(2s+1)(p-1)]. \]\Note{2}{s068L-2}{Da modificare per la presenza di punti multipli della curva.}

E similmente si dovrà valutare il numero delle condizioni imposte alle superficie d’un dato ordine dal possesso di un punto multiplo isolato, che per un punto $s$-plo è
\[ \binom{s+2}{3}. \]

Ma, col complicarsi delle singolarità di $F$, il calcolo della postulazione da cui dipende la dimensione dei sistemi di superficie aggiunte, diventa più difficile, siccome appare già da ciò che abbiamo detto in ordine alla influenza virtuale sul genere dei punti multipli propri di $F$. Giova perciò designare una via più rapida, indipendente dalla natura delle singolarità della superficie $F$. \Pg{115}Indicheremo in ogni caso con $n$ l’ordine di $F$, con $\pi$ il genere delle sue sezioni piane, con $n_s$ e $\pi_s$ i caratteri del sistema $s$-plo, segato su $F$ dalle superficie d’ordine $s$.

Osserviamo anzitutto che, supponendosi determinato il genere numerico $p_a$ (in rapporto ad una trasformata di $F$ con singolarità normali), conosciamo a priori la dimensione dei sistemi di superficie aggiunte ad $F$, e possiamo affermare che le superficie aggiunte $\Phi_{n-3+s}$ per $s$ abbastanza grande, segano su $F$ un sistema lineare completo di dimensione
\[ p_a+\pi_s\Sic{61}-1, \] che a sua volta sega una serie completa d’ordine $2\pi-2+sn$ sulla sezione piana $C$ di $F$. Perciò le $\Phi_{n-3+s}$ segano su ogni piano il sistema completo delle curve d’ordine $n-3+s$ aggiunte alla sezione piana $C$.

Ciò posto si vede che \textit{le dimensioni dei sistemi lineari delle superficie $\Phi_{n-3+s}$ aggiunte ad $F$, per $s$ abbastanza grande, formano una progressione aritmetica del terzo ordine che ha per ragione}
\[ \pi+sn+\frac{s(s-3)}{2}. \]

Questa progressione, prolungata per i valori più piccoli di $s$, vale a definire in ogni caso l’\textit{espressione virtuale} del numero delle superficie aggiunte di dato ordine linearmente indipendenti, e in particolare il \textit{genere numerico} $p_a$.

In questo senso si può dire che la progressione aritmetica anzidetta, che è d’altronde una conseguenza delle formule di postulazione, tiene luogo della conoscenza effettiva di queste formule\Note{1}{s068R-1}{Indipendentemente dalla circostanza che il gruppo base assegnato alle $\Phi$ sia costituito dalle singolarità di una superficie $F$ rispetto a cui le $\Phi$ debbono essere aggiunte, si può dimostrare che i numeri esprimenti la dimensione del sistema della\Sic{62} superficie $\Phi$ d’ordine abbastanza alto costrette a passare con certe molteplicità per i punti e per le curve di un gruppo base assegnato, danno luogo sempre ad analoga progressione aritmetica del terzo ordine, la cui conoscenza vale, in molti casi, a supplire la conoscenza effettiva delle formule di postulazione. Cfr.~\textsc{G.~Castelnuovo}, \textit{Alcuni risultati sui sistemi lineari di curve appartenenti ad una superficie algebrica.} Mem. Soc. It. delle scienze (detta dei XL), serie III, t.~10, 1896. Riportato nelle “\,Memorie scelte\,„ pag.~335.}. \NP{} Riprendiamo a considerare i sistemi delle superficie $\Phi_{n-3+s}$ aggiunte alla $F$.

Indichiamo con $h\geq0$ il più piccolo numero tale che per $s\geq h$ codesti sistemi seghino su un piano la totalità delle curve aggiunte dello stesso ordine; vuol dire che, se non è $h=0$, il sistema delle $\Phi_{n-3+h-1}$ (che è d’ordine maggiore od uguale ad $n-3$) segherà su un piano un sistema di curve aggiunte non completo, con la \Pg{116}deficienza $\delta_{h-1}>0$. Per $s<h-1$ i sistemi delle $\Phi_{n-3+s}$ ($s=0, 1, \Dots\ h-2$) segheranno sullo stesso piano sistemi di curve aggiunte, completi o no, che a priori potranno supporsi avere le deficienze
\[ \delta_0\geq0,\quad \delta_1\geq0,\quad \Dots,\quad \delta_{h-2}\geq0. \]

Ora abbiamo visto che, in corrispondenza alla deficienza $\delta_{h-1}$, e in confronto della sua espressione virtuale, cresce appunto di $\delta_{h-1}$ la dimensione del sistema delle superficie aggiunte d’ordine $n-3+h-2$ e quella del sistema delle curve da esse segato su $F$, che varrà
\[ p_a+\pi_{h-2}\Sic{63}-1+\delta_{h-1}. \]

Similmente se $\delta_{h-2}>0$ crescerà, in senso analogo, di $\delta_{h-2}$ la dimensione del sistema segato dalle $\Phi_{n-3+h-3}$, che varrà
\[ p_a+\pi_{h-3}\Sic{64}+\delta_{h-2}+\delta_{h-1}. \]

Infine la dimensione del sistema canonico, segato dalle $\Phi_{n-4}$, risulterà
\[ p_g-1=p_a-1+\delta_0+\delta_1+\Dots+\delta_{h-1}. \]

Cioè l’\textit{irregolarità $p_g-p_a$ della superficie eguaglia la somma delle deficienze dei sistemi di curve segati sopra un piano dalle superficie aggiunte ad $F$, d’ordine}
\[ n-3+s\qquad \text{per}\qquad s=1\Sic{65},2,\Dots \]

Possiamo precisare alquanto gli enunciati che precedono, dimostrando anzitutto che \textit{se le superficie aggiunte di un ordine maggiore od uguale ad $n-2$ segano sopra un piano il sistema completo delle curve aggiunte dello stesso ordine, lo stesso accade per tutti i sistemi lineari di superficie aggiunte, d’ordine superiore.} (Si dirà poi come l’enunciato si estenda per $s=0$, cioè al caso in cui le superficie aggiunte d’ordine $n-3$ segano su un piano il sistema completo delle aggiunte di quest’ordine).

Per dimostrare il teorema enunciato, potremo passare dai sistemi delle superficie $\Phi$ ai sistemi di curve da essi segati sopra $F$, e quindi alle serie che questi sistemi segano sopra una sezione piana $C$ di $F$. E basterà stabilire che: «\,se le curve del sistema $|sC+C'|$, per $s\geq1$, segano su $C$ la serie completa, anche la serie segata su $C$ dalle curve di $|(s+1)C+C'|$ è certo completa\,».

Supporremo dapprima che sia $s>1$ e ---~per semplicità di discorso~--- facciamo $s=2$. L’ipotesi è dunque che le curve di $|2C+C'|$, sezioni delle $\Phi_{n-1}$ aggiunte, seghino su $C$ la serie completa $g$ d’ordine $2\pi-2+2n$ determinata dalle curve aggiunte $\varphi_{n-1}$. Ed evidentemente basta mostrare che la somma minima di questa $g$ e della serie segata dalle rette è necessariamente completa.

\leavevmode \Pg{117}Si tratta insomma di stabilire (con \textsc{Castelnuovo}) il seguente:

\textit{Lemma sulla integrità della somma di due serie appartenenti ad una curva.}

Sopra una curva di genere $\pi$ si sommi ad una serie completa e non speciale $g_m$ di un certo ordine $m$ una serie $\infty^1$ almeno $g_n$ senza punti fissi, che sia contenuta in $g_m$ e dia come residua rispetto a questa una serie non speciale; la somma minima di $g_m$ e $g_n$ è necessariamente completa.

Infatti si sommino alla $g_m$, che è di dimensione $m-\pi$ due gruppi $G$ e $G'$ della $g_n$, da ritenere come fissi: si avranno così due serie lineari d’ordine $n+m$ e di dimensione $m-\pi$, che hanno a comune la serie formata da $2n$ punti fissi costituenti il gruppo $G+G'$ e dai gruppi della $|g_m-g_n|$ che è una serie d’ordine $m-n$, supposta non speciale, e perciò di dimensione
\[ m-n-\pi. \]

Pertanto le nostre due serie, che hanno come fissi i gruppi $G$ e $G'$, saranno contenute in una serie di dimensione minima
\[ m+n-\pi \] che risulta dunque completa, c. d. d.

Questo lemma si applica immediatamente al caso $h\geq2$. Ma, con lieve modificazione, il ragionamento si estende al caso $h=1$ (non però ad $h=0$). Si tratta di provare che sommando alla serie $g_{2\pi-2+n}$ segata su $C$ dalle curve aggiunte $\varphi_{n-2}$ la serie segata dalle rette, si ottiene sempre, come somma minima, la serie completa segata dalle $\varphi_{n-1}$.

Infatti si sommino alla $g_{2\pi-2+n}$ due gruppi fissi $G$ e $G'$ segati da due rette $a$ e $a'$ del piano; si avranno due serie lineari di dimensione $\pi-2+n$, che hanno a comune la $g^{\pi-1}_{2\pi-2}$ canonica (non già di dimensione $\pi-2$, ma di dimensione $\pi-1$): la somma minima delle due serie coi due gruppi fissi $G$ e $G'$ è ora una serie d’ordine $2\pi-2+2n$ e di dimensione $\pi-2+n\Sic{66}-1$ anzichè $\pi-2+n$. Questa serie, non completa, viene segata su $C$ dal sistema di tutte le $\varphi_{n-1}$ che passano per il punto comune alle rette $a$ e $a'$. Ora il minimo sistema lineare contenente entro di sè due sistemi di $\varphi_{n-1}$ con un punto base diverso è il sistema completo di tutte le $\varphi_{n-1}$. Risulta pertanto che la somma minima della serie $g_{2\pi-2+n}$ e della serie segata dalle rette del piano riesce necessariamente la serie completa segnata dalle $\varphi_{n-1}$.

\Sec{sec.IV.6}{6}{Nota sulle condizioni di regolarità di una superficie.}{Nota sulle condizioni di regolarità di una superficie}

Abbiamo veduto che, data una superficie $F$ d’ordine $n$ dello spazio ordinario, che per semplicità vogliamo supporre dotata di singolarità \Pg{118}normali, se le $\Phi_{n-2}$ aggiunte a questa, d’ordine $n-2$, segano su un piano il sistema completo delle curve aggiunte alla sezione di $F$, lo stesso accade per le superficie $\Phi_{n-2+r}$ aggiunte d’ordine $>n-2$; in questo caso dunque la irregolarità $p_g-p_a$ della superficie è uguale alla deficienza della serie (canonica) segata sulle sezioni piane $C$ di $F$ dalle $\Phi_{n-3}$. In particolare, se le $\Phi_{n-3}$ segano sulle dette $C$ la serie canonica completa, l’irregolarità $p_g-p_a=0$, ossia la superficie $F$ è regolare.

Ma il criterio di regolarità, così stabilito da \textsc{Enriques}, può ridursi ad altro più semplice.

\textit{La superficie $F$, d’ordine $n$ dello spazio ordinario è regolare $(p_a=p_g)$ se le superficie $\Phi_{n-3}$ d’ordine $n-3$, aggiunte ad essa, segano su una sezione piana la serie canonica completa.}

Daremo un rapido cenno della dimostrazione che \textsc{Castelnuovo}\Note{1}{s070L-1}{\textit{Alcune proprietà fondamentali dei sistemi lineari di curve tracciati sopra una superficie algebrica.} Annali di Mat., serie II, t.~25 (1897). Cfr.~\textit{Memorie scelte.} XXIII.} ha recato di questo teorema. Conviene anzitutto stabilire il

\textit{Lemma.} -- Se un gruppo di $m<n$ punti della nostra superficie $F$ scelti fra gli $n$ punti segati da una retta $a$, appartiene ad una serie speciale $g_m^h$, di dimensione $h\geq1$, sopra una sezione piana $C$ per $a$, lo stesso accade per ogni altra sezione di $F$ con un qualsiasi piano per $a$.

È una conseguenza immediata dell’ipotesi che le $\Phi_{n-3}$ seghino sulle sezioni piane $C$ di $F$ la serie canonica completa. Infatti, per il teorema di Riemann-Roch, un gruppo della detta $g_m^h$ su $C$ offre precisamente $m-h$ condizioni ai gruppi canonici di $C$, ovvero anche alle $C'$, che debbono contenerlo: ma il numero di tali condizioni è indipendente dalla scelta di una particolare $C$ del fascio segato su $F$ dai piani per $a$.

Sulla base del lemma anzidetto siamo in grado di riconoscere che «\,se le $\Phi_{n-3}$ segano la serie canonica completa sulle sezioni piane $C$ di $f\Sic{67}$, la serie caratteristica del sistema completo $|C|$ riesce completa\,». \NP{} Sappiamo che il sistema completo $|C|$ si può costruire su $F$ mercè il sistema lineare di tutte le aggiunte $\Phi_{n-2}$ che passano per la sezione $C'$ di una $\Phi_{n-3}$ (teorema del resto). Basterà quindi mostrare che codeste $\Phi_{n-2}$ per una $C'$ segano sopra un piano la serie completa delle curve $\varphi_{n-2}$ d’ordine $n-2$ aggiunte alla sezione di $F$.

A tal uopo si cerchi di costruire una superficie $\Phi_{n-2}$ aggiunta ad $F$, come luogo di una curva $\varphi_{n-2}$ dello stesso ordine $n-2$ aggiunta alla sezione $C$ di un piano $\alpha$ variabile in un fascio, che abbia per asse una retta generica dello spazio, $a$, non incidente a $C'$. Alla $\varphi_{n-2}$ s’imporrà: \Pg{119}1) di passare per i $2\pi-2$ punti di un gruppo canonico, se zione\Sic{68} di $C'$; \NP{} 2) di passare per $s-1$ punti, $A_1, A_2, \Dots A_{s-1}$, scelti fra gli $n$ punti comuni a $C$ e alla retta $a$, designando $s$ la dimensione della serie caratteristica di $C$ resa completa, cioè la dimensione della serie completa cui appartiene la $g_n$ segata sulla $C$ dalle rette del piano $\alpha$;

3) e infine di toccare un piano $\gamma$, passante per un punto $A_1$ di codesto gruppo di $s-1$ punti e non contenente $a$.

Le condizioni 1) e 2) determinano, in un piano generico per $a$, un fascio di curve $\varphi_{n-2}$, cui appartiene la curva composta della retta $a$ e della $\varphi_{n-3}$ passante per il gruppo canonico di $C$ sezione di $C'$. Aggiungendo la condizione 3) resta determinata nel piano \textit{una} curva $\varphi_{n-2}$; e, al variare di questo piano, la $\varphi_{n-2}$ così costruita descriverà una superficie $\Phi_{n-2+h}$, aggiunta ad $F$ che a priori potrà essere d’un ordine $n-2+h>n-2$, passando $h$ ($>0$) volte per la retta $a$. Per il nostro scopo occorre dimostrare che deve essere $h=0$. Si supporrà dunque $h>0$ e si ridurrà all’assurdo questa ipotesi.

A tal uopo si osservi che, essendo $h>0$, si avranno, in un punto $A_s$ di $a$, $h$ piani tangenti alla $\Phi_{n-2+h}$, uno qualunque dei quali $\bar{\alpha}$ segherà questa superficie secondo una curva composta della retta $a$ contata $h$ volte e di una $\varphi_{n-2}$ passante per gli $s$ punti $A_1A_2\Dots A_{s-1}A_s$. Ora si può porre $A_s$ in una delle $n-(s-1)$ intersezioni della superficie $F$ o della curva $\bar{C}$ sezione di $\bar{\alpha}$ con $a$, fuori di $A_1A_2\Dots A_{s-1}$: siccome la $\bar{\varphi}_{n-3}$ sezione di $\bar{\alpha}$ non passa per $A_1$ (essendo $a$ non incidente a $C'$), bisogna che il gruppo di punti $A_1A_2\Dots A_s$ appartenga, non già ad una, ma ad un fascio di curve $\varphi_{n-2}$ aggiunte alla sezione $\bar{C}$ di $F$ con $\bar{\alpha}$, e quindi che codesto gruppo appartenga ad una $g_s^1$ speciale, di dimensione (almeno) eguale ad 1. Ma questo non può accadere sopra un particolare piano $\bar{\alpha}$ per $a$, senza che accada per tutti i piani $\alpha$. Pertanto si deduce che $h=0$, e così riusciamo a costruire una superficie $\Phi_{n-2}$ aggiunta ad $F$ che soddisfi alle condizioni di:

1) passare per una curva $C'$ sezione di $f\Sic{69}$ con una aggiunta $\Phi_{n-3}$; \NP{} 2) passare per $s-1$ fra gli $n$ punti intersezioni di $F$ con una retta $a$;

3) toccare un piano $\gamma$ per uno di questi punti.

Variando i punti che figurano nella condizione 2) si possono ottenere $\infty^{s+1}$ $\Phi_{n-2}$ per $C'$, le quali segano, su un piano generico $\alpha$, $\infty^s$ curve $\varphi_{n-2}$, cioè la totalità delle curve aggiunte $\varphi_{n-2}$ passanti per il gruppo canonico $G_{2\pi-2}$ sezione di $C'$. Ciò significa che le $\Phi_{n-2}$ per $C'$ segano su $F$ un sistema lineare $|C|$ di dimensione $s+1$, che ha la serie caratteristica completa, c. d. d.

Per stabilire il teorema di Castelnuovo basta ormai rilevare che: «\,sopra una curva $C$ di genere $\pi(>0)$ la somma minima della serie \Pg{120}canonica $g_{2\pi-2}^{\pi-1}$ e d’un’altra serie completa $g_n^s$, priva di punti fissi e non composta con una involuzione, è sempre completa\,».

Ciò risulta dall’osservare che un gruppo $G_n$ della seconda serie presenta $s$ condizioni indipendenti ad un gruppo della stessa $g_n^s$ che debba contenerlo e $n-s$ condizioni ad un gruppo della serie canonica, quindi\Note{1}{s071L-1}{Cfr.~\textsc{Castelnuovo}, \textit{Sui multipli di una serie lineare di gruppi di punti appartenente ad una curva algebrica.} Rendic. Circolo di Palermo, 1893. \textit{Memorie scelte}, VIII.} almeno
\[ s+n-s-1=n-1 \] condizioni ad un gruppo della serie somma minima $g_{2\pi-2+n}=g_{2\pi-2}^{\pi-1}+g_n^s$; perciò la dimensione di questa supera di (almeno) $n-1$ la dimensione della serie canonica, e vale dunque
\[ (n-1)+\pi-1=n+\pi-2: \] vuol dire che la serie minima $g_{2\pi-2}^{\pi-1}+g_n^s$ ha la dimensione della serie completa $g_{2\pi-2+n}^{\pi-2+n}$, ossia coincide con questa.

\textit{Nota.} -- Il teorema di Castelnuovo che esprime le condizioni di regolarità della superficie, in relazione al sistema $|C|$ delle sue sezioni piane, si estende facilmente ai sistemi lineari irriducibili $|C|$ anche non semplici, come l’autore stesso ha avvertito. Avremo dunque:

\textit{La condizione necessaria e sufficiente perchè una superficie sia regolare $(p_a=p_g)$ è che il sistema $|C'|$ aggiunto ad un sistema lineare irriducibile $|C|$, di genere $\pi>0$, $\infty^2$ almeno, seghi sulla $C$ generica la serie canonica completa, cioè che sia di dimensione $p_g+\pi-1$.}

\textit{Ogni sistema lineare irriducibile completo appartenente ad una superficie regolare ha la serie caratteristica completa.}

Ritroveremo più avanti quest’ultimo teorema come caso particolare di una proprietà relativa alla deficienza della serie caratteristica dei sistemi lineari completi appartenenti a superficie irregolari.

\Sec{sec.IV.7}{7}{Esempi di superficie irregolari.}{Esempi di superficie irregolari}

Gli sviluppi che precedono vengono illustrati da qualche esempio. Per la superficie generale d’ordine $n$, priva di singolarità, le superficie aggiunte $\Phi_{n-4}$ costituiscono la totalità delle superficie d’ordine $n-4$; il numero effettivo di queste, linearmente indipendenti, è uguale al numero virtuale\NoteText{2}{s071L-2}{Se si vogliono applicare le formule generali di postulazione, si deve ritenere che la curva doppia d’ordine $n\Sic{70}=0$ sia di genere $\varrho=1$.}
\[ p_g=p_a=\binom{n-1}{3}=\frac{(n-1)(n-2)(n-3)}{6}\NoteMark{2}{s071L-2}. \]

\leavevmode \Pg{121}Dunque, le superficie generali del proprio ordine sono regolari; in particolare i piani, le quadriche e le superficie cubiche che non siano coni, quindi anche tutte le superficie razionali hanno il genere superficiale
\[ p_g=p_a=0. \]

Ora, se s’impone ad una superficie d’ordine $n$ di possedere una curva doppia, d’ordine relativamente piccolo, si ottengono del pari superficie regolari; se invece si vuole che la superficie possegga una curva doppia d’ordine piuttosto alto, si trova a priori un numero di condizioni che eccede il numero dei parametri da cui dipende la superficie del dato ordine; pertanto riesce difficile, per questa via, ottenere esempi di superficie irregolari.

Ma si prenda a considerare un cono $F$ d’un ordine $n>2$, e di genere $p>0$, e sia $O$ il suo vertice (punto $n$-plo); qui mancano certo le superficie aggiunte d’ordine $n-4$, che dovrebbero passare per il punto $O$ con la molteplicità $n-2>n-4$, sicchè risulta (come già sappiamo)
\[ p_g=0. \]

Mancano anche per la stessa ragione le superficie $\Phi_{n-3}$ aggiunte ad $F$ che dovrebbero segnare su di essa $p_a+p$ curve aggiunte alle sezioni piane linearmente indipendenti, sicchè
\[ p_a+p\leq 0, \] cioè
\[ p_a\leq -p. \]

Ma esistono invece dei coni aggiunti $\Phi_{n-2}$ (con $O$ $(n-2)$-plo) i quali segano sopra un piano il sistema completo delle curve d’ordine $n-2$ aggiunte alla sezione di $F$. Perciò i nostri risultati ci autorizzano a dire che il genere numerico
\[ p_a=-p. \]

Si conclude che \textit{le rigate di genere $p$ hanno il genere numerico $-p$ e l’irregolarità}
\[ p_g-p_a=p. \]

Questo teorema riesce dimostrato trasformando la rigata in un cono; ma anche senza eseguire questa trasformazione si può ripetere il ragionamento precedente, basato su ciò, che: $1^\circ)$ non esistono sulla superficie curve aggiunte alle sezioni piane $C$; e $2^\circ)$ le curve di $|C+C'|$ (sezioni delle aggiunte $\Phi_{n-2}$) segano su una $C$ la serie completa.

L’esempio delle rigate è noto fino dai primi studi di A.~\textsc{Cayley}\Note{1}{s071R-1}{\textit{\Lang{english}{On the deficiency of certain surfaces.}} Math. Annalen, Bd.~III.} \Pg{122}(1871) e di M.~\textsc{Noether}, che hanno riconosciuto l’espressione virtuale del genere diventare in questo caso negativa. Successivamente il primo esempio di superficie irregolare, per cui $p_g>0$ è stato indicato da G.~\textsc{Castelnuovo}\Note{1}{s072L-1}{Cfr.~G.~\textsc{Castelnuovo}, \textit{Osservazioni intorno alla geometria sopra una superficie.} Rend. Ist. Lombardo, 1891. Nota I. “\,Memorie scelte\,„ n.~XVII.}.

Si imponga ad una superficie $F_6$ d’ordine 6 di possedere 8 punti tripli $A_1,A_2,\ldots,A_8$ in posizione arbitrariamente assegnata nello spazio. Le $F_6$ dipendono da 83 costanti, l’imposizione di un punto triplo importa 10 condizioni lineari, quindi le $F_6$ che passano triplamente per $A_1,\mathinner{\Dots},A_8$ saranno $\infty^3$, e si spezzeranno nelle terne di quadriche (appartenenti a un fascio) che passano per quegli 8 punti. Ma invece di prendere $A_1,A_2,\mathinner{\Dots},A_8$ in posizione arbitraria, si supponga che essi costituiscano il gruppo base di una rete di quadriche $\Phi_2$. In questo caso, combinando linearmente le terne di $\Phi_2$, si otterrà un sistema lineare di $F_6$ irriducibili, di dimensione 9\Note{2}{s072L-2}{Si può dimostrare che il sistema delle $F_6$ con gli otto punti tripli non può avere dimensione $r>9$, valutando $r$ per mezzo della dimensione del sistema che queste $F_6$ segano sopra una quadrica della rete.}. \NP{} Ora le $F_6$ così costruite risultano di genere $p_g=3$, avendo come aggiunte d’ordine $6-4=2$ le quadriche $\Phi_2$ della rete considerata. Ma gli 8 punti base $A_1,A_2,\mathinner{\Dots},A_8$ impongono alle $\Phi_2$ sette condizioni lineari indipendenti invece di otto, che è il numero virtuale di queste condizioni. Perciò il genere numerico delle $F_6$ vale \[ p_a=p_g-1=2. \]

È interessante notare che quello costruito è il primo caso di una serie di esempi analoghi. Si possono costruire in generale superficie irriducibili d’ordine $2n$ $(n\geq 3)$ che posseggono 8 punti $n$-pli nei punti base di una rete di quadriche: queste $F_{2n}$ risultano irregolari di genere
\[ p_g=\frac{n(n-1)}{2} \] e
\[ p_a=n-1. \]

Qui interessa osservare che le quadriche della rete segano sopra una $F_{2n}$ un sistema lineare composto con quartiche ellittiche, e queste quartiche formano su $F_{2n}$ un fascio irrazionale di genere
\[ p_g-p_a=\frac{(n-1)(n-2)}{2}; \] infatti il genere del fascio eguaglia il genere del cono osculatore della $F_{2n}$ in uno dei punti $A$, che è punto base per il fascio delle quartiche stesse.

\leavevmode \Pg{123}Aggiungiamo che la serie degli anzidetti esempi, indicati da \textsc{Castelnuovo}, si lascia generalizzare come ha mostrato L.~\textsc{Campedelli} (1936)\Note{1}{s072R-1}{L.~\textsc{Campedelli}, in Atti R. Accademia di Torino, 1936.}.

La costruzione di una $F_{2n}$ irriducibile con 8 punti $n$-pli dipende invero da quella di un fascio lineare di curve ellittiche d’un ordine $m\Sic{71}$ divisore di $n$ $(n=ms)$, che possegga 8 punti base $s$-pli sopra una quadrica: questo gruppo di punti base appartiene sempre ad una quartica ellittica, e dà su questa un gruppo proveniente dalla divisione per $n$ della serie segata sulla curva da tutte le superficie d’ordine $2n$. Il fascio delle curve ellittiche di cui si tratta si lascia proiettare sul piano da uno dei suoi punti base in un fascio di Halphen di curve $C_{3m}$ con 9 punti base $m$-pli.

A partire dal fascio indicato sopra una quadrica si ottengono superficie $F_{2n}$, con 8 punti $n$-pli, irregolari, che posseggono sempre un fascio irrazionale di genere $p_g-p_a$.

\textit{Nota.} -- In base al teorema del \S~6 che afferma l’integrità della serie caratteristica d’un sistema lineare completo sopra una superficie regolare, si riconosce in generale che «\,il possesso d’un fascio irrazionale (di genere $\pi>0$) di curve, porta che la superficie sia irregolare\,».

Più precisamente troveremo che la superficie ha l’irregolarità $p_g-p_a\geq\pi$. Ma di ciò più avanti.

\Sec{sec.IV.8}{8}{Il teorema di Riemann-Roch per le superficie: sistemi più ampi del sistema canonico.}{Il teorema di Riemann-Roch per le superficie: sistemi più ampi del sistema canonico}

Abbiamo riconosciuto che un sistema lineare di grado $n$ e genere $\pi$, che sia l’aggiunto di un altro sistema irriducibile sopra una superficie di genere numerico $p_a$, ha la dimensione
\[ r\geq p_a+n-\pi+1, \] e questa disuguaglianza fondamentale, pur nelle condizioni restrittive che qui sono supposte, costituisce un’estensione alle superficie del noto teorema di Riemann-Roch relativo alle curve. Conviene anzitutto rendersi conto del significato della restrizione che $|C|$ sia il sistema aggiunto di un altro sistema irriducibile. Per semplicità di discorso riteniamo che $|C|$ sia privo di punti base sulla superficie $F$, e lo stesso accada pel sistema $|L|$ di cui esso è l’aggiunto. Designando con $|K|$ il sistema canonico avremo
\[ |C|=|L+K|. \]

\leavevmode \Pg{124}Così la condizione imposta a $|C|$ di essere l’aggiunto di un altro sistema, si traduce in quella di contenere il sistema canonico, dando luogo ad un sistema residuo $|L|$, d’ordine maggiore di zero, o, come diremo, di essere \textit{più ampio} del sistema canonico.

Un sistema $|C|$ più ampio del sistema canonico $|K|$ si potrà sempre ritenere come l’aggiunto del sistema
\[ |L|=|C-K|, \] ma non si può dire a priori che $|L|$ sia irriducibile. Anzi vi sono dei casi in cui, pur accrescendo la dimensione di $|C|$ col moltiplicarlo per un numero grande ad arbitrio, il sistema $|L|$ sempre riesce riducibile, contenendo delle componenti fisse, non connesse con le componenti variabili. Ciò accade invero se $|C|$ è il sistema delle sezioni piane di una superficie $F$ la quale possegga un punto multiplo proprio influente sul genere, per esempio un punto multiplo isolato, d’ordine $\nu\geq 3$, che rappresenta una curva fondamentale $\theta$ di $|C|$, sebbene qui sia facile riconoscere che la disuguaglianza di cui si tratta (dimensione di $|C|\geq p_a+n-\pi+1$) sussiste a più forte ragione. Infatti, designando con $\bar{n}$ e $\bar{\pi}$ i caratteri del sistema $\bar{C}\Sic{72}=|C-\theta|$, avremo che $|\bar{C}|$ è l’aggiunto del sistema irriducibile $|\bar{L}|=|L-\theta|$:
\[ |\bar{C}|=|\bar{L}'|, \] e quindi la dimensione di $|\bar{C}|$ è
\[ \bar{r}\geq p_a+\bar{n}-\bar{\pi}+1; \] ora il grado di $\theta$ è $-\nu$ e il suo genere $\varrho=\frac{(\nu-1)(\nu-2)}{2}\geq 1$, quindi si avrà
\[ \begin{aligned} n&=\bar{n}-\nu\Sic{73}\\ \pi&=\bar{\pi}+\varrho+\nu-1 \end{aligned} \] e di conseguenza la dimensione di $|C|$, $r>\bar{r}$, varrà
\[ r>p_a+n-\pi+1. \]

Ma, per procedere rigorosamente con la massima generalità, dimostreremo che ogni sistema lineare $|C|$ più ampio del sistema canonico $|K|$ ha la dimensione $r\geq p_a+n-\pi+1$, ricorrendo ad altre considerazioni che valgono ugualmente per sistemi $|C|$ riducibili o irriducibili.

Data sopra la superficie $F$ una curva $C$ irriducibile o riducibile, possiamo sempre supporre che le superficie aggiunte ad $F$, $\Phi_{n-4+s}$ (d’ordine $n-4+s$ abbastanza alto) che siano costrette a passare per $C$ non passino di conseguenza per un’altra curva o per punti \Pg{125}fuori di $C$ e della curva doppia\Note{1}{s074R-1}{Ciò risulta dall’osservare che nelle formule di postulazione relative ad una curva composta (o ad una curva e a un gruppo di punti) ciascuna componente porta un numero effettivo di condizioni.}. Ciò posto la curva $C$ sarà contenuta nel sistema $|L'_s|$ segato su $F$ dalle $\Phi_{n-4+s}$, e darà rispetto a questo un sistema residuo irriducibile (senza punti base)
\[ |D|=|L'_s-C|. \]

Ora, designando con $r'_s$ la dimensione, con $\pi'_s$ e $n'_s$ il genere e il grado di $|L'_s|$, abbiamo trovato
\[ r'_s\geq p_a+n'_s-\pi'_s+1 \] (anzi in questo caso vale proprio il segno di eguaglianza); staccando una curva $D$, si troverà che il sistema residuo $|C|=|L'_s-D|$ deve avere la dimensione
\[ r\geq p_a+n-\pi+1, \] qualora si sappia che la serie segata da $|L'_s|$ su $D$ è non speciale, siccome può affermarsi nel caso che $|C|$ sia più ampio del sistema canonico $|K|$, le cui curve segano su $D$ gruppi residui della serie caratteristica di $D$.

Sviluppiamo il calcolo introducendo i caratteri genere $\varrho$ e grado $\nu$ di $D$ e il numero $t$ delle intersezioni di $C$ e $D$. La serie segata da $|L'_s|$ su $D$ avrà l’ordine $\nu+t$, e (se sia completa) la dimensione $\nu+t-\varrho$, quindi lo staccamento di $D$ diminuisce di $\nu+t-\varrho+1$ al più la dimensione $r'_s$ di $|L'_s|$; segue
\[ r\geq r'_s-(\nu+t-\varrho+1). \]

D’altra parte
\[ \begin{aligned} n'_s&=n+\nu+2t\\ \pi'_s&=\pi+\varrho+t-1 \end{aligned} \] e quindi
\[ n'_s-\pi'_s=n-\pi+\nu-\varrho+t+1; \] per conseguenza
\[ r\geq p_a+n-\pi+1. \]

Abbiamo così dimostrato che: \textit{per i sistemi lineari irriducibili o riducibili di grado $n$ e genere $\pi$ più ampi del sistema canonico, la dimensione vale sempre}
\[ r\geq p_a+n-\pi+1. \]

Questa diseguaglianza costituisce il cosidetto teorema di Riemann-Roch per le superficie, che si estenderà poi ---~nel modo che vedremo~--- ai sistemi lineari qualunque.

\leavevmode \Pg{126}Intanto, riferendoci ai \textit{sistemi più ampi del sistema canonico} distingueremo:

1) i sistemi \textit{regolari} per cui vale l’eguaglianza
\[ r=p_a+n-\pi+1 \]

2) e i sistemi \textit{sovrabbondanti} per cui invece
\[ r>p_a+n-\pi+1. \]

Abbiamo già veduto che esistono certi sistemi regolari, chè tali sono gli aggiunti ai multipli d’ordine assai elevato d’un sistema irriducibile $|L|$.

Il risultato che abbiamo ottenuto porta subito conseguenze notevoli.

Sia $|C|$ un \textit{sistema lineare irriducibile} di genere $\pi$ e grado $n$, \textit{più ampio del sistema canonico e regolare} sopra la superficie $F$, e si sommi ad esso una curva irriducibile $D$ di genere $\varrho$ e grado $\nu$, la quale intersechi le $C$ in un certo numero $m$ $(>0)$ di punti.

Il grado e il genere di $|C+D|$ sono rispettivamente
\[ n+\nu+2m \] e
\[ \pi+\varrho+m-1; \] e quindi la loro differenza vale
\[ (n-\pi)+(\nu-\varrho)+m+1>n-\pi \] se sia
\[ m\geq\varrho-\nu. \]

Si deduce che \textit{il sistema $|C+D|$ ha, in tale ipotesi, dimensione maggiore di}
\[ p_a+n-\pi+1 \] che è la dimensione di $|C|$, e perciò è certo \textit{irriducibile}.

Inoltre questo sistema $|C+D|$ sarà \textit{regolare} e dovrà segare su $D$ una serie (non speciale) completa, altrimenti staccando $D$ si otterrebbe un sistema $|C|$ sovrabbondante.

Si avverta che questo ampliamento di $|C|$ sarebbe impossibile per $m=0$, cioè se la curva $D$ fosse fondamentale per $|C|$; in questo caso dovrà dunque aversi $\nu-\varrho<0$, il che resulta a priori dall’osservare che la curva fondamentale $D$ di genere $\varrho\geq 0$, deve avere il grado negativo: $\nu<0$, essendo $-\nu$ il numero delle intersezioni di $D$ colle sue curve residue (di $|C-D|$).

Se nell’osservazione precedente s’inverte l’ufficio di $|C|$ e $|D|$, si è condotti ad affermare: \textit{dato sopra la superficie $F$ un sistema lineare} (virtualmente privo di punti base) $|C|$, \textit{comunque riducibile, \Pg{127}si può sempre sommargli un sistema lineare irriducibile regolare $|D|$ in guisa da ottenere un sistema irriducibile $|D+C|$ egualmente regolare.}

È sufficiente assumere come sistema $|D|$ il multiplo $|L_s|=|sL|$ d’un sistema regolare $|L|$ privo di curve fondamentali, e perciò avente colle $C$ (o colle componenti di esse) un numero d’intersezioni grande con $s$. Nel caso che le curve $C$ siano riducibili, p. es., $C=C_1+C_2+\mathinner{\Dots}$, si sommerà anzitutto un multiplo di $|L|$ a $C_1$ e poi il sistema irriducibile (ampio quanto si vuole) così ottenuto a $C_2$ e così di seguito, finchè si pervenga ad un sistema $|sL+C|$ irriducibile.

\Sec{sec.IV.9}{9}{Eliminazione delle curve eccezionali.}{Eliminazione delle curve eccezionali}

Riprendiamo le considerazioni del paragrafo precedente in ordine alla somma di una curva ad un sistema lineare regolare $|C|$, sopra una superficie $F$. E prendiamo come curva sommanda a $|C|$ una curva eccezionale $\omega$ di genere $\varrho=0$ e di grado $\nu\geq -1$. Se essa non è fondamentale per $|C|$, e quindi incontra le $C$ in $m>0$ punti, sommandola a $|C|$ si otterrà sempre un sistema lineare di maggior dimensione, irriducibile e regolare come $|C|$. E le curve di questo sistema somma avranno con essa $m+\nu$ intersezioni. Perciò la $\omega$ potrà sommarsi successivamente a $|C|$, e si otterrà una serie illimitata di sistemi di dimensione crescente se è $\nu\geq 0$, cioè nel caso in cui la $\omega$ sia una curva eccezionale di seconda specie. Invece se la $\omega$ è di prima specie $(\nu=-1)$, la serie dei sistemi ottenuta si arresterà al sistema $|C+m\omega|$ per cui la $\omega$ diventa fondamentale.

Ora si consideri, per ogni sistema lineare $|C|$ di grado $n$ e genere $\pi$, appartenente alla superficie $F$, la differenza $2\pi-2-n$ (numero delle intersezioni delle sue curve colle curve canoniche virtuali) che dà un \textit{carattere addittivo\Sic{74}} $a(C)$ dei sistemi sulla stessa $F$. Questa differenza diminuisce almeno di una unità, ogni volta che si somma $\omega$ a $|C|$ o ad uno dei sistemi successivamente così ottenuti, e quindi, se la serie di questi è illimitata, finisce certo per divenire negativa, sicchè si avranno sopra $F$ sistemi di genere $\pi$ e di grado $n>2\pi-2$. \NP{} Ciò posto noi vogliamo supporre che \textit{la superficie $F$ non contenga sistemi per cui la differenza $-a(C)=n-(2\pi-2)>0$.} In tale ipotesi essa non conterrà curve eccezionali di seconda specie e potrà contenere soltanto un numero finito $s$ di curve eccezionali di prima specie.

Per semplicità discorreremo di queste ritenendo che siano curve eccezionali irriducibili, salvo ad avvertire poi ciò che deve dirsi nel caso escluso (che risponde a curve eccezionali immagini di punti infinitamente vicini).

\leavevmode \Pg{128}Si assuma che il sistema (irriducibile regolare) $|C|$ sia, non solo virtualmente sì anche effettivamente, privo di punti base su $F$. Se come si è detto innanzi, le $C$ segano la curva eccezionale $\omega$ in $m$ punti, la $\omega$ sarà curva fondamentale (di grado $-1$ e perciò diminuente di $1$ il grado delle curve residue) per il sistema $|C+m\omega|$. E trasformando la superficie $F$ in un’altra $F'$ per mezzo di questo sistema, la $\omega$ si muterà in un punto semplice $O$ di $F'$.

Ora ognuna delle altre $s-1$ curve eccezionali su $F$ sarà senza connessione colla $\omega$ e perciò darà su $F'$ ancora una curva eccezionale di prima specie (ovvero un punto semplice della superficie), altrimenti si otterrebbero su $F'$ curve eccezionali di grado $\geq 0$ (ossia di seconda specie), e quindi si costruirebbero sulla superficie $F'$ e anche su $F$, sistemi $|C|$ per cui il carattere
\[ -a(C)>0. \]

Dunque la trasformazione di $F$ in $F'$ riesce a diminuire il numero delle curve eccezionali appartenenti alla superficie, sicchè dopo $s$ trasformazioni otterremo una superficie $\Phi$ affatto priva di curve eccezionali.

A vero dire si è semplificato il nostro discorso supponendo che le curve eccezionali su $F$ siano tutte irriducibili. Ma se vi è su $F$ una curva eccezionale di prima specie composta di $h$ parti (date in un certo ordine $\omega,\,\omega' \Dots \omega^{(h-1)}$), l’ultima di queste componenti costituisce sempre una curva eccezionale di grado $\nu=-1$, e quando si riduce questa curva ad un punto colla trasformazione che muta $F$ in $F'$, la componente che la precede diventa una curva eccezionale (di prima specie) di grado $\nu=-1$. Così la curva eccezionale composta di $h$ parti (con cui si formano $h$ curve eccezionali di $F$, una irriducibile ed $h-1$ riducibili) diventa su $F'$ una curva eccezionale composta di $h-1$ parti. E finalmente scompare dopo $h$ trasformazioni, riducendosi (su $\Phi$) ad un gruppo di $h$ punti semplici infinitamente vicini. \NP{} Concludiamo pertanto: \textit{Una superficie si può generalmente trasformare in un’altra priva di curve eccezionali. Questa trasformazione viene a mancare soltanto per le superficie} (di genere $p_g=0$, bigenere $P=0$ ecc.) \textit{sulle quali esistono sistemi lineari $|C|$ per cui il carattere} $-a(C)=n-(2\pi-2)>0$, cioè, come vedremo per \textit{le superficie che appartengono alla famiglia delle rigate.}

\Sec{sec.IV.10}{10}{Integrità della serie segata da un sistema lineare piccolo sulle curve di un sistema grande.}{Integrità della serie segata da un sistema lineare piccolo sulle curve di un sistema grande}

L’estensione del teorema di Riemann-Roch ai sistemi lineari qualunque (anche a quelli «\,speciali\,», che sono meno ampi del \Pg{129}sistema canonico) si darà nel modo più semplice fondandosi sulla integrità della serie che un sistema lineare «\,\textit{piccolo}\,» sega sopra la curva generica di un sistema «\,\textit{normalmente grande}\,». «\,Piccolo\,» e «\,grande\,» sono termini relativi che si definiscono come segue: si considera «\,grande\,» rispetto ad un sistema lineare dato $|C|$ (virtualmente privo di punti base sopra la superficie $F$) un sistema lineare $|D|$ che contenga $|C|$ per modo che la differenza $|D-C|$ eguagli il multiplo $|sL|$, secondo un intero $s$ grande quanto si vuole, di un sistema lineare irriducibile $|L|$ senza punti base, ovvero costituisca un sistema «\,più ampio\,» di $|sL|$. E si dirà che $|D|$ è \textit{normalmente} grande, rispetto a $|C|$, se la condizione precedente sia soddisfatta in ordine ad un sistema $|L|$ \textit{privo di curve fondamentali}, di modo che, scegliendo $s$ sufficientemente grande si può ottenere che il sistema $|B|=|D-C|$ sia irriducibile\Note{1}{s076R-1}{Ciò non è più vero se $|L|$ e quindi $|L_1\Sic{75}|=|D|$ possegga una curva fondamentale $\theta$ che non sia fondamentale per $|C|$, giacchè allora $\theta$ si stacca come parte fissa da $|D-C|$. Quindi anche il lemma fondamentale non sussiste più per $|C|$ in confronto a questo sistema (\textit{non} normalmente) grande $|D|$: per esempio il sistema canonico $|K|$ non sega più, in generale, sopra una $D$ la serie completa (segata da $|K+\theta|$).}. \NP{} Si vuol dimostrare il \textit{Lemma fondamentale.}

\textit{Un sistema lineare completo $|C|$, irriducibile o riducibile, sega una serie completa sopra la curva irriducibile d’un sistema lineare $|D|$, che sia, nei suoi confronti, normalmente grande.}

Per stabilire questo lemma, si assuma sopra una $D$ un gruppo arbitrario $G$ della serie completa $CD$, segata da $|C|$, e gli si associ un gruppo $G'$, la cui esistenza sarà dimostrata nel seguito, che soddisfa alle due proprietà seguenti:

1) $G+G'$ sia un gruppo della serie caratteristica (generalmente non completa) segata sulla $D$ dalle altre curve di $|D|$;

2) $G'$ sia un gruppo della serie segata sulla $D$ da una curva irriducibile $B$ di $|D-C|$.

Allora $G+G'$ costituirà il gruppo base d’un fascio di curve $D$ e rispetto a questo si avrà una curva fondamentale irriducibile $B$ passante per $G'$; di conseguenza al fascio suddetto apparterrà una curva $D$ spezzata in $B$ e in una $C$ per $G$; ogni gruppo $G$ della serie completa $CD$, su $D$, sarà dunque gruppo sezione di una $C$.

Occorre soltanto riconoscere che, essendo $|D|$ assai grande rispetto a $|C|$, esiste effettivamente per ogni gruppo $G$, della serie completa $CD$, un gruppo $G'$ associabile ad esso che soddisfi alle proprietà 1) e 2). A tal uopo conviene mostrare che le due serie lineari, a priori non complete, $DD-G$ e $BD$, segate su $D$ rispettivamente dalle $D$ per $G$ e dalle $B$, e contenute nella medesima serie \Pg{130}completa, hanno certo a comune una effettiva serie lineare, descritta dai gruppi $G'$. E perciò basta stabilire che le deficienze di codeste due serie sono inferiori alle loro dimensioni, perchè allora, come si vede facilmente, la somma delle dimensioni delle due serie è maggiore della dimensione delle\Sic{76} serie completa. \NP{} Ora quest’ultima condizione è certamente soddisfatta poichè si riconosce che, per $s$ grande tendente all’infinito, la dimensione della serie caratteristica di $|D|$, su $D$, e quindi anche la dimensione della serie $DD-G$, diventa infinita del 2\textsuperscript{o} ordine come $\dfrac{s^2}{2}\,n$ ($n$ grado di $|L|$), e lo stesso accade per la dimensione della serie $BD$; invece il difetto della serie caratteristica $DD$, e quindi anche quello della serie $DD-G$, se pure possa crescere indefinitamente con $s$, non potrà a priori diventare infinito d’ordine superiore al primo.

Ci limiteremo a svolgere questo semplice computo nel caso in cui sia
\[ |D|=|L_s| \qquad |C|=|L|. \]

Designando con $n$ e $\pi$ grado e genere di $|C|$ e con $n_s$ e $\pi_s$ grado e genere di $|L_s|$, la dimensione $r_s$ di $|L_s|$ viene data dal teorema di Riemann-Roch:
\[ r_s\geq p_a+n_s-\pi_s+1, \] dove
\[ n_s=s^2n,\qquad \pi_s=s\pi+\frac{s(s-1)}{2}n-s+1, \] e quindi
\[ r_s\geq \frac{s^2}{2}n\Sic{77}-s\pi-\frac{s}{2}n+s-1; \] dunque la dimensione effettiva della serie caratteristica $|DD|=(L_sL_s)$ vale \[ r_s-1\geq \frac{s^2}{2}n+\Dots \] tralasciando i termini d’ordine $s$. E poichè il gruppo $G=CL_s$ comprende $sn$ punti, anche la dimensione della serie effettiva $DD-G$ sarà
\[ \frac{s^2}{2}n+\Dots, \] tralasciando i termini d’ordine inferiore al 2\textsuperscript{o}.

D’altra parte anche la dimensione della serie segata su $D=L_s$ dalle curve $B$ di $|L_{s-1}|=|L_s-C|$ sarà
\[ \frac{s^2}{2}n+\Dots \]

Ora si può valutare il difetto di codeste serie o almeno un limite superiore di esso che dipende dal difetto della serie \Pg{131}caratteristica $DD$ e quindi dal suo indice di specialità. Se questa serie sia completa (di dimensione $r_s-1=p_a+n_s-\pi_s$) il suo indice di specialità sarà $p_a$, se invece essa abbia il difetto $d$, il suo indice di specialità sarà
\[ i=d+p_a. \]

In ogni caso questo indice $i$ sarà inferiore all’ordine della serie residua, cioè al numero delle intersezioni di $D=L_s$ con una curva canonica $K$:
\[ DK=s(2\pi-2-n), \] e di conseguenza il difetto della predetta serie $DD$, e quindi anche i difetti di $DD-G$ e di $BD$, non potranno diventare infiniti con $s$, d’ordine superiore al primo. \Qed{c. d. d.}

Lo stesso computo si estende, con lievi modificazioni, al caso in cui, essendo $|L|$ un sistema privo di curve fondamentali, sia ancora $|D|=|L_s|=|sL|$ ed $|L|=|B+C|$, ovvero in cui sia
\[ |D|=|L_s+E|, \] e $|C|$ coincida con $|L|$ o sia contenuto parzialmente in esso:
\[ |L|=|B+C|. \]

Si perviene egualmente alla conclusione che il sistema completo $|C|$ sega sulla curva $D$ d’un sistema normalmente grande una serie completa.

\Sec{sec.IV.11}{11}{Il teorema di Riemann-Roch per i sistemi lineari qualunque.}{Il teorema di Riemann-Roch per i sistemi lineari qualunque}

Al posto del sistema lineare $|C|$, considerato nel precedente paragrafo, si assuma il sistema canonico $|K|$, supponendo dunque $p_g>0$, e si costruisca un sistema lineare irriducibile $|D|$, che sia normalmente grande rispetto a $|K|$. Potremo affermare che $|K|$ sega, sopra una curva generica $D$ di $|D|$, la serie completa residua della serie caratteristica.

Questa affermazione vale anche per $p_g=0$, nel senso che «\,sopra una superficie di genere $p_g=0$, la \textit{serie caratteristica} di un sistema $|D|$, normalmente grande, è una serie \textit{non speciale}\,». Per dimostrarlo si assuma un sistema lineare ausiliario $|C|$ e si consideri, \textit{insieme} ad esso, il suo sistema aggiunto $|C'|$. Se $|D|$ è abbastanza grande rispetto a $|C|$ e a $|C'|$, ambedue questi sistemi segano sopra una $D$ generica serie complete: diciamo $g$ e $g'$. Se la serie caratteristica $DD$ è speciale e quindi contenuta nella serie canonica $DD'$, dove $|D'|=|D+C'-C|$, la serie $g$ sarà contenuta in $g'$, e precisamente un gruppo $G$ di $g$ farà parte d’un gruppo $G'=G+G_1$ di $g'$. Si tratta di riconoscere che, in tale ipotesi, anche $|C'|$ contiene $|C|$ e quindi $p_g>0$, contro l’ipotesi.

\leavevmode \Pg{132}A tal uopo basta osservare che la curva $C$ passante per $G$ (e, nel caso di riducibilità, ogni componente di essa) ha con la $D$ (normalmente grande) un numero d’intersezioni maggiore di $CC'$, e quindi fa parte della $C'$ per $G+G_1$.

Così abbiamo stabilito che \textit{sopra una superficie di genere $p_g\geq 0$, la serie caratteristica d’un sistema lineare normalmente grande} (in confronto del sistema canonico) \textit{ha l’indice di specialità $p_g$.}

Ora si consideri sulla superficie $F$ un sistema lineare $|C|$ comunque speciale d’indice $i$ $(\geq 0)$ ed un sistema $|D|$ normalmente grande rispetto ad esso. Vogliamo riconoscere che «\,l’indice di specialità della serie segata su una $D$ dal sistema $|D+C|$ è uguale all’indice di specialità di $|C|$, cioè al numero $i$ delle curve canoniche $K$ linearmente indipendenti di cui fa parte una $C$\,».

Infatti, essendo completa la serie segata da $|K|$ su $D$, per un gruppo $G$ della serie $CD$ su una $D$ passano tante curve canoniche $K$, linearmente indipendenti, quanto è l’indice di specialità della serie segata sulla stessa $D$ da $|D+C|$; ciascuna di queste $K$ ha con $C$ (o, nel caso di riducibilità, con una qualsiasi componente di $C$) un numero d’intersezioni $CD>CK$ e quindi contiene per intero la $C$.

Ora siamo in grado di dedurre la dimensione $r$ del sistema $|C|$ di grado $n$, genere $\pi$ e indice di specialità $i$, che si ottiene staccando una $D$ dal sistema $|D+C|$; perciò occorre togliere dalla dimensione di quest’ultimo sistema che è regolare, la dimensione della serie segata su $D$ da $|D+C|$, di cui si conosce l’indice di specialità $i$, ma che può non essere completa. In questa maniera si trova un limite inferiore per $r$: precisamente si trova, come pei sistemi più ampi del sistema canonico: $r\geq p_a+n-\pi+1$ quando sia $i=0$, cioè per tutti i sistemi $|C|$ \textit{non speciali}, e in generale
\[ r\geq p_a+n-\pi+1-i \] \textit{per i sistemi speciali d’indice $i$.}

\textit{Questa diseguaglianza costituisce l’espressione più generale del teorema di Riemann-Roch per le superficie.}

Essendo stata riconosciuta per i sistemi lineari completi irriducibili o riducibili $|C|$, senza punti base sopra la superficie $F$, si deduce che essa è valida per qualsiasi sistema lineare comunque dotato di punti base assegnati: infatti un punto base $i$-plo che s’imponga alle $C$ ne diminuisce il grado di $i^2$, il genere di $\dfrac{i(i-1)}{2}$, e la dimensione di
\[ \frac{i(i+1)}{2}=i^2-\frac{i(i-1)}{2} \] al più.

\leavevmode \Pg{133}I sistemi lineari $|C|$ per cui la dimensione $r$ riesce eguale a $r=p_a+n-\pi+1-i$ si diranno \textit{regolari}; \textit{sovrabbondanti} se sia
\[ r>p_a+n-\pi+1-i. \]

Il teorema di Riemann-Roch per le curve di genere $p$ ci dà la dimensione della serie completa speciale $g_n^r$ espressa per la dimensione della serie residua di essa rispetto alla $g_{2p-2}^{p-1}$ canonica. Codesto teorema ha come ovvio complemento l’osservazione che la serie residua della $g_n^r$ ha l’ordine $2p-2-n$. Anche per i sistemi lineari speciali appartenenti ad una superficie, si può completare il teorema di RiemannRoch\Sic{78}, esprimendo i caratteri genere e grado del sistema residuo, per mezzo di quelli del sistema dato. Infatti siano $|C_1|$ e $|C_2|$ due sistemi lineari residui l’uno dell’altro rispetto al sistema canonico $|K|$. Siano $n_1$ e $\pi_1$ i caratteri, genere\Sic{79} e grado, del primo sistema; $n_2$ e $\pi_2$ i caratteri del secondo, e si designi con $m$ il numero delle intersezioni di $|C_1|$ e $|C_2|$. Introducendo il genere lineare $p^{(1)}$ della superficie, potremo esprimere il genere e il grado di $|K|$ per mezzo delle formule \[ \begin{aligned} p^{(1)}&=\pi_1+\pi_2+m-1\\ p^{(1)}-1&=n_1+n_2+2m. \end{aligned} \]

Ma si può calcolare $m$ tenendo conto che $|K|$ sega su $C_1$ un gruppo di
\[ 2\pi_1-2-n_1=n_1+m \] punti, sicchè
\[ m=2\pi_1-2-2n_1. \] Avremo pertanto
\[ \begin{aligned} p^{(1)}&=\pi_1+\pi_2+2\pi_1-2-2n_1-1=3\pi_1+\pi_2-2n_1-3\\ p^{(1)}-1&=n_1+n_2+4\pi_1-4-4n_1=4\pi_1-3n_1+n_2-4, \end{aligned} \] da cui si ricava
\[ \begin{aligned} \pi_2&=p^{(1)}-3\pi_1+2n_1+3\\ n_2&=p^{(1)}+3n_1-4\pi_1+3. \end{aligned} \]

\textit{Queste formule valgono ad esprimere i caratteri del sistema $|C_2|$ residuo del sistema speciale $|C_1|$ rispetto al sistema canonico, per mezzo dei caratteri di $|C_1|$.}

Si noti che le dimensioni dei due sistemi residui uno dell’altro, $|C_1|$ e $|C_2|$, sono date da
\[ \begin{aligned} r_1&=p_a+n_1-\pi_1-r_2+\omega_1\\ r_2&=p_a+n_2-\pi_2-r_1+\omega_2, \end{aligned} \] \Pg{134}designando $\omega_1$ e $\omega_2$ le rispettive \textit{sovrabbondanze}. Quindi dalle formule precedenti si ricava
\[ \omega_1=\omega_2. \] cioè: \textit{due sistemi speciali residui l’uno dell’altro rispetto al sistema canonico hanno la medesima sovrabbondanza.}

\Sec{sec.IV.12}{12}{Deficienza della serie caratteristica.}{Deficienza della serie caratteristica}

Sopra la superficie $F$ di genere numerico $p_a$ e genere geometrico $p_g\geq p_a$ si consideri un sistema lineare irriducibile $|C|$ di genere $\pi$, di grado $n$ e dimensione $r$, che per semplicità supponiamo non speciale. Sopra la curva generica $C$ abbiamo due serie lineari, residue l’una dell’altra rispetto alla serie canonica; sono: la serie caratteristica $g_n^{r-1}$, segata dalle altre curve $C$, e la serie d’ordine $2\pi-2-n$ e di dimensione $p_g-1$ segata dalle curve canoniche $K$. Se queste serie hanno rispettivamente la deficienza $d$ e $d'$, esse sono contenute in due serie complete di dimensione
\[ r-1+d \qquad \text{e} \qquad p_g-1+d'. \]

Applicando il teorema di Riemann-Roch sopra la curva si ha
\[ r-1+d=n-\pi+p_g-1+d'+1 \] cioè
\[ r=n-\pi+p_g+d'-d+1. \] Quindi se $d'=0$
\[ r=p_g-d+n-\pi+1. \]

Ora, se $|C|$ è un sistema lineare regolare, normalmente grande rispetto al sistema canonico, la sua dimensione vale
\[ r=p_a+n-\pi+1 \] e d’altra parte sappiamo che le curve canoniche $K$ segano sopra $C$ la serie completa, sicchè si ha $d'=0$.

Si deduce che
\[ d=p_g-p_a. \]

In parole: \textit{la serie caratteristica di un sistema lineare completo irriducibile, normalmente grande, che sia regolare}\Note{1}{s079L-1}{Si vedrà più avanti che «\,ogni sistema lineare normalmente grande è regolare\,».}, \textit{ha la deficienza}
\[ d=p_g-p_a. \]

\leavevmode \Pg{135}Ciò posto vogliamo dimostrare che la serie caratteristica di un qualunque sistema lineare irriducibile $|C|$ appartenente alla superficie $F$ ha sempre una deficienza
\[ d\leq p_g-p_a. \]

Per ottenere questo risultato stabiliremo il seguente

\textit{Lemma}: Se un sistema lineare
\[ |C|=|C_1+C_2| \] somma di due sistemi irriducibili sega la serie completa su una curva del sistema $|C_1|$, la deficienza $d_1$ della serie caratteristica di $|C_1|$ è minore od uguale di quella $d_2$ di $|C_2|$:
\[ d_1\leq d_2. \]

Si designino con $n_1,\ \pi_1,\ n_2,\ \pi_2$ i caratteri di $|C_1|$ e $|C_2|$, con $r_1$ ed $r_2$ le loro rispettive dimensioni, e con $s$ il numero delle intersezioni di una $C_1$ con una $C_2$; infine sia $r$ la dimensione di $|C|$. Per ipotesi la serie segata da $|C|$ sopra una $C_1$ è completa. Quindi anche le $C$ passanti per il gruppo $G$ degli $s$ punti comuni ad una $C_1$ e ad una $C_2$ segheranno su $C_1$ una serie completa di dimensione $r_1-1+d_1$.

D’altra parte la dimensione della serie completa segata da $C$ su $C_1$ è
\[ r-r_2-1 \] e quindi la dimensione della serie segata su $C_1$ dalle $C$ per $G$ sarà
\[ r-r_2-1-(s-\varepsilon), \] dove $s-\varepsilon$ designa il numero delle condizioni linearmente indipendenti che il gruppo di $s$ punti $G$ presenta alle $C$ che debbono contenerlo. Così avremo
\[ r_1-1+d_1=r-r_2-1-(s-\varepsilon), \] cioè
\[ d_1=r-(r_1+r_2)-(s-\varepsilon). \]

Questa eguaglianza vale anche indipendentemente dall’ipotesi che $|C|$ seghi su $|C_1|$ la serie completa, purchè si sostituisca a $d_1$ la deficienza $d'_1$ della serie caratteristica di $|C_1|$ rispetto a quella segata dalle $C$ per $G$ $(d'_1\leq d_1)$; applicando lo stesso ragionamento al sistema $|C_2|$ si trova:
\[ d_2\geq d'_2=r-(r_1+r_2)-(s-\varepsilon). \]

Dal confronto delle espressioni di $d_1$ e $d_2$ risulta in ogni caso
\[ d_1\leq d_2 \] \Qed{c. d. d.}

\leavevmode \Pg{136}Ciò posto, essendo dato sopra la superficie $F$ un sistema lineare qualsiasi irriducibile $\infty^1$ almeno $|C|$ di grado $n$ e genere $\pi$, si costruisca su $F$ un altro sistema lineare irriducibile $|D|$, che sia regolare e abbastanza grande in modo che la deficienza della sua serie caratteristica valga $p_g-p_a$.

Sappiamo (\S\ 8) che sommando $|C|$ a $|D|$ (per essere il numero delle intersezioni $(CD)$ maggiore di $n-\pi$\Sic{80}) si ottiene ancora un sistema regolare $|C+D|$ che sega sopra $C$ la serie completa. Perciò la deficienza $d$ della serie caratteristica di $|C|$ dovrà essere
\[ d\leq p_g-p_a. \]

In parole: \textit{la serie caratteristica di un sistema lineare irriducibile sopra una superficie di generi $p_a$ e $p_g\geq p_a$ ha la deficienza}
\[ d\leq p_g-p_a. \]

Così \textit{la irregolarità} $p_g-p_a$ d’una superficie viene anche \textit{definita} come il \textit{massimo valore della deficienza della serie caratteristica} per i sistemi lineari irriducibili che ad essa appartengono.

\textit{Sopra una superficie regolare} $(p_g=p_a)$ \textit{ogni sistema lineare irriducibile completo ha la serie caratteristica completa.} O, sotto l’aspetto proiettivo: una superficie regolare normale, in un certo spazio, ha come sezioni iperpiane curve normali. Se le sezioni d’una superficie normale non sono normali, si deduce
\[ p_a<p_g. \]

Possiamo illustrare le cose dette coll’esempio delle \textit{superficie rigate.}

Sappiamo che le rigate (a sezioni) di genere $p$ hanno il genere geometrico $p_g=0$ e il genere numerico $p_a=-p$. Pertanto le rigate normali d’ordine $n$ dovranno appartenere in generale a spazi di dimensione $r=n-2p+1$, ed invero \textsc{C.~Segre}\Note{1}{s080L-1}{\textsc{C.~Segre}, \textit{\Lang{french}{Courbes et surfaces reglées.}} Math. Annalen, 1892\Sic{81}.} fino dal 1890, ha riconosciuto che una rigata non speciale d’ordine $n$ e genere $p$, che non sia un cono, appartiene precisamente ad uno spazio $S_{n-2p+1}$; invece una rigata \textit{speciale}, le cui sezioni piane o iperpiane siano curve speciali d’indice $i$, è normale in uno spazio di $n-2p+1+i$ dimensioni (escluso sempre il caso del cono in cui il sistema delle sezioni risulta sovrabbondante); così la serie caratteristica del sistema delle sezioni iperpiane ha in ogni caso la deficienza $p$.

\textit{Osservazione.} -- Il teorema sulla deficienza della serie caratteristica dei sistemi lineari completi, ha condotto \textsc{G.~Castelnuovo} a riconoscere che: \textit{ogni superficie contenente un fascio irrazionale di genere $p$ $(>0)$ di curve è irregolare di irregolarità}
\[ p_g-p_a\geq p. \]

\leavevmode \Pg{137}Questo teorema rientra in un altro più generale stabilito da \textsc{F.~Enriques}\Note{1}{s080R-1}{\textit{Una proprietà delle serie continue di curve appartenenti ad una superficie algebrica regolare.} Rendic. Circolo Mat. Palermo, t.~XIII, 1899.}: \textit{una superficie che contenga un sistema algebrico irriducibile $\{C\}$ di curve non equivalenti è irregolare}; più precisamente \textit{se $\{C\}$ contiene $\infty^d$ $(d>0)$ curve non equivalenti l’irregolarità della superficie vale}
\[ p_g-p_a\geq d. \]

\textsc{Enriques} ha riconosciuto la deficienza della serie (canonica) segata sopra una $C$ dal sistema aggiunto $|C'|$. In quella occasione \textsc{Castelnuovo} ---~cui egli aveva comunicato il resultato~--- ha osservato la deficienza della serie caratteristica del sistema lineare completo a cui appartiene una $C$. La dimostrazione assume la forma più semplice nell’esposizione di \textsc{F.~Severi}\Note{2}{s080R-2}{\textit{Osservazioni sui sistemi continui di curve appartenenti ad una superficie algebrica.} Atti R. Accad. Scienze di Torino, 1904.}. Invero basta notare che il sistema continuo completo $\{C\}$ sarà formato da $\infty^d$ sistemi lineari $|C|$ aventi, in generale, una certa dimensione $r$: quindi la serie caratteristica di $|C|$ sopra una $C$ generica avrà la dimensione $r-1$ e sarà contenuta nella serie caratteristica del sistema continuo di dimensione $r-1+d$, cioè nella serie segata su $C$ dalle curve infinitamente vicine di $\{C\}$.

Si avverta esplicitamente che il teorema relativo al fascio irrazionale rientra in quello così stabilito: basta notare che, sottraendo da un sistema lineare abbastanza ampio i gruppi di $p$ curve d’un fascio di genere $p$, si ottiene un sistema continuo formato da $\infty^p$ sistemi lineari disequivalenti.

\Sec{sec.IV.13}{13}{Nota storica.}{Nota storica}

La considerazione del genere numerico d’una superficie si è presentata fino dai primi studi di \textsc{A.~Cayley}, \textsc{H.~G.~Zeuthen} e \textsc{M.~Noether}. Dopo che \textsc{Noether} ebbe definito il genere (geometrico) $p$ d’una superficie $F_n$ d’ordine $n$, come numero delle superficie aggiunte $\Phi_{n-4}$ linearmente indipendenti, era naturale di cercare una espressione di $p$ per mezzo dei caratteri della curva doppia di $F_n$; e all’uopo soccorrevano le formule di postulazione di \textsc{Cayley}. Questo stesso matematico\Note{3}{s080R-3}{\textsc{A.~Cayley}, \textit{\Lang{english}{On the deficiency of certain Surfaces.}} Math. Annalen, Bd.~III (1871).} ebbe a notare che, nel caso delle rigate di genere $p$, il calcolo accennato conduce al valore negativo $-p$, mentre il genere geometricamente definito non può, per sua natura, discendere al disotto di zero e, in questo caso, è precisamente nullo.

\leavevmode \Pg{138}Frattanto \textsc{Zeuthen}, da uno studio sulle corrispondenze fra superficie algebriche, era condotto a dimostrare (sia pure con qualche restrizione in ordine alle singolarità) che «\,l’espressione aritmetica (virtuale) del genere, secondo \textsc{Cayley}, rimane invariata per trasformazioni birazionali della superficie, e ciò indipendentemente dal suo (presunto) significato geometrico e dalla dimostrazione dell’invarianza del sistema canonico fornita da \textsc{Noether}\,».

Questi risultati venivano interpretati da \textsc{Noether}\Note{1}{s081L-1}{\textit{Mathematische Annalen.} Bd.~VIII (1875).} nel senso che il genere d’una superficie $F_n$ d’ordine $n$ può essere definito in due modi: per via \textit{geometrica} come numero effettivo delle superficie aggiunte $\Phi_{n-4}$ linearmente indipendenti, e per via \textit{numerica} mediante le formule di postulazione; s’introducono così il \textit{genere geometrico} e il \textit{genere numerico} della superficie, ambedue a priori invarianti per trasformazioni birazionali, ma che si presumono coincidenti fra loro, salvochè il genere numerico può diventare negativo (per le rigate) e perciò sembra assorbire l’altro in un carattere di significato più generale.

Senonchè la presunzione di \textsc{Noether}, che debba essere, per $p_a$ non negativo, $p_a=p_g$, è venuta a cadere in seguito ai nuovi esempi di superficie non regolari aggiuntisi all’esempio delle rigate. Come si è detto il primo esempio di queste è stato recato da G.~\textsc{Castelnuovo} in una Nota dell’Istituto lombardo del 1891. Altri esempi sono emersi dalle ricerche di E.~\textsc{Picard} e di G.~\textsc{Humbert} sulle superficie possedenti integrali di differenziali totali di prima specie, e in particolare sulle superficie iperellittiche, per cui $p_g=1$ e $p_a=-1$.

Successivi studi hanno messo in luce larghe classi di superficie irregolari, come si è indicato nell’Osservazione del \S~7.

Frattanto le ricerche iniziate nel 1893 e proseguite nel 1896 (nella citata «\,Introduzione\,») hanno condotto F.~\textsc{Enriques} a riconoscere il significato geometrico della differenza $p_g-p_a$ in rapporto alla deficienza della serie (canonica) che il sistema $|C'|$ aggiunto ad un sistema lineare irriducibile $|C|$ sega sulla curva generica di $|C|$: donde risulta la dimostrazione affatto generale dell’invarianza del $p_a$, essendo già stabilita l’invarianza del $p_g$. Per \textsc{Enriques} l’irregolarità $p_g-p_a$ è il valore massimo della deficienza indicata, restando a priori possibile che esistano sistemi $|C|$ per cui la detta deficienza sia $<p_g-p_a$. In questo punto E.~\textsc{Picard} ha completato la teoria, dimostrando (per via trascendente) che il sistema $|C'|$ aggiunto ad un sistema irriducibile semplice $|C|$ ($\infty^3$ almeno) è sempre regolare, e perciò $p_g-p_a$ si definisce semplicemente come deficienza della serie segata sulla sezione piana d’una \Pg{139}superficie $F_n$ dalle superficie aggiunte $\Phi_{n-3}$\Note{1}{s081R-1}{E.~\textsc{Picard}, \textit{\Lang{french}{Sur quelques questions se rattachant à la connexion linéaire dans la théorie des fonctions algébriques de deux variables indépendantes.}} v. Crelle, Bd.~129, 1905. Cfr.~\textsc{Picard} et \textsc{Simart}, \textit{Traité}, t.~II, pag.~437. Una dimostrazione algebrico-geometrica (ed anche un’estensione delle condizioni di sussistenza) del teorema, è stata data dal \textsc{Severi}, nella Nota \textit{Sulla regolarità del sistema aggiunto} (Lincei, 8 nov. 1908), fondandosi però sul teorema della completezza della serie caratteristica di un sistema continuo}. In ordine a questo teorema che per $p_g=p_a$ comprende il teorema di Castelnuovo esposto nel \S~6, vedansi gli sviluppi del seguente paragrafo.

L’estensione alle superficie del teorema di Riemann-Roch appare anzitutto accennata da M.~\textsc{Noether} nel 1886\Note{2}{s081R-2}{\textit{\Lang{french}{Extension du théorème de Riemann-Roch aux surfaces algébriques.}} Comptes Rendus de l’Académie des Sciences, Paris, t.~103.}. L’autore considera un sistema lineare completo irriducibile $|C|$ di dimensione $r$, di grado $n$ e genere $\pi$, avente un certo indice di specialità $i\geq 0$, sopra una superficie di genere (geometrico) $p$. La serie caratteristica di $|C|$, segata da $|C|$ su una $C$ generica, è una $g_n^{r-1}$ residua della serie $g_{2\pi-2-n}^{p-i}\Sic{82}$ segnata dal sistema canonico $|K|$; e \textsc{Noether}, senza dichiararlo esplicitamente, postula che le due serie (segate da sistemi completi) sieno complete; in tale ipotesi il teorema di Riemann-Roch relativo alla curva $C$ fornisce l’eguaglianza
\[ r=p+n-\pi+1-i. \]

La questione viene ripresa da \textsc{Enriques} fino dalle «\,Ricerche\,» del 1893 nelle quali riesce a dimostrare che per le superficie \textit{regolari} di genere $p>1$, la serie caratteristica di un sistema completo è sempre completa, se tale sia la serie caratteristica del sistema canonico; in tale ipotesi (che risulterà poi portare una restrizione superflua) resta così dimostrata la diseguaglianza
\[ r\geq p+n-\pi+1, \] e l’autore avverte che essa non può convertirsi in una eguaglianza, cioè che esistono certo sistemi \textit{sovrabbondanti}, bastando all’uopo la presenza di curve fondamentali di genere $\varrho>0$. \NP{} Nell’ «\,Introduzione\,» del 1896, colla nuova definizione del genere numerico, \textsc{Enriques} dava per tutte le superficie regolari e non regolari l’estensione del teorema di Riemann-Roch ai sistemi aggiunti, che vuol dire ---~sostanzialmente~--- per i sistemi più ampi del sistema canonico.

Per estendere il teorema ai sistemi lineari qualunque pareva necessario di ricercare il massimo della deficienza della serie caratteristica e dimostrare che esso è dato da $p_g-p_a$. Questo risultato \Pg{140}appunto è stato conseguito da G.~\textsc{Castelnuovo} in due memorie\Note{1}{s082L-1}{\textit{Alcuni risultati sui sistemi lineari di curve appartenenti ad una superficie algebrica.} Memorie della Società Italiana delle Scienze, detta dei XL (1896, vol.~X). \textit{Alcune proprietà fondamentali dei sistemi lineari di curve tracciati sopra una superficie algebrica.} Annali di Matematica, serie II, vol.~XXV. Riprodotte in “\,Memorie scelte\,„, XXII e XXIII.} degli anni 1896 e 1897.

Il procedimento usato a tal uopo si basa sopra una conveniente estensione dell’idea che conduce a trovare le più semplici condizioni di regolarità di una superficie, siccome abbiamo esposto nel \S~6. Si tratta di metodi che sembrano ancora suscettibili di applicazione feconda, ma riescono alquanto laboriosi.

Una semplificazione notevole è stata recata in quest’ordine di questioni da F.~\textsc{Severi}, in due Note del 1903 e del 1905\Note{2}{s082L-2}{\textit{Sulla serie caratteristica di un sistema lineare di curve appartenente ad una superficie algebrica.} Rendiconti R. Accademia dei Lincei, serie V, vol.~XII (1903). \textit{Sul teorema di Riemann-Roch e sulle serie continue di curve appartenenti ad una superficie algebrica.} Atti Accademia delle Scienze di Torino, vol.~XL (1905).}; particolarmente nella seconda Nota l’autore riesce ad invertire l’ordine delle deduzioni, giustificando prima il teorema di Riemann-Roch e traendone poi il massimo della deficienza della serie caratteristica dei sistemi irriducibili.

Il punto di partenza di questi sviluppi è il noto teorema di Noether dell’$Af+B\varphi$ esteso alle superficie nella forma seguente:

Ogni superficie $f_m(xyz)=0$, d’ordine $m$, non contenente il piano $z=0$, che passi per i punti del gruppo $G$ comune al piano $z=0$ e alla curva $D_s$ d’ordine $ns$, intersezione completa della superficie $f_n$ d’ordine $n$, priva di punti multipli propri, con una superficie $f_s$ d’ordine $s$, ha un’equazione della forma
\[ f_m=Af_n+Bf_s+zf_{m-1}=0, \] essendo $f_{m-1}$ un polinomio d’ordine $m-1$ ed $A$ e $B$ polinomi in $x$, $y$, di grado $m-n$ e $m-s$ rispettivamente.

Assumendo addirittura che la superficie $f_n$ sia dotata di singolarità normali, da questo teorema segue che le superficie $f_m$ d’ordine qualunque, passanti per i punti doppi di una $D_s$, segano su $D_s$ la serie completa: invero si dimostra che la proposizione è vera per $m-1$, se è vera per $m$.

Da ciò \textsc{Severi} trae il

\textit{Lemma.} -- Per $s>n-4$ le superficie $\Phi_{n-4}$ aggiunte alla $f_n$ segano sopra la curva $D_s$ (intersezione completa di $f_n$ e di $f_s$) una serie completa.

Infatti le superficie d’ordine $n-4$ passanti per i punti doppi \Pg{141}di $D_s$ vengono a contenere per intero la curva doppia di $f_n$ e quindi risultano aggiunte ad essa.

Come conseguenza del precedente lemma si ha che «\,le curve canoniche $K$, e poi anche le curve d’un sistema (speciale) completo $|C|$ contenuto in $|K|$, segano sulle curve $D_s$ la serie completa. E perciò, staccando $D_s$ dal sistema completo $|D_s+C|$, si ottiene per la dimensione di $|C|$ la diseguaglianza che esprime il teorema di Riemann-Roch. \NP{} D’altra parte lo stesso lemma enunciato innanzi, quando si sia verificato che il sistema completo $|D_s|=|sD|$ (privo di curve fondamentali proprie) è regolare (cfr. il \S~15), porta che la serie caratteristica di una $D_s$ ha la deficienza $p_g-p_a$.

Da ciò si deduce (come qui è fatto nel paragrafo precedente) che la serie caratteristica d’un qualsiasi sistema lineare irriducibile $|C|$, $\infty^1$ almeno, ha una deficienza $\leq p_g-p_a$.

Il ragionamento che conduce a tale risultato è quello stesso che \textsc{Enriques} aveva adoperato nelle «\,Ricerche\,» per passare dalla serie caratteristica del sistema canonico a quella d’un altro sistema lineare qualunque, sopra una superficie regolare, e che \textsc{Castelnuovo} aveva ripreso nella forma più generale, come un mezzo affatto secondario, per giustificare il teorema sulla deficienza della serie caratteristica nei casi particolari che sfuggivano alla sua dimostrazione diretta (sistemi non semplici).

La nuova dimostrazione del teorema di Riemann-Roch per i sistemi lineari qualunque, quale è offerta in questo trattato\Note{1}{s082R-1}{Cfr.~F.~\textsc{Enriques}, \textit{\Lang{french}{Sur l’extension du théorème de Riemann-Roch aux systèmes linéaires de courbes appartenant à une surface algébrique.}} Bull. des Sciences Mathématiques, 1940 (Cfr. in particolare il n.~5).}, è almeno tanto semplice nel concetto quanto quella del \textsc{Severi}. Essa ha, ai nostri occhi, il vantaggio di indicare la ragione profonda del fatto che le curve canoniche $K$ (o le curve d’un sistema speciale) segano sulle $D_s$ una serie completa: che non sta nell’essere le $D_s$ intersezioni complete della superficie $F_n$ data con una $F_s$, bensì nell’essere $|K|$ assai piccolo rispetto al sistema $|D_s|$. Inoltre il nostro procedimento porge la dimostrazione più diretta del teorema che si ha in vista, rimanendo nello stesso ordine d’idee in cui si tratta il caso preliminare dei sistemi aggiunti o dei sistemi più ampi del sistema canonico, senza che faccia bisogno di ricorrere a qualche motivo nuovo, come sembrava necessario seguendo le vie di \textsc{Castelnuovo} e di \textsc{Severi}.

Ed ancora, poichè il teorema di Riemann-Roch per un sistema lineare $|C|$ viene ottenuto dalla considerazione della serie che un sistema $|L|=|C+D|$ sega sopra una curva $D$, che si distaccherà \Pg{142}da $|L|$, esso resta giustificato \textit{per il sistema} $|C|=|L-D|$ comunque questo sia \textit{riducibile}.

Ora la considerazione relativa al distacco di una $D$ da $|L|$ si incontra già nelle «\,Ricerche\,» di \textsc{Enriques} (del 1893)\Note{1}{s083L-1}{L. c., IV, 4.}, e perciò si può ritenere che \textsc{Enriques} stesso, e \textsc{Castelnuovo} con lui, hanno conosciuto assai presto, almeno implicitamente, la possibilità di estendere il teorema di Riemann-Roch ai sistemi riducibili. Secondo la loro mentalità induttiva essi dovevano rendere esplicita la conoscenza in occasione di casi concreti. L’estensione ai sistemi riducibili viene formulata in una loro memoria comune del 1900\Note{2}{s083L-2}{\textsc{Castelnuovo-Enriques}, \textit{Sopra alcune questioni fondamentali nella teoria delle superficie algebriche.} Annali di Mat., t.~VI, serie III, n.~4.}.

Il teorema di Riemann-Roch porge anche notevoli criteri per l’esistenza effettiva delle \textit{curve virtuali}, siccome diremo nel seguente paragrafo.

\Sec{sec.IV.14}{14}{Curve virtuali.}{Curve virtuali}

Teniamo presente che il calcolo della dimensione d’un sistema lineare $|C|=|A-B|$, residuo di una $B$ rispetto ad un sistema regolare e non speciale $|A|$, si è ottenuto valutando la dimensione della serie segata da $|A|$ su questa curva $B$; appare di qui che il teorema di Riemann-Roch, esprimente il risultato di codesto calcolo, deve porgere anche un criterio per l’esistenza effettiva delle curve virtuali di $|A-B|$. Ciò è anzitutto evidente nel caso in cui $|A|$ seghi sopra una $B$ una serie non speciale.

La formula che dà la dimensione del sistema aggiunto ad un altro di genere $\pi$:
\[ r\geq p_a+\pi-1 \] è una prima applicazione di questo criterio, che si è presentata già nella «\,Introduzione\,» di \textsc{Enriques} del 1896. Una seconda applicazione è la formula che dà la dimensione del sistema $i$-canonico sopra una superficie di genere lineare $p^{(1)}$:
\[ P_i-1\geq p_a+\frac{i(i-1)}{2}(p^{(1)}-1) \qquad (i>1) \] quale s’incontra in una Nota di \textsc{Castelnuovo} del 1897\Note{3}{s083L-3}{\textit{Sul genere lineare di una superficie ecc.} Rend. R. Acc. dei Lincei, 1897; riprodotta in «\,Memorie scelte\,», XXIV.} e nella memoria di \textsc{Castelnuovo-Enriques} del 1900\Note{4}{s083L-4}{\textit{Sopra alcune questioni fondamentali della\Sic{83} teoria delle superficie.} Ann. di Matematica, 1900.}: infatti il sistema \Pg{143}$i$-canonico $|iK|$ si può dedurre da un sistema regolare $|A|=|B+iK|$, $i$-mo aggiunto d’un sistema regolare $|B|$, staccandone $|B|$, e $B+iK$ sega appunto sopra una $B$ una serie non speciale. \NP{} Una terza applicazione del teorema di Riemann-Roch come criterio d’esistenza effettiva delle curve virtuali è data da \textsc{Severi} (1905) e contempla in generale il caso che $|A|$ seghi sopra una curva $B$ una serie comunque speciale: siccome diremo più avanti.

Volendo esaminare la questione d’esistenza delle curve d’un sistema differenza $|C|=|A-B|$, è lecito supporre che i due sistemi $|A|$ e $|B|$, che definiscono le curve virtuali $C$, sieno ambedue \textit{irriducibili, regolari e privi di curve fondamentali}, nonchè di punti base sopra una superficie $F$, priva essa stessa di singolarità; imperocchè ai detti sistemi $|A|$ e $|B|$ si può sempre sommare un altro sistema regolare e privo di curve fondamentali.

Ciò posto osserviamo che:

1) L’esistenza effettiva delle curve virtuali di $|C|=|A-B|$, esige anzitutto che il grado del sistema diminuendo sia maggiore od eguale a quello del diminutore
\[ A^2\geq B^2. \]

Infatti se $A^2<B^2$, le curve $C$ debbono avere un numero negativo d’intersezioni colle curve del sistema $|A+B|$, essendo $(A+B)(A-B)=A^2-B^2$, e perciò dovrebbero essere componenti fisse di questo sistema che per le ipotesi ammesse, è irriducibile.

2) In secondo luogo perchè esistano curve di $|A-B|$ è necessario che il numero delle intersezioni delle curve $A$ e $B$ sia compreso fra i gradi dei due sistemi, $|A|$ e $|B|$:
\[ B^2\leq AB\leq A^2. \]

Se così non fosse le curve $C$ avrebbero un numero negativo d’intersezioni colle curve $B$ o colle curve $A$, avendosi rispettivamente: per $AB<B^2$
\[ B(A-B)<0 \] e per $AB>A^2$
\[ A(A-B)<0. \]

Le condizioni 1) e 2) sono \textit{necessarie} sia per l’esistenza effettiva di $|C|=|A-B|$, sia per quella d’un multiplo $|i(A-B)|$. Anzi se
\[ A^2>B^2 \] bisogna che sia
\[ B^2<AB<A^2, \] altrimenti le $C$ (o le $iC$) ---~che non sono in senso assoluto curve d’ordine zero~--- avrebbero zero intersezioni colle $B$ o colle $A$ e \Pg{144}perciò sarebbero curve fondamentali per il relativo sistema (che abbiamo supposto non possedere curve siffatte).

Alle due condizioni necessarie sopra enunciate, fa riscontro la \textit{condizione sufficiente} per l’esistenza di un multiplo di $|C|$:

\textit{Se il grado virtuale di $|C|=|A-B|$ è positivo ed $A^2>AB>B^2$, le curve del sistema multiplo $|iC|$, per $i$ abbastanza grande, hanno sempre esistenza effettiva.} \NP{} Infatti, si consideri la serie segata dal sistema $|iA-(i-1)B|$ sopra una curva $B$ (supponendo che tale sistema esista effettivamente); questa serie è d’ordine
\[ AB+(i-1)(AB-B^2), \] che, per $i$ abbastanza grande viene a superare l’ordine dei gruppi canonici di $B$; perciò la detta serie è non speciale, e si potrà calcolare la dimensione del sistema residuo \[ |iA-(i-1)B-B|=|iA-iB| \] mediante la formula
\[ r_i\geq p_a+n_i-\pi_i+1, \] dove
\[ \begin{aligned} n_i&=i^2n\\ \pi_i&=i\pi+\frac{i(i-1)}{2}n-i+1 \end{aligned} \] ($n=(A-B)^2=$ grado virtuale di $|C|$; $\pi=$ genere virtuale di $|C|$).

Dalla formula precedente risulta $r_i>0$ per valori sufficientemente alti di $i$ e quindi l’esistenza effettiva delle curve di $|iC|$.

Tuttavia nel discorso precedente si è supposta a priori l’esistenza del sistema $|iA-(i-1)B|$; questo supposto si giustifica per i valori di $i$ che rendono $r_i>0$, giacchè in tali condizioni si possono calcolare successivamente le dimensioni virtuali di $|iA-B|$, $|iA-B-B|=|iA-2B|$ \Dots, fino a $|iA-(i-1)B|$, che risultano tutte a fortiori maggiori di $r_i$: invero per i detti valori di $i$, la dimensione della serie segata da $|iA-(i-2)B|$ sopra $B$ sarà a fortiori superiore a quella della serie canonica, e quindi non speciale, ecc. \NP{} Il criterio d’esistenza delle curve virtuali che così abbiamo dimostrato si applica al sistema pluricanonico di una superficie per cui il genere lineare sia $p^{(1)}>1$, e quindi il grado virtuale del sistema canonico
\[ p^{(2)}=p^{(1)}-1>0. \]

Si trova così la formula già scritta innanzi
\[ P_i\geq p_a+\frac{i(i-1)}{2}(p^{(1)}-1)+1. \]

\leavevmode \Pg{145}Si noti che il criterio non conduce ad alcuna risposta decisiva intorno all’esistenza del multiplo $|iC|$ di un sistema virtuale di grado $n=0$, e così non permette di affermare a priori l’esistenza di curve pluricanoniche per $p^{(1)}=1$; sebbene questa esistenza venga poi dimostrata mediante altre considerazioni per le superficie prive di curve eccezionali (non appartenenti alla famiglia delle rigate).

Il caso in cui il grado di $|C|$ sia $n<0$ resta a fortiori indeciso; non si può dire se i due sistemi $|A|$ e $|B|$, o i loro multipli $|iA|$ ed $|iB|$, per $i$ sufficientemente grande, diano luogo o meno ad una differenza effettiva.

A complemento di questa discussione vogliamo ancora considerare il caso in cui i sistemi $|A|$ e $|B|$ abbiano lo stesso grado:
\[ A^2=B^2. \]

In questo caso la differenza $|A-B|$ o un suo multiplo, non può avere esistenza effettiva se il numero delle intersezioni delle $A$ e $B$ è diverso da $A^2$; si ha dunque la condizione necessaria d’esistenza
\[ AB=A^2=B^2, \] e il grado virtuale di $|C|=|A-B|$ vale
\[ n=(A-B)^2=0. \]

Ora la curva $C$ non può avere esistenza effettiva se non come curva d’ordine zero, quando sia $A\equiv B$. Invece la curva di $|iC|$ avrà esistenza effettiva, ancora come curva d’ordine zero, quando sia
\[ iA\equiv iB. \]

Qui vi è luogo ad osservare che qualora non sia\Sic{84} abbia, per qualche valore di $i$, $iA\equiv iB$, si potrà costruire sulla superficie (che possiamo supporre avere per sezioni piane o iperpiane le curve $B$) una serie illimitata di sistemi $|iA-(i-1)B|$, tutti formati di curve dello stesso ordine, e per conseguenza contenuti in una o più serie continue di curve non equivalenti, ciò che porta che la superficie sia irregolare: \[ p_g>p_a. \]

Si può dunque affermare che:

\textit{Sopra una superficie regolare due sistemi lineari di curve $|A|$ e $|B|$ dello stesso grado, che s’intersechino in}
\[ AB=A^2=B^2 \] \textit{punti, sono parti aliquote di uno stesso sistema multiplo:}
\[ |iA|=|iB|, \] \Pg{146}sicchè il multiplo secondo $i$ della loro differenza è la curva effettiva d’ordine zero: $iA-iA$.

Se si prescinde dalla regolarità della superficie, si può affermare in generale che: «\,se due curve $A$ e $B$ dello stesso grado $n$ si segano in $n$ punti, due multipli di esse appartengono ad una medesima serie continua di curve, o come si dice, sono \textit{algebricamente equivalenti}\,»\Note{1}{s085L-1}{Cfr.~F.~\textsc{Severi}, Math. Annalen, 62 (1906), pag.~194. A.~\textsc{Todd}, Proc. of the Cambridge Phil. Soc. 23 marzo, 1939. Per le relazioni con un teorema sulla base di W. V. D.~\textsc{Hodge}, J. London Math. Soc. 12, 1937, cfr.~B.~\textsc{Segre}, Ann. di Mat., 1937 e J. \textsc{Bronowski}, J. London Math. Soc., 1938.}.

Il criterio d’esistenza effettiva di $|C|=|A-B|$, che abbiamo detto essere stato indicato da \textsc{Severi}\Note{2}{s085L-2}{\textit{Sulle curve algebriche virtuali appartenenti ad una superficie algebrica.} Rendic. Ist. Lombardo II, 38 (1905).}, consiste nella semplice \textit{estensione formale del teorema di Riemann-Roch alle curve virtuali}, quale si ha definendo l’\textit{indice di specialità} $i$ di $|C|$, come «\,numero delle curve linearmente indipendenti dal\Sic{85} sistema residuo di $|C|$ stesso rispetto al sistema canonico (impuro) $|K|$\,», cioè come dimensione del sistema
\[ |K-C|=|B+K-A| \] aumentata di una unità.

Designando con $n$ e $\pi$ i caratteri virtuali di $|C|$, la diseguaglianza
\[ r\geq p_a+n-\pi+1-i, \] porge un limite inferiore per la dimensione $r$ di $|C|$ e assicura quindi dell’esistenza effettiva del sistema quando sia
\[ p_a+n-\pi+1-i\geq 0. \]

Per giustificare ciò che si è detto nel nostro ordine d’idee (e limitandosi, per semplicità di discorso all’ipotesi $i>0$) basta tener presente il lemma che ci ha condotto al teorema di Riemann-Roch pei sistemi speciali, osservando che il sistema $|B+K-A|$ può ritenersi come un sistema piccolo rispetto al sistema normalmente grande $|sB|$ per $s$ assai elevato; perciò $|B+K-A|$ segherà sulla curva del detto sistema una serie completa di dimensione $i-1$, e quindi l’indice\Sic{86} di specialità della serie segata sulla curva stessa da $|A+(s-1)B|$ avrà precisamente l’indice di specialità $i$: di qui si deduce la formula scritta innanzi che dà un limite inferiore della dimensione $r$ di \[ |A+(s-1)B-sB|=|A-B|. \]

\leavevmode \Pg{147}Qui conviene aggiungere l’osservazione che l’indice di specialità $i$ di una curva virtuale $C$ può riuscire grande quanto si vuole, a differenza dell’indice di una curva effettiva che è sempre
\[ i\leq p_g. \]

Infatti il residuo di $C$ rispetto a $|K|$,
\[ |B+K-A|, \] non è detto a priori che sia contenuto in $|K|$: anzi l’esservi contenuto esprime, in altro modo, la condizione necessaria e sufficiente perchè una curva virtuale speciale abbia esistenza effettiva.

\Sec{sec.IV.15}{15}{Sistemi lineari regolari e sovrabbondanti.}{Sistemi lineari regolari e sovrabbondanti}

Sopra una superficie di genere aritmetico $p_a$ si abbia un sistema lineare irriducibile completo, di genere $\pi$, grado $n$ e indice di specialità $i$: la sua dimensione soddisfa alla diseguaglianza che costituisce il teorema di Riemann-Roch
\[ r\geq p_a+n-\pi+1-i, \] ovvero
\[ r=p_a+n-\pi+1-i+\omega \] con
\[ \omega\geq 0; \] il sistema si è detto \textit{regolare} se $\omega=0$, e \textit{sovrabbondante} se $\omega>0$; in quest’ultimo caso $\omega$ ne designa la \textit{sovrabbondanza}.

Vi è luogo a ricercare se esistano dei criteri che permettano di valutare la sovrabbondanza d’un sistema $|C|$, o almeno di decidere se $|C|$ sia o meno regolare.

Il risultato più importante, in quest’ordine d’idee, concerne la regolarità del sistema aggiunto ad un sistema lineare irriducibile $|C|$, che noi abbiamo dimostrata per un multiplo abbastanza grande di $|C|$ ($\infty^3$ o $\infty^2$ almeno) e che si è detto essere stata riconosciuta da Picard (\S~13) per il sistema aggiunto a $|C|$ stesso.

Qui possiamo stabilire molto semplicemente il \textit{teorema di Picard} ove si aggiunga tuttavia una restrizione superflua:

\textit{Il sistema $|C'|$, aggiunto ad un sistema lineare irriducibile $|C|$ di dimensione $r\geq p_g-p_a$ è certo regolare} (di dimensione $p_a+\pi-1$).\Note{1}{s085R-1}{Cfr.~\textsc{Enriques}, Bull. de Sc. Math., l. c. 1940.}

La dimostrazione riposa sopra un

\textit{Lemma.} -- Siano $|C|$ e $|D|$ due sistemi lineari irriducibili, diciamo per semplicità di dimensione maggiore d’uno. Si può \Pg{148}riconoscere che «\,$\lvert C\rvert$ sega sulla curva del sistema somma $\lvert C+D\rvert$ una serie completa se la dimensione di $\lvert D\rvert$ superi $p_g-p_a$\,». Infatti si consideri sulla curva $L$ di $\lvert L\rvert=\lvert C+D\rvert$ un gruppo $G$ della serie completa contenente i gruppi intersezione delle $C$. Siccome la serie caratteristica di $\lvert L\rvert$ ha la deficienza $\delta\leq p_g-p_a$, fra gli $\infty^r$ gruppi $LD$ ve ne saranno $\infty^{r-(p_g-p_a)}$ che associati a $G$ costituiscono gruppi della serie caratteristica di $\lvert L\rvert$: sia $G'$ uno di questi gruppi. Ora per $G+G'$ passa un fascio di curve $L$, e, rispetto a questo, la curva $D$ per $G'$ è fondamentale: staccandola resta una curva di $\lvert C\rvert$ che passa per $G$. Così dunque la serie completa dei gruppi $G$ viene segata su $L$ dal sistema $\lvert C\rvert$.

Ciò posto, si assuma sopra una superficie un sistema lineare irriducibile $\lvert C\rvert$, di un certo genere $\pi$ e di dimensione maggiore di $p_g-p_a$; vogliamo provare che il suo aggiunto $\lvert C+K\rvert$ ($K$ designando il sistema canonico) è regolare, di dimensione $p_a+\pi-1$.

A tal uopo si associ a $\lvert C\rvert$ un sistema lineare irriducibile $\lvert D\rvert$ di dimensione maggiore di $p_g-p_a$, il cui aggiunto sia regolare; e si costruisca il sistema \[ \lvert L\rvert=\lvert C+D+K\rvert. \]

Sopra una curva $L$, tanto il sistema $\lvert C+K\rvert$ che il sistema $\lvert D+K\rvert$, segheranno serie complete, le quali dovranno essere residue l’una dell’altra rispetto alla serie canonica. Siccome si conosce la dimensione della serie segata da $\lvert D+K\rvert$, che è eguale alla dimensione del sistema $\lvert D+K\rvert$, si dedurrà la dimensione della serie segata da $\lvert C+K\rvert$, che è quella segata da\Sic{87} questo stesso sistema.

Dicansi invero $\varrho$ ed $m$ il genere e il grado di $\lvert D+K\rvert$, ed $s$ il numero delle intersezioni di una $C$ con una $D+K$: la dimensione della serie segata da $\lvert D+K\rvert$ su $L$ vale
\[ p_a+m-\varrho+1 \] e il suo ordine è $m+s$ mentre il genere di $L$ è
\[ \bar{\pi}=\pi+\varrho+s-1. \]

Quindi il teorema di Riemann-Roch ci dà che la dimensione della serie segata sulla stessa $L$ da $\lvert C+K\rvert$ è
\[ p_a+m-\varrho+1-(m+s-\bar{\pi})-1=p_a+\pi-1. \]

Un altro criterio di regolarità (che riesce utile nelle questioni di postulazione d’una superficie rispetto alle varietà $V_{n-1}$ d’uno spazio $S_n$ a $n>3$ dimensioni) concerne i multipli d’un sistema lineare: \textit{Sono regolari i multipli d’ordine assai elevato d’un sistema irriducibile, $\infty^2$ almeno, $\lvert C\rvert$, privo di curve fondamentali.}

\leavevmode \Pg{149}Si consideri un certo valore di $h$ per cui il sistema $\lvert hC\rvert$ contenga parzialmente il sistema canonico $\lvert K\rvert$, di guisa che si abbia
\[ \lvert hC-K\rvert=\lvert D\rvert. \]

Sappiamo che, per $s$ abbastanza alto il sistema aggiunto ad $\lvert sC\rvert$, cioè $\lvert sC+K\rvert$, è regolare. Ora si avrà
\[ \lvert(s+h)C\rvert=\lvert sC+K+D\rvert, \] dove $D$ sarà una curva composta, in generale, di più componenti, semplici o multiple, di grado positivo o negativo. Ciò posto si tratta di mostrare che il sistema regolare $\lvert sC+K\rvert$ si amplia successivamente in sistemi regolari (secondo il criterio del \S~8) quando si sommano ad esso le componenti irriducibili di $D$.

Infatti, designando con $L$ una componente irriducibile di $D$, di caratteri $\varrho$ e $\nu$, ed essendo comunque $\varrho\geq0$, si vede che il numero delle intersezioni di $L$ con le curve sommande di $\lvert sC+K\rvert$ (dove $s$ è alto quanto si vuole) vale
\[ m=st+2\varrho-2-r\Sic{88}>\varrho-\nu, \] essendo $t>0$ perchè $L$ non è curva fondamentale per $\lvert C\rvert$. L’analoga diseguaglianza sussiste sempre per il numero delle intersezioni delle curve di $\lvert sC+K+L\rvert$ con una componente di $D$, e così successivamente in rapporto alla somma di $\lvert sC+K\rvert$ con tutte le componenti irriducibili di $\lvert D\rvert$.

In ultima analisi il sistema $\lvert sC+K+D\rvert$, che è il sistema multiplo $\lvert(s+h)C\rvert$, per $s+h$ assai elevato, risulta regolare, c. d. d.

Basterà spiegare la cosa riferendosi al primo caso significativo, in cui si tratti di sommare $\lvert sC+K+L\rvert$ alla $L$ stessa, che si supponga entrare come componente doppia in una curva $D$ ed essere di genere $\varrho\geq0$ e di grado negativo $\nu=-\nu'$. Diciamo dunque che, in questo caso, il numero delle intersezioni di $L$ con le curve di $\lvert sC+K+L\rvert$ vale
\[ st+2\varrho-2+\nu'-\nu'=st+2\varrho-2>\varrho+\nu', \] per $s$ abbastanza alto in confronto a $\nu'=-\nu$.

Il teorema innanzi stabilito si può enunciare dicendo che:

\textit{Ogni sistema lineare normalmente grande} (rispetto al sistema canonico) \textit{è regolare.}

Giova rilevare esplicitamente che la \textit{proprietà non sussiste} per sistemi grandi che \textit{non} siano tali \textit{normalmente}.

L’esempio più semplice è dato dai sistemi lineari che posseggono curve fondamentali proprie:

\textit{Se il sistema lineare $\lvert C\rvert$ ha una curva fondamentale propria $\theta$} \Pg{150}\textit{di genere $\varrho>0$, i multipli comunque grandi di $\lvert C\rvert$ hanno la sovrabbondanza}\NoteText{1}{s087L-1}{Cfr.~\textsc{Enriques}, \textit{Ricerche ecc.}, 1893.}
\[ \omega\geq\varrho\NoteMark{1}{s087L-1}. \]

Infatti il distacco di una $\theta$, di grado $-\nu$, da $\lvert sC\rvert$ diminuisce di 1 la dimensione effettiva del sistema, di $\nu$ il suo grado e di $\nu+\varrho-1$ il suo genere, e quindi di $\varrho-1$ la sua dimensione virtuale\Sic{89}; vuol dire che la sovrabbondanza $\omega$ di $\lvert sC\rvert$ supera di $\varrho$ quella $\omega'$ di $\lvert sC-\theta\rvert$: \[ \omega=\omega'+\varrho. \]

Si noti che, in generale (per $\varrho>1$) anche $\omega'>0$, e perciò il genere $\varrho$ della curva fondamentale è soltanto un limite inferiore della sovrabbondanza di $\lvert sC\rvert$. Qui riesce istruttivo il semplice esempio proiettivo di una superficie $F$ d’ordine $n$ (a sezioni piane $C$) dotata d’un punto multiplo isolato d’ordine $i>3$, su cui le superficie $\varphi_s$ (d’ordine $s$ abbastanza alto) segano il sistema lineare $\lvert sC\rvert$.

Si vede tosto, non soltanto che le $\varphi_s$ generali segano su $F$ un sistema sovrabbondante (che ha la curva fondamentale $\theta$ rappresentata dall’intorno di $O$), sì anche che sono sovrabbondanti i sistemi segati su $F$ dalle $\varphi_s$ passanti per $O$ colle molteplicità $1,\,2,\,\Dots\,i-3$, mentre è regolare quello segato dalle $\varphi_s$ aggiunte che passano $i-2$ volte per $O$. Donde si trae facilmente il calcolo della sovrabbondanza $\omega$ di $\lvert sC\rvert$.

\Sec{sec.IV.16}{16}{Precisazioni sulla regolarità del sistema aggiunto ad una curva sopra una superficie regolare.}{Precisazioni sulla regolarità del sistema aggiunto ad una curva sopra una superficie regolare}

Vogliamo approfondire la questione della regolarità o della sovrabbondanza dei sistemi lineari più ampi del sistema canonico, riferendoci al caso semplice delle \textit{superficie regolari}, con $p_g=p_a=p>0$.

Se $\lvert C\rvert$ è un sistema lineare più ampio del sistema canonico $\lvert K\rvert$, si ha
\[ \lvert C-K\rvert=\lvert L\rvert, \] dove $\lvert L\rvert$ designa un sistema effettivo, e quindi
\[ \lvert C\rvert=\lvert L+K\rvert=\lvert L'\rvert. \]

Così $\lvert C\rvert$ si può considerare come sistema aggiunto ad una curva $L$ effettiva. Ora \textit{se $L$ è irriducibile}, di un genere $\pi>0$, il \textit{suo sistema aggiunto è certo regolare}, di dimensione $p+\pi-1$ giacchè esso sega sopra $L$ una serie (completa) che non può superare la serie canonica $g^{\pi-1}_{2\pi-2}$.

\leavevmode \Pg{151}La stessa conclusione ---~\textit{regolarità del sistema aggiunto ad $L$}~--- si estende al caso in cui la curva $L$ sia una \textit{curva connessa comunque spezzata in parti semplici}.

\textit{Curva connessa} formata di componenti semplici significa «\,curva che comunque divisa in due parti dà luogo a curve aventi qualche punto (di connessione) a comune\,», ovvero anche topologicamente, una «\,curva o superficie riemanniana su cui può darsi sempre un cammino continuo che ne congiunga due punti arbitrari\,».

Per le curve connesse, formate di componenti semplici, che sono così definite, sussiste il

\textit{Lemma di composizione geometrica delle curve connesse.} Una curva connessa $L$ formata di $s$ componenti semplici si può sempre ottenere sommando ad una parte connessa formata di $s-1$ componenti $L_1+L_2+\Dots+L_{s-1}$ una $s$-ma componente $L_s$ che abbia con questa qualche punto comune (di connessione).

Si dimostra per induzione completa: supponendo che la data $L$ contenga una parte connessa, formata di $h$ componenti irriducibili semplici con $h<s$, questa parte deve essere connessa colla rimanente e perciò con una almeno delle sue componenti; sommandole tale componente si ottiene una parte connessa di $L$, formata da $h+1$ componenti.

Come \textit{Corollario}: data una curva connessa $L$ formata di $s$ componenti semplici, si può prendere queste in un ordine $L_1,\,L_2,\,\Dots,\,L_s$ per modo che nella
\[ L=L_1+L_2+\Dots+L_s \] tutte le parti $L_1+L_2+\Dots+L_h$ ($h=1,\,2,\,\Dots,\,s$) siano connesse.

In forza di questa proprietà è facile riconoscere che «\,il sistema aggiunto $\lvert L'\rvert$ è regolare\,», come sopra si è enunciato. Infatti si designi con $\pi_h$ il genere di $L_1+\Dots+L_h$, con $\bar{\pi}_h$ il genere di $L_h$, e con $i_h$ il numero delle intersezioni $(L_1+\Dots+L_{h-1})L_h$. Avremo che il genere di
\[ L=L_1+\Dots+L_s=(L_1+\Dots+L_{s-1})+L_s \] sarà
\[ \pi_s=\bar{\pi}_s+\pi_{s-1}+i_s-1, \] e la serie segata da $\lvert L'\rvert$ su $L_s$ sarà d’ordine
\[ n_s=2\bar{\pi}_s-2+i_s \] e di dimensione
\[ r_s\leq\bar{\pi}_s-2+i_s; \] quindi lo staccamento di $L_s$ da $\lvert L'\rvert$ importerà
\[ r_s+1\leq\bar{\pi}_s+i_s-1 \] condizioni.

\leavevmode \Pg{152}Risulta quindi: se è regolare il sistema $\lvert(L_1+\Dots+L_{s-1})'\rvert$ aggiunto ad $\lvert L_1+\Dots+L_{s-1}\rvert$ si ha precisamente \[ r_s+1=\bar{\pi}_s+i_s-1 \] ed è regolare anche il sistema $\lvert L'\rvert$ aggiunto ad $\lvert L\rvert=\lvert L_1+\Dots+L_s\rvert$. Il teorema enunciato si verifica per una $L$ formata di $s$ componenti (semplici e connesse fra loro) se si verifica per una curva formata di $s-1$ componenti. E così può ritenersi dimostrato in generale, essendo regolare $\lvert L'_1\rvert$.

Al contrario di ciò che accade per le curve connesse, non sono regolari, ma sovrabbondanti, i sistemi aggiunti a curve spezzate sconnesse. Più precisamente:

\textit{Il sistema $\lvert L'\rvert$ aggiunto ad una curva $L$ composta di $s$ parti irriducibili semplici senza punti comuni ha la sovrabbondanza $s-1$.}

Si dimostra collo stesso ragionamento induttivo, adoperato per le curve connesse. Si tratti per es. di una curva $L$ (di genere $\pi$) composta di due parti $L_1$ e $L_2$, di genere $\pi_1$ e $\pi_2$, senza punti comuni ($\pi=\pi_1+\pi_2-1$). Allora il sistema aggiunto $\lvert L'\rvert=\lvert(L_1+L_2)'\rvert$ sega su $L_1$ la serie canonica completa $g^{\pi_1-1}_{2\pi_1-2}$, ed il residuo di $L_1$ rispetto ad esso ---~che è $\lvert L'_2\rvert$~--- sega su $L_2$ la serie canonica $g^{\pi_2-1}_{2\pi_2-2}$; quest’ultimo sistema $\lvert L'_2\rvert$ è regolare, quindi $\lvert L'\rvert$ è sovrabbondante, di dimensione
\[ p+\pi=p+(\pi_1+\pi_2-1)-1+\omega \] con
\[ \omega=1. \]

Dopo ciò è anche facile valutare la sovrabbondanza del sistema $\lvert(L+\Sigma s_i\theta_i)'\rvert$ aggiunto ad una curva sconnessa $L+\Sigma s_i\theta_i$, formata di una curva irriducibile $L$ di grado $>0$, diciamo per semplicità di una curva variabile in un sistema lineare $\infty^2$, e di più curve irriducibili $\theta_i$ di grado $\nu_i<0$, fondamentali per questo sistema $\lvert L\rvert$, contate ciascuna un certo numero $s_i$ di volte.

\Sec{sec.IV.17}{17}{Segue: il sistema aggiunto ad una curva connessa formata di componenti multiple sopra una superficie regolare.}{Segue: il sistema aggiunto ad una curva connessa formata di componenti multiple sopra una superficie regolare}

I risultati indicati non esauriscono la questione della regolarità o sovrabbondanza del sistema aggiunto ad una curva $L$ sopra una superficie regolare, quando la $L$ sia comunque composta di parti semplici e multiple. La difficoltà che qui s’incontra tiene invero al concetto della «\,curva connessa\,», che occorre estendere appunto al caso di una $L$ qualunque, composta come sopra. \NP{} Designamo come \textit{curva (aritmeticamente) connessa} una curva $L$, comunque formata di componenti irriducibili semplici e multiple, \Pg{153}quando due parti qualunque, $L_1$ e $L_2$, in cui essa venga divisa, hanno sempre un numero (virtuale) di punti comuni
\[ L_1L_2>0: \] non è escluso che qualche parte di $L_1$ abbia un numero negativo $-n$ di punti comuni con $L_2$ (contenente almeno una componente multipla di $L_2$, di grado negativo), purchè la parte restante abbia allora più che $n$ punti comuni colla stessa $L_2$.

La considerazione delle curve connesse, comunque formate con parti multiple, dà luogo a difficoltà che sono state esposte da A.~\textsc{Franchetta}\Note{1}{s088R-1}{\textit{Sulla caratterizzazione delle curve eccezionali riducibili di prima specie}, in Boll. dell’Unione Mat., Bologna, 1941.}, e che qui conviene segnalare.

Contrariamente a ciò che dà l’intuizione nel caso di parti semplici (aventi con altre un numero $\geq0$ di punti comuni) \textit{non} si può dire in generale che aggiungendo ad una curva connessa $L$ una componente $C$ che la incontri in $n>0$ punti si ottiene sempre una curva connessa $L+C$.

Infatti \textsc{Franchetta} adduce \textit{esempii di curve sconnesse formate di $s$ componenti, scomponibili in una curva connessa formata di $s-1$ componenti e in una componente che l’incontra in un numero positivo di punti.}

In conseguenza di ciò cade anche la dimostrazione del lemma (\textit{di composizione geometrica}) che abbiamo stabilito nel paragrafo precedente per le curve connesse formate di componenti semplici: non si può dire in generale che una curva aritmeticamente connessa formata di $s$ componenti, si ottenga sempre aggiungendo una componente irriducibile ad una curva connessa formata di $s-1$ componenti.

Tuttavia sussistono per le curve aritmeticamente connesse alcune proprietà, messe in luce da \textsc{Franchetta}\Note{2}{s088R-2}{l. c.}, che prendono il posto delle precedenti, quali vengono enunciate dai seguenti teoremi:

\textit{Teorema I.} -- Una curva $L$ (formata comunque di componenti irriducibili semplici o multiple) è aritmeticamente connessa se ogni sua parte connessa è connessa colla rimanente (cioè ha con questa un numero virtuale di punti comuni $>0$).

Invero se la $L=A+B$ non sia connessa, avendosi $AB\leq0$, o $A$ è connessa e si ha dunque una parte connessa di $L$ che interseca la residua in un numero $\leq0$ di punti, ovvero è possibile decomporre $A$ in due parti $A_1$ e $A_2$ non connesse fra loro:
\[ A=A_1+A_2,\qquad A_1A_2\leq0; \] \Pg{154}mentre dall’essere $AB\leq0$ segue che una almeno delle due curve, sia $A_1$,\Sic{90} un numero non positivo d’intersezioni con $B$ ma in questo caso si ha \[ L=A_1+(A_2+B) \] con
\[ A_1(A_2+B)=A_1A_2+A_1B\leq0, \] ossia vi è una parte $A_1$ di $A$, entro $L$, sconnessa colla parte residua. Ora sarà $A_1$ connessa ovvero conterrà una parte $A_{11}$ sconnessa colla curva residua $(L-A_{11})$ e così di seguito. Ma la serie delle parti successive $A,\,A_1,\,A_{11},\,\Dots$, il cui numero di componenti va diminuendo, avrà termine con una curva connessa, formata di una o più componenti irriducibili: l’ultima parte così ottenuta sarebbe una curva connessa in sè e sconnessa colla residua.

\textit{Teorema II.} -- Da una curva $L$ (aritmeticamente) connessa, si può togliere una parte $B$ connessa (formata di una o più componenti) per modo che la parte residua $L-B$ sia ancora connessa.

Fra tutte le possibili parti connesse di $L$, se ne scelga una, $B$, che abbia il minimo numero (positivo) di punti comuni colla parte residua $A=L-B$; diciamo che $A$ risulta pure connessa. Se così non fosse, si avrebbe una divisione in parti sconnesse
\[ \begin{aligned} A&=A_1+A_2:\\ A_1A_2&\leq0, \end{aligned} \] dove si può supporre che $A_1$ sia, in sè, connessa (teor. I). Ma, in tal caso, la $B$ dovrà avere con ciascuna delle parti $A_1$ e $A_2$ di $A$ un numero positivo d’intersezioni, chè altrimenti sarebbe $(B+A_1)A_2\leq0$ o $(B+A_2)A_1\leq0$ e perciò la $L$ sarebbe sconnessa; avremo dunque
\[ BA_1>0\qquad\text{e}\qquad BA_2>0, \] quindi
\[ BA_1<BA=B(A_1+A_2), \] e a fortiori
\[ (B+A_2)A_1<BA; \] così la $A_1$, parte connessa di $L$, avrebbe colla residua un numero d’intersezioni minore che la $B$, contro la nostra ipotesi.

I teoremi di \textsc{Franchetta} tengono luogo, fino ad un certo punto, delle proprietà intuitive che caratterizzano le curve connesse formate di componenti semplici, siccome vedremo nel seguito.

Tuttavia non sembra facile dedurne, senza eccezione, la regolarità del sistema $\lvert L'\rvert$ aggiunto ad una curva connessa qualsiasi $L$ (con componenti multiple di grado negativo). Si può tentare una via alquanto indiretta, che è in stretto rapporto con i nostri sviluppi sul teorema di Riemann-Roch, ma che resta tuttavia subordinata ad un’ipotesi di lavoro che verrà messa in luce più sotto.

\leavevmode \Pg{155}Si assuma sulla superficie $F$ un sistema lineare regolare $\lvert C\rvert$, che sia multiplo d’ordine assai elevato d’un sistema irriducibile $\infty^2$ almeno, privo di curve fondamentali, sicchè risulti, in primo luogo, irriducibile $\lvert D\rvert=\lvert C+L\rvert$: si può ritenere che tanto $\lvert L\rvert$ come il suo sistema aggiunto $\lvert L'\rvert=\lvert L+K\rvert$ seghino serie complete sopra una curva $\bar{D}$ di questo sistema $\lvert C+L\rvert$ normalmente grande. Ora si riconoscerà che anche $\lvert C\rvert$ sega su tale curva $\bar{D}$ una serie completa. Infatti, sia $G$ un gruppo della serie completa $CD$ e $\Gamma$ un gruppo residuo di $G$ rispetto alla serie caratteristica di $\lvert D\rvert$, sezione di $D$ con $L$; $G+\Gamma$ costituisce il gruppo base d’un fascio di curve $D$, che non hanno alcuna intersezione colle componenti di $L$, fuori di $\bar{D}$.

Ora se s’impone ad una $D$ di questo fascio di contenere un punto di $L$ fuori di $\bar{D}$, stante la connessione di $L$, l’intera curva connessa si staccherà dalla $D$, restando una $C$ per $G$, c. d. d.

La dimostrazione precedente si basa sul presupposto che essendo la $L$ aritmeticamente connessa, quando s’imponga ad una $D$ del fascio predetto, di contenere un punto di $L$, fuori di $\Gamma$, la $L$ si stacchi completamente, ossia ogni sua componente si stacchi con la molteplicità con cui essa compare in $L$.

Tale proprietà ci pare vera, ma non ne possediamo una dimostrazione esauriente. Noi la introdurremo come ipotesi di lavoro, restando così inteso che il risultato precedente e le conseguenze che ne trarremo, sono subordinati alla validità di tale ipotesi.

Ora, avendo riconosciuto che il sistema regolare $\lvert C\rvert$ sega sulla curva $D$ di $\lvert D\rvert=\lvert C+L\rvert$ una serie completa $g$, che è residua di quella segata da $\lvert L'\rvert=\lvert L+K\rvert$, si potrà valutare la dimensione di quest’ultima (e quindi di $\lvert L'\rvert$) che eguaglia l’indice di specialità di $g$ diminuito di una unità. Designando con $n$ il grado di $\lvert C\rvert$, con $\varrho$ il suo genere, e con $m$ il numero delle intersezioni $CL$, l’ordine della serie $g$ sarà
\[ n+m \] e la sua dimensione
\[ r=p+n-\varrho+1, \] mentre il genere di $D$ vale
\[ \pi+\varrho+m-1. \]

Quindi l’indice di specialità $i$ di $g$ è dato da:
\[ n+m-(\pi+\varrho+m-1)+i=p+n-\varrho+1, \] e di qui segue che la dimensione della serie $(CL'\Sic{91})$ residua di $CD$ è \[ i-1=p+\pi-1. \]

Dunque $\lvert L'\rvert$ ha questa stessa dimensione ed è regolare.

\leavevmode \Pg{156}In conclusione: \textit{Sopra una superficie regolare di genere $p>0$, il sistema aggiunto ad una curva aritmeticamente connessa è sempre regolare.}

\Sec{sec.IV.18}{18}{Sulla riducibilità del sistema canonico.}{Sulla riducibilità del sistema canonico}

Il teorema stabilito nel paragrafo precedente porta a notevoli applicazioni in ordine al sistema bicanonico e ai sistemi pluricanonici. Per comprenderne il senso conviene rifarci dalla questione della riducibilità del sistema canonico.

Noether riteneva di poter dimostrare che il sistema canonico di una superficie di genere $p>0$ possa essere riducibile soltanto in due casi:

1) per la presenza di curve eccezionali (di genere $\varrho=0$ e grado $\nu=-1$) che costituiscono parti fisse del sistema canonico impuro;

2) per essere il genere lineare (assoluto) $p^{(1)}=1$, nel qual caso le curve canoniche pure sono in generale composte colle curve ellittiche d’un fascio.

Così per $p^{(1)}>1$ il sistema canonico puro sarebbe sempre irriducibile. Ma la deduzione di Noether cade in errore, e si danno effettivi \textit{esempi di curve canoniche} (pure) $K$ \textit{riducibili}, appartenenti a superficie di genere $p>0$ e genere lineare $p^{(1)}>1$:

1) Il primo esempio viene offerto dal piano doppio con curva di diramazione $C_{2n}$ d’ordine $2n$, dotata d’un punto $O$ $(2n-6)$-plo ($n>4$) e di due punti $[3,3]$, $A_1$ e $A_2$, allineati con $O$ sopra una retta $a$
\[ (p=2n-7,\qquad p^{(1)}=4n-15). \]

Le curve canoniche $K$ hanno per immagini (doppie) le curve $C_{n-3}$ con $O$ $(n-4)$-plo passanti semplicemente per $A_1$ e $A_2$, e perciò spezzate in $C_{n-4}$ con $O$ $(n-5)$-plo e nella parte fissa $a$. Ora questa retta rappresenta una curva $\theta$ (irriducibile) componente fissa delle $K$, che non è eccezionale, avendo il genere $\varrho=0$ e il grado $\nu=-2$: siccome appare anche dal fatto che essa ha due intersezioni colle residue componenti delle $K$, perchè il numero di queste intersezioni vale:
\[ \begin{aligned} &2\varrho-2-2\nu=2\\ &(\varrho=0,\qquad \nu=-2). \end{aligned} \]

2) Un secondo esempio è offerto dal piano doppio con curva di diramazione $C_{10}$, d’ordine 10, dotata di 3 punti $[3,3]$ sopra una retta $a$, che non fa parte di $C_{10}$. Un semplice computo di costanti ci dà un sistema lineare di $C_{10}$ con 3 punti 3-pli assegnati su $a$ e altrettanti punti 3-pli vicini a questi in direzioni date, sistema di \Pg{157}dimensione 29, che pertanto non si riduce a quello $\infty^{26}$ costituito dalla $a$ contata 2 volte e da curve $C_8$ con 3 tacnodi e tangenti tacnodali date. Ora, sul piano doppio che abbiamo costruito, le immagini delle curve canoniche sono le coniche spezzate nella retta fissa $a$ e in una retta variabile. La corrispondente parte fissa $\theta$ del sistema canonico $\lvert K\rvert$ è una curva di genere $\varrho=1$ e grado $\nu=-1$; i generi della superficie $F$ valgono
\[ p=3,\qquad p^{(1)}=6. \]

Si calcolerà il grado $\nu=-1$ di $\theta$ avvertendo che la $\theta$ ---~parte fissa di $\lvert K\rvert$~--- ha 2 intersezioni colle curve residue, sicchè
\[ 2\varrho-2-2\nu=-2\nu=2,\qquad \nu=-1. \]

D’altronde la curva completa che risponde alla $a$ su $F$ è una curva di genere 4 composta di 3 curve ellittiche di grado $-1$ rispondenti ai punti $[3,3]$ e della nostra $\theta$, che ha un punto comune con ciascuna di esse: il grado complessivo di codesta curva completa è
\[ -3-1+2.3=2. \]

3) Un terzo esempio è offerto dal piano doppio con curva di diramazione $C_{12}$, d’ordine 12, con 4 punti $[3,3]$ appartenenti ad una retta $a$ (che non fa parte di $C_{12}$); con un computo di costanti si dimostra l’esistenza di $C_{12}$ irriducibili, che non contengono $a$. Ora le curve canoniche $K$ sono date sul piano doppio da cubiche, spezzate nella retta $a$ e in una conica variabile. Alla retta $a$ risponde una $\theta$ componente fissa delle $K$ che ha il genere $\varrho=1$ e il grado $\nu=-2$; infatti la $\theta$ ha 4 intersezioni colle curve residue, sicchè\NoteText{1}{s090R-1}{Citiamo ancora l’esempio di una superficie irregolare con $p_a=2$, $p_g=3$, $p^{(1)}=11$, quale è rappresentata sul piano doppio con $C_{12}$ di diramazione composta di 3 quartiche $C_4$ (d’un fascio) che si toccano in 8 punti d’una conica $C_2$; le immagini delle curve canoniche sono spezzate nella conica $C_2$, cui risponde una $\theta$ fissa di genere 3, e in una retta variabile. La superficie contiene un fascio irrazionale (ellittico) di curve, rappresentato del\Sic{92} fascio delle $C_4$, d’accordo con un teorema generale sui piani doppi irregolari di M.~\textsc{De Franchis}.} \[ 2\varrho-2-2\nu=-2\nu=4,\qquad \nu=-2\NoteMark{1}{s090R-1}. \]

La curva completa che risponde ad $a$ su $F$ è una curva di genere 5 composta di 4 curve ellittiche di grado $-1$ rispondenti ai punti $[3,3]$ e della nostra $\theta$, che ha un punto comune con ciascuna di esse: grado complessivo di codesta curva completa è
\[ -4-2+2.4=2. \]

\leavevmode \Pg{158}\textit{Nota.} -- Nello stato attuale delle nostre conoscenze non si sa se esistono superficie con $p^{(1)}>1$ il cui sistema canonico sia riducibile in modo che le sue parti variabili siano composte colle curve $k$ d’un fascio\Note{1}{s091L-1}{Esempi effettivi sono stati costruiti recentemente da \textsc{G.~Pompilj}: \textit{Alcuni esempi di superficie algebriche a sistema canonico puro degenere}, Rend. Acc. Lincei, s. 8, v. IV, 1948.}. In ordine a tale possibilità possiamo soltanto dimostrare la seguente proposizione:

\textit{Se le curve canoniche pure d’una superficie di genere $p>1$} (all’infuori di parti fisse) \textit{sono composte colle curve $k$ d’un fascio di genere $\pi$ e grado $n$, si ha in ogni caso}
\[ \pi\leq p^{(1)},\qquad n\leq p^{(2)}=p^{(1)}-1. \]

Si designino con $\theta$ le eventuali componenti fisse delle $K$:
\[ |K|=\Sigma\theta+|sk| \] e sieno $\varrho$ e $\nu$ i caratteri di una $\theta$. Esprimiamo il grado di $|K|$ come somma dei numeri d’intersezione delle sue componenti $k$ (irriducibili o meno) e $\theta$; avremo
\[ s(2\pi-2-n)+\Sigma(2\varrho-2-\nu)=p^{(1)}-1. \]

Ora, riferendoci ad una superficie trasformata priva di curve eccezionali sarà per ogni $\theta$
\[ 2\varrho-2-\nu\geq0, \] quindi
\[ 2\pi-2-n\leq p^{(1)}-1. \]

D’altra parte una curva $k$ ha, colla curva residua $(s-1)k+\Sigma\theta$, il numero virtuale d’intersezioni
\[ 2\pi-2-2n\geq0. \]

Di qui si deduce
\[ n\leq\pi-1, \] e
\[ \pi\leq p^{(1)},\qquad n\leq p^{(1)}-1, \] \Qed{c. d. d.}

\Sec{sec.IV.19}{19}{Sulla regolarità del sistema bicanonico}{Sulla regolarità del sistema bicanonico}

Le\Sic{93} possibilità che il sistema canonico puro $|K|$ d’una superficie, con $p>0$ e $p^{(1)}>1$, sia riducibile, costringe ad esaminare più profondamente la questione «\,se il sistema bicanonico e i sistemi pluricanonici siano regolari\,». Per ciò occorre dimostrare che, comunque le $K$ siano spezzate in parti semplici e multiple, sempre (per $p^{(1)}>1$) esse sono connesse; quindi è regolare il sistema aggiunto, \[ |2K|=|K'|, \] \Pg{159}e similmente, essendo pur connesse le curve di $|2K|$, è regolare i\Sic{94} sistema tricanonico \[ |3K|=|(2K)'|\quad\text{ecc.} \]

In parole: \textit{Sopra una superficie regolare di genere $p>0$ e di genere lineare $p^{(1)}>1$, il bigenere vale esattamente}
\[ P=p+p^{(1)} \] \textit{e lo $i$-genere}
\[ P_i=p+\frac{i(i-1)}{2}p^{(1)}\Sic{95}. \]

Per dimostrare questo importante teorema conviene riconoscere successivamente che, per $p>0$ e $p^{(1)}>1$: \NP{} 1) le parti variabili del sistema bicanonico sono irriducibili;

2) le curve canoniche $K$, comunque riducibili, sono sempre connesse, di \textit{ordine di connessione} $\geq2$ (cioè una parte qualsiasi di $K$ ha almeno 2 intersezioni colla residua).

3) di conseguenza il sistema bicanonico puro è regolare di dimensione $p+p^{(1)}-1$ e non maggiore.

Queste deduzioni si estendono a fortiori, ai sistemi pluricanonici d’ordine $>2$.

1) La prima proposizione si dimostra facilmente. Anzitutto se $p\geq2$ e $p^{(1)}>1$, le parti variabili delle curve canoniche sono irriducibili o formate colle curve irriducibili $C$, di genere $\pi>1$, appartenenti ad un fascio; quindi le curve $C'$ aggiunte ad una $C$ formano un sistema lineare di dimensione $p+\pi-1$ (almeno) secanti su $C$ la serie canonica completa $g_{2\pi-2}^{\pi-1}$; due $C'$ hanno almeno $2\pi-2$ intersezioni variabili e perciò le $C'$ non sono composte colle curve d’un fascio; a fortiori il sistema bicanonico $|2K|$ che contiene parzialmente $|C'|$ non può avere parti variabili riducibili composte colle curve d’un fascio.

Il teorema si estende al caso $p=1$. In questo caso, se le parti variabili delle curve bicanoniche sono composte colle curve irriducibili $C$ di un fascio, anzitutto ---~per essere $p^{(1)}>1$~--- il genere di queste dovrà essere $\pi>1$\Note{1}{s091R-1}{Infatti vedremo in seguito che se una superficie possiede un fascio di curve ellittiche ed il suo genere geometrico è positivo allora il suo genere lineare è necessariamente $p^{(1)}=1$.}. Ciò posto, se le componenti $C$ che entrano nelle curve di $|2K|$ sono in numero di $s$ ($P=s+1$ designando il bigenere della superficie), per essere $p=1$, vi saranno $s$ curve $C_{\frac{1}{2}}$ i cui doppi appartengono al fascio $|C|$:
\[ K=\theta+sC_{\frac{1}{2}}. \]

\leavevmode \Pg{160}Ora il sistema $|C'_{\frac{1}{2}}|$ aggiunto ad una curva $C_{\frac{1}{2}}$ e contenuto in $|2K|$ dovrebbe avere come parti variabili le curve $C$ di $|C|$; ma ciò è impossibile perchè la sua dimensione vale non già uno, bensì (almeno) $p+\pi-1=\pi>1$\Note{1}{s092L-1}{La prop. 1) si dimostra anche in altra maniera, facendo vedere anzitutto che deve essere $\pi=2$ e quindi necessariamente $p>1$. Se le parti variabili delle curve bicanoniche $2K$ sono composte di $s$ ($>1$) curve $C$ d’un fascio lineare, completo, designando con $\theta$ le parti fisse di $|2K|$ scriveremo
\[ |2K|=\Sigma\theta+|sC|. \] \NP{} Ora si indichino con $n$ e $k\Sic{96}$ il grado e il genere di $|C|$, e con $\nu$ e $\varrho$ quelli di una $\theta$, e valutiamo il carattere addittivo\Sic{97} delle $2K$ che esprime il numero delle loro intersezioni con una $K$; avremo
\[ 2K\cdot K=2p^{(1)}-2=\Sigma(2\varrho-2-\nu)+s(2\pi-2-n). \] \NP{} Ma, riferendoci, com’è lecito, ad una superficie senza curve eccezionali:
\[ 2\varrho-2-\nu\geq0, \] e perciò
\[ s(2\pi-2-n)\leq2p^{(1)}-2. \] Quindi, affinchè il fascio $|C|$ sia completo, la sua dimensione dovrà essere $r=1$; perciò, se $|C|$ non è contenuto nel sistema canonico $|K|$:
\[ p+n-\pi+1\leq1 \] e
\[ n<\pi\Sic{98}-1; \] e questa diseguaglianza vale a fortiori se $|C|$ è contenuto in $|K|$, perchè in tal caso $|2C|$ fa parte del sistema aggiunto
\[ |C'|=|C+K|. \] \NP{} Ciò posto, se $\pi>2$, si avrà
\[ \begin{aligned} s(\pi-1)&\leq2p^{(1)}-2\\ \pi-1&\geq2\\ p^{(1)}-1&\geq s \end{aligned} \] e di conseguenza la dimensione di $|2K|$ vale
\[ \geq p+p^{(1)}-1>s, \] in contraddizione coll’ipotesi che $|2K|$ sia formato dai gruppi di $s$ curve del fascio $|C|$ e quindi abbia la dimensione $s$. \NP{} Dopo avere così stabilito la nostra proposizione nel caso $\pi>2$, resta a discutere l’ipotesi $\pi=2$. \NP{} In questo caso il fascio delle curve $C$ di genere $\pi=2$ permette di rappresentare la superficie sopra un piano doppio con curva di diramazione $f_{2m}$ di un certo ordine pari $2m$, dotata d’un punto $O$ $(2m-6)$-plo o $(2m-5)$-plo e di altre singolarità elementari: punti 4-pli e punti $[3,3]$. \NP{} In questo piano le curve bicanoniche hanno per immagini curve $\Phi_{2m-6}$ aggiunte ad $f_{2m}$, che si compongono di una $\Phi_{2m-6-s}$ fissa e di $s$ rette per $O$. Siccome fra le curve bicanoniche c’è almeno una curva canonica contata due volte, la $\Phi_{2m-6-s}$ dovrà essere il doppio di una curva $\Psi_{m-3-h}$ ($s=2h$) che, insieme ad $h$ rette per $O$, costituisce l’immagine di una curva canonica. Essendo $h\geq1$, si deduce $p>1$, caso già esaurito dalle prime considerazioni del testo!}.

\leavevmode \Pg{161}2) Per dimostrare la connessione delle curve canoniche $K$, basterà dimostrare che sono connesse le curve bicanoniche di $|2K|$, e per ciò si tratta di ridurre all’assurdo l’ipotesi che queste siano sconnesse. Ora il sistema bicanonico $|2K|$ consterà di una parte fissa $L$ (comunque composta) e di parti variabili irriducibili $C$:
\[ |2K|=L+|C|. \]

Se le curve del detto sistema sono sconnesse, si possono dividere in due parti aventi un numero $\leq0$ di punti comuni: una di queste parti conterrà una $C$ ed una parte (fissa) $E$ di $L$, mentre l’altra sarà una $D$ fissa: \[ L=D+E,\qquad (C+E)D\leq0. \]

Ora è lecito ritenere che la $D$ sia connessa; se non lo fosse si lascerebbe scomporre in due parti $D_1$ e $D_2$ con un numero nullo o negativo di punti comuni, e una di queste~--- sia p. es. $D_1$~--- avrebbe
\[ D_1(C+E+D_2)\leq0 \] intersezioni colla residua; e così seguitando si arriverebbe in ogni caso a trovare una parte connessa di $L$, e quindi di $C+L$, avente un numero $\leq0$ d’intersezioni colla curva residua.

Supposto dunque che $D$ sia connessa, si designi con $\varrho$ il suo genere e con $\nu$ il suo grado: per essere $D$ connessa sarà
\[ \varrho\geq0. \]\Note{1}{s092R-1}{Questa proposizione si dimostra, con induzione completa, per le curve $D$ composte di $s$ componenti irriducibili ove si ritenga dimostrata per le curve composte di meno che $s$ componenti. Infatti la $D$ si può decomporre in due parti $D_1$ e $D_2$, ciascuna connessa in sè e connesse fra loro, con $n>0$ punti comuni; quindi, designando con $\varrho_1$ e $\varrho_2$ i generi di queste curve, si avrà
\[ \begin{aligned} \varrho&=\varrho_1+\varrho_2+n-1,\\ \varrho_1&\geq0,\quad \varrho_2\geq0,\quad \varrho\geq0; \end{aligned} \] \Qed{c. d. d.}}

Scriviamo il numero delle intersezioni di $D$ colla curva residua rispetto al sistema bicanonico $|2K|$:
\[ D(2K-D)=D(C+E)=4\varrho-4-3\nu\leq0. \]

Se ne deduce
\[ \nu\geq\frac{4}{3}(\varrho-1). \]

Ora, se $\varrho=0$, per essere $\nu$ intero, sarà
\[ \nu\geq-1: \] \Pg{162}quindi o $\nu\geq0$ ciò che porta $p=0$, ovvero la $D$ è una curva eccezionale della superficie ($\varrho=0,\ \nu=-1$). Si può supporre che la superficie sia trasformata in guisa da non contenere curve siffatte, e perciò è lecito scartare l’ipotesi $\varrho=0$, e prendere
\[ \varrho\geq1. \]

Ma se $\varrho=1$, non potendo aversi $\nu>0$ (altrimenti $p=0$) sarà $\nu=0$, e allora si trova che le curve bicanoniche e pluricanoniche di $|iK|$ avranno con $D$ zero intersezioni, mentre la $D$ stessa ha sempre zero intersezioni colle residue di $|iK-D|$, $|iK-2D|$ ecc.; da ciò segue che le curve di $|iK|$ sono composte colle curve ellittiche d’un fascio e il genere lineare $p^{(1)}=1$, contro la nostra ipotesi ($p^{(1)}>1$).

In conclusione, se le curve bicanoniche sono sconnesse, una parte $D$ di esse, connessa in sè ed avente un numero $\leq0$ d’intersezioni colle residue, dovrà ritenersi di genere $\varrho>1$ e di grado
\[ \nu\geq\frac{4}{3}(\varrho-1)>\varrho-1. \]

Ma questa conclusione è assurda, contrastando coll’ipotesi che $D$ sia parte della parte fissa $L$ delle curve di $|2K|$, giacchè la dimensione del sistema completo $|D|$ d’indice di specialità $p$, secondo il teorema di Riemann-Roch, vale
\[ p+\nu-(\varrho-1)-p>0. \]

Dunque le curve del sistema bicanonico $|2K|$ e perciò anche le curve $K$ del sistema canonico, sono connesse: una parte qualsiasi di una $K$, di genere $\varrho$ e grado $\nu$, avrà colla residua un numero pari $>0$ di punti comuni:
\[ 2\varrho-2-2\nu\geq2, \] e così l’\textit{ordine di connessione delle $K$} è $\geq2$.

3) Dall’essere connesse le curve canoniche pure $K$ (per $p>0$, $p^{(1)}>1$) si deduce che il sistema bicanonico $|2K|=|K'|$ è regolare. Similmente resultano connesse tutte le curve pluricanoniche, e quindi ancora regolari i relativi sistemi
\[ |K_i|=|\{(i-1)K\}'|. \]

\Sec{sec.IV.20}{20}{Nota sulla irriducibilità del sistema bicanonico.}{Nota sulla irriducibilità del sistema bicanonico}

Dopo avere dimostrato che sopra una superficie regolare con $p>0$ e $p^{(1)}>1$ \textit{il sistema bicanonico puro} è regolare, si pone la domanda se esso sia sempre irriducibile, e ---~poichè abbiamo escluso la riducibilità delle sue parti variabili~--- si tratta di \textit{dimostrare che non ha parti fisse} (fuori delle curve eccezionali).

\leavevmode \Pg{163}Ma la dimostrazione urta in difficoltà d’ordine delicato, quando le curve canoniche si suppongono comunque formate di componenti semplici e multiple. Ci limiteremo a dimostrare il teorema nel caso in cui \textit{le curve canoniche} (pure) $K$ \textit{siano formate di componenti semplici.}

In tal caso sappiamo che una $K$ rimane connessa quando si tolga da essa una componente (irriducibile) $K_1$ avente colla curva residua $K_2$ il minimo numero $n$ ($\geq2$) di punti comuni.

Ora, designando con $\pi_1$ e $\pi_2$ i generi di $K_1$ e $K_2$ rispettivamente, avremo il genere di $K$:
\[ \pi=\pi_1+\pi_2+n-1. \]

Quindi il distacco di $K_1$ da $|K|$ diminuisce di $r_1+1=\pi_1+n-1>0$ la dimensione del sistema regolare aggiunto a $|K|$, $r_1$ designando la dimensione della serie segata da $|K'|$ su $K_1$. Ciò significa che la $K_1$ non può essere parte fissa di $|K'|=|K_1+K'_2|$, chè altrimenti togliendo la detta parte si otterrebbe il sistema $|K'_2|$ colla medesima dimensione.

Ora ---~tolta la componente $K_1$~--- le curve di $|K_2|$ restano connesse, ma non più (in generale) di ordine di connessione $\geq2$: esse potranno avere dei \textit{manici}, cioè delle componenti aventi \textit{un} punto comune colla curva residua, le quali ---~ove sieno di genere 0~--- costituiranno parti fisse di $|K'_2|$. Tuttavia questi manici non sono, in ogni caso, parti fisse di $|K'|$; e ciò perchè altrimenti la serie $g_{2\pi_1-2+n}$ segata da $|K'|$ su $K_1$ avrebbe dei punti fissi e non sarebbe completa, mentre deve avere la dimensione
\[ r_1=\pi_1-2+n. \]

Dunque si è riconosciuto che, per essere le $K$ curve connesse d’ordine di connessione $\geq2$, il sistema aggiunto $|K'|$ non può contenere come parti fisse nè la $K_1$, nè i manici della curva residua $K_2$. Ora, spogliando una $K_2$ di tali manici, si avrà una curva connessa $\overline{K}_2$, d’ordine di connessione $\geq2$, e si dimostrerà similmente che non sono parti fisse di $|\overline{K}'_2|$, nè una componente toglibile senza rompere la connessione della curva, nè i manici della curva residua. Così proseguendo risulta che nessuna delle componenti di $K$ può essere parte fissa di $|2K|=|K'|$. \Qed{c. d. d.}

\Sec{sec.IV.21}{21}{Generi di una superficie spezzata.}{Generi di una superficie spezzata}

Agli sviluppi di questo capitolo vogliamo aggiungere qualche indicazione in ordine alle superficie spezzate. Se una superficie $F$ di un certo ordine $m$, che vogliamo supporre dotata di singolarità \Pg{164}normali, viene a spezzarsi in due superficie $F_1$ ed $F_2$ rispettivamente d’ordine $m_1$ ed $m_2$, si domanda di determinare i caratteri numerici di $F$ in funzione di quelli di $F_1$ e $F_2$ e della curva ad esse comune.

Conviene precisare che la superficie limite $F_1+F_2$ avrà una curva doppia limite di quella di $F$, che sarà composta di tre parti: una parte d’un certo ordine $\delta_1$, doppia per $F_1$ e non appartenente ad $F_2$, una seconda parte di cui indicheremo l’ordine con $\delta_2$, doppia per $F_2$ e non appartenente ad $F_1$, ed infine una terza parte ---~diciamo d’ordine $\delta$~--- appartenente ad $F_1$ ed $F_2$. All’infuori di questa si avrà una curva $C$ di un certo genere $\pi$, intersezione di $F_1$ ed $F_2$, che stabilisce la connessione fra le due superficie $F_1$ ed $F_2$, la cui somma viene pensata come limite di $F$.

Ora si tratta di determinare i caratteri numerici della superficie spezzata $F=F_1+F_2$ in funzione dei caratteri analoghi delle due superficie componenti, e di quelli della curva comune $C$ attraverso cui sono connesse\Note{1}{s094L-1}{Che debba esistere una curva di connessione d’ordine maggiore di zero, risulta dal principio di degenerazione applicato alle curve sezioni piane di $F$. Cfr.~\textsc{Enriques-Chisini}, Op. cit.}. \NP{} Parliamo anzitutto del genere aritmetico. Indicheremo semplicemente con $p$ (eguale $p_a$) il genere aritmetico di $F$, con $p_1$ e $p_2$ rispettivamente i generi aritmetici di $F_1$ ed $F_2$, mentre si è detto $\pi$ il genere della curva $C$.

È chiaro che si può calcolare il $p$ valendoci delle formule di postulazione relative alle curve doppie di $F_1$ ed $F_2$, o meglio alle curve d’ordine $\delta_1\Sic{99}\delta_2$ e $\delta$ che costituiscono il limite della curva doppia di $F$ quando questa degeneri in $F_1$ ed $F_2$. In questa maniera si può pervenire alla formula \[ p=p_1+p_2+\pi, \] che costituisce l’estensione alle superficie della formula di Noether che dà il genere di una curva spezzata\Note{2}{s094L-2}{In generale, per le varietà di qualunque dimensione: cfr.~\textsc{F.~Severi}, \textit{Fondamenti per la geometria sulle varietà algebriche.} Rendic. Circolo Mat. di Palermo, 1909.}.

Ma possiamo giustificare la formula senza sviluppare il calcolo sopra indicato.

Infatti le superficie $\Phi_{m_1+m_2-4}$ d’ordine $m_1+m_2-4$ aggiunte alla $F_1+F_2$ (per cui la $C$ non è da ritenere come curva doppia) segheranno sopra $F_1$ il sistema aggiunto a $|C|$ che ha la dimensione virtuale:
\[ p_1+\pi-1, \] e per ciascuna di queste curve si avranno in generale infinite superficie $\Phi_{m_1+m_2-4}$; la dimensione virtuale di questo sistema di $\Phi_{m_1+m_2-4}$ \Pg{165}sarà $p_2$, essendovi $\infty^{p_2-1}$ $\Phi_{m_1+m_2-4}$ spezzate nella $F_1$ e in una superficie $\Phi_{m_2-4}$ aggiunta alla $F_2$. In tal guisa si trova la dimensione del sistema delle $\Phi_{m_1+m_2-4}$ aggiunte ad $F_1+F_2$:
\[ p-1=p_1+p_2+\pi-1. \]

A questo discorso si potrebbe obiettare che le superficie $\Phi$ aggiunte ad $F_1+F_2$, per il fatto di essere obbligate a passare per una curva d’ordine $\delta_2$ non appartenente ad $F_1$, potrebbero segare su $F_1$ un sistema di dimensione inferiore a quella del sistema $|C'|$ aggiunto a $|C|$. Ma, trattandosi di dimensioni \textit{virtuali}, questa circostanza non ha effetti sul nostro calcolo, a cui potrebbe sostituirsi un calcolo analogo su superficie aggiunte d’ordine più elevato. \NP{} Concludiamo pertanto che il \textit{genere numerico di una superficie spezzata le cui componenti di genere $p_1$ e $p_2$ siano connesse mediante una curva comune di genere $\pi$, vale}
\[ p=p_1+p_2+\pi. \]

Proponiamoci ora di valutare il genere lineare $p^{(1)}$ di $F_1+F_2$.

A tal uopo occorre conoscere i generi lineari $p_1^{(1)}$ e $p_2^{(1)}$ di $F_1$ ed $F_2$, il genere della curva di connessione $C$ che già abbiamo designato con $\pi$, e i gradi $n_1$ ed $n_2$ che questa curva possiede rispettivamente sopra $F_1$ e sopra $F_2$.

\textit{Il genere lineare della superficie spezzata vale}
\[ p_1^{(1)}+p_2^{(1)}+8\pi-n_1-n_2-9. \]

Infatti, come abbiamo osservato, le superficie d’ordine $m_1+m_2+4\Sic{100}$ aggiunte ad $F_1+F_2$ segano su $F_1$ curve $C'$ aggiunte a $C$ che sono di genere \[ p_1^{(1)}+3\pi-3-n_1; \] similmente le curve che le stesse $\Phi$ segano su $F_2$ sono di genere
\[ p_2^{(1)}+3\pi-3-n_2. \]

Ora una curva del primo sistema su $F_1$ ed una curva del secondo su $F_2$ costituiranno insieme l’ intersezione di $F_1+F_2$ con una $\Phi_{m_1+m_2-4}$ allorchè abbiano a comune un gruppo canonico di $2\pi-2$ punti costituenti le loro intersezioni con $C$, sicchè il genere delle curve composte di queste due sarà
\[ p^{(1)}=p_1^{(1)}+p_2^{(1)}+8\pi-n_1-n_2-9; \] \Qed{c. d. d.}

\Opens{167}\Chapter{9}{V}{INVARIANTI NUMERICI E PIANI MULTIPLI}{Invarianti numerici e piani multipli}

\Sec{sec.V.1}{1}{L’invariante di Zeuthen-Segre.}{L’invariante di Zeuthen-Segre}

In ciò che precede si sono introdotti gli invarianti delle superficie che vengono definiti in relazione al sistema canonico, seguendo un procedimento che appare naturale estensione di quello che conduce a definire il genere di una curva. Ma quest’ultimo procedimento può essere esteso in sensi diversi, e si riesce quindi a definire altri caratteri numerici delle superficie che hanno del pari un significato invariante e che possono essere adoperati con vantaggio negli sviluppi ulteriori della teoria, sebbene non siano caratteri essenzialmente nuovi, potendosi esprimere per mezzo del genere numerico $p_a$ e del genere lineare $p^{(1)}$, come avremo occasione di spiegare.

Sopra la superficie $F$ si consideri un fascio lineare di curve irriducibili di genere $\pi\geq0$, aventi un certo numero $n$ di punti base effettivi (semplici o multipli), e si designi con $\delta$ il numero delle curve del fascio dotate di un punto doppio, fuori dei punti base.

\textit{L’espressione}
\[ I=\delta-n-4\pi, \] \textit{formata col numero dei punti base, col genere e col numero delle curve dotate d’un punto doppio d’un fascio lineare, non dipende dalla scelta arbitraria del fascio, e costituisce perciò un invariante} (relativo) \textit{della superficie.}

Il significato invariante di questo carattere è stato riconosciuto anzitutto da \textsc{Zeuthen}\Note{1}{s095R-1}{\textsc{H.~G.~Zeuthen}, \textit{Etudes géometriques etc.} Math. Ann., IV, 1871.} riferendosi ad un fascio di sezioni piane di una superficie. \textsc{C.~Segre}\Note{2}{s095R-2}{\textsc{C.~Segre}, \textit{Intorno ad un carattere delle superficie ecc.} Atti Acc. Scienze di Torino, 1896.} ha dimostrato direttamente l’eguaglianza dei caratteri analoghi in ordine a due fasci qualunque appartenenti alla superficie. E perciò $I$ viene designato di solito come \textit{invariante di Zeuthen-Segre.}

\leavevmode \Pg{168}Esponiamo la dimostrazione di Segre, confrontando due fasci in relazione affatto generica, $|C_1|$ e $|C_2|$, presi sulla superficie.

Il primo fascio avrà un certo numero $n_1$ di punti base che vogliamo supporre semplici e distinti; il secondo avrà similmente un certo numero $n_2$ di punti base, diversi dai primi e pure semplici e distinti. Designeremo rispettivamente con $\pi_1$ e $\pi_2$ i generi delle curve generiche dei due fasci, e con $s$ il numero delle intersezioni $(C_1C_2)$. E considereremo la curva $L$ luogo dei punti di contatto delle curve $C_1$ e $C_2$, cioè la jacobiana dei due fasci.

Una curva $C_1$ incontra $L$ nei punti del gruppo jacobiano della serie $g_s^1$ segata da $|C_2|$ su $C_1$, e perciò in $2s+2\pi_1-2$ punti, fuori degli $n_1$ punti base che pure appartengono ad $L$. Similmente una $C_2$ sega $L$ in $2s+2\pi_2-2$ punti variabili.

Ora sulla curva $L$, il cui genere designeremo con $\pi$, avremo due serie $\infty^1$, rispettivamente d’ordine $2s+2\pi_1-2$ e $2s+2\pi_2-2$, che designeremo con $g_1$ e $g_2$. Consideriamo il gruppo jacobiano di $g_1$ che è formato di
\[ 4s+4(\pi_1-1)+2\pi-2 \] punti.

Si osservi che i punti doppi della serie $g_1$ su $L$ vengono dati da:

1) i $\delta_1$ punti doppi del fascio $|C_1|$; infatti uno di questi punti è doppio per il gruppo segato dalla relativa $C_1$ su $L$;

2) i $\tau$ punti ove una $C_1$ e una $C_2$ hanno un contatto tripunto, perchè ivi si hanno due punti infinitamente vicini di una $C_1$ comuni ad $L$;

3) e infine gli $n_2$ punti base del fascio $C_2$; infatti uno di questi punti figura come punto fisso per la serie segata dalle $C_2$ sulla $C_1$ che passa per esso, e quindi conta due volte nello jacobiano di questa serie, sicchè costituisce un semplice contatto della $C_1$ con la $L$.

Ciò posto avremo \[ 4s+4(\pi_1-1)+2\pi-2=\delta_1+\tau+n_2. \]

Similmente, scambiando $|C_1|$ con $|C_2|$ si otterrà
\[ 4s+4(\pi_2-1)+2\pi-2=\delta_2+\tau+n_1. \]

Sottraendo si deduce
\[ \delta_1-n_1-4\pi_1=\delta_2-n_2-4\pi_2, \] \Qed{c. d. d.}

\textit{Osservazione.} -- Abbiamo supposto che i punti base di ciascuno dei due fasci $|C_1|$ e $|C_2|$ fossero semplici e distinti, ma possiamo affrancarci da queste restrizioni.

Pongasi per esempio che un punto $O$ base di $|C_2|$ sia un punto multiplo d’ordine $r$ maggiore di uno, a tangenti variabili. Allora è \Pg{169}facile mostrare che questo punto avrà la molteplicità $2r-1$ per la jacobiana $L$: si verifica infatti che la $L$ completata con due curve $\overline{C}_1$ e $\overline{C}_2$, appartenenti rispettivamente ai due fasci, costituisce la curva jacobiana della rete cui appartengono i due fasci
\[ \overline{C}_2+|C_1|\qquad \text{e}\qquad \overline{C}_1+|C_2|, \] e perciò avrà in $O$ la molteplicità $3r-1$; togliendo la $C_2$ resta che $L$ ha in $O$ la molteplicità $2r-1$. Ora quando nel ragionamento precedente si va a cercare la molteplicità con cui $O$ figura appartenere al gruppo di punti sezione di $L$ con la $C_1$ che passa per $O$, si troverà che questa molteplicità è $2r$ e quindi che $O$ appartiene $2r$ volte al gruppo jacobiano della $g_s^1$ sopra la $L$; di conseguenza il punto $O$ viene sempre a figurare una volta nel computo dell’ordine della serie jacobiana di $g_1$.

Per quel che concerne il caso in cui uno dei nostri fasci possegga punti base infinitamente vicini, si può dire che la nostra formula vale sempre conformemente ad una esigenza di continuità, purchè si tenga conto delle curve del fascio che vengono ad acquistare un punto doppio (diminuendo il genere $\pi$) in un punto base del fascio stesso, o in un punto ad esso infinitamente vicino. Basterà riferirci al caso in cui il fascio $|C_1|$ abbia un punto base semplice $O$ in cui le sue curve si tocchino: allora il fascio contiene una curva avente in $O$ un punto doppio e una seconda curva (infinitamente vicina alla precedente) che ha un punto doppio infinitamente vicino ad $O$: queste due curve debbono figurare nel computo di $\delta$, che sarà dunque eguale al numero delle curve del fascio dotate di un punto doppio fuori dei punti base, aumentato di 2.

Dopo ciò possiamo valutare l’equivalenza di \textit{una curva $C_1$ dotata di un punto $r$-plo}, fuori dei punti base, mostrando che essa \textit{tien luogo in generale di $(r-1)^2$ curve dotate di punto doppio.} Si confronti il fascio $|C_1|$ a cui appartiene la curva dotata del punto $r$-plo con un secondo fascio generico $|C_2|$. Anzitutto, come già si è osservato innanzi, il punto $r$-plo, $P$, sarà $(r-1)$-plo per la jacobiana dei due fasci $|C_1|$ e $|C_2|$. E sopra ogni ramo di questa jacobiana il punto $P$ figurerà come $(r-1)$-plo per la serie segata dalle $C_2$\Sic{101}; sicchè, ripetendo il ragionamento precedente, $P$ verrà a contare $(r-1)^2$, volte nel computo dell’invariante $I$. \NP{} In luogo di una curva dotata di un punto multiplo, può trovarsi in un fascio $|C|$ una curva che contenga tutta una componente doppia o multipla: per esempio una
\[ C^{(0)}=2\chi+\psi, \] dove la $\chi$ abbia un certo genere $\varrho\geq0$ e la residua curva $\psi$ (che può anche mancare) incontri la $\chi$ in un certo numero $i\geq0$ di punti. \Pg{170}Non è difficile valutare l’equivalenza di questa curva $2\chi+\psi$, cioè il numero delle curve $C$ dotate di punto doppio che vengono da essa assorbite.

Questo calcolo si trova sviluppato in una memoria di \textsc{Castelnuovo-Enriques}\Note{1}{s097L-1}{\textsc{Castelnuovo-Enriques}, \textit{Sopra alcune questioni fondamentali ecc.} Ann. di Mat., 1901.}. Lo esporremo qui nel caso più semplice in cui non interviene la complicazione dei punti base infinitamente vicini, riferendoci perciò all’ipotesi che il fascio non possegga punti base, che è il caso in cui ci converrà in seguito applicare la formula in relazione ai fasci irrazionali.

Paragonando il fascio lineare $|C|=|C_1|$ ad un altro fascio generico $|C_2|$, si osserverà anzitutto che la $\chi$ si stacca dalla jacobiana $L$ dei due fasci, e la curva $L_1$ parte residua di questa, passerà per gli $i$ punti comuni a $\chi$ e $\psi$ che sono tripli per la curva $C^{(0)}$. Seguendo un procedimento analogo a quello tenuto nel caso generale, si dovrà cercare l’ordine delle serie segata\Sic{102} su $L_1$ dalle curve dei fasci $|C_1|$ e $|C_2|$. \NP{} Intanto l’ordine della serie $g_{m_1}^1$ segata dalle curve $C_1$ sulla $L_1$ è
\[ m_1=2s+2\pi_1-2\qquad \text{con}\qquad s=(C_1C_2), \] giacchè tante sono le $C_2$ che toccano una $C_1$ generica.

Per determinare l’ordine della serie $g_{m_2}^1$ segata su $L_1$ dalle $C_2$, occorre tener presente che il gruppo jacobiano della serie $g_s^1$ segata dalle $C_1$ su una $C_2$ generica comprende anche il gruppo dei punti d’intersezione della $C_2$ stessa colla $\chi$. Indicando con $\sigma$ il numero di questi punti $(C_2\chi)$, si avrà che le curve $C_1$ toccanti propriamente una $C_2$ generica sono
\[ m_2=2s+2\pi_2-2-\sigma, \] e questo è anche il numero delle intersezioni $(C_2L\Sic{103})$. Ora, indicando con $P$ il genere della jacobiana $L_1$, il gruppo jacobiano della serie $g_{m_1}^1$ su $L_1$ sarà composto di $2m_1+2P-2$ punti, e questo stesso gruppo è formato da: \NP{} 1) i $\bar{\delta}$ punti doppi delle restanti curve nodate che appartengono al fascio $|C_1|$;

2) i $\tau$ contatti tripunti di una $C_1$ con una $C_2$;

3) gli $n_2$ punti base del fascio $|C_2|$;

4) gli $i$ punti comuni a $\chi$ e $\psi$, ciascuno dei quali, essendo triplo per il gruppo segato dalla $C^{(0)}=2\chi+\psi$ su $L_1$ deve essere contato due volte;

\leavevmode \Pg{171}5) i $2\sigma+2\varrho-2$ punti doppi della serie segata dal fascio $|C_2|$ sulla $\chi$, attesochè la $L_1$ passa per questi punti, che sono doppi per il gruppo segato dalla $C^{(0)}$.

Si avrà dunque
\[ 2m_1+2P-2=\bar{\delta}+\tau+n_2+2i+2\sigma+2\varrho-2. \]

Invece, per la serie segata dalle curve $C_2$ su $L_1$ si ha semplicemente
\[ 2m_2+2P-2=\delta_2+\tau, \] mancando i punti base per il fascio $|C_1|$.

Eliminando da queste due relazioni $2P-\tau-2$ e sostituendo i valori di $m_1$ e $m_2$ si ottiene
\[ \bar{\delta}-4\pi_1+2\varrho-2+2i=\delta_2-n_2-4\pi_2. \]

Ma se il fascio $|C_1|$ fosse dotato solo di curve aventi punti doppi isolati, e si indicasse con $\delta_1$ il loro numero, si avrebbe
\[ I=\delta_1-4\pi_1. \]

Dal confronto segue che \textit{una curva $C^{(0)}$ dotata di una componente doppia di genere $\varrho$ che intersechi in $i$ punti la curva residua conta per}
\[ \delta_0=2\varrho-2+2i \] \textit{curve dotate di un punto doppio}, nel calcolo dell’invariante di Zeuthen-Segre, almeno nell’ipotesi che il \textit{fascio non sia dotato di punti base.}

Il ragionamento che precede si estende al caso in cui il fascio $|C|=|C_1|$ contenga una curva
\[ C^{(0)}=h\chi+\psi, \] contenente una componente multipla secondo $h$ (maggiore di 1), priva di punti doppi, la quale incontri in $i$ punti la residua curva $\psi$.

In questo caso si avrà
\[ \delta_0=(h-1)(2\varrho-2)+hi. \]

Più in generale, si supponga che il fascio $|C|$ contenga una curva spezzata
\[ C^{(0)}=h_1\chi_1+h_2\chi_2+\Dots+h_t\chi_t \] costituita di $t$ componenti $\chi$ semplici o multiple $(h_r\geq1)$, e che le curve $\chi_r$ e $\chi_s$ abbiano $i_{rs}$ punti a comune. L’equivalenza di questa \Pg{172}curva ai fini del calcolo dell’invariante di Zeuthen-Segre è dato\Sic{104} dalla \textit{formula di Godeaux}\Note{1}{s098L-1}{L.~\textsc{Godeaux}, \textit{\Lang{french}{Sur le calcul de l’invariant de Zeuthen-Segre.}} Mémoires de la Société des Sciences du Hainaut, t.~66, 1920. Cfr.~Bull. de l’Académie Royale de Belgique, 13 ott. 1934. V. anche L.~\textsc{Campedelli}, \textit{Sul computo dell’invariante di Zeuthen-Segre per una superficie algebrica.} - \textit{Ancora sul computo ecc.} Rend. Acc. Lincei, serie 6, t.~XIX, 1934.}. \[ \delta_0=\Sigma(h_r-1)(2\varrho_r-2)+\Sigma i_{rs}(h_r+h_s-1) \]

Questa formula è suscettibile di corrispondere a tutti i casi, quando si tenga conto di due modificazioni:

1) Se \textit{una delle curve, $\chi_1$, possiede un punto doppio} o multiplo, $\delta_0$ deve essere debitamente accresciuto: se si tratta di un punto doppio e si assuma $\varrho_1$ come \textit{genere effettivo}, a $\delta_0$ si deve aggiungere $2h_1-1$; se invece con $\varrho_1$ si rappresenta \textit{il genere virtuale} di $\chi_1$, il $\delta_0$ va aumentato soltanto di un’unità.

2) Nel caso che il fascio $|C|$ abbia punti base infinitamente vicini sopra una componente multipla $\chi_1$ della $C^{(0)}$, si possono eliminare codesti punti mediante una trasformazione della superficie che li muti in curve eccezionali: ciò equivale ad aggiungere alle $\chi_r$ uno o più intorni di punti base. \textit{Con questa convenzione la formula di Godeaux risponde anche al caso di punti base infinitamente vicini.}

\Sec{sec.V.2}{2}{Fascio irrazionale.}{Fascio irrazionale}

L’invariante di Zeuthen-Segre relativo ad una superficie $F$ può calcolarsi non soltanto in relazione ai fasci lineari tracciati su $F$, sì anche a fasci irrazionali che ad $F$ appartengono.

Precisamente l’\textit{invariante $I$ si esprime in relazione ad un fascio di genere $\varrho>0$ costituito di curve di genere $\pi$ che contenga $\Delta$ curve dotate di punto doppio mediante la formula}\NoteText{2}{s098L-2}{Cfr.~\textsc{Castelnuovo-Enriques}, l. c.}
\[ I=\Delta+4(\varrho-1)(\pi-1)-4\ \NoteMark{2}{s098L-2}. \]

Questa formula si può dimostrare direttamente, riprendendo il confronto di due fasci $|C_1|$ e $|C_2|$ col sostituire ad uno dei due il fascio irrazionale $\{C\}$ di cui qui si discorre. Ma si può anche ricondurre questa dimostrazione al caso di due fasci lineari, sostituendo a $\{C\}$ un fascio lineare costituito dai gruppi di $n$ curve $C$ di una $g_n^1$, dove $n$ è un intero sufficientemente grande, per esempio uguale a $\varrho+1$. Invero la circostanza che uno dei due fasci sia composto di curve riducibili non infirma i ragionamenti svolti nel precedente paragrafo.

\leavevmode \Pg{173}Adunque i gruppi di $n$ curve $C$ della $g_n^1$ predetta formeranno un fascio lineare di curve, di genere
\[ \Pi=n\pi-n+1 \] privo di punti base; e in questo fascio si avranno:

1) $\Delta$ curve contenenti una $C$ con punto doppio e

2) $2n+2\varrho-2$ curve contenenti una $C$ di genere $\pi$ contata due volte, ciascuna delle quali equivale a $2\pi-2$ curve dotate di punto doppio;

quindi si avrà
\[ I=\Delta+(\pi\Sic{105}-2)(2n+2\varrho-2)-4\Pi=\Delta+4(\varrho-1)(\pi-1)-4, \] \Qed{c. d. d.}

\Sec{sec.V.3}{3}{Espressione dell’invariante di Zeuthen-Segre per mezzo dei generi.}{Espressione dell’invariante di Zeuthen-Segre per mezzo dei generi}

Si è detto che l’\textit{invariante $I$ di Zeuthen-Segre è un invariante relativo della superficie $F$}; infatti esso \textit{cresce di uno quando un punto $O$ di $F$ si muti in una curva eccezionale.} L’asserzione si verifica in due modi: qualora si prenda un punto $O$ di $F$ che non sia punto base e sia semplice per una curva del fascio $|C|$, mutando $O$ in una curva eccezionale, crescerà di uno il numero $\delta$ delle curve dotate di punto doppio; invece se $O$ cade in un punto base del fascio $|C|$, la trasformazione diminuisce di uno il numero dei punti base.

Osserviamo ora che una trasformazione della superficie $F$ sostituente ad un punto una curva eccezionale fa variare in senso inverso l’invariante $I$ e il genere lineare $p^{(1)}$ della superficie, giacchè sappiamo che quest’ultimo decresce di una unità. Perciò la somma
\[ I+p^{(1)} \] costituirà un \textit{invariante assoluto} della superficie. Ma non si tratta di un invariante nuovo, poichè \textsc{Noether} ha dimostrato che esso si esprime per il genere numerico mediante la formula\NoteText{1}{s098R-1}{\textsc{Noether}, op. c., Math. Ann., VIII.}
\[ I+p^{(1)}=12p_a+9\ \NoteMark{1}{s098R-1}. \]

Questa relazione si collega ad un gruppo di formule che mettono in evidenza diversi caratteri numerici invariantivi delle superficie. La dimostreremo qui seguendo la via indicata da T.~\textsc{Bonnesen}\Note{2}{s098R-2}{P.\Sic{106} \textsc{Bonnesen}, \textit{\Lang{french}{Sur les séries linéaires triplement infinies de courbes algébriques sur une surface algébrique.}} Bull. de l’Académie Royal des Sciences et des Lettres de Danemarque, 1906, n.~4.}. \NP{}\leavevmode \Pg{174}Riferiamoci ad un sistema lineare irriducibile semplice $\infty^3$ di curve $|C|$, che possiamo ritenere sezioni piane di una superficie $F$ dotata di una curva doppia $D$; porremo per semplicità che la $D$ sia irriducibile e dotata soltanto di $t$ punti tripli che siano pure tripli per la $F$. L’invariante $I$ della superficie $F$ si può calcolare in relazione ad un fascio di sezioni piane $C$, e vien dato da
\[ I=\delta-n-4\pi, \tag*{(1)} \] dove $n$ è l’\textit{ordine} di $F$, $\pi$ il genere delle $C$ e $\delta$ designa la \textit{classe} della superficie $F$. La classe di $F$ è pur data dal grado effettivo del sistema $|C_j|$ segato su $F$ delle\Sic{107} polari $\Phi_{n-1}$; questo sistema possiede come punti base semplici i $\tau$ punti cuspidali di $F$ sopra $D$, sicchè $\delta+\tau$ eguaglia il grado di
\[ |C_j|=|3C+K| \] calcolato a prescindere dai $\tau$ punti base suddetti. Introducendo il genere lineare $p^{(1)}$ (genere delle curve canoniche impure $K$) avremo quindi
\[ \delta+\tau=3n+12(\pi-1)+p^{(1)}-1. \tag*{(2)} \]

Ora al sistema $\infty^3$ $|C|$ si legano alcuni caratteri (caratteri proiettivi della superficie $F$) e in particolare i seguenti:

$\alpha$) l’ordine $d$ della curva doppia $D$ che dipende dal grado $n$ e dal genere $\pi$ di $|C|$:
\[ d=\frac{(n-1)(n-2)}{2}-\pi; \tag*{(3)} \]

$\beta$) il genere $\varrho$ della curva doppia $D$;

$\gamma$) il numero $t$ dei punti tripli di $D$, che sono anche tripli per la superficie $F$; inoltre, chiamando $\Delta$ la curva che corrisponde alla curva doppia $D$ su un modello $F'$ privo di singolarità della superficie $F$:

$\delta$) il genere (effettivo) $\Pi$ della curva delle coppie neutre di $|C|$, curva $\Delta$ che viene rappresentata sulla $D$ doppia con $\tau$ punti di diramazione nei punti cuspidali. Occorre notare che la curva $\Delta$ delle coppie neutre appare possedere $t$ terne di punti doppi in corrispondenza ai $t$ punti tripli della $D$, e perciò il \textit{genere virtuale} di $\Delta$ è
\[ \Pi+3t. \]

Fra i caratteri anzidetti oltre le (1) e (2) intercedono diverse relazioni da cui appare che oltre i due caratteri $n$ e $\pi$ del sistema $|C|$, due soli caratteri della superficie sono suscettibili di assumere valori indipendenti e, fino a un certo punto, arbitrari.

Anzitutto osserviamo che la curva $\Delta$ covariante del sistema $\infty^3$ $|C|$ risulta essere sopra la superficie $F'$ (trasformata di $F$ ove è \Pg{175}sciolta la curva doppia $D$) una curva parziale del sistema $|(n-4)C|$; più precisamente, sommando a $\Delta$ una curva canonica $K$ si ottiene
\[ |\Delta+K|=|(n-4)C|. \]

Perciò le intersezioni di $\Delta$ con le curve del sistema aggiunto $|\Delta+K|$ formeranno un gruppo canonico sopra la curva $\Delta$ di genere virtuale $\Pi+3t$, e si avrà quindi
\[ 2(\Pi+3t)-2=2(n-4)d, \tag*{(4)} \] dove $d$ è espresso della\Sic{108} formula (2). \NP{} D’altra parte, poichè la curva doppia $D$ è in corrispondenza $(1,2)$ con la $\Delta$ e si hanno su essa $\tau$ punti di diramazione, avremo, per una nota formula di Zeuthen,
\[ 2(2\varrho-2)+\tau=2\Pi-2. \tag*{(5)} \]

Finalmente possiamo procurarci una sesta relazione, valutando il numero delle intersezioni di una $C_j$, jacobiana di una rete di $|C|$, con la $\Delta$, o, ciò che è lo stesso, con la $D$. A tal uopo osserviamo che
\[ |C_j|=|3C+K|\qquad \text{e}\qquad |\Delta+K|=|(n-4)C|; \] per conseguenza il numero delle intersezioni $(C_j\Delta)=(C_jD)$ è dato da
\[ (3C+K)[(n-4)C-K]=2n^2-7n+15+2\pi(n-7)\Sic{109}. \]

Ma questo stesso numero $(C_jD)$ si può calcolare direttamente sulla superficie $F$, cercando il numero $\alpha$ delle intersezioni di $D$ con la seconda polare $\Phi_{n-2}$ di un punto generico $O$; infatti la $C_j$ intersezione della polare di $O$ incontra la curva doppia $D$: nei $\tau$ punti cuspidali e negli $\alpha$ punti comuni a $D$ e a $\Phi_{n-2}$ (fuori dei punti tripli di $D$) in ciascuno dei quali il piano tangente ad una falda di $F$ va a passare per $O$. Ordunque avremo \[ (C_jD)=\alpha+\tau, \] dove
\[ \alpha=(n-2)d-3t. \]

Per conseguenza possiamo scrivere
\[ 2n^2+n+14\Sic{110}+2\pi(n-7)-p^{(1)}=(n-2)d-3t. \tag*{(6)} \] \NP{} Alle sei relazioni che abbiamo scritte conviene aggiungerne una settima che introduce il genere $p_a$: si ha
\[ \begin{aligned} p_a&=\frac{(n-1)(n-2)(n-3)}{6}-(n-4)\left[\frac{(n-1)(n-2)}{2}-\pi\right]+2t+\varrho-1=\\ &=\frac{1}{6}(n-1)(n-2)(9-2n)+\pi(n-4)+2t+\varrho-1. \end{aligned} \]

\leavevmode \Pg{176}Abbiamo trovato sette equazioni che legano gli undici caratteri: $n,\allowbreak \pi,\allowbreak \delta,\allowbreak I,\allowbreak d,\allowbreak \varrho,\allowbreak \Pi,\allowbreak \tau,\allowbreak t,\allowbreak p_a,\allowbreak p^{(1)}$.

Fra questi $n$ e $\pi$ possono assumersi fino ad un certo punto in modo arbitrario, dipendendo dalla scelta di un fascio\Sic{111} $|C|$ sopra la superficie $F$; pertanto è chiaro a priori che i sette caratteri
\[ \delta,\quad I\Sic{112},\quad \varrho,\quad \Pi,\quad \tau,\quad t \] potranno esprimersi in funzione dei detti $n$ e $\pi$ e degli invarianti $p_a$ e $p^{(1)}$ della superficie. In particolare si dovrà esprimere $I$ come funzione di $p_a$ e $p^{(1)}$: a priori si potrebbe supporre che questa funzione dipenda altresì da $n$ e $\pi$, ma in fatto dovrà riuscire indipendente da questi, trattandosi di un carattere invariante di $F$.

Non resta che eseguire il calcolo, e poichè le (1) e (2\Sic{113}) contengono già una espressione esplicita di $I$ e di $d$, si tratta di risolvere cinque equazioni lineari, in cui figurano come parametri $n$, $\pi$, $p_a$ e $p^{(1)}$. Si ottiene così: \[ \begin{aligned} \delta&=n+4\pi-p^{(1)}+12p_a+9\\ \varrho&=\frac{1}{2}(n^2-7n+48)+(n-12)\pi+9p_a-2p^{(1)}\\ \Pi&=n^2-6n+2(n-10)\pi+12p_a-3p^{(1)}+36\\ t&=\frac{1}{6}(n^3-9n^2+26n-78)-(n-8)\pi-4p_a+p^{(1)}\\ \tau&=2n+8\pi-12p_a+2p^{(1)}-22. \end{aligned} \]

Dalla prima di queste formule si ricava l’espressione di Noether dell’invariante di Zeuthen-Segre:
\[ I=12p_a-p^{(1)}+9. \]

\textit{Nota.} -- Le quattro formule che danno $\varrho$, $\Pi$, $t$ e $\tau$, mettono in evidenza quattro invarianti relativi costruiti coi caratteri d’un sistema lineare $\infty^3$ $|C|$ appartenente alla superficie. In particolare è degna di nota l’ultima formula, che contiene linearmente $n$ e $\pi$; essa definisce l’invariante
\[ 2n+8\pi-\tau=12p_a-2p^{(1)}+22. \]

Combinando questa formula colla prima si otterrà un altro invariante relativo molto semplice\Note{1}{s100L-1}{Cfr.~\textsc{Bonnesen}, l. c.}, cioè\NoteText{2}{s100L-2}{Cfr.~\textsc{Bonnesen}, l. c.}
\[ 2\delta-\tau=36p_a-4p^{(1)}+40.\ \NoteMark{2}{s100L-2} \]

\leavevmode \Pg{177}Questo invariante è costruito a partire da due caratteri inerenti ad un sistema lineare $\infty^3$ $|C|$ tracciato sopra la superficie: $\delta$ designa, in generale, il numero delle curve $C$ di un fascio dotate di un punto doppio (fuori dei punti base) e $\tau$ indica il numero dei fasci contenuti nel sistema $\infty^3$ $|C|$ che posseggono un punto base doppio (fuori dei punti base di $|C|$).

\textit{Osservazione.} -- L’espressione dell’invariante di Zeuthen-Segre per mezzo del genere numerico e del genere lineare conduce a ritrovare il \textit{genere lineare del piano e delle rigate}, che abbiamo calcolato nel Cap.~II, \S\ 6.

Anzitutto si può calcolare l’invariante $I$ del piano, riferendosi ad un fascio di coniche, per cui si ha:

il genere $\pi=0$,

il numero dei punti base $n=4$,

e il numero delle curve dotate di punto doppio $\delta=3$.

Avremo
\[ I=\delta-n-4\pi=-1; \] quindi dalla formula
\[ I=12p_a-p^{(1)}+9 \] essendo $p_a=0$, si ricava
\[ p^{(1)}=10. \]

Passiamo ora alle rigate irrazionali di genere $p_a=-p$ $(p>0)$. Qui si può calcolare il valore di $I$ in relazione al fascio delle rette generatrici, che è di genere $p$ e per cui
\[ \pi=0,\quad \Delta=0,\quad n=0. \]

Si avrà
\[ I=\Delta+4(p-1)(\pi-1)-4=-4p. \]

Ora dalla formula noetheriana si deduce
\[ 12p_a-p^{(1)}+9=-4p \] ed essendo $p_a=-p$,
\[ p^{(1)}=-8(p-1)+1. \]

Allo stesso risultato si perviene riferendosi invece che al fascio irrazionale delle generatrici ad un fascio lineare di sezioni piane.

\Sec{sec.V.4}{4}{Curve cuspidate di una rete.}{Curve cuspidate di una rete}

Riprendiamo il sistema lineare $\infty^3|C|$ e i caratteri di esso considerati nel precedente paragrafo. Le formule stabilite ci \Pg{178}permettono di determinare i caratteri appartenenti ad una rete di curve $|C|$, e in particolare il numero $\chi$ delle curve di una rete che sono dotate di una cuspide.

A tal uopo riferiamoci alla superficie $F$ che ha per sezioni piane le curve $C$. Il luogo dei punti di $F$ per cui la sezione piana tangente possiede una cuspide è la \textit{curva parabolica} $C_h$ di $F$, sezione della $F$ stessa con la superficie Hessiana $H$. E quindi le $\chi$ sezioni piane dotate di cuspide che passano per un punto $O$ dello spazio, corrisponderanno alle intersezioni di $C_h$ con la curva $C_j$, jacobiana della rete segata dai piani per $O$, fuori dei punti cuspidali di $F$, che appartengono semplicemente alla $C_j$, e, come vedremo, sono doppi per la curva parabolica $C_h$.

Per valutare $\chi$ occorre pertanto:

1) determinare il comportamento della hessiana nella curva doppia nodale della superficie $F$;

2) trovare ulteriormente le molteplicità che la curva $C_h$ possiede nei $\tau$ punti cuspidali di $F$.

Il primo calcolo si effettua semplicemente sostituendo alla data una superficie, che torniamo momentaneamente a indicare con $F$, che abbia nell’origine un punto doppio biplanare, coi piani tangenti $x$ e $y$; scriviamo in coordinate omogenee $x$, $y$, $z$, $u$:
\[ F=u^{n-2}xy+u^{n-3}\varphi_3(x\,y\,z)+\Dots+\varphi_n(x\,y\,z). \]

Lo hessiano di $F$ è
\[ H= \begin{vmatrix} \dfrac{\partial^2 F}{\partial x^2} & \dfrac{\partial^2 F}{\partial x\partial y} & \dfrac{\partial^2 F}{\partial x\partial z} & \dfrac{\partial^2 F}{\partial x\partial u} \\[11pt] \dfrac{\partial^2 F}{\partial y\partial x} & \dfrac{\partial^2 F}{\partial y^2} & \dfrac{\partial^2 F}{\partial y\partial z} & \dfrac{\partial^2 F}{\partial y\partial u} \\[11pt] \dfrac{\partial^2 F}{\partial z\partial x} & \dfrac{\partial^2 F}{\partial z\partial y} & \dfrac{\partial^2 F}{\partial z^2} & \dfrac{\partial^2 F}{\partial z\partial u} \\[11pt] \dfrac{\partial^2 F}{\partial u\partial x} & \dfrac{\partial^2 F}{\partial u\partial y} & \dfrac{\partial^2 F}{\partial u\partial z} & \dfrac{\partial^2 F}{\partial u^2} \end{vmatrix} \]

Eseguendo il calcolo si trova che il comportamento dell’hessiana nell’origine delle coordinate $(x=y=z=0,\ u=1)$ resta definito dalla hessiana della superficie approssimante del terzo ordine, e così $H$ possiede nel punto biplanare di $F$ un punto quadruplo. Ritornando ora alla nostra superficie $F$ dotata di curva nodale, si deduce che la sua hessiana $H$ d’ordine $4n-8$ passa quattro volte per la detta curva nodale. Per conseguenza la curva parabolica $C_h$ apparterrà al sistema lineare
\[ |4K+8C|, \] designando al solito con $K$ le curve canoniche della superficie.

\leavevmode \Pg{179}Ora si vede che i $\tau$ punti cuspidali di $F$ (semplici per le $C_j$) sono doppi per la curva parabolica $C_h$. Infatti, riferendoci ad una superficie trasformata su cui venga sciolta la curva nodale di $F$, un punto cuspidale di $F$ darà su tale superficie un punto base doppio per un fascio di $|C|$, nel quale si avranno dunque \textit{due} curve $C$ dotate di cuspide.

Ciò posto, il numero delle curve cuspidate di una rete entro $|C|$ verrà dato da
\[ \chi=(C_j\cdot C_h)-2\tau. \]

Ma essendo
\[ |C_j|=|3C+K|,\qquad |C_h|=|8C+4K|, \] si avrà
\[ (C_j\cdot C_h)=24n+20(2\pi-2-n)+4p^{(1)}-4, \] e ricordando l’espressione del $\tau$ dal paragrafo precedente
\[ \tau=2n+8\pi-12p_a+2p^{(1)}-22 \] segue
\[ \chi=24(p_a+\pi). \]

Si arriva così alla relazione scoperta da \textsc{Zeuthen}: \textit{il numero delle curve cuspidate di una rete di genere $\pi$ è in generale $24(p_a+\pi)$.}

A dir vero noi abbiamo dimostrato questa formula riferendoci ad una rete di curve $C$ che sia contenuta totalmente in un sistema $\infty^3$. Ma è facile estendere il ragionamento fatto riferendosi ad un sistema lineare $\infty^3$ $|L+C|$ che contenga parzialmente $|C|$. E così la formula verrà giustificata in ogni caso\Note{1}{s101R-1}{La dimostrazione della formula data nel testo si può esporre anche in una forma poco diversa, dove non si fa più uso delle proprietà dell’Hessiana. A tal uopo conviene associare alla superficie $F$ la sua duale $F'$ che è trasformata di $F$ ottenuta facendo corrispondere alle sezioni piane le jacobiane $C_j$ delle reti di $|C|$. Se ora si costruisce la superficie duale di $F'$ si dovrà ricadere sopra $F$. Ciò significa che le curve jacobiane delle reti di $C_j$ sopra $F$, diciamo le $C_{jj}$, debbono identificarsi con le sezioni piane $C$, a meno di una componente fissa, che si riconosce essere la curva parabolica $C_h$. \NP{} Infatti si considerino le polari rispetto ad $F$ dei punti di un piano $\alpha$, le quali formano una rete. È chiaro anzitutto che la sezione piana $C$ di $\alpha$ appartiene alla jacobiana $C_{jj}$ di codesta rete, perchè la polare di un punto $P$ di $C$ sega $F$ in una curva che passa doppiamente per $P$. Inoltre, se si assume un punto $A$ sulla curva parabolica $C_h$, il piano tangente in $A$ incontra $\alpha$ secondo una retta $a$, e le polari dei punti di $a$ segano $F$ secondo le curve di un fascio che ha in $A$ un punto base con tangente fissa, fra le quali ce n’è una dotata di un punto doppio in $A$; perciò la curva $C_h$ fa parte della seconda jacobiana $C_{jj}$. \NP{} Dalla relazione
\[ |C_{jj}|=|C_h+C| \] segue quindi
\[ |C_h|=|8C+4K|. \]}.

\Opens{180}%
\Sec{sec.V.5}{5}{Notizia storica.}{Notizia storica}

La relazione del numero delle curve cuspidate di una rete col genere numerico è stata scoperta da \textsc{H.~G.~Zeuthen}\Note{1}{s102L-1}{\textsc{H.~G.~Zeuthen}, \textit{Études géométriques etc.} Math. Ann., Bd.~IV, 1871. Cfr. la memoria, pure citata, di \textsc{Noether}, dei Math. Ann., VIII.}. Supponendo nota l’invarianza del genere numerico (che \textsc{Zeuthen} e \textsc{Noether} riconoscevano, sia pure con qualche restrizione relativa alle singolarità della superficie), \textsc{Zeuthen} veniva così a provare che il numero $\chi-24\pi$, calcolato a partire da una rete (di sezioni piane), risulta indipendente da questa, e perciò costituisce un carattere intrinseco della superficie. \textsc{F.~Severi} nel 1902 ha dato una dimostrazione diretta di questo teorema, con un procedimento affatto elementare\Note{2}{s102L-2}{\textsc{F.~Severi}, \textit{Il genere aritmetico ed il genere lineare in relazione alle reti di curve tracciate sopra una superficie algebrica.} Atti Acc. di Torino, vol.~XXXVII, 1902.}.

La dimostrazione svolta nel testo si trova in \textsc{Bonnesen}, l. c.\Note{3}{s102L-3}{Cfr. anche \textsc{M.~Pannelli}, \textit{Sui sistemi lineari triplamente infiniti di curve tracciati sopra una superficie algebrica.} Rend. Circ. Mat. Palermo, t.~XX, 1905. La considerazione relativa alla jacobiana di una rete di jacobiane, che abbiamo indicato in una nota precedente, s’incontra anche in \textsc{E.~Caporali}.}.

Non possiamo chiudere questo cenno storico che completa le notizie date nei precedenti paragrafi, senza ricordare un ordine d’idee in cui si ricerca l’interpretazione geometrica funzionale delle formule numerative di cui innanzi si è discorso. È noto come questa veduta si sia introdotta nella teoria delle curve, col teorema di \textsc{Painlevè-Castelnuovo} (interpretazione della formula di Zeuthen relativa alle corrispondenze $[1,n]$) e colla considerazione della serie jacobiana di una serie lineare, in cui \textsc{Enriques} ha riconosciuto il modo più semplice di definire la serie canonica e dimostrarne l’invarianza. \NP{} Per trovare una interpretazione analoga della geometria numerativa sopra le superficie, \textsc{Severi}, in successive memorie a partire dal 1932, ha cercato di costruire una teoria delle serie di gruppi di punti, che chiama \textit{di equivalenza}, la quale dovrebbe costituire una naturale estensione della teoria delle serie lineari sopra una curva.

Per un’ampia bibliografia sull’argomento vedi il libro di \textsc{F.~Severi}: «\,Serie, sistemi di equivalenza e corrispondenze algebriche sulle varietà algebriche\,», Roma, ed. Cremonese, 1942.

\Sec{sec.V.6}{6}{Caratteri di una rete e piani multipli.}{Caratteri di una rete e piani multipli}

Le formule stabilite nel precedente paragrafo permettono anche di esprimere i caratteri di una rete di curve $|C|$, per mezzo di due \Pg{181}di essi, p. es. del genere $\pi$ e del grado $n$, e degli invarianti della superficie: $p_a$ e $p^{(1)}$.

Sia $|C|$ una rete di curve irriducibili (di genere $\pi$ e grado $n$) priva di punti base sopra la superficie $F$; ad essa apparterranno in genere i seguenti caratteri numerici:

1) il numero $N$ delle \textit{intersezioni delle curve $C$ colla jacobiana della rete $C_j$}:
\[ N=2n+2\pi-2; \]

2) il numero $\delta$ delle \textit{curve $C$ di un fascio dotate di punto doppio}, che sappiamo essere espresso da
\[ \delta=n+4\pi+12p_a-p^{(1)}+9; \]

3) il \textit{genere} della detta \textit{jacobiana} $C_j$ $(=3C+K)$
\[ P=p^{(1)}+9\pi-9; \]

4) il numero $k$ dei \textit{contatti tripunti} delle $C$ della rete (punti base d’un fascio di $C$ osculatrici);

5) il numero $i$ delle \textit{curve} della rete $|C|$ \textit{dotate d’una cuspide};

6) il numero $d$ dei \textit{doppi contatti} delle $C$ della rete (punti base d’un fascio di $C$ bitangenti);

7) il numero $t$ delle $C$ della rete dotate di due punti doppi.

Si può supporre che la rete delle $C$ sia segata su $F$ da una stella di piani, per un punto $O$, che sarà in generale multiplo per $F$ e rappresenterà una curva irriducibile $L$ (la quale sommata alle $C$ dà il sistema delle sezioni piane).

Allora la $F$ viene proiettata da $O$ sopra un \textit{piano multiplo $n$-plo}, i cui punti rispondono a gruppi di $n$ punti di $F$ appartenenti all’involuzione $I$ definita dalla rete $|C|$. E i caratteri anzidetti assumono il seguente significato:

1) $N$ è l’\textit{ordine della curva di diramazione $D$} del piano $n$-plo (curva luogo dei punti del piano cui rispondono gruppi di $I$ dotati d’una coincidenza);

2) $P$ è il \textit{genere della curva di diramazione $D$};

3) $\delta$ è la \textit{classe} della detta \textit{curva $D$};

4) $k$ è il numero delle rette per $O$ che hanno un contatto tripunto colla superficie $F$, e quindi il \textit{numero delle cuspidi} della $D$;

5) $i$ è il numero delle curve cuspidate, sezioni piane di $F$ per $O$, e quindi il \textit{numero dei flessi} della \textit{curva di diramazione $D$};

6) $d$ è il numero delle rette per $O$ bitangenti ad $F$ e quindi il \textit{numero dei nodi di $D$};

\leavevmode \Pg{182}7) $t$ è il numero dei piani per $O$ bitangenti ad $F$ e quindi il \textit{numero delle tangenti doppie} (con contatti distinti) \textit{della $D$}.

Questi caratteri sono legati dalle \textit{formule di Plücker} relative alla curva $D$, che in generale è irriducibile e non possiede altre singolarità, puntuali o tangenziali.

In tal guisa si perviene a stabilire le seguenti relazioni:
\[ \left\{ \begin{aligned} N&=2n+2\pi-2\\ P&=p^{(1)}+9\pi-9\\ \delta&=n+4\pi+12p_a-p^{(1)}+9\\ k&=3(n+6\pi+p^{(1)}-4p_a-11)\\ i&=24(\pi+p_a)\\ d&=2[(n+\pi)^2-5n-17\pi-2p^{(1)}+6p_a+24]\\ t&=\frac{1}{2}[(n+4\pi+12p_a-p^{(1)})^2+15n-6\pi+132p_a-17p^{(1)}+74]. \end{aligned} \right. \tag*{A)} \]

\textit{Queste formule esprimono in generale i caratteri di una rete irriducibile $|C|$ priva di punti base sopra la superficie $F$, ovvero i caratteri plückeriani della curva di diramazione $D$ del corrispondente piano multiplo, per mezzo del genere e del grado, $\pi$ ed $n$, di $|C|$ e degli invarianti $p_a$ e $p^{(1)}$ della superficie.}

Tali invarianti sono espressi per mezzo dei caratteri di $D$ dalle formule:
\[ \left\{ \begin{aligned} p^{(1)}&=P-9\pi+9\\ p_a&=\frac{i}{24}-\pi\\ &\text{o anche}\\ 4p_a&=n+P-3\pi-\frac{k}{3}-2\\ (\pi&=\frac{N}{2}-n+1). \end{aligned} \right. \tag*{B)} \]

\textit{Osservazione.} -- Tra le formule $A)$ hanno particolare importanza la quarta e la quinta, che mettono in evidenza due caratteri invarianti della rete $|C|$ contenenti linearmente $n$ e $\pi$, cioè $3(n+6\pi\Sic{114}-k)$ e $24\pi-i$. \NP{} Ma soprattutto è importante l’ultima di queste due formule che ci porge l’invariante assoluto $p_a$. Come si è detto questa relazione fra il $p_a$ e il numero delle curve cuspidate di una rete è stata scoperta da \textsc{G.\Sic{115} H.~Zeuthen}. Ed \textsc{F.~Severi} ha dimostrato in modo diretto ed elementare che l’espressione $24\pi-i$ è eguale per tutte le reti prive di punti base appartenenti alla superficie $F$. Si ha così una nuova dimostrazione dell’invarianza del $p_a$.

\Opens{183}%
\Sec{sec.V.7}{7}{Corrispondenza $(1,n)$ fra due superficie: piani doppi.}{Corrispondenza (1,n) fra due superficie: piani doppi}

Si abbia una corrispondenza $(1,n)$ fra due superficie $f$ ed $F$: ad un punto di $F$ corrisponde \textit{un} punto su $f$, mentre ai punti di $f$ corrispondono su $F$ i gruppi di una \textit{involuzione} $I$ d’ordine $n$ (ogni punto di $F$ appartiene ad \textit{un} gruppo della $I$). Aggiungiamo per semplicità l’ipotesi che \textit{non} vi siano punti \textit{fondamentali}, cioè punti di $f$ o $F$ a cui risponda sull’altra superficie una curva.

Ad un sistema lineare irriducibile $|c|$, dato sopra $f$, risponderà su $F$ un sistema lineare $|C|$, appartenente all’involuzione $I$. Alla jacobiana $|c_j|$ di una rete contenuta in $|c|$, risponde su $F$ una curva che fa parte della jacobiana della rete delle $|C|$ omologhe. Ma per completare la jacobiana di questa occorre aggiungervi la curva delle coincidenze $D$, che corrisponde alla curva di diramazione sopra $f$; infatti, un punto di $D$ è un punto base di un fascio di $|C|$ dentro la suddetta rete, che ha una tangente fissa, e perciò contiene una $C$ dotata di punto doppio. Ciò posto, ricordando la definizione delle curve canoniche $(|K|=|C_j-3C|)$ si deduce il teorema:

\textit{Per effetto di una corrispondenza $(1,n)$ fra le superficie $f$ ed $F$, le trasformate delle curve canoniche di $f$, sommate alla curva omologa della curva di diramazione, costituiscono curve canoniche di $F$}\Note{1}{s103R-1}{Cfr.~\textsc{Enriques}, \textit{Ricerche ecc.}}. \NP{} Il teorema va modificato quando vi sia sopra $f$ \textit{un punto fondamentale} a cui risponda sopra $F$ una curva (ovvero una curva e un gruppo di punti); \textit{questa curva fondamentale va aggiunta alle immagini delle curve canoniche di $f$ e alla curva di coincidenza}, per formare una curva canonica di $F$.

Il teorema enunciato sussiste anche quando le \textit{curve canoniche} di $f$ siano \textit{virtuali}. Si può farne applicazione al problema delle curve canoniche e pluricanoniche di un \textbf{piano doppio}.

Si abbia una superficie $F$ contenente un’involuzione razionale $I$ di 2\textsuperscript{o} ordine, mercè cui viene rappresentata sul piano doppio
\[ z^2=f_{2n}(x,y) \] dove la curva di diramazione $f_{2n}$ d’ordine $2n$, potrà avere dei punti singolari, la cui molteplicità è da valutare secondo le convenzioni del Cap.~III, \S~7. Sul piano doppio si assume la curva $\varphi_m$ d’un sistema lineare che non abbia punti base fuori dei punti singolari di $f_{2n}$; a $\varphi_m$ risponde su $F$ una curva che ha per aggiunte le trasformate delle $\varphi_{m-3}$, aggiunte alla $\varphi_m$ nel piano, sommate alla curva di coincidenza omologa alla $f_{2n}$. Se, in luogo di una prima aggiunta, si considera una seconda aggiunta $\varphi_{m-6}$, alla trasformata di essa dovrà sommarsi la curva di coincidenza contata due volte, e così via.

\leavevmode \Pg{184}Infatti sul piano le curve canoniche virtuali $K$ sono definite dalla sottrazione
\[ |K|=|\varphi_{m-3}-\varphi_m|, \] e perciò si otterranno curve canoniche sopra $F$ sommando le $K$ alla curva di coincidenza $f_{2n}$; sommando a queste le omologhe delle $\varphi_m$ si avranno dunque le aggiunte a queste ultime curve.

Applichiamo il risultato ottenuto assumendo al posto delle $\varphi_m$ la curva di diramazione $f_{2n}$ e le seconde aggiunte a questa: $f_{2n-6}$. Per avere su $F$ le seconde aggiunte alla curva di coincidenza contata due volte, che risponde alla $f_{2n}$, basterà sommare questa curva contata due volte alle trasformate delle $f_{2n-6}$. Sottraendo dal sistema così ottenuto la stessa curva di coincidenza contata due volte, si avranno le curve bicanoniche di $F$, fra cui sono quelle, appartenenti all’involuzione $I$, che hanno per immagini le $f_{2n-6}$.

Dunque: \textit{le curve seconde aggiunte alla curva di diramazione del piano doppio sono immagini di curve bicanoniche} appartenenti all’involuzione $I$. Questa deduzione è d’accordo con ciò che si è visto al Cap.~III, \S~7\Sic{116}: che le curve canoniche della superficie sono rappresentate dalle $f_{n-3}$ appartenenti alla metà del sistema secondo aggiunto alla curva di diramazione.

Il ragionamento si estende alle curve pluricanoniche: \textit{si ottengono curve tricanoniche del piano doppio sommando le terze aggiunte della curva di diramazione a questa stessa curva}, e così via.

Ma ritorniamo alle curve bicanoniche, per osservare che, anche in altro modo, \textit{si ottengono curve bicanoniche del piano doppio sommando la curva di diramazione alle aggiunte delle curve $f_{n-3}$, immagini delle curve canoniche}; basta ricordare che il sistema bicanonico sega gruppi della serie canonica sulle curve del sistema canonico.

Ora si noti che il sistema bicanonico è trasformato in se stesso dall’involuzione $I$, mentre le sue curve non appartengono in generale a questa involuzione. Quindi dovremo considerare codesto sistema come uno spazio lineare di $P-1$ dimensioni ($P$ designando il bigenere di $F$) su cui la $I$ subordina un’omografia involutoria con due spazi di punti uniti $S_r$ e $S_t$, dove
\[ P-1=r+t+1. \]

Uno dei due spazi, sia p. es. $S_r$, risponderà al sistema delle $f_{2n-6}$, seconde aggiunte della $f_{2n}$, mentre l’altro spazio $S_t$ corrisponderà al sistema formato dalla $f_{2n}$ di diramazione presa insieme con le $f_{n-6}$ aggiunte delle immagini delle curve canoniche. Quindi, designando con $\pi=t+1$ il genere delle $f_{n-3}$, risulterà
\[ P=r+\pi+1. \]

\textit{Questa formula esprime il bigenere del piano doppio} in funzione del genere $(r+1)$ delle curve $f_{2n-3}$ aggiunte alla curva di diramazione \Pg{185}e del genere $\pi$ delle curve metà delle biaggiunte $f_{2n-6}$, cioè del genere dell’involuzione di 2\textsuperscript{o} ordine che la $I$ subordina su una curva canonica. \NP{} Le cose dette si estendono facilmente ai plurigeneri. Ci limiteremo a rilevare che se i plurigeneri debbono essere tutti nulli, mancheranno tutti i successivi aggiunti alla curva di diramazione, e perciò questa curva si potrà trasformare birazionalmente in una curva d’ordine $2n$ con un punto $(2n-2)$-plo o in una quartica o in una sestica con due punti tripli infinitamente vicini, o in un caso particolare di queste\Note{1}{s104R-1}{Teorema di \textsc{Castelnuovo-Enriques}, 1900. Cfr.~\textsc{Enriques-Conforto}, \textit{Le superficie razionali}, \S~27, pag.~489.}.

Pertanto si può affermare che:

\textit{Un piano doppio avente tutti i generi nulli è razionale ovvero riferibile ad una rigata iperellittica.}

\Sec{sec.V.8}{8}{Formule di corrispondenza.}{Formule di corrispondenza}

Il teorema che abbiamo dato nel paragrafo precedente in ordine alla trasformazione delle curve canoniche in una corrispondenza $(1,n)$ fra due superficie $f$ ed $F$, dice anzitutto che, in ogni caso, il genere $P_g$ di $F$ non può essere inferiore a quello di $f$:
\[ P_g\geq p_g. \]

Inoltre lo stesso teorema conduce subito ad una relazione fra i generi lineari $P^{(1)}$ e $p^{(1)}$ delle due superficie.

Conviene premettere un’osservazione relativa alla curva di diramazione $D\Sic{117}$ della corrispondenza sopra $f$. Essa sarà in generale dotata di un certo numero di nodi a cui rispondono sopra $F$ gruppi di $n$ punti con due coincidenze distinte. Inoltre la $D$ possiederà un certo numero di cuspidi; a ciascuna delle quali risponde un gruppo di $n$ punti di cui tre sono venuti a coincidere. Ciò posto, per un noto teorema di Zeuthen, ad una curva canonica $n$-pla su $f$ che incontri in $s$ punti la curva di diramazione $d$, risponde una curva di genere \[ n(p^{(1)}-1)+\frac{s}{2}+1. \]

Questa curva incontra in $s$ punti la curva di coincidenza $D$, sicchè designando con $\varrho$ il genere effettivo\Note{2}{s104R-2}{Si ammette che la curva $d$ non presenti altre singolarità che i nodi e le cuspidi che hanno il significato spiegato innanzi rispetto alla nostra corrispondenza.} di questa, si avrà
\[ P^{(1)}=n(p^{(1)}-1)+\varrho+\frac{3}{2}s. \]

\leavevmode \Pg{186}\textit{Questa relazione lega i generi lineari delle due superficie in corrispondenza} $(1,n)$\Note{1}{s105L-1}{\textsc{Enriques}, \textit{Ricerche ecc.}, 1893.}. In essa deve farsi $\varrho=1$ ed $s=0$ \textit{quando manchi} (sia d’ordine zero sopra una $f$ senza singolarità) \textit{la curva di diramazione.}

Accanto alla precedente si può scrivere una seconda relazione che lega i generi numerici $P_a$ e $p_a$ di $F$ ed $f$\Note{2}{s105L-2}{Cfr.~\textsc{Severi}, \textit{Sulle relazioni che legano i caratteri invarianti di due superficie algebriche.} Rend. Ist. Lombardo, 1903.}.

A tal uopo si assumerà un fascio di curve $|c|$ sopra $f$ e il fascio delle curve corrispondenti $|C|$ sopra $F$. Per mezzo dei caratteri di questi due fasci si valuteranno gli invarianti di Zeuthen-Segre $i$ ed $I$ delle due superficie e si scriverà la relazione da cui essi sono legati.

Si designi dunque con $m$ il numero dei punti base di $|c|$, con $\pi$ il genere delle $c$, e con $\delta$ il numero delle $c$ dotate di punto doppio; avremo
\[ i=\delta-m-4\pi. \]

Ora il numero $M$ dei punti base del fascio $|C|$, e il genere $\Pi$ delle $C$ sono dati rispettivamente da
\[ M=mn \] e
\[ \Pi=n(\pi-1)+1+\frac{t}{2} \] ove con $t$ si designa il numero delle intersezioni di una $c$ con la curva di diramazione $d$ su $f$. Quanto al numero $\Delta$ delle curve $C$ dotate di punto doppio, si troveranno anzitutto tra queste le $\delta$ curve che rispondono alle $c$ dotate di punto doppio, ognuna delle quali, avendo $n$ punti doppi, dovrà contare per $n$. Ma vi saranno in generale altre $\Delta-n\delta$ curve che si ottengono dalle $c$ che toccano la curva $d$, fatta eccezione per quelle che hanno un contatto improprio, passando per una cuspide della $d$, alla quale risponde su $F$ un punto in cui si riuniscono tre degli $n$ punti corrispondenti.

Pertanto, designando con $\varrho$ il genere effettivo della curva di diramazione $d$, e con $\chi$ il numero delle cuspidi di essa si avrà
\[ \Delta=n\delta+2t+2\varrho-2-\chi, \] quindi si avrà l’invariante di Zeuthen-Segre della $F$ espresso da
\[ I=\Delta-M-4\Pi=n\delta+2\varrho-2-\chi-nm-4n(\pi-1)-4. \]

\leavevmode \Pg{187}Ciò posto, ricordando la relazione di Noether
\[ \begin{aligned} i&=12p_a-p^{(1)}+9\\ I&=12P_a-P^{(1)}+9, \end{aligned} \] si dedurrà
\[ 24(P_a+1)=24n(p_a+1)+6\varrho-6+3s-2\chi. \]

\textit{Questa relazione lega i generi numerici delle due superficie $f$ ed $F$ in corrispondenza} $(1,n)$, nell’ipotesi semplificativa che \textit{non} esistano \textit{punti fondamentali} della corrispondenza sopra $f$. Anche qui \textit{se manca} la curva di diramazione si assumerà
\[ \varrho=1,\qquad s=0. \]

Le formule che legano i generi numerici e i generi lineari di due superficie $f$ ed $F$ in corrispondenza $(1,n)$ si possono anche scrivere in altra forma, introducendo al posto del numero $s$ che designa il numero delle intersezioni della curva di diramazione $d$ di $f$ con le curve canoniche $k$, il grado $\nu$ della curva $d$: grado virtuale che si esprime per mezzo di $s$ e del genere virtuale di $d$, $\varrho+\varepsilon+\chi$, dove con $\varepsilon$ si indica il numero dei nodi di $d$ e con $\chi$ il numero delle cuspidi. Si avrà
\[ s=2(\varrho+\varepsilon+\chi)-2-\nu \] e quindi \textit{le formule che legano i caratteri di $f$ e di $F$ diventeranno}:
\[ \begin{aligned} P^{(1)}&=n(p^{(1)}-1)+4\varrho+3(\varepsilon+\chi)-\frac{3}{2}\nu-3\\ 24(P_a+1)&=24n(p_a+1)+12\varrho-12+6\varepsilon+4\chi-3\Sic{118}. \end{aligned} \]

La prima formula si può dedurre egualmente comparando i gradi del sistema canonico su $f$ e su $F$. Ricordiamo che si ottiene una curva canonica $K$ di $F$ sommando alla trasformata di una $k$ di $f$ la curva di coincidenza $D$ che la incontra in $s$ punti; indicando con $x$ il grado di $D$, avremo:
\[ P^{(1)}-1=n(p^{(1)}-1)+x+2s. \]

Questa formula si accorda con la precedente, ove si calcoli i\Sic{119} valore di $x$ che è \[ x=\frac{\nu}{2}-(\varepsilon+\chi). \]

In particolare, se si ha su $f$ una curva di diramazione o una componente di essa di grado $\nu$, che sia priva affatto di punti doppi, la curva di coincidenza che le corrisponde sopra $F$ ha il grado $\dfrac{\nu}{2}$. Ciò appare chiaro specialmente nel caso di una corrispondenza $(1,2)$, $n=2$, dove la curva di diramazione deve ritenersi in generale \Pg{188}priva di punti doppi: a questa curva di grado $\nu$ corrisponde una curva doppia di grado $2\nu$, la cui componente ha dunque il grado $\frac{\nu}{2}$.

È interessante confrontare le formule qui ottenute con quelle che porgono il genere numerico e il genere lineare dei piani multipli che abbiamo date nel \S~6.

Si debbono ritrovare queste formule tenendo conto che il genere lineare (relativo) del piano vale $p^{(1)} = 10$\Note{1}{s106L-1}{Cfr.~Cap.~II, \S~6; Cap.~V, \S~3.}, mentre il suo genere numerico è $p_a = 0$.

A tal uopo si riprendano le notazioni adoperate nelle formule $B)$ del \S~6, mettendo così $P$ al posto di $\varrho$, $k$ al posto di $\chi$, $d$ al posto di $\varepsilon$ e $N^2$ al posto di $\nu$, dove
\[ N = 2n + 2\pi - 2. \]

Con queste posizioni, le nostre formule danno
\[ P^{(1)} = 9n + 4P + 3(d + k) - \frac{3}{2}N^2 - 3 \] e poichè
\[ P = \frac{(N - 1)(N - 2)}{2} - (d + k), \] si deduce
\[ P^{(1)} = P - 9\pi + 9; \] che è la prima delle nostre formule $B)$.

Similmente la formula che dà $24(P_a + 1)$ diventa
\[ 24(P_a + 1) = 24n + 12(P - 1) + 6d + 4k - 3N^2 \] da cui
\[ 4P_a = n + P - 3\pi - \frac{k}{3} - 2 \] che è la seconda delle nostre formule $B)$.

\textit{In questo modo si sono ritrovate le formule che dànno i caratteri di un piano multiplo.}

\textit{Esempi.} -- Riprendiamo le notazioni di questo paragrafo, per applicare le formule ottenute ad alcuni esempi interessanti.

Si consideri la \textit{superficie di Kummer}, superficie singolare del complesso quadratico di rette dello spazio, che è definita come superficie del 4\textsuperscript{o} ordine $f_4$ dotata di 16 punti doppi\Note{2}{s106L-2}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni ecc.}, Libro VI, \S~40, vol.~IV, pag.~246.}. È noto che la $f_4$, che è superficie duale di sè stessa, possiede 16 piani tangenti doppi, che la toccano ciascuno lungo una conica, cui appartengono 6 punti doppi. Ciò risulta senz’altro dalla rappresentazione della $f_4$ su un piano doppio con sestica di diramazione spezzata in 6 rette, quale si ottiene proiettando la $f_4$ da un suo punto doppio. Ora si \Pg{189}considerino 3 piani tangenti doppi della $f_4$ passanti per un punto doppio $A$; questi s’intersecheranno a due a due secondo rette, che proiettano da $A$ tre punti doppi, $B$, $C$, $D$; quindi risulta che il tetraedro $ABCD$ i cui vertici sono doppi per $f_4$, contiene semplicemente i rimanenti 12 punti doppi della $f_4$, tre su ciascuna faccia.

Ciò posto, designando con $T(x, y, z) = 0$ l’equazione di codesto tetraedro, costruiamo nello spazio $S_4(x\,y\,z\,u)$ la superficie $F$ di equazione
\[ \begin{aligned} &u^2 = T(x\,y\,z)\\ &(f_4(x, y, z) = 0), \end{aligned} \] che è rappresentata sopra la $f_4$ doppia.

Importa osservare che su questa superficie doppia non v’è curva di diramazione d’ordine maggiore di zero. Ma vi sono 16 curve di diramazione infinitesime, costituite dagli intorni dei 16 punti doppi, per cui $T$ passa un numero dispari di volte. Di qui risulta che la nostra $f_4$ doppia è irriducibile; e del resto ciò dipende anche dal criterio di Comessatti\Note{1}{s106R-1}{Ricordiamo che in base al criterio di Comessatti la condizione necessaria e sufficiente affinchè una curva irriducibile $C$, tangente ovunque l’incontra alla curva di diramazione $D_{2m}$, sia immagine di una curva spezzata è che il gruppo dei punti di contatto appartenga alla serie segata su $C$ dalle curve $D_m$ metà della curva di diramazione.}, osservando che su ciascuna quartica sezione piana doppia di $f_4$, vi sono 8 punti critici apparenti che cadono nei punti di contatto di un quadrilatero, e non appartengono ad una conica. La corrispondenza $(1, 2)$ che intercede tra $f_4$ ed $F$ conduce dal sistema delle sezioni piane di $f_4$ che ha il genere $\pi = 3$ e il grado $n = 4$, ad un sistema lineare di genere 5 e grado $8 = (2 \cdot 5 - 2)$ sopra $F$. Si deduce che la $F$ è, come la $f_4$ doppia, di genere
\[ p_g = 1 \] ed ha, come quella, curva canonica d’ordine zero, e quindi tutti i plurigeneri eguali ad uno.

A priori il genere lineare (assoluto) di $F$ sarà dunque $P^{(1)} = 1$. Ma valutiamolo con la nostra formula:
\[ P^{(1)} = n(p^{(1)} - 1) + 4\varrho + 3(\varepsilon + \chi) - \frac{3}{2}\nu - 3. \]

A tal uopo si osservi che la curva di diramazione $d$ su $f_4$ è costituita dai 16 intorni dei 16 punti doppi, ciascuno dei quali è una curva infinitesima di genere zero e grado $-2$ $(\varepsilon = \chi = 0)$. Troveremo dunque
\[ P^{(1)} = -4 \cdot 15 + \frac{3}{2} \cdot 32 - 3 = -15. \]

\leavevmode \Pg{190}Questa conclusione paradossale riesce chiarita se si pensa che a ciascuna curva di diramazione di genere zero e grado $-2$, risponde a priori una curva di genere zero e grado $-1$, che è eccezionale, e che nel caso nostro appare come l’intorno di un punto semplice di $F$. Per costruire la curva canonica di $F$ noi abbiamo sommato alla trasformata della curva canonica d’ordine zero di $f_4$, la trasformata della curva di diramazione, per conseguenza abbiamo valutato il $P^{(1)}$ tenendo conto degli intorni di 16 punti semplici come se questi fossero curve eccezionali di $F$ agli effetti del calcolo del genere lineare. In altre parole abbiamo valutato il genere lineare di una superficie trasformata di $F$ con 16 curve eccezionali. Eliminando queste curve si trova, come deve essere:
\[ P^{(1)} = 1. \]

Procedendo ancora a valutare il genere numerico di $F$, si avrà
\[ 24(P_a + 1) = 96 - 12 \cdot 15 - 12 + 3 \cdot 32 = 0 \] ossia
\[ P_a = -1. \]

\textit{Nota.} -- Come è stato dimostrato da \textsc{F.~Klein}\Note{1}{s107L-1}{Cfr.~\textsc{Enriques-Chisini}, l. c.}, la superficie di Kummer $f_4$ si può rappresentare come una involuzione sopra la superficie $\Phi$ di cui gli elementi sono le coppie di punti di una curva $C$ di genere 2; precisamente, si prendono come coniugate su $C$ le coppie di punti che sono residue l’una dell’altra rispetto ad una $g_4^2$. In tal guisa si definisce su $\Phi$ un’involuzione $I$ che ha 16 punti di concidenza\Sic{120}, in corrispondenza alle 16 coppie di $C$ provenienti dalla bisezione della $g_4^2$. Ora la $I$ essendo rappresentata dalla $f_4$, si ha che la $\Phi$ viene rappresentata da questa \textit{superficie di Kummer doppia, con $16$ punti di diramazione, che cadono nei suoi $16$ punti doppi.} Pertanto si deduce che la superficie $\Phi$ equivale alla $F$ di cui innanzi abbiamo scritto l’equazione. E così \textit{la superficie iperellittica rappresentante l’insieme delle coppie di punti di una curva di genere $2$, ha i generi}
\[ p_g = 1,\qquad p_a = -1 \] \textit{e tutti i plurigeneri uguali ad $1$.} Avremo occasione di ritornare più avanti su tale superficie\Note{2}{s107L-2}{Per la costruzione indicata innanzi della superficie iperellittica come superficie di Kummer doppia, con curva di diramazione definita dal tetraedro $T$, cfr.~\textsc{Enriques-Severi}, \textit{\Lang{french}{Mémoire sur les surfaces hyperellitpiques\Sic{121}.}} Acta Math., 1909.}. \NP{} Un altro esempio interessante, in ordine alla nostra teoria si ha considerando la superficie di genere $p_a = p_g = 0$ e di bigenere \Pg{191}$P = 1$, costituita dalla sestica $f_6$ che passa doppiamente per gli spigoli di un tetraedro $T$ (cfr.~Cap.~II, \S~8). Costruiamo la superficie $F$ definita dalle equazioni
\[ u^2 = T(x, y, z),\qquad f_6(x, y, z) = 0, \] che è rappresentata sopra la $f_6$ doppia. Poichè $T$ ed $f_6$ hanno comuni i 6 spigoli del tetraedro $T$ contati 2 volte, sulla $f_6$ non c’è curva di diramazione d’ordine $> 0$. Ma non ci sono nemmeno curve di diramazione infinitesime, cioè punti di diramazione: a priori questi potrebbero cadere soltanto nei vertici di $T$; ma uno di questi vertici $A$ proviene su $f_6$ dalla sovrapposizione di 3 punti semplici, i cui intorni appartengono ai piani facce del tetraedro passanti per $A$. Ora, poichè $A$ è $4$-plo per la sezione di $f_6$ con una faccia $\alpha$, i punti infinitamente vicini ad $A$ su $\alpha$ non saranno punti di diramazione della nostra $f_6$ doppia. Ciò posto osserviamo che le curve $C$ sezioni piane di $f_6$ sono curve doppie irriducibili (criterio di Comessatti) e quindi rappresentano su $F$ curve $C$ di genere $\pi = 7$ e di grado $N = 2 \cdot 6 = 2\pi - 2$. Siccome il doppio di $|C|$ coincide col doppio del sistema aggiunto: \[ |2C'| = |2C|, \] si deduce che su $F$
\[ |C'| = |C| \] e perciò il genere geometrico di $F$ vale
\[ P_g = 1. \]

La $F$ possiede una curva canonica d’ordine zero, quindi il suo genere lineare
\[ P^{(1)} = 1 \] e tutti i suoi plurigeneri $P_i = 1$.

Confrontiamo i caratteri di $F$ con quelli della superficie doppia $f_6$ che ha
\[ p_a = p_g = 0,\qquad p^{(1)} = 1 \] (cfr.~\S~II\Sic{122}, 8). Le nostre formule ci danno \[ \begin{aligned} &n = 2,\qquad \varrho = 1,\qquad \nu = 0,\qquad \varepsilon = \chi = 0,\\ &\qquad P^{(1)} = 2(p^{(1)} - 1) + 4\varrho - 3 = 1 \end{aligned} \] e
\[ 24(P_a + 1) = 2 \cdot 24(p_a + 1) = 48 \] donde
\[ P_a = 1. \]

\textit{La sestica $f_6$ passante doppiamente per gli spigoli di un tetraedro che ---~come semplice~--- è una superficie regolare di genere zero e di \Pg{192}bigenere uno con curva bicanonica d’ordine zero, si può ritenere come una superficie doppia coi generi eguali ad $1$ e con curva canonica d’ordine zero}\Note{1}{s108L-1}{Cfr.~\textsc{F.~Enriques}, \textit{Un’osservazione relativa alle superficie di bigenere uno.} Rendic. Acc. Bologna, 1908.}.

\Sec{sec.V.9}{9}{Teorema d’esistenza.}{Teorema d’esistenza}

Ritorniamo alla considerazione dei piani multipli. Quando una superficie $F$ con dati generi $p_a$ e $p^{(1)}$ venga rappresentata sopra un piano multiplo di un certo ordine $n$, in corrispondenza ad una sua rete di curve di genere $\pi$ e grado $n$, abbiamo appreso a valutare i caratteri della curva di diramazione del piano $n$-plo per mezzo di $n$, $\pi$, $p_a$ e $p^{(1)}$ (cfr.~\S~8).

Le formule così ottenute indicano già che la curva di diramazione di un piano $n$-plo, per $n > 2$, non può assumersi ad arbitrio. A dir vero, data una qualunque curva piana
\[ f(x, y) = 0 \] si può costruire il piano $n$-plo (\textit{ciclico})
\[ z^n = f(xy) \] che ha appunto, come curva di diramazione, la $f = 0$.

Ma la curva di diramazione di questo piano $n$-plo non è costituita dalla sola $f$ irriducibile, bensì dalla $f$ contata $n - 1$ volte, alla quale si aggiunge ancora la retta all’infinito, contata una o più volte, quando l’ordine $m$ di $f$ non sia multiplo di $n$\Note{2}{s108L-2}{Per vederlo basta riferirsi ad una retta $n$-pla o meglio ad una riemanniana ad $n$ fogli, che si costruisca assumendo nel piano della variabile complessa $m$ punti di diramazione, a ciascuno dei quali risponda la sostituzione ciclica fra i rami $(1\,2\,3\ldots n)$. Un giro che avvolga tutti gli $m$ punti di diramazione dà luogo ad una permutazione fra i rami espressa da $(1\,2\,3\ldots n)^m$, e questa è la sostituzione corrispondente ad un giro intorno al punto all’infinito, che pertanto riesce di fatto un punto di diramazione, quando la detta sostituzione non sia identica, cioè $m$ non sia multiplo di $n$.}. Così dunque la curva di diramazione di un piano ciclico $n$-plo, non è affatto una curva irriducibile arbitrariamente data.

Poichè la curva di diramazione di un piano $n$-plo per $n > 2$ non può darsi ad arbitrio, nasce il problema di «\,determinare le condizioni perchè una curva piana $f(xy) = 0$ sia curva di diramazione di un piano $n$-plo\,». Queste condizioni condurranno ad un \textit{teorema d’esistenza} per i piani multipli o per le funzioni algebriche di due variabili, teorema che presenta un senso analogo, ma sotto un certo \Pg{193}aspetto diverso, dal teorema d’esistenza per le rette $n$-ple o per le funzioni algebriche di una variabile, dato da \textsc{Riemann}\Note{1}{s108R-1}{Cfr. p. es. \textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~III, \S~33 (vol.~III, pag.~355).}. Infatti, nel caso di Riemann il gruppo dei punti di diramazione si può dare ad arbitrio, ed in corrispondenza ad esso si ha un numero finito di classi di funzioni algebriche (o di rette $n$-ple), ognuna delle quali dipende dall’assegnare le sostituzioni fra i rami, in relazione ad un sistema di cappi avvolgenti i punti di diramazione; qui invece, come si è detto, si tratta di trovare le condizioni particolari a cui la curva di diramazione deve soddisfare per l’esistenza del piano $n$-plo e, almeno in generale, quando queste condizioni siano soddisfatte, si avrà soltanto una classe\Note{2}{s108R-2}{Cfr.: \textsc{O.~Chisini}, \textit{Sulla identità birazionale delle funzioni algebriche di due variabili dotate di una medesima curva di diramazione.} Rend. Ist. Lombardo di Scienze e Lettere, 1944.} di superficie rappresentata sul piano, ossia un piano $n$-plo unico, cui risponde un determinato sistema di sostituzioni in relazione ai cappi avvolgenti la curva di diramazione, di cui diciamo in appresso.

Tuttavia, il significato algebrico della questione resta analogo a quello della costruzione di una funzione algebrica d’una sola variabile di cui sono dati i punti di diramazione. Quando si proietti la superficie $F(xyz) = 0$ dal punto all’infinito $Z$ dell’asse delle $z$ sopra il piano $z = 0$, si ha in generale in questo piano una curva luogo dei punti critici della $z(xy)$ che si rappresenta annullando il discriminante di questa funzione,
\[ \Delta(xy) = 0 \] cioè il risultante delle due equazioni
\[ F(xyz) = 0,\qquad \frac{\partial F}{\partial z} = 0. \]

Però codesta curva $\Delta = 0$ si decompone in generale in due parti,
\[ \Delta = \Delta_1 \cdot \Delta_2^2, \] una delle quali, $\Delta_2 = 0$, è una curva critica apparente, proiezione della curva doppia di $F$, mentre l’altra $\Delta_1 = 0$ (la cosidetta \textit{parte principale del discriminante}) costituisce propriamente la curva di diramazione della funzione algebrica $z(xy)$. Il nostro problema consiste nell’ «\,assegnare le condizioni perchè una curva piana sia curva di diramazione di una funzione algebrica di due variabili\,» e quindi nella «\,costruzione di questa funzione algebrica con data curva di diramazione\,». La posizione del problema stesso si può precisare assumendo che la curva piana $f$, che vuolsi essere curva di \Pg{194}diramazione di un piano $n$-plo, sia una curva di ordine pari $2m$\Note{1}{s109L-1}{Se fosse di ordine dispari le si aggiungerebbe necessariamente la retta all’infinito.}, proiezione da un punto $O$ del contorno apparente $C$ di una superficie $F$, così che la $f$ possegga un certo numero $d$ di nodi ed un certo numero di cuspidi, che rispondano a punti doppi apparenti della detta curva $C$: oltre a questi punti doppi la $f$ può possedere nodi e cuspidi rispondenti a punti doppi isolati (rispettivamente punti conici e punti biplanari) della $F$; ma da questi punti doppi di $f$ si può prescindere ritenendoli come virtualmente inesistenti. \NP{} Ciò premesso, consideriamo nel piano della curva data $f$ un fascio di rette, il cui centro, per semplicità di discorso, possiamo supporre non appartenente ad $f$, e sia per esempio il fascio $y = tx$ col centro nell’origine $O$. Per un valore generico di $t$, si ha una retta $n$-pla su cui sono segnati $2m$ punti di diramazione semplici; nel piano rappresentativo della variabile complessa $x$ si assumono $2m$ cappi uscenti dal punto $O$ e avvolgenti codesti $2m$ punti; si possono assegnare ad arbitrio $2m$ trasposizioni sui rami corrispondenti ai detti cappi, con la condizione che il gruppo da esse generato sia transitivo e che il loro prodotto sia l’identità: in tal guisa si trova un numero finito di curve irriducibili, in generale birazionalmente distinte, che vengono rappresentate sulla retta $n$-pla $y = tx$ e che sono egualmente di genere
\[ \pi = \frac{m}{2}\Sic{123} - n + 1; \] queste curve sono definite a meno di trasformazioni birazionali, cioè rispondono a classi determinate di curve o funzioni algebriche, generalmente distinte.

Il numero $r$ delle dette curve $C_1\,C_2\,\Dots\,C_r$ è stato determinato da \textsc{Hurwitz}, ma qui non occorre conoscerlo. Importa invece tener presente che, quando si faccia variare $t$ descrivendo un cammino chiuso nel piano $\tau$ di questa variabile complessa, le curve $C_1,\ C_2,\ \Dots,\ C_r$ (o le classi di curve cui esse appartengono) verranno in generale permutate fra loro: ciò avviene in primo luogo perchè vengono fra loro permutati i $2m$ punti di diramazione intersezioni della retta $y = tx$ con $f$, ed anche perchè il sistema dei cappi, coi quali si costruisce per es. la riemanniana ad $n$ fogli di $C_1$, può ridursi per continuità ad un nuovo sistema di cappi, che si lascia riportare all’antico mutando opportunamente le relative trasposizioni. Ora se la $f$ è curva di diramazione di un piano $n$-plo, proiezione di una superficie $F$ razionalmente determinata, bisogna che una delle dette curve, sia per es. $C_1$, essendo sezione di $F$, venga razionalmente \Pg{195}determinata e perciò la sua riemanniana non si scambi con quelle di $C_2,\ \Dots\,C_r$, ma ritorni sempre in $C_1$ per ogni giro chiuso percorso dal punto $t$ nel piano di questa variabile complessa.

Si tratta in primo luogo di stabilire le \textit{condizioni d’invarianza della} (classe a cui appartiene) $C_1$ o \textit{della sua riemanniana, rispetto a tutti i possibili cammini chiusi percorsi da $t$ nel piano $\tau$.} Queste condizioni saranno certo condizioni necessarie per l’esistenza d’un piano $n$-plo avente $f$ come curva di diramazione.

Precisiamo il senso della nostra ricerca. Anzitutto si scelga un valore iniziale di $t$, sia p. es. $t = 0$, e nel piano della variabile complessa $x$ si assegni un sistema ordinato di cappi uscenti da $O$ ed avvolgenti i punti di diramazione $A_1\,A_2\,\Dots\,A_{2m}$ (intersezioni di $f$ colla retta $y = 0$); quindi, in ordine ad una data nomenclatura dei rami $1,\ 2,\ \Dots\,n$ della funzione algebrica $z(x)$, si prenda nota delle trasposizioni che rispondono ai detti cappi $OA_i$, riuscendo così a definire la riemanniana ad $n$ fogli rappresentativa della nostra $C_1$ (quella di cui si ricercano le condizioni d’invarianza rispetto ai giri chiusi percorsi da $t$ nel piano $\tau$).

Avendo definita la riemanniana iniziale, fra quelle che rappresentano le rette multiple $y = tx$, faremo variare per continuità la $t$ (a partire dal punto $t = 0$) descrivendo un cammino chiuso nel piano $\tau$ di codesta variabile; mentre $t$ varia in questo modo, anche la $C_1$ varia per continuità e la sua riemanniana si può costruire con fogli sovrapposti sul medesimo piano della variabile complessa $x$, poichè (nel linguaggio della geometria algebrica) alla retta multipla $y = tx$ ---~che ha per punti di diramazione le intersezioni con $f$~--- si può sostituire in generale la sua proiezione sull’asse delle $x$ fatta dal punto all’infinito dell’asse $y$.

Ora, in corrispondenza ad una variazione continua di $t$ nel piano $\tau$, escludendo le posizioni di $t$ cui rispondono due punti $A_r$ e $A_s$ coincidenti, vedremo nel piano della variabile complessa $x$ i punti $A_1\,A_2\,\Dots\,A_{2m}$ moversi con continuità senza mai coincidere, descrivendo linee qualsiansi (chiuse o aperte) ed è lecito far variare i cappi $OA_i$ che li avvolgono, sempre con continuità, in modo che essi ---~conservando l’ordine in cui si succedono~--- rimangano linee aperte e sciolte, non attraversantisi fra loro.

Dopo ciò si consideri, nel piano $\tau$, un giro chiuso percorso dal punto $t$, a partire dall’origine $t = 0$. Se questo giro non comprenda alcun \textit{punto critico} cui rispondono due punti $A_i$ coincidenti, esso potrà deformarsi per continuità riducendosi ad un ciclo nullo, perciò in corrispondenza ad esso il sistema ordinato di cappi e le relative sostituzioni che definiscono la riemanniana $C_1$ dovrà ritornare in sè stesso: insomma il detto ciclo non dà luogo ad alcuna condizione per l’invarianza della $C_1$.

\leavevmode \Pg{196}Pertanto le condizioni d’invarianza della $C_1$ si ridurranno a quelle che rispondono a giri elementari o cappi del piano $\tau$ avvolgenti un punto critico $t$, per cui coincidono due punti $A_i$.

Ora siffatti giri possono appartenere a tre specie diverse:

1) giri che avvolgono un punto $T$, cui risponde una tangente semplice della curva $f$ condotta dal punto esterno $O$;

2) giri che avvolgono un punto $D$ cui risponde una retta per $O$ che va ad un nodo della curva $f$; e

3) giri che avvolgono un punto $Q$ cui risponde una retta per $O$ che va ad una cuspide di $f$.

Per ciascuno di questi tre casi è facile determinare le condizioni d’invarianza della riemanniana $C_1$, incominciando dall’ipotesi semplice in cui i due punti $A_1A_2$ che vengono a coincidere nel punto critico ($T$ o $D$ o $Q$) appartengono a cappi $OA_1$ e $OA_2$ contigui ed \textit{onestamente vicini}: intendiamo con ciò che al limite (quando $A_1$ e $A_2$ si sovrappongono) le due linee $OA_1$ e $OA_2$, aventi comune il punto terminale $A_1 = A_2$, delimitino una superficie in cui non cade alcuno degli altri punti $A_i$ per modo che codeste linee possano ridursi infinitamente vicine senza attraversare altri cappi della riemanniana variabile e quindi anche senza mutare le sostituzioni sui rami di $z(x)$ che loro corrispondono.

Esaminiamo successivamente i tre casi definiti innanzi:

1) Se $A_1$ e $A_2$ vanno a coincidere in un punto $T$, sulla retta multipla limite $OT$ i due punti di diramazione $A_1$ e $A_2$ si perdono, confondendosi in un punto critico apparente immagine di un punto doppio di $C_1$ (e dopo il giro di $t$ si scambiano l’uno coll’altro); ciò significa che le due trasposizioni relative ai due cappi $OA_1$ e $OA_2$ (onestamente vicini) debbono essere \textit{identiche}. Viceversa se questo accade, per esempio se ad $OA_1$ e $OA_2$ risponde la medesima trasposizione $(12)$, la riemanniana $C_1$, in corrispondenza al cappio del piano $\tau$ avvolgente $T$, rimane invariante.

2) Se $A_1$ e $A_2$ vanno a coincidere in un punto $D$, sulla retta multipla limite $OD$ i due punti di diramazione $A_1$ e $A_2$ si sovrappongono in un punto che è immagine di due punti distinti di $C_1$. Ciò significa che le trasposizioni relative ai due cappi $OA_1$ e $OA_2$ (onestamente vicini) debbono portare su coppie di rami distinte, ossia essere permutabili e in generale \textit{disgiunte} come $(12)$ e $(34)$\Note{1}{s110L-1}{Saranno invece identiche e perciò ancora permutabili se il punto $D$ sia un nodo virtualmente inesistente di $f$.}. Viceversa se questo accade, la riemanniana $C_1$, in corrispondenza al cappio del piano $\tau$ avvolgente $D$, rimane invariante.

\leavevmode \Pg{197}3) Infine se $A_1$ e $A_2$ vanno a coincidere in un punto $Q$, sulla retta multipla limite $OQ$ i due punti di diramazione $A_1$ e $A_2$ si sovrappongono in $Q$, e per effetto del giro di $t$ si scambiano fra loro; ma il punto $Q$ diventa immagine di un flesso di $C_1$, per modo che le trasposizioni relative ad $A_1$ e $A_2$ dovranno dare come prodotto una sostituzione ciclica del 3\textsuperscript{o} ordine, portando perciò su due coppie di rami aventi un ramo a comune, cioè essere \textit{concatenate} come $(12)$ e $(23)$.

Le condizioni 1), 2) e 3) assicurano l’invarianza della riemanniana $C_1$ rispetto ai giri avvolgenti i punti $T$, $D$ e $Q$, nel piano $\tau$, quando i due punti $A_rA_s$ che vanno a coincidere in codesti punti siano i termini di cappi $OA_r$ e $OA_s$ che diventano onestamente vicini. Il caso in cui $OA_r$ e $OA_s$ non diventano onestamente vicini, si lascia ricondurre al precedente: in questo caso infatti accade che le due linee anzidette che vengono ad avere l’estremo comune $A_r = A_s$ formeranno una linea chiusa delimitante una superficie entro cui cade qualcun altro dei punti $A_i$; ma si può sempre ridurre la linea $OA_s$ infinitamente vicina alla $OA_r$, facendola variare per continuità traversando i suddetti punti $A_i$: vuol dire che per effetto di questa riduzione, cambiando l’ordine dei cappi, cambia anche la trasposizione corrispondente al cappio $OA_i$\Note{1}{s110R-1}{Cfr. p. es. \textsc{Enriques-Chisini}, \textit{Lezioni}, Libro V, \S~3, vol.~III, pag.~18.}. \NP{} Possiamo riassumere il risultato ottenuto dicendo che: \textit{le condizioni d’invarianza di una riemanniana $C_1$, per riguardo alle sue variazioni nel fascio delle rette $n$-ple $y = tx$, coi punti di diramazione sulla curva $f$, sono relative ai giri che la $t$ compie nel piano $\tau$, avvolgendo rispettivamente i punti critici $T$, $D$ e $Q$} (punti che rispondono alle tangenti proprie e alle rette che vanno ai nodi e alle cuspidi della curva di diramazione $f$); \textit{esse si esprimono dicendo che le trasposizioni corrispondenti ai punti di diramazione $A_r$ e $A_s$ che vengono a coincidere in uno di quei punti critici, debbono essere rispettivamente identiche, o permutabili} (e in generale \textit{disgiunte}) \textit{o concatenate, quando il sistema dei cappi che definisce la riemanniana sia trasformato in guisa che i cappi avvolgenti i detti punti, $OA_r$ e $OA_s$, diventino onestamente vicini.}

Le condizioni sopra espresse sono \textit{condizioni necessarie}, perchè la curva $f$, dotata di nodi e di cuspidi, sia curva di diramazione d’un piano $n$-plo $(n > 2)$. Vogliamo riconoscere che esse sono altresì \textit{sufficienti} per l’esistenza di tale piano $n$-plo.

A tal uopo si consideri il fascio di piani per l’asse $z$, aventi per tracce, nel piano $(z = 0)$ della curva $f(xy) = 0$, le rette $y = tx$. In ciascuno di questi piani si vuol costruire una curva ben definita che, per proiezione dal punto all’infinito dell’asse $z$, diciamo $Z$, dia luogo alla retta $n$-pla $C_1$ coi punti di diramazione in $A_1\,A_2\Dots\,A_{2m}$ \Pg{198}intersezioni colla curva $f$. La $C_1$, come si è detto innanzi, è definita come riemanniana in modo invariante rispetto ai giri chiusi di $t$ nel piano; si può costruire quindi una immagine proiettiva irriducibile di $C_1$ cioè una curva $C^{(n+h)}$, d’un certo ordine $n+h$ abbastanza alto, che passi $h$ volte per il punto $Z$ e tocchi le rette $ZA_i$. Ad una siffatta curva $C^{(n+h)}$ si può imporre altresì di passare per $n$ punti distinti $O_1\,O_2\,\Dots\,O_n$, della retta $OZ$, ed inoltre di soddisfare un certo numero di condizioni lineari, dipendenti da $h$; si troverà così un numero finito di curve $C^{(n+h)}$ irriducibili, e fra queste un numero finito $s$ di curve rappresentate dalla riemanniana $C_1$, cui risponderanno $s$ funzioni algebriche egualmente diramate $z_1(x),\,z_2(x),\,\Dots\,z_s(x)$\Note{1}{s111L-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}. Libro V, \S~33, vol.~III, pag.~355.}; allora la somma
\[ z(x)=z_1(x)+z_2(x)+\Dots+z_s(x), \] corrisponderà del pari ad una curva irriducibile $C$ rappresentata sulla riemanniana $C_1$ e razionalmente definita. Facciamo variare codesta $C$ col parametro $t$, e si otterrà una superficie $F$ rappresentata sul piano $n$-plo $z=0$ colla curva di diramazione $f$. È ovvio che la $f$ fa parte della curva di diramazione del piano $n$-plo ottenuto proiettando la $F$ dal punto $Z$; si potrebbe tuttavia dubitare che a questa curva si aggiunga un certo numero di rette di diramazione uscenti da $O$; ma se così fosse dovrebbe qualche piano per la retta $OZ$ toccare la $F$ lungo una curva, e ciò è impossibile se i punti $O_1O_2\ldots O_n$ sono distinti, come si è supposto.

In conclusione: \textit{Le condizioni d’esistenza di un piano $n$-plo $(n>2)$ di cui sia assegnata la curva di diramazione $f(xy)=0$, dotata di nodi e di cuspidi,} (e non passante per l’origine $O=[00]$) \textit{si esprimono mercè le condizioni d’invarianza di una delle riemanniane rappresentate sulla retta multipla $y=tx$, in relazione ai cammini chiusi che il parametro $t$ può compiere, a partire dall’origine $O$ nel piano della propria variabile complessa, avvolgendo i punti che rispondono alle tangenti condotte ad $f$ da $O$ ovvero alle rette congiungenti $O$ coi suoi nodi o colle sue cuspidi.}

È essenziale osservare che le condizioni richieste per l’esistenza di un piano multiplo avente una certa curva di diramazione $f$, sono \textit{condizioni qualitative}, che non possono variare quando la $f$ stessa varii con continuità. Quindi il teorema d’esistenza che abbiamo stabilito dà luogo al seguente:

\textit{Corollario. -- Dato nel piano un sistema continuo di curve $f$, dotate di nodi e di cuspidi, se una di codeste curve è curva di diramazione di un piano $n$-plo, altrettanto accade per tutte le curve del sistema.}

\Opens{199}%
\Sec{sec.V.10}{10}{Complementi: forme limiti della curva di diramazione secondo Chisini.}{Complementi: forme limiti della curva di diramazione secondo Chisini}

Il teorema d’esistenza pei piani multipli, col suo corollario, esposto nel precedente paragrafo, è stato stabilito da \textsc{F.~Enriques} nella memoria «\,Sulla costruzione delle funzioni algebriche di due variabili possedenti una data curva di diramazione\,», inserita negli Annali di Matematica s. IV, t.~I (1923).

A questo teorema si collegano poi interessanti sviluppi. Anzitutto \textsc{O.~Zariski}\Note{1}{s111R-1}{\textsc{O.~Zariski}, \textit{\Lang{english}{On the problem of existence of algebraic functions of two variables passessing\Sic{124} a given branch curve}}. Am. J. Math., vol.~51 (1929). \textit{\Lang{english}{On the linear connection index of the algebraic surfaces $z^n=f(xy)$}}. Proc. Mat.\Sic{125} Accad. Sc. U. S.~A., vol.~15 (1929). \textit{\Lang{english}{On the irregularity of cyclic multiple planes}}. Ann. of Math., II s., vol.~32 (1931). Cfr.~\textit{Algebraic surfaces}, Berlino, Springer, 1935.} ha trasformato le condizioni di esistenza di Enriques in una forma topologico-gruppale, dalla quale egli deduce in particolare che una curva priva di cuspidi non può essere curva di diramazione di un piano multiplo d’ordine $n>2$, tranne il caso della curva contata $n-1$ volte che risponde a un piano $n$-plo ciclico. \NP{} Ma, sia sotto la forma di Enriques che sotto quella di Zariski, il teorema di esistenza dei piani multipli va incontro a notevoli difficoltà nella sua pratica applicazione, dando luogo al problema ulteriore di determinare le curve di diramazione soddisfacenti alle condizioni poste. Un contributo importante a questo problema è stato dato da \textsc{O.~Chisini}\Note{2}{s111R-2}{\textsc{O.~Chisini}, \textit{Un teorema di esistenza dei piani multipli}. Note I e II, Atti Acc. Lincei, VI, 19 (1934). \textit{Un più generale teorema di esistenza dei piani multipli}. Atti Acc. Lincei, VI, 27 (1938). \textit{Altre curve di diramazione dei piani $n$-pli}. Atti Acc. Lincei, VI, 29 (1939).}, con la ricerca delle \textit{forme limiti} contenute in un sistema continuo di curve di diramazione, dotate di un certo numero di nodi e di cuspidi.

Per comprendere la ricerca di \textsc{Chisini}, si consideri una superficie $F$ d’un certo ordine $m+h$, con un punto $h$-plo $Z$, la quale venga a spezzarsi in due parti $f_1$ ed $f_2$ intersecanti le rette per $Z$ rispettivamente in $n$ ed $s$ punti $(m=n+s)$. Qui la curva di diramazione del piano $m$-plo, cu\Sic{126} sui $F$ viene proiettata da $Z$, si spezzerà nelle due curve di diramazione del piano $n$-plo e del piano $s$-plo corrispondenti ad $f_1$ e ad $f_2$, e nella curva doppia proiezione della curva comune ad $f_1$ ed $f_2$, che diventa curva critica apparente. Questa osservazione conduce a ricercare se si possa costruire la curva di diramazione di un piano $m$-plo, con $m=n+s$, sommando alle curve di diramazione dei due piani $n$-plo ed $s$-plo, una curva doppia, che dovrà avere un comportamento opportuno rispetto a quelle, \Pg{200}per modo che la curva composta, costruita come si è detto, rappresenti la curva limite di un sistema continuo di curve di diramazione di piani $m$-pli, dotate di un certo numero di nodi e di cuspidi.

Ciò che si è detto vale a spiegare la genesi del pensiero di \textsc{Chisini}. Tuttavia la ricerca generale delle curve doppie da aggiungere alla somma delle curve di diramazione di un piano $n$-plo e di un piano $s$-plo, dà luogo ancora a notevoli difficoltà. Per superarle, \textsc{Chisini}, si restringe al caso in cui sia, per es., $s=1$, cioè si abbia soltanto la curva di diramazione di un piano $n$-plo, da cui, con l’aggiunta di una conveniente curva doppia, si voglia trarre la curva di diramazione di un piano $(n+1)$-plo. Basterà spiegare la costruzione di Chisini riferendosi ad un semplice esempio.

Proponiamoci di costruire il sistema delle curve di diramazione dei piani quadrupli che nascono per proiezione della superficie generale del 4\textsuperscript{o} ordine $F_4$. Queste curve di diramazione sono $C_{12}$ d’ordine 12 con $d=12$ nodi e $k=24$ cuspidi.

Se facciamo passare la superficie $F_4$ per il centro di proiezione $Z$, la curva di diramazione del piano quadruplo $C_{12}$, degenera nella curva di diramazione di un piano triplo $C_{10}$, dotata di $k'=18$ cuspidi (e non più di nodi), e in una retta $C_1$ tangente doppia della $C_{10}$, contata due volte. A sua volta la $C_{10}$ è suscettibile di degenerare in una sestica $C_6$, affatto generale, curva di diramazione di un piano doppio, e in una conica sestitangente ad essa, contata due volte, e ciò in corrispondenza alla condizione che si imponga alla $F_4$ di passare doppiamente per il punto $Z$. Infine se il punto doppio $Z$ della $F_4$ diventi triplo, la corrispondente curva di diramazione $C_6$ del nominato piano doppio degenera in una cubica contata due volte.

Giova ora esaminare che cosa diventino le singolarità della curva di diramazione del piano multiplo, in corrispondenza alle successive degenerazioni sopra indicate.

Anzitutto, quando la anzidetta $C_{12}$ degenera nella $C_{10}+2C_1$, ciascuno dei due punti di contatto $P_1$ e $P_2$ di $C_1$ e $C_{10}$ appare come limite di 3 cuspidi della $C_{12}$, e ciascuno degli altri 6 punti comuni a $C_1$ e $C_{10}$ risulta limite di due nodi di $C_{12}$. L’asserto si giustifica riferendosi alla superficie $F_4$ che viene a passare per il centro di proiezione $Z$; occorre tener conto che le cuspidi di $C_{12}$ si ottengono proiettando da $Z$ le intersezioni di $F_4$ con la 1\textsuperscript{a} e la 2\textsuperscript{a} polare del punto $Z$, e che i nodi di $C_{12}$ provengono dalle bitangenti alla $F_4$ passanti per $Z$, le quali diventano ora le sei tangenti altrove condotte per $Z$ alla quartica sezione della $F_4$ col piano tangente in $Z$, ciascuna contata due volte.

Ciò che si è osservato in ordine alla degenerazione delle singolarità della $C_{12}$ quando questa diventa $C_{10}+2C_1$, sussiste ancora nei \Pg{201}riguardi della $C_{10}$ degenerante in $C_6+2C_2$; vale a dire che i 6 punti di contatto della $C_2$ con la $C_6$ vengono ad assorbire ciascuno 3 cuspidi della $C_{10}$.

Abbiamo osservato in qual modo la curva di diramazione $C_{12}$ di un piano quadruplo rappresentativo di una $F_4$ possa farsi degenerare successivamente in una $C_{10}+2C_1$ e poi in una $C_6+2C_2+2C_1$, e infine anche, se si vuole, in una $2C_3+2C_2+2C_1$, dove la $C_{10}$ è curva di diramazione d’un piano triplo, bitangente alla retta $C_1$, e la $C_6$ (curva di diramazione di un piano doppio) è sestitangente alla conica $C_2$. Ora questo processo analitico di riduzione si lascia invertire conducendo quindi ad un processo sintetico costruttivo dei piani multipli, che costituisce appunto il \textit{teorema di esistenza di Chisini}. Infatti l’autore risale dalle forme limiti a forme più generali dei piani multipli ritrovando le terne di cuspidi e le coppie di punti doppi che sono assorbiti dalle singolarità limiti. Così, prendendo le mosse dal piano doppio con sestica $C_6$ di diramazione e particolarizzando la $C_6$ in guisa che ammetta una conica $C_2$ sestitangente, si considererà la curva $C_6+2C_2$ come caso particolare di una $C_{10}$, per la quale verranno soddisfatte le condizioni d’Enriques spiegate nel precedente paragrafo, e che perciò risulterà curva di diramazione d’un piano triplo. E poi, sommando ancora alla $C_{10}$ una bitangente $C_1$, si proverà similmente, che la $C_{10}+2C_1$ (o la $C_6+2C_2+2C_1$) è forma limite di una $C_{12}$ che costituisce la curva di diramazione d’un piano quadruplo, rappresentativo di una superficie $F_4$ a sezioni piane di genere 3. È inutile dire che il caso a cui ci siamo riferiti non è che un esempio particolare, sebbene caratteristico, di un metodo che conduce l’autore al riconoscimento delle condizioni d’esistenza per una più vasta famiglia di piani multipli. Non ci proponiamo di esporre qui gli sviluppi più generali di \textsc{Chisini}, ma ci limiteremo a chiarire il suo metodo costruttivo ed anche le questioni delicate cui esso dà luogo col riferirci ad una famiglia notevole di superficie che comprende in sè le quartiche $F_4$, sulla quale dovremo ritornare nel seguito di queste Lezioni: diciamo delle superficie coi generi $p_a=p_g=1$ e $p^{(1)}=1$ possedenti una curva canonica d’ordine zero. \NP{} D’accordo colle formule del \S~6, si ottengono superficie appartenenti alla anzidetta famiglia, partendo dai piani multipli $n$-pli, con $n=2\pi-2$, definiti da una curva di diramazione $C_{3n}=C_{6\pi-6}$ d’ordine $2n+2\pi-2=3n=6\pi-6$, dotata di $k(\pi)=24(\pi-2)$ cuspidi e $d(\pi)=18\pi^2-78\pi+84$ nodi: infatti un piano $n$-plo siffatto (ove esista) ha i generi $p_a=p^{(1)}=1$ ed anche il $p_g=1$, possedendo una curva canonica d’ordine zero; e le immagini delle rette del piano appartengono ad un sistema lineare di genere $\pi$ e grado $n=2\pi-2$, e quindi di dimensione $\pi$. Così il piano $n$-plo \Pg{202}si può far nascere per proiezione, da punti esterni, di una superficie $F_n$ d’ordine $n=2\pi-2$ dello $S_\pi$, a sezioni iperpiane canoniche di genere $\pi$.

Ora qui si tenterà di provare l’esistenza di piani $n$-pli rispondenti alle $C_{3n}$ di diramazione sopra indicate, e quindi delle $F_n=F_{2\pi-2}$ di $S_\pi$ a sezioni canoniche di genere $\pi$, per tutti i valori di $\pi=3,4,5\ldots$. Già nella discussione precedente abbiamo indicato come si pervenga a costruire la curva di diramazione $C_{12}$ di un piano quadruplo (rappresentativo di una $F_4$) corrispondente a $\pi=3$, a partire dal piano doppio con sestica di diramazione $C_6$, sestitangente ad una conica $C_2$. Ora si procederà similmente a costruire il piano sestuplo corrispondente a $\pi=4$, a partire da una $C_{12}$ sestitangente ad una conica $C_2$: ci domanderemo se $C_{12}+2C_2$ sia la forma degenere di una $C_{16}$, curva di diramazione di un piano quintuplo e se, sommando poi a questa una retta bitangente $C_1$, contata due volte, si pervenga ad una $C_{18}$, curva di diramazione d’un piano sestuplo. Se questo accade, mentre la $C_{12}$ sopra indicata possiede $k(\pi)=k(3)=24$ cuspidi e $d(\pi)=d(3)=12$ nodi, la $C_{16}$ avrà in più 18 cuspidi (3 cuspidi corrispondendo a ciascuno dei 6 contatti di $C_{12}$ con $C_2$) e 24 nodi (2 nodi nascendo da ciascuna delle 12 intersezioni semplici di $C_{12}$ con $C_2$), e così in tutto 42 cuspidi e 36 nodi; sommando poi alla $C_{16}$ la bitangente $C_1$ contata due volte, si otterrà una $C_{18}$ avente in più altre 6 cuspidi e altri 24 nodi, e così \[ k(4)=48\ \text{cuspidi} \] e
\[ d(4)=60\ \text{nodi}. \]

In generale per proseguire questo procedimento costruttivo, in corrispondenza ai valori successivi di $\pi$, giova anticipare una nozione che verrà stabilita nel seguente paragrafo, cioè che le superficie $F_n$ (di generi $p_a=p_g=p=1$, $p^{(1)}=1$) dipendono da almeno $9p-2p^{(1)}+12=19$ parametri essenziali o moduli, invarianti rispetto alle trasformazioni birazionali. Per conseguenza, quando sia dato un piano multiplo definito da una curva di diramazione $C_{3n}=C_{6\pi-6}$ coi caratteri anzidetti, disponendo di un parametro, si potrà particolarizzare la $C_{3n}$ in guisa che possegga una conica sestitangente $C_2$. E per seguire il metodo di Chisini siamo indotti sempre a domandarci se la $C_{3n}+2C_2$ possa riguardarsi come forma limite di una $C_{3n+4}$, d’ordine $3n+4$, che possieda, oltre alle cuspidi e ai nodi della $C_{3n}$, 18 cuspidi e $12n-24=24(\pi-2)$ nodi, corrispondenti rispettivamente ai 6 punti di contatto della $C_2$ colla $C_{3n}$ e alle $6n-12$ intersezioni ulteriori di queste curve; e se le $C_{3n+4}$ così costruite risultino curve di diramazione di piani $(n+1)$-pli. \NP{} Se ciò possa farsi (in guisa che vengano soddisfatte le condizioni \Pg{203}d’invarianza del precedente paragrafo) le $C_{3n+4}$ così costruite risulteranno curve di diramazione di piani $(n+1)$-pli. E, come diremo, sommando ad esse una conveniente retta bitangente $C_1$, si otterrà poi la curva di diramazione di un piano $(n+2)$-plo, rappresentativo di una $F_{n+2}$, a sezioni canoniche di genere $\pi+1$ dello spazio $S_{\pi+1}$.

Ma la domanda sopra espressa non comporta sempre una risposta affermativa. Perchè la $C_{3n}+2C_2$ sia effettivamente forma limite di una $C_{3n+4}$ soddisfacente alle nostre richieste, bisogna che le singolarità di essa si risolvano in nodi e cuspidi nel modo indicato, e che per la curva $C_{3n+4}$ così costruita si verifichino le condizioni d’invarianza che permettono di ritenerla come curva di diramazione di un piano $(n+1)$-plo. Ora l’insieme di queste condizioni non viene soddisfatto per una qualsiasi conica sestitangente a $C_{3n}$; ma, riferendosi, per esempio al caso $n=4$, si può soddisfare riducendo la $C_{12}$ alla forma limite di Chisini $C_{12}=2C_2+2C_1+C_6$ e ammettendo poi che vi sia una seconda conica sestitangente a $C_6$ diversa da $C_2$. Da ciò appare come la difficoltà si possa superare per i più piccoli valori di $n$, ma non si vede che possa farsi per i più grandi.

Comunque, se si sia riusciti a vedere la curva $C_{3n}+2C_2$ come forma limite di una $C_{3n+4}$ che sia curva di diramazione di un piano $(n+1)$-plo, converrà ancora sommare a questa una retta bitangente $C_1$, scelta in guisa che la curva $C_{3n}+2C_2+2C_1$ sia forma limite della curva di diramazione di un piano $(n+2)$-plo. Ma qui (senza bisogno di ricorrere a considerazioni analoghe a quelle che, nel caso di $n=4$, ci hanno condotto alla scelta della $C_2$ sestitangente a $C_{12}$), la difficoltà della scelta di $C_1$ si supera subito in base a questa semplice osservazione: che il piano $(n+1)$-plo definito dalla curva di diramazione $C_{3n+4}$ ha i generi uno e perciò appare rappresentativo di una $F_{n+2}$ $(n=2\pi-2)$ a sezioni canoniche di genere $\pi+1$, proiettata da un suo punto semplice; a questo punto risponde la retta eccezionale, bitangente a $C_{3n+4}$, che è la richiesta $C_1$.

Ciò che abbiamo detto vale a spiegare il metodo costruttivo di Chisini, e in qualche modo a saggiarne il significato coll’esame di un problema concreto. Per quel che concerne questo problema ---~relativo all’esistenza e alla classificazione delle superficie $F_n$, coi generi uno~--- ne daremo la soluzione diretta nel \S~3 del Cap.~VII ove si troverà anche una notizia storica dell’ordine di queste ricerche.

Aggiungiamo alle precedenti alcune indicazioni bibliografiche. Mentre nelle citazioni fatte ci riferivamo a piani $n$-pli con $n>2$, si possono annoverare alcune ricerche speciali sul caso dei piani doppi: \textsc{F.~Enriques}, «\,Sui piani doppi di genere 1\,», Memorie della Società It. delle Scienze, detta dei XL, Roma, 1896; «\,Sui piani doppi di genere lineare $p^{(1)}=1$\,». R. Accademia dei Lincei, 1898. \Pg{204}\textsc{L.~Campedelli}, «\,Sopra i piani doppi con tutti i generi uguali all’unità\,». Rend. del Sem. mat. di Padova, vol.~XI, 1940; «\,Le superficie con i generi uguali all’unità, rappresentabili in infiniti modi sul piano doppio\,», Rend. del Sem. Mat. della R. Università di Roma, s. V, vol.~I, 1940 e «\,La classificazione dei piani doppi con tutti i generi uguali all’unità\,». Atti del 2\textsuperscript{o} Congresso dell’Unione Mat. Ital., Bologna, 1940; «\,Sui piani doppi con curva di diramazione dell’ottavo ordine\,». R. Accademia dei Lincei, 1932; «\,Sui piani doppi con curva di diramazione del 10\textsuperscript{o} ordine\,», ibidem, 1932.; «\,Sopra alcuni piani doppi notevoli con curva di diramazione del 10\textsuperscript{o} ordine\,», ibidem, 1932. \NP{} Al caso dei piani doppi si ravvicina in qualche modo lo studio di quei particolari piani quadrupli che dipendono da equazioni abeliane, cioè dall’estrazione di due radicali quadratici: \textsc{P.~Libois}, Rend. Acc. Lincei, 1934.

A classi notevoli di piani multipli $n$-pli, con $n>2$, si riferiscono ancora i seguenti lavori: \textsc{B.~Segre}, «\,Sulla caratterizzazione delle curve di diramazione dei piani multipli generali\,», Reale Acc. d’Italia, vol.~I, 1930. -- \textsc{G.~Pompilj}, «\,Sulla rappresentazione algebrica dei piani tripli\,», Rend. Sem. mat. della R. Università di Roma, 1939; «\,Osservazioni sui piani tripli\,». R. Istituto Lombardo, 1941; «\,Sui piani multipli diedrici\,». Rend. Sem. mat. della R. Università di Roma, 1939.

\Sec{sec.V.11}{11}{I moduli di una classe di superficie algebriche.}{I moduli di una classe di superficie algebriche}

La considerazione dei piani multipli con curva di diramazione semplice, su cui può generalmente rappresentarsi una superficie algebrica, e il relativo teorema di esistenza che abbiamo spiegato nel precedente paragrafo, permette di dire qualcosa in ordine al numero dei \textit{moduli} o parametri da cui dipende la determinazione di una \textit{classe} di superficie entro una famiglia continua cui rispondono certi valori dei caratteri $p$ e $p^{(1)}$. Assumiamo per semplicità che si tratti di superficie regolari $p=p_g=p_a$, aventi qualche plurigenere $P_i>0$, e perciò trasformabili in guisa da eliminare le curve eccezionali, sicchè il $p^{(1)}$ diventi per esse il \textit{genere lineare assoluto}.

Sopra una superficie $F$ soddisfacente alle condizioni anzidette, scegliamo ad arbitrio un sistema lineare irriducibile, senza punti base $|C|$, di genere $\pi$ e grado $n\leq2\pi-2$, che supporremo regolare e non speciale, quindi di dimensione
\[ r=p+n-\pi+1. \]

Una rete generica contenuta entro $|C|$ permette di rappresentare la $F$ sopra un piano multiplo d’ordine $n$, dotato di una curva \Pg{205}di diramazione $D$ d’ordine $2n+2\pi-2$, la quale possiederà un certo numero $d$ di nodi e un certo numero $k$ di cuspidi, dove questi numeri si esprimono per $p$ e $p^{(1)}$, mercè le formule del \S~6. Ora, se facciamo variare la curva $D$, d’ordine $2n+2\pi-2$, entro un sistema continuo di curve aventi ancora $d$ nodi e $k$ cuspidi, abbiamo visto che questa curva è curva di diramazione per un piano $n$-plo, cui risponde una superficie avente gli stessi caratteri $p$ e $p^{(1)}$ di $F$. Però non tutte le curve di questo sistema, di dimensione
\[ s\geq(n+\pi-1)(2n+2\pi+1)-d-2k, \] corrisponderanno a superficie birazionalmente distinte dalla $F$; anzitutto le $\infty^8$ trasformate omografiche di $D$ conducono alla stessa $F$, e alla stessa rete di curve $|C|$ sopra di essa; in secondo luogo, vi sono nel sistema $\infty^r$ $|C|$, infinite reti, ciascuna delle quali dipende da $3r-6$ parametri. Avremo pertanto almeno
\[ (n+\pi-1)(2n+2\pi+1)-d-2k-8-(3r-6) \] superficie, le quali debbono ritenersi birazionalmente distinte dalla $F$. Infatti se $\infty^1$ curve $D$ non corrispondenti a reti contenute entro $|C|$, diano luogo a superficie birazionalmente identiche, ciò significa che la $F$ possiede una serie continua di reti di curve non equivalenti, in cui è contenuta una rete di $C$, e ciò contraddice l’ipotesi che la superficie sia regolare $(p_a=p_g)$.

A dir vero in confronto a questa asserzione si può sollevare il dubbio che una rete di $C$, diciamo $|C|_2$, possa presentarsi come limite di una rete di curve $|L|_2$, d’ordine più alto, dotata di punti base, così come la rete delle rette del piano appare limite d’una rete di coniche con tre punti base. Ma il dubbio espresso viene facilmente escluso per le superficie $F$ su cui il grado d’un sistema lineare di curve non può superare il doppio del genere meno due, e che perciò possono ritenersi prive di curve eccezionali, alle quali ci riferiamo. Invero se una rete $|L|_2$ di genere effettivo $\pi$ e di grado effettivo $n$ possieda qualche punto base d’ordine $i\geq1$, le $L$ avranno colle curve canoniche $K$ un numero virtuale d’intersezioni $2\pi-2-n-\Sigma i^2\Sic{127}$, e al limite dovranno spezzarsi in curve $C$ aumentate d’una componente fissa $\theta$, la quale avrà colle $K$ il numero negativo d’intersezioni: $-\Sigma i^2$. Questa $\theta$ avrà dunque un certo genere $\varrho$ e un grado
\[ \nu=2\varrho-2+\Sigma i^2>2\varrho-2; \] e la sua presenza sulla superficie $F$ contraddice l’ipotesi fatta in base a cui essa si è trasformata in guisa da non possedere curve eccezionali. Qui per la giustezza del nostro computo (affermazione che si avranno $\infty^{3r-6+8}$ piani multipli identici), giova aggiungere che la nostra $F$ non può ammettere una serie continua di \Pg{206}trasformazioni birazionali in se stessa; giacchè ne risulterebbe: o che il sistema completo $|C|$ dovrebbe appartenere ad una più ampia serie di curve disequivalenti, ciò che contraddice all’ipotesi $p_a=p_g$, ovvero che $|C|$ sarebbe trasformato in se stesso, e ciò contraddice all’ipotesi che la superficie $F$ non appartenga alla famiglia delle rigate\Note{1}{s115L-1}{Infatti le superficie che posseggono un’infinità continua di trasformazioni proiettive sono razionali o rigate. Teorema di \textsc{Enriques-Fano}. Cfr.~\textsc{Enriques-Conforto}, \textit{Le superficie razionali}, Op. cit., cap.~VI, \S~37, pag.~496.}.

Siamo ora in grado di scrivere il numero $M$ dei moduli da cui dipende la classe delle superficie $F$, o almeno un limite inferiore di questo numero. Avremo infatti
\[ M\geq(n+\pi-1)(2n+2\pi+1)-d-2k-8-(3r-6), \] ossia
\[ M\geq(n+\pi-1)(2n+2\pi+1)-d-2k-3r-2. \]

In questa formula sostituiamo a $d$ e $k$ le loro espressioni per $p$ e $p^{(1)}$ date dalle formule del \S~6:
\[ \begin{aligned} d&=2[(n+\pi)^2-5n-17\pi-2p^{(1)}+6p_a+24]\\ k&=3(n+6\pi+p^{(1)}-4p_a-11); \end{aligned} \] inoltre sostituiamo ad $r$ il suo valore
\[ r=p+n-\pi+1. \]

Toveremo\Sic{128} così \[ M\geq9p-2p^{(1)}+12, \] ovvero, più precisamente,
\[ M=9p-2p^{(1)}+12+\omega, \] dove $\omega\geq0$ designa la sovrabbondanza del sistema delle curve piane $D$; vuol dire che nel sistema continuo delle curve $D$ d’ordine $2n+2\pi-2$, dotate di $d+k$ punti doppi, le condizioni imposte che $k$ punti doppi diventino cuspidi, non sono $k$ condizioni indipendenti, ma dipendono soltanto da $k-\omega$ condizioni.

Concludiamo intanto:

\textit{Le superficie regolari con qualche plurigenere $P_i>0$, di genere superficiale $p$ e genere lineare assoluto $p^{(1)}$, dipendono, in generale, da}
\[ M=9p-2p^{(1)}+12+\omega \] \textit{moduli, con $\omega\geq0$.}

Per le superficie con $p_a<p_g$, il computo che precede si deve modificare in rapporto alla proprietà caratteristica di queste \Pg{207}superficie, che stabiliremo più avanti, cioè alla proprietà di contenere serie $\infty^{p_g-p_a}$ di sistemi lineari disequivalenti. Quindi per le \textit{superficie irregolari il numero dei moduli sarà}
\[ M=10p_a-p_g-2p^{(1)}+12+\omega \] con $\omega\geq0$\Note{1}{s115R-1}{Salvo il significato di $\omega$ la formula vale a fortiori per le superficie che ammettono un gruppo continuo di trasformazioni in sè stesse.}.

Ritorniamo alle superficie regolari $(p_a=p_g=p)$. Per le superficie con curva canonica o bicanonica d’ordine zero ($p=1$, $p^{(1)}=1$, e $p=0$, $p^{(1)}=1$) si avrà rispettivamente
\[ 9p-2p^{(1)}+12=19 \] e
\[ 9p-2p^{(1)}+12=10, \] e verificheremo che in effetto il numero dei moduli è appunto, per le prime
\[ M=19, \] e per le seconde
\[ M=10; \] dunque
\[ \omega=0. \]

Ma in genere si troverà
\[ \omega>0. \]

\Sec{sec.V.12}{12}{Digressione sulla integrità della serie caratteristica d’un sistema completo di curve piane dotate di nodi e di cuspidi.}{Digressione sulla integrità della serie caratteristica d’un sistema completo di curve piane dotate di nodi e di cuspidi}

Per esprimere il computo dei moduli di una superficie con una formula più significativa conviene cercare il significato del carattere $\omega$, che appare nella formula del paragrafo precedente. È agevole riconoscere che «\,la sovrabbondanza $\omega$ di un sistema continuo di curve piane $\{D\}$, d’un certo ordine $n$ dotate di $d$ nodi e di $k$ cuspidi, è minore o eguale all’indice di specialità della sua serie caratteristica sopra una generica $D$, cioè della serie segata su di essa dalle curve dello stesso ordine che passano semplicemente per i $d$ nodi e per le $k$ cuspidi, e toccano in questi punti le tangenti cuspidali\,».

Infatti ricordiamo che, essendo data una serie continua $\{D\}$ di curve piane $D$, d’un certo ordine $n$ dotate di $d$ nodi e di $k$ cuspidi, le curve di $\{D\}$ infinitamente vicine ad una data $D=D_0$ hanno con questa 2 intersezioni assorbite in ciascun nodo e 3 intersezioni assorbite in ciascuna cuspide\Note{2}{s115R-2}{Osservazione di De \textsc{Jonquières} e \textsc{Beck} (Math. Annalen, Bd.~14, 1878). Cfr.~\textsc{Enriques-Chisini}, Libro II, cap.~II (vol.~I, pag.~331, cfr. vol.~II, pag.~286).}. Vuol dire che la serie caratteristica, \Pg{208}segata su $D_0$ dalle $D$ infinitamente vicine è contenuta nella serie completa segata sulla detta $D_0$ dalle curve dello stesso ordine passanti per i suoi $d$ nodi e le sue $k$ cuspidi e tangenti in questi punti alle tangenti cuspidali. Ora, se il sistema continuo $\{D\}$ ha la sovrabbondanza $\omega$, la dimensione di esso vale, non già
\[ r = \frac{n(n+3)}{2} - d - 2k, \] bensì
\[ r + \omega = \frac{n(n+3)}{2} - d - 2k + \omega, \] e quindi la dimensione della serie $g_m$, d’ordine $m = n\Sic{129} - 2d - 3k$, segata sulla $D_0$, di genere \[ \pi = \frac{n(n-3)}{2} + 1 - d - k, \] dalle $D$ infinitamente vicine è $\ge r + \omega\Sic{130} = m - \pi + \omega$, cioè codesta serie caratteristica è speciale, d’indice di specialità almeno eguale ad $\omega$. A prima vista si sarebbe tentati di dire che $\omega$ è senz’altro eguale al detto indice di specialità, cioè che «\,la serie caratteristica del sistema completo $\{D\}$, costituito delle curve piane d’ordine $n$ con $d$ nodi e $k$ cuspidi, è completa\,». Infatti è facile verificare che viene soddisfatta la seguente \textit{proprietà differenziale}: nel fascio determinato da una $D$ e da una sua curva aggiunta $\varphi_n$ che tocchi nelle $k$ cuspidi le sue tangenti cuspidali, la curva infinitamente vicina alla $D$, possiede $d$ nodi e $k$ cuspidi vicini a quelli della $D$ stessa.

Ma questa proprietà differenziale non porta di conseguenza che ognuna delle anzidette curve con $d$ nodi e $k$ cuspidi, vicine a $D$, faccia parte di una serie continua di curve dotate dello stesso numero di nodi e di cuspidi. Invero, se ci riferiamo alla varietà $V$ rappresentativa degli elementi (curve) del sistema $D$, questa $V$ ci apparirà come intersezione di una varietà $W$, dello spazio $S_R$ a $R = \frac{n(n+3)}{2}$ dimensioni, rappresentativa del sistema di tutte le curve piane d’ordine $n$ dotate di $d + k$ nodi, con $k$ ipersuperficie o falde ipersuperficiali lineari del detto spazio $S_R$; e potrebbe accadere p. es. che queste $k$ falde abbiano in ogni punto comune lo stesso spazio tangente a $R - (k - 1)$ dimensioni, pur intersecandosi secondo una varietà di $R - k$ (e non di $R - k + 1$) dimensioni: in questo caso un punto di $V$ (rappresentante una curva di $\{D\}$) avrebbe, non già $\infty^{r-1}$, bensì $\infty^r$ punti vicini appartenenti a $V$ (cioè immagini di curve di $\{D\}$).

\leavevmode \Pg{209}Sebbene taluni indizii e gli esempi che conosciamo tendano ad escludere questo dubbio, non siamo riusciti a dimostrare ciò che crediamo vero, e dobbiamo limitarci a introdurre una

\textit{Ipotesi di lavoro:} Il sistema continuo completo delle curve piane $D$ dotate di $d$ nodi e $k$ cuspidi ha la serie caratteristica completa; perciò \textit{la sovrabbondanza} $\omega$ di questo sistema $\{D\}$ \textit{eguaglia l’indice di specialità} della serie stessa, segata su una $D$ dalle curve infinitamente vicine.

Questa ipotesi conduce ad alcune conseguenze notevoli, ed ha un certo valore euristico, in rapporto agli sviluppi che seguono.

\Sec{sec.V.13}{13}{I moduli delle superficie regolari di genere $p > 3$.}{I moduli delle superficie regolari di genere p > 3}

Abbiamo veduto come venga espresso in generale il numero dei moduli da cui dipende una classe di superficie algebriche (con qualche plurigenere maggiore di zero, cioè non appartenenti alla famiglia delle rigate), quando queste superficie vengano rappresentate sopra piani multipli con curve di diramazione $D$ d’un certo ordine $n$, dotate di un certo numero di nodi e di cuspidi. La formula conseguita nel \S~11 contiene, oltre i caratteri, generi superficiali $p_a$, $p_g$ e genere lineare assoluto $p^{(1)}$, anche un carattere numerico $\omega$, non negativo, che è la sovrabbondanza del sistema continuo delle $D$, e ---~secondo la nostra \textit{ipotesi di lavoro} (\S~12)~--- l’indice di specialità della serie caratteristica di $\{D\}$. \NP{} Ora il significato ammesso per $\omega$ è suscettibile di un’altra interpretazione e c’induce a scrivere una formula più significativa, in ordine al numero dei moduli delle superficie regolari di genere $p > 3$.

A tal uopo si consideri una superficie $F = F_n$ dello spazio ordinario, di un certo ordine $n$, dotata di singolarità normali, e la rappresentazione di $F$ sopra un piano $n$-plo, che si ottiene per proiezione della $F$ stessa da un punto esterno generico, $O$. In questa rappresentazione la curva di diramazione $D$ nasce per proiezione dalla curva $C_j$ jacobiana della rete delle sezioni piane $C$ con piani per $O$. Ora sulla curva piana $D$ la serie caratteristica completa del sistema continuo $\{D\}$, costituito dalle curve dello stesso ordine collo stesso numero di nodi e di cuspidi, ha precisamente l’indice di specialità $\omega$. Si tratta di ritrovare questa serie, di specialità $\omega$, sulla curva jacobiana $C_j$. A tal uopo si osservi che la $C_j$ è sezione di $F$ con la polare del punto $O$, ossia (designando con $K$ le curve canoniche di $F$) è una curva del sistema lineare $|3C + K|$ segato sopra $F$ dalle superficie $\varphi_{n-1}$ aggiunte ad essa d’ordine $n - 1$, che passano per i $\tau$ punti cuspidali di $F$, il cui gruppo, appartenente alla curva doppia di $F$, verrà designato con $G$. Le altre curve $C_j$, passanti per i $\tau$ punti cuspidali, segano sulla $C_j$, fuori di essi, una serie lineare che, \Pg{210}come subito vedremo, viene proiettata da $O$ nella serie segata sulla curva di diramazione $D$ dalle sue prime polari. Infatti, detta $\overline{C}_j$ la sezione di $F$ con la superficie polare di un punto $\overline{O}$, il piano tangente ad $F$ in un punto $P$ comune a $C_j$ e $\overline{C}_j$ passa per la retta $O\overline{O}$: quindi la tangente alla curva $D$ nel punto $P'$, proiezione di $P$ da $O$, passa per la traccia della retta $O\overline{O}$ sul piano multiplo. \NP{} Segue da ciò che la serie caratteristica di $\{D\}$ sulla $D$ proiezione di $C_j$, nasce per proiezione dalla serie che viene segata su $C_j$ dalle curve del sistema lineare $|L| = |4C + K|$ passanti per $G$ (ovverosia dalle superficie aggiunte $\varphi_n$ passanti per i $\tau$ punti del detto $G$). Dunque il carattere $\omega$, che designa l’indice di specialità della predetta serie caratteristica di $\{D\}$, si può anche interpretare come «\,indice di specialità della serie segata sopra la curva $C_j$, che è una curva di $|3C + K|$ per $G$, dalle curve del sistema lineare $|L| = |4C + K|$ passanti egualmente per $G$\,». \NP{} Questa \textit{interpretazione proiettiva del carattere $\omega$}, rispetto alla superficie $F$, è valida egualmente per superficie regolari e irregolari. E conduce a valutare il numero dei moduli da cui dipende una classe di superficie $F$ entro la più ampia famiglia continua di superficie che la contiene, in un modo che si accorda assai bene coll’intuizione.

Infatti si consideri il sistema continuo di tutte le superficie $F$, aventi lo stesso ordine $n$ e una curva doppia coi medesimi caratteri, su cui si trovi lo stesso numero $\tau$ di punti cuspidali: le superficie di un tale sistema $\{F_n\}$ cui appartenga $F$, determinano su una di esse, e in particolare sulla data $F$, un \textit{sistema lineare caratteristico}, costituito dalle intersezioni di $F$ colle superficie del sistema infinitamente vicine, e questo sistema lineare (che a priori si potrebbe dubitare non completo) viene segato sulla $F$ dalle superficie aggiunte $\varphi_n$ d’ordine $n$, tangenti nei punti del gruppo $G$ ai piani cuspidali di $F$.

Il nostro teorema d’esistenza cui si aggiunga l’ipotesi di lavoro del \S~12, ci assicura che il sistema continuo $F_n$ segherà su una $F$ il \textit{sistema lineare caratteristico completo}; e, reciprocamente, questo presupposto \textit{equivale alla detta ipotesi di lavoro}, e dà il modo di computare il numero dei moduli da cui dipende la classe di $F$ entro $\{F_n\}$. Naturalmente per avere superficie con \textit{moduli generali}, converrà partire da un modello proiettivo $F$ di cui si possa assicurare a priori l’esistenza entro una famiglia continua di superficie coi dati caratteri; per esempio da una $F$ che risponda ad un sistema lineare regolare di grado $n$ e genere $\pi$ convenientemente elevato, per cui sia soddisfatta la diseguaglianza $n > \pi - 1$, ovvero anche ---~salvo il caso di genere piccolo o di qualche eccezione analoga~--- da una superficie canonica, avente per sezioni piane $\infty^3$ curve $K$. Vediamo a che conduca il computo dei moduli, riferendoci alle due scelte di \Pg{211}$F$ sopra indicate e supponendo, per semplicità di discorso, che la superficie sia regolare.

Anzitutto colla prima scelta si ritrova la formula dei moduli del \S~11. Infatti si tratta di valutare, la dimensione $R$ del sistema caratteristico di $\{F_n\}$ e poi il numero $S$ che indica quanti sono i parametri da cui dipendono le $F_n$ del detto sistema continuo birazionalmente identiche ad una data $F$; sarà quindi
\[ M = R - S. \]

Per calcolare $R$ valutiamo anzitutto la dimensione del sistema $|L| = |4C + K|$ senza punti base, che è lecito supporre seghi su una $C_j$ una serie completa e non speciale, e poi sottragghiamo da codesta dimensione $\tau - \omega$, cioè il numero delle condizioni indipendenti che il gruppo dei $\tau$ punti cuspidali di $F$ impone alle curve $L$ che debbano contenerlo. La dimensione di $|L|$ varrà
\[ p + 4\pi + 6n - 4, \] e quindi la dimensione del sistema caratteristico di $\{F_n\}$ sarà
\[ R - 1 = p + 4\pi + 6n - 4 - \tau + \omega, \] dove
\[ \tau = 2n + 8\pi - 12p + 2p^{(1)} - 22, \] sicchè
\[ R = 13p + 4n - 4\pi - 2p^{(1)} + 19 + \omega. \]

D’altra parte si calcola $S$ aggiungendo 15 (numero dei parametri di un’omografia spaziale) al numero dei parametri che definiscono un sistema lineare $\infty^3$ entro il sistema lineare completo $|C|$ di dimensione $r$. Si ottiene così
\[ S = 4r - 12 + 15 = 4r + 3 \] cioè
\[ S = 4p + 4n - 4\pi + 7. \] Pertanto si trova
\[ M = R - S = 9p - 2p^{(1)} + 12 + \omega, \] che è la formula data nel \S~11.

Ma, tenuto conto del significato di $\omega$ (in accordo colla nostra ipotesi di lavoro del \S~12), si può dare una formula più significativa, mostrando che per $p > 3$ si ha in generale
\[ \begin{aligned} &\qquad\qquad \omega \ge p,\\ &M = 10p - 2p^{(1)} + 12 + \omega'\\ &\qquad\qquad\qquad\qquad\qquad (\omega' \ge 0). \end{aligned} \]

\leavevmode \Pg{212}A tal uopo riprendiamo il calcolo precedente, riferendoci ad una superficie $F_n$ d’ordine $n = p^{(1)} - 1$ le cui sezioni piane siano curve canoniche $K$. Qui occorrono le seguenti modificazioni:

1) le curve $L$ di $|L| = |5K|$ segano su una $C_j = K_j$ la serie canonica completa, perciò il calcolo di $R$, indicando ancora con $\omega$ l’indice di specialità della serie segata sulla su\Sic{131} $K_j$ dalle curva di $|5K|$ che passano per il gruppo $G$, ci darà ancora \[ R - 1 = p + 4\pi + 6n - 4 - \tau + \omega \] da cui risulta che i $\tau$ punti cuspidali impongono, non $\tau - \omega$ ma $\tau - (\omega - 1)$ condizioni indipendenti alle $L$ che debbano contenerli:

2) il sistema $|K|$, a differenza del sistema regolare non speciale $|C|$ considerato innanzi, ha la dimensione
\[ \begin{aligned} &\qquad p - 1 = p + n - \pi\\ &(n = p^{(1)} - 1,\qquad \pi = p^{(1)}), \end{aligned} \] anzichè
\[ p + n - \pi + 1; \] quindi il numero delle superficie $F_n$ birazionalmente identiche ad una data risulta
\[ 4p + 4n - 4\pi + 3 \] invece di
\[ 4p + 4n - 4\pi + 7. \]

Pertanto si troverà che il numero dei moduli di $F_n$ viene dato da
\[ M = 9p - 2p^{(1)} + 16 + \theta \] dove $\theta = \omega - 4$ designa l’indice di specialità della serie segata su una $K_j$ dalle curve di $|5K|$ passanti per il gruppo $G$ dei punti cuspidali che appartengono alla superficie $F$ immagine di un sistema lineare scelto entro $|K|$.

Ora si può valutare $\omega$, o almeno un suo limite inferiore, osservando che il gruppo $G$ dei punti cuspidali è un gruppo di punti appartenenti alla curva $K_j$ jacobiana di una rete di curve $K$, ed intersezione parziale con\Sic{132} curva una $L$ del sistema \[ |L| = |5K| \] che è aggiunto a
\[ |K_j| = |4K|. \]

Il gruppo $G_\tau$ sarà dunque un gruppo speciale, ed imporrà alle curve di $|5K|$ che debbono contenerlo, precisamente $\tau - \theta$ condizioni, dove $\theta$ sia la dimensione della serie completa cui appartiene il $G_\tau$ sopra $K_j$ (teorema di Riemann-Roch).

\leavevmode \Pg{213}Ma si ha un limite inferiore di $\theta$, notando che la rete avente come jacobiana la $K_j$ appartiene ad $\infty^{p-4}$ sistemi lineari $\infty^3$ di curve $K$, contenuti entro il sistema canonico. Ciascuno di questi sistemi $\infty^3$ definisce un gruppo $G_\tau$ sopra $K_j$, che è il gruppo dei punti doppi per $\infty^1$ curve del sistema. Pertanto risulta
\[ \theta \ge p - 4 \] e infine
\[ M = 10p - 2p^{(1)} + 12 + \omega' \qquad (\omega' \ge 0). \]

Enunciamo il risultato ottenuto, tenendo presente che in esso gioca l’ipotesi di lavoro del \S~12, di cui occorrerebbe dare la dimostrazione:

\textit{Il numero dei moduli da cui dipende una classe di superficie regolari di genere $p > 3$, con sistema canonico irriducibile semplice $(p^{(1)} > 5)$, è probabilmente}
\[ M \ge 10p - 2p^{(1)} + 12. \]

Nel seguente paragrafo diremo come questa formula si estenda al caso delle superficie irregolari.

\Sec{sec.V.14}{14}{Nota storica e complementi.}{Nota storica e complementi}

Il primo tentativo di determinare il numero $M$ dei moduli da cui dipende una classe di superficie algebriche è dovuto a M.~\textsc{Noether}\Note{1}{s118R-1}{M.~\textsc{Noether}, \textit{\Lang{ngerman}{Anzahl der Moduln einer Classe algebraischer Flächen.}} Sitzungsberichte der Akademie, Berlin, 1888.} (1888) che ritiene valida, sotto larghe condizioni, la formula
\[ M = 10p - 2p^{(1)} + 12 \qquad (p = p_a = p_g), \] quella appunto che, secondo la nostra ipotesi di lavoro del \S~12, darebbe in generale un limite inferiore di $M$ per le superficie regolari con $p > 3$, corrispondendo ad $\omega' = 0$. \textsc{Noether} è giunto a questa specie di divinazione mediante un intuito geniale. Egli è partito dalla formula che dà la postulazione di una curva gobba $C$ (dotata di punti tripli) per le superficie $F_n$ d’ordine $n$, che debbano passare doppiamente per essa. Se il numero delle condizioni così imposte ad $F_n$ è negativo, $-R$, presume che $R$ indichi il numero delle condizioni perchè la detta curva $C$ sia doppia per una $F_n$; quindi si troverà il numero dei moduli relativi alle $F_n$ colla $C$ doppia, valutando il numero $N$ dei parametri da cui dipende la $C$:
\[ M = N - R. \]

\leavevmode \Pg{214}La questione dei moduli delle superficie è stata ripresa da \textsc{Enriques} in due lavori, del 1908 e del 1912\Note{1}{s119L-1}{F.~\textsc{Enriques}, \textit{Sui moduli delle superficie algebriche.} Rend. Lincei, giugno 1908; \textit{Sui moduli di una classe di superficie algebriche e sul teorema d’esistenza per le funzioni algebriche di due variabili.} Att. R. Accademia di Torino, 1912. Cfr.~Annali di Mat., 1923-24.}. La valutazione si fa considerando ---~nello spazio ordinario~--- il sistema continuo delle superficie $F_n$ d’ordine $n$ dotate di una curva doppia con dati caratteri, e ammettendo che il sistema caratteristico, segato su una $F_n$ dalle $F_n$ infinitamente vicine, sia completo: che in tale presupposto si contenga implicitamente un’ipotesi che non viene sufficientemente dimostrata accertando la corrispondente proprietà differenziale, non si accorse allora l’autore; la lacuna è stata segnalata soltanto da \textsc{Zariski} (1935)\Note{2}{s119L-2}{O.~\textsc{Zariski}, \textit{Algebraic Surfaces.} Berlino, 1935 (cfr.~V, 8).} dopo che una lacuna analoga era stata trovata dal \textsc{Severi} (1921) nella dimostrazione del teorema fondamentale che esprime la proprietà caratteristica delle superficie irregolari (cfr.~Cap.~IX, \S~6).

Comunque, \textsc{Enriques}, basandosi sull’ipotesi implicita sopra accennata, trovava anzitutto la formula del \S~11:
\[ M = 10p_a - p_g - 2p^{(1)} + 12 + \omega \qquad (\omega \ge 0) \] valida per tutte le superficie regolari e irregolari che non appartengono alla famiglia delle rigate (cioè con qualche plurigenere $P_i > 0$); e in secondo luogo la formula più espressiva che dovrebbe valere, in generale, per le superficie regolari (con sistema canonico irriducibile semplice) il cui genere $p > 3$ $(p^{(1)} \ge 6)$:
\[ M = 10p - 2p^{(1)} + 12 + \omega'; \qquad (\omega' \ge 0) \] questa formula, come abbiam detto, per $\omega\Sic{133} = 0$ si riduce a quella di Noether. Nella seconda Nota (del 1912) \textsc{Enriques} traeva dalla formula dei moduli una qualche veduta del teorema d’esistenza dei piani multipli, rilevando che le condizioni perchè una curva piana dotata di un certo numero di nodi e di cuspidi sia curva di diramazione d’un piano multiplo sono di natura puramente aritmetica, di guisachè si può dire che «\,se una curva $D$ sia curva di diramazione d’un piano $n$-plo, lo stesso dovrà accadere per tutte le curve del più ampio sistema continuo che sono dotate dello stesso numero di nodi e di cuspidi\,». L’autore avvertiva, in questa occasione, che siffatte condizioni aritmetiche potranno determinarsi collo studio del gruppo di monodromia, come ha realizzato di poi nella memoria degli Annali di Matematica del 1923 e qui si è esposto nel \S~9.

Ora è chiaro che, partendo~--- come si è fatto innanzi nel \S~11 \Pg{215}--- dal teorema d’esistenza dei piani multipli, si riesce a dare la prima formula dei moduli che (esclusa la famiglia delle rigate) è assolutamente generale, e resta così immune dalla critica di Zariski. La quale tocca invece la seconda formula più espressiva (per $p > 3$), che in questa esposizione si è fatta dipendere dall’ipotesi di lavoro del \S~12.

La questione dei moduli delle superficie algebriche è stata ripresa da B.~\textsc{Segre}\Note{1}{s119R-1}{B.~\textsc{Segre}, \textit{Sui moduli delle superficie algebriche irregolari.} Rendic. Acc. Lincei, vol.~XIX (1934).} nel 1934, in ispecie coll’intento di trovare una formula più espressiva per le superficie irregolari. In questa ricerca però rimane il presupposto (dell’integrità del sistema caratteristico di un sistema continuo di superficie $F_n$) che noi abbiamo ricondotto all’ipotesi di lavoro del \S~12; giacchè il \textsc{Segre} non si era accorto della difficoltà messa in luce più tardi dalla critica di Zariski.

Qui notiamo che, sulla base del detto presupposto, il ragionamento svolto innanzi per il caso generale delle superficie regolari con $p > 3$ si estende subito al caso delle superficie irregolari (tenendo presente la proprietà caratteristica di queste cui si è accennato). In tal guisa si perverrebbe alla formula
\[ M = 12p_a - 2p_g - 2p^{(1)} + 12 + \omega \qquad (\omega \ge 0) \]

Ma il \textsc{Segre} tiene un’altra via che lo conduce ad un’altra formula più significativa, tantochè già nel caso delle superficie regolari è condotto a scrivere $\omega \ge p - 1$, e quindi
\[ M \ge 10p - 2p^{(1)} + 11, \] formula che (salvo le restrizioni sopra accennate) dovrebbe valere per tutte le superficie con qualche plurigenere non nullo, senza che faccia bisogno di ammettere $p > 3$, curve canoniche irriducibili, ecc.

Del resto questo risultato rientra nella formula più generale che dà i moduli delle superficie irregolari. Infatti B.~\textsc{Segre} trova $\omega \ge 2p_g - p_a - 1$, e quindi
\[ M = 9p_a + p_g - 2p^{(1)} + 11 + \theta \]

Per chiudere riportiamo una formula comunicataci dal Prof. G.~\textsc{Castelnuovo} il quale per il carattere $\omega$ ha trovato la seguente disuguaglianza:
\[ \omega \ge 2p_a + p_g + p^{(1)} - I - 3. \]

\Opens{217}\Chapter{10}{VI}{SUPERFICIE REGOLARI: MINIMO DEI GENERI E CONDIZIONI DI RAZIONALITÀ}{Superficie regolari: minimo dei generi e condizioni di razionalità}

In questo capitolo vogliamo considerare per semplicità superficie regolari di genere
\[ p_g = p_a = p, \] sebbene molti risultati che a queste si riferiscono si estenderanno senza difficoltà alle superficie irregolari; come avremo spesso occasione di avvertire.

\Sec{sec.VI.1}{1}{Limite inferiore del genere lineare.}{Limite inferiore del genere lineare}

Consideriamo una superficie $F$ di genere $p > 0$, che possiamo supporre priva di curve eccezionali (Cap.~IV, \S~9). La $F$ possiede per ipotesi delle curve canoniche che supporremo dapprima essere di ordine maggiore di zero. Vogliamo dimostrare che il genere lineare di $F$ (che è qui il genere lineare assoluto) vale
\[ p^{(1)} > 0. \]

Occorre riconoscere che l’ipotesi $p^{(1)} \le 0$ conduce ad un assurdo. Sia dunque $p^{(1)} \le 0$, e quindi il grado del sistema canonico $|K|$
\[ p^{(2)} = p^{(1)} - 1 < 0. \]

Avremo così (almeno) una curva canonica $K$ di grado negativo, la quale potrà essere costituita da più parti semplici o multiple:
\[ K = s_1K_1 + s_2K_2 + \mathinner{\Dots} + s_rK_r, \] dove le $K_i$ non possono essere curve di genere virtuale $\varrho_i = 0$ e di grado $\nu_i = -1$, che sarebbero curve eccezionali di prima specie sopra $F$. Intersechiamo una delle componenti di $K$, sia per esempio $K_1$, con la $K$. Il numero delle intersezioni sarà \[ 2\varrho_1 - 2 - \nu_1. \]

\leavevmode \Pg{218}Questo numero non può essere negativo. Infatti se
\[ 2\varrho_1 - 2 - \nu_1 < 0, \] essendo $\varrho_1 \geq 0$, segue
\[ \nu_1 \geq -1 \] e quindi (essendo esclusi i valori $\nu_1 = -1$, $\varrho_1 = 0$),
\[ \nu_1 \geq 0. \]

Ma questo è assurdo perchè una componente $K_1$ di grado $\nu_1 \geq 0$ non può avere un numero negativo di intersezioni con la $K = s_1K_1 + s_2K_2 + \ldots$. Ora, avendo provato che le componenti $K_i$ di $K$ debbono avere con $K$ un numero non negativo d’intersezioni, si deduce facilmente che la $K$ stessa deve avere un grado $p^{(2)} \geq 0$. \NP{} Infatti, designando con $n_{ij}$ il numero delle intersezioni di due componenti $K_i$ e $K_j$ della $K$, il grado della $K$ sarà espresso da
\[ p^{(2)} = \Sigma s_i^2\nu_i + 2\Sigma s_i s_j n_{ij}. \]

L’espressione del $p^{(2)}$ ci appare ora come una forma quadratica nelle $s_i$ e, tenendo presente il teorema di Eulero sulle funzioni omogenee, si riconosce che essa deve essere essenzialmente non negativa perchè le sue derivate parziali rappresentanti il doppio del numero delle intersezioni $(K \cdot K_j)$\Sic{134} sono
\[ \frac{\partial p^{(2)}}{\partial s_i} = 2(s_i\nu_i + \Sigma s_j n_{ij}) \geq 0. \]

La diseguaglianza $p^{(1)} > 0$ sussiste ancora nel caso che la superficie $F$ possegga una sola curva canonica d’ordine zero $(p = 1)$. Infatti si assuma sopra la $F$, priva di curve eccezionali, un sistema lineare irriducibile $|C|$ senza punti base di genere $\pi$ e grado $n$; avremo in questo caso
\[ n = 2\pi - 2, \] essendo il numero delle intersezioni $(C \cdot K) = 2\pi - 2 - n = 0$. E, designando con $|C'|$ il sistema aggiunto di $|C|$, di genere $\pi'$ e di grado $n'$, sarà
\[ |C'| = |C|. \]

Ora, valutando il genere $\pi' = \pi$ di $|C'|$, si trova
\[ \pi' = \pi = \pi + p^{(1)} + 2\pi - 2 - n - 1 \] e quindi
\[ p^{(1)} = 1. \]

Il teorema dimostrato $(p^{(1)} \geq 1)$ sussite\Sic{135} anche per le superficie di genere $p = 0$ che abbiano un plurigenere $P_i > 0$. Infatti, si \Pg{219}può ripetere il ragionamento, ove si ponga al posto della curva canonica $K$ la curva $i$-canonica $iK$, la quale se fosse $p^{(1)} \leq 0$ dovrebbe avere con ciascuna delle sue componenti (di genere $\varrho$ e grado $\nu$) un numero non negativo d’intersezioni, espresso da
\[ i(2\varrho - 2 - \nu). \]

Anche nel caso $(P_i = 1)$ in cui la curva $i$-canonica sia d’ordine zero, e quindi un sistema $|C|$ coincida col suo $i$-esimo aggiunto, si conclude come nel caso $p = 1$, che
\[ p^{(1)} = 1. \]

Infine avvertiamo che la dimostrazione del nostro teorema è affatto indipendente dall’ipotesi che la $F$ sia regolare. Enunciamo dunque, senza restrizioni, che:

\textit{Una superficie di genere $p_g > 0$, o anche di genere $p_g = 0$ che abbia un plurigenere $P_i > 0$, ha il genere lineare assoluto}
\[ p^{(1)} \geq 1. \]

Vogliamo offrire una seconda dimostrazione del teorema sopra enunciato, la quale dipende da un lemma che riceverà nel seguito importanti applicazioni. Abbiasi una superficie $F$, che vogliamo supporre priva di curve eccezionali, di genere lineare $p^{(1)} \leq 0$, e si assuma sopra di essa un sistema lineare irriducibile regolare $|C|$, di genere $\pi$ e di grado $n \leq 2\pi - 2$. Le $C$ incontrano una curva canonica virtuale $K$ in
\[ 2\pi - 2 - n \geq 0 \] punti. Invece le curve $C'$ del sistema aggiunto $(|C'| = |C + K|)$ incontrano le $K$ in
\[ 2\pi - 2 - n + p^{(1)} - 1 < 2\pi - 2 - n \] punti. Così, passando da un sistema lineare al suo aggiunto, il numero delle intersezioni delle curve del sistema con la curva canonica va diminuendo. Ma ciò porta che il processo dell’aggiunzione stessa debba avere un termine, ovvero che si arrivi a sistemi lineari di genere $\pi$ e grado $N > 2\pi - 2$; ma l’esistenza di un siffatto sistema $|L|$ porta ancora di necessità che la serie degli aggiunti $|L'|$, $|L''|$, ecc. debba avere un termine, perchè il numero delle intersezioni $(L \cdot L) > (L' \cdot L) > (L'' \cdot L)\ldots$.

Dunque l’ipotesi $p^{(1)} \leq 0$ porta che, a partire da un sistema lineare $|C|$, si ottenga soltanto una serie limitata di successivi aggiunti, e perciò che un sistema $|C|$ non possa essere contenuto in nessuno dei suoi sistemi aggiunti $|C^{(i)}|$, ossia che tutti i plurigeneri della superficie siano $P_i = 0$.

\leavevmode \Pg{220}Qui occorrono due osservazioni. La prima è che l’ipotesi di una superficie $F$ priva di curve eccezionali si introduce soltanto a scopo di riduzione all’assurdo; se si rigetta tale ipotesi si deve ammettere senz’altro che la superficie $F$ possegga un sistema con $n > 2\pi - 2$, a partire dal quale il processo di aggiunzione si estingue.

La seconda osservazione si riferisce alla eventuale riducibilità del sistema $|C'|$ aggiunto al sistema irriducibile $|C|$ da cui siamo partiti. Se la superficie $F$ è regolare e $|C|$ privo di curve fondamentali, è chiaro che $|C'|$ non può essere riducibile, e così in particolare non può ridursi al sistema $|C|$ cui si aggiunga una curva canonica fissa. Ma, indipendentemente dalla irriducibilità dei sistemi aggiunti successivi a $|C|$, basta in realtà pervenire ad un sistema $|L|$ comunque riducibile, di genere $\pi$ e di grado $N > 2\pi - 2$; ogni multiplo di questo sistema darà sempre un sistema lineare che soddisfa a fortiori alla medesima diseguaglianza. Riuscirà quindi agevole costruire un sistema irriducibile che soddisfi del pari ad una diseguaglianza analoga, sommando $|sL|$ ad un conveniente sistema lineare irriducibile, su di che non giova qui trattenersi ulteriormente.

Frattanto concludiamo affermando il risultato sopra enunciato.

\Sec{sec.VI.2}{2}{Il bigenere e i plurigeneri.}{Il bigenere e i plurigeneri}

Riferiamoci ad una superficie $F$ tale che per ogni sistema lineare di genere $\pi$, sia il grado $n \leq 2\pi - 2$, la quale, come abbiamo visto (Cap.~IV, \S~9) può trasformarsi in guisa da eliminare le sue curve eccezionali. A partire da un sistema lineare irriducibile $|C|$, che può essere il sistema delle sezioni iperpiane di una $F$ priva di singolarità, cerchiamo di costruire il sistema bicanonico di $F$. Occorre perciò staccare una $C$ dal sistema secondo aggiunto $|C''|$. Ora se si suppone che sia la differenza
\[ d = 2\pi - 2 - n \geq 0, \] le $C''$ segheranno sopra $C$ una serie d’ordine $2\pi - 2 + d$ che è certo non speciale e perciò lo staccamento di $C$ da $|C''|$ imporrà al più $\pi - 1 + d$ condizioni. Quindi, calcolando con il teorema di Riemann-Roch la dimensione di $|C''|$, si trova che quella del sistema bicanonico $|C'' - C|$ sarà espressa, da \[ P - 1 \geq p_a + p^{(1)} - 1; \] avremo dunque
\[ P \geq p_a + p^{(1)}. \]

Questo risultato è indipendente dall’esistenza effettiva delle curve canoniche (d’ordine $d \geq 0$), cioè sussiste per $p_g \geq 0$. In particolare \textit{per le superficie regolari $(p = p_a = p_g)$, prive di curve \Pg{221}eccezionali, con curve canoniche virtuali d’ordine $d$ $(\geq 0)$ il bigenere vale sempre}
\[ P \geq p + p^{(1)}. \tag*{1)} \]

Se vi sono curve canoniche irriducibili di genere $p^{(1)} > 1$, su cui allora il sistema bicanonico sega la serie canonica completa, si ha esattamente:
\[ P = p + p^{(1)}. \tag*{2)} \]

In luogo dell’eguaglianza 2) si ha \textit{in generale} la diseguaglianza
\[ P \geq p + 1 \qquad \text{per} \qquad p^{(1)} = 1, \tag*{3)} \] giacchè il \textit{sistema canonico} di grado $p^{(1)} - 1 = 0$ si spezza allora nelle \textit{curve ellittiche $k$ d’un fascio} (lineare sulla $F$ regolare): se una curva canonica è composta di $p - 1$ curve $k$ d’un tal fascio, le curve bicanoniche sono formate da $2p - 2$ curve $k$ e danno quindi un sistema lineare di dimensione
\[ P - 1 = 2p - 2; \] se alle $p - 1$ curve $k$ si aggiunge qualche curva fissa, il doppio di questa può costituire una curva $k$ suscettibile di variare nel fascio di esse; e perciò può riuscire
\[ P - 1 > 2p - 2. \]

I risultati precedenti subiscono qualche modificazione nel caso $p = 1$, quando c’è \textit{una curva canonica effettiva d’ordine $d = 0$}: si ha allora in luogo della 1):
\[ P = 1 \] e
\[ p^{(1)} = 1 \qquad (P < p + p^{(1)}). \]

Infatti se è $d = 0$, il sistema $|C|$ considerato sopra la superficie $F$ è di grado
\[ n = 2\pi - 2, \] ed essendo $p = 1$ si ha
\[ |C| = |C'| = |C''|; \] quindi il sistema bicanonico coincide col \textit{sistema d’ordine zero} che costituisce il sistema canonico e che ha la dimensione
\[ p - 1 = P - 1 = 0; \] il genere di tale sistema $|K|$ vale
\[ p^{(1)} = 1, \] \Pg{222}perchè sommando una $K$ d’ordine zero ad una $C$ si ha una curva composta di genere
\[ \pi = \pi + p^{(1)} + 0 - 1. \]

Così \textit{le superficie regolari di genere $p = 1$ che posseggono una curva canonica d’ordine zero si distinguono da quelle con curve\Sic{136} canonica d’ordine maggiore di zero per avere: le prime} \[ P = 1, \] \textit{e le seconde}
\[ P \geq p + p^{(1)} \geq 2. \]

Per \textit{una superficie regolare senza curve eccezionali $(n \leq 2\pi - 2)$ di genere $p = 0$, con curva canonica virtuale d’ordine $d = 0$ $(d = 2\pi - 2 - n)$ sussiste ancora, come per $d > 0$,} la \textit{diseguaglianza} 1) \textit{cioè} \[ P \geq p^{(1)}, \] \textit{avendosi}
\[ P = 1,\qquad p^{(1)} = 1. \]

Infatti, essendo $|C'|$ diverso da $|C|$, anche $|C''|$ sarà distinto da $|C'|$ e segherà sopra una $C$ una serie $g_{2\pi-2}$ non speciale; di conseguenza lo staccamento di $C$ da $|C''|$ importerà $\pi - 1$ condizioni lineari al più: si deduce che esso importa proprio $\pi - 1$ condizioni, risultando
\[ |C''| = |C|,\qquad P = 1,\qquad p^{(1)} = 1. \]

\textit{Osservazione.} -- È importante osservare che i risultati precedenti, in ispecie la \textit{diseguaglianza} fondamentale
\[ P \geq p + p^{(1)}, \tag*{1)} \] cadono assolutamente in \textit{difetto} per le superficie contenenti sistemi lineari $|C|$ di genere $\pi$ e grado $n > 2\pi - 2$; ossia aventi curve canoniche virtuali d’ordine negativo
\[ -d = n - (2\pi - 2)\Sic{137}. \]

Infatti il sistema $|C''|$ segherà ora sopra una $C$ una serie d’ordine $2\pi - 2 - d$ che potrà essere speciale.

Valga ad esempio il caso del piano, in cui si assume il sistema lineare $|C_7|$ formato dalle curve generali del 7\textsuperscript{o} ordine. Le curve aggiunte sono le quartiche $C_4$, e le seconde aggiunte le rette $C_1$, secanti sopra una $C_7$ una serie $g_7^2$, serie speciale d’indice di specialità
\[ i = 10. \]

Qui si può calcolare il genere (lineare $p^{(1)}$) del sistema canonico virtuale
\[ |K| = |C_1 - C_4|. \] \Pg{223}Siccome le $K$ segano le $C_1$ in $-d = -3$ e le $C_4$ (di genere 3) in $-12$ punti, si avrà
\[ 0 = p^{(1)} + 3 - 12 - 1 \] e quindi ritroviamo che il \textit{genere lineare (relativo) del piano vale:}
\[ p^{(1)} = 10. \]

Frattanto, non essendo possibile staccare $|C|$ da $|C_1|$ manca affatto il sistema bicanonico e perciò
\[ P = 0. \]

Le formule che esprimono il bigenere per mezzo del genere superficiale e lineare, si estendono ai plurigeneri. Quando la superficie $F$ priva di curve eccezionali possegga \textit{curve canoniche virtuali d’ordine $d > 0$} $(d = 2\pi - 2 - n)$ \textit{si ha}
\[ P_i \geq p_a + \frac{i(i - 1)}{2}(p^{(1)} - 1) + 1 \] e per una superficie regolare $(p_a = p_g = p)$ di \textit{genere lineare $p^{(1)} > 1$, con curve $(i - 1)$ canoniche irriducibili:}
\[ P_i = p + \frac{i(i - 1)}{2}(p^{(1)} - 1) + 1. \]

\textit{L’eguaglianza diventa diseguaglianza nel caso $p^{(1)} = 1$}, dove le \textit{curve pluricanoniche} di grado $i^2(p^{(1)} - 1) = 0$, si compongono tutte colle curve ellittiche di un medesimo fascio:
\[ P_i \geq p + 1. \]

Fanno eccezione alla diseguaglianza fondamentale
\[ P_i \geq p + \frac{i(i - 1)}{2}(p^{(1)} - 1) + 1 \] le superficie di bigenere $P = P_2 = 1$ che posseggono una curva canonica virtuale d’ordine $d = 0$ e una curva bicanonica effettiva, pure d’ordine zero. In questo caso la serie segata dal terzo aggiunto $|C'''| = |C''|$\Sic{138} sopra una $C$ è la serie canonica (di dimensione $\pi - 1$), quindi il suo staccamento da $|C'''|$, importando $\pi$ condizioni, non è possibile, sicchè
\[ P_3 = 0. \]

Dunque \textit{le superficie regolari di genere zero e bigenere uno con curva bicanonica d’ordine zero si distinguono da quelle con curva bicanonica d’ordine maggiore di zero per avere:}

\textit{le prime il trigenere}
\[ P_3 = 0, \] \Pg{224}\textit{mentre le seconde hanno}
\[ P_3 \geq 1. \]

Per le prime superficie si ha poi
\[ P_{2i} = 1,\qquad P_{2i+1} = 0, \] mentre per le seconde tutti i plurigeneri sono essenzialmente positivi. Anzi essi vengono a superare l’unità anche nel caso $p^{(1)} = 1$. Infatti, combinando una curva bicanonica contata tre volte con una curva tricanonica contata due volte si ottiene un \textit{fascio di curve sesticanoniche}, sicchè
\[ P_6 \geq 2. \]

\Sec{sec.VI.3}{3}{Esempi: piani doppi di genere lineare $p^{(1)} = 1$.}{Esempi: piani doppi di genere lineare p⁽¹⁾ = 1}

Una esemplificazione interessante delle formule del precedente paragrafo viene offerta dai piani doppi di genere lineare $p^{(1)} = 1$\Note{1}{s124L-1}{Cfr.~\textsc{F.~Enriques}, \textit{Sui piani doppi di genere lineare $p^{(1)} = 1$.} Rendic. R. Acc. Lincei, Aprile e Maggio 1898.}. Ivi si dimostra che ad esclusione del piano doppio con sestica di diramazione affatto generale
\[ z^2 = D_6(xy) \] che ha curva canonica d’ordine zero (genere e plurigeneri $p = P_i = 1$) gli altri piani doppi, per cui $p^{(1)} = 1$ e qualcuno dei plurigeneri $P_i > 1$, contengono un fascio (razionale o meno) di curve ellittiche $L$, trasformato in sè dall’involuzione $I$ le cui coppie rispondono ai punti del piano. E quindi si è condotti a due famiglie di superficie rappresentabili su tali piani doppi:

I) superficie con un fascio lineare di curve ellittiche $L$ (irriducibili) trasformate in sè dall’involuzione $I$ che subordina su di esse una involuzione lineare $g_2^1$, le quali vengono rappresentate su piani doppi con curva di diramazione $D_{2n}$ d’ordine $2n$ $(n > 3)$ dotata d’un punto $(2n - 4)$-plo o $(2n - 3)$-plo $O$, ed eventualmente di altre singolarità abbassanti il genere: punti quadrupli e punti $[3, 3]$; le rette per $O$ sono le immagini sul piano doppio delle curve $L$;

II) superficie con un fascio di curve ellittiche irriducibili $L$, che possono essere curve d’un fascio razionale, trasformate in sè dall’involuzione $I$ subordinante su di esse un’involuzione ellittica $\gamma_2^1$, ovvero curve d’un fascio (razionale o meno) associate a due a due da $I$ in un’involuzione razionale del fascio; queste superficie si rappresentano su piani doppi per modo che alle $L$ rispondano le \Pg{225}curve ellittiche d’un fascio di Halphen\Note{1}{s124R-1}{Cfr. p. es., \textsc{Enriques-Conforto}, \textit{Le superficie razionali.} (Zanichelli - Bologna).} (curve $C_{3s}$ con 9 punti $s$-pli) e pertanto le curve di diramazione di essi (supposte prive di curve eccezionali) sono composte colle curve del detto fascio ed eventualmente anche colla cubica passante per i suoi nove punti base.

Fra i piani doppi della categoria I sono notevoli quelli con curva di diramazione $D_{2n}$ dotata di coppie di punti tripli infinitamente vicini (punti $[3, 3]$) allineati col punto $(2n - 4)$-plo $O$.

Per $n = 4$ abbiamo il piano doppio con $D_8$ di diramazione dotata di un punto 4-plo $O$ e di due punti tripli infinitamente vicini $A$ e $A_1$, allineati con $O$; la $\mathrm{D}_8$ si compone di una $D_7$ con $O^3A^2A_1^2$ e della retta $r = OA$. Il genere di questo piano doppio vale \[ p_g = p_a = p = 1, \] avendosi \textit{una curva canonica} rappresentata dalla retta $r = OA$ (soggetta a passare semplicemente per $O$ e $A$). C’è qualche difficoltà a determinare il genere lineare $p^{(1)}$, giacchè alla retta doppia $r = OA$, sembra rispondere soltanto una coppia di curve razionali coincidenti sconnesse. Si scioglie la difficoltà riconoscendo che la superficie $F$ rappresentata per proiezione sul piano doppio possiede una curva canonica impura, costituita da due curve eccezionali infinitamente vicine i cui punti rispondono ai punti generici di $r$, e da una curva infinitesima rappresentata dall’intorno del punto $A_1$; la quale, per una trasformazione di $F$ in una superficie priva di singolarità, si muta in una curva d’ordine maggiore di zero e di genere $p^{(1)} = 1$. D’accordo con questo riconoscimento la $F$ avrà il bigenere
\[ P = p + p^{(1)} = 2, \] essendovi un fascio di curve bicanoniche ellittiche rappresentate sul piano doppio dalle rette per $O$: aggiungendo le curve eccezionali si avranno come immagini delle curve bicanoniche impure le coppie di rette formate da $r$ e da una retta variabile per $O$. Ciò che si è detto si rende chiaro considerando il sistema lineare $\infty^3$ delle coniche per $AA_1$, che porta a trasformare la $F$ in un cono quadrico doppio senza curve eccezionali: le immagini di codeste coniche doppie, con 10 punti di diramazione, sono curve iperellittiche di genere 4, formanti un sistema lineare di grado 4 $(< 2 \cdot 4 - 2)$; le quali vengono segate in 2 punti (coniugati) dalla curva canonica che risponde all’intorno di $A_1$, e in 4 punti, costituiti da due coppie di punti coniugati nella $g_2^1$, dalle curve bicanoniche; perciò queste ultime sono \Pg{226}rappresentate sul cono dalle sezioni piane d’un fascio, e sul piano dalle rette per $O$. Precisiamo che il detto cono quadrico doppio possiederà una curva di diramazione $D_{10}$ del 10\textsuperscript{o} ordine, di cui la $D_7$ si può ritenere come proiezione da un punto triplo $P$ a cui è infinitamente vicino un’altro\Sic{139} punto triplo $P_1$ che si proietta in $O$. La retta $PP_1$ giace sul piano tangente al cono lungo la generatrice $k$ per $P$ e i piani per essa segano sul cono le immagini delle curve bicanoniche. \NP{} Accanto al piano doppio menzionato innanzi, che ha una curva di diramazione $D_8 = rD_7$ con $O^4A^3A_1^3$, si può considerare il piano doppio con $D_8$ di diramazione passante per $O^4$ e per due coppie di punti tripli infinitamente vicini allineati con $O$: $A^3A_1^3$ e $B^3B_1^3$. Questa $D_8$ è spezzata nelle due rette $r = OA$ ed $s = OB$ e in una $D_6(O^2A^2A_1^2B^2B_1^2)$. Il genere di tale piano doppio è
\[ p = 0, \] e il bigenere
\[ P = 1, \] essendovi una curva bicanonica impura rappresentata dalla coppia delle rette $r$ e $s$. Questa curva si riduce ad una coppia di curve eccezionali contate due volte. Valutando il trigenere del piano doppio si troverebbe $P_3 = 0$. Ciò risulta indirettamente dalle osservazioni che seguono.

Se si trasforma il piano doppio in una superficie $F$ senza curve eccezionali, appare che la curva bicanonica di $F$ è d’ordine zero: si può costruire $F$ mercè il sistema lineare $\infty^4$ delle cubiche per $OAA_1BB_1$, che sono immagini di curve di genere 4 e grado 6; si è condotti in tal guisa ad una superficie cubica doppia (normale in $S_4$) con curva di diramazione del 10\textsuperscript{o} ordine.

Vedremo nel seguito che la $F$ si può trasformare anche nella superficie $F_6$ del 6\textsuperscript{o} ordine che passa doppiamente per gli spigoli d’un tetraedro.

Consideriamo ora i piani doppi (ancora della categoria I) con curva di diramazione $D_{10}$ del 10\textsuperscript{o} ordine, dotata d’un punto 6-plo $O$ e di due coppie di punti tripli infinitamente vicini $AA_1$ e $BB_1$ allineati con $O$: la $D_{10}$ è composta delle due rette $r = OA$ e $s = OB$ e di una $D_8(O^4A^2A_1^2B^2B_1^2)$. Qui si ha una curva canonica impura rappresentata dalle due rette eccezionali $r$ ed $s$, e da una curva residua (che diventa d’ordine $> 0$ sopra una superficie trasformata senza singolarità) formata di due componenti ellittiche che rispondono agli intorni dei punti $A_1$ e $B_1$, sicchè
\[ p_g = p_a = p = 1,\qquad p^{(1)} = 1. \]

\leavevmode \Pg{227}Il bigenere $P$ deve superare l’unità e difatti si ha una rete di curve bicanoniche che hanno per immagini sul piano doppio le coppie di rette per $O$; si conclude dunque che
\[ P = 3 \qquad (> p + p^{(1)}). \]

Accanto al piano doppio menzionato si consideri quello con curva di diramazione $D_{10}$ dotata di un punto 6-plo $O$ e di 3 coppie di punti 3-pli infinitamente vicini $AA_1$, $BB_1$, $EE_1$, allineati con $O$. La superficie $F$ così definita non possiede curva canonica, non essendovi alcuna conica passante doppiamente per $O$ e semplicemente per $A$, $B$, $E$; quindi \[ p_a = p_g = p = 0. \]

Invece si hanno curve bicanoniche ellittiche rappresentate dalle rette per $O$, cui si aggiungono le immagini eccezionali delle rette di diramazione
\[ r = OA,\qquad s = OB,\qquad t = OE; \] perciò
\[ p^{(1)} = 1 \] e
\[ P = 2 \qquad (> p^{(1)}). \]

Fra codeste curve bicanoniche vi sono tre curve doppie (in corrispondenza alle tre rette $r$, $s$, $t$ o meglio agli intorni di $A_1$, $B_1$ ed $E_1$), le quali prese insieme semplicemente costituiscono una curva tricanonica della superficie $F$:
\[ P_3 = 1 \qquad (= p^{(1)}). \]

Il doppio della detta curva tricanonica appartiene al triplo del sistema bicanonico; si ottiene così il sistema lineare delle curve sesticanoniche di $F$, le quali hanno per immagini le terne di rette per $O$. Si ha dunque:
\[ P_6 = 4. \]

Nella categoria II troviamo pure esempi interessanti per la nostra teoria. Si assuma un piano doppio con curva di diramazione $D_{6n}$ $(n > 1)$ costituita da una curva ellittica irriducibile con 9 punti $2n$-pli, appartenente ---~com’è noto~--- ad un fascio di Halphen\Note{1}{s125R-1}{Ogni curva (doppia) del fascio di Halphen rappresenta due curve $L$ distinte non appartenenti all’involuzione $I$ giacchè ciò accade per la $D_{6n}$; del resto ciò è d’accordo col criterio di \textsc{Comessatti}, poichè la $D_{6n}$ può ridursi per continuità ad una $\varphi_3^n$ doppia. Cfr. p. es. \textsc{Enriques-Chisini}, Libro V, cap.~IV, \S~38 (vol.~III, pag.~445).}. La superficie $F$ così definita possiede una curva canonica avente per \Pg{228}immagine una curva d’ordine $3n-3$ soggetta a passare $n-1$ volte per i 9 punti base del fascio, la quale si riduce alla cubica $\varphi_3$ pei 9 punti contata $n-1$ volte; diciamo alla $\varphi_3^{n-1}$. Si ha pertanto
\[ p_a=p_g=p=1,\qquad p^{(1)}=1. \]

Ora la curva di diramazione $D_{6n}$, presa insieme con la $\varphi_3^{n-2}$ aggiunta alla $\varphi_3^{n-1}$ (da contare due volte) formerà una curva bicanonica di $F$ (cfr.~Cap.~V, \S~7), mentre un’altra curva bicanonica è data dalla $\varphi_3^{2n-2}$ da contare due volte. Si deduce che le curve del fascio di Halphen definito dalla $D_{6n}$, prese insieme colla $\varphi_3^{n-2}$ fissa, rappresentano un fascio di curve bicanoniche, costituite dunque da curve ellittiche irriducibili $L$\Note{1}{s126L-1}{Ogni curva $L$ di questo fascio è immagine di \textit{due} curve ellittiche distinte in accordo col criterio di \textsc{Comessatti}, perchè il gruppo dei punti critici apparenti segato su $L$ dalla $D_{6n}$ viene segato egualmente dalla $D_3^{2n}$, doppio della $D_3^n$. Cfr.~\textsc{Enriques-Chisini}, l. c.} (\textit{non} appartenenti all’involuzione $I$) e da una parte fissa, che è una curva ellittica multipla secondo $n-2$, la cui componente appartiene all’involuzione $I$ ed equivale ad una parte $(n\Sic{140}-1)$-ma di $L$. Così avremo
\[ P=2\qquad (=p+p^{(1)}). \]

Si trova poi facilmente che le curve tricanoniche sono date dalle coppie di curve $L$, sicchè
\[ P_3=3. \]

Accanto al precedente troviamo ancora nella categoria II il piano doppio con curva di diramazione $D_{6n}=D_{6n-3}+D_3$, composta d’una curva irriducibile $D_{6n-3}$ di Halphen, con 9 punti $(2n-1)$-pli e dalla cubica $D_3$ che passa per questi 9 punti.

La superficie $F$ così definita possiede \textit{una} curva canonica rappresentata dalla $D_3$ contata $n-1$ volte, diciamo $D_3^{n-1}$, sicchè
\[ p_a=p_g=p=1,\qquad p^{(1)}=1. \]

Le curve bicanoniche trasformate in sè dall’involuzione $I$ sono date: dalla $D_3^{n-1}$ doppia, contata due volte, e dalla curva di diramazione $D_{6n-3}+D_3$ presa insieme all’aggiunta dell’immagine della curva canonica, che è la $D_3^{n-2}$ doppia. Quindi si ha un fascio di curve bicanoniche ellittiche rappresentate dalle curve d’ordine $6n-3$ del fascio di Halphen semplici\Note{2}{s126L-2}{Ved. nota precedente.}, prese insieme colla curva multipla rappresentata dalla $D_3^{n-2}$ doppia:
\[ P=2. \]

\leavevmode \Pg{229}Non ci soffermeremo sui piani doppi della categoria II aventi una curva di diramazione comunque composta colle curve d’un fascio di Halphen: i quali portano in generale a superficie irregolari con
\[ p_a=1,\qquad p_g>1,\qquad p^{(1)}=1. \]

Ma vogliamo indicare un piano doppio con $p^{(1)}=1,\ p=0,\ P=1$, dotato di curva bicanonica d’ordine maggiore di zero, che possiede un fascio di curve ellittiche (non autoconiugate in $I$) rappresentate dalle curve d’un fascio di Halphen, e nondimeno esce dalla categoria II per la presenza di una retta parte della curva di diramazione, immagine di una curva eccezionale. È un piano doppio già presentatosi ad \textsc{Enriques}, che ha una curva di diramazione $D_{10}$ d’ordine 10 e s’incontra nella classificazione di questi piani di L.~\textsc{Campedelli}\Note{1}{s126R-1}{L.~\textsc{Campedelli}, \textit{Sui piani doppi con curva di diramazione del 10\textsuperscript{o} ordine} e \textit{Sopra alcuni piani doppi notevoli con curva di diramazione del 10\textsuperscript{o} ordine}. R. Acc. Lincei, 1932.}: la $D_{10}$ si compone di una $D_9+r$, dove la $D_9$ è una curva ellittica (irriducibile) di Halphen con 9 punti tripli, sei dei quali $AA_1,\ BB_1,\ EE_1$ sono a coppie infinitamente vicini mentre gli altri tre (distinti) si trovano sulla retta $r$.

La superficie $F$ rappresentata su questo piano doppio non possiede curve canoniche, poichè una conica passante per i tre punti tripli di $D_9$ su $r$ e per i tre punti $A,\ B,$ e $E$ si spezzerebbe nella \textit{curva eccezionale} che risponde alla retta $r$\Note{2}{s126R-2}{È facile vedere che la curva corrispondente a codesta retta di diramazione di genere 0 e grado $-2$ ha sopra $F$ il genere 0 e il grado $-1$.} e in una retta per $A,\ B$ e $E$, che invece non sono allineati.

Si ha dunque
\[ p=0. \]

D’altra parte una retta doppia per $A,\ B$ e $E$, se esistesse, avrebbe 4 punti di diramazione (tre nei detti tre punti e uno su $r$), quindi il genere lineare assoluto di $F$ (genere delle curve canoniche private della curva eccezionale) vale
\[ p^{(1)}=1. \]

Ora sulla $F$ si ha \textit{una} curva bicanonica irriducibile\Note{3}{s126R-3}{L’irriducibilità della cubica $D_3$ doppia risulta dal criterio di \textsc{Comessatti}, tenuta presente la costruzione del fascio di Halphen cui appartiene la $D_9$.}, che è rappresentata sul piano doppio dalla cubica $D_3$ passante per i 9 punti tripli di $D_9$ cui si aggiunge la curva eccezionale rappresentata dalla retta $r$. Dunque il bigenere di $F$ vale
\[ P=1. \]

\leavevmode \Pg{230}In conformità del nostro teorema si dovrà avere il trigenere $P_3\ge1$ e il sestigenere $P_6\ge2$.

Per verificarlo si osservi che (la $D_3$ possedendo una curva aggiunta d’ordine 0) una curva tricanonica di $F$ verrà data dalla curva di diramazione $D_9$ cui si aggiunga la curva eccezionale $r$. Codesta curva tricanonica è isolata, cioè non suscettibile di variare in un fascio, poichè altrimenti, non avendo punti comuni colla curva bicanonica rappresentata da $D_3$, dovrebbe contenerla e si avrebbe $p_g>0$. Vuol dire che le curve ellittiche doppie di 9\textsuperscript{o} ordine, del fascio di Halphen definito dalla $D_9$, sono immagini di curve irriducibili (autoconiugate nell’involuzione $I$ definite\Sic{141} su $F$ dal piano doppio). Questa deduzione si può anche confermare direttamente col criterio di Comessatti. Infine abbiamo \textit{una} curva tricanonica $D_3\Sic{142}$ e un fascio di curve sesticanoniche irriducibili rappresentate dalle curve del fascio di Halphen cui appartengono la curva tricanonica contata due volte e la curva bicanonica contata tre volte. Dunque si ha: \[ P_3=1,\qquad P_6=2. \]

\Sec{sec.VI.4}{4}{Condizioni di razionalità di una superficie.}{Condizioni di razionalità di una superficie}

Una superficie razionale, cioè riferibile punto per punto al piano, deve avere come questo il genere $p=p_a=p_g=0$ e insieme col genere debbono annullarsi tutti i suoi plurigeneri. Gli esempi che abbiamo addotto (in particolare la superficie del 6\textsuperscript{o} ordine che passa doppiamente per gli spigoli di un tetraedro) mostrano che una superficie regolare di genere $p=0$ può avere il bigenere $P>0$, sicchè l’annullamento del genere non basta a fornire le condizioni di razionalità di una superficie. Ora è estremamente interessante riconoscere che queste condizioni possono esprimersi annullando oltre al genere anche il bigenere, cioè scrivendo
\[ p_a=P=0 \] (da cui segue necessariamente anche $p_g=0$). Questo teorema è dovuto a G.~\textsc{Castelnuovo} che lo ha dato in una memoria del 1896\Note{1}{s127L-1}{G.~\textsc{Castelnuovo}, \textit{Sulle superficie di genere zero}. Soc. It. delle Scienze (detta dei XL), cfr.~\textit{Memorie scelte}, pag.~307.}.

La dimostrazione del nostro teorema si lascia ricondurre ai criteri di razionalità di Noether e di Clebsch-Noether, relativi alle superficie con un fascio lineare di curve razionali e ai tipi di piani doppi da essi determinati. A tale scopo si parte da un sistema lineare irriducibile $\lvert C\rvert$ sopra la superficie data e si costruiscono \Pg{231}successivamente il suo sistema aggiunto $\lvert C'\rvert$, il secondo aggiunto $\lvert C''\rvert$ e così di seguito. Si riconoscerà che, essendo $p_a=P=0$ la serie di questi aggiunti successivi ha un termine, e l’ultimo sistema aggiunto $\infty^1$ almeno riesce composto di curve razionali o ellittiche e conduce quindi ad uno dei casi di razionalità contemplati nei criteri di Noether e di Clebsch-Noether di cui si è discorso.

La discussione si può svolgere in forma assai semplice distinguendo due ipotesi: 1\textsuperscript{o}) la superficie data $F$ contiene un sistema lineare irriducibile $\lvert C\rvert$ di genere $\pi$ e di grado $n>2\pi-2$, che può supporsi essere il sistema delle sezioni piane o iperpiane di una $F$, affatto priva di singolarità; 2\textsuperscript{o}) per ogni sistema lineare irriducibile dato sopra la superficie $F$ sussiste la diseguaglianza $n\le2\pi-2$, designando $n$ e $\pi$ il grado e il genere del sistema.

\textit{Ipotesi I.} -- È chiaro che costruendo i successivi aggiunti $\lvert C'\rvert,\ \lvert C''\rvert$, ecc. a partire dal sistema $\lvert C\rvert$ dato sopra $F$, si ottiene una serie limitata di sistemi; in altre parole il procedimento d’aggiunzione si estingue. Infatti le curve $C',\ C'',\ \ldots\ldotp$ avranno un ordine decrescente
\[ 2\pi-2,\qquad 2\pi-2-d,\qquad 2\pi-2-2d,\qquad \ldots\ldotp \] essendo
\[ d=n-(2\pi-2). \]

Pertanto vogliamo considerare l’ultimo sistema aggiunto $\lvert C^{(i)}\rvert$ di dimensione $r_i\ge1$.

Supponiamo dapprima che i sistemi aggiunti $\lvert C'\rvert,\ \lvert C''\rvert,\ \ldots\ldotp,\ \lvert C^{(i)}\rvert$ della serie anzidetta siano irriducibili. Il sistema $\lvert C^{(i)}\rvert$, primo della serie che non ha un aggiunto di dimensione maggior di zero, è costituito di curve di genere zero o uno. Se il sistema $\lvert C^{(i)}\rvert$ è formato di curve di genere zero, il teorema di Noether\Note{1}{s127R-1}{Cfr. p. e. \textsc{Enriques-Conforto}, Op. cit.} sulle superficie contenenti un fascio lineare di curve razionali permette di dedurre senz’altro che la $F$ è razionale.

Se invece il sistema $\lvert C^{(i)}\rvert$ è di genere 1, conviene distinguere l’ipotesi che la sua dimensione sia $r_i\ge2$, ovvero $r_i=1$. Se $r_i\ge2$ il sistema completo di curve ellittiche $\lvert C^{(i)}\rvert$, che, per la regolarità della superficie, ha serie caratteristica completa, avrà il grado $n_i=r_i$, e perciò conterrà dentro di sè una rete di grado 2, mercè la quale la superficie $F$ viene rappresentata sul piano doppio con quartica di diramazione: da ciò segue\Note{2}{s127R-2}{Teorema di Clebsch. Cfr.~\textsc{Enriques-Conforto}, Op. cit.} che la nostra superficie è razionale.

Se invece $r_i=1$, il sistema $\lvert C^{(i-1)}\rvert$ che precede $\lvert C^{(i)}\rvert$ nella serie degli aggiunti, dovrà essere di genere due, e si potrà supporre \Pg{232}di dimensione $r_{i-1}\ge2$, perchè altrimenti si potrebbe risalire ad un sistema precedente, ancora di genere due. Ora si può vedere che il sistema $\lvert C^{(i-1)}\rvert$ non è semplice: tutte le $C^{(i-1)}$ passanti per un punto $P$ della superficie $F$ passano di conseguenza per un punto $P'$ che è coniugato a $P$ nella $g_2^1$ sopra di essa; infatti il coniugato di $P$ sopra una $C^{(i-1)}$ variabile per $P$ dovrà essere fisso, altrimenti descriverebbe una curva $C^{(i)}$ o una componente di $C^{(i)}$ di genere zero, contro le nostre ipotesi.

Ciò posto, essendo la $F$ una superficie regolare, il sistema $C^{(i-1)}$ aggiunto a $C^{(i-2)}$ sarà un sistema regolare, di dimensione $p_{i-2}-1$, designando $p_{i-2}$ il genere di $\lvert C^{(i-2)}\rvert$, ed avrà la serie caratteristica completa e non speciale. Perciò questa serie, che abbiamo visto essere composta con la $g_2^1$, sarà precisamente il doppio di questa $g_2^1$. Quindi il sistema $\lvert C^{(i-1)}\rvert$ sarà un sistema $\infty^3$ di curve di genere 2, appartenente ad un’involuzione di coppie di punti, mercè cui la nostra superficie $F$ viene rappresentata sopra una quadrica doppia $Q$, con curva di diramazione del sesto ordine $D_6$. Siccome le generatrici di $Q$ non possono possedere un numero dispari di punti di diramazione, si deduce che la $Q$ è un cono, il cui vertice costituisce un punto di diramazione da aggiungere alla $D_6$, secante le generatrici in tre punti. Il cono doppio così definito si lascia rappresentare sul piano doppio di Noether con sestica di diramazione dotata di due punti tripli infinitamente vicini, e da ciò segue che il piano doppio è razionale\Note{1}{s128L-1}{Teorema di Noether. Cfr.~\textsc{Enriques-Conforto}, Op. cit.}.

Abbiamo ammesso che la serie dei successivi sistemi aggiunti $\lvert C'\rvert,\ \lvert C''\rvert,\ \ldots\ldotp$ sia formata di sistemi irriducibili. Se percorrendo questa serie s’incontra un sistema $C^{(h)}$ dotato di una curva fissa $\theta$ e di cui la parte variabile sia irriducibile, appartenente ad un sistema di dimensione $r_h\ge2$, si potrà in generale proseguire la costruzione della nostra serie di sistemi aggiunti ponendo al posto di $\lvert C^{(h)}\rvert$ il sistema irriducibile $\lvert C^{(h)}-\theta\rvert$, spogliato della parte fissa $\theta$. E se questo sistema sia di genere 0 o 1, e quindi (per l’integrità della serie caratteristica) di grado $n_h=r_h-1$ ovvero $n_h=r_h$, si concluderà (come innanzi) che la superficie $F$ è razionale.

Resta da approfondire l’esame del caso in cui il sistema $\lvert C^h-\theta\rvert$, spogliato della parte fissa $\theta$, sia un fascio ovvero sia composto colle curve $L$ d’un fascio che, per la regolarità della superficie, sarà \textit{lineare}.

In primo luogo se le curve $L$ del fascio sono razionali il noto teorema di Noether ci permette di affermare la razionalità della superficie.

\leavevmode \Pg{233}Si assuma invece che le curve $L$ abbiano il genere $\varrho>0$. Osserviamo intanto che la $\theta$, parte fissa di $\lvert C^h\rvert$ dovrà essere curva fondamentale per il sistema irriducibile $\lvert C^{h-1}\rvert$, giacchè $\lvert C^h\rvert$ sega su una $C^{h-1}$ la serie canonica completa, priva di punti fissi.

Ciò posto, le curve $L$ incontreranno le $C^{h-1}$ in $\nu>1$ punti variabili (poichè dall’ipotesi $\nu=1$ si dedurebbe\Sic{143} che le $L$ sono razionali), e la serie canonica completa segata da $\lvert C^h-\theta\rvert$ su una $C^{h-1}$ sarà composta coi gruppi dell’involuzione d’ordine $\nu$ segata dal fascio delle $L$; di qui si deduce che le $C^{h-1}$ sono curve iperellittiche essendo $\nu=2$: il fascio delle $L$, con cui si compongono le curve di $\lvert C^h-\theta\rvert$, è un fascio lineare di bisecanti.

Ora ricordiamo che il sistema completo $\lvert C^{h-1}\rvert$ aggiunto al sistema irriducibile $\lvert C^{h-2}\rvert$ (sopra la superficie $F$ regolare di genere $p=0$) è un sistema regolare (di dimensione $\pi_{h-2}-1$) e perciò ha serie caratteristica completa e non speciale. Questa serie è composta colla $g_2^1$ perchè altrimenti il coniugato d’un punto $P$ sopra una $C^{h-1}$ per $P$ descriverebbe una curva razionale, formante la $L$ o una componente della $L$ per $P$. Per conseguenza il sistema $\lvert C^{h-1}\rvert$ non è semplice, ma composto con una involuzione di 2\textsuperscript{o} ordine e il grado $n_{h-1}$ di codesto sistema di curve iperellittiche sarà il doppio della dimensione diminuita di una unità:
\[ n_{h-1}=2(r_{h-1}-1); \] mentre il suo genere $\pi_{h-1}$ varrà
\[ \pi_{h-1}=r_{h-1}-1. \]

Possiamo arrivare a una determinazione più precisa di questi caratteri, mercè la considerazione seguente. Se si stacca dal sistema $\lvert C^{h-1}\rvert$ una curva $L$ (su cui le $C^{h-1}$ segano le coppie di una $g_2^1$) si ottiene un sistema lineare di dimensione $r_{h-1}-2$, che deve avere come sistema aggiunto, il sistema aggiunto di $\lvert C^{h-1}\rvert$, diminuito della $L$, e perciò il sistema costituito da tutti i gruppi di $\pi_{h-1}-2$ curve $L$; quindi lo staccamento della $L$ da $\lvert C^{h-1}\rvert$ ne diminuisce il genere di una sola unità. Ma d’altra parte le $C^{h-1}$ che vengono a spezzarsi nella $L$ e in una curva residua, debbono essere connesse, e quindi la $L$ deve incontrare le curve residue in $i\ge1$ punti; così, essendo $\pi_{h-1}-1$ il genere di queste curve, si avrà
\[ \pi_{h-1}=(\pi_{h-1}-1)+\varrho+i-1 \] da cui (essendo $\varrho>0$) segue
\[ \varrho=1,\qquad i=1. \]

\leavevmode \Pg{234}Dunque, le curve residue di una $L$ rispetto a $\lvert C^{h-1}\rvert$ segano la $L$ in un punto che è necessariamente fisso, e comune alle $L$ del nostro fascio, e ciò porta che queste curve residue si spezzino in tante $L$ del fascio stesso.

Ora, mercè il sistema $\lvert C^{h-1}\rvert$, trasformiamo la superficie $F$ in una superficie doppia d’ordine $m=r_{h-1}-1$ nello spazio ad $m+1=r_{h-1}$ dimensioni. Questa superficie, su cui le curve $L$ sono rappresentate da rette, sarà un cono avente un certo vertice $O$, e dovrà possedere una curva di diramazione $D$, d’ordine \[ 2+2\pi_{h-1}=2m+2. \]

Se questa $D$ deve incontrare le generatrici della superficie in almeno 3 punti variabili (affinchè il genere delle $L$ sia $\varrho>0$), deve essere $m=2$; infatti un iperpiano condotto per $O$ sega il nostro cono in $m$ generatrici, e perciò si deve avere
\[ 3m\le2m+2. \]

In tal guisa siamo pervenuti a concludere che il sistema $\lvert C^{h-1}\rvert$ conduce a rappresentare la nostra superficie $F$ sopra un cono quadrico doppio, con sestica di diramazione, che, come già abbiamo ricordato, è razionale (Noether).

\textit{Ipotesi II.} -- Dobbiamo ancora esaminare la seconda ipotesi: ogni sistema lineare irriducibile tracciato sopra la superficie $F$ ha genere $\pi$ e grado $n$, soddisfacenti alla diseguaglianza
\[ n\le2\pi-2. \]

Assumiamo questa ipotesi che ridurremo all’assurdo. Secondo l’assunto, la superficie $F$ si può supporre trasformata in guisa da non contenere curve eccezionali, e, se si vuole, priva di singolarità in un conveniente spazio. Le sezioni iperpiane di essa costituiscono un sistema lineare $\lvert C\rvert$, di cui designiamo con $n$ il grado, e con $\pi$ il genere, essendo, come si è detto
\[ n\le2\pi-2. \]

Allora il bigenere $P$ della $F$, si può valutare aumentando di una unità la dimensione del sistema bicanonico, il quale si ottiene staccando una $C$ dal sistema secondo aggiunto $\lvert C''\rvert$, e, come abbiamo visto, si trova che per una superficie regolare di genere superficiale $p=p_a=p_g=0$, e di genere lineare $p^{(1)}$, il bigenere vale
\[ P\ge p^{(1)}. \]

Per conseguenza, se $P=0$, sarà
\[ p^{(1)}\le0. \]

\leavevmode \Pg{235}Allora si consideri la serie dei sistemi aggiunti successivamente a $\lvert C\rvert,\ \lvert C'\rvert,\ \lvert C''\rvert,\ \ldots\ldotp$; il numero delle intersezioni $(2\pi-2-n)$ che $\lvert C\rvert$ ha con le curve canoniche virtuali, cresce passando al sistema aggiunto di $p^{(1)}-1$, cioè in realtà diminuisce almeno di una unità. Pertanto dovrà avverarsi uno almeno dei due fatti che seguono:

1\textsuperscript{o}) o la differenza $n-(2\pi-2)$ costruita con i caratteri di un sistema $\lvert C\rvert$ diventa positiva per qualcuno degli aggiunti successivi, ciò che contraddice direttamente la nostra ipotesi;

2\textsuperscript{o}) ovvero la serie dei detti aggiunti è limitata.

In tal caso, così come accadeva nella Ipotesi I), si arriva ad un ultimo sistema lineare, composto con le curve razionali di un fascio lineare, oppure ad un fascio di curve ellittiche che si presenta come aggiunto alle curve di genere 2 iperellittiche di un sistema lineare $\infty^2$ almeno di grado 4. Con lo stesso ragionamento svolto nella Ipotesi I, si deduce di qui la razionalità della superficie $F$. Ma non importa nemmeno ripetere quel ragionamento; basta avvertire che, in contraddizione alla nostra Ipotesi II, siamo pervenuti a costruire sopra $F$ un sistema lineare di genere $\pi$ e grado $n>2\pi-2$, sicchè l’ipotesi stessa viene ridotta all’assurdo. Qui è opportuno osservare che quando si abbia sopra $F$ un sistema $\lvert L\rvert$ comunque riducibile che non contenga componenti eccezionali, di genere $\pi$ e grado $n>2\pi-2$, sommando un multiplo di esso ad un sistema regolare, si può sempre ottenere un sistema lineare irriducibile i cui caratteri soddisfino alla medesima diseguaglianza. Concluderemo enunciando il teorema: \textit{le condizioni necessarie e sufficienti perchè una superficie sia razionale sono espresse dall’annullarsi del genere numerico e del bigenere:}
\[ p_a=P=0; \] dove la condizione $P=0$ porta a priori che sia anche $p_g=0$. Così in altre parole può dirsi che le \textit{superficie razionali} vengono caratterizzate come «\,\textit{superficie regolari di bigenere zero}\,».

Questo teorema appartiene a G.~\textsc{Castelnuovo} che lo ha dimostrato sostanzialmente col metodo qui tenuto: dove si sono introdotte soltanto semplificazioni di particolari.

\Opens{237}\Chapter{11}{VII}{CLASSIFICAZIONE DELLE SUPERFICIE DI GENERE LINEARE $p^{(1)}=1$.}{Classificazione delle superficie di genere lineare p⁽¹⁾=1}

\Sec{sec.VII.1}{1}{Superficie di genere zero e bigenere 1, con curva bicanonica d’ordine zero.}{Superficie di genere zero e bigenere 1, con curva bicanonica d’ordine zero}

Abbiamo veduto (Cap.~VI, \S~2) che tra le superficie regolari di genere $p=0$ e di bigenere $P=1$ quelle dotate di curva bicanonica d’ordine zero, sono caratterizzate, di fronte alle trasformazioni birazionali, dal valore del trigenere, che è per esse
\[ P_3=0, \] ovvero del sestigenere, che è
\[ P_6=1 \] (anzichè $P_6>1$).

Ora vogliamo approfondire lo studio di queste superficie $F$, riconducendole ad un tipo proiettivamente definito, che sarà il piano doppio con curva di diramazione $D_8$, formata da una sestica con due tacnodi $M$ ed $N$ e con un punto doppio nell’intersezione delle loro tangenti tacnodali $p$ e $q$, cui si aggiungono queste due rette $p$ e $q$. Riconosceremo poi che questo piano doppio si può trasformare in una superficie del 6\textsuperscript{o} ordine $F_6$, passante doppiamente per gli spigoli di un tetraedro, che perciò può ugualmente prendersi come tipo della nostra famiglia di superficie ($p=0,\ P=1,\ P_3=0$). \NP{} Ricordiamo anzitutto le proprietà fondamentali delle nostre superficie $F$, riferendoci ad un modello di esse privo di curve eccezionali:

1\textsuperscript{o}) ogni curva $C$ di genere $\pi$ tracciata su $F$ ha il grado
\[ n=2\pi-2; \]

2\textsuperscript{o}) la dimensione del sistema lineare completo $\lvert C\rvert$ (virtualmente privo di punti base), è
\[ r\ge\pi-1; \] \Pg{238}3\textsuperscript{o}) per ogni sistema irriducibile $|C|$, di genere $\pi > 1$, si ha esattamente
\[ r = \pi - 1 \] cioè il sistema è regolare;

4\textsuperscript{o}) il sistema lineare $|C|$ ha come aggiunto un sistema $|C'|$, distinto da esso, coi medesimi caratteri; la relazione fra i due sistemi è reciproca, essendo anche $|C|$ l’aggiunto di $|C'|$: i due sistemi sono due diverse metà del medesimo sistema doppio
\[ |L| = |2C| = |2C'|; \]

5\textsuperscript{o}) alla superficie $F$ possono appartenere \textit{curve ellittiche}, cioè curve irriducibili di genere virtuale $\pi = 1$, e quindi di grado $n = 0$. Queste curve possono essere \textit{isolate}, cioè costituenti un sistema regolare di dimensione $r = 0$, ovvero appartenenti ad un fascio (sistema sovrabbondante, di dimensione $r = 1$). Se $|C|$ è un fascio di curve ellittiche sopra $F$, il sistema aggiunto $|C'|$ è costituito da due curve ellittiche isolate $\dfrac{C}{2}$ e $\left(\dfrac{C}{2}\right)'$, aggiunte l’una dell’altra, i cui doppi appartengono al fascio. Infatti la curva aggiunta $C'$, non avendo intersezioni variabili con le $C$ del fascio, ed essendo distinta da una $C$, deve constare di parti di curve $C$, e d’altra parte $|2C'|$ deve equivalere a una coppia di curve $C$.

Reciprocamente se nel fascio $|C|$ si ha una curva metà $\dfrac{C}{2}$ anche la sua aggiunta $\left(\dfrac{C}{2}\right)'$ sarà una curva metà del fascio, e le curve aggiunte a $\dfrac{C}{2} + \left(\dfrac{C}{2}\right)'$ saranno le $2\dfrac{C}{2} = C$. E quindi per la proprietà 4\textsuperscript{o}) a un fascio di curve ellittiche $|C|$ non può appartenere che una sola coppia di curve ellittiche doppie, formate con due metà del fascio, che sono aggiunte l’una dell’altra;

6\textsuperscript{o}) una curva $\theta$, che non sia componente delle curve ellittiche di un fascio $|C|$, sega necessariamente le $C$ in un numero pari di punti. Infatti questo numero è doppio del numero delle intersezioni di $\theta$ con le curve $\dfrac{C}{2}$;

7\textsuperscript{o}) una curva $\theta$ irriducibile di genere (virtuale) zero e quindi di grado $-2$, sopra la superficie $F$, non può possedere alcuna curva aggiunta.

Infatti, se esistesse un’aggiunta $\theta'$, questa dovrebbe incontrare la $\theta$ in $-2$ punti e quindi coinciderebbe con $\theta$; ma da $\theta = \theta'$ seguirebbe che il genere $p = 1$, contro l’ipotesi.

In altre parole l’esistenza di $\theta'$ porta che la $\theta$ sia di genere $> 0$;

\leavevmode \Pg{239}8\textsuperscript{o}) sopra la superficie $F$, dato un fascio di curve ellittiche $|C|$, non può esistere una curva irriducibile $\theta$ di genere zero che le bisechi.

Infatti il sistema $C + \theta$, che sarebbe un fascio di curve di genere virtuale $\varrho = 2$, dovrebbe ammettere un sistema aggiunto $|L|$ di dimensione 1, contenente la curva composta $\theta + \dfrac{C}{2} + \left(\dfrac{C}{2}\right)'$; invece si può riconoscere che questa curva non può variare in un fascio. A tal uopo si osservi che la $\dfrac{C}{2}$ deve incontrare la $L$ in un solo punto, essendo
\[ \frac{C}{2}L = \frac{C}{2}\theta + \frac{C}{2}\frac{C}{2} + \frac{C}{2}\left(\frac{C}{2}\right)' \] e
\[ \frac{C}{2}\frac{C}{2} = 0; \] quindi le $L$ segano $\dfrac{C}{2}$, e analogamente $\left(\dfrac{C}{2}\right)'$, in un punto fisso e perciò ---~se ve ne sono $\infty^1$ che non si riducono alla $\theta$ stessa aumentata della $C' = \dfrac{C}{2} + \left(\dfrac{C}{2}\right)'$~--- risultano prive d’intersezioni colle $C$ e quindi composte colle dette $C$ e con una curva $\theta'$ aggiunta a $\theta$: ma l’esistenza di $\theta'$ porterebbe che il genere di $\theta$ sia $> 0$, contro l’ipotesi. \NP{} Teniamo presenti le proposizioni 1) \Dots{} 8).

Essendo $|C|$ un sistema lineare irriducibile, di dimensione $\pi - 1$, si consideri il sistema doppio $|L|$ che ha il grado $4n = 8\pi - 8$, il genere $4\pi - 3$, e la dimensione $4\pi - 4$. Entro il sistema $|L|$ si hanno due sistemi $\infty^{2\pi-2}$, diciamo $\Sigma$ e $\Sigma'$, costituiti: il primo dalle coppie di curve $C$, e il secondo dalle coppie di curve $C'$, ciascuno dei quali ha l’indice
\[ i = \frac{1}{2}\binom{2\pi - 2}{\pi - 1}. \]

Indicando con $S_{4\pi-4}$ lo spazio i cui punti rappresentano gli elementi (curve) del sistema $|L|$, si avranno in esso due varietà, rappresentative di $\Sigma$ e $\Sigma'$, di dimensione $2\pi - 2$, e d’ordine $i$, le quali avranno a comune $i^2$, ovvero una infinità di punti. Così si trovano delle curve $L$ che sono contemporaneamente decomponibili in due curve $C$ e in due curve $C'$; queste $L$ sono necessariamente spezzate, e permettono in generale di costruire entro un sistema $|C|$ di genere $\pi > 1$, un sistema parzialmente contenuto in esso, di genere minore di $\pi$.

Precisiamo che si troverà una curva composta di due $C$:
\[ C = C_1 + C_2,\qquad C = C_3 + C_4 \] \Pg{240}decomposta in modo che una parte della prima, insieme ad una parte della seconda, dovrà dare una curva $C'$, sia per es.
\[ C_1 + C_3 = C',\qquad C_2 + C_4 = C', \] sicchè, essendo
\[ C_1 + C_3 = (C_1 + C_2)' \] si dedurrà
\[ C_3 = C'_2 \] e analogamente
\[ C_4 = C'_1. \]

Ciò importa che le curve $C_1$, $C_2$ e similmente le $C_3$ e $C_4$ siano di genere maggiore o uguale a uno.

Distingueremo due casi:

\textit{a}) fra le due curve $C_1$ e $C_2$ ve n’è una, per es. $C_1$, di genere $\pi_1 > 1$.

\textit{b}) le due curve $C_1$ e $C_2$ sono di genere 1.

Nel caso \textit{a}) si può affermare che la $C_1$ appartiene a un sistema lineare completo $|C_1|$ di dimensione $\pi_1 - 1 \geq 1$. Siccome questo sistema è contenuto parzialmente in $|C|$, la sua dimensione $\pi_1 - 1 < \pi - 1$, e quindi il genere $\pi_1 < \pi$. \NP{} Inoltre, le parti variabili delle curve $C_1$ dovranno essere irriducibili, e ancora di genere $\varrho > 1$ ($\varrho < \pi$). Invero, pongasi che codeste parti siano composte con $s$ curve $K$ di un fascio lineare ($s > 1$). Se le $K$ fossero di genere maggiore di 1, il sistema completo multiplo di $|K|$ secondo $s$, risulterebbe di dimensione maggiore di $s$, e quindi irriducibile.

Sia invece il genere delle $K$ uguale ad 1. In tale ipotesi i gruppi di $sK$ sono soltanto parti delle curve $C_1$:
\[ |C_1| = \theta + |sK|. \]

E affinchè il genere di $C_1$ sia $\pi_1 > 1$ bisogna che la $\theta$, o una componente $\theta_1$ di essa, incontri in qualche punto le $K$ (una curva non intersecante le $K$ resultando parte d’una $K$ e quindi di genere minore o uguale 1). Il numero di queste intersezioni essendo pari, e perciò maggiore o ugual due, l’addizione di $\theta_1$ ad $|sK|$ riesce certo ad ampliare il sistema $|sK|$ se $\theta_1$ è di genere 1, ed anche se $\theta_1$ è di genere 0, poichè in tale ipotesi il numero delle intersezioni con le $K$ deve essere maggiore di 2 (cfr. prop. 8) e quindi maggiore o uguale a 4.

In conclusione, il sistema delle $C_1$, ovvero un sistema completo in esso contenuto, costituisce un sistema lineare irriducibile, di genere maggiore d’uno.

Pertanto, l’applicazione reiterata del nostro processo di riduzione. ove non s’incontri il caso \textit{b}), conduce a trovare un sistema lineare parzialmente contenuto in $|C|$ e di genere due. \NP{}\leavevmode \Pg{241}Mettiamoci invece nel caso \textit{b}), supponendo dunque che fra le curve di un sistema $|C|$ di genere $\pi$ si trovi qualche curva spezzata in due curve di genere 1,
\[ C = C_1 + C_2. \]

Siccome $C_1$ e $C_2$ sono curve di genere 1 e di grado 0, i loro doppi $2C_1$ e $2C_2$ daranno luogo a due fasci di curve ellittiche, le cui parti variabili designeremo con $K_1$ e $K_2$, e, come innanzi, è facile riconoscere che nessuno di questi due fasci può possedere parti fisse che non siano componenti delle curve del fascio stesso. Quindi le curve dei due fasci $|K_1|$ e $|K_2|$ dovranno intersecarsi in un numero di punti maggiore di zero, affinchè il grado di $|C_1 + C_2|$ risulti maggiore di zero. Ora due curve metà di $K_1$ e $K_2$, diciamo $\dfrac{K_1}{2}$ e $\dfrac{K_2}{2}$ costituiscono due curve ellittiche isolate, aventi un certo numero $s$ d’intersezioni, tale che
\[ 1 \leq s \leq \pi - 1. \]

In conclusione si può ritenere che, ove il nostro procedimento di riduzione non conduca a costruire un fascio di genere 2, si arriverà sempre a determinare due curve ellittiche isolate, che torniamo a chiamare $C_1$ e $C_2$, con un certo numero $s \leq \pi - 1$ di punti a comune ($s > 0$). A rigore non si può affermare che queste $C_1$ e $C_2$ sieno senza parti comuni; potrebbe accadere per esempio che la $C_1$ sia spezzata in due curve di genere zero con due punti comuni, $C_1 = \theta + \theta_1$ e similmente sia $C_2 = \theta + \theta_2$; allora $C_1$ e $C_2$ avrebbero a comune la componente $\theta$, ma nelle deduzioni fondate sull’uso dei caratteri virtuali, è «\,come se\,» le due curve $\theta + \theta_1$ e $\theta + \theta_2$ sieno irriducibili con
\[ s = (\theta + \theta_1,\ \theta + \theta_2) \] punti comuni.

Il procedimento di riduzione che abbiamo messo in opera, a partire da un sistema lineare irriducibile, sopra la superficie $F$, conduce a costruire su $F$: o un sistema lineare $\infty^1$ $|C|$ di genere 2, ovvero una coppia di curve ellittiche $C_1$ e $C_2$ con $s(\geq 1)$ punti comuni.

Nel primo caso le curve $C$ debbono ritenersi irriducibili, perchè sono a priori irriducibili e di genere 2 le loro parti variabili costituenti un fascio: se invero queste fossero curve $K$ di genere 1, $|C|$ possederebbe una parte fissa $\theta$, secante le $K$ soltanto in 2 punti comuni, che è impossibile.

Pertanto si troveranno entro $|C|$ delle curve spezzate in due componenti ellittiche isolate $C_1$ e $C_2$, con \textit{un} punto comune.

Nel secondo caso, quando si abbiano su $F$ due curve ellittiche isolate $C_1$ e $C_2$ con $s > 1$ punti comuni, si può trovare su $F$ una coppia di curve ellittiche secantisi in $s' < s$ ($s' \geq 1$) punti, e quindi anche \Pg{242}una coppia di curve ellittiche con \textit{un} punto comune. La possibilità di questa nuova riduzione si dimostra come segue. \NP{} Se $s > 1$ il sistema lineare $|C| = |C_1 + C_2|$ è di genere $\pi = s + 1 > 2$. Quindi fra le coppie di curve $2C$, si avranno in generale $\dfrac{1}{4}\dbinom{2\pi - 2}{\pi - 1}^{2} \geq 9$ curve spezzate. Se queste contengono delle componenti di genere maggiore o uguale due, si arriva a costruire col procedimento già esposto una coppia di curve ellittiche con un numero d’intersezioni $s' < s$. Se invece tutte le dette curve spezzate sono formate da componenti ellittiche occorre svolgere le considerazioni seguenti. \NP{} Precisamente si deve ammettere che oltre alla coppia di curve spezzate che costituisce
\[ C_1 + C_2 + C'_1 + C'_2, \] si trovi un’altra coppia di curve spezzate in componenti ellittiche
\[ C_3 + C_4 + C'_3 + C'_4, \] dove $C_3$ e $C_4$ sieno distinte da $C_1$, $C_2$, $C'_1$ e $C'_2$: l’esistenza di $C_3 + C_4$ si deduce dall’ammettere che le due varietà $\Sigma$ e $\Sigma'$ rappresentative delle coppie di curve $C$ e $C'$ abbiano qualche altro punto a comune \textit{distinto} dai due punti che rispondono alle coppie
\[ C_1 + C_2 \qquad C'_1 + C'_2 \] e
\[ C_1 + C'_2 \qquad C_2 + C'_1; \] ed invero vedremo fra poco che le dette coppie di curve ellittiche isolate $C_1 + C_2$ e $C'_1 + C'_2$, non possono rispondere a intersezioni di $\Sigma$ e $\Sigma'$ che cadano infinitamente vicine.

Ordunque, essendo $C_3 + C_4$ una curva spezzata del sistema $|C|$ diversa da $C_1 + C_2$ e da $C_1 + C'_2$, bisognerà che $C_3$ e $C_4$ seghino in qualche punto ciascuna delle due curve $C_1$ e $C_2$, chè altrimenti conterrebbero come parte la $C_1$ stessa, ovvero una delle due curve $C_2$ o $C'_2$; segue che, per esempio, la $C_3$ dovrà incontrare ciascuna delle $C_1$ e $C_2$ in un numero di punti minore di $s$; sicchè abbiamo ottenuto, come si voleva, una coppia di curve ellittiche isolate $C_1$ e $C_3$ con $s' < s$ punti a comune.

Resta da giustificare che il nostro sistema $|C|$ non può contenere due coppie di curve ellittiche isolate infinitamente vicine $C_1 + C_2$ e $C_3 + C_4$, dove sia per es. $C_3$ infinitamente vicina a $C_1$ e $C_4$ a $C_2$. Infatti le curve $2C_1$ e $2C_3$ dovrebbero definire un fascio di curve ellittiche, di cui $C_1$ risulterebbe componente fissa, sicchè la $C_1$ stessa \Pg{243}verrebbe a variare in un fascio di curve ellittiche, mentre si è supposta isolata.

Da ciò che precede si ricava la conclusione che la nostra superficie $F$ possiede una coppia di curve ellittiche isolate $C_1$ e $C_2$ aventi un punto a comune, per modo che le loro aggiunte, $C'_1$ e $C'_2$, sono incidenti alla $C_2$ e alla $C_1$. La curva composta $C_1 + C_2 + C'_2$ riesce pertanto di genere 3, e definisce una rete di curve $|K|$ di questo genere: le $K$ segano $C_2$ e $C'_2$ ciascuna in un sol punto, che deve essere fisso; quindi le $K$ hanno due punti base semplici, che cadono precisamente nei punti comuni a $C'_1$ e $C_2$, e $C_1$\Sic{144} e $C'_2$, giacchè la $C'_1$ fa parte di $\infty^1$ curve $K$ avendo come residuo rispetto a $|K|$ il fascio delle curve ellittiche $|2C_2|$: l’asserto risulta dall’osservare che le curve $C'_1 + 2C_2$ sono seconde aggiunte alle $K = C_1 + C_2 + C'_2$, e quindi sono equivalenti, appartenendo al medesimo sistema $|K|$.

Pertanto le $K$ risulteranno curve iperellittiche, segandosi a due a due in due punti variabili; queste $K$ segano poi sulla $C_1$ le coppie di una $g^1_2$, essendovi una sola curva residua di $C_1$ rispetto a $|K|$, che è la $C_2 + C'_2$. Si aggiunga che i punti base delle $K$ sono, sopra una $K$ qualunque, due punti doppi della relativa $g^1_2$.

Per mezzo della rete di curve iperellittiche $|K|$ di genere 3, si può ora rappresentare la superficie $F$ sopra un piano doppio, che avrà una curva di diramazione $D_8$ di ordine 8.

Di questa $D_8$ faranno parte due rette di diramazione, $p$ e $q$, corrispondenti ai punti base di $|K|$; e il punto $O = pq$ sarà l’immagine della curva ellittica $C'_1$, e quindi quadruplo per la $D_8$, ovvero doppio per la sua componente $D_6$ che rimane togliendo le rette $p$ e $q$. Le rette del fascio di centro $O$ saranno, nel piano doppio, le immagini delle curve ellittiche del fascio $|2C_2| = |2C'_2|$; alle $C_2$ e $C'_2$ corrisponderanno due tacnodi della $D_6$ con le tangenti tacnodali $p$ e $q$, ossia due punti $[3,3]$ della curva di diramazione $D_8$. Queste singolarità della $D_8$ valgono effettivamente a caratterizzarla come curva di diramazione di un piano doppio, di genere $p_a = p_g = 0$ e $P = 1$, con curva bicanonica (pura) d’ordine zero, siccome si riconosce in base al Cap.~V, \S\ 7.

Concludiamo pertanto che \textit{le superficie regolari di genere zero e bigenere $1$, con curva bicanonica d’ordine zero ---~quali sono caratterizzate dal valore $P_3 = 0$ del trigenere, ovvero $P_6 = 1$ del sestigenere~--- formano una sola famiglia, che ha per tipo il piano doppio con curva di diramazione}
\[ D_8 = D_6 + p + q, \] \textit{costituita da una sestica con due tacnodi e con un punto doppio nel punto d’incontro delle loro tangenti tacnodali, cui si sommino queste stesse tangenti.}

\leavevmode \Pg{244}Questa \textit{famiglia} di superficie dipende da 10 \textit{moduli}. Infatti la costruzione della $D_6$ con 4\Sic{145} punti doppi assegnati e quindi della $D_8$ dipende da
\[ \frac{6 \cdot 9}{2} - 5 \cdot 3 = 12 \] costanti, sicchè, aggiungendo le 6 costanti che dipendono dalla scelta dei punti singolari della $D_6$, si hanno $\infty^{18}$ curve $D_8$. Dai 18 parametri che ad esse appartengono, bisogna toglierne 8, in corrispondenza alle $\infty^8$ $D_8$ omografiche, che definiscono, naturalmente, la stessa superficie $F$.

Si consideri la superficie sestica $F_6$, dello spazio ordinario, passante doppiamente per gli spigoli d’un tetraedro $T$. Essendo la $F_6$ una superficie regolare con $p = 0$, $P = 1$, $P_3 = 0$, essa deve potersi rappresentare su un piano doppio con curva di diramazione $D_8$, dotata delle singolarità dette innanzi. Si ottiene effettivamente una rappresentazione di $F_6$ su un piano doppio mercè la proiezione sghemba da una coppia di spigoli opposti $a$ e $b$ del tetraedro $T$, giacchè le rette incidenti ad $a$ e $b$ incontrano la $F_6$ in due punti semplici. Ma questa costruzione conduce in generale ad un piano doppio con curva di diramazione $D_{10}$, che soltanto con una trasformazione ulteriore del piano può ricondursi alla nostra $D_8$. Giova perciò particolarizzare la detta costruzione, assumendo un piano rappresentativo che passi per uno spigolo $c$ del tetraedro, incidente ad $a$ e $b$. Allora le rette del piano doppio appaiono immagini delle curve $K$ segate su $F_6$ dalle quadriche per $a$, $b$, $c$. Queste $K$ sono curve iperellittiche di genere 3, fra le quali si trova una curva spezzata negli intorni di 3 rette doppie del tetraedro $T$: $c$, $d$, ed $e$, essendo $d$ ed $e$ gli spigoli di $T$ ulteriori sezioni di $F_6$ con i piani $ca$ e $cb$. Si noti che le componenti di questa curva $K$ spezzata, cioè gli intorni delle 3 rette doppie $c$, $d$, ed $e$, sono curve ellittiche connesse come le $C_1$, $C_2$, $C'_2$, di cui ci siamo valsi innanzi per costruire la rete delle $K$ che ci ha condotto al piano doppio con $D_8$ di diramazione. \NP{} Si riesce così a verificare nel modo più semplice le conclusioni che si traggono a priori per la $F_6$, dalla proprietà di essere superficie regolare di genere $p = 0$ e bigenere $P = 1$, con curva bicanonica d’ordine zero.

Ora si osservi che vi sono nello spazio $\infty^{13}$ sestiche $F_6$ passanti doppiamente per gli spigoli di un dato tetraedro $T$ (delle quali abbiamo scritto l’equazione nel \S\ 11 del Cap.~III) e che vi sono $\infty^3$ omografie coi punti uniti nei vertici di $T$; segue da ciò che le $F_6$ dipendono da 10 parametri o invarianti proiettivi, proprio come i piani doppi con $D_8$ di diramazione, su cui abbiamo appreso a rappresentarle. Che questi invarianti proiettivi diano altrettanti moduli delle superficie $F_6$, rispetto alle trasformazioni birazionali si deduce \Pg{245}da ciò che il sistema delle sezioni piane è completo, ed essendo la superficie regolare, non può essere contenuto in una serie continua di sistemi analoghi, benchè invero possa aversi sopra $F$ una serie discontinua di sistemi siffatti\Note{1}{s135R-1}{L’esistenza effettiva di una tale serie risulta dalla proprietà di $F_6$ di possedere un’infinità discontinua di trasformazioni birazionali in sè stessa. Queste si lasciano definire in rapporto alle $\infty^1$ quartiche ellittiche $K$ segate dalle quadriche passanti per 4 spigoli $a\,b\,d\,e$ di $T$ che formino un quadrilatero sghembo. Su ciascuna di queste curve si ottiene una trasformazione birazionale, sommando ad un punto $P$ il gruppo virtuale d’ordine zero, differenza delle coppie $G_d - G_e$ sezioni di due spigoli incidenti $d$ ed $e$: dove giova notare che queste coppie $G_d$ e $G_e$ non possono essere equivalenti, nè dar luogo a multipli equivalenti, giacchè ne risulterebbe che le stesse $d$ ed $e$, o i loro multipli riuscirebbero equivalenti, ciò che contraddice al fatto che $d$ ed $e$ hanno un punto a comune. Pertanto la trasformazione definita sopra ogni $K$ del nostro fascio, portante da un punto $P$ al punto $P' = P + G_d - G_e$ non potrà essere ciclica, e così darà luogo ad una serie infinita di potenze, che danno ancora trasformazioni birazionali della superficie in sè stessa.}.

Segue da ciò che la $F_6$, al pari ed in luogo del corrispondente piano doppio con $D_8$ di diramazione, si può assumere come tipo generale delle superficie regolari di genere $p = 0$ e di bigenere $P = 1$, con curva bicanonica d’ordine zero ($P_3 = 0$).

Il problema di costruire la trasformata $F_6$ a partire dal piano doppio con $D_8$ di diramazione, si può risolvere determinando in questo piano una cubica $K_3$ passante per i 5 punti doppi di $D_6$, che tocchi $D_6$ in 4 punti e che sia immagine di una curva ellittica spezzata sopra la superficie $F$ rappresentata dal nostro piano doppio. Che fra le cubiche $K_3$ aggiunte a $D_6$ e quadritangenti ad essa esistano effettivamente delle immagini di curve spezzate, si può dimostrare adoperando il criterio di Comessatti, già più volte richiamato. Si tratta di provare che c’è una $K_3$ quadritangente a $D_6$, i cui punti di contatto stanno sopra un’altra cubica parimenti aggiunta a $D_6$. E per ciò si partirà da una cubica qualunque $K_3$ e si sceglieranno su di essa due punti $P$ e $Q$ aventi lo stesso tangenziale $O$; poi si sceglierà un gruppo di 4 punti $A_1A_2A_3A_4$, sezione di $K_3$ con un’altra cubica $K'_3$ passante per $O$ e tangente in $P$ e $Q$ alla nostra $K_3$; si verifica quindi che vi sono $\infty^5$ curve del 6\textsuperscript{o} ordine $D_6$ passanti doppiamente per $O$ ed aventi in $P$ e $Q$ due tacnodi con le rispettive tangenti tacnodali $p = PO$ e $q = QO$ e tangenti a $K_3$ in $A_1$, $A_2$, $A_3$, $A_4$: al variare della $K_3$ e dei punti che abbiamo scelto sopra di essa per la costruzione precedente, la $D_6$ viene a variare nel sistema completo delle sestiche dotate di due tacnodi e di un punto doppio nel punto d’incontro delle loro tangenti tacnodali $p = PO$ e $q = QO$ e tangenti a $K_3$ in $A_1$, $A_2$, $A_3$, $A_4\Sic{146}$. Si deduce che, data a priori una tale $D_6$, esistono delle cubiche $K_3$ aggiunte e quadritangenti ad essa, \Pg{246}che sono immagini di due curve ellittiche distinte sopra la superficie $F$.

Ciò posto, si considerino su $F$ le curve di genere 2 che hanno per immagine le rette per uno dei due tacnodi di $D_6$, sia per es. per $P$, che possiamo supporre distinto da $O$; sommando a codeste curve di genere due una curva ellittica bisecante corrispondente alla nostra $K_3$ si definirà un sistema lineare $\infty^3$ di genere 4 e grado 6 che conduce a rappresentare la $F$ sopra la sestica $F_6$ che passa doppiamente per gli spigoli d’un tetraedro. Le immagini delle sezioni piane di questa $F_6$ saranno sul piano doppio $\infty^3$ curve del 6\textsuperscript{o} ordine $K_6$, aventi a comune con $D_6$ i punti doppi $O$, $P$, $Q$ e $P'$, $Q'$ infinitamente vicini a questi ultimi; aventi inoltre un punto doppio variabile e 8-tangenti alla $D_6$. \NP{} Il significato della costruzione operata sul piano doppio si può anche spiegare dicendo che: sopra la superficie $F$, che abbiamo riconosciuto contenere un quadrilatero semplice di curve ellittiche isolate, $C_1+C_2+C'_1+C'_2$, esistono altre due curve ellittiche isolate, $C_3$ e $C'_3$ (corrispondenti alla sopra nominata $K_3$), incidenti ai lati del quadrilatero. Tre curve ellittiche a due a due incidenti come $C_1$, $C_2$ e $C_3$, costituiscono una curva di genere 4 appartenente ad un sistema lineare $\infty^3$, che conduce a trasformare $F$ in una $F_6$ dove le dette curve hanno per immagini tre rette doppie, lati d’un trilatero e le loro aggiunte, $C'_1 C'_2 C'_3$, dan luogo del pari a tre rette doppie, spigoli d’un tetraedro di cui fa parte il trilatero, passanti per il vertice opposto alla faccia di esso.

Riassumendo il risultato ottenuto enunceremo il teorema\Note{1}{s136L-1}{F.~\textsc{Enriques}, \textit{Sopra le superficie algebriche di bigenere uno.} Memorie Soc. It. delle Scienze, detta dei XL, 1906.}:

\textit{Le superficie regolari di genere $p=0$ e $P=1$, con curva bicanonica d’ordine zero ---~quali sono caratterizzate dal valore $P_3=0$ del trigenere (o $P_6=1$ del sestigenere)~--- si lasciano trasformare in sestiche $F_6$ passanti doppiamente per gli spigoli d’un tetraedro.}

\textit{Osservazione.} -- Giova osservare alcuni casi particolari notevoli della sestica $F_6$. \NP{} Anzitutto può accadere che i 4 piani del tetraedro, i cui spigoli sono rette doppie di $F_6$, vengano a passare per un punto. Il tetraedro si riduce, quindi, ad un angoloide, il cui vertice diventa quadruplo per $F_6$. Questo caso è stato osservato dal \textsc{Castelnuovo}. Per proiezione del punto quadruplo la $F_6$ viene rappresentata sopra un piano doppio con curva di diramazione $D_{10}$, la quale, con una trasformazione quadratica si lascia ricondurre alla $D_8$ di cui innanzi si è definito il tipo.

\leavevmode \Pg{247}Un’altra degenerazione possibile del tetraedro si ha immaginando che due spigoli opposti diventino rette sghembe infinitamente vicine, ed insieme le coppie di facce per codeste rette vengano pure a coincidere. Si ottiene così una $F_6$ che possiede una retta tripla e una retta doppia, infinitamente vicina sghemba con essa, nonchè altre due rette doppie fra loro sghembe, incidenti alla retta tripla. Questa $F_6$ corrisponde ad un piano doppio, con una curva di diramazione $D_8=p+q+D_6$, dove uno dei tacnodi della $D_6$ è infinitamente vicino al punto doppio $O$.

\Sec{sec.VII.2}{2}{Le superficie con tutti i generi uguali ad 1.}{Le superficie con tutti i generi uguali ad 1}

Abbiamo veduto che le superficie regolari di genere $p=1$, con curva canonica d’ordine zero, sono caratterizzate di fronte ad altre aventi egualmente il genere lineare $p^{(1)}=1$, dall’essere il bigenere $P=1$, anzichè $P>1$. Anche tutti i plurigeneri ulteriori della superficie risultano $P_i=1$.

Assunto come modello una superficie $F$ priva di curve eccezionali, ogni sistema lineare $|C|$ di genere $\pi$, senza punti base sopra di essa, ha il grado $n=2\pi-2$ ed è l’aggiunto di sè stesso, sicchè per un $|C|$ irriducibile la serie caratteristica è la serie canonica.

\textit{Sopra la superficie $F$ $(p=P=1)$ una curva di genere virtuale $\pi\geq0$, irriducibile o riducibile purchè connesssa\Sic{147}, appartiene ad un sistema lineare completo di dimensione $r=\pi$} (cfr.~Cap.~IV, \S~17).

Invece una curva sconnessa appartiene, in generale, ad un sistema lineare di dimensione superiore al suo genere $\pi$; in particolare: \textit{i gruppi di $s$ $(>1)$ curve ellittiche di un fascio, che si trovi sopra $F$, appartengono ad un sistema lineare (riducibile) di genere 1 e di dimensione $s$.} Sono anche sovrabbondanti i sistemi lineari contenenti come parte fissa $\theta$ una curva di genere zero.

Notiamo ancora che: se ad un sistema lineare $|C|$ senza parti fisse, che si trovi sopra $F$, si sommi una curva fissa $\theta$, intersecante in più di un punto le componenti variabili delle $C$, il sistema lineare in generale si amplia. Il solo caso in cui questo ampliamento non ha luogo è quello in cui si sommi ai gruppi di $s$ curve ellittiche d’un fascio una curva di genere zero unisecante tali curve.

Per classificare le nostre superficie di genere 1 $(p=P=1)$, prenderemo in considerazione sopra una data $F$ i sistemi lineari irriducibili di genere minimo $\pi>1$, che ad essa appartengono. Potremo supporre anzitutto che il genere del detto sistema minimo $|C|$ sia $\pi=2$, e poi $\pi=3$, $\pi=4$, \ldots.

L’ipotesi $\pi=2$ porta che il grado del sistema sia $n=2$ e la sua dimensione $r=2$, sicchè la $F$ verrà rappresentata sopra un piano \Pg{248}doppio con sestica di diramazione $D_6$. E di fatto il piano doppio con $D_6$ di diramazione ha il genere \[ p=p_a=p_g=1, \] e il bigenere $P=1$, essendovi su di esso una sola curva canonica d’ordine zero.

Per $\pi=3$ si è condotti alla superficie generale del 4\textsuperscript{o} ordine $F_4$, che ha veramente il genere $p=1$, e possiede una curva canonica d’ordine zero.

Per $\pi=4$ saremo condotti a considerare una superficie $F_6$ di $S_4$, quale si ottiene come intersezione completa di una quadrica $Q_2$ e di una varietà cubica $V_3$. Infatti le $\infty^{14}$ quadriche di $S_4$ segano su $F_6$ il sistema doppio delle sezioni iperpiane, che è di genere
\[ 4+4+6-1=13, \] e quindi anche di dimensione 13; perciò vi è una quadrica $Q_2$ che contiene $F_6$. Similmente si prova che per la $F_6$ passano $\infty^5$ varietà cubiche $V_3$ irriducibili, sicchè la $F_6$ riesce definita come intersezione completa di una $Q_2$ con una $V_3$. D’altronde è chiaro che la superficie intersezione così definita ha come sezioni iperpiane curve canoniche, il cui sisema\Sic{148} lineare risulta pertanto un sistema $\infty^4$ di genere 4, aggiunto di sè stesso, onde segue \[ p=p_a=p_g=1,\qquad P=1. \]

Per $\pi=5$ si è condotti ad una superficie $F_8$ d’ordine 8 di $S_5$, che facilmente si vede essere la superficie base di una rete di quadriche.

È facile prolungare la serie delle superficie di genere 1 che abbiamo costruito per i primi valori di $\pi$, ad es. considerando le intersezioni di quadriche e di varietà razionali a tre dimensioni, a curve sezioni ellittiche. Ma, senza indugiarci su questi esempi, rispondiamo alla questione d’ordine generale che qui si presenta:

\textit{Le superficie regolari di genere $p=1$ e bigenere $P=1$} (superficie dotate di curva canonica d’ordine zero) \textit{si lasciano classificare in base al valore minimo del genere $\pi$ $(>1)$ delle curve irriducibili che ad esse appartengono, e pertanto si distribuiscono in infinite famiglie aventi come tipo superficie $F_n$ d’ordine $n=2\pi-2$, a sezioni canoniche di genere $\pi$, appartenenti allo spazio $S_\pi$.}

\textit{Esistono famiglie di superficie $F_n$ rispondenti a tutti i valori di $\pi=2,\,3,\,4,\,5,\,\ldots\ldotp$, ciascuna famiglia dipendendo esattamente da 19 invarianti proiettivi esprimenti altrettanti moduli di esse rispetto alle trasformazioni birazionali. Superficie corrispondenti a diversi valori di $n$ o di $\pi$ sono generalmente irriducibili per trasformazioni birazionali.}

\leavevmode \Pg{249}L’esistenza effettiva di superficie $F_n$ per tutti i valori interi di $\pi$, o per i valori pari di $n=2\pi-2$, si riconosce osservando che esistono almeno $\infty^{18}$ superficie $F_n$ particolari le quali si ottengono come proiezione di una $F_{n+2}$ dotata di punto doppio. Per dimostrarlo basta osservare che esistono fra le $\infty^{19}$ $F_n$, $\infty^{18}$ $F_n$ particolari che contengono una conica. Per il momento giustifichiamo questa affermazione con un semplice computo di costanti: a priori l’esistenza di un iperpiano quadritangente ad $F_n$ importerà $x-\pi+4$ condizioni, qualora l’esistenza di uno di questi porti di conseguenza l’esistenza di $\infty^x$ iperpiani simili. Ma se la sezione di un iperpiano quadritangente alla $F_n$ si spezzi in una conica e in una residua curva d’ordine $n-2$ (che dovrà avere con la conica 4 punti a comune) l’esistenza dell’anzidetto iperpiano trarrà con sè quella di un sistema $\infty^{\pi-3}$ di iperpiani simili, quali sono gli iperpiani per il piano della conica, e si avrà quindi $x=\pi-3$. Pertanto, avendosi $x-\pi+4=1$, non vi saranno in generale iperpiani quadritangenti ad $F_n$, intersecanti la superficie in una curva spezzata di cui fa parte una conica, e le superficie per cui siffatti iperpiani esistono, cioè le $F_n$ contenenti una conica, dovranno soddisfare ad una condizione.

Ora, partendo da una $F_n$, contenente una conica $C$, si consideri sopra di essa il sistema somma di $C$ e delle sezioni iperpiane; questo sarà un sistema di genere $\pi+1$ e dimensione $\pi+1$, rispetto a cui la $C$ è curva fondamentale; pertanto questo sistema condurrà all’esistenza di una $F_{n+2}$ di $S_{\pi+1}$ a curve sezioni canoniche, dotata di un punto doppio $O$, che risponde a $C$, la quale viene proiettata da $O$ nella $F_n$ da cui siamo partiti, o in una superficie proiettiva ad essa\Note{1}{s137R-1}{Come si vede, il ragionamento precedente viene suggerito dal tentativo di costruire induttivamente le $F_n$ con $n=2\pi-2$ (passando da $\pi$ a $\pi+1$) mediante il procedimento costruttivo dei piani multipli di \textsc{Chisini} (cfr.~V, 10). Ma la questione delicata che s’incontra per quella via (in ordine alla scelta di una conveniente conica sestitangente alla curva di diramazione), si risolve qui coll’uso del teorema di \textsc{Riemann-Roch} per le superficie coi generi uno.}.

Ma la famiglia delle superficie $F_{n+2}$ dotate di punto doppio, dipendendo soltanto da 18 invarianti assoluti, sarà contenuta in una famiglia di $F_{n+2}$ dipendenti da 19 invarianti, e perciò prive in generale di punti doppi.

Invero l’esistenza di questa famiglia più generale di $F_n$, cioè il relativo computo dei moduli, si giustifica (come nel \S~11 del cap.~V) rappresentando la superficie stessa sopra un piano $n$-plo e calcolando la dimensione del sistema di curve (con un dato numero di nodi e di cuspidi) definito dalla curva di diramazione $C$. Qui, trattandosi di una $F_n$ dotata di punto doppio, la $C$ avrà un punto doppio da \Pg{250}ritenere virtualmente inesistente, che a priori si comprende debba scomparire per la curva più generale del sistema sopra indicato.

Tuttavia le nostre affermazioni danno origine a qualche dubbio critico d’ordine delicato. Occorre provare che:

1\textsuperscript{o}) le $F_n$ le quali (secondo il \S~11 Cap.~V) posseggono 19 moduli almeno, posseggono 19 moduli e non più; \NP{} 2\textsuperscript{o}) le $F_n$ (o le $F_{n+2}$) contenenti una conica posseggono effettivamente 18 moduli e non più, cioè che la condizione richiesta per il possesso della conica non è identicamente soddisfatta per la $F_n$ più generale della sua famiglia.

Queste due affermazioni si giustificano in base al computo degli invarianti proiettivi che spettano ad una superficie razionale a curve sezioni canoniche di genere $\pi$, dotata di punto triplo, appartenente allo spazio $S_\pi$. Tali superficie si lasciano rappresentare sul piano mediante un sistema lineare $\infty^\pi$, di genere $\pi$ e di grado $2\pi-2$, possedente una cubica fondamentale, su cui debbono trovarsi 12 punti base del sistema costituenti un $G_{12}$\Note{1}{s138L-1}{Il teorema a cui qui facciamo appello trovasi in P.~\textsc{Du Val}, \textit{\Lang{english}{On rational surfaces whose prime sections are canonical curves.}} (Proc. of the Math. Society of London, 1932). Esso si trova anche virtualmente stabilito nella esposizione di \textsc{Enriques-Conforto}, \textit{Le superficie razionali}, Libro I, \S~41, pag.~184 e \S~46, pag.~220. In questo ultimo luogo (cfr. anche \S~46, pag.~223) si dimostra che un sistema lineare $|C|$ si può trasformare in guisa che non possegga curve fondamentali staccantisi dal sistema aggiunto, ovvero in un sistema lineare costituito da curve di un certo ordine $n$ dotato di due punti base di molteplicità $r$ ed $s$, con $n=r+s$; o invece di curve di un certo ordine $n$, con punto base $(n-r)$-plo, ed altri punti base $r$-pli ad esso infinitamente vicini in direzioni distinte. In questi ultimi due casi il sistema $|C|$, supposto di genere $\pi$, ha il grado $n>2\pi-2$; perciò i sistemi $|C|$ a serie caratteristica canonica ricadono tutti nell’enunciato di pag.~184.}; si hanno perciò esattamente 12 invarianti assoluti, in corrispondenza agli 11 punti indipendenti del $G_{12}$, e all’invariante assoluto della cubica. Siccome l’imposizione di un punto triplo ad una superficie $F_n$, importa 6\Sic{149} condizioni (e non più) si deduce che le $F_n$ di $S_\pi$ non possono formare una famiglia dipendente da più che 19 moduli. La stessa considerazione mostra che le $F_{n+2}$ generali, dipendenti da 19 invarianti, non possono possedere un punto doppio, chè, imponendo a questo punto di diventare triplo, si viene ad assoggettare la superficie a 6 condizioni e non più. Da ciò segue anche che le $F_n$ possedenti una conica, derivando dalla proiezione di una $F_{n+2}$ con punto doppio, dipendono da 18 e non da 19 moduli. \NP{} Resta da giustificare l’affermazione che le superficie $F_n$ $(n=2\pi-2)$ rispondenti a diversi valori di $\pi$ $(>1)$, sono generalmente irriducibili. Ciò può farsi induttivamente in base ad un semplice \Pg{251}computo di costanti, come quello di cui ci siano\Sic{150} valsi innanzi per mostrare che una $F_n$ non possiede in generale una conica. Con un simile computo si riconosce invero che «\,\textit{sopra una superficie $F_n$ di $S_\pi$} (corrispondente al minimo valore $\pi$ del genere delle curve che ad essa appartengono) \textit{non vi sono in generale altri sistemi lineari di curve che il sistema delle sezioni iperpiane e i suoi multipli}\,». \NP{} Anzitutto si domanda se fra gli $\infty^\pi$ iperpiani di $S_\pi$ possono aversi degli iperpiani $m$-tangenti ad $F_n$ tali che le loro sezioni con $F_n$ risultino spezzate in due curve di generi $\pi_1$ e $\pi_2$, con $m$ punti comuni: $\pi=\pi_1+\pi_2+m-1$. Se esiste un iperpiano siffatto, ne esistono $\infty^x$, con $x=\pi_1+\pi_2$; per ciò il numero dei parametri da cui dipendono gli iperpiani cercati sarà $\pi-m-x=-1$: vuol dire che le $F_n$ possedenti siffatte curve spezzate sono soggette ad una condizione. In modo simile si riconosce che la sezione di una $F_n$ con una ipersuperficie di un certo ordine qualsiasi non potrà in generale spezzarsi se non in due curve che siano alla loro volta intersezione completa di due ipersuperficie; in quest’ultimo caso il computo di costanti dà ancora una condizione da soddisfare per la superficie $F_n$, ma è ovvio che tale condizione risulta qui come conseguenza del fatto che la $F_n$ contiene il sistema delle sezioni iperpiane, e perciò viene identicamente soddisfatta.

Ora è necessario avvertire che, come già si è detto innanzi (trattando delle $F_n$ che contengono una conica), il risultato a cui conduce il nostro computo di costanti lascia sussistere un dubbio che già toglie valore alla dimostrazione di Noether che la superficie del 4\textsuperscript{o} ordine dello spazio ordinario contiene in generale soltanto curve intersezioni complete.

Tuttavia la cosa può essere stabilita rigorosamente ed anche semplicemente, sulla base del principio di continuità, riducendo una $F_n$ al caso limite della superficie razionale dotata di punto triplo. Ci limiteremo ad indicare, in breve, come possa svolgersi questa dimostrazione nel caso elementare del teorema di Noether sulle superficie del 4\textsuperscript{o} ordine: l’estensione del ragionamento alle $F_n$ di genere uno non presenta difficoltà.

Qui dunque si fa variare per continuità una superficie quartica $F_4$, finchè si riduca ad un generale monoide $\Phi_4$ possedente un punto triplo $O$: il monoide, che contiene 12 rette $a_1a_2a_3\ldots\ldotp a_{12}$ per $O$, si lascia rappresentare sul piano, per proiezione da $O$, mediante un sistema lineare di curve del 4\textsuperscript{o} ordine $C_4$ passanti per i 12 punti base $A_1 A_2\ldots\ldotp A_{12}$ tracce delle rette $a_i$: i quali appartengono ad una cubica fondamentale $C_3$ di genere uno.

La dimostrazione che ci proponiamo di svolgere mira a stabilire che: mentre la $F_4$ tende per continuità al monoide generale $\Phi_4$, un sistema lineare irriducibile completo, di curve $C$, tracciate su \Pg{252}$F_4$, si riduce al limite ad un sistema lineare di curve $\overline{C}$, intersezioni complete di $\Phi_4$ con superficie d’un certo ordine $d$, che non ne contengono il punto triplo $O$. Allora, designando con $\pi$ il genere delle $\overline{C}$, e quindi anche delle $C$, ed essendo perciò $2\pi-2$ il grado e $\pi$ la dimensione di $|C|$, resulterà che le dette $C$ su $F_4$ debbono avere $2\pi-2$ punti comuni colle intersezioni delle superficie $F_d$ d’ordine $d$, le quali sono egualmente di genere $\pi$ e di grado $2\pi-2$; siccome una $C$ non può contenere una serie $g_{2\pi-2}$ di dimensione $\pi$, si deduce che il sistema $|C|$ su $F_4$ coincide col sistema lineare delle intersezioni complete delle $F_d$.

Per sviluppare la dimostrazione così indicata, osserviamo che, quando la $F_4$ si riduce per continuità a $\Phi_4$, a priori un sistema $|C|$ di genere $\pi$ e grado $2\pi-2$, appartenente ad $F_4$, si ridurrà ad un sistema $\infty^\pi$ di curve limiti \textit{connesse} formate dalle intersezioni di $\Phi_4$ con superficie passanti per $O$ un certo numero di volte, aumentate delle rette $a_i$, contate rispettivamente $h_i$ volte $(h_i\geq0)$ e dall’intorno di $O$ contato $s$ $(\geq0)$ volte. Quindi le immagini di tali curve sul piano rappresentativo di $\Phi_4$ saranno, a priori, curve d’un certo ordine $n$, appartenenti ad un sistema lineare completo
\[ |C_n|=C_m(A_1^{r_1} A_2^{r_2}\ldots A_{12}^{r_{12}})+sC_3+\Sigma h_iA_i, \] dove le $C_m$ (d’ordine $m\leq n$) appartengono ad un sistema lineare irriducibile $\infty^\pi$. E siccome le $C_m\Sic{151}$ hanno il genere $\pi$ e il grado $2\pi-2$, sarà
\[ \begin{aligned} n^2-\Sigma(r_i+s-h_i)^2&=2\pi-2\\ n(n-3)-\Sigma(r_i+s-h_i)(r_i+s-h_i-1)&=2\pi-2, \end{aligned} \] e quindi
\[ 3n=\Sigma(r_i+s-h_i): \]

Ciò significa che per il sistema $|C_n|$ la cubica $C_3$ è \textit{virtualmente fondamentale}, cioè avente zero intersezioni con le $C_n$.

Conviene discutere anzitutto l’ipotesi:

1) la $C_3$ è anche effettivamente fondamentale per il sistema completo $|C_m|$, cioè \[ |C_n|=|C_m|,\qquad s=0,\qquad h_i=0. \]

In questa ipotesi dimostriamo facilmente che $|C_n|$ è un multiplo del sistema $C_4$ $(A_1A_2\ldots\ldotp A_{12})$ e perciò il corrispondente sistema su $\Phi_4$ è costituito dalle intersezioni complete di questo monoide colle superficie $F_d$ d’ordine $d=\dfrac{n}{4}$.

Infatti, designando con $G$ il gruppo sezione della cubica ellittica \Pg{253}$C_3$ con una retta, avremo su questa le seguenti equivalenze:
\[ \begin{aligned} \Sigma r_iA_i&\equiv nG\\ \Sigma A_i&\equiv4G; \end{aligned} \] moltiplicando la seconda relazione per $r_1$ e sottraendo la prima si trova:
\[ \mathop{\Sigma}\limits_{i=2}^{i=12}(r_i-r_1)A_i\equiv(n-4r_1)G\,; \] ma quest’ultima relazione non può sussistere, essendo arbitrariamente scelto il gruppo degli 11 punti $A_2A_3\ldots\ldotp A_{12}$, se non è $n=4r_1$ e
\[ r_1=r_2=\ldots\ldotp=r_{12}=r; \] di modo che le $C_n$ sono curve d’ordine $4r$ appartenenti al sistema $|rC_4|$, \Qed{c. d. d.}

Se, invece, l’ipotesi 1) non è soddisfatta, avremo due possibilità che si tratta di escludere.

2) Anzitutto che delle $C_n$ non faccia parte la $C_3$, ma soltanto l’intorno di qualche punto $A_i$:
\[ s=0,\qquad h_i>0. \]

Ora se la $C_3$ è fondamentale per $|C_m|$, questo sistema lineare irriducibile è un multiplo, secondo un certo numero $r=r_1=r_2=\ldots\ldotp=r_{12}$ di $C$, e ---~se non deve ampliarsi quando gli si sommino gli intorni dei punti $A_i$~--- bisogna che il punto sommando sia uno solo, per esempio $A_1$, e che abbia per $C_m$ la molteplicità 1, quindi $r=1$. Ma è ovvio che una curva $C$ passante per i 12 punti $A$, sommata ad uno di questi, non può presentarsi come limite di una curva tracciata sopra $F_4$, quando questa superficie si riduca al monoide $\Phi_4$. \NP{} Se, invece, si suppone che la $C_3$ non sia fondamentale per $|C_m|$, questo sistema lineare è regolare (e non sovrabbondante), quindi esso si amplia sempre se gli si sommi l’intorno di qualche punto $A_i$. E ciò va contro l’ipotesi che il $|C_n|$ sia completo.

3) Finalmente conviene discutere l’ipotesi che la cubica $C_3$ compaia un certo numero $s>0$ di volte come parte fissa delle $C_n$. In questo caso il $|C_m|$, che non possiede la $C_3$ come curva fondamentale, è regolare, e quindi si amplia se gli si sommi l’intorno di un punto $A_i$ che non sia punto base per esso: così potranno figurare tra i punti costituenti la somma $\Sigma h_iA_i$, soltanto un certo numero $t$ di punti $A_i$ e ciascuno $h_i\leq s$ volte. Designando con $l=C_mC_3$ \Pg{254}il numero delle intersezioni variabili di una $C_m$ colla cubica $C_3$, si avrà ora
\[ l+ts-3s\geq0. \]

Quindi si sarà condotti a distinguere due casi a priori possibili: o $l+t\geq4$, dalla quale diseguaglianza segue l’ampliarsi del sistema lineare $C_m+C_3+\Sigma A_i$; ovvero $l+t<4$, che porta $s\leq1$; in quest’ultimo caso la dimensione di $|C_m|$ resulterebbe inferiore di 1 al genere di $|C_n|$: e perciò non potrebbe $|C_n|$ essere il sistema limite di un sistema lineare appartenente alla $F_4$, la cui dimensione eguaglia il genere.

Escluse così le ipotesi 2) e 3) resta soltanto l’ipotesi 1) da cui, come abbiam detto, si trae che le curve appartenenti ad una generale $F$ sono soltanto le intersezioni complete di questa con altre superficie d’ordine $d=1,\,2,\,\ldots$.

\textit{Osservazione.} -- Come si è detto il ragionamento che precede si estende al caso delle superficie $F$ di genere 1. Tuttavia si arriva così a riconoscere, non già che tutte le curve appartenenti ad una $F$ generale con 19 moduli sono intersezioni di essa con ipersuperficie, bensì che tutte queste curve e in particolare le sezioni iperpiane di $F$, ove non siano le curve irriducibili di genere minimo appartenenti ad $F$, costituiscono sistemi multipli d’un medesimo sistema di curve di genere $\varrho$ e di grado $\nu$; si avrà dunque
\[ n=s\nu=2\pi-2=s(2\varrho-2). \]

Viceversa, risalendo da una superficie razionale con punto triplo ad una superficie di genere uno a sezioni iperpiane canoniche, si riconosce (almeno induttivamente) che quando
\[ n=s\nu\qquad \text{e}\qquad 2\pi-2=s(2\varrho-2), \] esistono almeno due famiglie di superficie $F_n$ di genere 1: una superficie multipla $s$-pla ed una superficie semplice, l’una e l’altra dipendenti da 19 moduli e fra loro irriducibili.

\Sec{sec.VII.3}{3}{Notizia storica.}{Notizia storica}

I primi esempi di superficie $F_n$ di genere 1 contenenti lo stesso numero di moduli delle superficie del 4\textsuperscript{o} ordine, e ad esse irriducibili, sono stati indicati da \textsc{Castelnuovo}\Note{1}{s140L-1}{Cfr.~F.~\textsc{Enriques}, \textit{Ricerche ecc.}, III, 6.} (1893). Nel 1896, \textsc{Enriques}\Note{2}{s140L-2}{F.~\textsc{Enriques}, \textit{Sui piani doppi di genere uno.} Memorie della Soc. It. d. Scienze (detta dei XL), 1896.} caratterizzava, dal punto di vista delle trasformazioni birazionali, la famiglia di queste superficie regolari di genere 1 con curva \Pg{255}canonica d’ordine zero, mediante il valore del bigenere $P=1$. Più tardi \textsc{Enriques}\Note{1}{s140R-1}{F.~\textsc{Enriques}, \textit{Le superficie di genere uno}, Rendic. Acc. di Bologna, 1908.} e \textsc{Severi}\Note{2}{s140R-2}{F.~\textsc{Severi}, \textit{Le superficie algebriche con curva canonica d’ordine zero.} Atti Ist. Veneto (vol.~LXV, 2), 1909.}, indipendentemente l’uno dall’altro, riuscivano a dimostrare l’esistenza di famiglie di superficie $F_n$ di $S_\pi$, d’ordine pari $n=2\pi-2$, per tutti i valori di $\pi$. L’uno e l’altro prendevano come punto di partenza il computo dei moduli fatto da \textsc{Enriques} (1908 Cfr.~Cap.~V, \S~11). Poichè le $F_n$ dipendono da 19 moduli (almeno), l’esistenza di una famiglia di $F_n$ con tanti moduli, risulta per \textsc{Enriques} dal fatto che si hanno particolari $F_n$, iperellittiche, con 3 moduli, dotate di 16 punti doppi: di qui anche si argomenta che il numero dei moduli appartenenti alle $F_n$ dovrà essere 19 e non superiore; la prova di ciò richiede di stabilire che il possesso di 16 punti doppi caratterizza le $F_n$ iperellittiche, siccome è noto accadere per $n=4$ (superficie di Kummer).

\textsc{Severi} riconosce per via algebrico-geometrica l’esistenza delle $F_n$ $(n=2\pi-2)$ per qualsiasi valore di $\pi$, costruendo le $F_n$ particolari con 4 punti doppi, che si ottengono come trasformate di quartiche $F_4$ possedenti 4 curve di genere (effettivo e virtuale) zero, senza punti comuni. Ammettendo che il possesso di tali curve dia luogo per le $F_4$ a 4 condizioni indipendenti (ciò che implica il teorema di Noether che «\,le curve appartenenti ad una $F_4$ generale sono intersezioni complete\,» e qualcosa di più), ne deduce che le $F_n$ generali non possono contenere più di 19 moduli, e quindi dipendono esattamente da 19 moduli.

Qui è opportuno notare che la costruzione di $F_n$ si può fare a partire da quartiche o da altre superficie particolari coi generi uno, in molti modi diversi, che richiedono però qualche attenzione come è accennato nelle «\,Lezioni\,» di Enriques-Campedelli (pag.~311). Per esempio si ottengono $F_n$ con $n=2\pi-2$, dove $\pi$ è della forma $\pi=2+3s$, a partire da un piano doppio con sestica di diramazione che sia l’inviluppo di una serie $\infty^1$ di cubiche: all’uopo basta sommare alle curve $C$, curve di genere due, immagini delle rette del piano, $s$ curve ellittiche $K$, immagini delle dette cubiche, costruendo così il sistema $C+sK$, che è appunto di genere $\pi=2+3s$\Note{3}{s140R-3}{Se $\pi$ è della forma $\pi=3+3s$, si procederà similmente a partire da una $F_4$ contenente una retta; e se $\pi=4+3s$, si partirà invece da una $F_6$ particolare contenente una cubica piana.}.

Siccome si parte da particolari superficie aventi esattamente 18 moduli ed a queste rispondono tutte le $F_n$ contenenti una cubica piana, e perciò soggette ad \textit{una} condizione (e non più), si deduce così che le $F_n$ dipendono proprio da 19 moduli, e non da più.

\leavevmode \Pg{256}Frattanto le questioni di cui si discorre sono state chiarite da \textsc{A.~Franchetta}\Note{1}{s141L-1}{\textsc{A.~Franchetta}, «\,\textit{Sulle superficie regolari di genere uno con curva canonica d’ordine zero}\,». Istituto Lombardo, 1942.}, nel modo che abbiamo esposto nel testo. L’autore avendo cercato di collegare la dimostrazione dell’esistenza della serie infinita delle $F_n$ al teorema d’esistenza di Chisini, è condotto a dare a codesta dimostrazione la forma più semplice, passando dalle $F_n$ particolari contenenti una conica alle $F_{n+2}$. \textsc{Franchetta} dimostra poi che le $F_n$ (per un dato valore di $n$) non possono dipendere da più che 19 moduli, ricorrendo alle $F_n$ razionali con un punto triplo: appunto come si è veduto innanzi.

Che le $F_n$, corrispondenti a valori diversi di $n$, siano generalmente irriducibili per trasformazioni birazionali dipende, come abbiam detto, dal teorema che «\,sopra una $F_n$ generale non si hanno altre curve che intersezioni complete con ipersuperficie\,». Del fatto così enunciato si acquista facilmente la nozione in base al teorema di Noether, concernente le quartiche $F_4$, ed al computo di costanti su cui esso si fonda. Ma con ciò non si ha ancora una dimostrazione rigorosa. \textsc{Enriques} e \textsc{Severi} hanno pensato che una tale dimostrazione potrebbe darsi (per $n\geq 4$) facendo ridurre per continuità una $F_n$ generale ad una $F_n$ iperellittica, con moduli generici, valendosi della proprietà, che si riconosce per via trascendente\Note{2}{s141L-2}{\textsc{Enriques} e \textsc{Severi}, \textit{\Lang{french}{Mémoire sur les surfaces hyperelliptiques.}} Acta Math., vol.~XXXII, n.~27.}, che, su di esse, non vi sono altre curve se non le intersezioni complete con ipersuperficie e le curve di contatto con ipersuperficie tangenti. E \textsc{Severi} ha realizzato questo disegno, in modo elegante (resta nel suo discorso una piccola lacuna cui si supplisce facilmente). La dimostrazione algebrico-geometrica che qui si è porta, riducendosi al caso limite delle $F_n$ razionali con punto triplo, appartiene a \textsc{A.~Franchetta}, nella sua nota già innanzi citata.

Qui daremo qualche indicazione bibliografica intorno alle varie dimostrazioni del teorema di Noether su le superficie del 4\textsuperscript{o} ordine e su le superficie generali d’ordine superiore.

\textsc{M.~Noether}, «\,\Lang{ngerman}{Zur Grundlegung der algebraischen Raumcurven}\,». Abhandlungen der Akademie der Wissenschaften, Berlin, 1883.

\textsc{K. Rohn}, «\,\Lang{ngerman}{Die Raumcurven auf der\Sic{152} Flaechen vierter Ordnung}\,». Berichten der koenigl. Saechs. Gesellschaft der Wissenschaften, Leipzig, 1897. \NP{} \textsc{F.~Severi}, «\,Le superficie algebriche con curva canonica d’ordine zero\,». Atti Ist. Veneto (LXV, 2), 1909.

\textsc{G.~Fano}, «\,Sulle varietà algebriche che sono intersezioni complete di più forme\,». R. Acc. di Torino, vol.~XLIV, 1909.

\leavevmode \Pg{257}\textsc{S.~Lefschetz}, «\,On certain numerical Invariants of algebraics\Sic{153} Varieties. (Trans. of Am. Math. Society, vol.~22, 1921); «\,\Lang{english}{Concerning Noether’s theorem on curves traced on non singular surfaces}\,». Bull. Am. Math. Society, vol 29, 1923. \NP{} \textsc{A.~Franchetta}, «\,Sulle superficie regolari di genere uno con curva canonica d’ordine zero\,». Istituto lombardo, 18 giugno 1942.

\textsc{B.~D’Orgeval}, «\,\Lang{french}{Sur les surfaces algébriques dont tous les genres sont 1}\,». Gauthier-Villars, Paris, 1945.

A chi persegua una classificazione completa delle superficie coi generi 1, si presenta ora una nuova domanda, cioè se le superficie $F_n$ con $n=2\pi-2$, a curve sezioni canoniche in un $S_\pi$, formino, entro questo spazio, una sola famiglia, ovvero più famiglie diverse, ciascuna dipendente da 19 invarianti assoluti o moduli. A questo proposito, d’accordo coll’osservazione finale del paragrafo precedente, si può notare che già nello spazio $S_5$ si hanno 2 tipi di $F_8$, cioè la superficie semplice $F_8$ intersezione di tre quadriche, e la superficie di Veronese $F_4$ doppia, con curva di diramazione d’ordine 12, che è la trasformata di un piano doppio con sestica di diramazione. Analogamente si trovano nello spazio $S_9$ due tipi irriducibili di $F_{16}$, una delle quali si deduce da una superficie del 4\textsuperscript{o} ordine dello $S_3$. Di qui si è condotti a riconoscere in $S_6$ due tipi di $F_{10}$ particolari dotate di punto doppio, che da questo punto vengano proiettate rispettivamente nella $F_8$ e nella $F_4$ doppia sopra indicata. Ma \textsc{P. du Val}\Note{1}{s141R-1}{\textsc{P. du Val}, \textit{Superficie di genere uno che non sono base per un sistema di quadriche} e \textit{Osservazioni sulle superficie di genere uno che non sono base per un sistema di quadriche.} Rend. R. Acc. dei Lincei, febbraio-marzo, 1932.} ha mostrato che queste due $F_{10}$ appartengono ad una medesima famiglia di $F_{10}$ generali, senza punti doppi; e questo in accordo con il risultato generale stabilito da \textsc{B. d’Orgeval}, nel suo volume già citato, il quale appunto ha dimostrato che le superficie a curve sezioni canoniche dello $S_\pi$ formano una sola famiglia.

\Sec{sec.VII.4}{4}{Superficie di genere lineare $p^{(1)}=1$ con $P>1$.}{Superficie di genere lineare p⁽¹⁾=1 con P>1}

Si abbia una superficie $F$, di genere lineare (assoluto) $p^{(1)}=1$ e di genere superficiale $p>1$. Le sue $\infty^{p-1}$ curve canoniche $K$ debbono formare un sistema lineare di curve ellittiche, di grado $p^{(1)}-1=0$, che sarà dunque composto colle curve ellittiche d’un fascio (senza punti base). Lo stesso può dirsi delle curve bicanoniche o $i$-canoniche di $F$, che debbono formare un sistema lineare di genere
\[ \frac{i(i+1)}{2}(p^{(1)}-1)+1=1, \] \Pg{258}e di grado
\[ i^2(p^{(1)}-1)=0. \]

Dunque: \textit{le curve canoniche o pluricanoniche d’una superficie di genere lineare $p^{(1)}=1$ sono in generale riducibili, componendosi colle curve ellittiche d’un fascio.}

L’esistenza d’un fascio di curve ellittiche, e d’un fascio lineare per le superficie regolari, deriva quindi come conseguenza dall’essere il $p^{(1)}=1$, ogni qualvolta il genere della superficie sia $p>1$ o uno dei suoi plurigeneri $P_i$ risulti
\[ P_i>1. \]

Ma questa diseguaglianza sussisterà sempre per le superficie regolari, non razionali, che posseggano qualche curva canonica o bicanonica d’ordine maggiore di zero, giacchè in tale ipotesi si è visto (Cap.~VI, \S\ 2) che è per $p>1\Sic{154}$
\[ P\geq 2, \] e per $p=0$:
\[ P\geq 1,\qquad P_6\geq 2. \]

Siccome, d’altra parte, si è pur trovato che le superficie per cui $p=0$ e $P=1$, con curva bicanonica d’ordine zero ($P_6=1$), posseggono sempre dei fasci lineari di curve ellittiche, così è lecito affermare che:

\textit{Le superficie regolari (non razionali), di genere lineare (assoluto) $p^{(1)}=1$, posseggono un fascio lineare di curve ellittiche, ad eccezione di quelle che han tutti i generi eguali ad $1$} (superficie $F_n$ con $n=2\pi-2$, a sezioni canoniche in $S_\pi$ caratterizzate da $p=P=1$). \NP{} Per classificare le superficie $F$ di genere lineare $p^{(1)}=1$, con $P>1$, contenenti un fascio lineare di curve ellittiche $C$, conviene rilevare anzitutto che ad esse appartengono \textit{due caratteri invarianti}, suscettibili di assumere \textit{valori interi arbitrarii}, cioè:

1) il genere $p$ ($=p_a$) che è definito dal numero $S$ delle curve $C$ del fascio dotate di punto doppio, avendosi l’invariante di Zeuthen-Segre $I=S-4=12p+8\ (=12p_a-p^{(1)}+9)$,

2) e il \textit{determinante} $d$, che si definisce come il minimo numero di punti determinabile razionalmente sopra una $C$, in funzione del parametro da cui la $C$ stessa dipende.

Per comprendere il significato di quest’ultimo carattere conviene ricordare che in generale sopra una curva ellittica $C$ d’ordine $n$, del piano o d’un qualunque spazio $S_r$, non si possono costruire \textit{razionalmente} (in funzione dei coefficienti della sua equazione) altre serie che i multipli della $g_n$, segata dalle rette del piano o dagli iperpiani dello $S_r$. E così non è possibile in generale abbassare l’ordine \Pg{259}$n$ di una $C$ ellittica variabile operando razionalmente sui parametri da cui dipende la variazione di essa\Note{1}{s142R-1}{Cfr.~\textsc{F.~Enriques}, \textit{Sulle superficie algebriche con un fascio di curve ellittiche.} Rendic. Acc. Lincei, 1912. In questa nota la deduzione del n.~3 è infirmata da un errore di calcolo. Cfr. pure \textsc{Enriques-Chisini}, \textit{Lezioni}, vol.~III, pag.~345.}.

Pertanto una serie $\infty^1$ di curve ellittiche $C$, d’ordine $n$, assunta nello spazio, formerà in generale una superficie $F$ con un fascio di $C$ la quale non sarà suscettibile di trasformazione che abbassi l’ordine delle $C$.

Ora possiam dire che: le superficie $F$, con un fascio di curve ellittiche $C$, di \textit{determinante} $d>1$ si possono trasformare in guisa che le $C$ diventino \textit{curve d’ordine} $d$, e così ---~nell’ipotesi della regolarità~--- in superficie $F_m$ d’un certo ordine $m$, dello spazio ordinario, con retta $(m-d)$-pla (per $d=2$ in piani doppi); e non è possibile una trasformazione di queste che abbassi l’ordine delle $C$.

Per giustificare l’asserto si noti che ---~a tenore della definizione~--- la $F$ conterrà una curva $L$ $d$-secante le curve $C$, e non altre curve che seghino le $C$ in un numero minore di punti. Ora, sommando una $C$ alla $L$, se ne aumenterà il grado di $2d$ e il genere di $d$, sicchè la dimensione di $|L+C|$ data dal teorema di Riemann-Roch, crescerà su quella di $|L|$ di $2d>d>1$\Sic{155}, e quindi le curve $L+C$, $L+2C$, $\Dots\ L+sC$, saran contenute in più ampi sistemi lineari irriducibili, $d$-secanti le $C$. Per $d=2$ si ottiene un piano doppio, con una certa curva di diramazione $D_{2n}$, su cui le $C$ vengono rappresentate dalle rette per un punto $(2n-4)$-plo di $D_{2n}$. \NP{} Per approfondire lo studio delle nostre superficie di genere lineare $p^{(1)}=1$ (superficie regolari, non razionali, con $P>p\geq 1$), conviene studiare in particolare quelle di \textit{determinante} $d=1$.

Una superficie $F$ di questa famiglia contiene un fascio lineare di curve ellittiche $C$ ed una \textit{curva $\theta$ unisecante} le $C$. Mercè un sistema lineare $\infty^3$ contenuto in $|3\theta+sC|$ si può trasformare $F$ in una superficie $F_m$, d’un certo ordine $m$, su cui le $C$ siano cubiche segate dai piani per una retta $(m-3)$-pla $a$; queste $C$, variabili nel fascio delle dette sezioni piane, avranno un flesso razionalmente distinto, che si può supporre fisso, in un punto $A$ $(m-2)$-plo per $F_m$, su $a$; e si può anche supporre che $a$ sia la relativa tangente d’inflessione delle $C$. Quindi la $F_m$ si rappresenta, per proiezione da $A$, su un piano doppio con curva di diramazione $D_{2n}$, d’un certo ordine pari $2n$, dotata d’un punto $(2n-3)$-plo $O$ (traccia di $a$). La $D_{2n}$, potrà avere altri punti singolari abbassanti il genere del piano doppio: punti 4-pli o punti $[3,3]$. Ma la presenza di tali singolarità permette in generale di abbassare l’ordine di $D_{2n}$ con trasformazioni quadratiche \Pg{260}del piano. Se si vuole che la $D_{2n}$ \textit{sia d’ordine minimo}, si deve ammettere che essa appartenga ad uno dei due tipi seguenti:

I) $D_{2n}$ con un punto $O$ $(2n-3)$-plo, senza altre singolarità influenti sul genere; e

II) $D_{2n}$ con un punto $O$ $(2n-3)$-plo e un punto $B$ 4-plo, formata della retta $OB$ e di una $D_{2n-1}$ con $O$ $(2n-4)$-plo e $B$ 3-plo.

I piani doppi del tipo I sono di genere
\[ p=n-2, \] avendosi $\infty^{p-1}$ curve canoniche rappresentate dai gruppi di $p-1$ rette per $O$. Le curve $i$-canoniche sono date dai gruppi di $i(p-1)$ rette per $O$, quindi
\[ P_i=i(p-1)+1. \]

Per i piani doppi del tipo II, si hanno $\infty^{n-4}$ curve canoniche rappresentate dai gruppi di $p-1=n-4$ rette per $O$, cui si aggiunge la retta di diramazione eccezionale\Note{1}{s143L-1}{Sulla retta $OP\Sic{156}$ vi sono tre punti singolari di $D_{2n}$, cioè $P$, $O$ e il punto infinitamente vicino ad $O$, quindi il grado della retta di diramazione sul piano, è $-2$, e la curva corrispondente sulla superficie si compone di due curve di grado $-1$ (e di genere 0).}, quindi il genere \[ p=n-3. \]

Similmente lo $i$-genere vale
\[ P_i=i(p-1)+1. \]

Concludiamo intanto:

\textit{Le superficie $F$ di genere lineare assoluto $p^{(1)}=1$ e di determinante $d=1$, con $P\geq 1$, si lasciano rappresentare su piani doppi del tipo I,} con curva di diramazione $D_{2n}$ dotata d’un punto $O$ $(2n-3)$-plo, \textit{ovvero del tipo II,} cioè con $D_{2n}$ di diramazione dotata d’un punto $O$ $(2n-3)$-plo e fuori di esso un punto 4-plo $B$: codesti piani doppi danno luogo a tante famiglie distinte secondo i valori del genere, che è pel tipo I:
\[ p=n-2 \] e pel tipo II
\[ p=n-3, \] e per esse è sempre
\[ P_i=i(p-1)+1. \]

Ogni famiglia delle nostre $F^1$ contiene infinite classi di superficie birazionalmente distinte, ciascuna delle quali è caratterizzata da \Pg{261}un certo numero di parametri o moduli, che è facile valutare. La $D_{2n}$ del tipo I per cui sia fissato il punto $(2n-3)$-plo $O$, dipende da
\[ \frac{2n(2n+3)}{2}-\frac{(2n-3)(2n-2)}{2}=8n-3 \] parametri, e ---~poichè vi sono $\infty^6$ omografie che lascian fermo il punto $O$~--- possiede
\[ 8n-9 \] invarianti assoluti. Così le $F^1$ \textit{del tipo I}, per ogni valore del genere $p=n-2$ dipendono da
\[ 8p+7 \] moduli.

Inoltre le $D_{2n}$ con $O$ $(2n-3)$-plo e $B$ 4-plo dipendono da
\[ 8n-13 \] parametri e possiedono
\[ 8n-13-6=8n-19 \] invarianti rispetto alle $\infty^6$ trasformazioni quadratiche che mutano in sè i due fasci di rette $O$ e $B$. Quindi, essendo $p=n-3$, si hanno
\[ 8p+5 \] moduli.

Questi risultati contraddicono, a prima vista, ciò che si è stabilito nel \S\ 11 del Cap.~V, che, in generale, una classe di superficie regolari di generi $p$ e $p^{(1)}$ dipende da almeno
\[ 9p-2p^{(1)}+12 \] moduli; poichè per $p^{(1)}=1$ si ha
\[ 9p-2p^{(1)}+12=9p+10 \] che supera $8p+7$ e $8p+5$.

Ma la spiegazione del paradosso sta in ciò, che \textit{le superficie $F^1$ di genere lineare $p^{(1)}=1$ e di determinante $1$, con $P>1$, di un dato genere $p$, rientrano in famiglie $F^2$, di determinante $2$, aventi lo stesso genere $p$.}

Infatti il piano doppio del tipo I rientra come caso particolare nel piano doppio $\mathrm{I}'$ con $D_{2n}$ di diramazione dotata d’un punto $(2n-4)$-plo $O$, che è egualmente di genere
\[ p=n-2, \] e dipende da
\[ 10n-12 \] invarianti, ossia da
\[ 10p+8 \] \Pg{262}moduli; e per
\[ n\geq 4,\qquad p>1, \] questo numero riesce sempre
\[ \geq 9p+10\qquad (=9p-2p^{(1)}+12). \]

Similmente il piano doppio del tipo II rientra, come caso particolare, in quello $\mathrm{II}'$ con $D_{2n}$ di diramazione dotata d’un punto $(2n-4)$-plo $O$ e d’un punto 4-plo $B$, che è egualmente di genere
\[ p=n-3 \] e dipende da
\[ 10n-22 \] invarianti rispetto ad $\infty^6$ trasformazioni quadratiche, ossia da
\[ 10p+8 \] moduli.

Se ora, dopo avere discorso delle superficie $F^1$ di genere lineare $p^{(1)}=1$ e di determinante $d=1$ ($P>1$), passiamo ad esaminare le $F^2$ di determinante $d=2$ (con un fascio lineare di curve ellittiche $C$), andiamo incontro a qualcosa d’inaspettato: la classificazione di tali superficie dipende, non soltanto dal genere $p$, sì anche da un nuovo carattere, che è il numero $s$ delle curve del fascio $|C|$ che si riducono a curve ellittiche doppie; d’altronde questo carattere si lascia esprimere per il bigenere $P$ mediante la formula
\[ P=2(p-1)+s-1\Sic{157}. \]

Per classificare le superficie $F^2$, partiamo dall’osservazione che una superficie con un fascio lineare di curve ellittiche $C$, su cui esistono curve bisecanti le $C$, contiene un sistema lineare irriducibile del tipo $(\theta+hC)$ e quindi si lascia rappresentare (su una rigata razionale doppia e) sopra un piano doppio con curva di diramazione $D_{2n}$, d’un certo ordine $2n$, dotata d’un punto $O$ $(2n-4)$-plo. La $D_{2n}$ potrà avere, in generale, altre singolarità elementari abbassanti il genere $p$: punti 4-pli e punti $[3,3]$. Ma se si vuole che l’ordine della $D_{2n}$ non possa abbassarsi per trasformazioni quadratiche del piano, si avranno i seguenti \textit{tipi irriducibili}:

$\mathrm{I}'$) $D_{2n}$ dotata di un punto $(2n-4)$-plo senza altre singolarità abbassanti il genere:
\[ p=n-2; \]

$\mathrm{II}'$) $D_{2n}$ dotata d’un punto $(2n-4)$-plo e di un punto 4-plo
\[ p=n-3; \]

III) $D_{2n}$ dotata d’un punto $(2n-4)$-plo $O$ e di $s$ $(\geq 1)$ punti $[3,3]$: $A_1A_2\Dots A_s$. La $D_{2n}$ contiene $s$ rette per $O$ e una rimanente \Pg{263}parte $D'_{2n-s}$ dotata di $s$ tacnodi per cui le nominate rette sono tangenti tacnodali:
\[ p=n-2-s. \]

\textit{Le superficie $F$ di genere lineare $p^{(1)}=1$ e di determinante $d=2$} ($P>p\geq 1$) danno luogo, per ogni valore del genere $p$, \textit{non solo} ai \textit{piani doppi dei tipi} $\mathrm{I}'$ e $\mathrm{II}'$ \textit{per cui}
\[ p=n-2,\qquad n-3, \] e
\[ P=2(p-1)\Sic{158}, \] sì anche ad \textit{infinite famiglie di piani doppi del tipo III, dipendenti da un altro intero}
\[ \begin{aligned} s&=1,\,2,\,3\ \Dots: \\ p&=n-2-s, \end{aligned} \] le quali \textit{si lasciano distinguere dando}, accanto al genere $p$, \textit{il bigenere}
\[ P=2(p-1)+s+1. \]

Infatti, su un piano doppio del tipo III, le curve canoniche verranno rappresentate da gruppi di $p-1=n-3\Sic{159}$ rette variabili per $O$ (rette doppie immagini di curve ellittiche irriducibili $C$), cui van sommate le $s$ rette $OA_1\Dots OA_s$ (immagini di curve fisse $\dfrac{C}{2}$), o meglio gli intorni dei punti $[3,3]$: $A_1\Dots A_s$ (cfr.~Cap.~III, \S\ 8, 11 e Cap.~V, \S\ 7); e le curve bicanoniche verranno date dai gruppi di $2(p-1)+s$ rette variabili per $O$. Aggiungasi che per un piano doppio del tipo III \textit{i successivi plurigeneri} sono espressi da \[ P_{2i}=2i(p-1)+si+1, \] e
\[ P_{2i+1}=(2i+1)(p-1)+si+1. \]

Si può anche valutare il numero $M$ dei \textit{moduli} da cui dipende una classe di piani doppi del tipo \textit{III}. Invero la costruzione di una $D'_{2n-s}$ con punto $(2n-s-4)$-plo $O$ assegnato e dati tacnodi $A_1\Dots A_s$, con rette tacnodali $OA_1\Dots OA_s$, dipende da $5(2n-s)-6-6s$ parametri, mentre la determinazione del gruppo degli $s+1$ punti $O$, $A_1$, $\Dots$, $A_s$ mette in evidenza $2s\Sic{160}-3$ invarianti proiettivi. Dunque le nostre $D'_{2n-s}$ e le $D_{2n}$ dipenderanno da $5(2n-s)-6-6s+2(s-3)=10n-9s-12$ invarianti o moduli. E poichè \[ p=n-2-s, \] avremo
\[ M=10p+s+8, \] ovvero, introducendo il bigenere $P$:
\[ M=8p+P+9. \]

\leavevmode \Pg{264}Per $p=0$, $P=1$, curva bicanonica d’ordine zero, si ritrovano i 10 moduli del piano doppio tipico già incontrato con $D_8$ di diramazione.

I risultati conseguiti in ordine alla classificazione delle superficie di genere lineare $p^{(1)}=1$ e di determinante 2, conducono induttivamente a enunciare, in generale, per le superficie $F^d$ di determinante $d$ qualunque, il seguente teorema:

\textit{Nella classificazione delle superficie regolari di genere lineare $p^{(1)}=1$ ($P>1$) e di determinante $d>1$ (con un fascio lineare di curve ellittiche $C$ che possono supporsi d’ordine $d$) si ha da tener conto, non soltanto del genere $p$, sì anche di altri caratteri interi in corrispondenza ai divisori $r$ di $d$ ($1<r\leq d$), ciascuno dei quali caratteri, $s_r$, indica il numero delle curve ellittiche $\dfrac{C}{r}$, che contate $r$ volte appartengono al fascio $|C|$.}

\textit{Le varie famiglie di superficie $F^d$}, che rispondono a questi caratteri, \textit{si lasciano anche distinguere coi valori dei plurigeneri}: in corrispondenza a ciascuna delle $s_r$ curve $\dfrac{C}{r}$ il plurigenere d’ordine $i$, $P_i$ cresce (su $i(p-1)+1$) di $\left[\dfrac{i(r-1)}{r}\right]$, massimo intero contenuto in $\dfrac{i(r-1)}{r}$, e quindi lo $r$-genere $P_r$ cresce di $r-1$, e, in generale, $P_{ir}$ di $i(r-1)$ ecc.

Per giustificare l’enunciato si osservi che, se sopra una $F^d$, al fascio delle $C$ appartiene una curva ellittica $\dfrac{C}{r}$ che ---~presa come $r$-pla~--- costituisce una $C$, questa non influisce sul numero delle $C$ dotate di punto doppio, ai fini del computo dell’invariante di Zeuthen-Segre, e perciò neppure sul genere numerico $p_a$ della superficie $F^d$, nè sul suo genere geometrico $p_g=p_a$; la $\dfrac{C}{r}$, contata $r-1$ volte, viene ad aggiungersi come componente fissa alle parti variabili delle curve canoniche $K$ di $F^d$ (composte colle $C$). Infatti si costruisca su $F^d$ una rete di curve $|L+C|$, contenente il fascio di curve spezzate $L+|C|$; è facile vedere che la jacobiana di questa rete contiene $r-1$ volte come parte fissa ogni $\dfrac{C}{r}$, e da ciò segue che la $\dfrac{(r-1)C}{r}$ figurerà, come componente fissa, nelle curve canoniche $K$.

Il problema della classificazione delle superficie di genere lineare $p^{(1)}=1$ si può ritenere sostanzialmente risoluto dal teorema precedente. Ma a questo conviene aggiungere una relazione interessante che lega le nostre superficie $F^d$, di determinante $d>1$, alle $F^1$ di \Pg{265}determinante 1, ed offre un mezzo di studio delle $F^d$. Si consideri, sopra una $F^d$, il relativo fascio di curve ellittiche $C$ che può supporsi d’ordine $d$. Ad una $C$ risponde in generale una varietà rappresentativa delle $g_d^{d-1}$ che ad essa appartengono; e se si ritengono queste $g_d^{d-1}$ come elementi «\,punti\,» di una curva, si ha una curva ellittica $c$ birazionalmente identica alla $C$, sopra cui è dato razionalmente \textit{un} punto, in corrispondenza alla serie segata sulla $C$ dai piani o dagli iperpiani dello spazio che la contiene. Così alla superficie $F^d$, luogo delle curve del fascio $|C|$, si può associare una $F^1$, luogo delle curve $c$, che sono birazionalmente identiche alle $C$ omologhe. Questa asserzione sembrerebbe, a prima vista, contraddire al fatto che la $F^1$ e la $F^d$ sono superficie birazionalmente distinte; ma conviene notare che fra una $C$ e la $c$ omologa vien data non \textit{una} trasformazione birazionale, bensì un gruppo di $d$ trasformazioni, che non sono razionalmente distinguibili in funzione del parametro della $C$ stessa, e così fra $F^1$ e $F^d$ si avrà una corrispondenza algebrica $[d,d]$. Invero, preso su $c$ un punto $P$, si determina sulla $C$ una serie $g_d^{d-1}$, entro la quale si può fissare razionalmente un gruppo $G_d$ di $d$ punti. Ora se si associa a $P$ un punto $P'$, fra i $d$ del $G_d$, ($G_d=P'+G_{d-1}$) resta definita una corrispondenza biunivoca fra $C$ e $c$, dove ad un punto $A$ di $C$ risponde su $c$ un punto $A'$ per cui il gruppo $A'+G_{d-1}$\Sic{161} appartiene alla serie $g_d^{d-1}$ omologa ad $A$.

Diremo pertanto:

\textit{Ad ogni superficie $F^d$ di genere lineare $p^{(1)}=1$ e di determinante $d>1$ ($P>1$), contenente un fascio lineare di curve ellittiche $C$, si può associare una superficie $F^1$ di determinante $1$, con un fascio di curve birazionalmente identiche alle $C$, la quale si trova con $F^d$ in corrispondenza $[d,d]$.}

Alle curve $C$ di $F^d$ dotate di punto doppio risponderanno in particolare curve $c$ dotate di punto doppio su $F^1$, quindi \textit{le due superficie} $F^1$ e $F^d$ avranno lo stesso invariante di Zeuthen-Segre e lo \textit{stesso genere} $p_a$.

\textit{Notizia.} -- In questo paragrafo si sono esposti, chiariti, in qualche punto corretti e completati, i risultati sulla classificazione delle superficie di genere lineare $p^{(1)}=1$, ottenuti da \textsc{Enriques}, specialmente nelle Note degli anni 1898, 1914: «\,\textit{Sui piani doppi di genere lineare $p^{(1)}=1$}\,». Rendic. Acc. Lincei, 1\textsuperscript{o} sem. 1898, «\,\textit{Sulla classificazione delle superficie algebriche e particolarmente sulle superficie di genere lineare $p^{(1)}=1$}\,». Rendic. Acc. Lincei, febbr. 1914. \NP{} Le cose dette si estendono facilmente alle superficie irregolari ($p_g>p_a$), tostochè sia stabilita la proprietà caratteristica (relativa alle serie continue non lineari di curve) che le concerne (Cap.~IX, \S\ 2 e 3).

Precisamente, in una Nota «\,\textit{Intorno alle superficie algebriche di \Pg{266}genere lineare $p^{(1)}=1$}\,»\Note{1}{s146L-1}{R. Acc. di Bologna, Dic. 1906.}, \textsc{Enriques} ha stabilito che: «\,\textit{le superficie irregolari di genere lineare $p^{(1)}=1$ e di genere numerico $p_a\geq0$ $(p_g>p_a)$ contengono un fascio irrazionale, di genere $p_g-p_a$, di curve ellittiche}\,». Tali superficie si lasciano classificare nello stesso modo che le regolari, aggiungendosi per esse il carattere $p_g-p_a$.

Fuori di queste rimangono soltanto superficie di genere lineare $p^{(1)}=1$ irregolari, che hanno il genere numerico $p_a=-1$, e si lasceranno classificare completamente come «\,superficie ellittiche ed iperellittiche, con $\infty^1$ e $\infty^2$ trasformazioni birazionali in sè stesse\,» (Cap.~XI).

\Opens{267}\Chapter{12}{VIII}{SUPERFICIE REGOLARI CANONICHE E PLURICANONICHE}{Superficie regolari canoniche e pluricanoniche}

\Sec{sec.VIII.1}{1}{Introduzione.}{Introduzione}

Le superficie di genere $p_g>3$ posseggono un sistema canonico (puro) $|K|$ di dimensione $p_g-1\geq3$, e mercè questo si lasciano trasformare di regola in \textit{superficie canoniche} dello spazio a $p_g-1$ dimensioni $S_{p_g-1}$, aventi per sezioni iperpiane le curve $K$. In questo capitolo esamineremo la costruzione di alcune superficie canoniche, riferendoci, al caso delle \textit{superficie regolari}: $p_g=p_a=p$. \NP{} Le superficie canoniche di $S_{p-1}$, aventi il genere lineare (assoluto) $p^{(1)}$ $(>1)$, saranno in generale d’ordine
\[ p^{(2)}=p^{(1)}-1 \] e, nelle loro proprietà proiettive, rispecchieranno le proprietà invarianti dell’intera classe delle superficie trasformate.

Danno luogo tuttavia ad eccezione, in ordine alla costruzione delle superficie canoniche: anzitutto le superficie di \textit{genere lineare} $p^{(1)}=1$, su cui le curve canoniche sono spezzate nelle curve ellittiche d’un fascio. È l’\textit{eccezione essenziale} che ci riporta alla famiglia di superficie caratterizzata dal possesso di un fascio di curve ellittiche, studiata nel precedente capitolo: qui vengono a mancare affatto, non solo la superficie canonica, sì anche le superficie pluricanoniche di cui diciamo in appresso, tutte le curve pluricanoniche essendo egualmente composte colle curve ellittiche del fascio.

Altre eccezioni o casi in cui il discorso generale subisce almeno qualche modificazione, sono:

1) le superficie per cui il genere $p\leq3$;

2) quelle su cui il sistema canonico, pur essendo irriducibile $\infty^3$ almeno $(p>3)$, appartiene ad una involuzione $I_n$, d’ordine $n>1$, sicchè la superficie canonica si riduce ad una superficie multipla ($n$-pla);

\leavevmode \Pg{268}3) le superficie, di genere lineare $p^{(1)}>1$, per cui le \textit{curve canoniche} (pure) $K$ siano comunque riducibili; come si è visto al Cap.~IV, \S~18 si danno esempi effettivi in cui le $K$ contengono parti fisse (non eccezionali) di genere zero e $>0$; resta dubbio che esistano superficie su cui le parti variabili delle $K$ sieno composte colle curve irriducibili $K$ d’un fascio.

Se sopra una superficie $F$ il sistema canonico puro $|K|$ possiede una componente fissa, eccezionale o no, ed ha il genere $p>3$, avendo componenti variabili irriducibili, le $\infty^{p-1}$ curve canoniche condurranno sempre ad una superficie canonica, ma questa sarà d’ordine eguale al grado effettivo del sistema canonico $\bar{p}^{(2)}<p^{(2)}=p^{(1)}-1$. Se invece le parti variabili delle curve canoniche sono riducibili, non si avrà più una superficie canonica. Comunque, anche in questo caso come nei precedenti, per $p^{(1)}>1$, si potrà ottenere un modello proiettivo della classe ricorrendo alle \textit{superficie bicanoniche o tricanoniche}, ecc., le cui sezioni piane sono rispettivamente curve bicanoniche o tricanoniche. Ma di ciò più avanti.

Nei seguenti paragrafi ci riferiremo anzitutto a superficie regolari con curve canoniche (pure) irriducibili (senza punti base) di genere $p>3$, formanti un sistema lineare semplice $\infty^3$ almeno di genere $p^{(1)}$ e grado $p^{(1)}-1$. La prima domanda che si presenta è questa: esistono in un medesimo spazio $S_{p-1}$, cioè per lo stesso valore del genere $p$, superficie canoniche di diverso ordine, corrispondenti dunque a diversi valori del $p^{(1)}$? Ossia: i due caratteri $p$ e $p^{(1)}$ sono indipendenti fra loro? La risposta, data dal \textsc{Noether} fino dal 1870, è affermativa.

L’indipendenza di $p^{(1)}$ e $p$, si prova subito con effettivi esempi. Basta osservare che un punto triplo e un tacnodo, imposti alle superficie $F$ di un dato ordine e con date singolarità, diminuiscono egualmente il $p$ di una unità, ma diminuiscono il $p^{(1)}$ rispettivamente di 3 e di 2.

\Sec{sec.VIII.2}{2}{Superficie canoniche di genere $p=4$ e genere lineare $p^{(1)}=6,5$.}{Superficie canoniche di genere p=4 e genere lineare p⁽¹⁾=6,5}

In questo paragrafo e nei primi che gli succedono, ci proponiamo di classificare le superficie regolari di genere superficiale $p=4$ e di genere lineare $p^{(1)}>1$, costruendo le relative superficie canoniche, appartenenti allo spazio ordinario $S_3$. Supporremo \textit{di regola} che si tratti di superficie con \textit{curve canoniche pure $K$ formanti un sistema semplice irriducibile} (privo di punti base sopra un modello senza curve eccezionali), salvo a dedicare qualche nota ai casi di riducibilità; e così cercheremo anzitutto le superficie canoniche semplici, che rispondono all’ipotesi d’un sistema $|K|$ non appartenente ad una involuzione $I_n$ d’ordine $n>1$.

\leavevmode \Pg{269}Per $p=4$ e $p^{(1)}>1$, una superficie canonica $F$, supposta semplice, deve avere l’ordine
\[ p^{(2)}=p^{(1)}-1\geq5. \]

Il tipo semplice corrispondente al più piccolo valore di $p^{(1)}$ è dunque: \textit{la superficie generale del 5\textsuperscript{o} ordine, $F_5$, superficie canonica con}
\[ p=4,\qquad p^{(1)}=6. \]

È chiaro che una superficie con $p=4$ e $p^{(1)}=6$, di cui le curve canoniche siano irriducibili può ridursi birazionalmente al modello proiettivo della $F_5$. Come esempi citiamo le superficie indicate da Noether:

\textit{a}) La superficie del 7\textsuperscript{o} ordine $F_7$, con conica tripla e punto triplo fuori di essa. Con una trasformazione quadratica di prima specie la $F_7$ si riconduce ad una particolare $F_5$, sulla quale sono dati un punto $O$ ed una conica; il punto $O$ risponde alla retta eccezionale in cui il piano della conica tripla sega $F_7$.

\textit{b}) La $F_7$ con sestica doppia $C_6$ di genere 3. Nella consueta rappresentazione piana di una superficie cubica $F_3$ passante per $C_6$, la $C_6$ stessa appare avere per immagine una $C'_6$ $(1^3\,2^2\,3^2\,4^2\,5^2\,6)$ il cui comportamento rispetto ai punti fondamentali $1,2,3,4,5,6$, viene indicato dal simbolo precedente; quindi le intersezioni variabili residue di due $F_3$ per $C_6$ sono cubiche gobbe, rappresentate da $C_3(2,3,4,5,6^2)$, formanti una rete omaloidica; si deduce che le stesse $F_3$ formano il sistema trasformante di una trasformazione cremoniana dello spazio, che riduce la nostra $F_7$ alla $F_5$.

\textit{c}) La superficie $F_7$ con quintica doppia $C_5$ di genere 0. Anche qui le $F_3$ per $C_5$ formano un sistema omaloidico, che però ha come curva base la $C_5$ stessa completata da una retta che ad essa si appoggia in 4 punti, che è retta eccezionale della $F_7$; e mercè questo sistema trasformante di $F_3$ la $F_7$ si riduce cremonianamente alla $F_5$.

Ora vogliamo dimostrare con tutto rigore e generalità che: \textit{ogni superficie $F$ coi generi $p=4$ e $p^{(1)}=6$, tale che la parte variabile delle curve canoniche sia irriducibile, si lascia trasformare in una quintica canonica $F_5$.}

Indichiamo con $|k|$ la parte variabile del sistema canonico che per ipotesi non è composta con le curve di un fascio. Facendo l’immagine proiettiva di questo sistema si ottiene una superficie $F_n$ il cui ordine $n$ $(\leq5)$ eguaglia il grado effettivo di $|k|$.

Se $n=5$ la $F_n$ è la quintica e risulta a posteriori
\[ |k|=|K|. \]

Se è $n<5$, non può aversi una superficie canonica semplice (che sarebbe di genere $p\leq1$) e neppure un piano multiplo (che \Pg{270}porterebbe $p=3$), ma soltanto resta possibile ---~a priori almeno~--- una quadrica $F_2$ doppia: s’incontrerebbe di fatto questo caso se si avesse una componente fissa eccezionale delle curve canoniche pure, cioè un punto base di $|K|$ sopra un modello di $F$ privo di curve eccezionali. Le curve $k$ essendo di genere $\pi\leq p^{(1)}$ $(=6)$, la curva di diramazione sulla $F_2$ sarà una $C_{2\pi+2}$ d’ordine $2\pi+2$, e si proverà anzitutto che non è certo
\[ \pi<5, \] e perciò sono possibili a priori soltanto i casi:
\[ \pi=6,5. \]

Invero non può essere $\pi<5$, ossia $\pi\leq4$, giacchè le curve canoniche $K$ dovrebbero segare le $k$ di genere $\pi$ in gruppi residui della serie caratteristica $g_n^2=g_4^2$, e quindi in non più di 2 punti, mentre deve essere $kK>kk=4$. Ma, se $\pi=5$, si ha sulla $F_2$ doppia una curva di diramazione d’ordine 12; e, se $\pi=6$, una curva d’ordine 14. La prima ipotesi porta ad un piano doppio con curva di diramazione $C_{12}$ dotata di due punti 6-pli, che ha come curve canoniche le coniche pei due punti singolari (completate dalla retta eccezionale che li congiunge) e quindi il genere lineare assoluto $p^{(1)}=5$ anzichè $p^{(1)}=6$. La seconda ipotesi conduce ad un piano doppio con $C_{14}$ di diramazione dotata di un punto 8-plo $O$ e d’un punto 6-plo $O_1$, ovvero di due punti 7-pli infinitamente vicini $OO_1$, che ha come curve canoniche le $\infty^3$\Sic{162} cubiche per $O^2$ e $O_1$, (completate dalla retta eccezionale $OO_1$) e perciò è di genere $p=5$ anzichè $p=4$.

Abbiamo detto che $p^{(1)}=6$ è il minimo valore che può assumere il genere lineare $p^{(1)}$ per una superficie di genere $p=4$, che ammetta come modello proiettivo una superficie canonica semplice. Ma non è più così se il sistema canonico $|K|$ appartiene ad una involuzione $I_2$ d’ordine 2, ammettendo quindi un punto base.

Si ha allora come \textit{superficie canonica} la \textit{quadrica doppia} con curva di diramazione d’ordine 12, che conduce, come si è detto, al \textit{piano doppio con curva di diramazione} $C_{12}$ d’ordine 12 dotata di due punti 6-pli. Questo piano doppio con $p=4$ e $p^{(1)}=5$, risponde al \textit{minimo valore del $p^{(1)}$ per $p=4$} (d’accordo colla diseguaglianza generale $p^{(1)}\geq2p-3$, che stabiliremo più avanti). Ciò risulta dall’analisi precedente perchè un valore minore del $p^{(1)}$ dovrebbe condurre ad una superficie canonica semplice d’ordine 3 o 2, che sarebbe di genere $p=0$, ovvero ad un piano triplo che avrebbe il genere $p=3$.

E dalla stessa analisi resta anche escluso che un’ipotetica riducibilità del sistema canonico puro (cioè la presenza di componenti fisse, eccezionali o no) porti ad altri tipi di superficie con $p=4$ e $p^{(1)}=5$.

\leavevmode \Pg{271}Enunceremo dunque che: \textit{Ogni superficie con $p=4$ di genere lineare minimo $p^{(1)}=5$ si può trasformare nel piano doppio con $C_{12}$ di diramazione, dotata di due punti sestupli.}

Come esempio si consideri la superficie $F_6$ del 6\textsuperscript{o} ordine con due rette doppie $a$ e $b$ sghembe fra loro: le quadriche aggiunte segano su una tale $F_6$ le curve canoniche, $K$, le quali appartengono all’involuzione segata dalle rette incidenti ad $a$ e $b$.

\Sec{sec.VIII.3}{3}{Superficie con $p=4$ e $p^{(1)}=7$.}{Superficie con p=4 e p⁽¹⁾=7}

Passiamo a costruire il modello canonico per le superficie di generi $p=4$ e $p^{(1)}=7$. Avremo, nelle ipotesi apparentemente più generali, superficie $F_6$ d’ordine 6 dello spazio ordinario, le cui quadriche aggiunte debbono spezzarsi in un piano variabile e in un piano fisso, intersecante $F_6$ secondo una cubica doppia.

Così \textit{per $p=4$ e $p^{(1)}=7$ si ha la superficie canonica del 6\textsuperscript{o} ordine $F_6$ con cubica piana doppia.}

Ogni superficie i cui generi valgono $p=4$ e $p^{(1)}=7$, con sistema canonico semplice, si lascia trasformare birazionalmente nella $F_6$. Così, per esempio, le superficie del 6\textsuperscript{o} ordine $F_6$ con 6 punti tripli, le cui curve canoniche (intersezioni delle quadriche per i 6 punti) sono precisamente di genere 7 e grado 6.

\textit{Nota.} -- Ma, se si vuole approfondire lo studio della famiglia delle superficie per cui $p=4$ e $p^{(1)}=7$, conviene esaminare quelle per cui il sistema canonico $|K|$ (che si suppone irriducibile a prescindere da eventuali componenti fisse) non sia semplice, sicchè la superficie canonica si riduca ad una cubica $F_3$ doppia, ovvero ad una quadrica $F_2$, doppia o tripla. Il principale scopo di questo esame è di rispondere alla domanda «\,se tutte le superficie per cui $p=4$ e $p^{(1)}=7$ appartengono ad una medesima famiglia rappresentata dalla $F_6$ canonica, ovvero se si abbiano più famiglie distinte di superficie coi detti caratteri\,».

Per quanto concerne le cubiche $F_3$ doppie è facile persuadersi che esse rientrano come caso particolare nella famiglia delle $F_6$.

Anzitutto la $F_3$ non può essere rigata, poichè non sarebbe normale e ne resulterebbe $p=5$; quindi essa sarà a sezioni piane ellittiche e possiederà una curva di diramazione $C_{12}$ d’ordine
\[ 2p^{(1)}-2=12. \]

Questa $C_{12}$ deve essere intersezione completa della $F_3$ con una superficie del 4\textsuperscript{o} ordine, altrimenti si troverebbe su $F_3$ un fascio di coniche secanti in 6 punti la $C_{12}$, che sarebbero immagini di curve di genere 2, secanti le curve canoniche $K$ in 2 punti, sicchè le $K$ \Pg{272}stesse risulterebbero iperellittiche e le sezioni piane di $F_3$ razionali, ciò che si è escluso.

Quindi la $F_3$ doppia si lascerà rappresentare sul \textit{piano doppio con curva di diramazione $C_{12}$ d’ordine 12 dotata di 6 punti 4-pli}, che ---~di fatto~--- ha i generi $p=4$ e $p^{(1)}=7$, e su cui le curve canoniche hanno per immagini le cubiche per i 6 punti contate due volte.

Dimostriamo che \textit{il detto piano doppio rientra come caso particolare nella famiglia delle $F_6$ con cubica piana doppia}; considerando il fascio di superficie determinato dalla $F_6$ e da una sua aggiunta $F_3$ contata due volte:
\[ F_3^2+\lambda F_6=0, \] per $\lambda=0$ si ottiene in questo fascio la superficie cubica doppia $F_3^2$, con curva di diramazione segata da $F_6=0$.

Per dimostrarlo è sufficiente riconoscere che una sezione piana $f_6$ di $F_6$, appartenente ad un fascio $f_3^2+\lambda f_6=0$ si riduce per continuità (per $\lambda=0$) alla cubica $f_3$ doppia coi punti di diramazione nei 12 punti base semplici del detto fascio. Ora ---~se supponiamo la $f_6$ affatto generale (cioè senza punti doppi)~--- essa costituisce un inviluppo di classe 30 che, al limite per $\lambda=0$, deve ridursi alla cubica inviluppo $f_3=0$ contata due volte (che è di classe $2\cdot6=12$), aumentata dei 18 fasci che han per centri i punti di diramazione della detta cubica doppia; ed è evidente che i punti di contatto delle tangenti condotte da un qualunque punto $P$ alla $f_6$, per $\lambda=0$, vanno a cadere nelle 18 intersezioni di $f_6$ e $f_3$\Note{1}{s149L-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}, vol.~III.}. Se poi la $f_6$ ha 3 punti doppi allineati, presi come base del fascio $f_3^2+\lambda f_6=0$, i 3 fasci con quei centri contati 2 volte saranno da togliere dai 18 anzidetti, restando dunque un $G_{12}$ di diramazione della $f_3$ doppia.

Mentre le superficie canoniche costituite da cubiche doppie con $C_{12}$ di diramazione rientrano come caso particolare nel tipo più generale delle $F_6$ con curva piana doppia del 3\textsuperscript{o} ordine, all’opposto quelle superficie canoniche che sono costituite da quadriche doppie formano una famiglia distinta.

Senza indugiarci in un esame più minuto, diciamo che vi è un tipo di superficie $F$, con $p=4$ e $p^{(1)}=7$, su cui le curve canoniche sono iperellittiche con due punti base (presi fra i punti doppi della $g_2^1$), le quali conducono a quadriche doppie canoniche rappresentabili sopra il \textit{piano doppio con curva di diramazione $C_{10}$ d’ordine 10, dotata di due punti $[3,3]$}.

E questi piani doppi porgono effettivamente \textit{una seconda famiglia di superficie con $p=4$ e $p^{(1)}=7$, che non rientrano fra le $F_6$ canoniche semplici}, perchè dipendono da 39 moduli ($39=65$ \Pg{273}${}-18-8$), laddove abbiam visto che le $F_6$ dipendono da 38 moduli.

Maggiori difficoltà presenta l’esame delle superficie canoniche, con $p=4$ e $p^{(1)}=7$, che si riducono a quadriche triple. Le superficie di questa famiglia vengono caratterizzate dalla proprietà che le curve canoniche pure $K$ non hanno punti base e contengono una $g_3^1$, sicchè $|K|$ risulta appartenente ad un’involuzione razionale del 3\textsuperscript{o} ordine $I_3$. \textit{La quadrica canonica tripla $Q_2^3$}, studiata da \textsc{G.~Pompilj}\Note{1}{s149R-1}{\textsc{G.~Pompilj}, \textit{Sulle superficie algebriche le cui curve canoniche posseggono una $g_3^1$.} Rendiconti Istituto Lombardo, 1940.}, \textit{è un cono e possiede una curva di diramazione $C_{18}$ d’ordine 18.}

Si riconosce che le \textit{quadriche triple canoniche $Q_2^3$ non rientrano come casi particolari nella famiglia delle $F_6$ semplici con cubica piana doppia, bensì costituiscono una terza famiglia di superficie con $p=4$ e $p^{(1)}=7$, distinta dalle precedenti.}

Per dimostrarlo basterà constatare che una curva piana $C_6$ con 3 punti doppi in linea retta, sezione di $F_6$, non può ridursi per continuità ad una conica tripla $C_2^3$, sezione di $Q_2^3$, dotata di 18 punti di diramazione. A tal uopo si osserverà anzitutto che il sistema $\infty^{27}$ delle sestiche piane $C_6$ non contiene entro di sè quello $\infty^{29}$ delle coniche triple dello stesso genere con 24 punti di diramazione. Non si può escludere tuttavia che fra le $\infty^{27}$ $C_6$ compaiano particolari $C_2^3$ con 24 punti critici; ma se si vuole trovare entro questa famiglia una $C_2^3$ con 18 punti di diramazione distinti, che costituisca una $C_6$ degenere con 3 punti doppi in linea retta, bisogna che 6 fra i 24 punti critici suddetti coincidano a coppie in 3 punti critici apparenti \textit{allineati}, e ciò è impossibile per una \textit{$C_2^3$ irriducibile}.

\Sec{sec.VIII.4}{4}{Superficie con $p=4$ e $p^{(1)}=8$.}{Superficie con p=4 e p⁽¹⁾=8}

Passiamo al caso successivo: $p=4,\ p^{(1)}=8$. La superficie canonica (semplice) $F_7$ che risponde a questi caratteri deve possedere in generale una curva doppia $C_7$, che, contata due volte, costituisce l’intersezione completa della $F_7$ con la quadrica aggiunta $\Phi_2$. La $C_7$, per una formula già vista\Note{2}{s149R-2}{Cfr. cap.~V, \S~3.}, possiede un punto triplo che risulta doppio per la $\Phi_2$ aggiunta la quale pertanto è un cono. Questo è in accordo col fatto che la $C_7$ è la curva di contatto della $\Phi_2$ con una superficie d’ordine 7, e perciò appartiene al sistema metà del sistema lineare $|C_{14}|$ costituito dalle intersezioni di $\Phi_2$ con le superficie del 7\textsuperscript{o} ordine dello spazio. Ma dalla rappresentazione piana della quadrica appare che il detto sistema $|C_{14}|$ non è in generale dimezzabile; affinchè lo sia, bisogna che la quadrica sia \Pg{274}un cono, il cui sistema rappresentativo è costituito dalle coniche per due punti infinitamente vicini $O,\ O_1$: le immagini delle $C_{14}$ sono allora curve dello stesso ordine $C'_{14}$ $(O^7O_1^7)$ e la metà del sistema $|C'_{14}|$ è a priori un sistema $C'_7(O^4O_1^3)$ o un sistema più particolare in esso contenuto. Ma le $C'_7(O^4O_1^3)$ che non abbiano in $O$ una molteplicità superiore a 4, sono immagini di curve $C_7$ di $\Phi_2$, curve di contatto della stessa con delle $F_7$, che non possono essere doppie per una $F_7$ irriducibile perchè le generatrici del cono $\Phi_2$ avrebbero con tale $F_7$ otto intersezioni. Bisogna dunque che la curva doppia di una delle nostre $F_7$ appartenga al sistema lineare che nel piano rappresentativo di $\Phi_2$ ha per immagine $C_7\Sic{163}$ $(O^5O_1^2)$ e quindi passi tre volte per il vertice del cono ed abbia il genere $\varrho=4$. \NP{} Abbiamo dimostrato che la $F_7$ canonica $(p=4,\ p^{(1)}=8)$ ove esista, possiede come curva doppia una $C_7$ di genere $\varrho=4$, dotata di punto triplo $V$, la quale appartiene al sistema metà di quello segato su $\Phi_2$ dalle superficie del 7\textsuperscript{o} ordine che passano 3 volte per $V$ (o si comportano come quelle che hanno ivi un punto triplo). Ora si tratta di riconoscere l’esistenza effettiva di tali $F_7$. Questa si può inferire induttivamente dal computo dei moduli; se si assume la formula più espressiva del \S~13, Cap.~V:
\[ M\geq10p-2p^{(1)}+12=36, \] si è condotti a ritenere che ogni $C_7$ (definita come innanzi sopra un cono quadrico di vertice $V$ triplo per essa) sia curva doppia per $\infty^{26}$ superficie canoniche $F_7$: infatti le $C_7$ sopra il cono quadrico sono $\infty^{17}$ e così, rispetto alle $\infty^7$ trasformazioni proiettive del cono danno luogo ad $\infty^{10}$ curve proiettivamente distinte; d’altra parte invece le superficie $F_7$ aventi una medesima curva doppia $C_7$ sono $\infty^{26}$, poichè staccando il cono si hanno $\infty^{25}$ $F_5$ residue, passanti per la $C_7$.

La conclusione precedente è raggiunta soltanto in via induttiva, sia perchè la formula dei moduli adoperata dipende da un’ipotesi non rigorosamente accertata, sia perchè essa vale a stabilire l’estensione di una famiglia continua di superficie con dati $p$ e $p^{(1)}$, quando si presuppone data l’esistenza di qualche superficie della famiglia; così bisogna almeno riconoscere l’esistenza effettiva di una particolare superficie $F_7$ (coi generi $p=4,\ p^{(1)}=8$) dotata di una $C_7$ doppia: si arriva per esempio a costruire una simile $F_7$ partendo da una sestica $F_6$ con 5 punti tripli e un tacnodo, per cui è appunto $p=4,\ p^{(1)}=8$. Ma più direttamente si può dimostrare che ogni $C_7$ (appartenente alla serie considerata sopra un cono quadrico) è curva doppia di una superficie (canonica) $F_7$, col metodo indicato \Pg{275}da \textsc{A.~Franchetta}\Note{1}{s150R-1}{\textsc{A.~Franchetta}, \textit{Su alcuni esempi di superficie canoniche}, Seminario Mat. di Roma, 1939.}, e ne risulta quindi confermato per le stesse $F_7$ il computo dei moduli.

Il metodo a cui ricorriamo consiste in questo: si riconosce che una $C_7$ è sempre curva doppia per una (ed anzi per $\infty^6$) superficie razionale del settimo ordine $F'_7$ che possegga inoltre un punto quadruplo assegnato; combinando linearmente questa particolare $F'_7$ con una $F_7$ degenere passante doppiamente per $C_7$, si ottengono le $F_7$ canoniche richieste.

Per realizzare questo programma, si osservi anzitutto che esistono superficie razionali del 7\textsuperscript{o} ordine $F'_7$ dotate di una curva doppia del 7\textsuperscript{o} ordine e di un punto quadruplo isolato: una superficie siffatta viene rappresentata sul piano dal sistema delle curve di undicesimo ordine $C_{11}(A^5B_1^3\Dots B_9^3D_1\Dots D_8)$ dove i 18 punti $A,\ B$ e $D$ appartengono ad una curva fondamentale del settimo ordine $K_7$ $(A^3B_1^2\Dots B_9^2D_1\Dots D_8)$; le $C_{11}$ sono curve di genere 8 e la serie caratteristica del sistema $\infty^3$ è autoresidua, essendo il sistema $|C_{11}|$ equivalente alla somma della curva fondamentale $K_7$ e del suo aggiunto; perciò appunto la superficie rappresentata è una $F'_7$ a sezioni piane di genere 8, e quindi dotata di una curva doppia $C_7$, la quale possiede inoltre un punto quadruplo corrispondente alla $K_7$. \NP{} Ora le $F'_7$ così costruite dipendono da un certo numero di invarianti assoluti proiettivi che è facile valutare: questo numero è 19. Inoltre si può calcolare la dimensione del sistema delle $F'_7$ che posseggono una stessa curva doppia $C_7$ e uno stesso punto quadruplo $O$ fuori di esso\Sic{164}; questa dimensione supera di uno quella del sistema caratteristico, segato sopra una $F'_7$ dalle altre $F'_7$ dello stesso sistema, e perciò vale 6. Ciò posto, facendo variare il punto quadruplo, si avranno (al più) $\infty^9$ $F'_7$ con la medesima curva doppia $C_7$, sicchè ---~essendovi $\infty^{19}$ $F'_7$~--- si avranno (almeno) $\infty^{10}$ curve $C_7$ doppie per una $F'_7$. Ma le $C_7$ così ottenute sono proprio quelle curve del 7\textsuperscript{o} ordine, e di genere 4, giacenti sopra un cono quadrico, e passanti triplamente per il vertice, che sopra abbiamo definito. Combinando linearmente una $F'_7$ con le $\infty^{25}$ $F_7$ degeneri costituite dal cono quadrico contenente $C_7$ e da una $F_5$ per $C_7$, si ottengono $\infty^{26}$ superficie canoniche $F_7$ che passano doppiamente per la $C_7$ assegnata. Con ciò viene dimostrato che: \textit{esistono $\infty^{36}$ superficie canoniche del 7\textsuperscript{o} ordine $F_7$, proiettivamente distinte, le cui curve doppie sono le $\infty^{10}$ curve del 7\textsuperscript{o} ordine e di genere 4 che si definiscono mercè la bisezione del sistema lineare segato sopra un cono quadrico dalle superficie del 7\textsuperscript{o} ordine passanti triplamente per il vertice.}

\textit{Le curve $C_7$ si possono ccaratterizzare\Sic{165} come curve gobbe \Pg{276}iperellittiche di genere $4$, dotate di un punto triplo}: infatti le curve gobbe del 7\textsuperscript{o} ordine di genere 4 iperellittiche sono $\infty^{26}$ e il possesso di un punto triplo costituisce per esse \textit{una} condizione, come appare a priori da ciò che le $g_7^3$ possedenti una terna neutra sopra una curva iperellittica di genere 4 sono definite dal contenere il doppio della $g_2^1$ e perciò dipendono da tre costanti arbitrarie. \NP{} Abbiamo spiegato la costruzione generale delle superficie canoniche $F_7$, dotate di una curva doppia $C_7$: curva di genere 4 iperellittica, dotata di punto triplo. Ma se in luogo di chiedere la costruzione di una $F_7$ con $C_7$ doppia, si domandi quella di una $F_7$ canonica possedente qualche curva multipla di molteplicità superiore a 2, si presenta subito l’esempio semplicissimo della $F_7$ dotata di una retta tripla $a$ e di due coniche doppie in piani per essa. Quando siano assegnate la retta tripla e le due coniche doppie si hanno $\infty^{33} F_7$: infatti staccando i piani delle due coniche si diminuisce il numero dei parametri di 2, e resta la dimensione del sistema delle $F_5$ passanti semplicemente per una retta e per due coniche in piani per essa, che è 31.

Ora si osservi che la curva composta di una retta e di due coniche in piani per essa possiede un invariante assoluto, che è il birapporto dei 4 punti sulla retta. Si avranno quindi $\infty^{34}$ superficie canoniche $F_7$ proiettivamente distinte, che posseggono una retta tripla e due coniche doppie. Si affaccia la domanda: queste $F_7$ rientrano come superficie particolari nella famiglia delle $F_7$ canoniche con $C_7$ doppia, ovvero costituiscono una serie continua distinta di superficie, che dipende soltanto da 34 anzichè da 36 moduli? Se la formula che dà i moduli fosse stabilita senza eccezione nella sua forma più espressiva citata innanzi, la questione verrebbe risolta senz’altro a priori adottando la prima alternativa. Comunque si può riconoscere direttamente in qual guisa le $F_7$ con retta tripla e due coniche doppie sieno particolarizzazioni delle $F_7$ con $C_7$ doppia.

Si tratta di mostrare che le curve dello spazio ordinario $C_2 + C'_2 + 3a$, costituite di due coniche generiche e della retta d’intersezione dei loro piani, rientrano come caso particolare nella famiglia delle nostre $C_7$, e poichè le nominate $C_2 + C'_2 + 3a$ soddisfano alle tre condizioni di possedere un punto triplo e di essere iperellittiche (cioè di contenere una $g_2^1$), basta mostrare che codeste curve composte rientrano nella famiglia delle $C_7$ di genere 4. Ora le $C_7$ di genere 4 dello spazio ordinario si possono ottenere come proiezioni di curve $C_8$ dello spazio $S_4$ da un punto semplice $O$; e fra codeste $C_8$ si trovano delle curve spezzate in due quartiche $C_4$, $C'_4$ di 1\textsuperscript{a} specie passanti doppiamente per $O$ ed aventi ivi lo stesso piano tangente $\alpha$, le quali da $O$ si proiettano in una curva composta della retta tripla $a$ traccia del piano $\alpha$ e delle due coniche $C_2$, $C'_2$ \Pg{277}proiezioni di $C_4$, $C'_4$. Così appare che la curva $C_2 + C'_2 + 3a$ può ritenersi come una particolarizzazione delle nostre $C_7$ iperellittiche e dotate di un punto triplo. Si può vedere direttamente che le condizioni richieste per questa degenerazione della $C_7$, sono in numero di 9, e perciò tutte le curve composte $C_2 + C'_2 + 3a$ rientrano nella famiglia delle nostre $C_7$; come abbiamo già visto ciò porta che le $F_7$ con retta tripla e due coniche doppie figurino entro la famiglia delle generali superficie canoniche con $p = 4$ e $p^{(1)} = 8$, soddisfacendo a 2 condizioni particolari.

Le superficie canoniche $F_7$ che abbiamo imparato a costruire rispondono ai valori dei generi $p = 4$ e $p^{(1)} = 8$ ($p^{(1)}$ genere lineare \textit{assoluto}) quando le curve canoniche $K$ sopra una superficie trasformata $F$ senza curve eccezionali formino un sistema semplice irriducibile e privo di punti base. Se invece si suppone che il sistema $|K|$ abbia su $F$ un \textit{punto base} (semplice), questo sistema avrà il grado effettivo $p^{(2)} - 1 = p^{(1)} - 2 = 6$, e quindi la superficie canonica corrispondente si ridurrà ad una sestica $F_6$, sopra la quale il punto base del sistema canonico dovrà avere per immagine una retta eccezionale contata due volte: codesta retta fa parte semplicemente dal\Sic{166} sistema canonico impuro e figura poi come componente fissa del sistema canonico puro. \NP{} Ora è facile costruire effettivamente una superficie del 6\textsuperscript{o} ordine $F_6$ che possieda una conica doppia assegnata $C$ e nel piano $\gamma$ di questa un tacnodo $O$ il cui piano tacnodale $\alpha$, diverso da $\gamma$, sia parimente assegnato; si ottengono tutte le $F_6$ soddisfacenti alle condizioni indicate per combinazione lineare di due particolari $F_6$: la $F_6$ costituita da una quadrica per $C$ contata due volte, e dal piano $\alpha$ pure contato due volte, e una $F_6$ composta del piano $\gamma$ e di una $F_5$ che passi semplicemente per $C$ ed abbia in $O$ un punto biplanare, toccando con una delle sue falde il piano tacnodale assegnato $\alpha$.

La $F_6$ così costruita possiede di fatto una componente fissa delle curve canoniche, che è la retta $a$ lungo la quale il piano $\alpha\Sic{167}$ tocca $F_6$ e che perciò figura due volte nelle intersezioni di $F_6$ colle $\infty^3$ quadriche aggiunte, costituite da un piano variabile e dal piano fisso $\alpha\Sic{168}$. Designando con $\varrho = 0$ e $-\nu$, il genere e il grado di codesta retta $a$, il genere e il grado di $2a$ varranno rispettivamente: \[ 2 \cdot 0 - \nu - 1 = -(\nu + 1) \qquad \text{e} \qquad -4\nu; \] si può quindi valutare il grado $\bar{p}^{(2)}$ e il genere (virtuale) $\bar{p}^{(1)}$ del sistema canonico impuro su $F_6$ (quest’ultimo è il suo genere relativo):
\[ \begin{aligned} \bar{p}^{(2)} &= 6 - 4\nu + 4 = 10 - 4\nu\\ \bar{p}^{(1)} &= 8 - (\nu + 1) + 2 - 1 = 8 - \nu \qquad (p^{(1)} = 8); \end{aligned} \] \Pg{278}e dalla relazione
\[ \bar{p}^{(2)} = \bar{p}^{(1)} - 1 \] si ricava quindi
\[ \begin{aligned} 10 - 4\nu &= 7 - \nu,\\ \nu &= 1. \end{aligned} \]

Così resta dimostrato a posteriori che la retta $a$ è effettivamente retta eccezionale per $F_6$ ($-\nu = -1$), sicchè per la presenza di essa il genere lineare relativo
\[ \bar{p}^{(1)} = 7 = p^{(1)} - 1 \] e il genere lineare assoluto $p^{(1)} = 8$; inoltre codesta retta, tolta una volta dalle curve canoniche impure, rimane ancora componente fissa delle curve canoniche pure, rispondendo dunque ad un punto base semplice di $|K|$ sopra una superficie trasformata $F$\Note{1}{s152L-1}{Anche in altro modo si può verificare che la $F_6$ è una superficie di genere lineare assoluto $p^{(1)} = 8$ le cui curve canoniche pure possiedono come componente fissa la retta eccezionale. Basta invero trasformare quadraticamente la $F_6$ mediante le quadriche che passano per la conica $C$ e per un punto $A$ di essa; si ottiene così una superficie del 7\textsuperscript{o} ordine con conica tripla, che possiede inoltre un punto doppio (di \textsc{Nöther}) $O$, con un tacnodo infinitamente vicino; codesto punto singolare (immagine di una curva ellittica fondamentale di grado $-1$) dà luogo ad un punto base semplice per le curve canoniche segate dalle quadriche, parti variabili delle superficie cubiche aggiunte.}.

Contiamo ora il numero dei parametri da cui dipendono le nostre $F_6$. Le $F_5$ passanti per la conica $C$ e aventi un punto biplanare $O$ con una falda tangente al piano $\alpha$ dipendono da 37 parametri; e perciò le $F_6$ con conica doppia, tacnodo e piano tacnodale assegnato saranno $\infty^{38}$.

Siccome le singolarità assegnate per le $F_6$ possono trasformarsi proiettivamente in altre singolarità comunque date nello spazio (non possedendo nessun invariante assoluto), ed anzi quelle singolarità sono trasformate in sè stesse da $\infty^3$ omologie, si vede che: \textit{le nostre $F_6$ superficie canoniche con $p = 4$ e $p^{(1)} = 8$, corrispondenti ad un sistema canonico dotato di punto base, dipendono da $35$ invarianti assoluti o moduli.}

Anche qui il numero dei moduli è minore di quello (36) che appartiene alle superficie canoniche $F_7$, sicchè si è indotti a chiedere se le dette $F_6$ costituicsano\Sic{169} una particolarizzazione delle $F_7$, corrispondente alla degenerazione di questa in una $F_6$ e in un piano.

Ci limiteremo ad accennare in qual modo la cosa possa realizzarsi. Se alla nostra $F_6$ si somma il piano $\gamma$ si ottiene una superficie $F_7$ che possiede la conica tripla $C$ ed inoltre due rette doppie infinitamente vicine coincidenti con $a$; la stessa $F_7$ si può ritenere dotata \Pg{279}soltanto della conica tripla $C$ e della retta doppia $a$, ritenendo come virtualmente inesistente la retta doppia infinitamente vicina ad $a$, che vogliamo considerare come linea di connessione fra la $F_6$ e il piano $\gamma$; così la $F_7$ composta avrà il genere (numerico) della $F_6$, che andrebbe aumentato di zero (genere del piano) e di zero (genere della linea di connessione). Si tratta di riconoscere che la $F_7$ degenere definita in tal guisa, tenuto conto della singolarità puntuale che la nostra costruzione viene ad assegnarle nel punto $O$, può considerarsi come caso particolare di una $F_7$ canonica con curva doppia $C_7$ d’ordine 7 e genere 4 (iperellittica e dotata di un punto triplo). A tale scopo gioverà considerare la detta $C_7$ come proiezione da un punto $P$ di una $C_8$ d’ordine 8 e genere 4 dello spazio $S_4$, e quindi far degenerare la $C_8$ in una curva $C_6$ di genere 3 appartenente ad un cono quadrico di vertice $P$ ed avente in $P$ un punto doppio, e in due rette $a$ ed $o$ incidenti fra loro, la prima delle quali sia una corda di $C_6$ e l’altra passi per $P$: la proiezione di questa $C_8$ degenere, da $P$ nello spazio ordinario, potrà ritenersi come curva limite di una $C_7$ variabile che venga a degenerare in una conica tripla $C$ e in una retta $a$ giacente nel piano di $C$; questa curva degenere va completata col sommarle una curva infinitesima costituita dall’intorno del punto $O$ traccia della retta $o$, in un piano per $a$. Si comprende in tal modo come anche il \textit{possesso del tacnodo della $F_6$ possa risultare come limite del possesso della curva doppia $C_7$ che definisce la famiglia delle $F_7$.}

\textit{Nota.} -- Per approfondire lo studio delle superficie con $p = 4$ e $p^{(1)} = 8$ occorre esaminare i casi in cui il sistema canonico $|K|$, irriducibile nelle sue componenti variabili, appartenga ad una involuzione, dando luogo ad una superficie canonica multipla. Si è condotti ad esaminare superficie canoniche costituite da cubiche $F_3$ doppie, ovvero da quadriche $F_2$ doppie o triple. Senza indugiarci su questo esame ci limiteremo a indicare alcune famiglie notevoli che in tal guisa si ottengono.

Anzitutto si trova una $F_3$ doppia che risponde al caso in cui le $K$, appartenenti ad un’involuzione razionale $I_2$ (considerate sopra una trasformata senza curve eccezionali), abbiano un punto base. La $F_3$, come nel precedente paragrafo, si riconosce a sezioni piane ellittiche (cioè non rigata) e la sua curva di diramazione risulta ora una curva d’ordine $2p^{(1)} - 2 = 14$. Rappresentando codesta $F_3$ sopra il piano si ottiene un \textit{piano doppio con curva di diramazione $C_{12}$ d’ordine $12$, dotata di $5$ punti $4$-pli e d’un punto $[3,3]$}. Effettivamente questo piano doppio ha come immagini (doppie) delle curve canoniche le cubiche per i 6 punti singolari di $C_{12}$ e perciò
\[ p = 4,\qquad p^{(1)} = 8. \]

\leavevmode \Pg{280}Ora si può riconoscere che \textit{la famiglia delle superficie, coi generi $p = 4$ e $p^{(1)} = 8$, definita dai nominati piani doppi rientra in quella delle $F_6$ canoniche semplici}, che corrispondono al caso di un sistema canonico dotato di punto base. Infatti si considerino le cubiche aggiunte ad una delle dette $F_6$, cioè passanti per la sua conica doppia $C_2$ e per il suo tacnodo $O$ (nel piano di $C_2$); fra queste superficie se ne prenda una $F_3$ che tocchi in $O$ il piano tacnodale di $F_6$ e si costruisca il fascio
\[ F_3^2 + \lambda F_6 = 0. \]

In questo fascio, per $\lambda = 0$, si vede la $F_6$ degenerare con continuità nella $F_3^2$, con curva di diramazione d’ordine 14, sezione delle $F_6$ fuori di $C_2$: della curva di diramazione viene a far parte la retta che, contata due volte, costituisce la sezione ulteriore di $F_6$ col piano di $C_2$.

Una seconda famiglia di superficie canoniche multiple è quella delle \textit{quadriche doppie} riferibili al tipo del \textit{piano doppio con curve di diramazione $C_{12} = r + C_{11}$ comprendente una retta eccezionale $r$ ed una $C_{11}$ d’ordine $11$ dotata di due punti $4$-pli infinitamente vicini $AA_1$ su $r$ e di due punti $[3,3]$ $B$ e $D$, uno dei quali $B$, appartenga ancora alla retta $r$} (essendo il punto triplo infinitamente vicino $B_1$ fuori di $r$). Le immagini doppie delle curve canoniche $K$ sono qui le coniche per $A$ e $D$, completate dalla retta eccezionale $AA_1D\Sic{170}$; perciò
\[ p = 4 \qquad \text{e} \qquad p^{(1)} = 8, \] e sopra un modello della superficie senza curve eccezionali le curve canoniche avranno 3 punti base. La domanda se questi piani doppi rientrino nella famiglia definita dalle superficie canoniche $F_7$ o in quella delle $F_6$ (sistema canonico puro semplice con un punto base o una componente fissa eccezionale) sembra dovere ricevere risposta negativa, sebbene il numero dei moduli da cui codesti piani doppi dipendono sia 33, cioè inferiore a quello delle dette $F_7$ (che ne hanno 36) e delle $F_6$ (che ne hanno 35). Invero non si vede come una superficie composta di una quadrica doppia e di due piani possa possedere le singolarità caratteristiche della $F_6$.

Non c’indugeremo oltre sulle superficie canoniche multiple coi generi $p = 4$ e $p^{(1)} = 8$, lasciando il problema delle quadriche triple canoniche coi detti generi; diremo soltanto che una ricerca di \textsc{G.~Pompilj} (che avremo occasione di citare nel seguito) riesce ad escludere l’esistenza di questo tipo.

Infine ci limiteremo a segnalare che, per una classificazione completa delle superficie con $p = 4$ e $p^{(1)} = 8$, converrebbe ancora esaminare le superficie canoniche multiple che potrebbero nascere in corrispondenza all’ipotesi di curve canoniche riducibili con una parte fissa, le cui componenti variabili sieno di genere $< p^{(1)}$.

\Opens{281}%
\Sec{sec.VIII.5}{5}{Superficie con $p = 4$ e $p^{(1)} = 9$.}{Superficie con p = 4 e p⁽¹⁾ = 9}

Le superficie canoniche $F_8$ di genere $p = 4$ e genere lineare (assoluto) $p^{(1)} = 9$ con un sistema canonico irriducibile semplice, senza punti base, si lasciano costruire con lo stesso metodo adoperato innanzi per $p^{(1)} = 7,8$. La $F_8$ deve possedere, secondo le nostre formule
\[ t = 4 \] punti tripli, ed una superficie aggiunta $\Phi_3$ avente, in questi, 4 punti doppi. Occorre considerare le $F_9\Sic{171}$ che passano triplamente per i 4 punti doppi di $\Phi_3$ e dimezzare il sistema lineare delle curve da esse segate su $\Phi_3$.

Ricorrendo alla consueta rappresentazione della $\Phi_3$ sopra un piano, dove le sezioni piane hanno per immagini delle curve $C_3$ passanti per tre coppie di punti infinitamente vicini, $PP_1$, $QQ_1$ ed $RR_1$, sopra una conica, il sistema metà da noi ricercato vien dato dalle curve del 9\textsuperscript{o} ordine,
\[ C_9(P^4P_1Q^4Q_1R^4R_1). \]

Queste curve sono sulla $\Phi_3$ $\infty^{21}$ curve del 12\textsuperscript{o} ordine $C_{12}$ di genere 10 e a priori costituiscono possibili curve doppie di superficie canoniche $F_8$. Ora osserviamo che una $C_{12}$ la quale sia curva doppia per una $F_8$ irriducibile sarà pure doppia per $\infty^{13} F_8$, giacchè staccando la $\Phi_3$ aggiunta restano $\infty^{12}$ superficie del 5\textsuperscript{o} ordine $F_5$ passanti per la stessa $C_{12}$. Siccome le superficie cubiche con 4 punti doppi sono $\infty^{15}$, fra loro proiettivamente identiche, le nostre $C_{12}$ appartengono ad una famiglia che dipende da 21 invarianti assoluti. Se ammettiamo che ciascuna $C_{12}$ sia curva doppia per una (e quindi per $\infty^{13}$) $F_8$ irriducibile, si avranno $\infty^{34} F_8$ proiettivamente distinte, cioè il numero dei moduli delle nostre superficie canoniche verrà dato esattamente dalla formula
\[ M = 10p - 2p^{(1)} + 12 = 40 - 18 + 12 = 34. \]

Le ragioni esposte nel Cap.~V, \S\ 13, che tendono a stabilire l’anzidetta espressione di $M$ almeno come limite inferiore del numero dei moduli per le superficie di genere $p > 3$ (a sistema canonico semplice), inducono a ritenere che di fatto tutte le $C_{12}$ definite innanzi siano curve doppie per effettive $F_8$ irriducibili (ciascuna per $\infty^{13}$ di queste). Il risultato così induttivamente conseguito si può confermare col metodo di \textsc{Franchetta}, e così viene anche, almeno verosimilmente, confermato per questa classe di superficie il computo dei moduli, secondo la formula scritta innanzi. Anzitutto si riconosce che \textit{esistono effettivamente superficie canoniche irriducibili $F_8$ aventi \Pg{282}una $C_{12}$ doppia}, e ciò almeno quando questa $C_{12}$ sia curva doppia per una superficie razionale $F'_8$, dotata altresì di un punto quadruplo isolato: le $F_8$ che vengono associate in tal guisa ad una $F'_8$ razionale, si ottengono per combinazione lineare della $F'_8$ con le superficie composte della subaggiunta $\Phi_3$ e di una $F_5$ passante per la stessa $C_{12}$. Quanto alla esistenza effettiva delle $F'_8$ razionali, si dimostra ricorrendo al sistema rappresentativo di esse nel piano, che è un sistema lineare $\infty^3$ di curve di genere $p^{(1)} = 9$ con serie caratteristica autoresidua, quale può definirsi per esempio mediante le curve di undicesimo ordine $C_{11}\,(A_1^3\Dots A_{12}^3\ B_1\Dots B_5)$ dove i 17 punti $A$ e $B$ appartengono ad una curva fondamentale del settimo ordine $K_7\,(A_1^2\Dots A_{12}^2\ B_1\Dots B_5)$. \NP{} Dopo avere così dimostrato che esistono superficie canoniche irriducibili $F_8$, si è condotti altresì ad ammettere che il \textit{numero dei moduli} da cui esse dipendono è esattamente
\[ M = 10p - 2p^{(1)} + 12 = 34, \] e quindi che tutte le $C_{12}$ ottenute dal problema di bisezione spiegato innanzi sono effettivamente curve doppie di superficie canoniche $F_8$; questa affermazione si giustifica almeno ove si ammetta che l’imposizione di un punto quadruplo alle nostre $F_8$, porti per esse 17 condizioni e non meno; giacchè si ritrova in tal guisa il numero $(34 - 17 = 17)$ degli invarianti assoluti delle $F'_8$ razionali, quale si lascia valutare dalla rappresentazione piana.

\textit{Nota.} -- Anche per $p = 4$ e $p^{(1)} = 9$ s’incontrano superficie canoniche multiple, che possono dar luogo a diversi casi. Ci limiteremo a segnalare due casi. Anzitutto la $F_4$ doppia a sezioni piane di genere 2 (cioè dotata d’una retta doppia) con curva di diramazione d’ordine 12, la quale si lascia rappresentare sul \textit{piano doppio con curva di diramazione $C_{14}$ d’ordine $14$, dotata d’un punto $6$-plo $O$ e di $8$ punti $4$-pli, $A_1A_2\Dots A_8$}. Qui le curve canoniche hanno per immagini (doppie) le quartiche per $O^2A_1A_2\Dots A_8$, sicchè risulta appunto
\[ p = 4 \qquad \text{e} \qquad p^{(1)} = 9. \]

È agevole riconoscere che il nominato piano doppio o la corrispondente $F_4^2$, rientrano, come \textit{caso particolare, nella famiglia delle superficie con $p = 4$ e $p^{(1)} = 9$} definita dalle $F_8$ semplici. Ciò risulta, con tutta sicurezza, dal computo dei moduli, perchè gli invarianti proiettivi della $C_{14}$ di diramazione del detto piano doppio sono in numero di
\[ 119 - 19 - 64 - 8 = 28, \] e questo numero riesce inferiore al numero dei moduli della famiglia cui le $F_4^2$ appartengono, che è certo
\[ M \geq 9p - 2p^{(1)} + 12 = 30. \]

\leavevmode \Pg{283}Un secondo caso notevole in cui ---~per $p = 4$ e $p^{(1)} = 9$~--- s’incontra una superficie canonica multipla è quello della cubica $F_3$ doppia, con curva di diramazione d’ordine 16, la quale si lascia rappresentare sul \textit{piano doppio con $C_{12}$ di diramazione dotata di $4$ punti $4$-pli, $A_1A_2A_3A_4$, e di $2$ punti $[3,3]$: $B_1$ e $B_2$}. Qui le immagini delle curve canoniche $K$ sono date dalle cubiche per $A_1A_2A_3A_4B_1B_2$; e si hanno due punti base di $|K|$ in corrispondenza a $B_1$ e $B_2$. I nostri piani doppi dipendono da 32 invarianti o moduli; non ci fermeremo ad investigare se essi rientrino o meno nella famiglia definita dalle $F_8$ semplici, cui appartengono $10p - 2p^{(1)} + 12 = 34$ moduli.

\Sec{sec.VIII.6}{6}{Superficie con $p = 4$ e $p^{(1)} > 9$.}{Superficie con p = 4 e p⁽¹⁾ > 9}

Le difficoltà che già appariscono nella costruzione delle superficie canoniche $F_8$, con $p = 4$ e $p^{(1)} = 9$, vanno crescendo quando si passi ai valori superiori del $p^{(1)}$. Il metodo che abbiamo seguito porta anzitutto alla bisezione d’un sistema lineare sopra una superficie $\Phi_{n-5}$ ($n = p^{(1)} - 1$), problema che non si lascia più risolvere così semplicemente quando si tratta di superficie non razionali. E questo caso si presenta già per le $F_9$ con $p^{(1)} = 10$; poichè s’incontra qui una superficie aggiunta $\Phi_4$ d’ordine 4, con
\[ t = 10 \] punti doppi, e si tratta di dimezzare il sistema lineare segato sulla $\Phi_4$ dalle superficie $F_9$ d’ordine 9 che passano triplamente per questi 10 punti doppi.

Il problema che così si presenta per $p^{(1)} = 10, 11,\Dots$ dà luogo alle seguenti osservazioni: \NP{} 1\textsuperscript{o}) Non si può in generale affermare che la bisezione del sistema segato sopra una $\Phi_{n-5}$ con $t$ punti doppi dalle $F_n$ passanti triplamente per essi sia possibile, e nemmeno che essa dia un sistema univocamente determinato.

2\textsuperscript{o}) In ogni caso occorrerebbe ancora decidere se le ipotetiche curve $C$ del sistema metà anzidetto, tutte o in parte, siano effettivamente curve doppie per superficie $F_n$ irriducibili.

3) Dalle osservazioni 1\textsuperscript{a}) e 2\textsuperscript{a}) segue che le superficie canoniche (semplici) dello spazio ordinario ($p = 4$, $p^{(1)} = n + 1$), anzichè costituire un unico sistema continuo, potranno dar luogo per i valori di $n > 8$ a più famiglie distinte (forse possedenti lo stesso numero di moduli $M = 10p - 2p^{(1)} + 12 = 50 - 2n$). Questa circostanza \Pg{284}non può sorprendere chi ha già visto, per i più piccoli valori di $n$, esistere diverse famiglie distinte di superficie coi generi $p$ e $p^{(1)}=n+1$, in corrispondenza alle superficie canoniche multiple.

Comunque, se la presente formula $M=48-2n\Sic{172}$ sia giusta, per i valori maggiori di $n$, si troverebbe per $n$ il limite superiore $n=24$ e quindi $p^{(1)}=25$.

Ma non si può affermare che questi limiti vengano realmente raggiunti, e neppure che essi non possano venire superati. Il metodo di Franchetta, che fa dipendere la costruzione delle superficie $F_n$ da quella delle superficie razionali $F'_n$ con punto quadruplo isolato, vale soltanto a garantire l’effettiva esistenza delle superficie canoniche $F_n$ fino all’ordine $n=10$.

4\textsuperscript{o}) Sebbene i risultati di questa analisi si concludano in qualche modo negativamente, lasciando insoluti i più vitali problemi, pure l’analisi stessa riesce a confermare l’intuizione di Noether, che le superficie non possano possedere in generale altri caratteri numerici indipendenti, che il $p_a$ e il $p^{(1)}$; infatti, le superficie canoniche semplici $F_n$ (qui considerate per il valore $p=4$) non sembrano dar luogo ad altri caratteri numerici non dipendenti dal $p_a$ e dal $p^{(1)}$, giacchè tutti i caratteri della curva doppia (definita da una bisezione sopra la $\Phi_{n-5}$ aggiunta) riusciranno perfettamente definiti. Tuttavia conviene fare qualche riserva per ciò che concerne le superficie canoniche $F_n$ multiple, se queste (anche per valori più alti del $p^{(1)}$) possano dar luogo a famiglie distinte dalle semplici: qui interverrebbe come nuovo carattere l’ordine $m$ di molteplicità di $F_n$ o anche il numero $s$ dei punti base del sistema canonico puro essendo
\[ nm+s=p^{(1)}-1. \]

\Sec{sec.VIII.7}{7}{Superficie canoniche con $p=5$ e $p^{(1)}=9$.}{Superficie canoniche con p=5 e p⁽¹⁾=9}

Il metodo che abbiamo disegnato innanzi per la costruzione delle superficie canoniche, di genere $p=4$, nello spazio ordinario $S_3$, si può anche applicare alla costruzione delle superficie di genere $p>4$: senza uscire dall’ordinario $S_3$, si riuscirà a costruire in questo delle superficie canoniche non normali, proiezioni, da punti esterni, di superficie canoniche normali di un iperspazio.

Il più semplice esempio si ha per $p=5$ e $p^{(1)}=9$. Qui si tratta di una superficie canonica $F'_8$, d’ordine $p^{(1)}-1=8$, che dovrà avere una curva doppia del 12\textsuperscript{o} ordine $C_{12}$, appartenente alla superficie cubica aggiunta $\Phi_3$. Quando $p=4$, la $\Phi_3$ deve possedere \Pg{285}4 punti doppi e la $C_{12}$ risulta dalla bisezione del sistema lineare delle $C_{24}$ segate su $\Phi_3$ dalle superficie dell’8\textsuperscript{o} ordine che passano triplamente per questi 4 punti; invece per $p=5$ si trova $t=0$; quindi si ha una superficie cubica $\Phi_3$ affatto generale, e sopra questa si deve dimezzare il sistema delle $C_{24}$ intersezioni complete colle superficie d’ordine 8. Ciò conduce alle curve $C_{12}$ intersezioni complete della $\Phi_3$ con superficie del 4\textsuperscript{o} ordine $F_4$; e ciascuna delle $C_{12}$ è effettivamente doppia per $\infty^4\Sic{173}$ superficie $F'_8$. Ognuna di queste $F'_8$, possedendo $\infty^4$ superficie aggiunte $\Phi_4$ (per $C_{12}$) appare proiezione da un punto esterno di una superficie canonica $F_8$ normale nello spazio $S_4$. La $F_8$ canonica normale dello $S_4$ si riconosce tosto essere intersezione completa di una quadrica a tre dimensioni $V_3^2$ e di una varietà del 4\textsuperscript{o} ordine $V_3^4$. Infatti il sistema delle superficie $\Phi_4$ aggiunte ad $F'_8$ nello spazio $S_3$, rappresenta un monoide del 4\textsuperscript{o} ordine $V_3$, che dal suo punto triplo $O$ (corrispondente alla $\Phi_3$ per $C_{12}$) si proietta semplicemente sullo spazio $S_3$. Le superficie dell’8\textsuperscript{o} ordine $F_8\Sic{174}$ passanti doppiamente per $C_{12}$ appaiono quindi immagini delle intersezioni complete del detto monoide con le quadriche $V_3^2$. Aggiungasi che per una $F_8$ di $S_4$ passeranno $\infty^{15}$ varietà del 4\textsuperscript{o} ordine $V_3^4$, fra cui ce n’è una che possiede un punto triplo in un punto assegnato dello spazio stesso.

Concludiamo pertanto: \textit{le superficie di genere $p=5$ e di genere lineare assoluto} $p^{(1)}=9$ (con sistema canonico irriducibile semplice, senza punti base) \textit{si lasciano rappresentare in generale sopra superficie canoniche $F_8$ dello spazio $S_4$, intersezioni complete di una quadrica e di una varietà del 4\textsuperscript{o} ordine.}

Aggiungasi che le nominate superficie canoniche $F_8$ di $S_4$ posseggono 44 invarianti assoluti, e così si trova ancora che il numero dei \textit{moduli} da cui dipendono le superficie con $p=5$ e $p^{(1)}=9$ è dato dalla formula
\[ M=10p-2p^{(1)}+12=44. \]

Ogni altra superficie, diversa dalla canonica, coi caratteri $p=5$, $p^{(1)}=9$ (e con sistema canonico puro irriducibile, semplice) può agevolmente trasformarsi nella superficie canonica $F_8$. Per esempio si consideri la superficie del 6\textsuperscript{o} ordine $F_6$ con conica doppia $C$ nello spazio ordinario $S_3$. Questa $F_6$ è proiezione sullo $S_3$ di una superficie $F_8$ dotata di un punto doppio $O$, che è intersezione completa di una quadrica $V_3^2$ (rappresentata sullo $S_3$ dalle superficie del 2\textsuperscript{o} ordine per $C$) e di una varietà del 4\textsuperscript{o} ordine $V_3^4$; infatti, presa insieme col piano di $C$ contato 2 volte, la $F_6$ costituisce una particolare $F'_8$ passante 4 volte per la conica $C$.

\Opens{286}%
\Sec{sec.VIII.8}{8}{Superficie con $p = 5$ e $p^{(1)} = 10$.}{Superficie con p = 5 e p⁽¹⁾ = 10}

Passando ora alle superficie $F$ con $p = 5$ e $p^{(1)} = 10$ (con sistema canonico irriducibile, semplice) daremo anzitutto un esempio in cui è facile costruire la relativa superficie canonica $F_9$, d’ordine 9 ($= p^{(2)} = p^{(1)} - 1$) nello spazio $S_4$. Invero si consideri in $S_3$ la $F = F_6$ del 6\textsuperscript{o} ordine con 5 punti tripli $A_1A_2\Dots A_5$, per cui si ha appunto $p = 5$ e $p^{(1)} = 10$. Le quadriche dello $S_3$, passanti semplicemente pei 5 punti suddetti, sono le superficie $\Phi_2$ ($= \Phi_{n-4}$) aggiunte alla $F_6$ ($= F_n$), secanti su $F_6$ le curve canoniche. Ora il sistema di tali $\Phi_2$ rappresenta una varietà cubica $V_3^3$ dello spazio $S_4$, $V_3^3$ particolare (studiata da \textsc{Segre} e \textsc{Castelnuovo}) che è dotata di 10 punti doppi in corrispondenza ai 10 spigoli del pentaedro $A_1A_2\Dots A_5$. Su questa $V_3^3$ le varietà cubiche dello $S_4$ (che in generale non passano per alcuno dei punti doppi) segano superficie $F_9$ del 9\textsuperscript{o} ordine, aventi per immagini in $S_3$ le $F_6$ che passano triplamente per $A_1A_2\Dots A_5$. Pertanto la $F_6$ di $S_3$ si lascia trasformare in una superficie canonica $F_9$ dello $S_4$, intersezione completa di due varietà cubiche di questo spazio, una delle quali è una $V_3^3$ dotata di 10 punti doppi.

Ma le $F_6$ con 5 punti tripli da cui siamo partiti costituiscono soltanto una famiglia particolare di superficie con $p = 5$ e $p^{(1)} = 10$, ed è chiaro che ogni altra superficie con tali caratteri darà luogo in generale ad una $F_9$ canonica dello $S_4$ intersezione completa di due varietà cubiche: imperocchè su tale $F_9$ si riconosce facilmente che le $\infty^{34}$ varietà cubiche\Sic{175} $S_4$ segano un sistema lineare completo (aggiunto al sistema segato dalle quadriche) di dimensione 32. \NP{} D’altra parte tutte le $F_9$ di $S_4$, intersezioni complete di due varietà cubiche, formano un sistema continuo coi medesimi caratteri $p = 5$ e $p^{(1)} = 10$, sicchè si può dire che il \textit{tipo generale delle superficie semplici, corrispondenti ai generi $p = 5$ e $p^{(1)} = 10$, è la superficie $F_9$ di $S_4$ intersezione completa di due varietà cubiche}, la quale dipende da
\[ 2 \cdot 34 - 2 - 24 = 42 \] invarianti assoluti e perciò possiede $M$ moduli:
\[ M = 10p - 2p^{(1)} + 12 = 42. \]

È interessante vedere come la nominata superficie canonica si lasci costruire col metodo spiegato nei precedenti paragrafi, a partire da una sua proiezione dello stesso ordine, che è una superficie canonica non normale $F'_9$ dello spazio $S_3$, dotata d’una curva doppia $C_{18}$ d’ordine 18, appartenente ad una superficie del 4\textsuperscript{o} ordine $\Phi_4$. Perciò giova rilevare che la proiezione $F'_9$ di una $F_9$, fatta da un punto esterno $O$, deve possedere $t = 6$ punti tripli, $B_1B_2\Dots B_6$, i \Pg{287}quali rispondono alle 6 rette per $O$ della varietà cubica che passa per $F_9$ e per $O$ stesso\Note{1}{s155R-1}{È noto ed ovvio che sopra una $V_3^3$ di $S_4$, e per un punto $O$ di essa, vi sono 6 rette, le quali appartengono alla superficie sezione di $V_3^3$ collo spazio $S_3$ tangente in $O$, e perciò stanno sul cono quadrico osculatore a questa in $O$.}, e quindi appartengono ad una conica $C_2$\Note{2}{s155R-2}{A priori si potrebbe credere che le superficie del 4\textsuperscript{o} ordine con 6 punti doppi sopra una conica costituiscano un sistema contenuto in un altro sistema più ampio di $\Phi_4$ con 6 punti doppi, non più appartenenti ad una conica. In realtà le superficie del 4\textsuperscript{o} ordine con 6 punti doppi si distribuiscono in più sistemi continui $\infty^{28}$, uno dei quali, non ampliabile, è costituito appunto dalle $\Phi_4$ con i 6 punti doppi sopra una conica. Che vi siano $\Phi_4$ con 6 punti doppi non appartenenti ad una conica si vede subito, fissando 5 punti doppi in posizione generica, $A_1$, $A_2,\ldots,$ $A_5$, e imponendo quindi un punto doppio (in posizione non assegnata) alle $\Phi_4$ del sistema lineare di dimensioni $34 - 20 = 14$, così definito: si ottengono in tal guisa $\infty^{28}\Phi_4$ con 6 punti doppi, non appartenenti ad un piano. Ma, d’altra parte, se s’impone ad una $\Phi_4$ di possedere un piano tangente lungo una conica $C$, le $\infty^4$ sestiche segate sulla $\Phi_4$ dalle quadriche per $C$ (fra le quali si trovano $\infty^2\Sic{176}$ quadriche spezzate nel piano di $C$ e in un altro piano variabile), incontreranno la $C$ in 6 punti fissi, che risultano doppi per $\Phi_4$; ora è facile vedere che l’imposizione di un piano tangente lungo una conica, porta appunto per $\Phi_4$ 6 condizioni (quali si esprimono esigendo che $\Phi_4$ contenga una conica autoresidua rispetto al sistema delle sezioni piane): si deduce quindi che le $\Phi_4$ con 6 punti doppi sopra una conica formano esse pure un sistema continuo $\infty^{28}$ di superficie del 4\textsuperscript{o} ordine con 6 punti doppi. \NP{} Riteniamo che sopra una superficie $\Phi_4$, dotata di 6 punti doppi non appartenenti ad una conica, non sia generalmente possibile bisecare il sistema segato dalle superficie del 9\textsuperscript{o} ordine che passano triplamente per i 6 punti: il problema andrebbe esaminato rappresentando la $\Phi_4$ sopra un piano doppio, per proiezione da uno dei suoi punti doppi.}.

Ora si vede che la $C_{18}$ doppia di $F'_9$ deve appartenere ad un sistema metà di quello segato sulla $\Phi_4$ aggiunta delle\Sic{177} superficie di 9\textsuperscript{o} ordine passanti triplamente per i 6 punti $B_1B_2\Dots B_6$, che sono doppi per la detta $\Phi_4$. La bisezione di questo sistema $|C_{36}|$ si ottiene facilmente osservando che le $C_{18}$ del richiesto sistema metà si lasciano definire come curve appartenenti al sistema somma del sistema $|C_{16}|$, segato su $\Phi_4$ dalle superficie generali del 4\textsuperscript{o} ordine passanti per $B_1B_2\Dots B_6$, e della conica $C_2$ secondo la quale il piano di $C_2$ tocca $\Phi_4$. \NP{} La $\Phi_4$ è una superficie regolare di genere 1, con curva canonica d’ordine zero, e perciò ogni sistema lineare privo di punti base (in punti semplici) su di essa ha la dimensione eguale al genere $\pi$. Pertanto il sistema $|C_{16}|$, di grado $64 - 2 \cdot 6 = 52$, ha il genere eguale alla dimensione $26 + 1 = 27$. Sommando al $|C_{16}|$ la conica $C_2$ di genere 0, che sega la $C_{16}$ (fuori di $B_1B_2\Dots B_6$) in 2 punti, si ottengono $C_{18}$ di genere
\[ \pi = 27 + 0 + 2 - 1 = 28. \]

\leavevmode \Pg{288}Quindi anche la dimensione del sistema $|C_{18}|$ vale 28, e supera di 1 quella del sistema $|C_{16}|$ cui si sommi la conica fissa $C_2$: ciò significa che il sistema $|C_{18}|$ è irriducibile. Ordunque abbiamo ottenuto sopra la $\Phi_4$ con 6 punti doppi $B_1B_2\Dots B_6$ appartenenti ad una conica, $\infty^{28}$ curve $C_{18}$, generalmente irriducibili, dotate di 6 punti tripli in $B_1B_2\Dots B_6$, che sono a priori «\,possibili\,» curve doppie per superficie canoniche non normali $F'_8\Sic{178}$. Ammettiamo che, fra queste $C_{18}$, ve ne siano $\infty^x$ $(x\leq 28)$ per cui passino doppiamente effettive superficie $F'_9$ irriducibili. Ognuna di queste $C_{18}$ appartiene allora, come curva doppia, a $\infty^5 F'_9$ irriducibili, essendovi già una e quindi $\infty^4 F'_9$ spezzate nella $\Phi_4$ e in una $F_5$ per essa. Si avranno quindi $\infty^{x+5} F'_9$ con curva doppia $C_{18}$ appartenente ad una data $\Phi_4$ (dotata di 6 punti doppi sopra una conica). Ma vi sono $\infty^{14}\Phi_4$ cogli stessi 6 punti doppi e, mutando questi, si ottengono $\infty^{28}\Phi_4$, sicchè si avranno, nello spazio $S_3$, $\infty^{28+x+5}F'_8\Sic{179}$; fra queste ve ne sono $\infty^{15}$ proiettivamente identiche ad una data, e $\infty^{19}$ birazionalmente identiche rispondenti a proiezioni di $F_9$ dello $S_4$ da $\infty^4$ centri diversi; perciò il numero delle $F'_9$ e delle $F_9$, birazionalmente distinte, cioè il numero dei moduli delle dette superficie canoniche risulta:
\[ M=28+x+5-19=x+14, \] e poichè si sa d’altra parte che
\[ M=42, \] si deduce
\[ x=28. \]

Vuol dire che «\,\textit{tutte le curve $C_{18}$ ottenute dalla bisezione indicata innanzi, sono curve doppie di superficie canoniche non normali $F'_9$, effettivamente esistenti e generalmente irriducibili}\,».

Terminiamo proponendo allo studioso alcune

\textit{Domande.} -- Se fra le superficie a sistema canonico semplice, per $p=5$ e $p^{(1)}=10$, esistono o meno superficie su cui questo sistema possegga un punto base, conducenti perciò a superficie canoniche $F_8$ di $S_4$, o a $F'_8$ dello $S_3$, con curva doppia $C_{11}$ d’ordine 11. E se tali superficie rientrino come casi particolari nella famiglia delle $F_9$, o delle $F'_9$, con 42 moduli, che abbiamo descritta. Se, d’altra parte, rientrino come casi particolari nella famiglia delle $F_9$, o delle $F'_9$, superficie in cui il sistema canonico (possedente un punto base) è composto con un’involuzione razionale $I_2$, cioè $F_8$ che si riducono ad $F_4$ doppie, rappresentabili sul piano doppio con curva di diramazione $C_{12}$, d’ordine 12, dotata di 4 punti 4-pli e d’un punto $[3,3]$: si noti che questo piano doppio ha giusto i caratteri $p=5$ e $p^{(1)}=10$, e che dipende soltanto da 41 moduli.

\leavevmode \Pg{289}\textit{Nota.} -- Passando al caso $p=5$ e $p^{(1)}=11$, si osservi ora il \textit{piano doppio con $C_{12}$ di diramazione dotata di 3 punti 4-pli e di 2 punti $[3,3]$, che ha i generi $p=5$ e $p^{(1)}=11$ e il sistema canonico (non semplice) con 2 punti base}: questo piano doppio, che conduce ad una quartica canonica doppia con $C_{18}$ di diramazione, dipende da 40 moduli. Se le superficie canoniche semplici $F_{10}$ di $S_4$ (con $p=5$ e $p^{(1)}=11$) dipendono egualmente da $M=10p-2p^{(1)}+12=40$ moduli, vuol dire che, come è da ritenere probabile, si avranno per $p=5$ e $p^{(1)}=11$ \textit{due famiglie distinte} di superficie: le $F_{10}$ e le $F_4$ doppie indicate. Qui giova avvertire che esistono certo $F_{10}$ canoniche semplici dello spazio $S_4$; si ottengono particolari $F_{10}$ (dotate di una retta doppia) partendo da una $F_6$ dello spazio ordinario con 4 punti tripli e 1 tacnodo.

\Sec{sec.VIII.9}{9}{Le superficie sopra una varietà a 3 o più dimensioni.}{Le superficie sopra una varietà a 3 o più dimensioni}

Anzichè proseguire l’analisi dei precedenti paragrafi, preferiamo indicare come possano ottenersi notevoli esempi di superficie canoniche iperspaziali, con costruzione diretta, in rapporto alla geometria delle varietà a più di 2 dimensioni.

Quando si passa dalle superficie alle varietà a 3 o più dimensioni, s’incontrano tre ordini di proprietà:

1\textsuperscript{o}) proprietà di ordine generale, che si presentano come naturale estensione di quelle delle curve e delle superficie, e che quindi è lecito ritenere come note; alcune di queste sono già indicate da \textsc{M.~Noether} nella sua memoria fondamentale dei Math. Ann. Bd.~8;

2\textsuperscript{o}) proprietà più o meno previste o prevedibili come estensione di quelle delle superficie, che tuttavia possono esigere dimostrazioni meno evidenti, e talvolta anche difficili;

3\textsuperscript{o}) proprietà affatto nuove ed inaspettate che non hanno alcun riscontro nella teoria delle superficie\Note{1}{s156R-1}{Come esempio ricordiamo i risultati di \textsc{Fano} ed \textsc{Enriques} intorno alle questioni di razionalità; involuzioni dello spazio non razionali; diversi tipi di varietà contenenti una congruenza di curve razionali, ecc. \NP{} Fra i lavori sulla geometria delle varietà citiamo: \textsc{F.~Severi}, \textit{Fondamenti per la geometria sulle varietà algebriche} (Rend. del Circ. Mat. di Palermo, vol.~XXVIII, 1909). \textsc{A.~Rosenblatt}, \textit{Varietà algebriche a tre e più dimensioni} (Atti del Congresso Internazionale dei Matematici, 1928) che è un rapporto completo dei risultati conseguiti in questo campo. In esso si trovano anche estese indicazioni bibliografiche. \textsc{B.~Segre}, \textit{\Lang{french}{Quelques résultats nouveaux dans la géométrie sur une $V_3$ algébrique}} (Mémoires de l’Académie R. de Belgique 2\textsuperscript{e} s., t.~XIV, 1936).}.

\leavevmode \Pg{290}Prenderemo in considerazione soltanto il primo ordine di problemi concernenti la teoria generale dei sistemi lineari di superficie che appartengono ad una varietà a 3 dimensioni, i sistemi aggiunti, il sistema canonico, e gli invarianti a cui esso dà luogo.

Per semplicità di discorso ci riferiamo ad una varietà a 3 dimensioni $V$, priva di singolarità in un conveniente iperspazio, e consideriamo sopra di essa sistemi lineari di superficie privi di punti o linee base. Una superficie $F$ su $V$ appartiene in generale ad un sistema lineare completo $|F|$, e si può operare su tali sistemi ---~come sui sistemi lineari di curve su una superficie~--- per \textit{somma e sottrazione}.

Se il sistema $|F|$ ha la dimensione almeno eguale a tre, ogni sistema triplamente infinito contenuto in $F\Sic{180}$ possiederà una \textit{superficie jacobiana} $F_j$, luogo dei punti doppi delle sue superficie; le $F_j$ relative ai vari sistemi contenuti totalmente in $|F|$ sono \textit{equivalenti} fra loro, e determinano un sistema lineare completo: il \textit{sistema jacobiano} di $|F|$, che indicheremo con $|F_j|$. \NP{} Analogamente a ciò che accade per i sistemi di curve sopra una superficie sussiste il \textit{teorema fondamentale} espresso dalla relazione:
\[ |(F+\Phi)_j|=|F_j+4\Phi|=|4F+\Phi_j|, \] e la differenza
\[ |F_j-4F| \] definisce il \textit{sistema canonico} di $V$\Note{1}{s157L-1}{È appena necessario avvertire che le superficie canoniche, così definite rispetto a trasformazioni birazionali sopra la varietà $V$, non si debbono confondere con le superficie \textit{proiettivamente canoniche}, che sono definite, in uno spazio $S_{p-1}$, dalla proprietà che le loro sezioni iperpiane sono curve canoniche (della stessa superficie).}, effettivo o virtuale, mentre il \textit{sistema aggiunto} ad $F$ è dato da
\[ |F'|=|F_j-3F|. \]

Se la varietà $V_n$ d’ordine $n$ appartiene allo spazio a 4 dimensioni $S_4$, essa possiederà in generale una superficie doppia $\Gamma$, i cui punti rispondono alle \textit{coppie neutre} del sistema delle sezioni iperpiane sopra una varietà trasformata; e, salvo che si abbiano singolarità più complicate, il sistema canonico viene segato dalle \textit{varietà aggiunte} $\Phi_{n-5}$ d’ordine $n-5$, definite semplicemente dal passaggio per la superficie doppia $\Gamma$. Invece le aggiunte $\Phi_{n-4}$ segheranno sulla $V_n$ le superficie aggiunte alle sezioni iperpiane.

Quando la varietà $V_n$ di $S_4$ possegga singolarità più alte, cioè una superficie multipla d’ordine $i>2$ ovvero una curva $i$-pla $(i>2)$ o un punto $i$-plo isolato $(i>3)$, le varietà $\Phi$ \textit{aggiunte} a \Pg{291}$V_n$ saranno definite in generale dalle condizioni di passare $i-1$ volte per ogni superficie $i$-pla, $i-2$ volte per una curva $i$-pla e $i-3$ volte per un punto $i$-plo isolato.

Sopra una varietà $V$ a 3 dimensioni (appartenente o meno ad uno spazio $S_4$) le superficie $F'$ del sistema aggiunto ad un sistema $|F|$ segano una $F$ generica secondo curve canoniche; e, viceversa, questa proprietà caratterizza le superficie aggiunte $F'$, quando il sistema $|F|$ non abbia superficie fondamentali.

I caratteri del sistema canonico di una varietà porgono altrettanti \textit{caratteri invarianti} della $V$ stessa, già incontrati da \textsc{Noether}. Sono:

1\textsuperscript{o}) la dimensione del sistema canonico, aumentata di un’unità, cioè il numero delle superficie canoniche linearmente indipendenti, che è il genere \textit{geometrico principale} $P$ (o $P_g$) di $V$;

2\textsuperscript{o}) il genere geometrico $p_g$ e il genere lineare $p^{(1)}$ delle superficie canoniche che si definiscono rispettivamente come \textit{genere superficiale $p_g$ e genere lineare $p^{(1)}$} della varietà $V$.

Il genere $x$ della curva $K$ intersezione di due superficie canoniche, e il grado $y$ del sistema canonico (numero dei punti comuni a 3 superficie canoniche) non costituiscono dei nuovi caratteri di $V$, perchè si esprimono in funzione dei precedenti in base alle formule
\[ \begin{aligned} 2x+y-1&=p^{(1)}\\ 4y&=p^{(1)}-1=p^{(2)}, \end{aligned} \] le quali traducono il fatto che $|2K|$ è il sistema canonico della superficie canonica. Si hanno dunque tre soli caratteri indipendenti, come già è stato notato da \textsc{Noether}.

Di fronte ai caratteri geometrici si possono definire per $V$ i caratteri numerici: il \textit{genere numerico principale} $P_a$ e il \textit{genere numerico superficiale} $p_a$\Note{1}{s157R-1}{Cfr.~\textsc{Severi}, l. c.}.

Dalle cose dette segue che, se si ha in $S_4$ una superficie $F$ intersezione completa di due varietà $V^m$ e $V^n$ degli ordini $m$ ed $n$, prive di singolarità sopra la $F$, il sistema canonico viene segato dalle varietà d’ordine $m+n-5$\Note{2}{s157R-2}{Cfr.~\textsc{Severi}, \textit{Su alcune questioni di postulazione.} Rend. Circ. Mat. di Palermo, vol.~XVII, 1903.}; si ha qui l’estensione del noto teorema di Noether per le curve gobbe\Note{3}{s157R-3}{Cfr.~\textsc{Enriques-Chisini}, op. cit., Libro V, cap.~V, \S~41 (vol.~III, pag.~528).}.

Se la $F$ non è intersezione completa di $V^m$ e $V^n$, ma queste s’incontrano ulteriormente secondo un’altra superficie $F^x$, allora sulla $F$ il sistema canonico viene segato dalle varietà d’ordine $m+n-5$ che passano per $F^x$. \NP{}\leavevmode \Pg{292}In modo analogo, se nello spazio ad $r$ dimensioni si hanno $r-2$ ipersuperficie (varietà ad $r-1$ dimensioni), degli ordini $n_1,n_2,\Dots,n_{r-2}$, prive di singolarità, che s’incontrino in una superficie composta $F+F^x$, sulla $F$ le curve canoniche vengono segate dalle ipersuperficie d’ordine $n_1+n_2+\Dots+n_{r-2}-r-1$ passanti per $F^x$.

\Sec{sec.VIII.10}{10}{Esempii di superficie canoniche iperspaziali.}{Esempii di superficie canoniche iperspaziali}

Le nozioni precedenti conducono a semplici esempi di superficie proiettivamente canoniche negli iperspazi. Anzitutto si consideri nello spazio $S_4$ la superficie intersezione completa di due varietà $V^m$ e $V^n$ senza punti singolari. Questa sarà una superficie canonica se
\[ m+n-5=1, \] giacchè, per quanto si è detto, gli iperpiani segheranno su questa le curve canoniche. Qui si riottengono i due tipi già indicati innanzi: la superficie $F_8$ intersezione di una quadrica e di una varietà $V_3^4$, per cui $p=5$ e $p^{(1)}=9$; e la superficie $F_9$, intersezione di due varietà cubiche, per cui $p=5$ e $p^{(1)}=10$.

Ma, più in generale, saranno superficie canoniche dello spazio $S_r$, le intersezioni complete di $r-2$ ipersuperficie, degli ordini $n_1,n_2,\Dots,n_{r-2}$, quando questi ordini $(\geq 2)$ siano tali che si abbia
\[ n_1+n_2+\Dots+n_{r-2}-r-1=1, \] cioè
\[ n_1+n_2+\Dots+n_{r-2}=r+2. \]

Questa relazione, tenuto conto che deve essere $n_i\geq 2$, fornisce alcune notevoli superficie canoniche, quali sono le seguenti.

Nello spazio $S_5$ si ha la superficie $F_{12}$ con $p=6$ e $p^{(1)}=13$, intersezione completa di due quadriche e di una varietà cubica. E nello spazio $S_6$ si ha la $F_{16}$ con $p=7$ e $p^{(1)}=17$, intersezione completa di 4 quadriche.

Questi esempi rientrano in famiglie più generali di superficie canoniche, quali si lasciano definire come intersezione di una varietà normale a 3 dimensioni di un iperspazio a curve sezioni ellittiche ovvero proiettivamente canoniche, con una ipersuperficie rispettivamente d’ordine 3 o 2.

Per le $V_3^n$ dello spazio $S_r$, con $n=2r-4$, a curve sezioni proiettivamente canoniche\Note{1}{s158L-1}{Varietà di questo tipo sono i coni che proiettano una superficie con tutti i generi uguali ad 1 da un punto esterno allo spazio che la contiene. Per i primi valori dell’ordine questi coni sono contenuti in famiglie più ampie di varietà senza punti singolari. Comunque il ragionamento del testo sembra estendibile anche ai coni, con lievi modificazioni.}, che supponiamo prive di punti singolari, \Pg{293}si noterà che le loro sezioni iperpiane $F$ sono superficie di genere 1 con curva canonica d’ordine zero, e perciò il sistema $|F'|$ aggiunto ad $F$ è costituito dalla sola superficie d’ordine zero. Per conseguenza il sistema aggiunto a $|2F|$ è
\[ |(2F)'|=|F|; \] quindi le superficie $F$, ossia gli iperpiani dello spazio $S_r$ segano curve canoniche sopra le superficie di $|2F|$ ossia sulle intersezioni delle quadriche.

Quanto alle $V_3^n$ dello spazio $S_{n+1}$ $(n>3)$ a curve sezioni ellittiche\Note{1}{s158R-1}{Le varietà a 3 dimensioni a curve sezioni ellittiche sono classificate nelle\Sic{181} nota di \textsc{F.~Enriques}, \textit{Sui sistemi lineari di superficie algebriche le cui intersezioni variabili sono curve ellittiche.} Rendic. Acc. Lincei, maggio-giugno 1894. Cfr.~Math. Annalen, Bd.~46.}, che sono razionali, avendo le sezioni normali, basterà notare che le intersezioni delle quadriche, e perciò le superficie del sistema $|2F|$, doppio del sistema $|F|$ delle sezioni iperpiane, sono superficie coi generi uguali ad 1, e con curva canonica d’ordine zero: infatti le superficie di $|2F|$ hanno come sezioni iperpiane curve d’ordine $2n$, di genere $n+1$, appartenenti a spazi ad $n$ dimensioni, e quindi curve canoniche. Segue di qui che il sistema $|2F|$ possiede come unica superficie aggiunta la superficie d’ordine zero, e perciò il sistema aggiunto a $|3F|$ è
\[ |(3F)'|=F\Sic{182}, \] sicchè le superficie $F$, ossia gli iperpiani dello spazio $S_{n+1}$ segano sulla intersezione di $V_3^n$ con una varietà cubica, le loro curve canoniche.

In conclusione, abbiamo ottenuto \textit{due serie di superficie canoniche, di genere $p$, nello spazio $S_{p-1}$}:

1\textsuperscript{o}) \textit{le superficie $F_{3p-6}$, d’ordine $3p-6$ $(r=p-1,n=p-1\Sic{183})$, con $p^{(1)}=3p-5$, intersezioni complete di una ipersuperficie cubica con una varietà razionale normale a curve sezioni ellittiche, $V_3^{p-2}$}: \NP{} 2\textsuperscript{o}) \textit{e le superficie $F_{4p-12}$, d’ordine $4p-12$, con $p^{(1)}=4p-11$ $(r=p-1,n=2p-6)$ intersezioni complete di una quadrica con una varietà $V_3^{2p-6}$, a curve sezioni proiettivamente canoniche}.

Vedremo più avanti altre classi di superficie canoniche definite sulla varietà a 3 dimensioni a curve sezioni razionali. Qui non ci indugeremo ulteriormente sulla costruzione delle superficie canoniche degli iperspazi, limitandoci a segnalare recenti lavori, che si riattaccano in qualche modo all’argomento, in cui questo esame viene proseguito, con la costruzione di altri esempi interessanti: \textsc{G.~Fano}, «\,Superficie algebriche e varietà a 3 dimensioni a curve sezioni canoniche\,», Atti Acc. Lincei, 1936; «\,Su alcune varietà \Pg{294}algebriche a 3 dimensioni aventi curve sezioni canoniche\,» in «\,Scritti matematici offerti a L.~Berzolari\,», pag.~329 (1936); «\,Sulle varietà algebriche a tre dimensioni a curve sezioni canoniche\,», Mem. Acc. d’Italia, 1937.

\textsc{L.~Godeaux}, «\,\Lang{french}{Sur la construction d’une surface canonique}\,», Bull. de la Soc. Math. de Liège 5, (1936); «\,\Lang{french}{Sur une surface canonique appartenant à la variété de Segre représentant les couples de points de deux plans}\,», Bull. de l’Académie Belgique, 22, (1936); «\,\Lang{french}{Sur les surfaces algébriques dont les sections hyperplanes sont des courbes canoniques}\,», I, II, III, Bull. de la Soc. Math. de Liège, 6, (1937), «\,\Lang{french}{Construction d’une surface canonique du septième ordre}\,», Bull. de la Soc. des Sciences de Liège, 1944; «\,\Lang{french}{Construction d’une surface canonique du huitième ordre}\,», Bull. des Sciences math., 1944; «\,\Lang{french}{Construction d’une surface canonique du neuvième ordre}\,», Bull. de l’Acad. de Belgique, 1944.

\textsc{P.~Bourniat}, «\,\Lang{french}{Note sur quelques surfaces canoniques et sur des surfaces de genre un}\,», Bull. de l’Acad. de Belgique 5, 22, (1936); «\,\Lang{french}{Note sur quelques surfaces canoniques}\,», Acad. de Belgique 3, 22, (1936); «\,\Lang{french}{Sur des hypersurfaces et variétés canoniques}\,», Acad. de Belgique (5), 23, (1937).

\textsc{E.~A.~Maxwell}, «\,\Lang{english}{Regular canonical surfaces of genus three and four}\,», Proc. Cambridge phil. Soc., 33, (1937.)

\Sec{sec.VIII.11}{11}{Minimo valore del genere lineare rispetto al genere superficiale.}{Minimo valore del genere lineare rispetto al genere superficiale}

Già dalla costruzione delle superficie canoniche appare chiaro che il genere lineare (assoluto) $p^{(1)}$ di una superficie non può scendere al di sotto di un certo valore minimo, in corrispondenza ad un dato genere superficiale $p$, (o $p_g$), almeno se le curve canoniche sono irriducibili, ciò che esclude, per $p>2$, le superficie con $p^{(1)}=1$. Ora ci proponiamo di dimostrare, senza eccezione alcuna, che \textit{per le superficie con $p^{(1)}>1$ il minimo valore del $p^{(1)}$ rispetto al $p$ o $p_g$ $(>2)$ è dato da}
\[ p^{(1)}=2p-3. \]

In altre parole si ha
\[ p^{(1)}\geq 2p-3, \] o, ciò che è lo stesso,
\[ p\leq \frac{p^{(1)}+3}{2}: \] \textit{il massimo del $p$ rispetto al $p^{(1)}$ $(>1)$ è $\dfrac{p^{(1)}+3}{2}$.}

Questa diseguaglianza viene stabilita dal \textsc{Noether}, pel caso di curve canoniche (pure) irriducibili, nella sua memoria dei Math. \Pg{295}Ann. Bd.~8 (1875). Se si suppongono le curve canoniche $K$ irriducibili, essa è una conseguenza del teorema del Clifford per cui l’ordine di una serie speciale $g_n^r$ sopra una curva qualsiasi è $n\geq 2r$\Note{1}{s159R-1}{Cfr.~\textsc{Enriques-Chisini}, Op. c., Libro V, cap.~I, \S~11 (vol.~III, pag.~87).-}. Infatti per la serie caratteristica del sistema $|K|$ il grado vale $n=p^{(1)}-1$ e la dimensione $r=p-2$, sicchè \[ p^{(1)}-1\leq 2p\Sic{184}-4. \]

Ma la stessa diseguaglianza è valida comunque le $K$ canoniche si ammettano riducibili purchè la parte variabile sia spezzata in curve di genere $\pi\geq 3$. Anzitutto se le loro componenti variabili $k$ sono irriducibili il loro grado vale $n\leq p^{(1)}-1$ (Cap.~IV, \S~18), mentre la dimensione di $|k|$ è quella stessa di $|K|$ cioè $p-1$; si ha quindi
\[ n\geq 2p-4 \] e a fortiori
\[ \begin{aligned} p^{(1)}-1&\geq 2p-4\\ p^{(1)}&\geq 2p-3. \end{aligned} \] Se poi le $k$ variabili si suppongono composte con $p-1$ curve d’un fascio, di genere $\pi\geq 3$ il genere di $|k|$ $(\leq p^{(1)})$ sarà
\[ \geq (p-1)(\pi-1)+1; \] si deduce
\[ p^{(1)}\geq 2p-1. \] Ora \textit{se per una superficie il genere $p$ $(>2)$ raggiunge il massimo $p=\dfrac{p^{(1)}+3}{2}$ $(p^{(1)}>2)$, le curve canoniche sono irriducibili iperellittiche.}

Infatti, se le $K$ sono irriducibili, per la serie caratteristica $g_n^r$ su una $K$ $(n=p^{(1)}-1,r=p-2)$ deve aversi $n=2r$, e ciò porta appunto che la $K$ sia iperellittica\Note{2}{s159R-2}{Cfr.~\textsc{Enriques-Chisini}, Op. c., Libro V, \S~12, vol.~III, pag.~97.}. Se poi le $K$ fossero riducibili, il ragionamento si ripeterebbe per le loro componenti variabili che sono certo, queste, irriducibili (altrimenti $p^{(1)}\geq 2p+1\Sic{185}$): le $K$ risultano così iperellittiche e conducono ad una superficie canonica doppia, riferibile al piano doppio che indichiamo in appresso, per cui risulta a posteriori non esservi componenti fisse di $|K|$. \NP{} È notevole che, per le nostre superficie con $p$ massimo, risulti così escluso anche il caso che le curve canoniche pure $K$ contengano componenti fisse eccezionali, ossia $|K|$ possegga qualche punto base (sopra un modello privo di curve eccezionali): invero, se vi sono $r$ punti base risulta
\[ p^{(1)}\geq 2p-3+s\Sic{186}. \]

\Goon{} \Pg{296}La superficie canonica corrispondente ad un $p$ massimo $(p^{(1)}=2p-3)$ è una superficie normale a curve sezioni iperpiane razionali, d’ordine $p-2$, nello $S_{p-2}\Sic{187}$ e perciò si lascia rappresentare sul piano mediante un sistema lineare di curve appartenente ad uno dei seguenti tipi\Note{1}{s160L-1}{Cfr.~\textsc{Enriques-Chisini}, Libro V, cap.~II, \S~22, vol.~III, pag.~194.}: \NP{} I) rete delle rette,

II) sistema $\infty^5$ delle coniche,

III) sistema delle curve d’ordine $n$ con un punto base $O$ di molteplicità $n-1$, ed eventualmente anche un altro punto base semplice distinto da $O$, ovvero più punti base semplici, infinitamente vicini ad $O$. \NP{} I piani doppi i cui sistemi canonici hanno per immagini tali sistemi di curve razionali sono rispettivamente:

I) il piano doppio con curva di diramazione $C_8$ dell’8\textsuperscript{o} ordine: $p=3$, $p^{(1)}=3$;

II) il piano doppio con curva di diramazione $C_{10}$ del 10\textsuperscript{o} ordine; $p=7\Sic{188}$, $p^{(1)}=9$; \NP{} III) il piano doppio con curva di diramazione $C_{2n+6}$, d’ordine $2n+6$, avente un punto $2n$-plo $O$: $p=2n+1$, $p^{(1)}=4n-2\Sic{189}$; e \NP{} III$'$) casi particolari del tipo III) dove la curva di diramazione (che può supporsi d’ordine non abbassabile con trasformazioni quadratiche) possegga, oltre $O$, un punto 6-plo o 4-plo, essendo $p=2n-2$, $p^{(1)}=4n-8\Sic{190}$ o rispettivamente $p=2n$, $p^{(1)}=4n-4\Sic{191}$. \NP{} Invero, come si è detto, sono da escludere quei tipi di piani doppi per cui la serie caratteristica del sistema canonico puro $|K|$ abbia qualche punto fisso (punto base di $|K|$): così p. es. un punto $[5,5]$ ovvero un punto $[3,3]$.

Enunciamo frattanto che: \textit{le superficie di genere superficiale $p>2$ con $p^{(1)}>1$, per cui il genere lineare assoluto $p^{(1)}$ raggiunge il minimo, $p^{(1)}=2p-3$, sono rappresentabili sopra un piano doppio appartenente ad uno dei tipi} I), II) III) e III$'$)\Note{2}{s160L-2}{Cfr.~\textsc{F.~Enriques}, \textit{Sopra le superficie algebriche di cui le curve canoniche sono iperellittiche.} Rendic. Acc. Lincei, serie V, vol.~V, pag.~191 (1896).}.

Alla diseguaglianza di Noether
\[ p\leq \frac{p^{(1)}+3}{2} \] si può sostituire un’altra diseguaglianza più espressiva che vale per le superficie con sistema canonico semplice $(p>3)$, e che è stata \Pg{297}messa in luce da \textsc{Castelnuovo}\Note{1}{s160R-1}{\textsc{G.~Castelnuovo}, \textit{Osservazioni intorno alla geometria sopra una superficie.} Nota II. (Rendic. Ist. Lomb., serie II, vol.~XXIV, 1891). «\,Memorie Scelte\,», numero XVIII.}. \textit{Quando il sistema canonico è irriducibile e semplice, il genere superficiale ($p$ o $p_g>2$) non può superare il valore $\dfrac{p^{(1)}+6}{3}$}; si ha dunque
\[ p\leq \frac{p^{(1)}+6}{3},\qquad p^{(1)}\geq 3p-6. \]

\Goon{}Per dimostrare questa diseguaglianza conviene partire da un lemma di Bertini concernente la\Sic{192} serie $g_n^r$ autoresidue che possono appartenere ad una curva di genere $\pi$. Sopra la curva che contiene una tale $g_n^r$ si assumano due gruppi $G$ e $G'$ della serie, che abbiano a comune un gruppo $\Gamma$ di $r-1$ punti generici; se la serie è semplice (cioè non composta con un’involuzione), $G$ e $G'$ non avranno altri punti in comune oltre agli $r-1$ punti di $\Gamma$, e il gruppo $\Gamma$ non potrà appartenere ad una serie lineare $g_{r-1}^s$, di dimensione $s>0$. Ciò posto, il teorema di Riemann-Roch dice che il gruppo $G$ della $g_n^r$ presenta $n-r$ condizioni ai gruppi canonici che debbano contenerlo\Note{2}{s160R-2}{Cfr. p. e. \textsc{Enriques-Chisini}, l. c., Libro V, cap.~I, vol.~III, pag.~85.}. Inoltre il gruppo $G'$ presenterà $n-r-(r-1)=n-2r+1$ condizioni (a priori non indipendenti), ai gruppi canonici che ne contengono già $r-1$ punti, e perciò a quelli che siano già stati costretti a contenere il $G$. Quindi il numero delle condizioni perchè un gruppo canonico contenga $G+G'-\Gamma$ è minore o uguale di
\[ n-r+(n-2r+1)=2n-3r+1. \]

Ora i gruppi canonici soddisfacenti a queste condizioni non possono essere più di uno, cioè coincidono col $G+G'$, per cui i punti di $\Gamma$ sono doppi; altrimenti il $\Gamma$ (che è costituito di $r-1$ punti generici della curva, con $r<\pi$), dovrebbe appartenenere\Sic{193} ad una serie $g_{r-1}^s$, con $s>0$. Si deduce che
\[ 2n-3r+1\geq \pi-1, \] essendo $\pi-1$ il numero delle condizioni che valgono a determinare il $G+G'$ entro la serie canonica.

Ma poichè la $g_n^r$ è autoresidua,
\[ n=\pi-1, \] quindi
\[ \pi-3r\geq 0. \]

\leavevmode \Pg{298}Applichiamo questa formula alla serie caratteristica, semplice, del sistema canonico sopra una superficie di generi $p$ e $p^{(1)}$, ed avremo
\[ n=\pi-1=p^{(1)}-1;\qquad r=p-2, \] e quindi
\[ p^{(1)}-3p+6\geq 0, \] \Qed{c. d. d.}

\textsc{Castelnuovo}, dopo avere scritta questa diseguaglianza, che deduce appunto dalla formula di Bertini, porge effettivi esempi di superficie con sistema canonico irriducibile semplice, per cui il genere $p$ raggiunge il massimo rispetto al $p^{(1)}$, ed anzi riesce a determinare l’\textit{intera famiglia delle superficie per cui codesto massimo è raggiunto}. I primi esempi sono:

1\textsuperscript{o}) la superficie del 5\textsuperscript{o} ordine di $S_3$ per cui $p=4$ e $p^{(1)}=6$;

2\textsuperscript{o}) la superficie canonica $F_8$ dello spazio a quattro dimensioni, intersezione di una quadrica con una varietà del 4\textsuperscript{o} ordine, per cui, come si è visto, $p=5$ e $p^{(1)}=9$; \NP{} 3\textsuperscript{o}) la superficie che si ottiene in $S_6$ sopra il cono a tre dimensioni del 4\textsuperscript{o} ordine, che proietta da un punto $O$ una superficie di Veronese, intersecandolo con una ipersuperficie del 4\textsuperscript{o} ordine che passi per un cono quadrico a due dimensioni, di vertice $O$, giacente su di esso:
\[ p=7,\qquad p^{(1)}=15. \]

Lasciamo allo studioso di verificare che la $F_{14}$ così costruita è effettivamente una superficie canonica.

\textit{Per $p>7$ le superficie canoniche semplici, d’ordine $p^{(1)}-1$, il cui genere lineare ha il minimo valore $p^{(1)}=3p-6$, si ottengono come intersezioni di una varietà semplicemente infinita di piani $V_3^{p-3}$ d’ordine $p-3$ nello $S_{p-1}$ con una ipersuperficie del 4\textsuperscript{o} ordine, $V_{p-2}^4$, passante per $p-5$ piani della $V_3^{p-3}$.}

Ci limiteremo a accennare come si giustifichi che una superficie $F$ d’ordine $3p-7$ ottenuta in tal guisa, sia effettivamente una superficie canonica dello $S_{p-1}$. A tal uopo conviene ricordare come la varietà $V_3^{p-3}$ a sezioni iperpiane razionali\Note{1}{s161L-1}{Le varietà a tre dimensioni a curve sezioni razionali sono: serie razionali semplicemente infinite di piani, ovvero coni del 4\textsuperscript{o} ordine proiettanti da un punto le superficie di Veronese, quali vengono rappresentate sullo spazio ordinario da quadriche tangenti in un punto. Cfr.~\textsc{F.~Enriques}, \textit{Sui sistemi lineari di superficie algebriche ad intersezioni variabili iperellittiche}. Acc. Lincei, 1893. Cfr.~Math. Ann., Bd.~46.} venga rappresentata nello spazio per proiezione da $p-4$ dei suoi punti: il sistema rappresentativo è costituito da $\infty^{p-1}$ superficie d’ordine $p-3$ passanti $p-4$ volte per una retta $r$ e semplicemente per altre $p-4$ rette $t$ incidenti a questa, che sono le tracce dei piani per i centri di proiezione.

\leavevmode \Pg{299}Si può supporre che la superficie $F$ contenga i $p-4$ centri di proiezione anzidetti, e quindi che essa abbia come immagine sopra lo $S_3$ rappresentativo una superficie $F_{2p-3}$ contenente la $r$ come retta $(p-4)$-pla\Sic{194} e come rette triple le $p-4$ rette $t$, incidenti ad essa. Riesce quindi evidente che le superficie $\Phi_{2p-7}$ aggiunte alla $F_{2p-3}$ si spezzano nei $p-4$ piani $rt$ e in una residua superficie $\Phi_{p-3}$ d’ordine $p-3$ che passa semplicemente per le $p-4$ rette $t$. Così appare che le sezioni iperpiane della superficie normale $F$ dello $S_{p-7}\Sic{195}$ sono le curve canoniche, c. d. d.

\Sec{sec.VIII.12}{12}{Limite superiore del genere lineare $p^{(1)}$ rispetto al genere superficiale.}{Limite superiore del genere lineare p⁽¹⁾ rispetto al genere superficiale}

La stessa costruzione delle superficie canoniche così come il computo dei moduli, suggerisce che il genere lineare $p^{(1)}$ non possa superare un certo massimo rispetto al $p$ ($p_a$ o $p_g$). Se pure non si sia riusciti ancora a segnare il massimo effettivamente raggiunto dal $p^{(1)}$, convien dire che una prima \textit{diseguaglianza} in questo senso è stata scritta da \textsc{A.~Rosenblatt}\Note{1}{s161R-1}{\textsc{A.~Rosenblatt}, \textit{\Lang{french}{Sur quelques inégalités ecc.}} Comptes rendus Ac. des Sciences, Paris, t.~154 (1912).}: \[ p^{(1)}\leq 16p_a+27. \]

Più di recente \textsc{F.~Severi}\Note{2}{s161R-2}{Rendic. Circolo Mat. di Palermo, t.~LVI, pag.~79 (1932).}, appoggiandosi ad un risultato trascendente di \textsc{Hodge}, è pervenuto alla \textit{diseguaglianza}:
\[ p^{(1)}\leq 2p_g+8p_a+11-\varrho, \] dove $\varrho$ designa il numero base: numero dei sistemi continui di curve indipendenti tracciati sopra la superficie priva di curve eccezionali.

La questione è sempre aperta sotto l’aspetto geometrico, anche nel caso delle superficie regolari: riprendendo il calcolo dei moduli che (per $p_a=p_g=p>3$ e per superficie canoniche semplici) ci ha condotto alla formula
\[ M=10p-2p^{(1)}+12+\omega, \] si ha da ricercare il limite superiore, e possibilmente il massimo effettivamente raggiunto, della sovrabbondanza $\omega$. Si tratta invero di riconoscere il numero minimo delle condizioni che il gruppo dei punti cuspidali d’una superficie d’ordine $n$ impone alle intersezioni delle superficie aggiunte dello stesso ordine, che debbano contenerli.

\Opens{300}%
\Sec{sec.VIII.13}{13}{Sistemi canonici appartenenti ad un’involuzione.}{Sistemi canonici appartenenti ad un’involuzione}

Le costruzioni dei paragrafi precedenti mettono in rilievo che il sistema canonico di una superficie di genere $p>3$, pur supposto irriducibile, può appartenere ad una involuzione $I_n$ di un ordine $n\geq 2$, in guisa che la corrispondente superficie canonica risulti multipla. Qui giova dire qualcosa intorno a tale eventualità.

Il caso più semplice, che abbiamo incontrato negli esempi precedenti, risponde all’ipotesi che la superficie contenga un’involuzione razionale di 2\textsuperscript{o} ordine $I_2$ cioè sia rappresentabile sul piano doppio con una qualunque curva di diramazione $C_{2n}$ d’ordine pari $2n$: in tal caso ---~come già fu osservato da \textsc{Noether}~--- le curve canoniche (aventi per immagini curve d’ordine $n-3$ doppie e formanti la metà del sistema secondo aggiunto alla $C_{2n}$), appartengono sempre all’involuzione $I_2$; si ha quindi come canonica una superficie razionale doppia (eventualmente riducibile essa stessa ad una superficie multipla).

È particolarmente notevole il fatto che il possesso di una involuzione segua necessariamente dall’ipotesi che il genere lineare $p^{(1)}$ sia abbastanza piccolo rispetto al $p$: $p^{(1)}<3p-6$, giacchè si è riconosciuto che, se il sistema canonico è irriducibile semplice,
\[ p^{(1)}\geq 3p-6. \]

Però non sussiste la proposizione inversa, giacchè esistono per esempio piani doppi con $p^{(1)}>3p-6$; per $n$ assai grande è tale il piano doppio con $C_{2n}$ di diramazione affatto priva di singolarità, per cui
\[ p=\frac{n(n-3)}{2}+1,\qquad p^{(1)}=2(n-3)^2+1 \] dove il rapporto $\frac{p^{(1)}}{p}$ per $n=\infty$ tende a 4.

Le superficie canoniche doppie rispondono sempre a superficie possedenti un’involuzione del secondo ordine $I_2$, ma questa \textit{involuzione non è necessariamente razionale}. Alcuni esempi di superficie le cui curve canoniche appartengono ad un’involuzione $I_2$ non razionale, sono stati già indicati da altri, di cui non ci sovviene la citazione. Nel nostro ordine d’idee possiamo costruire un esempio interessante di superficie canonica doppia, non riferibile ad un piano doppio, partendo dalla superficie canonica $F_{10}$ con $p=4$ e $p^{(1)}=11$, la cui curva doppia possiede $t=20$ punti tripli. Questa $F_{10}$ ammetterà una superficie aggiunta del 5\textsuperscript{o} ordine $\Phi_5$, dotata di 20 punti conici. Nel fascio
\[ \lambda F_{10}+\Phi_5^2=0 \] \Pg{301}si vedrà la $F_{10}$ ridursi per continuità alla $\Phi_5^2$, sulla quale non si avrà alcuna curva di diramazione propria, bensì $t=20$ punti conici costituenti altrettante curve di diramazione infinitesime. La quintica $\Phi_5$, di generi $p=4$ e $p^{(1)}=6$ costituisce così una \textit{superficie canonica doppia} coi generi $p=4$ e $p^{(1)}=11$. Ci basti di avere accennato a questo caso, che indichiamo come argomento di studio al lettore volonteroso.

I primi esempi di superficie il cui sistema canonico appartiene ad un’involuzione $I_n$ d’ordine $n>2$ sono stati segnalati da \textsc{B.~Segre}\Note{1}{s162R-1}{\textsc{B.~Segre}, \textit{Sulle superficie algebriche aventi il sistema canonico composto con un’involuzione}. Rendic. Acc. Lincei, s. VI, vol.~XVI, pag.~316 (1932).}. Il più semplice è dato dalla superficie del 6\textsuperscript{o} ordine $F_6$ possedente due oscnodi $A$ e $B$: $p=4$, $p^{(1)}=9$. Le $\infty^3$ quadriche aggiunte alla $F_6$ toccano in $A$ e $B$ i piani oscnodali, e perciò s’incontrano a due a due in coniche tangenti a questi stessi piani, che giacciono in piani per $A$ e $B$: le dette coniche formano, nello spazio, una congruenza del 1\textsuperscript{o} ordine e segano sulla sestica $F_6$ un’involuzione $I_4$, con cui risulta composto il sistema canonico. La \textit{superficie canonica} corrispondente è una \textit{quadrica quadrupla}.

Ad una quadrica, e più precisamente, ad un cono quadrico 4-plo canonico, coi medesimi caratteri $p=4$ e $p^{(1)}=11\Sic{196}$, si è pur condotti dal \textit{piano doppio con curva di diramazione} $C_{18}$, d’ordine 18, con 8 punti 6-pli, giacchè qui le curve canoniche hanno per immagini doppie le sestiche di genere due passanti doppiamente per gli 8 punti, le quali appartengono, com’è noto, ad un’involuzione $I_2$ (3\textsuperscript{o} tipo di Bertini).

Lasciamo allo studioso di confrontare i due esempi e di riconoscere se essi rispondano a tipi distinti di superficie e se rientrino o meno in una medesima famiglia di superficie più ampia.

Il secondo esempio di \textsc{B.~Segre} è la \textit{sestica $F_6$ dotata di un oscnodo $A$ e di un punto triplo $B$ cui sia vicina una retta doppia infinitesima}: $p=4$, $p^{(1)}=7$. È chiaro che anche qui le quadriche aggiunte si segano a due a due nelle coniche di una congruenza del 1\textsuperscript{o} ordine, le quali incontrano la sestica in terne di punti di un’involuzione $I_3$, colla quale viene composto il sistema canonico. La sestica $F_6$ conduce dunque ad una quadrica tripla canonica, che ha, come si è detto,
\[ p=4\qquad \text{e}\qquad p^{(1)}=7. \]

Questo caso di \textsc{B.~Segre} viene a realizzare un’osservazione di \textsc{Castelnuovo}, il quale, fin dal 1892, aveva avvertito che, qualora le curve canoniche di una superficie contengano una serie $g_3^1$, la serie caratteristica del sistema dovrà essere composta con questa, e perciò il sistema canonico apparterrà ad un’involuzione razionale del 3\textsuperscript{o} ordine $I_3$.

\leavevmode \Pg{302}Il problema di «\,\textit{determinare tutte le superficie $(p>2)$ le cui curve canoniche} (irriducibili senza punti base) \textit{contengono una $g_3^1$ e che perciò si trasformano in superficie canoniche triple, a sezioni razionali}\,» è stato risoluto di recente da \textsc{G.~Pompilj} nella Nota\Note{1}{s163L-1}{Rendic. Ist. Lombardo, 27 marzo 1941.} «\,Sulle superficie algebriche le cui curve canoniche posseggono una $g_3^1$\,». Vi sono \textit{tre tipi di superficie canoniche} che rispondono a queste condizioni:

1) un piano triplo con curve di diramazione $C_{12}$ d’ordine 12 (già segnalato nelle «\,Lezioni\,» di Enriques-Campedelli)\Note{2}{s163L-2}{Ivi si nota che un tal piano triplo con $p=3$ e $p^{(1)}=4$ (che il computo dei moduli mostra essere caso particolare della famiglia) nasce dalla superficie del 5\textsuperscript{o} ordine $F_5$ dotata di tacnodo, per proiezione da questo punto singolare. Si può similmente partire da una superficie canonica $F_6$ dello $S_3$, che acquisti un punto triplo. \NP{} Questa considerazione si estende facilmente; così dalle superficie canoniche $F_7$, $F_8\ldots$ dello $S_3$, che acquistino un punto triplo, si ottiene la costruzione di particolari piani multipli canonici, piani quadrupli o quintupli o in generale $(p^{(1)}-1)$-pli, di genere $p=3$ e $p^{(1)}=5,6\ldots$ \NP{} Invece facendo acquistare alle dette superficie canoniche due punti tripli, si ottengono superficie con $p=2$ di genere lineare $p^{(1)}=2,3,\ldots$, dove il fascio delle curve canoniche possiede $p^{(1)}-1$ punti base.}, che ha
\[ p=3\qquad \text{e}\qquad p^{(1)}=4; \]

2) un cono quadrico triplo con curve di diramazione $C_{18}$ d’ordine 18 per cui
\[ p=4\qquad \text{e}\qquad p^{(1)}=7, \] nel qual tipo rientra (come caso particolare?) l’esempio di \textsc{B.~Segre};

3) un cono cubico, razionale normale in $S_4$, triplo con curva di diramazione $C_{24}$ d’ordine 24, per cui
\[ p=5\qquad \text{e}\qquad p^{(1)}=10. \]

Questi tre tipi sono analiticamente rappresentati dalle seguenti equazioni:

1) piano triplo
\[ z^3+3p_4z+q_6=0, \] dove $p_4(xy)$ e $q_6(xy)$ eguagliati a zero danno curve generali d’ordine 4 e 6 rispettivamente: curva di diramazione
\[ 4p_4^3+q_6^2=0; \]

2) piano triplo
\[ z^3+3p_6z+q_9=0, \] \Pg{303}$p_6$ e $q_9$ curve d’ordine 6 e 9, $p_6$ passante per due punti tripli infinitamente vicini $O^3$ e $O_1^3$, e $q_9$ per $O^5$ e $O_1^4$; curva di diramazione
\[ 4p_6^3+q_9^2=0; \]

3) piano triplo
\[ z^3+3p_8\Sic{197}+q_{12}=0; \] $p_8$ e $q_{12}$ curve d’ordine 8 e 12, passanti per un punto $O$ e per due punti $O_1$ e $O_2$ prossimi ad esso come viene indicato dai simboli $p_8(O^5O_1^2O_2^2)$ e $q_{12}(O^8O_1^4O_2^4)$; curva di diramazione
\[ 4p_8^3+q_{12}^2=0. \]

Non c’indugeremo sull’analisi di \textsc{Pompilj} che si basa sulla teoria dei piani tripli da lui stesso stabilita\Note{1}{s163R-1}{\textsc{G.~Pompilj}, \textit{Sulla rappresentazione algebrica dei piani tripli}. Rendic. Seminario mat. Università di Roma, s. 4, vol.~III. \textit{Osservazioni sui piani tripli}. Rendic. Istituto Lombardo, 27 febbraio 1941.} e che può anche condursi in altro modo\Note{2}{s163R-2}{Cfr.~\textsc{A.~Franchetta}, «\,\textit{Sulle superficie le cui curve canoniche posseggono una $g_3^1$}\,». Boll. dell’U. M.~I., 1942.}. Ma vogliamo indicare come si giustifichi l’osservazione di \textsc{Castelnuovo} che «\,se le curve canoniche di una superficie contengono una $g_3^1$ la serie caratteristica è necessariamente composta con questa\,».

Per dimostrare l’asserto basta considerare una curva di genere $\pi>3$, la quale contenga una $g_3^1$ ed una serie autoresidua di dimensione $r\geq 1$, entro cui sarà lecito prendere una $g_n^1$ con $n=\pi-1$: si ridurrà all’assurdo l’ipotesi che la $g_n^1$ non sia composta colla $g_3^1$ (all’infuori di punti fissi). Invero se la $g_n^1$ non è composta colla $g_3^1$ si può trasformare la detta curva in una $C_m$ d’ordine $m=n+3$ su cui la $g_3^1$ e la $g_n^1$ siano segate rispettivamente dalle rette per due punti $A$ e $B$: $A$ $n$-plo e $B$ 3-plo. Ora una coppia di rette per $B$ dovrebbe far parte di una curva d’ordine $m-3$ aggiunta alla $C_m$, e perciò dovrebbe esistere una curva d’ordine $m-5$ passante $n-1=m-4$ volte per $A$: ciò che è assurdo.

\Sec{sec.VIII.14}{14}{Superficie di genere lineare $p^{(1)}=2$: primo caso $p=2$.}{Superficie di genere lineare p⁽¹⁾=2: primo caso p=2}

Quando per una superficie $F$ il sistema canonico è di dimensione minore di 3, cioè il genere $p<4$, ovvero se codesto sistema (puro) è riducibile, purchè sia il genere lineare $p^{(1)}>1$, o anche se esso appartiene ad una involuzione, in tutti questi casi in cui non si ha più una superficie canonica semplice d’ordine $p^{(1)}-1$, si può assumere utilmente come modello proiettivo della classe di $F$ la \textit{superficie bicanonica} di $S_{P-1}$ ($P=p+p^{(1)}$), le cui sezioni iperpiane sono le curve bicanoniche, o la \textit{superficie tricanonica}, ecc. Mostriamo il \Pg{304}partito che si può trarre da questa considerazione, determinando in tal guisa le superficie regolari di genere lineare più basso: $p^{(1)}=2,3$.

Pongasi che il genere lineare (assoluto) di $F$ sia $p^{(1)}=2$, e il suo genere superficiale sia $p_a=p_g=p$. Sarà, d’accordo colla relazione che porge il massimo del $p$ rispetto al $p^{(1)}$:
\[ p\leq 2; \] invero le curve canoniche non possono formare una rete di curve irriducibili, che sarebbe di grado $p^{(2)}=p^{(1)}-1=1$, e nemmeno possono essere riducibili contenendo come parti le curve d’un fascio, che dovrebbero essere di genere $<2$ e perciò ellittiche, portando quindi $p^{(1)}=1$. Avremo dunque da esaminare tre casi:
\[ p=2,\qquad p=1,\qquad p=0. \] E in corrispondenza ai tre valori indicati di $p$, sarà il bigenere
\[ P=p+p^{(1)}=4,3,2, \] e il trigenere
\[ P_3=p+3p^{(1)}-2=6,5,4. \]

\textit{Primo caso}: $p^{(1)}=2$, $p=2$, $P=4$. Qui si ha un fascio (lineare) di curve canoniche $K$, di genere 2, e un sistema lineare $\infty^3$ di curve bicanoniche, di genere $3p^{(1)}-2=4$, secanti sulle $K$ la $g_2^1$ e perciò appartenenti ad un’involuzione razionale $I_2$. Si avrà dunque come modello proiettivo della classe delle date superficie $F$, una superficie bicanonica, d’ordine $4(p^{(1)}-1)=4$; ma questa si ridurrà ad una quadrica doppia con curva di diramazione $C_{10}$ d’ordine 10, secante le coniche sezioni piane in 10 punti; dovendo quindi le generatrici possedere un numero pari di punti di diramazione, tale quadrica sarà un cono, sul quale si aggiunge alla $C_{10}$, come punto di diramazione, il vertice $V$: che, del resto, risponde al punto base del fascio $|K|$ su $F$, il quale (per essere autoresiduo) deve cadere, per ogni $K$, in un punto doppio della $g_2^1$.

Riassumendo:

\textit{Le superficie di generi $p=2$, $p^{(1)}=2$, ammettono come modello la superficie bicanonica costituita dal cono quadrico doppio con curva di diramazione d’ordine 10, intersezione completa d’una superficie del 5\textsuperscript{o} ordine che non passa per il vertice, cui si aggiunge come punto di diramazione questo stesso vertice.} Il detto cono si lascia anche rappresentare sul \textit{piano doppio con curva di diramazione d’ordine 10 dotata di due punti 5-pli infinitamente vicini}.

\textit{Osservazione.} -- All’analisi precedente si può obiettare che essa suppone le curve canoniche $K$ irriducibili. A priori le $K$ potrebbero essere composte colle curve $k$ variabili in un fascio (lineare) e con \Pg{305}altre curve fisse $\theta$: $K=nk+\Sigma\theta$. Ma, ad ogni modo, le $k$ non potrebbero essere di genere $\pi=0$ o $\pi=1$, giacchè ne seguirebbe che la superficie è razionale ($p=0$) ovvero che ha il $p^{(1)}=1$. Le $k$, il cui genere non può superare $p^{(1)}$ (cfr.~Cap.~IV, \S~18), saranno dunque di genere 2.

Ora il sistema $\infty^3$ $|k'|$ aggiunto a $|k|$ ---~che è contenuto in $|2K|$~--- avrà il grado 4 e apparterrà ad una involuzione razionale $I_2$, conducendo ad un modello della superficie costituito da un cono quadrico doppio con curva di diramazione $C_{10}$ d’ordine 10: questo è il modello generale delle superficie bicanoniche ($p=1\Sic{198}$, $p^{(1)}=2$) definite innanzi, e risulta a posteriori che non esistono parti fisse del fascio canonico $|K|$, nè del sistema bicanonico.

\Sec{sec.VIII.15}{15}{Superficie con $p^{(1)}=2$ e $p=1$ ($P=3$, $P_3=5$).}{Superficie con p⁽¹⁾=2 e p=1 (P=3, P₃=5)}

Qui c’è una curva canonica $K$ di genere $p^{(1)}=2$ e $\infty^2$ curve bicanoniche di genere $3p^{(1)}-2=4$ secantisi a due a due in $4(p^{(1)}-1)=4$ punti. Se si suppone la $K$ irriducibile, saranno pure irriducibili le curve bicanoniche di $|2K|$, e non potranno essere iperellittiche, altrimenti la serie caratteristica della rete, formata dalle coppie di una $g_2^1$, non sarebbe completa, siccome esige la regolarità della data superficie $F$. Ciò posto avremo su $F$ un sistema lineare tricanonico $\infty^4$ $|3K|$, formato pure di curve irriducibili, che ---~segando su una curva bicanonica la serie canonica ed essendo $p>0$~--- sarà necessariamente semplice. Esso conduce ad una superficie tricanonica $F_9$ d’ordine $9(p^{(1)}-1)=9$ dello spazio $S_4$, a sezioni iperpiane di genere $6p^{(1)}-5=7$.

La costruzione diretta della $F_9$ di $S_4$ sembra offrire qualche difficoltà. Invece riesce facile caratterizzare una proiezione $F_6$ di essa nello spazio ordinario. A tal uopo si osservi che la $F_9$ possiede una retta tripla, corrispondente alla curva canonica $K$, su cui le curve tricanoniche segano una $g_3^1$. Da un punto di codesta retta tripla la $F_9$ viene proiettata in una superficie del 6\textsuperscript{o} ordine $F_6$ dello $S_3$ che a priori deve contenere 3 rette eccezionali. La $F_6$ possiederà un punto doppio singolare, $O$, traccia della retta tripla di $F_9$, e tale che l’intorno di $O$ risponda alla curva $K$ di genere 2. Ora le sezioni piane di $F_6$ saranno di genere 7, cioè sestiche dotate di 3 punti doppi, le sezioni piane per $O$ di genere 4, la singolarità del punto doppio $O$ corrispondente ad una curva fondamentale di genere 2 abbasserà di 3 il genere delle sezioni piane, e perciò queste non avranno punti doppi lontani da $O$. Si deduce che la $F_6$ possiede 3 rette doppie per $O$ (non confondibili in una retta tripla, che porterebbe un fascio di sezioni piane ellittiche e quindi $p^{(1)}=1$); e codeste rette $a$, $b$ e $c$ \Pg{306}stanno nel piano\Note{1}{s165L-1}{Altrimenti il punto $O$ risulterebbe triplo.} tangente in $O$ alla $F_6$ (piano che contato due volte ne costituisce il cono osculatore): la singolarità su ogni sezione piana di $F_6$ per $O$ consta di due rami che hanno un contatto del 5\textsuperscript{o} ordine (contatto sestipunto).

Una $F_6$, dotata delle singolarità indicate, possiede una quadrica aggiunta che si spezza nel piano delle tre rette doppie contato due volte; affinchè vi siano tre rette eccezionali, dovranno le nominate rette doppie essere cuspidali.

La $F_6$ che abbiamo costruito ha il genere geometrico $p_g=1$, possedendo una quadrica aggiunta costituita dal piano $a\,b\,c$ contato due volte; essa ha anche il genere numerico $p_a=1$, ossia è regolare; infatti per questa superficie, le cui sezioni piane sono di genere 7, esistono $\infty^7$ ($7=p_a+\pi-1$) superficie aggiunte del 3\textsuperscript{o} ordine, quali sono definite dalle condizioni di passare per le rette $a$, $b$, $c$, ed avere un contatto del 4\textsuperscript{o} ordine colle falde di $F_6$ in $O$; ed infine ha il genere lineare assoluto $p^{(1)}=2$ perchè il suo bigenere vale $P=p+p^{(1)}=3$, essendovi $\infty^2$ curve bicanoniche segate dai piani per $O$ cui va sommato il piano $a\,b\,c$ contato tre volte: il valore del $p^{(1)}$ risulta anche dall’ordine della $F_6$, a sezioni piane tricanoniche, tenuto conto delle 3 rette eccezionali:\NoteText{2}{s165L-2}{La classificazione delle superficie, con $p^{(1)}=2$, $p=1,2$, è data nella Nota di \textsc{F.~Enriques}, \textit{Le superficie algebriche di genere lineare $p^{(1)}=2$}. Rendic. Acc. Lincei, Febbraio 1897.}
\[ 6=9(p^{(1)}-1)-3=9-3\ \NoteMark{2}{s165L-2}. \] Si può costruire una $F_6$ con le singolarità sopra indicate partendo da una superficie cubica $F_3$ che contenga tre rette $a$, $b$, $c$ giacenti in un piano e passanti per un punto $O$. Esistono $\infty^4$ superficie cubiche $F'_3$ che toccano la $F_3$ in $O$, dando luogo sopra ogni sezione piana ad un contatto sestipunto: queste $F'_3$ toccano di conseguenza $F_3$ secondo le tre rette $a$, $b$, $c$, come appare dalla rappresentazione piana, e segano ulteriormente $F_3$ secondo una cubica piana, risultando caratterizzate da queste proprietà. Ora una superficie composta $F_3+F'_3$ fornisce una particolare sestica che possiede le $a$, $b$, $c$, come rette tacnodali, e presenta in $O$ la singolarità sopra indicata (sopra ogni sezione piana per $O$ due rami con contatto sestipunto). Combiniamo linearmente la $F_3+F'_3$ con la sestica degenere costituita dal piano $a\,b\,c$ contato tre volte, e da un cono cubico di vertice $O$; in tal guisa si otterrà una $F_6$ che avrà in $O$ la singolarità richiesta, e per cui le rette $a$, $b$, $c$, risultano cuspidali. \NP{} Si verifica tosto che la $F_6$ così costruita possiede un sistema $\infty^7$ di superficie cubiche aggiunte $\Phi_3$, definite dalle condizioni di passare \Pg{307}per le tre rette $a$, $b$, $c$, e di toccare semplicemente in $O$ la $F_3$, per modo che la sezione di $\Phi_3$ con un piano per $O$ venga a contenere 5 fra i 6 punti doppi successivi della sezione di $F_6$. E da ciò segue che la superficie $F_6$, le cui sezioni piane sono di genere 7, è regolare, giacchè le dette $\Phi_3$ segano, sopra una sezione piana di $F_6$, il sistema completo delle sue curve aggiunte.

Frattanto riassumiamo il risultato ottenuto enunciando che: \textit{Le superficie regolari coi generi $p=1$ e $p^{(1)}=2$ si lasciano trasformare in sestiche $F_6$ dotate di tre rette cuspidali giacenti in un piano e passanti per un punto doppio singolare $O$, tali che sopra ogni sezione piana per esso si abbiano due rami con contatto del 5\textsuperscript{o} ordine.}

\textit{Osservazione.} -- Nell’analisi precedente si è supposto che la curva canonica $K$ sia irriducibile, e quindi che la rete delle curve bicanoniche $|2K|$ non abbia parti fisse. Accenniamo rapidamente come possiamo emanciparci da questa ipotesi restrittiva, e perciò esaminiamo se per $p=1$, $p^{(1)}=2$ sia possibile un sistema bicanonico
\[ |2K|=|k_2|+\Sigma\theta \] avente qualche componente fissa $\theta$, le cui parti variabili siano curve $k_2$ irriducibili (cfr.~Cap.~IV, \S~19). Si designano con $\pi$ ed $n$ genere e grado di una $k_2$, con $\varrho$ e $\nu$ genere e grado di una $\theta$. Allora il carattere addittivo\Sic{199} che esprime il numero virtuale delle intersezioni delle curve bicanoniche colle canoniche viene dato da \[ 2p^{(1)}-2=2=2\pi-2-n+\Sigma(2\varrho-2-\nu). \] E, supponendo eliminate le curve eccezionali della superficie (e quindi per $\varrho=0$, $\nu\leq -2$), si avrà per tutte le componenti $\theta$:
\[ 2\varrho-2-\nu\geq 0, \] e quindi
\[ 2\pi-2-n\leq 2. \] Ora se esiste qualche $\theta$, per essere la $K$, e perciò anche le curve di $|2K|$, connesse d’ordine di connessione $\geq 2$, sarà il numero delle intersezioni di una $k_2$ colla $\Sigma\theta$ (residua rispetto al sistema bicanonico)
\[ k_2\cdot\Sigma\theta=4\pi-4-3n\geq 2. \]

Segue di qui
\[ \begin{aligned} 4\pi-4-2n&=(4\pi-4-3n)+n\leq 4,\\ n&\leq 2\qquad \text{e perciò}\qquad n=2(n>1),\\ 2\pi-2&\leq n+2=4; \end{aligned} \] cioè la rete $|k_2|$ è costituita di curve di genere $\pi\leq 3$, e di grado $n=2$. Ma questa conclusione è assurda perchè (nell’ipotesi più \Pg{308}favorevole: $\pi = 3$) porta come conseguenza la possibilità di rappresentare la data superficie $F$ sopra un piano doppio con curva di diramazione $C_8$ d’ordine 8, che ---~per essere $p = 1$~--- deve possedere due singolarità elementari, punti quadrupli o punti $[3, 3]$, onde risulta
\[ p^{(1)} = 1. \]

\Goon{}Dunque il sistema bicanonico d’una $F$ di genere $p = 1$ con $p^{(1)} = 2$, non possiede parti fisse, e la classificazione di codeste superficie riesce perfetta.

\Sec{sec.VIII.16}{16}{Superficie con $p^{(1)} = 2$ e $p = 0$ ($P = 2,\ P_3 = 4$).}{Superficie con p⁽¹⁾ = 2 e p = 0 (P = 2,\ P₃ = 4)}

Si è condotti ad una \textit{superficie tricanonica} dello spazio ordinario $S_3$: superficie $F_9$ d’ordine 9, a sezioni piane di genere 7 e perciò \textit{dotata d’una curva doppia $C_{21}$ d’ordine $21$}, la quale non appartiene ad alcuna superficie $\Phi_5$, ma è egualmente doppia per $\infty^4\Sic{200}$ superficie biaggiunte $\Phi_{10}$ d’ordine 10, che segano su di essa le sestiche gobbe di genere 4 d’un fascio, curve bicanoniche.

Non è facile costruire direttamente la $F_9$ e definirne precisamente le singolarità, ma si può almeno dimostrarne l’\textit{esistenza}, partendo da particolari superficie della famiglia di cui essa porge il modello proiettivo. A tal uopo si può partire dal piano doppio di \textsc{Campedelli}, dotato di curve di diramazione $C_{10}$ d’ordine 10 con un punto 4-plo $A$ e 5 punti $[3, 3]$, per il quale
\[ p = 0 \qquad \text{e} \qquad p^{(1)} = 2, \] avendosi un fascio di curve bicanoniche di genere $3p^{(1)} - 2 = 4$, rappresentate dalle quartiche (doppie) che passano doppiamente per $A$ e semplicemente per le 5 coppie di punti tripli infinitamente vicini di $C_{10}$, formanti le singolarità $[3, 3]$. Il piano doppio così definito rappresenta una superficie $F$ su cui le curve bicanoniche non sono iperellittiche e perciò le curve tricanoniche formano un sistema semplice (vedi l’Osservazione più avanti). Mercè questo sistema la $F$ si lascia trasformare nella $F_9$ tricanonica sopraindicata, o meglio, in un caso particolare di essa.

Invero i nostri piani doppi dipendono da 4 moduli, essendovi 4 invarianti proiettivi della $C_{10}$ di diramazione:
\[ 4 = 65 - 8 - 5 \cdot 9 - 8; \] invece il numero dei moduli, che spettano alla famiglia della superficie $F_6\Sic{201}$, con $p = 0$ e $p^{(1)} = 2$, è certo \[ M \geq 9p - 2p^{(1)} + 12 = 8. \]

\leavevmode \Pg{309}\textit{Osservazione.} -- Aggiungeremo che la tricanonica corrispondente ad una superficie $F$ regolare con $p = 0$ e $p^{(1)} = 2$ riesce certo semplice, almeno se le curve bicanoniche di $F$ sono irriducibili.

Accenniamo rapidamente come possa giustificarsi l’asserto.

Anzitutto conviene stabilire che dall’essere irriducibili le curve bicanoniche $K_2$ segue che sono irriducibili e senza punti base le tricanoniche $K_3$ del sistema aggiunto $|K'_2| = |K_3|$. Siccome le $K'_2$ segano sopra una $K_2$ la serie canonica completa, se esse sono riducibili dovranno contenere una parte fissa $\theta$ (irriducibile) fondamentale pel fascio $|K_2|$, e allora il sistema tricanonico spogliato della $\theta$ costituirà l’aggiunto alla curva $K_2 - \theta$, sicchè $(K_2 - |\theta|)'\Sic{202}$ avrebbe egual dimensione di $|K'_2|$, cioè dimensione 3: si tratta quindi di riconoscere che ciò è impossibile perchè la $K_2 - \theta$ è una curva connessa di genere $< 4$ (Cfr.~Cap.~IV, \S~17). A tale scopo si realizzeranno le $K_2$ come sestiche canoniche dello spazio ordinario, proiettate sul piano in sestiche con due punti tripli, e se ne studieranno le possibili degenerazioni: così appunto si vede che il distacco di una $\theta$ irriducibile da $|K_2|$ conduce necessariamente ad una curva connessa di genere $\leq 2$. \NP{} Una analisi simile vale ad escludere che il $|K_3|$ irriducibile abbia qualche punto base sopra la data superficie $F$: in primo luogo non può esservi un punto base che sia semplice per la curva $K_2$ che vi passa, ecc. Ciò posto, essendo $|K_3|$ un sistema lineare irriducibile senza punti base, di grado 9, ove esso appartenga ad una involuzione $I_n$ d’ordine $n$, dovrà essere $n$ divisore di 9 e perciò $n = 3$. In tale ipotesi si è condotti ad esaminare una superficie cubica $F_3$ razionale a sezioni ellittiche, tripla, con curve di diramazione $C_{12}$ d’ordine 12, che dovrebbe costituire la tricanonica della $F$ di genere $p_a = p_g = 0$ e di genere lineare $p^{(1)} = 2$. Ma è facile persuadersi che una tale cubica $F_3$ tripla, di generi $p = 0$ e $p^{(1)} = 2$ \textit{non esiste}. Diciamo anzitutto che la nostra $F_3$, che contata 3 volte costituirebbe la tricanonica di una superficie $F$ con $p = 0$ e $p^{(1)} = 2$, deve possedere almeno un punto doppio (singolare). Invero, se si suppone la $F_3$ priva di punti doppi si avranno su di essa due reti omaloidiche di cubiche gobbe complementari (rispetto al sistema delle sestiche segato dalle quadriche): $|C_3|$ e $|L_3|$; e si vede tosto che queste debbono rappresentare due reti di curve, rispettivamente $|C|$ e $|L|$, di grado 3 e di genere 4. Se così non fosse, poichè le $C_3 + L_3$ segano la $C_{12}$ di diramazione della $F_3$ tripla in 24 punti, sarebbe una delle due reti, per esempio $|C|$, di genere $\pi < 4$; ma, se $\pi < 3$, tutti i plurigeneri della $F$ risultano nulli; se invece $\pi = 3$, le curve bicanoniche di $F$, che ---~per ipotesi~--- formano un fascio, segherebbero su una $C$ le coppie di una $g_2^1$, ciò che è incompatibile col fatto che le $C$ contengono una $g_3^1$ senza punti fissi.

\leavevmode \Pg{310}Ciò posto, essendo le $C$ e le $L$ curve di genere 4, si riconosce che su di esse la $g_3^1$ caratteristica è autoresidua (rispetto alla serie canonica). Se così non fosse, ad es. per la $C$, si prova che il genere delle curve canoniche virtuali $K$, che hanno 3 punti comuni colle $C$, deve valere $p^{(1)} = 1$, anzichè $p^{(1)} = 2$. Invero si assuma come modello di una $F$ una $F_n$ semplice, d’un certo ordine $n$ assai alto, su cui le $C$ vengano segate dai piani per un punto $(n - 3)$-plo $O$: le curve del sistema aggiunto $|C'| = |C + K|$ appartenenti ad $F$ saranno proiettate da $O$ in curve piane del 6\textsuperscript{o} ordine e, in particolare le $C'$ per un gruppo della $g_3^1$ caratteristica di $C$(che sono $\infty^1$) in sestiche con un punto triplo: ciò significa che il genere delle $C\Sic{203}$ vale \[ 7 = 4 + p^{(1)} + 3 - 1, \] e quindi
\[ p^{(1)} = 1. \]

Resta dunque fissato che ciascuna delle due reti di curve $|C|$ e $|L|$ su $F$ possiede una serie caratteristica autoresidua. Di conseguenza le curve bicanoniche $K_2$ (di $|2K|$) segano su una $C$ gruppi della serie doppia della detta $g_3^1$ e quindi sono contenute parzialmente nel sistema doppio $|2C|$, e così similmente in $|2L|$.

Siccome il $|2C|$ completo ha la dimensione 6 e il $|2C|$ minimo la dimensione 5, vi è \textit{una} curva del fascio $|K_2|$ appartenente al $|2C|$ minimo, e questa è caratterizzata dall’appartenere alla involuzione $I_3$ le cui terne rispondono ai punti della $F_3$, e perciò deve appartenere altresì al minimo sistema $|2L|$.

Ora si rappresenti la cubica $F_3$ punto per punto su un piano $\alpha$: le sezioni piane di $F_3$ avranno per immagini le cubiche per 6 punti $A_1A_2\Dots A_6$, non appartenenti ad una conica; le curve del minimo sistema $|2C|$ potranno supporsi rappresentate dalle coniche di $\alpha$; e quelle del minimo sistema $|2L|$ da $C_{10}$ d’ordine 10 passanti 4 volte per i 6 punti $A_i$. Quindi dovrebbe esservi nel piano $\alpha$ una conica, passante per qualche punto $A_i$, che faccia parte insieme di una $C_{10}$ e incontri le $C_{10}$ medesime in 2 punti variabili: ma una tale conica non esiste. Così è rifiutata l’ipotesi di una $F_3$ (immagine tripla di una $F$ tricanonica con $p = 0$ e $p^{(1)} = 2$) che non possegga punti doppi.

Supponiamo d’altra parte che esista una $F_3$ dotata di un punto doppio $O$ (comunque singolare), le cui sezioni piane siano immagini delle curve tricanoniche $K_3$ di $F$.

Le sezioni piane $C_3$ di $F_3$ per $O$ (come si è detto prima per le eventuali cubiche gobbe appartenenti a questa superficie) saranno immagini di curve $C$ del genere 4, e le curve bicanoniche $K_2$ di $F$ avranno per immagini su $F_3$ delle sestiche semplici, incontranti le dette $C_3$ in 6 punti variabili, e perciò non passanti per $O$. Di \Pg{311}conseguenza il sistema quadricanonico aggiunto a $|K_3|$ cioè
\[ |2K_2| = |K'_3| = |4K| \] sarà costituito in generale di curve non passanti per $O$; e ad $O$ risponderà su $F$ una curva $\theta$ fondamentale per il detto $|K_3|$. Ma da ciò si deduce che togliendo la $\theta$ da tale sistema si ha l’aggiunto a $|C|$:
\[ \begin{aligned} |C'| &= |K'_3 - \theta|\\ (|K_3 - \theta| &= |C|), \end{aligned} \] e quindi il genere delle $C$ deve risultare eguale a quello delle $K_3$ diminuito di una unità:
\[ 7 - 1 = 6; \] conseguenza assurda perchè il genere delle $C$ vale, come si è detto,
\[ \pi = 4! \]

Così è esaurita la discussione: \textit{le $F_3$ triple bicanoniche\Sic{204} di genere $p = 0$ e $p^{(1)} = 2$ non esistono.} \Qed{c. d. d.}

\Sec{sec.VIII.17}{17}{Superficie di genere lineare $p^{(1)} = 3$: primo caso $p = 3$\Note{1}{s167R-1}{La classificazione delle superficie di genere lineare $p^{(1)} = 3$, per $p = 1, 2, 3$, che viene qui in varii sensi approfondita ed estesa al caso $p = 0$, è data da \textsc{F.~Enriques} nella Nota \textit{Sulle superficie algebriche di genere lineare $p^{(1)} = 3$}. Rendic. Lincei, maggio 1897. Manca soltanto il tipo semplice per $p^{(1)} = 3$ e $p = 2$, del \S~18.}.}{Superficie di genere lineare p⁽¹⁾ = 3: primo caso p = 3}

Esaminiamo le superficie (regolari) di genere lineare $p^{(1)} = 3$. Il loro genere superficiale
\[ p \leq \frac{p^{(1)} + 3}{2} \] non potrà superare il valore 3 (cfr.~\S~11). Avremo dunque a priori 4 casi:
\[ p = 3,\, 2,\, 1,\, 0. \]

\textit{Primo caso:} $p^{(1)} = 3,\ p = 3$. Il sistema canonico $|K|$, supposto irriducibile, è una rete di grado $p^{(2)} = p^{(1)} - 1 = 2$, che conduce a rappresentare la superficie sul \textit{piano doppio con curva di diramazione $C_8$ d’ordine $8$}.

L’ipotesi della riducibilità di $|K|$ in una componente fissa $\Sigma\theta$ e in una parte variabile $|k|$ non conduce ad alcun caso nuovo. Si designino con $\pi$ ed $n$ i caratteri delle $k$, e con $\varrho$ e $\nu$ quelli di una $\theta$. Calcolando il carattere additivo che indica il numero delle intersezioni delle curve canoniche con queste stesse curve, avremo:
\[ 2\pi - 2 - n + \Sigma(2\varrho - 2 - \nu) = 2. \]

\leavevmode \Pg{312}Ora il numero delle intersezioni di una $k$ (irriducibile) col resto delle curve canoniche, $\Sigma\theta$, è
\[ 2\pi - 2 - 2n \geq 0, \] ed il grado del sistema $|k|$ è $n \geq 2$, quindi
\[ 2\pi - 2 - n \geq 2. \]

D’altra parte, se si ammette di avere eliminato dalla superficie ogni curva eccezionale, sarà per ciascuna $\theta$:
\[ 2\varrho - 2 - \nu \geq 0; \] per conseguenza
\[ \begin{aligned} 2\pi - 2 - n = 2,\qquad &2\varrho - 2 - \nu = 0,\\ n = 2 \qquad \text{e}\qquad &\pi = 3. \end{aligned} \]

Pertanto le $k$ formano una rete che conduce a trasformare la superficie data in un piano doppio con $C_8$ di diramazione, e le $\theta$ risultano a posteriori non esistere.

\Sec{sec.VIII.18}{18}{Superficie con $p^{(1)} = 3$ e $p = 2$ ($P = 5$).}{Superficie con p⁽¹⁾ = 3 e p = 2 (P = 5)}

Supposto che il fascio canonico $|K|$ sia irriducibile a prescindere dalle componenti eccezionali fisse che rispondono ai suoi punti base, le $\infty^4$ curve bicanoniche, secanti su ogni $K$ la serie canonica completa $g_4^2$, formeranno pure un sistema irriducibile, di genere $3p^{(1)} - 2 = 7$ e grado $4(p^{(1)} - 1) = 8$, privo di punti base. E questo sistema dovrà essere semplice, se le curve canoniche del fascio $|K|$ non sono iperellittiche, come conviene in primo luogo supporre. Quindi si è condotti ad una $F_8$ bicanonica semplice dello $S_4$, a sezioni iperpiane di genere $3p^{(1)} - 2 = 7$, su cui le $K$ sono quartiche piane aventi due punti comuni e perciò giacenti in piani per una retta $a$, la quale non sta su $F_8$. Gli iperpiani per $a$ segano $F_8$ secondo coppie di quartiche $K$; segue che i piani delle $K$ formano un cono quadrico di 2\textsuperscript{a} specie $Q$, che ha per asse la $a$. Ora si proietti $F_8$ sullo spazio $S_3$ da un punto generico $P$ di $Q$: si avrà in $S_3$ una superficie $F'_8$ con due rette quadruple $o$ e $o'$ infinitamente vicine, uscenti da un punto $O$. Ciò significa che la $F_8$ è intersezione completa del cono quadrico $Q$ e d’una ipersuperficie del 4\textsuperscript{o} ordine. Ma (come già abbiamo veduto) l’intersezione di quadrica e quartica in $S_4$ è in generele\Sic{205} una superficie canonica di generi $p = 5$ e $p^{(1)} = 9$: per avere una $F_8$ bicanonica ($p = 2,\ p^{(1)} = 3$) bisogna imporre all’intersezione suddetta convenienti singolarità che ne abbassino il genere, e precisamente ---~poichè il genere 9 delle sezioni iperpiane deve abbassarsi \Pg{313}di 2~--- converrà imporre alla $F_8$ una linea doppia $C_2$ del 2\textsuperscript{o} ordine. Ora, riferendosi alla $F'_8$ proiezione di $F_8$ in $S_3$ da un punto del cono quadrico che la contiene, si vede che la $C'_2$ proiezione di $C_2$ non può constare di due rette, incidenti o meno, che non stiano in un piano per $o$ e quindi deve essere una conica giacente in un piano per $o$. In conclusione il \textit{tipo della superficie bicanonica semplice, per $p = 2$ e $p^{(1)} = 3$, è una $F_8$ d’ordine $8$ dello spazio $S_4$ appartenente a un cono quadrico $Q$ e avente come proiezione da un punto di $Q$ nello spazio ordinario una $F_8$ dotata di due rette quadruple infinitamente vicine $o$ $o'$ incidenti e di una conica doppia, giacente in un altro piano per $o$.}

Si costruisce la $F'_8$ combinando linearmente: una quartica con due rette doppie $o$ e $o'$ passante per la conica $C'_2$, contata due volte, ed una $F'_8$ degenere composta del piano $\omega = o\,o'$ contato 4 volte e del piano $\gamma$ della conica $C'\Sic{206}$ contato due volte, oltrechè di una generica quadrica. E si verifica tosto che la superficie $F'_8$ dotata delle singolarità che ne risultano è proprio la nostra superficie bicanonica, non normale. Infatti le superficie aggiunte ad essa si ridurranno: 1) per effetto della presenza delle 2 rette 4-ple $o$ e $o'$: a coni tangenti lungo $o$ (cui si aggiunge il piano $\omega = oo'$ contato due volte); e 2) per effetto della conica doppia $C'_2$ (il cui piano $\gamma$ si stacca dai detti coni) a piani per $o$ secanti su $F'_8$ le quartiche $K$; onde segue $p = 2,\ p^{(1)} = 3$. Inoltre c’è una $\Phi_7$ biaggiunta, $\Phi_7 = \omega^5\gamma^2$, che sega $F'_8$ soltanto secondo le curve singolari, dimodochè le sezioni piane di $F'_8$ risultano curve bicanoniche.

\textit{Ogni superficie con $p = 2$ e $p^{(1)} = 3$, con curve canoniche} (irriducibili) \textit{non iperellittiche, si può trasformare nella $F_8$ bicanonica semplice di $S_4$.}

Un esempio particolare è dato dal \textit{piano doppio con curva di diramazione $C_{12}$ d’ordine $12$, dotata di $8$ punti $4$-pli $A_1A_2\Dots A_8$}. Qui le curve canoniche sono rappresentate dalle cubiche $C_3$ per $A_1A_2\Dots A_8$, le quali ---~prese come doppie, coi punti di diramazione negli incontri con $C_{12}$~--- costituiscono, in generale, curve di genere 3 non iperellittiche. In effetto ci sono $\infty^4$ curve bicanoniche aventi per immagini sul piano curve d’ordine 12 passanti 4 volte per $A_1A_2\Dots A_8$ e 8-tangenti alla $C_{12}$ di diramazione; e queste rappresentano un sistema lineare completo $\infty^4$ semplice. Entro il detto sistema completo vi sono $\infty^3$ curve bicanoniche che hanno per immagini le sestiche $C_6$ passanti doppiamente per i punti 4-pli di $C_{12}$ e formano un sistema lineare, non completo, appartenente ad una involuzione del 4\textsuperscript{o} ordine.

Nell’esempio precedente si vede una particolare $F_8$ bicanonica che ---~da un certo punto esterno~--- viene proiettata in un cono del secondo ordine quadruplo. Un altro esempio notevole è dato da una $F_8$ che può proiettarsi da un punto esterno $O$ in una \textit{quartica $F_4$ \Pg{314}di genere $1$ doppia con curva di diramazione piana del 4\textsuperscript{o} ordine $F_4$ dotata altresì di un piano tangente lungo una conica, sulla quale si trovano $6$ punti conici di diramazione.}

Invero se la $F_8$ è trasformata in sè da una involuzione $I_2$, subordinata da un’omologia armonica di centro $O$, essa avrà per proiezione da $O$ una $F_4$, sulla quale le curve canoniche $K$ hanno per immagini le sezioni piane di genere 3 d’un fascio, e che perciò deve essere priva di curva doppia: siccome poi la $I_2$ coniuga a coppie le curve canoniche del fascio $|K|$ su $F_8$, in questo fascio si debbono trovare due $K$ unite, una delle quali si proietta nella curva di diramazione $C_4$ di $F_4^2$, l’altra (iperellittica) nella conica $C$ sezione d’un piano tangente $\alpha$, e su questa si trovano (oltre le due intersezioni con $C_4$) 6 punti di diramazione, che sono i punti conici di $F_4$ su $\alpha$. Reciprocamente, si assuma una $F_4$ con piano $\alpha$ tangente lungo una conica $C$ e si costruisca la $F = F_4^2$ estraendo su $F_4$ la $\sqrt{\alpha\beta}$, in guisa da possedere una quartica $C_4$ di diramazione $\beta = 0$, cui si aggiunge la conica critica apparente $C$. È facile persuadersi che le $\infty^1$ sezioni dei piani passanti per la retta comune ai piani $\alpha$ e $\beta$ costituiscono quartiche doppie, immagini di curve spezzate come la sezione del piano $\beta$, e perciò ---~prese semplicemente~--- rappresentano $\infty^1$ curve canoniche di $F$, sicchè per la detta $F$ risulta $p_g = 2$. Si può anche verificare che $p_a = 2$, sia mostrando a priori la regolarità della superficie, sia calcolando il $p_a$ mediante le formule stabilite per la corrispondenza $[1, 2]$ fra $F_4$ ed $F$: dove occorre tener conto che i 6 punti doppi di $F_4$ sulla conica $C$ costituiscono 6 curve infinitesime di diramazione (da aggiungere alla quartica sezione del piano $\beta$) cui rispondono curve eccezionali o punti semplici della superficie $F$.

\textit{Ma un secondo tipo affatto distinto}, che non rientra in quello delle $F_8$ bicanoniche semplici ($p = 2,\ p^{(1)} = 3$) è dato dalla \textit{superficie bicanonica costituita da una superficie $F_4$ di Segre}\Note{1}{s169L-1}{Cfr.~\textsc{F.~Enriques-F.~Conforto}: «\,\textit{Le superficie razionali}\,», pag.~144.} (con due punti doppi) \textit{doppia}, ovvero dal \textit{piano doppio con curva di diramazione $C_{10}$ d’ordine $10$, dotata di $2$ punti $4$-pli e di $2$ punti $[3, 3]$}\Note{2}{s169L-2}{O, se piace meglio, di una $C_{10}$ costituita da una retta $r$ e da una $C_9$ con tre punti 3-pli su $r$ e, fuori di essa, due punti 3-pli infinitamente vicini.}.

Qui le curve canoniche sono rappresentate da $\infty^1$ coniche d’un fascio (ciascuna da prendersi come doppia con $6 + 2 = 8$ punti di diramazione) e le bicanoniche da $\infty^4$ quartiche con due punti base doppi e due contatti:
\[ p = 2,\qquad p^{(1)} = 3. \]

Si dimostra facilmente che \textit{ogni superficie $F$ con $p = 2$ e $p^{(1)} = 3$ che conduca in $S_4$ ad una bicanonica doppia è a curve canoniche \Pg{315}iperellittiche e si lascia rappresentare sulla $F_4^2$ di $S_4$ o sul piano doppio anzidetto.}

Anzitutto, se il sistema bicanonico $|2K|$ di $F$ non è semplice, vuol dire che le curve di esso passanti per un punto $A$ debbono passare di conseguenza per (almeno) un altro punto $A'$; ma questo non può essere fuori della $K$ che passa per $A$, e se sta sulla $K$ (supposta irriducibile) vuol dire che la serie canonica $g_4^2$ segnata da $|2K|$ su $K$ è composta e la $K$ è iperellittica.

Ora se le $K$ sono iperellittiche la superficie bicanonica trasformata di $F$ si ridurrà ad una $F_4$ doppia, e perchè la $F_4$ sia normale in $S_4$ dovrà essere a sezioni iperpiane ellittiche, ossia una superficie di Segre, intersezione completa di due quadriche di $S_4$. Sulla $F_4^2$, le cui sezioni iperpiane doppie sono di genere $3p^{(1)} - 2 = 7$, si avrà una curva di diramazione $C_{12}$ d’ordine 12. Aggiungasi che la nostra $F_4$ di $S_4$ non è la più generale intersezione di due quadriche, bensì è dotata di due punti doppi, i quali cadono nei punti base del fascio delle coniche canoniche (immagini di due punti doppi della $g_2^1$ sulle $K$). La rappresentazione punto per punto della $F_4$ sul piano conduce ad un sistema rappresentativo delle sezioni iperpiane costituito da curve del 4\textsuperscript{o} ordine con due punti doppi e due punti base semplici di contatto: queste sono le immagini delle curve bicanoniche d’un piano doppio, con $p = 2$ e $p^{(1)} = 3$, di cui la curva di diramazione $C_{10}$ possiede due punti 4-pli e due punti $[3, 3]$.

Abbiamo affermato che le $F_4$ di Segre doppie costituiscono un \textit{secondo tipo} di superficie con $p = 2$ e $p^{(1)} = 3$, non rientrante come caso particolare nella famiglia che ha per tipo la $F_8$ bicanonica semplice. Per dimostrarlo si può ricorrere ad un computo di moduli: tanto la $F_8$ bicanonica semplice come la $F_4^2$ dipendono da $24 = 9p - 2p^{(1)} + 12$ moduli, e perciò formano due famiglie distinte. Ma ciò appare anche in modo diretto, perchè se si cerca di ridurre per continuità la $F'_8$, proiezione della $F_8$ in $S_3$, alla $F'_4$ proiezione della $F_4$ di Segre, contata due volte, si perviene, non già ad una quartica dotata di conica doppia irriducibile (siccome accade di regola pel nostro secondo tipo), bensì ad una quartica con due rette doppie infinitamente vicine: pertanto si hanno veramente \textit{due famiglie distinte di superficie con $p = 2$ e $p^{(1)} = 3$}, aventi a comune una particolare sottofamiglia.

\textit{Osservazione.} -- Anche qui si può completare l’analisi, esaminando l’ipotesi che il \textit{sistema canonico $|K|$ sia riducibile.}

Anzitutto è lecito affermare che dovranno essere, in ogni caso, irriducibili le curve $k$ componenti variabili delle $K$, perchè altrimenti, essendo esse composte colle curve d’un fascio lineare (regolarità della superficie) si avrebbero almeno $\infty^2$ $K$ e $p > 2$.

\leavevmode \Pg{316}Ora si potrà supporre che le $K$ posseggano, oltre le $k$, delle componenti fisse $\theta$, non eccezionali
\[ |K| = \Sigma\theta + |k|. \]

Designando con $\pi$ e $n$ i caratteri di $|k|$ e con $\varrho$ e $\nu$ quelli d’una $\theta$, avremo
\[ 2\pi - 2 - n + \Sigma(2\varrho - 2 - \nu) = p^{(1)} - 1 = 2, \] mentre $\pi \geq 2$.

Inoltre, riferendoci ad una superficie senza curve eccezionali, sarà per ogni $\theta$
\[ 2\varrho - 2 - \nu \geq 0. \]

Siccome poi una $k$ ha $2\pi - 2 - 2n$ intersezioni colla residua curva $\Sigma\theta$:
\[ 2\pi - 2 - 2n \geq 0. \]

Da queste diseguaglianze risultano pei valori di $\pi$ ed $n$ tre possibilità:
\[ \pi = 2,\ n = 0; \tag*{1)} \]
\[ \pi = 2,\ n = 1; \tag*{2)} \]
\[ \pi = 3,\ n = 2. \tag*{3)} \]

Ma l’ipotesi 1) si scarta subito. Il sistema $|k'|$ aggiunto a $|k|$ sarebbe un sistema $\infty^3$ di curve del grado
\[ 0 + 2 \cdot 2 + 2 = 6, \] formato di curve iperellittiche (bisecanti le $k$) e perciò condurrebbe ad una rigata cubica doppia, la quale non è normale, sicchè $|k'|$ (che ha la dimensione $p + 2 - 1 = 3$) dovrebbe essere contenuto in un sistema completo di dimensione $> 3$: ciò che è impossibile.

Anche l’ipotesi 2) ($\pi = 2,\ n = 1$) si scarta facilmente.

Perchè il sistema aggiunto $|k'|$ che è un sistema di curve iperellittiche, di genere 4 e grado 7, dotato d’un punto base semplice, condurrebbe ancora ad una rigata cubica doppia non normale, onde, la sua dimensione sarebbe $> 3$, ciò che è impossibile.

Resta l’ipotesi 3) ($\pi = 3,\ n = 2$). Ma in questa ipotesi il sistema $|2k|$ ci conduce proprio alla superficie $F_4$ doppia cui conduceva $|K'| = |2K|$ nel supposto delle $K$ irriducibili. Si ricade quindi sullo stesso piano doppio e, a posteriori, si riconosce che le $K$ sono irriducibili: $|K| = |k|$.

\Sec{sec.VIII.19}{19}{Superficie con $p^{(1)} = 3$ e $p = 1$ ($P = 4$).}{Superficie con p⁽¹⁾ = 3 e p = 1 (P = 4)}

Supposto che la curva canonica $K$ sia irriducibile, il sistema bicanonico $|2K|$, che è $\infty^3$, sarà pure irriducibile e privo di punti base su \Pg{317}$K$. Se esso è semplice conduce a trasformare la superficie data in una $F_8$ d’ordine 8, dello spazio $S_3$, a sezioni piane di genere $3p^{(1)} - 2 = 7$, e perciò dotata d’una curva doppia $C_{14}$ d’ordine 14. Questa $C_{14}$ appartiene ad \textit{una} superficie biaggiunta $\Phi_7$, d’ordine $2 \cdot 8 - 9 = 7$, che insieme ad un piano costituisce una $\Phi_8$ secante su $F_8$ una curva bicanonica; anzi la $C_{14}$ è intersezione completa delle $F_8$ e $\Phi_7\left(\dfrac{7 \cdot 8}{4} = 14\right)$. D’altra parte deve esistere \textit{una} quartica aggiunta $\Phi_4$, che sega su $F_8$, fuori di $C_{14}$, la $K$ canonica d’ordine 4 ($4 \cdot 8 - 2 \cdot 14 = 4$). Ciò posto è facile caratterizzare la curva $C_{14}$: essa è, in generale, la curva doppia della superficie $\Phi_7$ a sezioni ellittiche, superficie possedente una quartica aggiunta $\Phi_4$ e perciò razionale.

Pertanto \textit{la superficie bicanonica semplice $F_8$ di generi $p = 1$ e $p^{(1)} = 3$ è definita, in generale, dal possesso di una curva doppia $C_{14}$, d’ordine $14$, che è la curva doppia di una superficie razionale $\Phi_7$ del 7\textsuperscript{o} ordine a sezioni ellittiche}\Note{1}{s170R-1}{Per le superficie a sezioni ellittiche cfr. p. es. \textsc{Enriques - Conforto}. \textit{Le superficie razionali}. Libro II, cap.~III.}. Per costruire la $F_8$ basterà combinare linearmente la quartica $\Phi_4$ aggiunta a $\Phi_7$, contata due volte, e la $\Phi_7$ stessa, presa insieme con un piano generico.

Si può valutare il numero dei moduli da cui dipende la $F_8$: si trova che la $C_{14}$ (o la $\Phi_7$) possiede 12 invarianti proiettivi ed è doppia per $\infty^4 F_8$, sicchè vi sono $\infty^{16} F_8$ proiettivamente distinte: il numero dei moduli di $F_8$ vale:
\[ M = 16 = 10p - 2p^{(1)} + 12. \]

Ora nella famiglia delle $F_8$ bicanoniche semplici con $p = 1$ e $p^{(1)} = 3$ si vedranno rientrare, come casi particolari, le superficie bicanoniche multiple, che ---~almeno nell’ipotesi di una curva canonica irriducibile~--- sono soltanto quartiche doppie $F_4^2$, e danno luogo a due tipi di queste.

Se sopra una superficie $F$ con $p = 1$ e $p^{(1)} = 3$ si ha una curva canonica $K$ irriducibile, e il sistema bicanonico $|2K|$, che sega su $K$ la $g_4^2$ completa, non sia semplice, bisognerà che esso appartenga ad un’involuzione del 2\textsuperscript{o} ordine $I_2$ per cui la $K$ sia: 1) curva doppia, ovvero: 2) curva iperellittica trasformata in se stessa. E siccome in nessun caso $|2K|$ può avere dei punti base, si deduce che «\,le sole superficie bicanoniche multiple per $p = 1$ e $p^{(1)} = 3$, sono quartiche doppie $F_4^2$\,».

Studiamo successivamente i due casi cui conducono le due ipotesi sopra indicate 1) e 2) in ordine all’appartenenza di $|2K|$ ad una involuzione $I_2$.

\leavevmode \Pg{318}Anzitutto: se si assume l’ipotesi 1) la superficie bicanonica trasformata della data $F$ sarà una quartica $F_4$ doppia con quartica piana di diramazione $K$. E perchè la $K$ abbia il genere $p^{(1)} = 3$, e anche perchè la $F_4^2$ resulti di genere $p = 1$, bisognerà che le sezioni piane di $F_4$ non abbiano punti doppi, e che la $F_4$ stessa sia di genere 1. Si può costruire una $F_4$ di genere 1 doppia, rappresentante una $F$ con $p = 1$ e $p^{(1)} = 3$, facendo fascio di una $F_8$ bicanonica (coi detti generi) e della sua aggiunta $F_4$ contata due volte; in questo fascio
\[ \lambda F_8 + F_4^2 = 0 \] si vede la superficie generica (che è una $F_8$) ridursi per continuità (per $\lambda = 0$) alla $F_4$ doppia. La $F_4$ possiede come punti doppi i punti tripli di $F_8$, e questi si aggiungono come punti (curve infinitesime) di diramazione alla curva di diramazione propria che è la la\Sic{207} quartica $K$ intersezione semplice di $F_8$; la rimanente parte che è la $C_{14}$, curva di contatto di $F_4$ e di una $\Phi_7$, costituisce una curva critica apparente. \NP{} Ora il numero dei punti tripli della $C_{14}$, curva doppia di $F_8$ (e anche di $\Phi_7$), si può valutare con la nota formula, che dà
\[ t = 10. \]

Questo numero si ritrova anche in altro modo dalla formula di corrispondenza che lega i generi numerici delle due superficie di genere 1, $F_4$ e $F$, in corrispondenza $[1, 2]$.

Da ciò che precede risulta esistere, come caso particolare della $F_8$ bicanonica con $p = 1$ e $p^{(1)} = 3$, una $F_4$ di genere 2\Sic{208} doppia possedente come elementi di diramazione una quartica sezione piana e 10 punti conici. Tuttavia si potrebbe pensare che le $F_4$ doppie innanzi costruite rappresentino soltanto una sottofamiglia di un tipo più generale di superficie bicanoniche doppie con $p = 1$ e $p^{(1)} = 3$, le quali non rientrino nella famiglia delle $F_8$. Per risolvere questo dubbio, bisogna approfondire lo studio delle nostre $F_4^2$. Esse possono definirsi estraendo su $F_4$ la radice quadrata d’un polinomio di 8\textsuperscript{o} ordine, il quale può ridursi ad $\alpha\Phi_7$, essendo $\alpha = 0$ il piano della $K$ di diramazione e $\Phi_7$ la superficie del 7\textsuperscript{o} ordine che ha come curva doppia la $C_{14}$ (curva critica apparente). A codesto polinomio $\alpha\Phi_7$ si può sostituire un altro polinomio $\alpha F_7$, facendo variare liberamente la superficie entro il sistema delle $F_7$, d’ordine 7, che passano triplamente per i 10 punti doppi di $F_4$ e la toccano lungo una curva del sistema completo $\lvert C_{14}\rvert$. Anzi si può ampliare questo sistema sommandovi due volte gli intorni dei 10 punti conici, prendendo dunque al posto di una\Sic{209} superficie $F_7$ che passi semplicemente per codesti 10 punti e tocchi $F_4$ lungo la curva critica apparente del 14\textsuperscript{o} \Pg{319}ordine (che torniamo a chiamare $C_{14}$). Ed è poi lecito sommare o sottrarre ad una tale $F_7$, una superficie d’ordine pari $2n$, che tocchi la $F_4$ secondo una curva $C_{4n}$, sostituendo così alla $C_{14}$ una curva critica apparente $C_{14} \pm C_{4n}$. Più precisamente vogliamo dimostrare che si può togliere dal sistema $\lvert C_{14}\rvert$, segato su $F_4$ dalle $F_7$ tangenti che passano per i suoi 10 punti conici, due quartiche sezioni piane (ciascuna contata due volte), in guisa da definire la $F_4^2$ mediante l’estrazione di una $\sqrt{\alpha F_3}$, dove $F_3$ eguagliato a zero rappresenti una cubica tangente a $F_4$ lungo una sestica $C_6$ di genere 3; quest’ultima potrà dunque assumersi come curva critica apparente della $F_4^2$.

A tal uopo osserviamo che il sistema lineare delle $C_{28}$ segate su $F_4$ dalle $F_7$ per 10 punti conici ha il grado
\[ 4 \cdot 7^2 - 2 \cdot 10, \] e quindi il sistema metà delle $C_{14}$ segate dalle $F_7$ tangenti è di grado
\[ 7^2 - 5 = 44, \] e perciò ha il genere e la dimensione $\dfrac{44 + 2}{2} = 23$. Ora il sistema $\lvert C_{14}\rvert$ sega sopra una quartica piana $C_4$ una serie $g_{14}^{11}$, sicchè togliendo la $C_4$ da $\lvert C_{14}\rvert$ si otterrà un sistema $\lvert C_{10}\rvert$ di dimensione e genere $23 - 12 = 11$. E poichè questo $\lvert C_{10}\rvert$ sega su un’altra quartica sezione piana una $g_{10}^7$, togliendo anche questa curva si avrà un sistema lineare $\infty^3$ di sestiche $C_6$ di genere 3, curve di contatto di cubiche passanti per 10 punti conici di $F_4$. \NP{} In conclusione: \textit{la bicanonica con $p = 1$ e $p^{(1)} = 3$, rappresentata sopra una superficie del 4\textsuperscript{o} ordine $F_4$ di genere 1 doppia, è definita in relazione ad una $F_4$ che sia toccata lungo una sestica $C_6$ di genere 3 da una superficie del 3\textsuperscript{o} ordine $F_3$ ed abbia quindi su questa $C_6$ 10 punti conici; la $F_4^2$ si ottiene estraendo su $F_4$ la $\sqrt{\alpha F_3}$}, dove $\alpha$ designa il piano della quartica di diramazione.

Resta da verificare che la \textit{detta $F_4^2$ rientra come caso particolare nella famiglia delle bicanoniche $F_8$ ($p = 1,\ p^{(1)} = 3$) semplici.}

Perciò basta calcolare il numero degli invarianti o moduli da cui dipendono le nostre $F_4^2$. Anzitutto si osserverà che «\,l’esistenza di una sestica di genere 3, $C_6$, autoresidua rispetto al sistema segato dalle superficie cubiche, porta per la $F_4$ 10 condizioni e il possesso di 10 punti doppi (in generale conici) sopra la $C_6$\,». Infatti l’esistenza di una $C_6$ di genere 3 sopra $F_4$ porta intanto \textit{una} condizione per $F_4$; soddisfatta questa condizione si avranno $\infty^6$ cubiche $F_3$ secanti su $F_4$ due sestiche $C_6$ dello stesso genere 3, residua l’una dell’altra; e due sestiche siffatte ---~formando insieme una curva $C_{12}$ di genere 19~--- avranno 14 punti comuni; ma perchè le $C_6$ residue siano \Pg{320}equivalenti bisogna che fra i 14 punti suddetti vi siano 4 punti variabili e 10 punti base, che cadranno necessariamente in 10 punti doppi di $F_4$; e l’esistenza di un punto base, punto fisso per la serie $g_{14}^{11}\Sic{210}$ segata dalle $C_6$ di un sistema su una $C_6$ residua, porta \textit{una} condizione, ma l’esistenza di 10 punti base aventi come serie residua la $g_4^2$ canonica, porta soltanto 9 condizioni. In tutto, dunque, le condizioni cui la $F_4$ deve soddisfare per possedere una $C_6$ autoresidua di genere 3 sono in numero di 10 e portano di conseguenza 10 punti doppi di $F_4$ su $C_6$.

Ciò posto le $F_4$ possedenti una $C_6$ autoresidua dipendono da $34 - 10 = 24$ parametri; a questi vanno aggiunti i 3 parametri da cui dipende la scelta di una sezione piana $K$, e tolti i 15 parametri di una omografia spaziale: resta che le nostre $F_4^2$ dipendono da \[ M = 24 + 3 - 15 = 12 \] invarianti proiettivi o moduli. E poichè
\[ M < 9p - 2p^{(1)} + 12 = 15, \] si deduce che la famiglia delle dette $F_4^2$ è contenuta in una più ampia famiglia di $F_8$ bicanoniche semplici, e precisamente in quella che sopra abbiamo definita.

C’è un altro tipo di bicanonica $F_4^2$ rispondente ad una $F$ coi generi $p = 1$ e $p^{(1)} = 3$, e con curva canonica (irriducibile) iperellittica, e si ottiene prendendo come doppia una quartica $F_4$ a sezioni di genere 2 (cioè dotata di retta doppia) con una curva di diramazione $C_{12}$ d’ordine 12\Sic{211}; ed anche questa $F_4^2$ rientra come caso particolare nella famiglia delle $F_8$ bicanoniche semplici.

Rappresentando la $F_4$ sopra un piano, si ottiene un \textit{piano doppio con curva di diramazione $C_{10}$ d’ordine 10, dotata d’un punto 4-plo $O$ e di 4 punti $[3, 3]$: $A_1A_2A_3A_4$}. Difatti su questo piano doppio c’è \textit{una} curva canonica $K$ di genere $p^{(1)} = 3$, che ha per immagine la conica per $OA_1A_2A_3A_4$, e un sistema di curve bicanoniche, rappresentate doppiamente da $\infty^3$ quartiche $C_4$ con $O$ doppio e tangenti in $A_1A_2A_3A_4$, le quali formano il sistema rappresentativo delle sezioni piane della $F_4$.

Si riconosce che \textit{questo piano doppio rientra come caso particolare nella famiglia delle bicanoniche semplici $F_8$} (con $p = 1$ e $p^{(1)} = 3$) perchè la sua $C_{10}$ di diramazione dipende da
\[ 65 - 8 - 36 - 8 = 13 \] invarianti proiettivi o moduli, ed è
\[ 13 < 9p - 2p^{(1)} + 12 = 15. \]

Possiamo riassumere i risultati della discussione fatta enunciando che: \textit{tutte le superficie con $p = 1$ e $p^{(1)} = 3$}, almeno se la curva \Pg{321}canonica è irriducibile, \textit{rientrano nella famiglia più generale delle bicanoniche semplici $F_8$ dello spazio ordinario.} Sembra anche che l’eventuale riducibilità della curva canonica non dia luogo ad alcun caso nuovo. Ma non c’indugeremo in un esame minuto della questione.

\Sec{sec.VIII.20}{20}{Superficie con $p = 0$ e $p^{(1)} = 3$.}{Superficie con p = 0 e p⁽¹⁾ = 3}

Qui le curve bicanoniche formanti una rete di grado $4(p^{(1)} - 1) = 8$, conducono in generale ad un piano multiplo d’ordine 8, perciò conviene cercare il tipo delle date superficie ricorrendo alla \textit{superficie tricanonica, la quale è una $F_{18}$ d’ordine 18 dello spazio a $3p^{(1)} - 2 = 7$ dimensioni.}

I caratteri elevati di questa superficie rendono difficile di costruirla direttamente nello $S_7$, o di definirne precisamente una proiezione $F'_{18}$ nello $S_3$: la quale dovrà avere sezioni piane di genere $6p^{(1)} - 2 = 16$, e perciò possiederà, in generale, una curva doppia $C_{120}$ d’ordine 120. Ma possiamo almeno dimostrare l’\textit{esistenza della $F_{18}$}, perchè si conosce un caso particolare della famiglia, quale è un piano doppio di Campedelli, definito da una curva di diramazione $C_{10}$ d’ordine 10 con 6 punti $[3, 3]$, non appartenenti ad una conica.

È facile rendersi conto che il detto piano doppio conduce ad una superficie tricanonica $F_{18}$ semplice. Ma questa non è la $F_{18}$ più generale, perchè la $C_{10}$ di diramazione sopra nominata dipende da 3 invarianti proiettivi o moduli, e si ha
\[ 3 < 9p - 2p^{(1)} + 12 = 6. \]

\Goon{}Aggiungasi che, almeno se la rete delle curve bicanoniche di $F$ (superficie regolare) è irriducibile, la \textit{tricanonica corrispondente ($p = 0$ e $p^{(1)} = 3$) riesce certo semplice.} Infatti una superficie tricanonica multipla (d’ordine $\dfrac{18}{2} = 9$) potrebbe nascere soltanto nell’ipotesi che le curve bicanoniche $K_2$ di $F$ siano iperellittiche, risultando allora composta la serie canonica (completa) che le curve tricanoniche segano sopra una $K_2$. In questa ipotesi la serie caratteristica della rete bicanonica su una generica curva $K_2$, sarà una $g_8^2\Sic{212}$ composta colla $g_2^1$ che appartiene alla $K_2$ stessa, e perciò contenuta in una $g_8^4$ completa; ma (se la superficie deve essere regolare) ciò orta\Sic{213} $P = 6$ anzichè $P = 3$.

\Sec{sec.VIII.21}{21}{Superficie pluricanoniche semplici e multiple.}{Superficie pluricanoniche semplici e multiple}

Nei precedenti paragrafi abbiamo incontrato diversi tipi di superficie che dan luogo a bicanoniche doppie, in ispecie i tre tipi generali seguenti:

\leavevmode \Pg{322}I) Per $p = 3$ e $p^{(1)} = 3$, il piano doppio con curva di diramazione $C_8$ d’ordine 8;

II) Per $p = 2$ e $p^{(1)} = 2$, il piano doppio con curva di diramazione $C_{10}$ d’ordine 10 dotata di due punti quintupli infinitamente vicini;

III) Per $p = 2$ e $p^{(1)} = 3$, il piano doppio con curva di diramazione $C_{12}\Sic{214}$ d’ordine 12, dotata di due punti quadrupli e di due punti $[3, 3]$.

Per i tipi I) e II) non soltanto la bicanonica sì anche la tricanonica risulta una superficie doppia, in quanto le curve bicanoniche (di cui le tricanoniche sono le aggiunte) sono curve iperellittiche. \NP{} Ora ci proponiamo di dimostrare che questi tipi I) e II) sono i soli tipi di superficie, con $p > 0$ e $p^{(1)} > 1$, le cui tricanoniche siano superficie multiple.

A tale scopo si avverta che, essendo le curve bicanoniche o le parti variabili di esse curve irriducibili (cfr.~\S~19, Cap.~IV), le aggiunte e quindi le tricanoniche, o le loro parti variabili, formeranno certo un sistema semplice se le dette bicanoniche non sono iperellittiche (e quindi appartenenti ad una involuzione razionale $I_2$); se dunque una superficie tricanonica regolare (per $p > 0$ e $p^{(1)} > 1$) non è semplice, essa deve essere rappresentabile su un piano doppio per modo che le bicanoniche (iperellittiche) abbiano per immagini le curve razionali di un sistema lineare $\infty^2$ almeno, cui vada sommata eventualmente qualche componente fissa.

Conviene esaminare successivamente i tre casi in cui le immagini delle dette bicanoniche si riducono a:

1) le $\infty^2$ rette del piano;

2) le $\infty^5$ coniche del piano;

3) o, infine, alle curve $C_n$ d’un certo ordine $n$ ($> 1$) formanti un sistema lineare di dimensione $2n - s$ con un punto base $(n - 1)$-plo $O$ e senz’altri punti base ($s = 0$), ovvero con un altro punto base semplice $O_1$ ($s = 1$), o con $s$ ($> 1$) punti base semplici $O_1O_2\ldots O_s$ infinitamente vicini ad $O$ (in direzioni distinte).

L’ipotesi 1) ---~che dà $P = p + p^{(1)} = 3$, $p = 1$ e $p^{(1)} = 2$~--- è impossibile come appare dall’esame delle superficie con tali caratteri che abbiamo svolto nel \S~15.

L’ipotesi 2) conduce al piano doppio con $C_8$ di diramazione, cioè al tipo I) con $p = 3$, $p^{(1)} = 3$, incontrato nel \S~17.

L’ipotesi 3) si realizza per $n = 2$, quando si assuma come curva di diramazione del piano doppio una $C_8$ d’ordine 8 con due punti tripli infinitamente vicini $O$ e $O_1$: le immagini delle curve bicanoniche sono le coniche per $O$ e $O_1$.

\leavevmode \Pg{323}Ma il piano doppio così definito rientra nel tipo più generale dove si assuma come curva di diramazione una $C_{10}$ d’ordine 10 con due punti 5-pli infinitamente vicini, che è il tipo II) per $p = 2$ e $p^{(1)} = 2$: quando la $C_{10}$ abbia altresì un punto doppio, si riconduce quadraticamente ad una $C_8$ con punto $[3, 3]$.

Per discutere in generale le possibilità cui dà luogo l’ipotesi 3), pongasi che le bicanoniche del nostro piano doppio contengano una parte fissa d’ordine $d$, da sommarsi alle $C_n$; affinchè l’addizione di questa parte non ampli il sistema $\lvert C_n\rvert$ bisogna che essa consti di rette fondamentali per $C_n$, contate rispettivamente $h_1h_2\ldots h_s$ volte, cioè di rette $OO_i$ e quindi che passi colla molteplicità $d$ per $O$ e colla molteplicità $h_i$ per $O_i$. Così la curva di diramazione del piano doppio sarà una $C_{2m}$ d’ordine $2m$ che ha le curve $C_n + \Sigma h_i \cdot OO_i$, d’ordine $n + d = n + \Sigma h_i$, come seconde aggiunte; ed avremo
\[ 2m = n + d + 6. \]

Oltre a ciò basterà ritenere che la $C_{2m}$ deve possedere in $O$ la molteplicità $n - 1 + d + 2 = n + d + 1 = 2m - 5$. Ora sopra un piano doppio con curva di diramazione $C_{2m}$ dotata di un punto $O$ $(2m - 5)$-plo, le immagini delle curve bicanoniche sono in generale curve d’ordine $2m - 6 = n + d$ passanti per $O$ colla molteplicità
\[ 2m - 8 = n + d - 2; \] affinchè questa molteplicità cresca di 1, diventando $n + d - 1$ (come accade per le $C_n + \Sigma h_i \cdot OO_i$), bisogna che vicino ad $O$ si trovi un altro punto $(2m - 5)$-plo di $C_{2m}$; ma la somma
\[ 2m - 5 + 2m - 5 \leq 2m, \] e quindi
\[ m = 5,\qquad 2m = 10 \] o (in particolare)
\[ m = 4,\qquad 2m = 8; \] così si ritrova il tipo II).

In conclusione enunceremo il teorema:

\textit{La tricanonica di una superficie regolare di generi $p > 0$ e $p^{(1)} > 1$ è sempre una superficie semplice, d’ordine $\leq 9(p^{(1)} - 1)$, fatta eccezione per due tipi I) e II) di superficie riferibili al piano doppio, che rispondono ai valori $p = 3$ e $p^{(1)} = 3$, e $p = 2$ e $p^{(1)} = 2$.}

Per questi due tipi I) e II) risultano doppie tanto la bicanonica che la tricanonica: la bicanonica è per la I) una superficie di Veronese ($F_4$ di $S_5$) doppia e per la II) un cono quadrico doppio dello $S_3$; la tricanonica è, nel primo caso, una superficie doppia $F_9$, d’ordine 9 a sezioni ellittiche in $S_9$, nel secondo caso una superficie doppia $F_6$, d’ordine 6 a sezioni ellittiche in $S_6$.

\leavevmode \Pg{324}Siccome dunque le curve tricanoniche delle nostre superficie non sono, in nessun caso, iperellittiche, ne segue (per $p > 0$) che le loro aggiunte non appartengono ad una involuzione, cioè: \textit{sopra una superficie regolare per $p > 0$ e $p^{(1)} > 1$, le curve quadricanoniche} (o le componenti variabili di esse), \textit{e quindi anche le $i$-canoniche per $i > 4$ formano sempre un sistema semplice.}

Questa proposizione affermante la semplicità delle superficie pluricanoniche ($p^{(1)} > 1$) per $i > 3$, si estenderà verosimilmente al caso $p = 0$; ma occorre per ciò una analisi più difficile, in cui non c’indugeremo (cfr. per $p^{(1)} = 2$ la discussione del \S~16).

\Opens{325}\Chapter{13}{IX}{SUPERFICIE IRREGOLARI E SISTEMI CONTINUI DI CURVE DISEQUIVALENTI}{Superficie irregolari e sistemi continui di curve disequivalenti}

\Sec{sec.IX.1}{1}{Introduzione.}{Introduzione}

Richiamiamo alcune osservazioni che abbiamo fatto nel Cap.~IV, \S~12.

E anzitutto avvertiamo che, parlando di curve e di sistemi lineari o continui di curve $C$, sopra una superficie $F$, sottintenderemo di regola che si tratti di \textit{curve irriducibili prive di punti multipli}\Note{1}{s174R-1}{Se si vuole considerare anche curve $C$ con punti multipli, conviene ritenere che questi punti siano punti base assegnati per i sistemi lineari e continui a cui ci si riferisce.}.

Abbiamo veduto che, sopra una superficie regolare, un sistema lineare completo di curve $\lvert C\rvert$, ha la serie caratteristica completa. Ed una superficie cui appartenga un sistema continuo di curve $C$, formato di $\infty^d$ sistemi lineari distinti, cioè un sistema $\{C\}$ contenente $\infty^d$, con $d > 0$, curve disequivalenti, è irregolare, d’irregolarità
\[ p_g - p_a \geq d. \]

L’affermazione si giustifica senz’altro per sistemi continui $\{C\}$ di curve irriducibili $\infty^{r+d}$, formati di $\infty^d$ sistemi lineari che hanno una certa dimensione (generica) $r$: giacchè la serie caratteristica segata su una $C$ generica dalle curve infinitamente vicine di $\{C\}$ avrà la dimensione
\[ r + d - 1, \] e quindi la serie caratteristica del sistema lineare $\lvert C\rvert$ avrà la deficienza (almeno) eguale a $d$; basta quindi invocare il teorema di Castelnuovo (Cap.~IV, \S~12) per cui
\[ d \leq p_g - p_a. \]

Aggiungasi che questa diseguaglianza vale anche per sistemi continui $\{C\}$ formati di curve riducibili; perchè, in primo luogo, \Pg{326}si può prescindere da eventuali componenti fisse che facciano parte delle $C$, ed in secondo luogo, se le $C$ variabili siano riducibili, sottraendole da un sistema lineare abbastanza grande $\lvert L\rvert$ si potrà ottenere un sistema continuo $\{L - C\}$ che ---~all’infuori di componenti fisse~--- verrà costituito di curve irriducibili e conterrà almeno ---~come $\{C\}$~--- $\infty^d$ curve disequivalenti.

Scopo principale di questo Capitolo è di esporre le argomentazioni che portano ad invertire il teorema precedente, nel senso che: sopra una superficie irregolare, di generi $p_a$ e $p_g > p_a$, e quindi d’irregolarità $q = p_g - p_a$, esistono sempre sistemi continui di curve formati di $\infty^q$ sistemi lineari distinti.

Il possesso di sistemi continui di curve disequivalenti costituirà così la \textit{proprietà caratteristica delle superficie irregolari.} E il teorema che l’enuncia e la precisa come sopra, in ordine al valore di $p_g - p_a$, si potrà chiamare il \textit{teorema fondamentale} nella teoria delle superficie irregolari.

Ma prima di abbordare la dimostrazione del teorema fondamentale, in vista delle difficoltà d’ordine delicato che essa presenta, conviene mettersi nelle ipotesi più generali in cui se ne faccia astrazione, ed esaminare dunque che cosa possa dirsi delle superficie contenenti sistemi continui $\infty^q$ di curve disequivalenti, quando si sappia soltanto che
\[ 0 \leq q \leq p_g - p_a, \] come si è riconosciuto innanzi. A tal uopo distingueremo due irregolarità della superficie, a priori non sempre eguali: \textit{l’irregolarità numerica}
\[ p_g - p_a \] e \textit{l’irregolarità geometrica} $q$, cioè la massima dimensione d’una serie continua di curve disequivalenti che si trovi sulla superficie:
\[ q \leq p_g - p_a. \]

\Goon{}Questo numero $q$ designa, in ogni caso, un carattere invariante della superficie stessa: tutti gli esempi noti di superficie irregolari (superficie con un fascio irrazionale di curve, superficie delle coppie di punti d’una curva ecc.) danno $q > 0$ ed anzi $q = p_g - p_a$.

\Sec{sec.IX.2}{2}{Condizione aritmetica perchè una curva, sopra una superficie d’irregolarità geometrica $q$, appartenga ad una serie continua $\infty^q$ di curve disequivalenti.}{Condizione aritmetica perchè una curva, sopra una superficie d’irregolarità geometrica q, appartenga ad una serie continua ∞^q di curve disequivalenti}

Sia $q > 0$ l’irregolarità geometrica d’una superficie $F$: vuol dire che ad $F$ appartiene una serie continua $\infty^q$ $\{D\}$ e non una serie più ampia, di curve disequivalenti.

\leavevmode \Pg{327}Si domanda: può darsi un criterio aritmetico perchè una curva $C$, su $F$, appartenga similmente ad una serie $\infty^q$ di curve disequivalenti, ossia ad una serie formata di $\infty^q$ sistemi lineari completi distinti?

La risposta è fornita dal calcolo della dimensione virtuale del sistema individuato dalla curva $C$ (di genere $\pi$, grado $n$, e indice di specialità $i$):
\[ r = p_a + n - \pi + 1 - i. \]

Invero sia $\lvert C\rvert$ un sistema lineare di curve, irriducibili o riducibili, di grado $n$, di genere $\pi$, e di indice di specialità $i$, \textit{aritmeticamente effettivo}, cioè tale che la sua dimensione virtuale
\[ p_a + n - \pi + 1 - i \geq 0; \] ad esso associeremo un altro sistema lineare regolare $\lvert D\rvert$ (irriducibile ecc.) abbastanza grande, per modo che anche $\lvert C + D\rvert$ sia regolare. Il sistema $\lvert D\rvert$ potrà supporsi contenuto in un sistema continuo $\{D\}$ formato di $\infty^q$ sistemi lineari disequivalenti, uno dei quali ---~diverso da $\lvert D\rvert$~--- vogliamo designare con $\lvert\overline{D}\rvert$.

Ora il sistema $\lvert C\rvert$ si lascia costruire staccando una curva $D$ da $\lvert C + D\rvert$, e la sua dimensione risulta $\geq p_a + n - \pi + 1 - i$, giacchè $\lvert C + D\rvert$ sega sulla detta $D$ una serie (completa o meno) che ha precisamente l’indice di specialità $i$ (cfr.~Cap.~IV, \S~11).

Consideriamo la serie segata dallo stesso sistema $\lvert C + D\rvert$ su una $\overline{D}$. Non è possibile che, per una scelta generica di $\overline{D}$ in $\{D\}$, la detta serie abbia un indice di specialità superiore ad $i$, perchè ---~variando la $\overline{D}$ con continuità~--- si può ridurla alla $D$ e, in questo passaggio al limite, l’indice di specialità della serie non può diminuire. Pertanto la dimensione del sistema lineare $\lvert\overline{C}\rvert = \lvert C + D - \overline{D}\rvert$ risulterà (secondo il noto calcolo che porge il teorema di Riemann-Roch) $\geq p_a + n - \pi + 1 - i$: così, al variare di $\overline{D}$, si otterranno $\infty^q$ sistemi lineari completi distinti, formanti una serie irriducibile $\{C\}$.

Enunciamo il teorema così conseguito:

\textit{Sopra una superficie di irregolarità geometrica $q > 0$, un sistema lineare aritmeticamente effettivo, cioè di grado $n$, genere $\pi$ e indice di specialità $i$, tale che}
\[ p_a + n - \pi + 1 - i \geq 0, \] \textit{appartiene sempre ad una serie $\infty^q$ di sistemi lineari disequivalenti.}

Si vede qui la più semplice definizione della irregolarità geometrica (e poi della differenza $p_g - p_a$ in rapporto al teorema fondamentale che porge la proprietà caratteristica delle superficie irregolari).

\Opens{328}%
\Sec{sec.IX.3}{3}{La varietà di Picard corrispondente ad una superficie irregolare.}{La varietà di Picard corrispondente ad una superficie irregolare}

Nel precedente paragrafo si è visto come, sopra una superficie d’irregolarità geometrica $q\ (>0)$, gli $\infty^q$ sistemi lineari formanti un certo sistema continuo $\{|C|\}$ o $\{C\}$ siano legati a quello di un altro sistema continuo analogo $\{D\}$: vi è una corrispondenza biunivoca fra gli elementi (sistemi lineari) di $\{C\}$ e quelli di $\{D\}$, essendo omologhi i sistemi lineari residui l’uno dell’altro rispetto a un $|C+D|$. Questa osservazione (che appartiene a \textsc{Castelnuovo}) si può precisare dicendo: \textit{Gli elementi (sistemi lineari) delle serie continue $\infty^q$ appartenenti ad una superficie di irregolarità geometrica $q\ (>0)$, si possono ritenere come i punti di una medesima varietà abeliana $V$}, che \textsc{Castelnuovo} ha voluto intitolare al nome del geometra francese, come \textit{varietà di Picard}, corrispondente alla superficie.

Invero l’operazione $+D-\overline{D}$ per cui si passa da un sistema lineare $|C|$ ad un altro sistema lineare $|\overline{C}|$ contenuto in $\{C\}$, si può interpretare come una trasformazione puntuale della varietà $V$ in sè stessa; è ovvio che tutte le trasformazioni analoghe sono permutabili e formano un gruppo $\infty^q$ semplicemente transitivo senza eccezioni entro la detta varietà $V=V_q$ (a $q$ dimensioni): che appunto perciò viene caratterizzata quale \textit{varietà abeliana}, non degenere.

Il significato del teorema conseguito viene chiarito dalle considerazioni seguenti.

Si ponga il problema di determinare tutte le curve d’un dato ordine $n$ appartenenti ad una superficie algebrica $F$.

A priori queste curve che ---~per appartenere alla $F$~--- vengono assoggettate a condizioni algebriche, si ripartiranno in un certo numero di famiglie e perciò costituiranno, in generale, dei sistemi continui algebrici.

Tali sistemi saranno sistemi lineari se la $F$ è regolare. Se, invece, la $F$ è di irregolarità geometrica $q$ $(p_g>p_a)$ codesti sistemi ---~riguardati come varietà aventi per elementi dei sistemi lineari distinti~--- saranno, non già varietà algebriche di tipo qualsiasi, ma varietà abeliane $V_q$ o, almeno, formeranno coi loro multipli, delle varietà abeliane.

A meglio comprendere che cosa ciò importi varranno alcuni richiami che gioverà fare appunto sulle varietà abeliane (cfr.~\S~9).

\Sec{sec.IX.4}{4}{Proprietà caratteristica delle superficie algebriche irregolari: teorema fondamentale per $p_g=0$.}{Proprietà caratteristica delle superficie algebriche irregolari: teorema fondamentale per p\textunderscore{}g=0}

La dimostrazione del teorema fondamentale sulle superficie irregolari, che abbiamo enunciato nel \S~2\Sic{215}, si dà nel modo più \Pg{329}semplice per le superficie di genere $p_g=0$, e richiede invece considerazioni più delicate per $p_g>0$. Perciò conviene distinguere questi due casi.

Supponiamo dapprima che sia $p_g=0$ e quindi $p_a=-p<0$.

Si consideri, sopra la nostra superficie $F$, un sistema lineare completo $|C|$, che sia regolare, non speciale, di genere $\pi$ e di grado $n$, e quindi di dimensione
\[ r=-p+n-\pi+1. \]

E ad esso si associ un altro sistema lineare $|D|$, che sia pure regolare, di genere $\varrho$ e di grado $\nu$, e quindi di dimensione
\[ r'=-p+\nu-\varrho+1, \] e tale che anche la somma $|C+D|$ sia un sistema regolare (cfr.~Cap.~IV, \S~8).

Designando con $m$ il numero delle intersezioni di $C$ e $D$, scriveremo il genere e il grado di $|C+D|=|E|$:
\[ \begin{aligned} \Pi &= \pi+\varrho+m-1\\ N &= n+\nu+2m, \end{aligned} \] e quindi la sua dimensione:
\[ R=-p+N-\Pi+1=-p+(n-\pi)+(\nu-\varrho)+m+2, \] cioè
\[ R=r+r'+p+m. \]

Ricordiamo che, in base al \textit{principio di degenerazione o di spezzamento}\Note{1}{s176R-1}{Cfr.~\textsc{Enriques-Chisini}, L.~V, Cap.~III, 35 (vol.~III, pag.~405).}, una curva irriducibile, dotata di un certo numero $m$ di punti doppi, non può ridursi, per continuità, ad una curva spezzata le cui componenti, ove siano prive di punti multipli, non abbiano almeno $m+1$ punti comuni (cioè con un punto doppio di più, attraverso a cui vengano connesse le due componenti della curva spezzata). Da questo principio si deduce che, imponendo alle curve $E$ di possedere $m$ punti doppi, non si potrà ottenere un sistema continuo $\overline{E}$ di dimensione $r+r'+p>r+r'$ formato di curve irriducibili, che contenga entro di sè il sistema delle curve di $|E|=|C+D|$ spezzate in una curva di $|C|$ e in una curva di $|D|$, ma si verrà a definire un sistema di cui una parte almeno (della stessa dimensione) contenga entro di sè un sistema continuo di curve spezzate in una curva dell’ordine di $C$ e in una curva dell’ordine di $D$, queste due componenti descrivendo dunque due sistemi continui non lineari, diciamo $\{C\}$ e $\{D\}$, complementari.

\leavevmode \Pg{330}Ad ogni curva $C$ del più ampio sistema continuo $\{C\}$ corrisponderà, come residuo rispetto ad $|E|$, un sistema lineare di curve $|D|$ e viceversa; sicchè è facile valutare la dimensione del sistema continuo $\{C\}$, che dovrà essere (almeno) $r+p$, e similmente quella di $\{D\}$, che dovrà essere $r'+p$. Anzi si può dire che $\{C\}$ consterà di una serie (almeno) $\infty^p$ di sistemi lineari disequivalenti, aventi la dimensione eguale ad $r$, perchè la dimensione dei sistemi lineari completi formanti $\{C\}$, che è a priori $\ge r$, non può essere $>r$, visto che codesti sistemi lineari si riducono per continuità al $|C|$ da cui siamo partiti, che ha proprio la dimensione $r$.

Ma nel caso che il genere geometrico di $F$ sia $p_g=0$, sappiamo che la $F$ non può contenere un sistema continuo di curve formato di $\infty^d$ sistemi lineari distinti, dove sia $d>p_g-p_a=p$; pertanto si conclude che, sopra le superficie irregolari di genere geometrico $p_g=0$, esistono sistemi continui di $\infty^p$ curve disequivalenti, e non sistemi formati da una serie più ampia di curve siffatte.

Riassumeremo i risultati ottenuti enunciando il \textit{Teorema fondamentale ristretto: Una superficie di genere numerico negativo $p_a=-p$ contiene certo sistemi continui formati di $\infty^p$ curve disequivalenti, e, se il genere geometrico $p_g=0$, non possiede sistemi più ampi di curve disequivalenti; in altri termini l’irregolarità geometrica vale}
\[ q\ge -p\Sic{216} \] e per $p_g=0$ \textit{eguaglia l’irregolarità numerica}
\[ p_g-p_a=p. \]

\Sec{sec.IX.5}{5}{Teorema fondamentale per $p_g>0$.}{Teorema fondamentale per p\textunderscore{}g>0}

Cerchiamo di estendere il teorema fondamentale alle superficie di genere geometrico $p_g>0$ e di genere numerico qualunque $p_a<p_g$. A tal uopo riprendiamo a considerare, sopra la superficie $F$ (supposta di generi $p_a$ e $p_g$) due sistemi lineari non speciali regolari $|C|$ e $|D|$ coi caratteri $n,\pi$ e $\nu,\varrho$ tali che anche la somma $|E|=|C+D|$ sia regolare, segando su una $D$ una serie completa e non speciale $g_{m+\nu}$.

Designando con $N$ e $\Pi$ i caratteri di $|E|$, si vede (come innanzi nel caso $p_g=0$) che il sistema lineare $|E|$ avrà la dimensione
\[ \begin{aligned} & R=p_a+N-\Pi+1=p_a+(n-\pi)+(\nu-\varrho)+m+2\\ & \qquad\qquad\qquad\qquad(m=CD), \end{aligned} \] ossia
\[ R=r+r'+m-p_a, \] \Pg{331}dove $r$ e $r'$ sono le dimensioni di $|C|$ e $|D|$. Ora, se il sistema lineare $|C|$ deve essere contenuto in un sistema continuo $\{C\}$ di dimensione $r+q=r+p_g-p_a$ (formato di $\infty^q$ sistemi lineari distinti), bisogna che l’imposizione alle $E$ sopra $F$ di \textit{$m$ punti doppi}, onde risulta \textit{lo spezzamento di tali curve} in $C$ di $\{C\}$ e $D$ del sistema residuo $\{D\}$, porti ---~non già $m$ condizioni indipendenti (o $m-p_a$ come apparirebbe dall’esistenza di $|C|$ e di $|D|$)~--- ma \textit{soltanto $m-p_g$ condizioni}. Se ciò accade, il sistema continuo $\{C\}$, di dimensione $p_g+n-\pi+1$, avrà, su una $C=C_0$, la serie caratteristica completa, e sarà quindi non ampliabile.

Così, per mostrare che «\,l’imposizione alle $E$ su $F$ di $m$ punti doppi, onde risulta lo spezzamento di tali curve in curve di $\{C\}$ e $\{D\}$, non può portare più di $m-p_g$ condizioni\,», e quindi l’irregolarità geometrica $q$ di $F$ eguaglia l’irregolarità numerica $(q=p_g-p_a)$, si è condotti ad esaminare la serie caratteristica del sistema continuo $\{C\}$; pare che si raggiungerà la dimostrazione cercata ove si riconosca che codesta serie è completa.

E a tal uopo basterà considerare le curve $E$ di $|E|=|C+D|$ che passano pel gruppo $G$ degli $m$ punti comuni alle due componenti $C_0$ e $D_0$ di una $E$ spezzata, $E_0=C_0+D_0$; queste $E$ segano su $C_0$ la serie caratteristica completa, ed una di esse, insieme ad $E_0$, determina un fascio lineare di curve che si toccano nei punti del $G$: segue da ciò che anche la curva del fascio infinitamente vicina ad $E_0$ possiede $m$ punti doppi vicini a quelli del $G$\Note{1}{s177R-1}{Cfr. p. es. \textsc{Enriques-Chisini}, \textit{Lezioni}, L.~II, \S~5, vol.~I, pag.~183 e L.~III, Cap.~II, \S~20, vol.~II, pag.~167.}, e perciò, se anche a queste curve infinitamente vicine sia applicabile il principio di degenerazione, essa deve spezzarsi in due curve $C_1$ e $D_1$, la prima delle quali ---~vicina a $C_0$~--- sega su $C_0$ un gruppo (arbitrariamente assegnabile) della serie caratteristica.

Abbiamo così raggiunto la dimostrazione (per $p_g$ qualunque) del teorema fondamentale?

No, l’apparenza della dimostrazione non ci deve ingannare: il teorema di cui si tratta concerne una \textit{proprietà integrale}, e noi abbiamo stabilito soltanto una \textit{proprietà differenziale} che ne è una conseguenza, ma che viceversa non implica necessariamente la prima. Invero si è dimostrato tutt’al più che «\,la serie caratteristica di $C_0$ viene segata completamente da curve $C_1$, infinitamente vicine ad essa\,», ma non che le $C_1$ appartengano veramente, come curve tendenti al limite, ad un sistema continuo di curve proprie $\{C\}$.

C’è qui un punto critico della dimostrazione, di cui rileveremo più avanti il significato storico (\S~6): la condizione per cui «\,$m-p_g$ punti doppi imposti alle $E$ debbono portare di conseguenza altri \Pg{332}$p_g$ punti doppi\,» si è verificata non «\,in grande\,» ma «\,in piccolo\,», a meno d’infinitesimi d’ordine superiore, per le curve infinitamente vicine ad $E_0$.

La proprietà differenziale «\,in piccolo\,» consegue, come si è detto, dalla proprietà integrale o «\,in grande\,» che vuolsi stabilire, ma questa non è a sua volta conseguenza di quella.

Per chiarire meglio la cosa si consideri una varietà $V_r$ di dimensione $r$, la quale sia definita in uno spazio $S_R$ $(R>r)$ come intersezione di un certo numero di ipersuperficie (o di falde lineari differenzialmente distinte di una stessa ipersuperficie algebrica): per valutare la dimensione $r$ si è condotti a ricercare il numero $s$ dei punti linearmente indipendenti nell’intorno del prim’ordine di un punto generico $P$ di $V_r$; ma è chiaro che le varietà di cui $V_r$ è definita come intersezione possono avere in ogni punto di questa un certo contatto, ed in tal caso il numero dei punti vicini a $P$, di cui si è detto, risulterà $s>r$.

Per esempio, per $r=1$ la $V_1$ può essere la curva di contatto di due o più superficie dello spazio $S_3$, curva da contare due volte; allora il numero dei punti indipendenti di essa, vicini ad un punto $P$, non è più $r=1$, bensì $s=2$.

Da questo chiarimento risulta anche l’esigenza a cui si deve soddisfare per colmare la lacuna che rimane nella nostra dimostrazione del teorema fondamentale generale per $p_g>0$, passando dalla proprietà riconosciuta in piccolo alla proprietà in grande, di cui si è detto sopra.

Si consideri la $V_r$ dello $S_R$, definita come intersezione di $m$ falde ipersuperficiali, che rispondono alle curve di $|E|=|C+D|$ dotate di $m$ punti doppi (costituenti il più ampio sistema continuo cui appartengono le $E$ spezzate in una curva $C$ dell’ordine di $C_0$ e in una $D$ dell’ordine di $D_0$): le dette $m$ falde non debbono toccarsi tutte lungo la $V_r$ o in un punto generico $P$ di essa. Vuol dire che non può aversi un ramo lineare di curva uscente da $P$ che abbia un contatto d’ordine finito $s$ $(\ge 1)$ colle fade\Sic{217} suddette e non con $V_r$; in altri termini: se un tal ramo ha $h<s+1$ $(>0)$ punti successivi comuni con $V_r$, avrà comune con questa varietà anche il successivo punto $(h+1)$---mo. \NP{} Ovvero, ritornando dalla $V_r$ alla nostra superficie $F$, occorre mostrare che per ogni curva $C_1$ infinitamente vicina a $C_0$ nell’intorno del prim’ordine, esiste una serie di curve infinitamente vicine $C_1C_2\Dots$ negli intorni d’ordine successivo $1,\ 2,\ 3\,\Dots$; serie \textit{regolare}, (cioè assimilabile ad un ramo lineare). La $C_1$ fa parte di una curva spezzata $E_1=C_1+D_1$ vicina a $C_0+D_0$; la $C_2$ farà parte di una curva successiva $C_2+D_2$, e così via. \NP{} Per assolvere l’esigenza così posta, e quindi completare la \Pg{333}dimostrazione generale del teorema fondamentale si affaccia assai semplicemente un’idea\Note{1}{s178R-1}{La parte che segue è stata lasciata incompleta dall’Autore e quindi le argomentazioni ivi svolte presentano numerose lacune; tuttavia si è ritenuto opportuno riportarla perchè contiene idee che forse, opportunamente completate, potranno fornire lo spunto per una sistemazione della teoria. (Nota dei revisori).}: poichè su $F$ sono date due curve infinitamente vicine non equivalenti, $C_0$ e $C_1$, l’operazione $C_1-C_0$ applicata successivamente ad una curva, p. es. a $C_1$, varrà a definire la serie delle curve successive $C_2C_3\,\Dots$, o quella dei sistemi lineari da essa determinati. Qui giuoca, e\Sic{218} dir vero, un’intuizione ardita, cioè viene assunto che «\,possa operarsi sulla superficie $F$, per somma e sottrazione di curve, anche quando si tratti di curve infinitamente vicine\,». Si vuole giustificare questa intuizione. \NP{} Prendiamo le mosse da un\Sic{219} questione in qualche modo analoga, che si riferisce alle curve. Se, sopra una curva $L$ di genere $p>0$, si considerano due gruppi di $p$ punti, $G$ e $G'$, disequivalenti, l’operazione $+G'-G$ applicata successivamente a partire da $G$ conduce ad una serie (generalmente) illimitata di gruppi \[ G,\quad G',\quad G'',\quad G''',\quad \Dots, \] che rispondono agli omologhi di $G$ nelle potenze di una trasfornazione\Sic{220} di prima specie $T$ della varietà di Iacobi $V$, relativa ad $L$. Perciò la serie dei gruppi successivi, $G'',\,G'''\Dots$, non cessa di essere definita\Note{2}{s178R-2}{Nel senso preciso delle condizioni differenziali che definiscono i punti infinitamente vicini. Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}, L.~IV, vol.~II.} quando $G'$ diventi infinitamente vicino a $G$: in questo caso la trasformazione $T$ diventa una trasformazione infinitesima generatrice del gruppo continuo della $V$, secondo \textsc{S.~Lie}, e definisce una serie analitica $t$, traiettoria del gruppo di Jacobi di $L$.

Per passare di qui alla considerazione delle curve infinitamente vicine sopra una superficie, conviene giustificare anzitutto il principio di spezzamento per la curva infinitamente vicina ad una $C_0+D_0$, che abbia (come nella costruzione indicata innanzi) $m=C_0D_0$ punti doppi vicini ai punti comuni a $C_0$ e $D_0$; si tratta dunque di mostrare che tale curva è una $C_1+D_1$, formata di due parti rispettivamente vicine a $C_0$ e $D_0$.

A tal uopo si può supporre che $C_0$ e $D_0$ siano curve normali non speciali appartenenti a spazi di dimensione assai elevata rispetto al loro genere: a questo caso si può invero ridursi mercè una trasformazione della superficie data $F$. Allora è facile verificare che, nello spazio di $F$, le curve, irriducibili $E$ di ordine $N$ e genere $\Pi$, che costituiscono la famiglia definita dalle $C+D$ spezzate, formano una varietà avente una certa dimensione $R$, entro cui si ha una varietà \Pg{334}di dimensione $R-m$ costituita dalle $E=\overline{E}$ (spezzate) con $m$ punti doppi comprendenti la famiglia delle $C+D$, per modo che lo spezzamento delle $E$ \textit{nello spazio} di $F$ (non diciamo sulla superficie) dipenda proprio da $m$ condizioni indipendenti, e non da meno.

Per dimostrarlo, si proietti la curva spezzata $C_0+D_0$ con $m$ punti doppi (comuni a $C_0$ e $D_0$) da un conveniente spazio lineare sopra una retta multipla $N$-pla (riducibile)con $2N+2\Pi-2$ punti critici. \NP{} Questa retta $N$-pla si può ritenere come una riemanniana ad $N$ fogli, che ---~per una certa scelta di cappi, presi in un dato ordine e per una opportuna nomenclatura dei rami~--- si lascia definire da un sistema di trasposizioni sui rami, simile a quella che risponde al teorema di Lüroth-Clebsch\Note{1}{s179L-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}, L.~V, Cap.~I, \S~3, vol.~III, pag.~26; Cap.~III \S~33, vol.~III, pag.~359-376.}; così (essendo $n,\pi$ e $\nu,\varrho$ i caratteri rispettivamente di $C_0$ e $D_0$) si avranno:

1) anzitutto $2n+2\pi-2$ cappi a ciascuno dei quali risponde un numero pari di trasposizioni simili $(12)\ (12)\,\Dots\,((n-1)n),\ ((n-1)n)$;

2) poi $m$ cappi (che vanno agli $m$ punti critici apparenti immagini dei punti comuni a $C_0$ e $D_0$) a ciascuno dei quali risponde il prodotto di due trasposizioni
\[ (n(n+1))\cdot(n(n+1))=1; \]

3) e infine $2\nu+2\varrho-2$ cappi a ciascuno dei quali risponde un numero pari di trasposizioni simili
\[ \begin{aligned} ((n+1)(n+2)),&\quad ((n+1)(n+2))\,\Dots\\ ((n+\nu-1)(n+\nu)),&\quad ((n+\nu-1)(n+\nu)). \end{aligned} \]

Ora, pel teorema d’esistenza\Note{2}{s179L-2}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}, L.~V, Cap.~III, \S~33 l. c.}, si può far variare per continuità la retta multipla così definita, staccando i due punti di diramazione che confluiscono in uno dei punti critici apparenti. Appare quindi che la curva spezzata $\overline{E}=C_0+D_0$, nello spazio di $F$, è suscettibile di variare in una certa varietà $\infty^R\ V$ di curve irriducibili $E$, ed entro a questa si trova una varietà $\infty^{R-m}\ \overline{V}$ di curve spezzate con $m$ punti doppi, per modo che le curve infinitamente vicine alla $C_0+D_0$ con $m$ punti doppi costituiscono precisamente l’intorno lineare di questo elemento-curva su $\overline{V}$. \NP{} Infine dunque si è dimostrato il \textit{lemma fondamentale}: «\,ogni curva $E$ con $m$ punti doppi, infinitamente vicina a $C_0+D_0$ (nello spazio di $F$) appartiene ad una serie (regolare) $\infty^1$ di curve spezzate che comprende la $C_0+D_0$, e perciò deve ritenersi effettivamente \Pg{335}spezzata in due curve improprie $C_1$ e $D_1$ rispettivamente dell’ordine di $C_0$ e $D_0$, vicine a queste curve\,».

Il lemma fondamentale così stabilito significa che «\,la curva infinitamente vicina a $C_0$ che fa parte di una curva vicina a $C_0+D_0$ con $m$ punti doppi, quale si è imparato a costruire sopra la superficie $F$, \textit{dipende} soltanto da $C_0$ e \textit{non} dalla scelta \textit{di una $D_0$}, che in infiniti modi diversi può associarsi ad essa, entro un sistema regolare $|D|$\,».

Su questa base vogliamo riconoscere che successivamente alla detta curva $C_1$, si ha ancora, nell’intorno di 2\textsuperscript{o} ordine di $C_0$, una curva $C_2$, e poi una curva $C_3$ ecc.

Sia lecito qui parlare di \textit{curve infinitamente vicine}, che si presumono definite da condizioni differenziali allo stesso modo dei punti sopra una curva, come di \textit{curve proprie}; riservandoci di giustificare più avanti l’uso che facciamo di questo linguaggio.

Sulla superficie $F$, che contiene i sistemi lineari $|C|$ e $|D|$ considerati innanzi, si costruisca un sistema lineare normalmente grande $|L|$ di un certo genere $P$; per modo che $|C|$ e $|D|$ seghino sopra una $L$ generica, ed anche sopra ogni $L$ (irriducibile) dotata di un punto doppio, \textit{serie complete} d’ordine inferiore a $P$\Note{1}{s179R-1}{Cfr.~Cap.~IV, \S~10.}. Consideriamo in $|L|$ un fascio generico di curve $L$, avente un certo gruppo $\Gamma$ di punti base: diciamo anzitutto che «\,le curve infinitamente vicine disequivalenti $C_0$ e $C_1$ segano sulle $L$ del fascio, gruppi disequivalenti\,».

Questa affermazione consegue da ciò che $|C_0|$ sega su ogni $L$ una serie completa: così ---~essendo $M=CL>C_0^2$~--- tante sono le curve equivalenti infinitamente vicine a $C_0$ quanti sono su $L$ i gruppi equivalenti a $C_0L$ vicini ad esso; e se $C_1$ segasse su una $L$ un gruppo equivalente a $C_0L$, dovrebbe pure essere $C_1$ equivalente a $C_0$.

Ora si possono modificare lievemente e precisare le nostre assunzioni, assumendo che $C_0$ appartenga, entro $\{C\}$, ad un sistema regolare di dimensione $r=p\Sic{221}+n-\pi+1$ sicchè la curva stessa sia individuata da $r$ punti base semplici che formino un sottogruppo $A$ di $\Gamma$ (e similmente, ove occorra, che $|D_0|$ sia pure di dimensione $r'=p_a+\nu-\varrho+1$ sicchè la curva $D_0$ resti individuata imponendo $r'$ punti base semplici che formino un sottogruppo $B$ dello stesso $\Gamma$). Allora nel gruppo base $\Gamma$ del fascio delle $L$ si sceglieranno fuori di $A$ e $B$, altri $P-M$ punti (riducibili ad un solo punto da contare $P-M$ volte), formanti un certo gruppo $S$, che sommati al gruppo di $M$ punti sezioni di $C_0$ con $L$ daranno su questa un gruppo $G$ di $P$ punti, non speciale, e sommati al gruppo sezione di $C_1$, daranno similmente un gruppo di $P$ punti $G_1$, infinitamente vicino \Pg{336}e disequivalente a $G$. La corrispondenza fra $G$ e $G_1$ (trasformazione infinitesima del gruppo della varietà di Jacobi di $L$) genera sulla $L$ del fascio una serie analitica $t$ di gruppi di $P$ punti, cui appartiene un gruppo $G_2$ infinitamente vicino a $G$ nell’intorno di 2\textsuperscript{o} ordine di $G$, cioè successivo a $G_1$. Al variare di $L$ nel suo fascio, il gruppo $G_2$, che riesce determinato algebricamente e razionalmente\Note{1}{s180L-1}{L’espressione differenziale che definisce il $G_1$, da cui può ricavarsi questa di $G_2$, trovasi calcolata da \textsc{Chisini}. Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}, L.~VI, Cap.~II, \S~28, vol.~IV, pag.~143.}, descriverà sulla superficie $F$ una curva $C_2$ infinitamente vicina alla $C_0$, nel suo intorno di 2\textsuperscript{o} ordine, e successiva alla $C_1$, cui saranno da aggiungere le curve infinitesime, con esse non connesse, che circondano i punti del gruppo $A$.

Per giustificare l’asserzione fatta, che al variare di $L$ nel fascio $G_2$ generi una curva $C_2$ vicina a $C_1$ e dello stesso ordine, occorre riconoscere che il luogo di $G_2$, definito a meno di curve irriducibili $L$ del fascio, non contiene qualcuno dei punti del suo gruppo base $\Gamma$ fuori di $A$, e perciò che sopra una $L$ \textit{qualunque} del nostro fascio (scelto in modo generico entro $|L|$) il gruppo di punti $G_2$ (vicino a $G$ nell’intorno di 2\textsuperscript{o} ordine) non può essere speciale.

A tal uopo osserviamo che:

1) sopra una curva $L$, di genere $P$, il gruppo $G_2$ non può essere speciale senza che siano speciali anche i gruppi $G$ e $G_1$; imperocchè un gruppo infinitamente vicino ad un gruppo non speciale è certo non speciale;

2) poichè il gruppo di $M$ punti $LC_0$ (tolto $A$) non appartiene ad una serie lineare di dimensione $>0$, sommando ad esso un gruppo generico di $P-M$ punti (il gruppo $S$) si ottiene un gruppo non speciale\Note{2}{s180L-2}{C’è qui una semplice conseguenza del teorema di Riemann-Roch. Cfr. p. es. \textsc{Enriques-Chisini}, \textit{Lezioni}. L.~V, Cap.~I, vol.~III.}: per avere un gruppo di $P$ punti speciale bisogna assoggettare $S$ ad \textit{una} condizione, e almeno ad \textit{un’altra condizione} conviene assoggettare la scelta di $S$ sopra $L$ affinchè anche il gruppo $G=S+LC$\Sic{222}, sia speciale; così dunque la scelta di un gruppo $S$ di $P-M$ punti di $L$ che, sommato a $LC_0$ e a $LC_1$, dia luogo a due gruppi speciali $G$ e $G_1$, importa almeno \textit{due} condizioni a cui $S$ deve soddisfare.

Ciò posto riprendiamo la costruzione precedentemente disegnata di un fascio di curve $L$ in $|L|$: si assumerà anzitutto una particolare curva $\overline{L}$ di $|L|$ (irriducibile di genere $P$) e su questa un gruppo di $r$ punti imposti come punti base a $|C|$, e poi un gruppo $S$ di $P-M$ punti da aggiungere a quelli del gruppo $LC_0$ (da cui è tolto $A$) e infine, sulla medesima $\overline{L}$, un gruppo $\Gamma$ della serie \Pg{337}caratteristica $g_N^{R-r}$ di $\overline{L}$, contenente $A$. Se il gruppo di $P$ punti $G=S+LC_0$ deve essere speciale su $\overline{L}$ e deve avere, sulla stessa curva, un gruppo vicino $G_1=S+LC_1$ pure speciale, bisogna che la scelta del gruppo $S$ soddisfi, come abbiam detto, ad almeno due condizioni; e se, invece, le analoghe condizioni debbono essere soddisfatte sopra una curva $L$ del fascio che ha per gruppo base $\Gamma$, disponendosi qui di un parametro, bisognerà tuttavia che la scelta di $S$ e quindi quella di $\Gamma$ soddisfi sopra $\overline{L}$ ad una condizione almeno, e così avremo un fascio di $L$ che non è scelto in modo generico entro $|L|$. \NP{} In tal guisa resta provato l’asserto: il gruppo $G_2$ costruito, come innanzi, sulla $L$ di un fascio generico di $|L|$ descrive una curva vicina a $C_1$ dello stesso ordine (non passante per qualcuno dei punti base del $\Gamma$). E giova avvertire che il nostro ragionamento non cade in difetto per la circostanza che entro un fascio di $L$ si abbiano, in generale, curve (irriducibili) di genere effettivo $P-1$, dotate di un punto doppio $X$; imperocchè è lecito ritenere codeste curve di genere virtuale $P$ (assumendo il punto doppio $X$ come virtualmente inesistente). Vuol dire che un gruppo $S$ di $(P-1)+1$ punti sopra una $L$ siffatta dovrà ritenersi non speciale ove non appartenga ad una serie lineare $\infty^1$ che abbia una coppia neutra $X_1X_2$ in corrispondenza ad $X$. Così, anche in questo caso, la specialità di $G$ e $G_1$ porta due condizioni almeno cui la scelta del gruppo $S$ deve soddisfare.

Nel discorso precedente si parla delle curve $C_1\ C_2\,\Dots$ infinitamente vicine a $C_0$, come se fossero curve proprie. Per giustificare l’uso di questo linguaggio, conviene mostrare che le dette curve possono veramente definirsi mediante un \textit{passaggio al limite} di curve proprie. Ciò accade anzitutto per la curva $C_1$ infinitamente vicina a $C_0$ nell’intorno del prim’ordine: giacchè abbiam veduto che $C_1$ fa parte della curva riducibile vicina a $C_0$ entro un fascio limite per $\lambda=0$ di $C_0+D_0+\lambda E$ $(|E|=|C+D|)$ che ha come punti base gli $m$ punti del gruppo $C_0D_0$. È ben vero che la curva di questo fascio è, per $\lambda\ne 0$, irriducibile e tende alla $C_0+D_0$; ma, secondo il lemma fondamentale stabilito innanzi, per $\lambda$ infinitesimo questa curva acquista $m$ punti base\Sic{223} e si spezza in $C_1+D_1$: vuol dire che la serie analitica $t\ \infty^1$ dei gruppi di punti determinata da $G$ e $G_1$ sulle $L$ del nominato fascio, non dipende affatto dalla scelta di $D_0$ o del sistema $|D|$ che si è associato a $|C|$.

Ora si può costruire una curva propria la cui variazione definisce $C_2$, considerando sopra una $L$ generica del detto fascio:

1) il gruppo $G$ sezione di $C_0$ cui si aggiungono i punti di $A$;

2) il gruppo $G'$ costituito (oltre che da $A$) dai punti di $C_0+D_0+\lambda E$ vicini a quelli di $G$;

3) il gruppo di $P$ punti $G''$, che risponde a $G'$, nella trasformazione $(GG')$ della varietà di Jacobi di $L$.

\leavevmode \Pg{338}Il luogo descritto da $G''$, al variare di $L$ nel fascio, vale appunto a definire la curva $C_2$ successiva a $C\Sic{224}$ e $C_1$.

A dir vero, finchè $\lambda\ne 0$, il detto luogo è una curva irriducibile che tende a una curva più ampia di $C_0$, cioè a $C_0+D_0$; infatti un punto di $C_0+D_0+\lambda E$, vicino a $C_0$, col variare di $L$ nel fascio, è suscettibile di scambiarsi con un punto vicino a $D_0$, sicchè la curva che vien definita dal $G''$ variabile sarà generata dalla somma di $G''$ e di un $\bar{G}''$ analogo definito rispetto a $D_0$ e vicino a questa $D_0$ e la somma $G''+\bar{G}''$ descriverà una curva $E_2$, secante sulle $L$ gruppi della serie lineare segata da $|E|=|C+D|$, o (a priori) un multiplo di questa serie, il cui limite ---~per $\lambda=0$~--- è $C_0+D_0$\Note{1}{s181L-1}{La giustificazione dell’asserto si riduce a questo: si abbiano su una curva $L$ di genere $P$ due gruppi di $P$ punti $G$ e $\bar{G}$, e ancora altri due $G'$ e $\bar{G}'$ tali che $G+\bar{G}=G'+\bar{G}'$ e si costruiscano i gruppi $G''=G'+|G'-G|$ e $\bar{G}''=\bar{G}'+|\bar{G}'-\bar{G}|$, allora $G''+\bar{G}''=G'+\bar{G}'=G+\bar{G}$.}.

Ma, sopra $L$, i gruppi $G\,G'\,G''$ appartengono ad una serie analitica $\infty^1$ di gruppi di $P$ punti che ---~per $\lambda\to 0$~--- quando essi diventano infinitamente vicini, dipende soltanto da $C_0$ e $C_1$ e \textit{non da} $D_0$ o da $|D|$, e perciò vale veramente a definire, nell’intorno di 2\textsuperscript{o} ordine di $C_0$, la curva $C_2$, parte irriducibile di $E_2$ per $\lambda\to 0$, di cui volevasi stabilire l’esistenza.

Abbiamo costruito su $F$ una curva $C_2$ vicina a $C_1$ e successiva ad essa, nell’intorno di 2\textsuperscript{o} ordine di $C_0$, la quale fa parte di una $E_2=C_2+D_2$ spezzata, del sistema lineare $|E|=|C+D|$. Similmente, a partire da $C_2$, si costruirà una successiva curva $C_3$, vicina a $C_0$ nell’intorno di 3\textsuperscript{o} ordine ecc. Così viene assolta l’esigenza dimostrativa dichiarata innanzi, cioè riesce stabilito che vicino alla $E_0=C_0+D_0$ spezzata, vi sono, successivamente in tutti gl’intorni d’ordine finito, curve del sistema $|E|=|C+D|$ spezzate, formanti una serie regolare (assimilabile ad un ramo lineare di curva); e quindi risulta dimostrato in generale il teorema fondamentale.

Sopra una superficie di genere geometrico $p_g\geq 0$ e di genere numerico $p_a<p_g$, ogni sistema lineare regolare non speciale di curve irriducibili $|C|$ è contenuto in un sistema continuo $\{C\}$ che sega su una $C$ la serie caratteristica completa e perciò riesce formato da $\infty^q$ ($q=p_g-p_a$) sistemi lineari distinti. Quindi: \textit{l’irregolarità geometrica d’una superficie eguaglia sempre l’irregolarità numerica:}
\[ q=p_g-p_a. \]

E (\S~2) \textit{sopra una superficie di irregolarità $q$ ogni curva $C$, coi caratteri $n$, $\pi$ e $i$, che sia aritmeticamente effettiva, cioè tale che}
\[ p_a+n-\pi+1-i\geq 0, \] \textit{appartiene ad una serie continua $\infty^q$ di curve disequivalenti.}

\Opens{339}%
\Sec{sec.IX.6}{6}{Storia della teoria dei sistemi continui.}{Storia della teoria dei sistemi continui}

La teoria dei sistemi continui di curve appartenenti alle superficie irregolari ha un significato fondamentale, non soltanto per lo studio algebrico-geometrico delle superficie, sì anche per la dottrina (trascendente) degli integrali semplici (di differenziali totali) che ad esse appartengono, valendo a ricollegare questi due aspetti diversi della scienza delle superficie. Pertanto, mettendoci dal punto di vista generale che risponde alla sua genesi, vogliamo approfondire la comprensione della teoria generale di questi sistemi continui offrendone una prospettiva storica, dove si veda pure il significato degli errori per cui la teoria stessa è dovuta passare: cosa tanto più essenziale se si ritenga che lo sviluppo della teoria non abbia ancora toccato ad una sistemazione definitiva.

La memoria di \textsc{Castelnuovo-Enriques} del 1900 «\,Sopra alcune questioni fondamentali nella teoria delle superficie algebriche\,»\Note{1}{s181R-1}{\textit{Annali di Matematica}, t.~VI, s. II, pag.~165.}, mentre da una parte conchiudeva fruttuosamente una serie di sforzi, dall’altra poneva problemi nuovi, come quello della determinazione delle superficie coi plurigeneri nulli (e quindi della superficie di genere $p_g=0$ e di genere numerico negativo). Per approfondire tali problemi e in generale per far progredire la conoscenza delle superficie, anche in rapporto alla teoria trascendente della scuola francese, si presentava come istrumento lo studio dei sistemi continui di curve disequivalenti.

La considerazione generale di sistemi siffatti risale ad una Nota \textsc{G.~Humbert} del 1893\Note{2}{s181R-2}{\textit{\Lang{french}{Sur une propriété d’une classe de surfaces algébriques.}} (Comptes rendus, 1893).}: l’autore dimostra che il possesso di un tale sistema di curve porta l’esistenza di integrali semplici di prima specie (integrali di Picard di differenziali totali) annessi alla superficie. Su questa Nota richiamava l’attenzione dei colleghi \textsc{C.~Segre} e poco dopo l’argomento diventava di studio per la scuola geometrica italiana. Già nel 1896 \textsc{Enriques} vi portava un contributo indiretto\Note{3}{s181R-3}{\textit{Un’osservazione relativa alla rappresentazione parametrica delle curve algebriche.} Rendic. Circolo mat. di Palermo, 1895\Sic{225}.} mostrando che «\,sopra una superficie una serie razionale di curve è sempre contenuta in un sistema lineare\,».

Nel 1899 \textsc{Enriques} inizia lo studio geometrico delle superficie contenenti sistemi continui $\{C\}$ di curve disequivalenti\Note{4}{s181R-4}{\textit{Una proprietà delle serie continue di curve appartenenti ad una superficie algebrica regolare.} Rendic. Circolo mat. di Palermo, 1899.}, stabilendo che esse sono irregolari. L’autore mostra che il sistema aggiunto \Pg{340}ad un sistema lineare $|C|$ contenuto in $\{C\}$ non può segare sopra una $C$ la serie canonica completa. Avendo egli comunicato, prima della pubblicazione, il risultato al \textsc{Castelnuovo}, questi gli rispondeva offrendo una seconda dimostrazione del teorema, ove si fa vedere che la serie caratteristica di $|C|$ è necessariamente deficiente. E nella Nota da lui pubblicata \textsc{Enriques}, riporta, dopo la propria, la dimostrazione del Collega.

Successivamente (nel 1901) \textsc{Enriques} stesso ---~avendo di mira di riconoscere il legame fra le superficie irregolari geometricamente definite ($p_g-p_a>0$) e quelle che posseggono integrali semplici di prima specie~--- dimostrava che «\,le superficie possedenti $q$ integrali semplici di prima specie con $2q$ periodi, contengono sistemi continui di curve disequivalenti\Note{1}{s182L-1}{\textit{\Lang{french}{Sur les surfaces algébriques admettant des intégrales de différentielles totales de prémière espèce.}} Annales de Toulouse (2), 3, pag.~77.}\,».

D’altra parte \textsc{Castelnuovo} riusciva a dimostrare che «\,una superficie di genere $p_g=0$ e $p_a<0$, contenente un sistema continuo di curve disequivalenti, possiede di conseguenza anche un fascio irrazionale di curve\,» (\S~11). Era una proprietà il cui significato dipendeva da ulteriori eventuali progressi della teoria, e \textsc{Castelnuovo} si limitava a comunicarla ad \textsc{Enriques}, che la renderà pubblica più tardi (1904), quando potrà dedurne che «\,ogni superficie con $p_g=0$ e $p_a<0$ possiede sempre un tal fascio irrazionale\,». \NP{} Frattanto, nel 1902, \textsc{F.~Severi}, da poco laureato nell’Università di Torino, per consiglio del suo maestro \textsc{C.~Segre}, veniva come assistente alla cattedra di geometria dell’Università di Bologna, allora tenuta dall’\textsc{Enriques}, allo scopo di entrare in più stretta relazione coi cultori della teoria delle superficie. \textsc{Enriques} attirava subito l’attenzione del giovane geometra sull’argomento dei sistemi continui, e in ispecie gli suggeriva lo studio di una particolare famiglia di superficie contenente sistemi siffatti, cioè delle superficie che rappresentano le coppie di punti di una curva, alle quali \textsc{Severi} dedicava appunto un lavoro, pubblicato nel 1903\Note{2}{s182L-2}{\textit{Sulle superficie che rappresentano le coppie di punti di una curva algebrica.} Atti della R. Accademia di Torino, Gennaio 1903. \NP{} Convien dire che, indipendentemente dal \textsc{Severi}, anche \textsc{M.~De Franchis} pubblicava, nel frattempo, uno studio \textit{Sulla varietà $\infty^2$ delle coppie di punti di due curve o di una curva algebrica.} Rendic. Circolo mat. di Palermo, 1903.}. \NP{} Lo studio delle superficie rappresentative delle coppie di punti d’una curva offriva esempi appropriati ad illuminare questioni d’ordine generale: ivi, in particolare, \textsc{Severi} incontrava il problema della base, che più tardi costituirà oggetto di qualcuno dei più \Pg{341}importanti suoi studi. Frattanto esso dava occasione all’introduzione del concetto più esteso della serie caratteristica.

L’idea era in germe nella dimostrazione che abbiam detto: \textsc{Castelnuovo} aveva comunicato ad \textsc{Enriques}, circa la deficienza della serie caratteristica di un $|C|$ contenuto in un $\{C\}$ di curve disequivalenti, perchè ivi si vede la serie deficiente di $|C|$ ampliarsi col limite della serie caratteristica di un sistema lineare infinitamente vicino. Ma più precisamente \textsc{Castelnuovo} rilevava in mamiera\Sic{226} esplicita questo concetto riferendosi alle superficie (iperellittiche) che rappresentano le coppie di punti di una curva $L$ di genere $2$; su tali superficie si ha un sistema continuo di curve $C$ di genere due, che è del grado due e contiene entro di sè le immagini delle serie di coppie di punti di $L$ con un punto fisso: orbene una curva $C$ di tale sistema è isolata, sicchè manca il sistema lineare che dovrebbe segare su di essa la serie caratteristica, la quale (per essere $p_g=1$ e la curva canonica d’ordine zero) sarebbe la $g_2^1$ canonica; ma sulla detta $C$ la $g_2^1$ stessa viene segata dalle curve di $\{C\}$ infinitamente vicine.

Il \textsc{Castelnuovo} avendo comunicato questa osservazione al \textsc{Severi}, questi fu tratto a svilupparla in generale, avvertendo anzitutto che la serie caratteristica di una $C$ può essere definita, indipendentemente dall’esistenza di un sistema lineare più ampio che contenga $C$, come differenza
\[ (C+D)\,C-DC, \] dove $|D|$ sia un sistema lineare ausiliario qualsiasi (tale che $|C+D|$ seghi su $C$ una serie completa). Infatti questa serie differenza è indipendente dalla scelta del sistema ausiliario $|D|$\Note{1}{s182R-1}{\textsc{Severi}, \textit{Osservazioni sui sistemi continui di curve appartenenti ad una superficie algebrica.} Atti della R. Accademia di Torino, Febbraio, 1904.}. Come si vede c’è qui l’interpretazione geometrica o funzionale del procedimento con cui \textsc{Enriques} aveva già definito il grado virtuale della curva $C$, riguardando appunto $|C|$ come differenza di due sistemi lineari di curve.

Definita in tal guisa la serie caratteristica di una curva $C$, indipendentemente dall’esistenza di un più ampio sistema lineare $|C|$, non vi è difficoltà a riconoscere che «\,se $C$ appartiene comunque ad un sistema continuo $\{C\}$, le curve di questo infinitamente vicine a $C$ segano su di essa gruppi della serie caratteristica\,». E quindi la dimostrazione dei teoremi di Enriques, che sopra abbiamo ricordato, si riduceva all’espressione più semplice.

Fino da quando si era riconosciuto che il possesso di un sistema continuo di curve disequivalenti porta la irregolarità della \Pg{342}superficie ($p_a<p_g$), si affacciava naturalmente la richiesta di invertire il teorema, stabilendo dunque che il possesso di sistemi continui siffatti costituisce la proprietà caratteristica delle superficie irregolari. Anzi tale richiesta assumeva una forma più precisa: infatti dei geometri che solo per forza di esempi si erano staccati dall’ipotesi implicitamente ammessa da \textsc{Noether} circa l’integrità della serie caratteristica dei sistemi lineari completi, dovevano domandarsi se non sarebbe invece completa la serie caratteristica di un più ampio sistema continuo. Ma il punto era di trovare un mezzo per discutere la questione; a tal uopo occorreva infatti un criterio che permettesse in qualche modo di contare le condizioni di spezzamento di una curva contenuta in un sistema lineare. \textsc{Enriques} (1904) trovò un criterio siffatto nel \textit{principio di degenerazione o di spezzamento}: se una curva irriducibile $C$, variando con continuità, venga a spezzarsi in due componenti, queste dovranno avere in comune almeno un punto di connessione, che non sia limite di un punto doppio variabile di $C$.

Sotto l’aspetto topologico c’è qui una verità evidente: perchè in forza della continuità la riemanniana di $C$, che è connessa, deve rimanere connessa in ogni passaggio al limite, conducente ad una $C$ spezzata\Note{1}{s183L-1}{Solo di recente è stata segnalata un’osservazione di \textsc{Noether} che precorre al detto principio. Nella memoria \textit{\Lang{ngerman}{Ueber die reductiblen algebraischen Curven}} (Acta Mathematica, 1896), questi, avendo svolto la teoria delle serie di gruppi di punti (segnate da sistemi lineari di curve o superficie) sopra una curva spezzata, piana o gobba, avverte che per le curve gobbe (!) la teoria non rientra in quella relativa alle curve irriducibili, se le componenti non abbiano almeno un punto comune. \NP{} Il principio di spezzamento, anzichè da un punto di vista topologico, può anche essere stabilito per via algebrico-geometrica. Cfr. p. es., \textsc{Enriques-Chisini}, Libro V, cap.~III, \S~36, vol.~III, pag.~405.}.

Coll’aiuto del principio di spezzamento \textsc{Enriques} credette di poter dimostrare che «\,i sistemi continui completi hanno la serie caratteristica completa\,»\Note{2}{s183L-2}{\textit{Sulla proprietà caratteristica delle superficie algebriche irregolari.} Rendic. Acc. di Bologna, dicembre 1904.} e così che un sistema lineare regolare non speciale (di caratteri $n$ e $\pi$), sopra una superficie d’irregolarità $q=p_g-p_a$, appartiene ad un sistema continuo di dimensione $p_g+n-\pi+1$, composto dunque di $\infty^q$ sistemi lineari disequivalenti. Egli è ricorso a tal uopo alla rappresentazione della superficie sopra un piano multiplo che ---~ai fini della dimostrazione stessa~--- non è affatto essenziale, tantochè il ragionamento si può ripetere in maniera sostanzialmente identica sopra la superficie medesima, come ha osservato \textsc{Severi}\Note{3}{s183L-3}{\textit{Intorno alla costruzione dei sistemi completi non lineari.} Rendic. Circolo mat. di Palermo, 1905.}.

\leavevmode \Pg{343}Conviene dir subito che il ragionamento di \textsc{Enriques} conteneva un errore, come viene spiegato negli sviluppi del \S~5: l’autore non si era accorto del punto critico che qui s’incontra e passa, senza accorgersene, da una proprietà differenziale ad una proprietà integrale. La difficoltà, ossia l’insufficienza del principio di spezzamento per $p_g>0$, è stata anche illustrata nel detto \S~5 rilevando che il vero significato di codesto principio consiste in ciò che «\,lo spezzamento della curva di un sistema lineare $|C+D|$ in due curve dell’ordine di $C$ e di $D$ con $m$ punti comuni importa (non più di) $m$ condizioni\,»; invece per $p_g>0$, occorre riconoscere che queste condizioni sono, in generale, soltanto $m-p_g$. Dimostrare che questo accade per le curve infinitamente vicine ad una curva spezzata $C+D$ del nostro sistema lineare significa appunto stabilire una proprietà differenziale che non si è autorizzati a prendere in un senso integrale. La deduzione riesce giusta soltanto per $p_g=0$ (e $p_a<0$), nel qual caso invero non fa d’uopo affatto di ricorrere alla considerazione della serie caratteristica.

Ma l’errore o la lacuna del ragionamento di \textsc{Enriques} non fu avvertito, per quindici anni, dai geometri, tantochè bisogna arrivare al 1921 per trovare la critica formulata da \textsc{Severi}; e a questa epoca il teorema fondamentale, concernente l’esistenza di serie $\infty^q$ di curve disequivalenti, era stato dimostrato, per altra via, con procedimento trascendente da \textsc{Poincaré} (1910)\Note{1}{s183R-1}{\textsc{H.~Poincarè}, \textit{\Lang{french}{Sur les courbes tracées sur les surfaces algébriques.}} Annales de l’Ecole Normale Sup., pag.~3 (27)\Sic{227}.}. Nel 1904 il ragionamento di \textsc{Enriques} pareva convalidato anche dall’esposizione che ne faceva lo stesso \textsc{Severi}, conservandone ---~come abbiamo accennato~--- lo schema essenziale\Note{2}{s183R-2}{Cfr. la citata memoria: \textit{Intorno alla costruzione dei sistemi completi non lineari che appartengono ad una superficie irregolare.} Rendic. del Circolo mat. di Palermo, 1905. \NP{} Più tardi nella Nota \textit{Nuovi contributi alla teoria dei sistemi continui di curve appartenenti ad una superficie algebrica} (Rendic. Lincei, 2 e 16 aprile 1916), al n.~1, \textsc{Severi} riesponeva la dimostrazione di \textsc{Enriques}, riprendendo anzi la forma originale (rappresentazione della superficie sul piano multiplo).}.

E pertanto il teorema, così accettato dai geometri, diveniva il punto di partenza di importanti sviluppi.

Questi procedono essenzialmente in due direzioni:

1) \textsc{Enriques} si attacca anzitutto alla classificazione delle superficie di genere $p_g=0$, e più tardi ai problemi più generali di classificazione delle superficie, che costituiranno l’argomento dei due capitoli seguenti X e XI. Fortunatamente questi sviluppi si \Pg{344}basano o si possono basare per la maggior parte sul teorema fondamentale ristretto.

Ciò è chiaro a priori per il Cap.~X relativo alle superficie di genere $p_g=0$, ma vale anche per i risultati sulle superficie di genere numerico $p_a<0$, che esponiamo nel Cap.~XI, dove tuttavia occorre modificare in qualche punto le dimostrazioni. Fanno eccezione i teoremi concernenti le superficie con $p_a=0$ e $p_g=1$: che codeste superficie non possono avere la curva canonica d’ordine zero, e che posseggono sempre un fascio di curve ellittiche. \NP{} 2) \textsc{Castelnuovo} e \textsc{Severi} si volgevano invece a sviluppare le conseguenze del teorema fondamentale in ordine alla teoria trascendente: dove si trattava di precisare dal punto di vista quantitativo il legame che il detto teorema poneva in luce fra le superficie irregolari e quelle possedenti integrali semplici di prima specie. In proposito abbiamo già accennato al primo tentativo da noi fatto per invertire l’osservazione di \textsc{Humbert}, cioè al teorema che le superficie possedenti $q$ integrali semplici di prima specie con $2q$ periodi contengono sistemi continui di curve disequivalenti e quindi sono irregolari. Questo teorema assumerebbe il più vasto significato ove la teoria trascendente di Picard permettesse a priori di conoscere che il numero dei detti integrali di prima specie, annessi ad una superficie qualunque, è sempre eguale alla metà del numero dei periodi.

In mancanza di ciò, già prima della Nota d’\textsc{Enriques} «\,Sulla proprietà caratteristica\Dots{}\,», \textsc{Severi} aveva investigato in altro modo la questione delle superficie possedenti integrali semplici di prima specie, dimostrando che «\,il possesso di integrali di seconda specie (e perciò di prima) porta che la serie caratteristica di un sistema lineare completo sia deficiente e quindi anche che la superficie sia irregolare\,»\Note{1}{s184L-1}{\textit{Sulle superficie algebriche che posseggono integrali di Picard della 2\textsuperscript{a} specie.} Rendic. Lincei, 1904. Cfr.~Math. Annalen, 1905.}. Sebbene questa dimostrazione valga a stabilire un fatto fondamentale e contenga un’analisi interessante relativa alle singolarità sulla curva polare dell’integrale, non sembra che essa possa venir completata fino a trovare il numero degli integrali di prima specie in funzione dell’irregolarità, senza l’aggiunta di qualche elemento essenziale\Note{2}{s184L-2}{L’analisi della questione conduce \textsc{Severi} ad un risultato \textit{Sulla differenza fra i numeri degli integrali di Picard della prima e della seconda specie appartenenti ad una superficie irregolare.} Atti R. Accad. Torino, 1905. Al medesimo risultato giungeva, col suo procedimento, \textsc{Picard} (Comptes, rendus, 1905): Cfr. il \textit{Traité} di \textsc{Picard} e \textsc{Simart}, II, pag.~417.}. \NP{} Invece la considerazione dei sistemi continui di $\infty^q$ curve \Pg{345}disequivalenti permette a \textsc{Castelnuovo}\Note{1}{s184R-1}{\textit{Sugli integrali semplici appartenenti ad una superficie irregolare.} Rendic. Lincei, Maggio-Giugno, 1905.} e a \textsc{Severi}\Note{2}{s184R-2}{\textit{Il teorema d’Abel sulle superficie algebriche.} Annali di Mat., agosto, 1905.}, indipendentemente l’uno dall’altro, di precisare sotto l’aspetto quantitativo l’osservazione di \textsc{Humbert}, dimostrando che «\,le superficie irregolari, di irregolarità $q=p_g-p_a$, posseggono proprio $q$ integrali semplici di prima specie, con $2q$ periodi\,». La dimostrazione di questo teorema capitale, cui non arriva la considerazione dell’equazione lineare di Fuchs adoperata da \textsc{Picard}, si vedrà poi svolta per altra via da \textsc{Poincaré}, nella memoria citata, in cui ritrova, come abbiam detto, anche l’esistenza di sistemi continui con $\infty^q$ curve disequivalenti.

Per la dimostrazione del teorema sugli integrali di cui si è detto innanzi, \textsc{Castelnuovo} introduce l’importante concetto di quella che egli ha chiamato la \textit{varietà di Picard} annessa ad una superficie irregolare (cfr.~\S~3). Questa nozione permette in generale di costruire il sistema continuo definito da una curva $C$, a partire da un altro qualunque sistema continuo $\{D\}$ appartenente alla superficie. \textsc{Enriques} ha osservato che la costruzione si può precisare, in base al teorema di Riemann-Roch, traendone che «\,un sistema lineare di curve di caratteri $n$, $\pi$ ed $i$, \textit{aritmeticamente effettivo}, cioè tale che $p_a+n-\pi+1-i\geq 0$, appartiene sempre ad una serie $\infty^q$ di sistemi lineari disequivalenti\,» (cfr.~\S~2). L’osservazione fu dall’autore comunicata al \textsc{Severi}, e poichè questi era riuscito proprio allora a semplificare notevolmente la dimostrazione del teorema di Riemann-Roch, a lui lasciava l’\textsc{Enriques} di pubblicarla\Note{3}{s184R-3}{\textsc{Severi}, \textit{Sul teorema di Riemann-Roch e sulle serie continue di curve appartenenti ad una superficie algebrica.} R. Accad. Torino, 1905.}.

Veniamo ora alla critica che ha scoperto il punto debole nella dimostrazione del teorema di Enriques sui sistemi continui. Abbiam detto che questa è stata mossa dal \textsc{Severi} nel 1921. Si trova in una serie di Note «\,Sulla teoria degli integrali semplici di prima specie appartenenti ad una superficie algebrica\,»\Note{4}{s184R-4}{Rendic. Lincei, 1921.}, in cui viene esposta, semplificandola in qualche punto, la dimostrazione di \textsc{Poincaré} del 1910, comprendente insieme l’esistenza dei sistemi continui e degli integrali di prima specie\Note{5}{s184R-5}{La dimostrazione di \textsc{Poincaré}, ulteriormente semplificata da \textsc{Lefschetz}, viene esposta da \textsc{O.~Zariski}, \textit{Algebraic Surfaces} (Berlino, Springer, 1935). Cfr.~VII, 4, 5 (pag.~128, 133).}. L’autore osserva che (grazie a \textsc{Poincaré}) almeno la parte essenziale del teorema (il teorema fondamentale come è enunciato qui nel \S~5) resta salvo. Più tardi si riprenderanno i tentativi per estendere questo teorema dimostrando \Pg{346}come sia sempre completa la serie caratteristica di un sistema continuo completo qualsiasi; ma di ciò più avanti (\S~7).

\textsc{Enriques}, in più Note del 1936-1937, su le «\,Curve infinitamente vicine sopra una superficie algebrica\,»\Note{1}{s185L-1}{Rendic. Lincei, aprile 1936 e Rendic. Seminario Matematico della R. Università di Roma, 1936.} e su «\,La proprietà caratteristica delle superficie algebriche irregolari e le curve infinitamente vicine\,»\Note{2}{s185L-2}{Rendic. Lincei, ottobre 1937.} ha tentato di colmare la lacuna segnalata nella dimostrazione del teorema fondamentale, cercando di provare che ad una curva $C$ (quando la serie caratteristica di $C$ abbia la deficienza $q=p_g-p_a$) sono infinitamente vicine, non solo $\infty^q$ curve disequivalenti nell’intorno del prim’ordine, sì anche curve successive a queste nell’intorno del secondo ordine ecc. L’idea fondamentale di tale dimostrazione (che già appare nelle «\,Lezioni\,» di \textsc{Enriques} e \textsc{Campedelli}), consiste in ciò che «\,sopra una varietà abeliana si definisce, con \textsc{Lie}, una trasformazione infinitesima generatrice di un gruppo $\infty^1$, a partire da due punti infinitamente vicini\,».

Così, in particolare, nella varietà di Jacobi costituita dai gruppi di $p$ punti di una curva del genere $p$, si riesce a definire una serie $\infty^1$ analitica di elementi (gruppi di punti) a partire da due gruppi infinitamente vicini. Questa costruzione si estende ai sistemi continui di curve disequivalenti su una superficie, quando si presupponga l’esistenza di un sistema i cui elementi formino la varietà (abeliana) di Picard. Le considerazioni sviluppate da \textsc{Enriques} mirano a giustificare tale costruzione, passando da curve infinitamente vicine nell’intorno del prim’ordine a curve nell’intorno di secondo ordine e così via, indipendentemente dal detto presupposto; anzi collo scopo di pervenire così a giustificarlo. Il punto di partenza è dunque che, vicino ad una curva spezzata $C+D$, vi sono, nell’intorno del primo ordine, curve $\bar{C}+\bar{D}$ spezzate in due componenti, una dell’ordine di $C$ e un’altra dell’ordine di $D$, aventi lo stesso numero $m$ di punti comuni. Qui, avverte l’autore, conviene anzitutto giustificare l’applicazione implicita che si fa del principio di spezzamento nell’infinitesimo; ma ciò non offre difficoltà, in quanto è dato riconoscere che, uscendo dalla superficie, si può costruire, nello spazio, una serie di curve spezzate che contiene $C+D$ e $\bar{C}+\bar{D}$. \NP{} Giustificata così la \textit{realtà} dello spezzamento per le curve infinitamente vicine, e quindi l’esistenza effettiva di una $\bar{C}$ disequivalente infinitamente vicina alla $C$, la costruzione di \textsc{Enriques} porge una serie di operazioni su $C+D$ e $\bar{C}+\bar{D}$, che viene a dipendere soltanto da $C$ e $\bar{C}$, e conduce appunto a prolungare nei successivi intorni di $C$ la serie di curve definita dalla $\bar{C}$.

\leavevmode \Pg{347}In occasione della Nota del 1937, questa dimostrazione fu contestata da \textsc{B.~Segre}.

Tuttavia \textsc{Enriques} (ribattendo le obiezioni del \textsc{Segre}) concedeva volentieri la preferenza ad un’altra dimostrazione basata semplicemente sul principio di continuità, che veniva proposta dal \textsc{Segre} stesso, salvo a discutere del suo buon fondamento: di questo interessante tentativo e degli sviluppi che esso ha ricevuto da parte di altri geometri, discorriamo espressamente nel seguente \S~7.

Soltanto dopo il fallimento del tentativo anzidetto abbiamo ripreso, com’è naturale, la dimostrazione criticata, che ---~con qualche precisazione e chiarimento~--- si è esposta nel precedente \S~5.

\Sec{sec.IX.7}{7}{Su diversi tentativi di dimostrazione e d’estensione del teorema fondamentale.}{Su diversi tentativi di dimostrazione e d’estensione del teorema fondamentale}

La dimostrazione del teorema fondamentale, che esprime la proprietà caratteristica delle superficie irregolari, è stata raggiunta in generale (per $p_g\geq 0$) mediante una considerazione di infinitesimi che supplisce ad un calcolo differenziale non eseguito. Considerazioni di tal natura, anche restando nel campo dell’analisi algebrica, sono d’ordine delicato e sollevano la diffidenza dei matematici che non hanno con esse sufficiente familiarità, o quanto meno lasciano l’impressione che si sia introdotto qualche elemento intuitivo, in contrasto colle esigenze del rigore logico.

Questa impressione era tanto più spiegabile di fronte a qualche passaggio un po’ rapido o meno giustificato delle Note citate: la cui esposizione\Note{1}{s185R-1}{In ispecie seguendo la via indicata nelle Note del 1936.} si è ripresa qui cercando di precisare e chiarire i punti più delicati. Per tali motivi appariva e può apparire ancora desiderabile di fornire altre dimostrazioni del teorema medesimo, che s’impongano a tutti, senza dubbi ed esitazioni.

Abbiamo già detto che una dimostrazione siffatta, coll’uso degli integrali appartenenti alla superficie, è stata data dal \textsc{poincaré} (1910), ed oggi si può vedere, per esempio, nell’esposizione, semplificata del \textsc{Lefschetz}, riferita da \textsc{Zariski}. Ma, nell’ambito della teoria algebrico-geometrica, merita speciale menzione il tentativo che abbiamo accennato essere stato intrapreso da \textsc{B.~Segre}\Note{2}{s185R-2}{\textit{Un teorema fondamentale della geometria sulle superficie algebriche e il principio di spezzamento.} Annali di Mat., 1938.}. \NP{} L’idea direttiva di questo autore si può esprimere come segue. Si consideri il sistema lineare $|E|=|C+D|$ che contiene la curva spezzata $E_0=C_0+D_0$, dotata di $m$ punti doppi che formano il gruppo $C_0D_0$; e s’impongano alle curve $E$, vicine ad $E_0$, $m-p_g$ \Pg{348}punti doppi (vicini ad $m-p_g$ punti del detto gruppo); si vuol dimostrare che le curve $\bar{E}$ così definite sono necessariamente spezzate in una curva dell’ordine di $C_0$ e in una curva dell’ordine di $D_0$: e a tal uopo conviene ridurre all’assurdo l’ipotesi che le dette $\bar{E}$ siano irriducibili. Perciò si costruisca su una $\bar{E}$ con $m-p_g$ punti doppi assegnati, la serie caratteristica $g$ del sistema continuo $\{\bar{E}\}$ resa completa, e si passi al limite per $\bar{E}\to E_0$; la serie $g$ ha la dimensione
\[ 2p_g+(n-\pi)+(\nu-\varrho)+1, \] ma, al limite, essa appare ridursi alla serie $g_c+g_d$ formata coi gruppi delle serie caratteristiche di $C_0$ e di $D_0$ (rese complete) cui si aggiungano $p_g$ punti fissi del gruppo $C_0D_0$ (i nuovi punti doppi acquistati dalla $E_0$ spezzata); orbene la dimensione della serie limite $g_c+g_d$ è
\[ 2p_g+(n-\pi)+(\nu-\varrho), \] di una unità inferiore a quella di $g$!

L’autore affermava che questa diminuzione della dimensione di una serie è assurda, contrastando al principio di continuità. Ma \textsc{Enriques}, avendo fatto per conto suo un tentativo analogo (nel caso più semplice $p_g=1$), si era arrestato di fronte ad un imbarazzante paradosso, ed esponeva quindi la difficoltà incontrata\Note{1}{s186L-1}{\textsc{Enriques}, \textit{Sulla proprietà caratteristica delle superficie algebriche irregolari.} Rendic. Lincei, Giugno, 1938.}. Si consideri, nel piano, il sistema delle curve $C_8$ d’ordine 8 con 15 punti doppi; fra queste $C_8$ vi sono le curve spezzate in due quartiche $C_4+\bar{C}_4$, che hanno comuni 15 punti $A_1\Dots A_{15}$ limiti dei punti doppi di $C_8$ e un altro sedicesimo punto $O$. Ora sopra una $C_8$ variabile, la serie canonica $g=g_{10}^5$ è segata dalle quintiche $C_5$ per i 15 punti doppi; al limite per $C_8\to C_4+\bar{C}_4$ la detta serie canonica si riduce alla serie composta dei gruppi delle due serie canoniche $g_4^2$ su $C_4$ e su $\bar{C}_4$, che viene segata dalle $C_5$ per $A_1\Dots A_{15}$, aventi di conseguenza il punto fisso comune $O$; così sembra che al limite la serie $g$ anzidetta si riduca ad una serie di dimensione inferiore. Nasce il dubbio che la conservazione della dimensione, che pareva conseguire dal principio di continuità, si trovi in difetto!

È merito del \textsc{Segre} di avere chiarito la difficoltà, spiegando il paradosso. Il principio di conservazione della dimensione d’una serie lineare consegue veramente da una esigenza di continuità che, spiegata in maniera esplicita, risulta irrefutabile; ma quando si cerca il limite della serie $g$, per $C_8\to C_4+\bar{C}_4$, bisogna considerare, non soltanto ciò che diviene la detta $g$ mentre una $C_5$ aggiunta a $C_8$ tende ad una $C_5$ generica per $A_1\Dots A_{15}$, bensì anche il limite di \Pg{349}essa in corrispondenza ad una variazione per cui $C_8$ e $C_5$ tendano insieme a due curve degeneri contenenti come parte $C_4$ (o $\bar{C}_4$), dove i gruppi sezioni di $C_8$ e $C_5$ diventano indeterminati. In altre parole: l’esempio paradossale mette in luce l’esigenza che nel passaggio al limite della serie $g$ si tenga conto dell’\textit{intero limite}!

B.~\textsc{Segre} spiega bene il valore di questa esigenza coll’esempio di un’iperbole che, variando, si riduca, al limite, alla coppia dei suoi asintoti: la $g_2^1$ segata sull’iperbole dalle rette per il centro, si riduce al punto fisso che è il centro, ma anche alle due simmetrie rispetto al centro stesso che si hanno sugli asintoti. In modo simile, nell’esempio di \textsc{Enriques}, tenuto conto che le curve $C_8$ passanti per $A_1\ldots A_{15}$ su $C_4$ non passano di conseguenza per $O$, il limite della $g=g_{10}^5$ viene dato da due serie di dimensione 5 che si ottengono associando gruppi di $C_4$ e di $\bar{C}_4$: per dire soltanto di una di queste serie, essa si costruisce associando ai gruppi canonici di $\bar{C}_4$ i gruppi di una $G_6^3$\Sic{228} su $C_4$, che non ha più il punto fisso $O$, ma si definisce ponendo $g_6^3=g_4^2+2O$. \NP{} Spiegato così l’imbarazzante paradosso, B.~\textsc{Segre} riconosceva nella propria dimostrazione del teorema fondamentale una lacuna, e si accingeva a colmarla colla ricerca di un criterio atto a determinare il limite dell’intersezione di due curve, che, variando su una superficie, vengano ad acquistare una parte comune. A questo criterio infinitesimale egli accennava in una Nota «\,\Lang{french}{Sur un théorème fondamental de géométrie sur les surfaces algébriques}\,» del 9 gennaio 1939\Note{1}{s186R-1}{\textit{Comptes-rendus}, 9 Janvier 1939.}, cui si accompagnava un’altra Nota di \textsc{Enriques}\Note{2}{s186R-2}{\textit{\Lang{french}{Sur la propriété caractéristique des surfaces algébriques irrégulières.}} Comptes-rendus, 3 Janvier 1939.} che con piacere salutava il successo del Collega.

Frattanto B.~\textsc{Segre} lasciava l’Italia e non consta che sia uscita fino ad ora una sua pubblicazione più diffusa sull’argomento.

Successivamente il \textsc{Severi} in una memoria dell’Accademia d’Italia\Note{3}{s186R-3}{\textit{La teoria generale dei sistemi continui di curve sopra una superficie algebrica.} Memorie dell’Accademia d’Italia, vol.~XIX, 1941}, offre una revisione critica dell’intera teoria dei sistemi continui di curve sopra le superficie algebriche. Disgraziatamente questa esposizione è affetta da alcuni errori che, in parte, sono stati segnalati da \textsc{Enriques} in una Nota «\,Sui sistemi continui di curve appartenenti ad una superficie algebrica\,», e che qui occorre riprendere in esame. \NP{} Per soddisfare all’esigenza dimostrativa che si riferisce al ragionamento del \textsc{Segre}, come si è spiegato innanzi, il \textsc{Severi} riprende da questi ---~in una forma alquanto modificata~--- un \Pg{350}lemma di geometria differenziale, da cui dovrebbe risultare che la serie caratteristica $g$ del sistema continuo $\{\bar{E}\}$ su $\bar{E}$ (resa completa), passando al limite per $\bar{E}\to E_0=C_0+D_0$, avrebbe necessariamente come punti fissi i $p_g$ punti $P$ del gruppo $C_0D_0$ che non sono limiti degli $m-p_g$ punti doppi di $\bar{E}$, e ciò in qualunque modo sia fatto il passaggio al limite, anche quando le curve secanti su $\bar{E}$ la $g$ tendano a contenere come parte la $C_0$, di guisa che il $\mathit{lim}\,g$ risulti indeterminato. Il lemma di Segre-Severi che permetterebbe di dedurre questa conclusione, esprime una proprietà di geometria differenziale, per cui i detti punti $P$ sarebbero limiti di punti appartenenti a gruppi della serie $G$\Sic{229}. Questa proprietà differenziale discenderebbe a sua volta da quella, riconosciuta da \textsc{Enriques} nella dimostrazione originale del teorema fondamentale, che «\,le curve infinitamente vicine alla $C_0$ segano su di essa, la serie caratteristica completa\,»; in tal guisa sarebbe colmata la lacuna nella dimostrazione di quel teorema.

Ora \textsc{Enriques}, che già aveva trovato qualche difficoltà a ricostruire il criterio infinitesimale del \textsc{Segre} sulle indicazioni fornitegli dall’A., non riuscì a comprendere questo passaggio e perciò dichiarò il detto lemma «\,oscuro e non convincente\,»\Note{1}{s187L-1}{Commentarii Mathematici Helvetici: entrata in redazione il 20 Marzo 1942.}. Ma credette che si potesse tuttavia riuscire allo scopo facendo segare la serie $\bar{g}$ sulla $\bar{E}$ variabile da curve che si mantengono irriducibili nel passaggio al limite di cui è questione.

In ciò egli s’ingannava e \textsc{Severi} ha giustamente denunziato il suo errore\Note{2}{s187L-2}{\textit{Intorno ai sistemi continui di curve sopra una superficie algebrica.} Commentarii Mathematici Helvetici (30 Novembre 1942). A questo articolo la direzione dei Commentari non consentì ad \textsc{Enriques} di rispondere, e perciò questi non potè allora nè riconoscere il proprio errore, nè dichiarare gli errori in cui, da parte sua, il suo critico era caduto.}. Senonchè il riconoscimento di questo getta un dubbio su tutta la dimostrazione proposta da \textsc{Segre} e \textsc{Severi}. Non si tratta soltanto di correggere il lemma denunciato nella Memoria di \textsc{Severi}, come ha fatto l’A. stesso\Note{3}{s187L-3}{Nota presentata alla R. Acc. d’Italia, 16 Gennaio 1942.} in seguito ad un esempio di \textsc{Bompiani}; ma piuttosto di chiedersi se una proprietà differenziale quale viene espressa nel lemma anzidetto valga veramente ad escludere che il limite di $g$ possa dare origine su $C_0$ ad una serie senza punti fissi. Chi approfondisca l’analisi della questione si persuaderà agevolmente che questo dubbio non può essere eliminato, anzi che c’è qui una radicale insufficienza del lemma, cioè che «\,questo lemma di Segre-Severi non risponde allo scopo per cui viene introdotto\,». Non insistiamo su ciò, avendo ragione di ritenere che il \textsc{Severi} stesso abbia ormai riconosciuto l’insufficienza del suo \Pg{351}ragionamento. Ad ogni modo conviene avere accennato qui ad una idea, che ---~se non oggi~--- potrebbe avere domani un’applicazione fruttuosa.

Abbiamo accennato che il \textsc{Severi} (e prima di lui B.~\textsc{Segre}) ha tentato di estendere il teorema fondamentale sulle superficie irregolari, stabilendo che, sopra una superficie qualsiasi «\,la serie caratteristica di un sistema continuo irriducibile senza punti multipli (comunque speciale o sovrabbondante) è sempre completa\,».

Comunque oggi l’A. ha riconosciuto, traverso esempii, che il risultato più esteso che aveva in vista patisce qualche eccezione\Note{1}{s187R-1}{Ed anche patisce eccezione \textit{l’unicità} del sistema continuo cui appartiene una curva irriducibile, che l’A. aveva creduto di dimostrare colle considerazioni svolte a fine di pag.~378 e al principio di pag.~379 nella memoria su \textit{La teoria generale ecc.}, del 1941.}.

Ma si restringa quanto occorre la scelta dei sistemi continui di curve irriducibili $\{C\}$, in guisa che la proprietà sussista \textit{per ipotesi}: e sia dunque $\{C\}$ un sistema continuo $\infty^{d+1}$ che abbia su una $C$ la serie caratteristica completa di dimensione $d$; conviene precisare diverse circostanze che possono presentarsi.

Il sistema $\{C\}$ conterrà un’infinità di sistemi lineari di curve disequivalenti, se $d+1$ superi la dimensione del sistema lineare completo $|C|$, cioè se questo sistema di dimensione
\[ r=p_a+n-\pi+1-i+\omega \qquad (\text{con }\omega\geq0) \] abbia la serie caratteristica deficiente, di deficienza
\[ q-\varepsilon \qquad (q=p_g-p_a). \]

Ora giova distinguere i \textit{casi elementari} abnormi, che, colle loro combinazioni, danno luogo a tutti i casi possibili. A priori può accadere:

1) che il sistema $|C|$ sia regolare e speciale d’indice di specialità $i$:
\[ 0<i<p_g, \] colle notazioni precedenti:
\[ \omega=\varepsilon=0; \]

2) che $|C|$ sia non speciale e sovrabbondante, di sovrabbondanza $\omega>0$, mentre la sua serie caratteristica abbia la deficienza massima $q=p_g-p_a$: $i=0$, $\varepsilon=0$.

3) che $|C|$ sia non speciale e sovrabbondante di sovrabbondanza $\omega=\varepsilon$, per avere serie caratteristica di deficienza $q-\varepsilon$: $i=0$, $\varepsilon>0$.

\leavevmode \Pg{352}Nel \textit{caso} 1) (ammesso possibile) la dimensione di $|C|$ vale
\[ r=p_a+n-\pi+1-i, \] e quella di $\{C\}$ è $r+q$, quindi \textit{il sistema continuo è formato di $\infty^q$ sistemi lineari} (in generale) \textit{collo stesso indice di specialità $i$.}

Nel \textit{caso} 2) la dimensione di $|C|$ essendo $r=p_a+n-\pi+1+\omega$, quella di $\{C\}$ risulta ancora $r+q$, quindi $\{C\}$ \textit{è formato di $\infty^q$ sistemi lineari colla medesima sovrabbondanza.} \NP{} Ma nel \textit{caso} 3), la dimensione di $|C|$ essendo $r=p_a+n-\pi+1+\varepsilon$, quella di $\{C\}$ risulta $r+q-\varepsilon$, e non si può dire a priori se, per esempio, $\{C\}$ \textit{sia formato di $\infty^q$ sistemi lineari regolari aventi generalmente la dimensione $r-\varepsilon$, fra cui si trovi il $|C|$ sovrabbondante di dimensione $r$, ovvero da una serie $\infty^{q-\varepsilon}$ di sistemi lineari tutti colla medesima sovrabbondanza $\omega=\varepsilon$.} \NP{} Abbiamo così nominato soltanto i due casi estremi fra quelli che nell’ipotesi 3) appariscono a priori possibili. La possibilità effettiva che si presentino queste diverse ipotesi, e in particolare la prima (che un errore assai riposto aveva condotto a negare) è stata riconosciuta nella citata Nota critica di \textsc{Enriques}\Note{1}{s188L-1}{Commentarii Mathematici Helvetici, 20 Marzo 1942.}, ove trovasi approfondito lo studio dell’esempio che qui viene brevemente accennato.

Si consideri la superficie rigata $F_5$ del 5\textsuperscript{o} ordine che ha una retta tripla e una retta doppia: la $F_5$ ha il genere geometrico $p_g=0$, il genere numerico $p_a=-p=-2$ e l’irregolarità $q=2$.

Sopra $F_5$ il sistema $|C|$ delle sezioni piane è sovrabbondante di sovrabbondanza $\varepsilon=1$, avendo il grado $n=5$, il genere $\pi=2$, e la dimensione $r=p_a+n-\pi+1+\varepsilon=3$, mentre la deficienza della serie caratteristica è $q-\varepsilon=1$.

Il sistema lineare $|C|$ è contenuto in un sistema continuo $\{C\}$ di dimensione 4, e si può vedere che questo è formato non già di $\infty^1$ sistemi lineari $\infty^3$, bensì di $\infty^2$ sistemi lineari regolari $\infty^2$, fra cui si trova il detto $|C|$ di dimensione 3. Per verificare tale asserzione si sommerà al sistema $|C|$ una coppia di generatrici $a\ b$ e mercè il sistema lineare così ottenuto (che è $\infty^6$) si costruirà una superficie $F_9$ d’ordine 9, rigata normale nello spazio $S_6$, di cui la $F_5$ appare come proiezione da una coppia di generatrici incidenti $a'\ b'$. La $F_9$ ha un punto doppio $O$ nel punto d’incrocio di $a'$ e $b'$, ma non possiede una linea doppia; perciò non vi sono per essa infinite coppie di generatrici incidenti, e così gli $\infty^2$ sistemi lineari costituenti $\{C\}$ cioè i sistemi segati su $F_9$ dagli iperpiani per una coppia di generatrici, sono, in generale, di dimensione 2, \Qed{c. d. d.}

\leavevmode \Pg{353}D’altra parte si può indicare su $F_9$ un sistema continuo $\{L\}$ formato di $\infty^1$ sistemi lineari sovrabbondanti, tutti di dimensione $3\ (=2+1)$: tale è il sistema continuo segato dagli iperpiani passanti per il punto doppio $O$ e per una generatrice della rigata. E conviene avvertire che questo esempio deve ritenersi rientrare nel caso 3), e non nel caso 2), perchè la serie caratteristica di $\{L\}$, è una serie non speciale $g_5^3$.

\textit{Osservazione.} -- Gli $\infty^1$ sistemi lineari $|L|$ formanti $\{L\}$, sono ---~sulla rigata $F_5$~--- i residui delle generatrici rispetto al sistema lineare $\infty^5$
\[ |C+a+b-A-B|, \] che ha due punti base, $A$ e $B$, rispettivamente su $a$ e $b$, i quali costituiscono una coppia neutra per il sistema
\[ |C+a+b|. \]

Ora, se si cambiano $a$ e $b$ in altre due generatrici $\bar{a}$ e $\bar{b}$, la coppia $A\ B$ non sarà più neutra per $|C+\bar{a}+\bar{b}|$, e quindi la sottrazione di una generatrice da questi sistemi lineari condurrà ad $\infty^2$ sistemi lineari $|\bar{L}|=|C+\bar{a}+\bar{b}-A-B|$.

I due sistemi, $\{L\}$ formato di $\infty^1$ sistemi lineari ed $\{\bar{L}\}$ formato di $\infty^2$ sistemi lineari, sono distinti, cioè $\{L\}+\{\bar{L}\}$ è riducibile in due varietà $\infty^4$ come sistema di curve, ed invece dovrà ritenersi irriducibile come varietà $\infty^2$ di sistemi lineari $|\bar{L}|$ che contiene entro di sè la varietà $\infty^1$ degli $|L|$. Si esprime questa circostanza dicendo che il detto sistema $\{L\}$ è \textit{esorbitante}. Il fenomeno della esorbitanza (di un sistema lineare o di una serie continua di sistemi lineari) è stato osservato da \textsc{Rosenblatt} e \textsc{Albanese} e poi da \textsc{Severi}\Note{1}{s188R-1}{\textit{Nuovi contributi ecc.} Lincei, 1916.}.

Altri esempi di sistemi esorbitanti sono dati dal sistema delle sezioni piane d’un cono, affatto generale, d’ordine $n\geq3$.

Per $n=3$ il sistema lineare $\infty^3$ delle sezioni piane è contenuto nella serie degli $\infty^1$ sistemi lineari ($\infty^2$) formati dalle terne di generatrici del cono, cui va sommato l’intorno del vertice.

Per $n=4$ il sistema lineare $\infty^3$ delle sezioni piane del cono è contenuto nella serie degli $\infty^3$ sistemi lineari ($\infty^1$) formati dalle quaterne di generatrici del cono, cui va sommato l’intorno del vertice.

Per $n\geq5$ il sistema lineare $\infty^3$ delle sezioni piane del cono è contenuto nella serie degli $\infty^n$ sistemi lineari ($\infty^0$) formati dai gruppi di $n$ generatrici del cono, cui si sommi sempre l’intorno del vertice.

\Opens{354}%
\Sec{sec.IX.8}{8}{Il sistema paracanonico.}{Il sistema paracanonico}

Secondo il teorema fondamentale (\S~4\Sic{230}) e la condizione numerica del \S~2, il sistema canonico $|K|$ di una superficie $f$, di genere numerico $p_a\geq0$ e di genere geometrico $p_g>p_a$, sarà sempre contenuto in un sistema continuo $\infty^q$ ($q=p_g-p_a$) di sistemi lineari distinti, di dimensione
\[ r\geq p_a+p^{(1)}-1-p^{(1)}+1=p_a \]

Si è creduto di poter precisare la dimensione di questo \textit{sistema paracanonico} $\{K\}$, determinando la deficienza della serie caratteristica del sistema canonico $|K|$, almeno nell’ipotesi che \textit{le curve canoniche pure sieno irriducibili}, e senza punti multipli, di genere $p^{(1)}>1$\Note{1}{s189L-1}{\textsc{Enriques}, \textit{\Lang{french}{Des courbes paracanoniques appartenant à une surface algébrique irrégulière.}} Soc. Royale des Sciences de Liège (19 Ottobre, 1939).}.

La detta deficienza sarebbe $q=p_g-p_a$ e quindi il sistema paracanonico (ammettendo che abbia su una $K$ la serie caratteristica completa) avrebbe la dimensione $2p_g-p_a-1$. Ma la \textit{deduzione} è \textit{erronea}\Note{2}{s189L-2}{Pare che cada sostanzialmente nel medesimo errore anche la dimostrazione dello stesso teorema che viene offerta da \textsc{Severi} nella citata memoria su \textit{La teoria generale dei sistemi continui ecc}, del 1941.} siccome si riconosce riprendendo il ragionamento dell’A. e mettendo in luce un’obiezione d’ordine delicato che viene ad infirmarlo.

A tal uopo si assuma sulla superficie $F$ un sistema lineare regolare e non speciale $|C|$, di grado $n$ e genere $\pi$, il cui aggiunto $|C'| = |C+K|$ avrà la dimensione \[ p_a+\pi-1 \] e segherà su una $C$ una serie canonica deficiente, di dimensione \[ \pi-1-q. \]

Indicando con $G=CK$ il gruppo di $2\pi-2-n$ punti comuni ad una $C$ e ad una $K$, si vuol calcolare il numero delle condizioni che il $G$ offre alle curve di $|C'|$ che debbono contenerlo. E per ciò si assume che le $C'$ contenenti $G$ seghino su $C$ la serie caratteristica di $|C|$ resa completa, ossia la serie caratteristica $g$ di $\{C\}$, segata sulla detta $C$ dalle $\bar{C}$ (in generale disequivalenti) ad essa infinitamente vicine. L’assunzione si vorrebbe giustificare dicendo che, fra le curve residue di una $\bar{C}$ rispetto a $|C'|$, vi sarebbe almeno una curva $\bar{K}$ vicina a $K$, sicchè $C+K$ e $\bar{C}+\bar{K}$ determinerebbero un \Pg{355}fascio di curve $C'$ per $G$, passanti per un gruppo di $g$ arbitrariamente dato.

Ma qui appunto sta l’errore! Se i sistemi lineari paracanonici hanno una dimensione inferiore a quella, $p_g-1$, del sistema canonico $|K|$, un sistema paracanonico $|\bar{K}|$ vicino a $K$ non possiede una curva $\bar{K}$ vicina ad una $K$ qualsiasi: il limite di un $|\bar{K}|$ è un sistema lineare minore, contenuto in quest’ultimo.

Abbiamo spiegato l’errore che infirma il ragionamento precedente, da cui seguirebbe la deficienza della serie canonica\Sic{231} di $|K|$ essere $q=p_g-p_a$. Ora si può vedere da effettivi esempi che la conclusione stessa è lungi dall’essere verificata. Anzi sembra \textit{probabile} che «\,sopra una superficie d’irregolarità $q=p_g-p_a>1$, ($p_a\geq0$) con curve canoniche $K$ irriducibili, senza punti multipli, \textit{gli $\infty^q$ sistemi lineari paracanonici siano, in generale, regolari} e quindi il sistema continuo $\{K\}$ sia $\infty^{p_g}$: la \textit{serie} caratteristica di $|K|$, (almeno se questo sistema non è esorbitante) avrebbe quindi la \textit{deficienza} 1\,».

Vediamo come ciò si verifichi per la superficie rappresentativa delle coppie di punti d’una quartica $L$ di genere $q=3$.

Questa superficie $F$ ha il genere geometrico $p_g=3$ e il genere numerico $p_a=0$\Note{1}{s189R-1}{Cfr.~F.~\textsc{Severi}, \textit{Sulle superficie che rappresentano le coppie di punti di una curva algebrica.} Atti R. Acc. di Torino, 25 Gennaio 1903.}: le curve canoniche di $F$ sono date dalla serie delle coppie di punti di $L$ estratte dalle quaterne delle $g_4^1$ speciali, e perciò sono $\infty^2$; invece le curve paracanoniche sono date dalle serie di coppie di punti estratte dalle quaterne delle $g_4^1$ non speciali, e perciò formano un sistema continuo $\infty^3$, costituito di $\infty^3$ curve disequivalenti, entro cui si trova il sistema sovrabbondante $|K|$.

Si può verificare facilmente che i sistemi paracanonici $|K|$ sono, in generale, di dimensione $p_a=0$ e non $>0$; altrimenti la serie caratteristica $g_6^x$ di $\{K\}$ su una $K$ (di genere $p^{(1)}=7$) avrebbe la dimensione
\[ x\geq3, \] mentre una curva di genere superiore a 4, non iperellittica, quale è la $K$, non può contenere una $g_6^3$.

Ciò che si è dimostrato per la superficie rappresentativa delle coppie di punti d’una quartica $L$ di genere $q=3$, sembra estendersi alle superficie $F$ rappresentative delle coppie di punti d’una curva $L$ di genere $q=4,\,5\ldots$.

Per $q=4$, la $L$ venendo realizzata da una sestica di $S_3$, le curve canoniche $K$ di $F$ saranno date dalle rigate intersezioni della congruenza delle corde di $L$ coi complessi lineari di $S_3$ e perciò si avrà
\[ p_g=6; \] \Pg{356}invece si avranno curve paracanoniche $\bar{K}$ di $F$ in corrispondenza alle serie delle coppie di punti di $L$ estratte dalle sue $g_6^1$ non speciali. Se, come crediamo, si verifichi che alle $g_6^1$ di una $g_6^2$ non speciale rispondono le curve $\bar{K}$ d’un sistema lineare $|\bar{K}|$ completo, il sistema continuo paracanonico $\{\bar{K}\}$ di $F$ avrà la dimensione
\[ p_g=p_g-p_a+p_a=4+2=6 \] contenendo in sè $\infty^4$ sistemi lineari regolari di dimensione
\[ p_a=2. \]

Però il sistema canonico $\infty^5$ non sarà contenuto in codesto sistema paracanonico totale $\{\bar{K}\}$, ma dovrà essere \textit{esorbitante}, perchè la rigata delle corde di $L$ che appartengono ad un complesso lineare speciale\Sic{232} non può essere limite di una rigata le cui generatrici congiungano le coppie di una $g_6^1$ (non speciale) della $L$ stessa.

Anche per $q=5$, la $L$ essendo realizzata in $S_4$ da una curva d’ordine 8 (base di una rete di quadriche) sembra che la superficie $F$, rappresentativa delle coppie di punti di $L$, possegga un sistema paracanonico $\{K\}$ formato di $\infty^q=\infty^5$ sistemi lineari regolari di dimensione
\[ p_a=5 \qquad (p_g=10), \] se si verifichi che le $g_8^1$ estratte da $g_8^3$ non speciali formino un sistema (non lineare) contenuto in un sistema lineare $\infty^5$ completo.

Gli esempi citati, di cui occorre approfondire lo studio, suggeriscono diversi problemi intorno alle superficie irregolari, in ispecie «\,se il sistema paracanonico $\{K\}$ di una superficie con $p_a\geq0$ e $p_g>p_a$, abbia la dimensione $p_g$ e consti, in generale, di $\infty^{p_g-p_a}$ sistemi lineari regolari $\infty^{p_a}$\,».

Ma almeno il caso in cui il genere lineare assoluto $p^{(1)}=1$, e quindi le curve canoniche, per $p_g>2$, sono riducibili, componendosi colle curve ellittiche d’un fascio, dà luogo ad una eccezione.

In questo caso si ha da fare con superficie $F$ di irregolarità $q=p_g-p_a$, possedenti un fascio di curve ellittiche di genere $q$; infatti si può provare che il sistema continuo $\{C\}$, a cui appartiene una qualunque curva $C$, sega sulle $k$ (componenti delle curve canoniche $K$) una serie di gruppi equivalenti: se così non fosse si troverebbe oltre il fascio $|k|$ un secondo fascio ellittico di curve e si dedurrebbe che le $k$ sono curve di modulo costante e che $p_a=-1$ (cfr.~Cap.~X). \NP{} Ciò posto, se $p_a>0$, le curve canoniche di $F$ si comporranno di $p_g-1>q-1$ curve $k$, formanti entro il fascio una serie non speciale: i sistemi paracanonici saranno dunque egualmente di dimensione $p_g-1$, dando luogo ad un sistema continuo sovrabbondante di dimensione \[ 2p_g-p_a-1. \]

\leavevmode \Pg{357}Invece, per $p_a=0$, il sistema canonico $|K|$ sarà il sistema lineare $\infty^{p_g-1}$ formato dalle $2q-2=2p_g-2$ curve dei gruppi canonici entro il fascio $|k|$, ed i sistemi lineari paracanonici avranno la dimensione $p_g-2$, dando luogo ad un sistema continuo $\{K\}$ di dimensione
\[ 2p_g-p_a-2. \]

\textit{Osservazione.} -- Qui conviene aggiungere che per $p^{(1)}=1$ e $p_a=0$, non si presenta il caso di superficie irregolari (di genere $p_g=1$) con curva canonica pura d’ordine zero. Infatti \textit{per una superficie $F$ di genere $p_g=1$ con curva canonica d’ordine zero, non si può avere $p_a=0$}\Note{1}{s190R-1}{Cfr.~\textsc{Enriques}, \textit{Intorno alle superficie algebriche di genere lineare $p^{(1)}=1$.} Rendic. Accademia Bologna, 9 dicembre 1906 (n.~1).}. Giacchè un sistema lineare $|C|=|C'|$ di genere $\pi$ e grado $n=2\pi-2$, sopra la $F$, darebbe luogo ad una serie continua $\infty^1$ di sistemi lineari di dimensione $\pi-1$, e uno di questi diversi da $|C|$ e non contenente $|C|$, dovrebbe segare sopra una $C$ una serie non speciale di grado $2\pi-2$ e di dimensione $\pi-1$.

\Sec{sec.IX.9}{9}{Digressione sulle varietà abeliane.}{Digressione sulle varietà abeliane}

Dicesi varietà abeliana (di rango 1) a $q$ dimensioni, $V_q$, una varietà (algebrica) che ammette una rappresentazione parametrica mediante funzioni (abeliane, cioè) $2q$ volte periodiche di $q$ variabili indipendenti. rappresentazione univoca nel prismatoide dei periodi: se queste funzioni, come si suppone, non sono degeneri, la $V_q$ ammette un gruppo $\infty^q$ di trasformazioni permutabili semplicemente transitivo, senza eccezione: vuol dire che dati due punti (semplici) \textit{qualunque} di $V_q$, esiste \textit{una} trasformazione birazionale di $V_q$ che muta il primo punto nel secondo. Il più semplice esempio di varietà abeliana è la varietà dei gruppi di $p(=q)$ punti, $G_p$, di una curva $C$ di genere $p$, ossia la \textit{varietà di Jacobi} corrispondente alla curva\Note{2}{s190R-2}{Cfr., p. es., \textsc{Enriques-Chisini}, \textit{Lezioni}, Libro VI, cap.~III, \S~36. vol.~IV, pag.~223.}. \NP{} Questa $V_p$ ammette un gruppo misto semplicemente transitivo di trasformazioni birazionali in sè stessa che viene generato dalle $\infty^p$ trasformazioni involutorie di seconda specie definite dalle $g_{2p}^p$ appartenenti alla curva e dalle $\infty^p$ trasformazioni permutabili di prima specie, costituenti un gruppo continuo $\Gamma_p$, definite come prodotti di un numero pari di trasformazioni di seconda specie. La detta varietà di Jacobi, $V_p$, contiene una \textit{varietà eccezionale}, $V_{p-1}$, corrispondente alla serie dei gruppi $G_p$ speciali sopra la curva; tale $V_{p-1}$ viene trasformata in una $V_{p-2}$ di dimensione $p-2$ dalle \Pg{358}trasformazioni di prima o di seconda specie, per esempio dalla involuzione fra gruppi $G_p$ definita su $C$ da una $g^p_{2p}$\Note{1}{s191L-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}, Libro VI, cap.~II, \S~27 (vol.~IV, pag.~143).}.

Quando fra i $p$ integrali indipendenti di prima specie della curva $C$ di genere $p$ ve ne sono $q<p$ (linearmente indipendenti) riducibili con $2q$ periodi, entro la $V_p$ di Jacobi che corrisponde alla curva si trova una schiera $\infty^{p-q}$ di varietà abeliane $V_q$ costituenti un sistema d’imprimitività per il $\Gamma_p$, ciascuna ammettente un gruppo algebrico $\infty^q$ semplicemente transitivo di trasformazioni birazionali in sè ed anche, per il teorema di Picard-Poincaré, una schiera analoga $\infty^q$ di varietà abeliane $V_{p-q}$\Note{2}{s191L-2}{Cfr. p. es., \textsc{Enriques-Chisini}, \textit{Lezioni}, Libro VI. Interpretazione geometrica di Castelnuovo. Cap.~III, 4, 38 (vol.~IV, pag.~234).}.

\textit{Varietà abeliane} $V_q$ di questo tipo, contenute imprimitivamente entro una $V_p$ di Jacobi, sono le \textit{varietà di Picard} annesse a superficie algebriche irregolari\Note{3}{s191L-3}{Cfr.~\textsc{R. Torelli}, \textit{Sulle serie algebriche semplicemente infinite di gruppi di punti appartenenti a una curva algebrica}, Rend. Circ. Mat. di Palermo, t.~XXXVII, 1914 (\S~II, n.~11).}: infatti, sopra una superficie $F$ irregolare, di irregolarità $q$, le curve disequivalenti di un sistema continuo $\infty^q$ segano, sopra una curva di genere $p$ ($>q$) una serie formata di $\infty^q$ gruppi di punti disequivalenti o di $\infty^q$ serie lineari, che costituisce appunto una varietà abeliana $V_q$ entro la $V_p$ di Jacobi corrispondente alla curva.

La precedente osservazione è di portata generale perchè si dimostra\Note{4}{s191L-4}{Cfr.~\textsc{G.~Castelnuovo - F.~Enriques}, \textit{\Lang{french}{Sur les intégrales simples\Dots}}, Ann. de l’école normale sup., s. 3, t.~XXIII,, 1906.}, ma con procedimenti trascendenti, che ogni varietà abeliana (di rango $1$) è una varietà di Picard annessa ad una qualche superficie algebrica irregolare; di modo che si può subito enunciare il teorema di \textsc{Torelli}: \textit{Esistono sempre varietà jacobiane contenenti imprimitivamente una data varietà abeliana.} \NP{} Se però non si vuole far ricorso al risultato, ottenuto per via trascendente, di \textsc{Castelnuovo-Enriques}, si possono svolgere le considerazioni seguenti che portano ad un teorema meno preciso di quello di \textsc{Torelli}, ma sufficiente per i successivi sviluppi della nostra esposizione.

Ponendoci dal punto di vista geometrico più generale \textit{definiremo} come \textit{varietà abeliana} a $q$ dimensioni $V_q$, una $V_q$ che possegga un \textit{gruppo $\infty^q$ $\Gamma$ di trasformazioni birazionali in sè, semplicemente transitivo senza eccezione}, tale dunque che esista \textit{una} trasformazione non degenere di $\Gamma$ in cui si corrispondono \textit{due punti} (semplici) \textit{qualunque di $V_q$}.

\leavevmode \Pg{359}La proprietà del gruppo $\Gamma$, di essere semplicemente transitivo senza eccezione sulla $V_q$, porta di conseguenza che: \textit{non esiste sulla $V_q$ alcun sistema lineare di dimensione $>0$ di varietà $V_{q-1}$, che sia trasformato transitivamente in sè stesso da $\infty^r$ ($r>0$) trasformazioni di $\Gamma$.} In altre parole: una varietà $V_{q-1}$ su $V_q$, la quale non sia trasformata in sè stessa da un sottogruppo continuo del $\Gamma$, non può essere trasformata dal $\Gamma$ nelle varietà di un sistema lineare $\lvert V_{q-1}\rvert$.

Si abbia, sulla varietà abeliana $V_q$, un sistema lineare $\lvert V_{q-1}\rvert$ di varietà (irriducibili), di dimensione $r>0$, che sia trasformato transitivamente in sè stesso da un sottogruppo $\infty^r$ (algebrico) del $\Gamma$. Si può rappresentare il $\lvert V_{q-1}\rvert$ mercè uno spazio lineare $S_r$, in cui vien dato un gruppo continuo transitivo $\infty^r$ di omografie. Ora, entro questo gruppo, si troverà un sottogruppo continuo $\Gamma'$, di dimensione $h\geq1$, che lascia invariata una retta $a$ di $S_r$, permutandone i punti in $\infty^1$ modi. Quindi si avrà nel $\Gamma$ di $V_q$ un sottogruppo $\Gamma_h$ di dimensione $h$, che scambia fra loro in $\infty^1$ modi le varietà $\overline{V}_{q-1}$ di un fascio lineare entro $\lvert V_{q-1}\rvert$ e porta un punto generico di una $\overline{V}_{q-1}$ nei punti di una $\overline{V}_h$ formata da $\infty^1\overline{V}_{h-1}$ appartenenti alle $\overline{V}_{q-1}$ del detto fascio. Ma in questo fascio c’è (almeno) una $\overline{V}_{q-1}$ invariante per il $\Gamma_h$ (che risponde ad un punto unito sulla retta unita $a$ di $S_r$) e quindi la $\overline{V}_h$ dovrà contenere una $\overline{V}_{h-1}$ invariante per il $\Gamma_h$: associando due punti di questa $\overline{V}_{h-1}$ si avranno non una, ma $\infty^1$ trasformazioni del $\Gamma_h$ e così si contraddice al supposto che il $\Gamma$ di $V_q$ sia semplicemente transitivo senza eccezioni.

Dunque sulla $V_q$ non si hanno sistemi lineari $\lvert V_{q-1}\rvert$ invarianti per un sottogruppo continuo di trasformazioni del $\Gamma$, ma si possono avere $\lvert V_{q-1}\rvert$ invarianti per un gruppo finito, sottogruppo del $\Gamma$ stesso.

Ora, sopra la $V_q$ si può scegliere una varietà $V_{q-1}$, a $q-1$ dimensioni, che non sia trasformata in sè stessa da alcuna trasformazione (non identica) del gruppo $\Gamma$. Infatti, essendo la $V_q$ proiettivamente realizzata in un conveniente spazio $S_r$, una sezione iperpiana generica di essa non verrà certo mutata in sè da alcuna trasformazione del $\Gamma$.

Ciò posto la serie $\infty^q$ delle trasformate della detta $V_{q-1}$, diciamo $\{V_{q-1}\}$, costituirà un ente algebrico identico al gruppo $\Gamma$ e perciò anche alla varietà $V_q$. In generale nella detta serie potrà trovarsi un numero finito $s$ di $V_{q-1}$ equivalenti a quella da cui siamo partiti. Quindi segando le $V_{q-1}$ della detta serie con una curva algebrica generica tracciata su $V_q$, si otterrà una serie comprendente $\infty^q$ gruppi di punti disequivalenti, che si lascia rappresentare con una varietà abeliana $W_q$ (contenuta nella varietà di Picard della data $V_q$), la quale, per $s=1$, riesce identica alla schiera $\{V_{q-1}\}$ e alla stessa $V_q$. Invece se $s>1$ la schiera indicata, e la $V_q$, vengono \Pg{360}rappresentate sopra la $W_q$ multipla secondo il numero $s$, giacchè ad $sV_{q-1}$ equivalenti risponderà un solo punto di $W_q$. Riferendoci a questo secondo caso, $s>1$, fra la $W_q$ e la $V_q$ si avrà dunque una corrispondenza $(1,s)$, per effetto della quale viene definita su $V_q$ una involuzione d’ordine $s$, $I'$, invariante per le trasformazioni di $\Gamma$ e perciò priva di punti doppi, il cui luogo darebbe origine ad eccezione per la semplice transitività di $\Gamma$.

In conclusione: \textit{una varietà abeliana $V_q$ si può sempre rappresentare sopra un’altra varietà abeliana, $W_q$, semplice o multipla senza punti di diramazione, che sia contenuta imprimitivamente nella varietà di Jacobi corrispondente ad una curva di genere $p(\geq q)$.}

Viceversa: \textit{ogni varietà $V_q$ irriducibile, che si lasci rappresentare sopra una varietà abeliana $W_q$, semplice o multipla senza punti di diramazione, contenuta imprimitivamente in una varietà di Jacobi, è essa stessa una varietà abeliana.}

Per dimostrare questo teorema si consideri la corrispondenza $(s,s)$, in cui ad un gruppo $(A,B\,\Dots)$ dell’involuzione $I'$ risponde un altro gruppo di punti coniugati $(A',B'\,\Dots)$; corrispondenza definita dalla trasformazione del gruppo abeliano di $W_q$ che porta uno nell’altro i punti omologhi di essa: $\overline{A}$ e $\overline{A}'$. Si tratta di dimostrare che codesta corrispondenza $(s,s)$ si scinde in $s$ trasformazioni birazionali, e così, per esempio, che il punto $A'$ dipende da $A$, non solo algebricamente, ma anche univocamente, e quindi razionalmente. A tal fine faremo variare per continuità il punto $A$ su $V_q$ descrivendo un ciclo chiuso $\gamma$, e riconosceremo che $A'$ si muove pure, per continuità, descrivendo del pari un ciclo chiuso e perciò non può scambiarsi p. es. con $B'$, ma deve tornare immancabilmente in $A'$. \NP{} Se il ciclo descritto da $A$ è un ciclo $\gamma$ nullo, la nostra asserzione è ovvia, poichè esso non può contenere entro di sè alcun punto di diramazione della corrispondenza $(s,s)$, essendo l’involuzione $I_s$ priva di punti doppi. Ma la cosa si può provare anche per un ciclo $\gamma$ non nullo, sopra lo spazio riemanniano che risponde alla varietà $V_q$. E la prova risulta da un’esigenza di continuità, ove si tenga conto che la corrispondenza $(A\,A')$ fra il ciclo $\gamma$ e il cammino $\gamma'$ descritto senza ambiguità dal punto omologo $A'$ è suscettibile di variare con continuità fino a ridursi all’identità ove si faccia variare $A'$ fino a coincidere con $A$, e al limite il cammino $\gamma'$ supposto aperto, non può ridursi ad un cammino chiuso, i punti coniugati nell’involuzione $I_s$ restando sempre distinti.

Risulta così che la varietà $V_q$ possiede un gruppo semplicemente transitivo di trasformazioni birazionali in sè, essendovi appunto \textit{una} trasformazione di essa che porta un punto $A$ in un altro punto $A'$. In particolare vi sarà una trasformazione birazionale che porta un punto $A$ in un punto $B$ coniugato ad esso nell’involuzione $I_s$, \Pg{361}e così la detta involuzione sarà generata da un gruppo finito di $s$ trasformazioni: $G_s$. \NP{} Ora delle trasformazioni birazionali $(A\,A')$ che abbiamo trovato su $V_q$ (e che rispondono alle trasformazioni permutabili della varietà $s$-pla $W_q$) non si può dire, a priori, che sono permutabili. Siccome esse trasformano in sè l’involuzione generata dal gruppo $G_s$, i cui gruppi di punti rispondono ai punti della $W_q$, si può dire soltanto che la trasformata di una di esse, $\Pi$, per mezzo di un’altra $T$,
\[ T\Pi T^{-1}=\Pi' \] differisce da $\Pi$ per una trasformazione ciclica $\Omega$ del $G_s$:
\[ \Pi'=\Pi\Omega. \]

Però la $\Omega$ deve restare immutata quando la $T$ varia nel gruppo continuo $\Gamma$ che contiene l’identità, e perciò
\[ \Omega=1. \]

Si deduce dunque che la $V_q$ possiede un gruppo $\infty^q$ semplicemente transitivo di trasformazioni permutabili in sè, ossia è una varietà abeliana.

\textit{Nota.} -- La teoria trascendente delle varietà abeliane $V_q$ risulta dai classici lavori di \textsc{Jacobi}, \textsc{Riemann} e poi di \textsc{Poincarè}, \textsc{Picard}; per le superficie (iperellittiche) ---~caso $q=2$~--- lo studio è stato approfondito da \textsc{G.~Humbert} e poi anche dalla scuola italiana.

\Sec{sec.IX.10}{10}{Segue: il genere delle varietà abeliane.}{Segue: il genere delle varietà abeliane}

Vogliamo completare le cose dette intorno alle varietà abeliane, valutandone il genere (geometrico, principale).

Incominceremo dalle varietà di Jacobi, dimostrando che: \textit{La varietà di Jacobi, $V_p=J_p$, corrispondente a una curva di genere $p$, ha il genere uno.}

Proveremo che sulla $J_q$ delle $q$-ple di punti di una curva $C$ di genere $p$ ($q\leq p$) la varietà $K$ delle $q$-ple tolte dai singoli gruppi di una $g^{q-1}_{2p-2}$ contenuta nella serie canonica di $C$, è una varietà canonica. Si prenda dapprima $q=2$ ($p\geq2$). Sulla superficie $J_2$ delle coppie (non ordinate) dei punti della curva $C$, si avranno $\infty^1$ curve $M$ irriducibili e birazionalmente identiche alla $C$, ognuna delle quali risponde alla serie delle coppie con un punto fisso; sicchè le $M$ costituiscono, sulla superficie, un sistema d’indice due. \NP{} Prendiamo una $g^1_{2p-2}$ contenuta nella serie canonica di $C$ e sia $K$ la curva immagine delle coppie tolte da codesta serie $\infty^1$; \Pg{362}determiniamo le intersezioni di $K$ con una curva $M$. A tal uopo si consideri la $M$ che risponde alla serie delle coppie con un punto fisso $A$ (punto generico di $C$) e sia
\[ A,\quad A_1,\quad A_2\quad \Dots\quad A_{2p-3} \] il gruppo della $g^1_{2p-2}$ che contiene $A$. I punti corrispondenti alle coppie
\[ (A\,A)\,(A\,A_1)\,\Dots\,(A\,A_{2p-3}) \] appartengono alla $M$ e ne costituiscono un gruppo canonico, e d’altra parte tutti questi punti, all’infuori del primo $(A\,A)$, appartengono anche alla $K$. Ora il gruppo di questi punti, comuni a $K$ ed $M$, è residuo della serie caratteristica di $M$ rispetto alla sua serie canonica. Infatti si consideri, accanto alla $M$, la curva $M'$ rappresentativa delle coppie di $C$ che hanno comune un altro punto $B$: le $M$ e $M'$ s’intersecano nel punto omologo alla coppia $(A\,B)$, e questo tende al punto $(A\,A)$ quando $B$ si avvicini infinitamente ad $A$, sicchè $(A\,A)$ costituirà un gruppo della serie caratteristica sulla curva $M$. Ora, poichè la $K$ sega sopra ogni curva del sistema $M$ un gruppo residuo della serie caratteristica, per il \textit{terzo criterio d’equivalenza} (cfr.~Cap.~III, \S~13) la $K$ stessa sarà una curva canonica della $J_q\Sic{233}$, \Qed{c. d. d.}

Dopo aver così dimostrato il nostro teorema per $q=2$, lo dimostreremo per $q=3$ e così successivamente per induzione completa. Infatti, supposto vero il teorema per la varietà dei gruppi di $q-1$ punti di $C$ ($q\leq p$) si riconosce vero anche per la $J_q$ delle $q$-ple.

A tal uopo si consideri sulla $J_q$ la serie delle $\infty^1$ varietà $M_{q-1}$, irriducibili e birazionalmente identiche, ognuna delle quali rappresenta le $q$-ple con un punto fisso: questa serie è d’indice $q$. Sia $K_{q-1}$ la varietà delle $q$-ple tolte dai singoli gruppi di una $g^{q-1}_{2p-2}$ contenuta nella serie canonica di $C$, e determiniamo l’intersezione della $K_{q-1}$ colla $M_{q-1}$. Sia $g^{q-2}_{2p-3}$ la serie residua del punto $A$ rispetto alla serie considerata. Aggiungendo ai gruppi di $q-1$ punti estratti dai gruppi della $g^{q-2}_{2p-3}$ il punto fisso $A$, si ottiene una varietà $K_{q-2}$ che è comune alla $M_{q-1}$ rispondente al punto $A$ e alla $M_{q-1}\Sic{234}$ immagine della $g^{q-1}_{2p-2}$. Ora se, sulla $M_{q-1}$, alla $K_{q-2}$ sommiamo la varietà $M_{q-2}$ delle $(q-1)$-ple aventi il punto fisso $A$ (cioè la varietà dei gruppi di $q$ punti, dei quali fa parte due volte il punto $A$) si otterrà una varietà \textit{canonica} (impura) della $M_{q-1}$; e ciò per il teorema ipoteticamente assunto come base della nostra induzione, perchè la detta varietà risponde alla serie dei gruppi di $q-1$ punti estratti dai singoli gruppi della serie
\[ g^{q-2}_{2p-3}+A, \] serie col punto fisso $A$, contenuta nella serie canonica di $C$.

\leavevmode \Pg{363}Dunque la $K_{q-1}$ sega sulla $M_{q-2}\Sic{235}$ una varietà residua di una varietà canonica rispetto alla $M_{q-2}$; quindi per il terzo criterio di equivalenza (che facilmente si estende dal caso delle curve a quello delle varietà a qualsiasi dimensione) basterà provare che la $M_{q-2}$ costituisce una varietà del sistema caratteristico della $M_{q-1}$. Ed invero la $M_{q-1}$ relativa al punto fisso $A$ e la $M'_{q-1}$ relativa al punto fisso $B$, hanno in comune la varietà $\overline{M}_{q-2}$ delle $q$-ple con i due punti fissi $A$ e $B$, e quando $B$ tende ad $A$, la $M'_{q-1}$ diviene infinitamente vicina alla $M_{q-1}$ e la $\overline{M}_{q-2}$ tende appunto alla $M_{q-2}$. \NP{} Così essendo stabilito il teorema enunciato, si faccia $p=q$; avremo: \textit{sulla varietà di Jacobi $J_p$, rappresentativa dei gruppi di $p$ punti di una curva di genere $p$, la varietà $K_{p-1}$ delle $p$-ple speciali è una varietà canonica} (a priori impura). Ma essa è precisamente una \textit{varietà eccezionale}, che si lascia trasformare in una varietà di dimensione $p-2$ sulla varietà, birazionalmente identica alla $J_p$, rappresentativa dei gruppi di $p$ punti disequivalenti della curva $C$ di genere $p$. Si ottiene d’altronde questa trasformazione usufruendo della corrispondenza involutoria che intercede, su $C$, fra i gruppi di $p$ punti residui di una $g^p_{2p}$.

Pertanto ne segue che la \textit{varietà di Jacobi $J_p$ ha il genere uno.}

Il teorema stabilito per le varietà di Jacobi $J_p=V_p$ si estende ora, facilmente, alle varietà abeliane più generali, e basterà indicarne in breve la dimostrazione. Anzitutto, riferendoci ad una $V_q$ semplice contenuta imprimitivamente in una $V_p$ ($q<p$), questa $V_q$ farà parte di una schiera di varietà della stessa dimensione, schiera d’indice uno; e quindi la varietà canonica (impura) della $V_p$ segherà su ciascuna di tali $V_q$ \textit{una} varietà canonica. In secondo luogo il teorema si estende ancora al caso di una $V_q$ che venga rappresentata sopra una varietà $W_q$ multipla, contenuta in $V_p$, senza varietà di diramazione (cfr.~\S~9). Infatti la trasformazione $(1,s)$ che fa passare da $W_q$ a $V_q$ muta la varietà canonica di $W_q$ in una varietà canonica di $V_q$\Note{1}{s193R-1}{Teorema di Painlevé-Castelnuovo stabilito per $q=1$ in \textsc{Enriques-Chisini}, \textit{Lezioni}. Libro V, cap.~I, \S~9 (vol.~III, pag.~72). Per $q=2$ cfr. il Cap.~V, \S~7 di questo trattato. Il teorema si estende senza difficoltà per tutti i valori di $q$.}.

In conclusione possiamo enunciare che: \textit{Le varietà abeliane $V_q$ ($q\geq1$) sono sempre di genere uno, e con varietà canonica pura d’ordine zero.}

\textit{Notizia.} -- La valutazione del genere delle varietà di Jacobi $V_p$, e in generale delle varietà abeliane, riesce immediata sotto l’aspetto trascendente, poichè si costruisce subito un integrale $p$-plo di prima specie annesso a $V_p$. La dimostrazione geometrica del \Pg{364}teorema che abbiamo sopra esposta, è stata data dal \textsc{Severi} in una Nota del 1911\Note{1}{s194L-1}{\textit{Sulle superficie e varietà algebriche irregolari di genere geometrico nullo.} R. Acc. Lincei, 1911.}.

Un’altra dimostrazione geometrica dello stesso teorema è stata indicata da \textsc{B.~Segre}\Note{2}{s194L-2}{\textit{Determinazione di certi gruppi covarianti di due o più serie lineari.} Rendic. Circolo Mat. Palermo, 1932.} e consiste nel mostrare che le serie lineari $g^{p-1}_{2p}$ contenute in una serie $g^p_{2p}$ sopra una curva $C$ di genere $p$, hanno per immagini sulla corrispondente varietà di Jacobi, le varietà $V_{p-1}$ di un sistema lineare il cui sistema caratteristico, sommato all’intersezione coll’immagine della varietà dei gruppi speciali, costituisce il sistema canonico su una $V_{p-1}$. Ci limiteremo a spiegare la cosa nel caso più semplice $p=2$, avvertendo che l’estensione del ragionamento per $p>2$ riesce invero meno semplice di quanto si potrebbe desiderare. \NP{} Consideriamo dunque una curva $C$ di genere $p=2$, e sopra di essa una serie lineare generica $g^2_4$: le $g^1_4$ contenute in questa serie danno luogo, sopra la superficie di Jacobi $V_2$, alle curve $L$ di una rete, priva di curve fondamentali, che avranno un’intersezione variabile $A$ colla curva eccezionale $V_1$ immagine della $g^1_2$ canonica di $C$, o un punto base $B=V_0$ nel punto trasformato di essa mercè l’involuzione definita dalla detta $g^2_4$. Le curve canoniche $K$ di $V_2$ sono definite, a priori, sulla superficie, dalla proprietà di segare su una generica $L$ gruppi residui della serie caratteristica di $\lvert L\rvert$, aumentata dalla intersezione $A$ della $L$ colla curva eccezionale $V_1$ o del punto base $B$ (trasformato della $V_1$).

Si tratta dunque di dimostrare che la serie $A+B+g^2_6$ su una $L$ è contenuta (totalmente) nella serie canonica $g^4_8$. E la tesi deriva in sostanza dalla interpretazione geometrica della formula di Zeuthen che lega le due serie canoniche delle curve $C$ e $L$ in corrispondenza $(2,3)$\Note{3}{s194L-3}{Questo passaggio riesce assai semplice (per $p=2$) ove s’introduca la curva ausiliaria $M$ che rappresenta le coppie di punti di $L$ complementari rispetto ad una $g^1_4$, contenuta nella $g^2_4$.}.

Così dunque la rete delle curve $L$ su $V_2$, o meglio su una trasformata di questa senza curve eccezionali, risulta essere di genere $\pi=5$, di grado effettivo $6$ e di grado virtuale $n=8$, ($=2\pi-2$), avendo due punti base semplici, con serie caratteristica canonica. Il possesso di una tal rete $\lvert L\rvert$, senza curve fondamentali proprie, porta appunto che la $V_2$ sia una superficie di genere $p_g=1$ con curva canonica d’ordine zero, \Qed{c. d. d.}

\Opens{365}%
\par\begingroup\linespread{0.98}\selectfont
\Sec{sec.IX.11}{11}{Fascio irrazionale sopra le superficie di genere geometrico nullo.}{Fascio irrazionale sopra le superficie di genere geometrico nullo}

Dalla circostanza che una varietà abeliana $V_q$ di dimensione $q\geq2$ ha il genere geometrico eguale ad uno, si deduce che «\,\textit{ogni superficie $F$ non eccezionale appartenente ad una varietà abeliana $V_q$, ha il genere geometrico $p_g>0$}\,».

Per $q=2$ la cosa è evidente, la $F$ coincidendo con $V_2$. Per provare in generale il teorema occorre osservare che per $q>2$ «\,la $F$ su $V_q$ fa parte di un sistema continuo di superficie analoghe, di dimensione $q-2$ almeno\,».

Infatti, applicando alla $F$ le $\infty^q$ trasformazioni del gruppo $\Gamma$ della $V_q$ si avranno, in generale, $\infty^q$ superficie analoghe ad $F$: fa eccezione il caso in cui la $F$ ammetta una serie continua di trasformazioni in sè; ma, in ogni modo (per la semplice transitività del gruppo $\Gamma$) le trasformazioni della $F$ saranno al più $\infty^2$, e quindi si avranno almeno $\infty^{q-2}$ superficie trasformate di $F$.

Ciò posto la proprietà di $F$ di essere di genere geometrico non nullo (come abbiamo enunciato) è una conseguenza della proprietà generale che: Sopra una varietà $V_q$ di dimensione $q$, la quale abbia il genere geometrico $P>0$, ogni superficie $F$ che appartenga ad una schiera continua di dimensione $q-2$ almeno, ha il genere $p_g>0$.

Dimostriamo questa proposizione riferendoci dapprima al caso $q=3$, e poi al caso $q=4$, ecc.

Supposto $q=3$, la superficie canonica che esiste per ipotesi sulla $V_q$ (anche se costituita da una sola superficie d’ordine zero) interseca la $F$ lungo una curva che appartiene al sistema residuo della serie del sistema caratteristico di $F$ rispetto al suo sistema canonico\Note{1}{s194R-1}{Cfr.~VIII, \S~9.}; ciò basta per provare l’esistenza di quest’ultimo, cioè che il genere di $F$ vale $p_g>0$.

Se $q=4$, le superficie $F$, che sono almeno $\infty^2$, si possono distribuire in almeno $\infty^1$ sistemi continui semplicemente infiniti, che dan luogo dunque ad una serie $\infty^1$ almeno di varietà $V_3$: ora, per essere il genere di $V_4$ maggior di zero, una varietà canonica di $V_4$ segherà su ciascuna delle suddette $V_3$ superficie speciali, residue del sistema caratteristico di $V_3$, rispetto al sistema canonico, e quindi codeste $V_3$ saranno di genere $P>0$. Da ciò segue che le $\infty^1$ superficie che le costituiscono sono pure di genere $p_g>0$. \NP{} Con procedimento analogo, passando da $q$ a $q+1$, si prova la cosa per una varietà $V_q$ di dimensione qualunque.

Il teorema stabilito che le superficie appartenenti ad una varietà abeliana sono di genere $p_g>0$, ci permette ora di precisare, per le \Pg{366}superficie di genere $p_g=0$, la proprietà caratteristica delle superficie irregolari, dimostrando che: \textit{Le superficie di genere $p_g=0$, irregolari, posseggono un fascio irrazionale di genere $-p_a=p$ di curve. Viceversa: ogni superficie irregolare di genere $p_a\Sic{236}=0$, che possegga un fascio irrazionale di genere $p$ ($>0$), è una superficie irregolare di genere numerico $-p$.} \NP{} Sia $F$ una superficie irregolare e ---~senza fare per ora alcuna ipotesi circa i valori dei suoi caratteri~--- si consideri sopra di essa un sistema continuo semplicemente infinito di curve $\{C\}$, \textit{d’indice} $i>2$, che possiamo supporre \textit{semplice}, cioè tale che le $i$ curve $C$ passanti per un punto generico della superficie non abbiano di conseguenza a comune altri punti.

Si indichi con
\[ C_i=\Sigma C \] la curva somma delle $i$ curve di $\{C\}$ che escono da un punto della superficie $F$.

Si possono presentare tre casi:

\textit{a}) le $\infty^2$ curve $C_i$ sono tutte equivalenti sopra la superficie $F$;

\textit{b}) le dette $C_i$ si distribuiscono in $\infty^1$ sistemi semplicemente infiniti di curve equivalenti;

\textit{c}) le $C_i$ sono tutte disequivalenti fra loro, ovvero ciascuna di esse riesce equivalente ad un numero finito, $s\geq1$, di curve.

Ora proveremo che \textit{nel caso a) tutte le curve $C$ sono equivalenti fra loro, cioè la serie $\{C\}$ è contenuta in un sistema lineare.}

A tal uopo basta provare che le $\infty^1$ curve $C$ segano una serie di gruppi equivalenti sopra una qualsiasi curva $M$ tracciata sopra $F$, e invocare, per esempio, il primo criterio d’equivalenza. Invero la proprietà affermata per la serie segata sulla curva $M$ deriva da un noto criterio d’equivalenza di Severi-Castelnuovo relativo alla serie $\infty^1$ di gruppi di punti appartenenti ad una curva\Note{1}{s195L-1}{Cfr.~III, 13. Vedi pure \textsc{Enriques-Chisini}, \textit{Lezioni}. Libro V, cap.~IV, \S~42 (vol.~III, pag.~483).}. \NP{} In secondo luogo proveremo che \textit{nel caso b) si può costruire sopra la superficie $F$ un fascio irrazionale di curve.}

Infatti si faccia muovere su $F$ un punto $A$ per modo che le curve $C_i$ uscenti da esso si mantengano equivalenti; siccome la condizione imposta è algebrica, il punto $A$ descriverà una curva algebrica $K$, ed è chiaro che le curve $K$ così definite su $F$, non potendo segarsi a due a due, dovranno formare un fascio (privo di punti base semplici per la superficie). Supponendo, per semplicità di discorso, che le $K$ siano irriducibili (chè altrimenti basterebbe considerare al \Pg{367}posto delle $K$ le loro componenti irriducibili), dimostreremo ora che il fascio $(K)$ è irrazionale.

Invero, la stessa considerazione fatta innanzi mostra che le curve $C$ di $\{C\}$ debbono segare, sopra una qualunque $K$, $\infty^1$ gruppi di punti equivalenti. Quindi, per il \textit{secondo criterio d’equivalenza}\Note{1}{s195R-1}{Cfr.~III, 13.}, le $C$ saranno equivalenti a meno di curve del fascio $(K)$, cioè ---~designando con $C$ e $C_0$ due curve qualsiansi di $\{C\}$~--- si avrà
\[ C+\Sigma K=C_0+\Sigma'K, \] dove le due sommatorie $\Sigma$ e $\Sigma'$ contengono uno stesso numero di addendi. Di conseguenza, se le curve $C$ non sono tutte equivalenti, il fascio $(K)$ non può essere lineare, chè altrimenti sommando e sottraendo uno stesso numero di curve $K$ si passerebbe da una $C$ ad una $C_0$ equivalente.

A questo ragionamento, fondato sul secondo criterio d’equivalenza, si può muovere un’obiezione, nell’ipotesi che il fascio $(K)$ contenga delle curve spezzate, come
\[ K=K_1+K_2\qquad \text{e}\qquad \overline{K}=\overline{K}_1+\overline{K}_2; \] giacchè allora potrebbe aversi, per esempio,
\[ C_0=C+K_1-\overline{K}_1+\Dots \] \NP{} Ma il dubbio che qui si solleva viene eliminato dalla considerazione che le curve $C_0$ e $C$ appartengono ad un medesimo sistema continuo $\{C\}$ e al variare di $C_0$ in $\{C\}$ le componenti delle $K$ spezzate, essendo in numero finito, rimangono fisse; di qui, riducendo per continuità la $C_0$ alla $C$, risulta necessariamente
\[ C_0\to C,\qquad K_1=\overline{K}_1. \] \NP{} Infine, ponendosi nel \textit{caso c)}, si prova subito che dev’essere il \textit{genere della superficie $p_g\geq1$.} Rappresentando infatti le curve di $\{C\}$ con i punti di una curva $L$, le $\infty^2$ curve $C_i$ definiscono sulla $L$ stessa una serie $\gamma_i$ che si può considerare come una varietà doppiamente infinita, semplice o multipla, contenuta nella varietà di Jacobi che corrisponde alla curva $L$, rappresentando le serie lineari disequivalenti della $L$ stessa. \NP{} La discussione precedente conduce a riconoscere che, per una superficie $F$ di genere $p_g=0$, irregolare, ogni serie $\{C\}$ d’indice $i$, costituita di curve non equivalenti, che si scelga sopra di essa, dà luogo al caso \textit{b)}, sicchè si trova sulla superficie un fascio irrazionale di curve $K$.

\leavevmode \Pg{368}Si riconosce quindi che il genere di $(K)$ eguaglia il genere numerico mutato di segno: $p=-p_a$. Perchè, se fosse $p<-p_a$, in forza del secondo criterio d’equivalenza, si riuscirebbe a costruire su $F$ una serie $\{C\}$ di curve non equivalenti, secanti su ciascuna $K$ gruppi di punti non equivalenti, e quindi (avverandosi il caso $b$), un secondo fascio irrazionale di curve; ma il possesso di due fasci irrazionali su $F$, $(K)$ e $(M)$, porterebbe che questa superficie debba avere il genere geometrico $p_g>0$: la cosa appare evidente se i due fasci sono formati di curve unisecantisi\Note{1}{s196L-1}{Infatti si ottiene una curva canonica di $F$ sommando alle curve di $(M)$ che passano per i punti di un gruppo canonico di una $K$ le curve di $(K)$ che passano per i punti di un gruppo canonico di una $M$.}; mentre il caso che le curve dei due fasci si seghino in un certo numero $s>1$ di punti, conduce a rappresentare la $F$ sopra una superficie multipla ($s$-pla) con due fasci di curve unisecantisi, donde risulta, a fortiori\Note{2}{s196L-2}{Cfr.~V, 7.}, che il suo genere $p_g>0$. \NP{} In conclusione la proprietà caratteristica delle superficie irregolari di genere $p_g=0$, che importa il possesso di un fascio irrazionale di genere $p=-p_a$, viene dimostrata, secondo l’enunciato precedente. \NP{} \textit{Notizia.} -- Il teorema che concerne l’esistenza di un fascio irrazionale sopra le superficie irregolari di genere $p_g=0$, è stato enunciato da \textsc{Enriques}, come conseguenza della proprietà caratteristica delle superficie irregolari, e ciò nella sua citata nota dei Rendic. dell’Accademia di Bologna nel 1904. Invero, fino dal 1900 il \textsc{Castelnuovo} aveva avuto luogo di osservare e comunicare al collega che «\,dall’esistenza di un sistema continuo di curve disequivalenti sopra una superficie di genere $p_g=0$, si deduce l’esistenza di un fascio irrazionale\,». Questa proprietà, che l’\textsc{Enriques} richiama nella sua Nota ricordandone l’autore, era giustificata per via trascendente, come segue.

Sia $\{C\}$ un sistema continuo $\infty^1$ di curve non equivalenti, sopra la superficie $F$ di genere $p_g=0$. Allora, come fu rilevato per la prima volta da G.~\textsc{Humbert}\Sic{237}\Note{1}{s196L-3}{Comptes rendus, 1893; Journal del\Sic{238} Math., s. 4, t.~X, 1894.}, si costruiscono su $F$ degli integrali semplici (di differenziali totali) di prima specie, sommando i valori che gli integrali abeliani di prima specie pertinenti alla serie $\{C\}$ assumono in corrispondenza alle $i\ (>1)$ curve $C$ uscenti da uno stesso punto $A$ di $F$. E questi integrali semplici $I_1\,I_2\,\ldots.$ saranno necessariamente funzioni l’uno dell’altro, altrimenti~--- come è stato \Pg{369}indicato da \textsc{Noether}\Note{1}{s196R-1}{\textit{\Lang{ngerman}{Ueber die totalen algebraischen differentialausdrücke.}} Math. Annalen, Bd.~29, 1887. Confr. \textsc{Picard} et \textsc{Simart}, op. c., vol.~I, Cap.~V, \S\ 15.} -- si dedurrebbe l’esistenza di un integrale doppio di prima specie, e quindi $p_g>0$.

Ciò posto il \textsc{Castelnuovo} osserva che le linee $I=\mathrm{cost.}$ saranno composte colle curve algebriche d’un fascio irrazionale che vengano definite facendo muovere $A$ sopra la superficie in guisa che le $i$ curve $C$ uscenti da un punto descrivano gruppi di curve equivalenti. Questo ragionamento, specie nella forma che assume traverso le considerazioni della Nota di \textsc{Castelnuovo} «\,Sugli integrali semplici appartenenti ad una superficie irregolare\,»\Note{2}{s196R-2}{R. Acc. Lincei, 21 Maggio, 4 e 18 Giugno, 1905. Cfr.~Memorie scelte, pag.~473 e segg. (v. in ispecie il n.~10, pag.~490).}, è stato tradotto in quello geometrico che sopra si è esposto, da F.~\textsc{Severi}\Note{3}{s196R-3}{\textit{Sulle superficie e varietà algebriche irregolari di genere geometrico nullo.} Rendic. Lincei, s. V, vol.~XX, 1911.}.

\Sec{sec.IX.12}{12}{Nota sulle superficie di irregolarità uno.}{Nota sulle superficie di irregolarità uno}

In vista di possibili applicazioni conviene rilevare che le considerazioni svolte nel precedente paragrafo conducono anche a caratterizzare le superficie di irregolarità $q=p_g-p_a=1$, per le quali sussiste il teorema: \textit{Le superficie $F$ di irregolarità $q=1$ posseggono un fascio ellittico di curve} (di genere $\pi\geq0$). \textit{Sopra di esse ogni sistema continuo di curve si ottiene da un sistema lineare sommandovi la differenza di due curve del detto fascio.}

Osserviamo che la varietà di Picard di $F$ è una curva ellittica. Si assuma ora sopra $F$ un qualsiasi sistema $\infty^1$ di curve disequivalenti, $\{C\}$, d’indice $\nu>1$: per ogni punto $P$ di $F$ passeranno $\nu$ curve $C$, e, al variare di $P$, si otterranno $\infty^2$ gruppi di $\nu$ curve; quindi, a partire da uno particolare di questi punti, $P=\overline{P}$, vi saranno $\infty^1$ punti $P$ per cui passa un gruppo di $\nu$ curve $C$ equivalente al gruppo delle curve passanti per $\overline{P}$. Il luogo di questi punti $P$ sarà una curva $K$ per $\overline{P}$, e tutte le $K$ analoghe formeranno su $F$ un fascio ellittico di curve $(K)$. Stabilita in tal guisa la prima parte del teorema, per dimostrare la seconda, basterà avvertire che le curve $C$ del sistema continuo $\{C\}$ segheranno su ogni $K$ gruppi equivalenti, e di conseguenza (per il secondo criterio d’equivalenza) due $C$, non equivalenti, differiranno fra loro soltanto per la differenza di due $K$.
\par\endgroup

\Opens{371}\Chapter{14}{X}{LE SUPERFICIE DI GENERE GEOMETRICO NULLO}{Le superficie di genere geometrico nullo}

\Sec{sec.X.1}{1}{Introduzione.}{Introduzione}

La proprietà caratteristica delle superficie irregolari di genere $p_g=0$, che abbiamo stabilito nei \S\S~4 e 11 del precedente capitolo, permette, come vedremo, di caratterizzare ---~in modo completo~--- le superficie di genere $p_g=0$, e ---~in particolare~--- di assegnare, mediante l’annullamento dei plurigeneri, le condizioni necessarie e sufficienti che definiscono la famiglia delle superficie rigate.

Lo sviluppo delle nostre deduzioni procederà nell’ordine seguente.

Anzitutto tratteremo delle superficie che contengono sistemi di curve di genere $\pi$ e di grado $n>2\pi-2$, dimostrando che esse sono trasformabili in rigate, razionali o irrazionali; il caso razionale risponde (com’è noto) alla regolarità della superficie.

In secondo luogo esporremo un lemma concernente le curve spezzate di un fascio irrazionale, che ci permetterà di precisare in una forma più semplice il secondo criterio d’equivalenza quale occorre adoperare negli sviluppi che seguono.

Di qui trarremo intanto che le superficie di genere $p_g=0$ e $p_a<-1$ sono senz’altro riferibili a rigate, di genere $p_a=-p$. Restano quindi a studiare le superficie coi generi $p_g=0$ e $p_a=-1$, le quali danno luogo a:

1) superficie trasformabili in rigate ellittiche, e

2) superficie contenenti un fascio ellittico di curve di genere $\pi\geq1$.

Tratteremo separatamente i due casi che si presentano, per $\pi>1$ e $\pi=1$, dimostrando che, nell’uno e nell’altro, la superficie contiene un secondo fascio lineare di curve ellittiche, birazionalmente identiche.

Infine approfondiremo lo studio della famiglia delle superficie (\textit{ellittiche}) definite dalle anzidette proprietà, ne assegneremo la \Pg{372}costruzione, ne valuteremo i plurigeneri e riconosceremo che esse ammettono un gruppo ellittico, semplicemente infinito, di trasformazioni birazionali in se stesse, ecc. Termineremo il capitolo caratterizzando le superficie coi plurigeneri nulli e quelle coi plurigeneri eguali a zero o ad uno.

\Sec{sec.X.2}{2}{Le superficie contenenti un sistema di curve di genere $\pi$ e di grado $n>2\pi-2$.}{Le superficie contenenti un sistema di curve di genere π e di grado n>2π-2}

Sia $F$ una superficie la quale contenga un sistema lineare di curve $|C|$, $\infty^2$ almeno, irriducibile per cui $n>2\pi-2$. Le curve $C'$, $C''$ ecc., successive aggiunte a $|C|$, segheranno le $C$ in un numero decrescente di punti:
\[ 2\pi-2,\qquad 4\pi-4-n,\qquad 6\pi-6-2n\,\ldots. \] e perciò formeranno una serie limitata; in altri termini, l’operazione dell’aggiunzione, a partire dal sistema lineare $|C|$, dovrà estinguersi dopo un numero finito di passaggi, dando luogo ad un ultimo sistema aggiunto, $|C^i|$, di dimensione $\geq0$, che non possiede più alcuna curva aggiunta, d’ordine $>0$. \NP{} Conosciamo già un caso in cui l’aggiunzione si estingue in siffatta guisa: è il caso delle superficie regolari di genere $p_g=p_a=0$, con bigenere $P=0$, in cui è noto che la superficie $F$ risulta razionale\Note{1}{s199L-1}{Teorema di Castelnuovo cfr.~Cap.~V, \S\ 4.}. Se si prescinde da questo caso, conviene esaminare l’ipotesi che la superficie su cui si trova il nostro sistema $|C|$ sia irregolare, di genere $p_g=0$ e $p_a=-p\leq-1$, e perciò contenga un fascio irrazionale, di genere $p$, di curve $K$. Se le $K$ sono di genere $\varrho=0$, la $F$ risulta senz’altro trasformabile in una rigata di genere $p$\Note{2}{s199L-2}{Teorema di Enriques cfr. p. es. \textsc{Enriques-Conforto}, \textit{Le superficie razionali}, Libro II, cap.~I, \S\ 4-6 (pag.~253).}. Occorre esaminare e ridurre all’assurdo l’ipotesi che il genere delle $K$ sia invece $\varrho\geq1$. E gioverà distinguere i due casi:
\[ p>1 \tag*{1)} \]
\[ p=1. \tag*{2)} \]

\textit{Primo caso:} $p>1$.

Si designi con $s$ il numero delle intersezioni delle $C$ colle $K$, e si osservi che le $C+pK-p\overline{K}$, dan luogo ad una schiera $\infty^p$ di sistemi lineari distinti secanti sulle $K$ serie equivalenti; da ciò segue
\[ s>1. \]

Ora, siccome le curve canoniche (virtuali) di $F$ segano le $K$, di genere $\varrho$, in $2\varrho-2$ punti, le $C'$ segheranno le stesse $K$ in $s+2\varrho$ \Pg{373}${}-2$ punti, le $C''$ le segheranno in $s+2\,(2\varrho-2)$ punti, e così via. Infine le curve dell’ultimo sistema aggiunto $|C^i|$ segheranno le $K$ in un numero di punti che sarà, a fortiori, $m\geq2$. Ma questa conclusione apparisce subito assurda, se le $C^i$ sono irriducibili, perchè, possedendo esse una involuzione irrazionale $\gamma_m^1$ di genere $p$, segata dalle $K$, dovranno avere il genere (effettivo e virtuale) maggiore o uguale a $m(p-1)+1>p$, e quindi possedere un sistema aggiunto di dimensione $>0$.

La conclusione (che è una riduzione all’assurdo della ipotesi da cui siamo partiti) si estende al caso in cui la $C^i$ sia formata di curve riducibili, poichè in ogni modo una componente di $C^i$ dovrà segare le $K$ in almeno $2$ punti: questa affermazione consegue dall’osservare che le $C^i$ appartengono ad una serie continua di curve disequivalenti, che si ottiene sommando ad esse la differenza di due curve del fascio $(K)$: $K-\overline{K}$.

\textit{Secondo caso:} $p=1$.

Si proceda come nel caso precedente: a partire dal sistema $|C|$ coi caratteri $\pi$ ed $n>2\pi-2$, si arriverà ad un ultimo sistema aggiunto $|C^i|$, costituito di curve secanti le $K$ in $m\geq2$ punti; ma qui pare che il sistema aggiunto a $C^i$ possa effettivamente mancare, se il genere (effettivo e virtuale) di $C^i$ sia eguale ad $1$, come quello del fascio delle $K$. Però la nostra ipotesi porta che le curve $C^i$ supposte irriducibili (o le componenti di esse) appartengano ad una schiera ellittica, $\infty^1$, di curve ellittiche disequivalenti; e siccome le curve di questa schiera non possono formare un secondo fascio irrazionale (diverso da $|K|$\Sic{239}), così dobbiamo ammettere che le curve $C^i+K-\overline{K}$ diano luogo ad un sistema continuo $\{C^i\}$ di curve di grado $\nu\geq1$.

Ma di qui si trae che la superficie $F$ deve possedere $\infty^1$ curve razionali e quindi deve essere riferibile ad una rigata ellittica, in contraddizione colle nostre ipotesi. Infatti, se $\nu=1$, la schiera ellittica $\infty^1$ di curve $C^i$ unisecantisi conterrà $\infty^1$ coppie di curve equivalenti, e (per il teorema di Lüroth)\Note{1}{s199R-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni.} Libro II, cap.~I, \S\ 3 (vol.~I, pag.~169) e Libro V, cap.~I, \S\ 7 (vol.~III, pag.~48).} i loro punti d’intersezione genereranno su $F$ $\infty^1$ curve razionali. Se sia invece $\nu>1$, le curve di $C^i$ (irriducibili) con $\nu-1$ punti fissi daran luogo ad una schiera $\infty^1$ di curve ellittiche unisecantisi, sicchè si ricade nel caso precedente.

Così rimane stabilito il teorema fondamentale:

\textit{Le superficie contenenti un sistema lineare irriducibile, $\infty^2$ almeno, di genere $\pi$ e grado $n>2\pi-2$, sono trasformabili in rigate, razionali o irrazionali.}

\leavevmode \Pg{374}E da ciò, come abbiamo annunciato nel \S\ 9 del Cap.~IV, segue che:

\textit{Le superficie appartenenti alla famiglia delle rigate sono le sole superficie contenenti infinite curve eccezionali; e tutte le superficie, fuori di questa famiglia, possono trasformarsi in superficie prive di curve eccezionali.}

Quanto al \textit{teorema fondamentale}, conviene aggiungere che esso \textit{sussiste} nelle condizioni più ampie, \textit{qualunque sia la dimensione del sistema $|C|$ fra i cui caratteri interceda la diseguaglianza $n>2\pi-2$, purchè le $C$ stesse non contengano come componenti delle curve eccezionali.}

Per dimostrarlo si osservi che il carattere $a(C)=n-(2\pi-2)$ è un carattere additivo dei sistemi lineari a cui si riferisce, e perciò non può essere positivo per la somma di due sistemi senza essere positivo per qualcuno degli addendi. Così basterà dimostrare che:

\textit{Appartiene certo alla famiglia delle rigate qualunque superficie $F$ su cui si trovi una curva $C$, irriducibile e non eccezionale, di genere $\pi$ e grado $n>2\pi-2$.}

Infatti il multiplo della detta curva $C$ secondo un numero $s$ abbastanza grande avrà il genere e il grado
\[ \pi_s=s\pi+\frac{s(s-1)}{2}n-s+1,\qquad n_s=s^2n; \] e quindi avrà la dimensione
\[ r\geq p_a+n_s-\pi_s+1>0, \] costituendo un sistema irriducibile (per $n>0$) per cui
\[ n_s>2\pi_s-2. \]

E si avverta esplicitamente che ciò che si è detto vale anche per $\pi=0$, perchè, essendo escluso che $C$ sia curva eccezionale e quindi che sia $n=-1$, sarà
\[ n\geq0; \] ed invero, nel caso $n=0$ che solo occorre esaminare, il multiplo $|sC|$, per $s$ assai grande, risulterà sempre composto colle curve razionali d’un fascio, donde segue che la $F$ è trasformabile in una rigata.

\textit{Notizia.} -- Il teorema che le superficie su cui l’aggiunzione si estingue, e perciò quelle che contengono sistemi lineari coi caratteri $n$ e $\pi$ per cui $n>2\pi-2$, appartengono alla famiglia delle rigate, costituisce il risultato fondamentale della Memoria di \textsc{Castelnuovo-Enriques}, «\,Sopra alcune questioni fondamentali nella teoria delle superficie algebriche\,», pubblicata negli Annali di Matematica, 1901. \NP{}\leavevmode \Pg{375}La dimostrazione originale di questo teorema non faceva uso della proprietà delle superficie irregolari di genere $p_g=0$, di contenere un fascio irrazionale di curve (proprietà scoperta, come si è detto, nel 1904). In luogo di questa interveniva una diseguaglianza che deriva dal confronto dell’espressione noetheriana dell’invariante di Zeuthen-Segre col teorema di Riemann-Roch. Accenniamo in breve al concetto di questo ragionamento dimostrativo.

Se (sopra una superficie $F$ che deve essere di genere $p_g=0$), a partire da un sistema lineare $|C|$, l’aggiunzione si estingue, pervenendosi ad un ultimo sistema aggiunto $|C^i|$, il genere di questo sistema dovrà essere $\pi\leq-p_a=p$.

Supponiamo, per semplicità, che $|C^i|$ sia irriducibile, $\infty^1$ almeno; designando con $n$ il suo grado, avremo che l’invariante di Zeuthen-Segre della superficie vale\NoteText{1}{s200R-1}{Qui $p^{(1)}$ designa il genere lineare relativo della superficie.} \[ \delta-n-4\pi=-12p-p^{(1)}+9,\qquad (p=-p_a)\NoteMark{1}{s200R-1} \] mentre il teorema di Riemann-Roch ci dà la sua dimensione
\[ r\geq n-\pi+1-p. \] Di qui si deduce
\[ 5\pi+r\geq11p+p^{(1)}-8+\delta\geq11p+p^{(1)}-8. \]

Quindi una discussione appropriata, in cui occorre distinguere l’ipotesi $p^{(1)}\leq1$ da quella $p^{(1)}>1$, conduce a trovare sopra la superficie:

1) o un sistema lineare di curve di genere $\pi$ e di dimensione
\[ r\geq3\pi-5, \] onde risulta che la superficie è razionale o riferibile ad una rigata di genere $\pi$\Note{2}{s200R-2}{Questa è una conseguenza del ragionamento adoperato da \textsc{Enriques} nella Nota \textit{Sulla massima dimensione dei sistemi lineari di curve di dato genere appartenenti ad una superficie algebrica.} Atti Acc. di Torino, 1894.};

2) ovvero un sistema lineare di curve spezzate in curve razionali, onde risulta egualmente che la superficie è riferibile ad una rigata.

Questo cenno dà appena un’idea della via seguita: occorre poi un’analisi assai minuta, in rapporto a diverse circostanze complicatrici, e un esame speciale dei casi in cui $p<3$.

La dimostrazione notevolmente più semplice del nostro teorema fondamentale, basata sul fascio irrazionale appartenente ad una \Pg{376}superficie irregolare di genere $p_g=0$, è stata disegnata nelle «\,Lezioni\,» di \textsc{Enriques-Campedelli}\Note{1}{s201L-1}{Cfr.~Cap.~III.} pubblicate dai Rendiconti del Seminario Matematico di Roma (1934). Codesta dimostrazione è stata qui sviluppata in una forma più semplice, evitando di fare appello, come ivi si faceva, al teorema di Castelnuovo-Enriques sui piani doppi che hanno i plurigeneri nulli. Supplisce a ciò la considerazione elementare adoperata innanzi, che una serie $\infty^1$ di coppie di elementi equivalenti, sopra un ente ellittico $\infty^1$, è una $g_2^1$ e perciò è sicuramente razionale. \NP{} Diremo infine che l’\textit{estensione del teorema fondamentale} al caso di \textit{una sola curva}, non eccezionale, di genere $\pi\ (\geq 0)$ e grado $n>2\pi-2$, è stata messa in luce da L.~\textsc{Campedelli} nella Nota «\,Intorno alle superficie algebriche su cui esistono curve di genere $\pi$ e di grado $n>2\pi-2$\,» (Rendic. Lincei, $1933_2$), e l’A. stesso ha rilevato come l’uso esplicito di tale proprietà valga a semplificare in più punti la nostra teoria. \NP{} \textit{Nota.} -- Merita speciale rilievo anche la proposizione di cui ci siamo serviti per dimostrare il teorema fondamentale di questo paragrafo. \textit{Le superficie su cui l’aggiunzione si estingue appartengono alla famiglia delle rigate.}

E pertanto, richiamando gli sviluppi dati in fine del \S~1 del Cap.~VI, potremo affermare che: \textit{Le superficie non appartenenti alla famiglia delle rigate, e perciò riducibili a un modello senza curve eccezionali, hanno il genere lineare assoluto}
\[ p^{(1)}\geq 1. \]

Nel Cap.~VI, \S~1, si era riconosciuto soltanto che per $p^{(1)}\leq 0$, estinguendosi l’aggiunzione, dovrebbero essere tutti i plurigeneri $P_i=0$; qui si vede di più che la superficie dovrebbe essere riferibile ad una rigata (in contraddizione coll’ipotesi della eliminabilità delle curve eccezionali).

\Sec{sec.X.3}{3}{Lemma sulle curve riducibili di un fascio.}{Lemma sulle curve riducibili di un fascio}

In vista degli sviluppi che seguono occorre precisare quale sia la \textit{valenza} di una curva comunque spezzata, appartenente ad un fascio razionale o irrazionale, ai fini del computo delle curve dotate di punto doppio, il cui numero figura nell’espressione dell’invariante di Zeuthen-Segre (Cap.~V, \S~2, 3). Ci riferiremo, per semplicità, a superficie senza curve eccezionali, non appartenenti dunque alla famiglia delle rigate, e dimostreremo che: \textit{In ordine al computo dell’invariante \Pg{377}di Zeuthen-Segre relativo ad una superficie che possegga un fascio $|C|$, razionale o irrazionale, di curve di genere $\pi>0$, irriducibili, privo di punti base, ogni curva spezzata del fascio ha la valenza $\geq 0$.}

Di conseguenza il numero, $\delta$ o $\Delta$, delle curve del fascio dotate di punto doppio deve ritenersi sempre $\geq 0$. \textit{Se $\delta=0$ o $\Delta=0$, il fascio non può contenere alcuna curva spezzata, tranne curve ellittiche multiple (di grado zero), nel caso che le curve del fascio siano ellittiche $(\pi=1)$.}

Per giustificare queste asserzioni, conviene richiamare la \textit{formula di Godeaux} che (Cap.~V, \S~2) abbiamo detto esprimere la valenza di una particolare curva $\bar{C}$ del fascio, la quale sia comunque spezzata in parti multiple. Designamo con $\bar{\delta}$ la valenza di una particolare $C=\bar{C}$ che supporremo spezzata in componenti multiple di genere $\varrho_1,\ \varrho_2\,\ldots.$:
\[ \bar{C}=t_1\theta_1+t_2\theta_2+\ldots. \] incontrantisi fra loro in
\[ s_{hk}=\theta_h\theta_k \] punti. Si avrà:
\[ \bar{\delta}\geq \Sigma(t_i-1)(2\varrho_i-2)+\Sigma s_{hk}(t_h+t_k-1), \] il segno $>$ riferendosi a possibili complicazioni, per esempio al caso in cui qualcuna delle componenti $\theta_i$ possegga un punto doppio, o a quello in cui alcuni dei punti di connessione comuni a due fra le componenti, $\theta_h$ e $\theta_k$, vengano a coincidere in un punto comune ad $r>2$ componenti\Note{1}{s201R-1}{La diseguaglianza $\bar{\delta}\geq 0$ è stata riconosciuta da \textsc{Castelnuovo-Enriques} (Annali di Mat., 1901) nel caso più semplice in cui la $\bar{C}$ sia spezzata in una curva irriducibile multipla $\theta_1$ di genere $\varrho_1$ e in un’altra componente semplice $\theta_2$ che la incontri in $s_{12}=\theta_1\theta_2\ (>0)$ punti. La formula generale sopra scritta viene pôrta, estendendo il ragionamento usato in quel caso, da L.~\textsc{Godeaux}, \textit{\Lang{french}{Sur le calcul de l’invariant de Zeuthen-Segre.}} (Mém. de la Soc. des Sciences de Hainart\Sic{240}, 1920) e poi anche da L.~\textsc{Campedelli}, \textit{Sul computo dell’invariante di Zeuthen-Segre; Ancora sul computo ecc.} Lincei, 1934. Quest’ultimo autore ne ha tratto la dimostrazione che $\bar{\delta}\geq 0$ e più precisamente può aversi $\bar{\delta}=0$ solo quando il fascio $(C)$ sia di genere $\pi=1$ e la $C$ sia una curva ellittica multipla di genere $\varrho=1$: \[ \bar{\delta}=(t+1\Sic{241})(2\varrho-2)=0. \] \NP{} È la proprietà enunciata nel nostro lemma che figura pure nelle \textit{Lezioni} di \textsc{Enriques-Campedelli} (Sem. Mat. di Roma, 1934) e che ora riceve una dimostrazione notevolmente più semplice dovuta ad A.~\textsc{Franchetta}.}.

Osserviamo che, essendo la superficie priva di curve eccezionali, si ha, per ogni $i$,
\[ s_{ii}=\theta_i\theta_i\leq 2\varrho_i-2; \] \Pg{378}quindi
\[ \bar{\delta}\geq \Sigma s_{ii}(t_i-1)+\Sigma s_{hk}(t_h+t_k-1); \] di più, poichè per $h\neq k$ è $s_{hk}\geq 0$,
\[ \begin{aligned} \Sigma s_{hk}(t_h+t_k-1)&=\Sigma s_{hk}(t_h-1)+\Sigma s_{hk}(t_k-1)+\Sigma s_{hk}\geq\\ &\geq\Sigma s_{hk}(t_h-1)+\Sigma s_{hk}(t_k-1). \end{aligned} \]

Si ha dunque
\[ \bar{\delta}\geq\Sigma s_{ii}(t_i-1)+\Sigma s_{hk}(t_h-1)+\Sigma s_{hk}(t_k-1). \]

Introduciamo la curva
\[ C^*=\theta_1+\theta_2+\ldots \] e indichiamo con $\varrho$ e $\nu$ i suoi caratteri virtuali. L’espressione a secondo membro della disuguaglianza precedente, uguaglia il numero delle intersezioni virtuali $C^*(\bar{C}-C^*)$; pertanto il teorema sarà dimostrato se faremo vedere che $C^*(\bar{C}-C^*)\geq 0$, ossia se ridurremo all’assurdo l’ipotesi
\[ C^*(\bar{C}-C^*)=-i\qquad(i>0). \]

Notando che $C^*\bar{C}=C^*C=0$, l’ipotesi adottata porterebbe
\[ \nu=C^*C^*=i>0; \] quindi la curva $rC^*$ individuerebbe un sistema lineare $|rC^*|$ di dimensione $d_r$ che, per $r$ abbastanza grande risulterebbe
\[ d_r\geq p_a+r^2i-r\varrho-\frac{r(r-1)}{2}i-r\Sic{242}+1=p_a+\frac{r^2i}{2}-\frac{r}{2}(2\varrho-2-i)+1, \] ossia infinita del second’ordine al tendere di $r$ all’infinito.

D’altra parte la curva $r\bar{C}$ individua un sistema lineare $|r\bar{C}|$, composto con le curve del fascio; la sua dimensione $D_r$ è data, per $r$ abbastanza grande, da $D_r=r-p$, ove $p$ è il genere del fascio; ossia è infinita del prim’ordine, al tendere di $r$ all’infinito. Ma è chiaro che il sistema $|rC^*|$ è contenuto parzialmente nel sistema $|rC\Sic{243}|$, è\Sic{244} quindi che $d_r\leq D_r$. L’ipotesi da cui siamo partiti è dunque assurda. \NP{} Risulta inoltre che può essere $\bar{\delta}=0$ solo se $\Sigma s_{hk}=0$, e ciò è possibile solo se $C^*$ è formata da una sola componente $\theta$, e se $\theta\cdot\theta=2\varrho-2=0$ ossia se $\varrho=1$.

\Sec{sec.X.4}{4}{Superficie di genere $p_g=0$ con $p_a<-1$.}{Superficie di genere p\textunderscore{}g=0 con p\textunderscore{}a<-1}

Sia $F$ una superficie di genere geometrico $p_g=0$ e di genere numerico negativo $p_a=-p<-1$. Sappiamo (Cap.~IX, \S~11) che essa \Pg{379}deve contenere un fascio di genere $p$ di curve $K$, aventi il genere $\pi\geq 0$. Proviamo che dev’essere $\pi=0$ e perciò la $F$ riferibile ad una rigata di genere $p$, riducendo all’assurdo l’ipotesi $\pi>0$.

Si assuma dunque come ipotesi che sia $\pi>0$ e quindi la $F$ (non riferibile a rigata) possa ridursi ad una superficie senza curve eccezionali; il suo genere lineare assoluto sarà (\S~2, Nota)
\[ p^{(1)}\geq 1. \] Scriviamo ora la formula che dà l’invariante di Zeuthen-Segre di $F$ in relazione al fascio irrazionale $K$. Avremo (Cap.~V, \S~2)
\[ \Delta-4+4(p-1)(\pi-1)=12p_a-p^{(1)}+9 \] e quindi, per $\pi>0$,
\[ \Delta\leq 13-12p-p^{(1)}. \] Ma da ciò segue, per $p>1$, $\Delta<0$ che è in contradizione col lemma del nostro \S~3.

Si conclude dunque $\pi=0$. Così: \textit{Le superficie di genere $p_g=0$ e $p_a=-p<-1$, sono riferibili a rigate di genere $p$.}

\Sec{sec.X.5}{5}{Superficie $F$ con $p_g=0$ e $p_a=-1$, possedenti un fascio ellittico di curve $K$ di genere $\pi>1$: lemma I.}{Superficie F con p\textunderscore{}g=0 e p\textunderscore{}a=-1, possedenti un fascio ellittico di curve K di genere π>1: lemma I}

L’analisi delle superficie di generi $p_g=0$ e $p_a=-p=-1$ porta ad esaminare superficie $F$ che posseggono un fascio ellittico di curve $K$ di genere $\pi\geq 1$; e conviene distinguere i due casi che si presentano possibili, quando la $F$ non appartenga alla famiglia delle rigate cioè: \[ \pi>1\qquad\text{e}\qquad\pi=1. \]

Discutiamo qui il caso $\pi>1$.

Anzitutto si osservi che la nostra superficie $F$, che possiamo assumere senza curve eccezionali, ha il genere lineare assoluto $p^{(1)}=1$. Infatti, calcolando l’invariante di Zeuthen-Segre per il fascio ellittico $(K)$\Note{1}{s202R-1}{Cfr.~V, 2 e 3.} si trova
\[ I=\Delta-4+4(p-1)(\pi-1)=\Delta-4=-12-p^{(1)}+9, \] sicchè, essendo $\Delta\geq 0$, si deduce $p^{(1)}\leq 1$, e quindi (\S~2, Nota)
\[ p^{(1)}=1. \]

Giova anche notare che per il nostro fascio $(K)$ si ha di conseguenza
\[ \Delta=0, \] \Pg{380}e perciò (\S~3) il fascio stesso (formato di curve di genere maggiore di uno) non contiene alcuna curva $K$ dotata di punto doppio, o comunque spezzata.

Ciò posto procediamo a stabilire una serie di lemmi che ci condurranno poi ad un teorema definitivo

\textsc{Lemma I.} -- \textit{La superficie $F$ possiede almeno una curva ellittica parabicanonica, secante le curve $K$ del fascio in gruppi della serie bicanonica $g_{4\pi-4}^{3\pi-4}$}; e similmente \textit{una curva ellittica para-$i$-canonica}, per $i>2$.

Infatti si consideri il sistema lineare $|K''|$, secondo aggiunto ad una curva $K$ del nostro fascio. Essendo $p^{(1)}=1$, e le curve canoniche virtuali segando le $K$ in gruppi di $2\pi-2$ punti, il genere delle $K'$ vale
\[ \pi'=\pi+1+2\pi-2-1=3\pi-2 \] e quindi la dimensione di $|K''|$ è
\[ r\geq-p+\pi'-1=3\pi-4, \] cioè almeno uguale a quella della serie bicanonica di $K$. Ora, se la serie segata dal $|K''|$ su $K$ non è completa, per un gruppo di essa passa almeno un fascio di $K''$, e si deduce l’esistenza di una curva $K''$ spezzata nella $K$ e in una curva bicanonica, che è di genere
\[ 3p^{(1)}-2=1: \] questa costituisce una curva ellittica irriducibile, ovvero una curva composta di curve ellittiche senza punti comuni.

Nel caso che $|K''|$ seghi su $K$ la serie bicanonica completa, si consideri il sistema continuo $\{K''\}$ (secondo paraggiunto), formato da $\infty^1$ sistemi lineari, che si ottengono a partire da un particolare $|K''|$, aggiungendovi la differenza di due curve $K_1-K_2$ del fascio $K$.

Notiamo che tutti i sistemi lineari formanti $\{K''\}$ segheranno sopra una $K$ la medesima serie bicanonica, e similmente riusciranno sempre equivalenti i gruppi segati da due curve comunque disequivalenti di un sistema paraggiunto (d’ordine $1,\ 2,\ 3,\ \ldots.$).

Segue di qui che si avranno (almeno) $\infty^1$ curve di $\{K''\}$ passanti per un medesimo gruppo bicanonico di $K$, e quindi si avrà una curva di questo sistema spezzata in una $K$ e in una residua curva parabicanonica: quest’ultima, come la curva bicanonica virtuale, sarà di genere
\[ 3p^{(1)}-2=1 \] e perciò sarà costituita da una o più curve ellittiche irriducibili senza punti comuni.

\leavevmode \Pg{381}In modo perfettamente analogo si dimostra così che il sistema paraggiunto d’ordine $i=3,\ 4\ldots.$, $\{K^i\}$, di dimensione $(2i-1)\pi-2i\Sic{245}$, contiene (almeno) $\infty^1$ curve passanti per un gruppo della serie $i$-canonica scelto su una $K$, e perciò anche una curva spezzata nella $K$ e in una \textit{curva para-$i$-canonica} ellittica o formata di curve ellittiche irriducibili, senza punti comuni.

Ma non si può affermare che tutte queste curve ellittiche, per esempio la curva parabicanonica e la paratricanonica siano formate da componenti irriducibili \textit{distinte}: poichè tutte potrebbero ridursi ad una curva paracanonica multipla, cioè ad una curva ellittica il cui \textit{ordine} (numero delle intersezioni colle $K$) valga $2\pi-2$.

\Sec{sec.X.6}{6}{Lemma II: disegno della dimostrazione.}{Lemma II: disegno della dimostrazione}

\textit{Sopra la superficie $F$} (di generi $p_g=0$ e $p_a=-1$, con un fascio di curve di genere $\pi>1$) \textit{esistono almeno due curve ellittiche, non formate dalle stesse componenti, i cui multipli costituiscono due curve parapluricanoniche}, secanti le $K$ in gruppi di punti equivalenti.

Abbiamo già costruito una curva parabicanonica (o anche una parapluricanonica d’ordine superiore), diciamo $C$, che è una curva di genere uno, formata di componenti irriducibili, semplici o multiple, senza punti comuni. Vediamo ora di costruire una seconda curva, $D$, dello stesso ordine $4\pi-4$, che non sia parabicanonica, ma seghi su ogni $K$ una serie non bicanonica, il cui multiplo secondo $s$ sia la serie $2s$-canonica, segata dalla curva $sC$.

Più precisamente, nel caso in cui il genere $\pi$ delle $K$ sia pari, avendo dunque il divisore $s=2$, ci proponiamo di costruire una curva ellittica $D$ che, pur avendo lo stesso ordine $4\pi-4$ di $C$, seghi su ogni $K$ un gruppo, non bicanonico, bensì appartenente ad una serie semiquadricanonica di questa curva. Ed a ciò riusciremo nel caso più semplice quando vengano soddisfatte le seguenti due ipotesi semplificative che discuteremo nei paragrafi successivi: I) su ogni curva $K$ si può determinare razionalmente una serie $\bar{g}$ semibicanonica (ma non canonica); II) entro la predetta $\bar{g}$ si può determinare razionalmente un gruppo.

In queste ipotesi potremo anzitutto determinare razionalmente su una $K$ una serie semibicanonica $\bar{g}=g_{2\pi-2}^{\pi-2}$ (diversa dalla serie canonica $g=g_{2\pi-2}^{\pi-1}$) e quindi determinare in questa un gruppo $G_{2\pi-2}$ e così costruire un sistema lineare di curve $|L|$, abbastanza ampio, che seghi su ogni $K$ la relativa serie $\bar{g}$. Quindi il sistema lineare $|L'|$, aggiunto ad $|L|$, segherà su ciascuna $K$ la serie semiquadricanonica $\bar{g}+g$. Confrontando ora $|2L'|$ e $|2K''|$ ($|K''|$ secondo aggiunto di una $K$), in ordine al secondo criterio d’equivalenza (qui precisato col lemma del \S~3), riconosceremo che \Pg{382}essi differiscono soltanto per un certo numero $r$ di curve $K_1\,\ldots.\,K_r$ del fascio $(K)$, da contare due volte:
\[ |2L'|=|2K''+2(K_1+\ldots.+K_r)|, \] e ne dedurremo che il sistema $|L'-(K_1+\ldots.+K_r)|$ ha gli stessi caratteri (grado, genere e quindi dimensione virtuale $3\pi-4$) di $|K''|$. Perciò esso dà luogo ad un sistema continuo di dimensione $3\pi-3$ (di una unità superiore a quella della serie segata su una $K$), da cui è possibile staccare una $K$: la curva residua è la $D$ semiparaquadricanonica che ci proponevamo di costruire: $C$ e $D$ sono certo disequivalenti, e non sono memmeno\Sic{246} paraequivalenti, mentre $2C$ e $2D$ sono paraequivalenti.

Qualora non si avverino le ipotesi II e 1\Sic{247} dette innanzi, il ragionamento si ripete \textit{mutatis mutandis} in questo senso: \NP{} 1) Quando cada l’ipotesi II (sussistendo la I), in luogo di una $\bar{g}$, serie semibicanonica (non canonica), si costruirà su $K$ una serie $\bar{\bar{g}}$ multipla della detta $\bar{g}$ secondo un numero dispari $i$ per cui la detta ipotesi sia soddisfatta. Quindi al posto del sistema $|L|$ o meglio del suo aggiunto $|L'|$, di cui si è discorso innanzi, si riuscirà a costruire un sistema lineare $|M|$, che seghi su ogni $K$ la serie $\bar{\bar{g}}$. Allora il confronto di $|2M|$ e di $|2K^i|$ (dove $|K^i|$ designa lo $i$-mo aggiunto di una $K$) ci farà riconoscere che il primo sistema, diminuito di un certo numero di curve $K_1\,\ldots.\,K_r$ del fascio $(K)$ contate due volte, riesce paraequivalente al secondo. Da ciò si deduce che il sistema $|M-(K_1+\ldots.+K_r)|$ ha gli stessi caratteri di $|K^i|$; e quindi (\S~5) che appartiene ad un sistema continuo in cui si trova una curva spezzata in una $K$ e in una residua curva ellittica $D$.

La $D$ ha il medesimo ordine della $C=|K^i-\bar{K}|$ ma le due curve non sono equivalenti nè paraequivalenti, bensì hanno doppi paraequivalenti, che segano sulle $K$ gruppi equivalenti.

2) In difetto dell’ipotesi I, si passerà dalla superficie $F$ ad una $F^*$ cogli stessi caratteri, rappresentata sulla $F$ $m$-pla $(m>1)$ senza curva di diramazione, in modo che l’ipotesi semplificativa (non verificata per $F$) si avveri per $F^*$. Si costruirà quindi su $F^*$ una curva ellittica $D$\Sic{248} (d’ordine $4\pi-4$ o $i(2\pi-2)$) semiparapluricanonica, a cui risponderà sulla $F$ una curva $D$ parimente ellittica, (d’ordine $m(4\pi-4)$, ovvero $im(2\pi-2)$). Questa curva $D$ non è paraequivalente alla curva parapluricanonica $C$ del medesimo ordine (cioè alla parabicanonica $C=|K''-\bar{K}|$ che si costruisce su $F$ secondo il \S~5); ma i doppi $2D$ e $2C$ sono paraequivalenti, segando sulle $K$ gruppi equivalenti.

Nel caso in cui $\pi$ sia un numero dispari, indicando con $s$ un suo divisore primo (dispari), ci proponiamo di costruire su $F$ una curva \Pg{383}ellittica $D$ d’ordine $4\pi-4$, che seghi su ogni $K$ un gruppo, non bicanonico, appartenente ad una serie $s$-ma parte delle\Sic{249} serie $s$-bicanonica. Ed a ciò riusciremo nel caso più semplice in cui vengano soddisfatte due ipotesi I e II, analoghe a quelle che si presentano nel primo caso di $\pi$ pari ed $s=2$. \NP{} Invero, essendo data su ogni $K$ secondo tali ipotesi una serie non speciale $\bar{g}=g_{2\pi-2}^{\pi-2}$, $s$-ma parte della serie $s$-canonica, e in questa razionalmente un gruppo di punti, si costruirà un sistema lineare di curve abbastanza ampio $|L|$, che seghi su ciascuna $K$ la detta serie $\bar{g}$. Quindi il sistema aggiunto $|L'|$ (d’ordine $4\pi-4$) segherà sulla $K$ la serie $s$-ma parte della serie $s$-bicanonica $\bar{g}+g$. E si riconoscerà che $|sL'|$ differisce da $|sK''|$ ($|K''|$ secondo aggiunto di una $K$) per un certo numero $r$ di curve $K_1\,\ldots.\,K_r$ del fascio $(K)$ da contare $s$ volte:
\[ |sL'|=|sK''+s(K_1+\ldots.+K_r)|. \]

In conseguenza di questa relazione, il sistema $|L'-(K_1+\ldots.+K_r)|$ avrà i caratteri (grado, genere e dimensione $3\pi-4$) di $|K''|$ e sarà contenuto in un sistema continuo $\infty^{3\pi-3}$, cui appartiene una curva spezzata in $K$ e in una $D$: quest’ultima è una curva di genere 1 e grado 0, il cui $s$-plo riesce paraequivalente alla curva $s$-pla della parabicanonica $C$.

Ma, come nel primo caso ($\pi$ pari ed $s=2$) converrà esaminare in qual modo il ragionamento si modifichi ove non si verifichino le ipotesi I e II, sopra accennate.

1) Quando non si avveri l’ipotesi II, in luogo di una $\bar{g}$, d’ordine $2\pi-2$, diversa dalla serie canonica $g$, ma $s$-ma parte della serie $s$-canonica, si prenderà in considerazione su $K$ una serie $\bar{\bar{g}}=(2\pi-2)\bar{g}-(\pi-2)g$, d’ordine $\pi(2\pi-2)$, non pluricanonica, che dipende razionalmente dalla $\bar{g}$ supposta data, secondo l’ipotesi I; della quale $\bar{\bar{g}}$ si riuscirà a determinare \textit{un} gruppo. In tal guisa si costruirà, in luogo di $|L|$ o meglio di $|L'|$, un sistema lineare $|M|$ che seghi su ciascuna $K$ la relativa serie $\bar{\bar{g}}$. Quindi si proverà che
\[ |sM|=|sK\Sic{250}+s(K_1+\ldots.+K_r)| \] e perciò
\[ |M-(K_1+\ldots.+K_r)| \] ha gli stessi caratteri di $|K^\pi|$, e contiene una curva spezzata in una $K$ e in una residua curva ellittica $D$: la $D$ ha lo stesso ordine $\pi(2\pi-2)$ della curva para-$\pi$-canonica $C=|K^\pi-\bar{K}|$, ma le due curve non sono equivalenti nè paraequivalenti; soltanto i multipli di esse, $sC$ e $sD$, costituiscono curve para-$s$-canoniche\Sic{251}, secanti sulle $K$ gruppi equivalenti. \NP{}\leavevmode \Pg{384}2) Se poi non si avveri l’ipotesi I, si riuscirà ad ogni modo a costruire razionalmente su $K$ non una, ma un gruppo di $m>1$ serie $\bar{g}$ (o $\bar{\bar{g}}$) e si otterrà quindi una superficie $F^*$, cogli stessi caratteri di $F$, rappresentata sopra la $F$ $m$-pla senza curva di diramazione; sulla quale $F^*$ le curve ellittiche\Sic{252} $K^*$, corrispondenti alle $K$, contengono ciascuna una determinata serie $\bar{g}$ (o $\bar{\bar{g}}$). Quindi (essendo verificata per $F^*$ l’ipotesi I) si riuscirà a costruire su $F^*$ una curva ellittica $D^*$, parte aliquota d’una curva parapluricanonica, cui risponderà su $F$ la cercata curva ellittica $D$.

Abbiamo spiegato, in tal guisa, il disegno generale della dimostrazione del nostro lemma II; svolgiamo ora, nei suoi particolari, questa dimostrazione, distinguendo i due casi che si presentano: $\pi$ pari ed $s=2$, $\pi$ dispari ed $s$ suo divisore primo (diverso da 2).

\Sec{sec.X.7}{7}{Primo caso: il genere $\pi$ delle curve $K$ sia pari.}{Primo caso: il genere π delle curve K sia pari}

Ricordiamo anzitutto che la bisezione di una serie lineare $g_{2n}^{2n-\pi}$ con $n>\pi$, sopra una curva di genere $\pi$, conduce a $2^{2\pi}$ serie sempre distinte\Note{1}{s205L-1}{Cfr. p. es. \textsc{Enriques-Chisini}, \textit{Lezioni}, Libro V, cap.~III, \S~35 (vol.~III, pag.~394). Cfr. anche Libro VI, cap.~III, \S~34 (vol.~IV, pag.~199).}.

In particolare la serie doppia della serie canonica sopra una $K$, cioè la serie bicanonica $g_{4\pi-4}^{3\pi-4}$, darà luogo a $2^{2\pi}$ serie metà, una delle quali è la serie canonica $g=g_{2\pi-2}^{\pi-1}$ e le altre sono $2^{2\pi}-1$ serie semibicanoniche $\bar{g}=g_{2\pi-2}^{\pi-2}$, distinte dalla $g$ e distinte fra loro, che qui prendiamo a considerare. Siccome la $K$, variando nel suo fascio, rimane irriducibile e non acquista mai punti doppi, le dette serie $\bar{g}$ non vengono mai a coincidere; tuttavia esse potranno scambiarsi fra loro, per una circolazione della curva $K$ nel proprio fascio (irrazionale) e converrà supporre in generale che sopra una $K$ si possa definire razionalmente ---~non \textit{una} serie~--- ma un gruppo di $m(\geq 1)$ serie $\bar{g}=g_{2\pi-2}^{\pi-2}$ distinte fra loro.

Qui, come abbiamo annunciato, introdurremo due ipotesi semplificative, che saranno poi giustificate relativamente alle conseguenze che se ne deducono.

\textls{Ipotesi I.} -- Che sia $m=1$, cioè che per ogni $K$ sia dato determinare univocamente, e perciò \textit{razionalmente, una serie} $\bar{g}$ semibicanonica (e non canonica).

\textls{Ipotesi II.} -- Che in una serie $\bar{g}$ che si assume come razionalmente data, si possa determinare univocamente, e perciò \textit{razionalmente, un gruppo}, che, al variare di $K$ su $F$, darà luogo ad una \Pg{385}curva $L$ secante le $K$ in gruppi semibicanonici di $\bar{g}$. Questa seconda ipotesi potrebbe sembrare evidente, poichè la conoscenza della serie $\bar{g}$ su $K$, conduce in generale a trasformare la $K$ in una $K_{2\pi-2}$ dello spazio $S_{\pi-2}$ proiettivamente definita, su cui gli iperpiani segano la serie $\bar{g}$, e così questa serie viene data \textit{linearmente}, in guisa che un iperpiano di $S_{\pi-2}$ vale a staccarne \textit{un} gruppo. Ma a priori non è detto che una serie $\bar{g}=g^{\pi-2}$ razionalmente data su $K$ possa venire linearmente definita in modo univoco. Giacchè fra le infinite curve $K_{2\pi-2}$ immagini della serie $\bar{g}$, fra loro proiettive, la scelta di una $K_{2\pi-2}$ particolare, quale si riesce a determinare univocamente quando si parta da un gruppo della $\bar{g}$ stessa, dipenderà in generale da qualche irrazionalità numerica che converrà aggiungere al campo di razionalità dato con $K$ e con $\bar{g}$, e tali irrazionalità daranno poi ---~al variare di $K$~--- irrazionalità algebriche\Note{1}{s205R-1}{Per chiarire la difficoltà si consideri una quartica piana $K_4$ definita come inviluppo di una serie $\infty^1$ d’indice 2 di coniche quadritangenti $K_2$; su $K_4$ resta così definita razionalmente la $g_4^1$ delle quaterne di punti di contatto, che però non è definita linearmente mercè un determinato sistema lineare $\infty^1$ di coniche con 4 punti base. Astrattamente la $g_4^1$ può ritenersi come una curva razionale rappresentabile sopra una retta; ma per determinare la rappresentazione occorre dare un punto della detta curva razionale, che importa l’aggiunta di una irrazionalità quadratica. (Teorema di Noether, cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~III, \S~32 (vol.~III, pag.~341).}. \NP{} In base alle ipotesi I e II si costruisca intanto, sulla $F$ una curva $L$ che seghi sopra ciascuna $K$ del nostro fascio ellittico un gruppo di $2\pi-2$ punti della serie semibicanonica $\bar{g}$ (che si è assunta come data). Le curve $L'$ aggiunte ad $L$ segheranno sulle $K$ gruppi di una serie semiquadricanonica, $\bar{g}+g$, diversa dalla bicanonica e formeranno un sistema lineare $|L'|$ che potrà ritenersi ampio quanto si vuole, sommandovi ---~ove occorra~--- un certo numero di curve $K$. Ora si confronti il sistema lineare $|2L'|$ a $|2K''|$ (doppio del secondo aggiunto ad una $K$). Siccome i due sistemi segano su ogni $K$ gruppi equivalenti, per il secondo criterio d’equivalenza, precisato dal lemma del \S~3, essi dovranno differire soltanto per curve del fascio $(K)$. Ma sopra questo fascio ellittico la differenza di due gruppi di elementi (il primo dei quali assai grande) riuscirà equivalente ad un gruppo di elementi da prendere positivamente, sicchè si potrà scrivere
\[ |2L'|=|2K''+K_1+K_2+\ldots.|. \]

Distinguiamo due casi che si presentano a priori possibili, cioè che il numero delle $K_1\ K_2\,\ldots.$ sia un numero pari, $2r$, ovvero che sia un numero dispari $2r+1$.

\leavevmode \Pg{386}Nel primo caso, facendo variare il gruppo delle curve $K_1\,K_2\,\Dots$ entro la serie lineare $g_{2r}^{2r-1}$ che esso determina nel fascio ellittico si può fare in modo che il gruppo stesso si riduca ad un gruppo contato due volte:
\[ \begin{aligned} &2K_1+2K_2+\Dots+2K_r\\ &(K_1=K_{r+1},\quad K_2=K_{r+2}\,\Dots). \end{aligned} \]

Nel secondo caso si può ridurre il gruppo suddetto ad un altro di $r+1$ curve, fra cui $r$ curve contate due volte:
\[ 2K_1+2K_2+\Dots+2K_r+K_o. \]

Quindi si dovrà avere
\[ |2L'-2K''-2(K+K_1\Sic{253}+\Dots+K_r)|=|K_o|, \] e perciò i caratteri ($\pi$ e $n=0$) di $K_o$ si esprimono mediante quelli (genere $\varrho$ e grado $\nu$) della curva virtuale
\[ L'-K''-(K_1+\Dots+K_r) \] il cui doppio equivale a $K_o$.

Si avrà dunque
\[ \begin{aligned} n&=4\nu=0\\ \pi&=2\varrho+\nu-1=2\varrho-1, \end{aligned} \] e per conseguenza $\pi$ deve essere dispari. Essendosi supposto $\pi$ pari, il secondo caso esaminato come possibile non può presentarsi e si avrà
\[ |2L'-2(K_1+\Dots+K_r)|=|2K''|. \]

Ora il sistema lineare $|2L'-2(K_1+\Dots+K_r)|$ ammette due metà disequivalenti:
\[ |L'-(K_1+\Dots+K_r)| \] e
\[ |K''|. \]

Pertanto il primo sistema avrà gli stessi caratteri, genere e grado, del secondo, che sono:
\[ 4\pi-4+\pi+1-1=5\pi-4 \] e
\[ 2\cdot(4\pi-4)=8\pi-8. \]

La sua dimensione sarà dunque
\[ 3\pi-4, \] che è la dimensione della serie completa da esso segata su una $K$. Per conseguenza un gruppo di $3\pi-4$ punti di questa serie, apparterrà ad $\infty^1$ curve del sistema continuo, $\{L'-(K_1+\Dots+K_r)\}$ \Pg{387}formato da $\infty^1$ sistemi lineari disequivalenti e vi sarà almeno una curva di questo sistema continuo, spezzata in una $K$ e in una curva residua $D$: il genere di $D$ risulta eguale a quello di $C=|K''-\bar K|$, cioè eguale ad \textit{uno}. E ---~come si richiedeva~--- la curva ellittica $D$, dello stesso ordine della parabicanonica $C$, non è equivalente (bensì semiequivalente) ad essa e perciò \textit{essenzialmente distinta} da quella, cioè contiene certo una qualche componente (ellittica) distinta. \NP{} Ma conviene discutere le ipotesi I e II che figurano come presupposto della precedente deduzione. Cominciamo dalla

\Keepline{\textit{Discussione dell’ipotesi II.}}

L’ipotesi II, verificata per $\pi=2$\Note{1}{s206R-1}{In questo caso la serie $\bar g$ si riduce ad una coppia unica, che perciò è data colla $\bar g$.}, non è più vera a rigore per i valori superiori del numero pari $\pi$ $(\pi=4,\,6\,\Dots)$. Ma, se non si può, in generale, staccare su $K$ \textit{un} gruppo $G$ della $\bar g$ o della serie semibicanonica\Sic{254} $\bar g+g$ (che si ottiene dalla $\bar g$ supposta data razionalmente) dimostriamo tuttavia che si riesce a determinare un gruppo formato da $i=\pi-1$ gruppi $G$ ($i$ dispari), il quale appartiene ad una serie ---~diciamo $\bar{\bar g}=i\bar g$~--- non pluricanonica, ma metà della serie $2i$-canonica. Quindi si potrà costruire su $F$ una curva $M$ che seghi ogni $K$ in un gruppo della corrispondente $\bar g\Sic{255}$, e operando su $|M|$ come prima si operava su $|L|$ o meglio su $|L'|$, cioè staccando un certo numero di curve $K$, si otterrà una curva $D$, semipara-$2i$-canonica ellittica (essenzialmente distinta dalla $iC$) il cui doppio è paraequivalente alla curva bicanonica $C$ contata $i$ volte.

Dunque il nostro ragionamento fondato sull’ipotesi II si ripete con lievi modificazioni (sostituendo la serie $\bar{\bar g}$ a $\bar g$ o a $\bar g+g$), ove si dimostri quello che sopra è enunciato: potersi determinare \textit{un} gruppo formato da $i=\pi-1$ (numero dispari) gruppi $G$ di $\bar g$ (e quindi linearmente $\bar{\bar g}$). A tale scopo si consideri nello spazio $S_{\pi-2}$ la famiglia di tutte le curve proiettive fra loro, $K_{2\pi-2}$, che sono immagini della serie semibicanonica $\bar g=g_{2\pi-2}^{\pi-2}$ data su $K$. E si cerchi di costruire due quadriche $Q$ e $Q'$, o un fascio di quadriche, in codesto spazio, che sia (proiettivamente) covariante di $K_{2\pi-2}$: allora resterà determinato come covariante del fascio lo $i$-gono, con $i=\pi-1$, autoconiugato comune a $Q$ e $Q'$, le cui facce segheranno su $K_{2\pi-2}$ $\pi-1$ gruppi della $\bar g$.

La costruzione del fascio anzidetto di $Q$ e $Q'$ si fa univocamente e perciò razionalmente a partire dalla $K$ su cui è data $\bar g$: ciò appare subito ove $K_{2\pi-2}$ non appartenga ad alcuna quadrica di $S_{\pi-2}$, perchè la minima serie doppia della serie $\bar g$, che è una serie bicanonica \Pg{388}(completa o no) segata su $K_{2\pi-2}$ dalle quadriche del suo spazio, viene definita linearmente sulla relativa curva bicanonica $K_{4\pi-4}$ dello $S_{3\pi-4}$ (pur essa linearmente data), mediante gli iperpiani d’un sistema lineare $\alpha$ ben determinato dalla curva $K_{4\pi-4}$. Così un fascio di quadriche dello $S_{\pi-2}$ riesce determinato razionalmente in funzione di $\bar g$, da un fascio d’iperpiani dello $S_{3\pi-4}$ scelto in $\alpha$ imponendo il passaggio per un conveniente gruppo di punti, dello $S_{3\pi-4}$, fissati indipendentemente dalla $K_{4\pi-4}$; ossia da una serie $g_{4\pi-4}^1$ contenuta nella bicanonica $g_{4\pi-4}^{3\pi-4}$ (e più precisamente nella minima serie doppia di $\bar g$). \NP{} Ma se la $K_{2\pi-2}$ appartenga ad $\infty^r$ quadriche di $S_{\pi-2}$ ($r\geq1$) il ragionamento precedente cade in difetto, perchè ad un gruppo della serie minima doppia di $\bar g$, definito come sezione d’un iperpiano di $\alpha$ sulla $K_{4\pi-4}$, non risponde più una quadrica dello $S_{\pi-2}$ bensì un sistema lineare $\infty^{r+1}$ di quadriche; e similmente ad un sistema lineare $\infty^t$ di iperpiani dello $S_{3\pi-4}$ scelto in $\alpha$, risponde un sistema lineare $\infty^{r+t+1}$ di quadriche dello $S_{\pi-2}$, secante su $K_{\pi-2}\Sic{256}$ una serie di dimensione minore $g_{4\pi-4}^t$. Tuttavia, facendo \[ t=3\pi-4-2=3\pi-6, \] si avrà nello $S_{\pi-2}$ un sistema lineare di quadriche $|Q|$, di 2 unità inferiore al sistema totale: ora c’è una schiera armonica associata\Note{1}{s207L-1}{Date in uno spazio lineare a quante si vogliano dimensioni una quadrica-luogo $a_x^2=0$ e una quadrica inviluppo $a_u^2\Sic{257}=0$, c’è (secondo \textsc{Battaglini} e \textsc{Rosanes}) un invariante lineare simultaneo di esse, l’\textit{armonizzante} $a_\alpha^2$, che col suo annullamento definisce la relazione di armonia fra una quadrica luogo e il sistema lineare associato di quadriche inviluppo. Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}. Libro III cap.~I, \S~9 (vol.~I, pag.~61).} a $|Q|$ di quadriche inviluppo, che definisce un $i$-gono ($i=\pi-1$) coniugato e quindi un gruppo di $i$ gruppi di $\bar g$ \Qed{c. d. d.}

\Keepline{\textit{Discussione dell’ipotesi I.}}

Giustificata l’ipotesi II (almeno nel senso che se essa non sia verificata per la serie $\bar g$, lo sarà per $\bar{\bar g}$) vediamo ora come si giustifichi relativamente anche l’ipotesi I, in questo senso che ---~se essa non si avveri per la nostra superficie $F$~--- si avvererà per una $F^*$ cogli stessi caratteri rappresentata sulla $F$ contata $m$ $(>1)$ volte, senza curva di diramazione, sicchè sarà dato costruire su $F^*$ una curva ellittica $D^*$, cui risponderà su $F$ una $D$ semiparapluricanonica.

Pongasi che sopra ciascuna $K$ di $F$ sia dato segare univocamente non \textit{una} serie semibicanonica $\bar g$, ma un gruppo di $m$ $(>1)$ serie $\bar g$ siffatte, scambiabili fra loro per una circolazione di $K$ nel \Pg{389}fascio $(K)$. E, per semplicità di discorso, si supponga $\pi>2$ e quindi $\pi\geq4$, e si accetti in rapporto ad ognuna di queste $\bar g$ l’ipotesi II che, in funzione razionale di essa, possa costruirsene una immagine lineare, cioè si riesca a definire \textit{una} curva $K_{\pi-2}\Sic{258}$ dello $S_{\pi-2}$, scelta fra le infinite curve proiettive corrispondenti. \NP{} La varietà algebrica $\infty^1$ che ha per elementi le nostre serie $g\Sic{259}$ sulle $K$ (associate a queste stesse $K$) si può ritenere astrattamente come una serie $\infty^1\Sigma$ di spazi $S_{\pi-2}$, contenuta in uno spazio di più dimensioni $S_R$. Siccome due fra le $m$ serie $\bar g$ su una $K$ non vengono mai a coincidere, la detta serie, $\Sigma$, contiene una involuzione ellittica $\gamma_m^1$ di spazi, senza elementi doppi, e perciò è essa stessa ellittica. \NP{} Ora in ciascuno spazio $S_{\pi-2}$ di $\Sigma$ si può costruire (per ipotesi) \textit{una} curva $K^*=K_{2\pi-2}$, immagine della $\bar g$ omologa scelta sulla relativa $K$: il luogo delle curve $K^*$ (birazionalmente identiche alle $K$) sarà una superficie $F^*$, rappresentata sulla $F$ $m$-pla (priva di curva di diramazione) in guisa che ad ogni $K$ di $F$ risponderà su $F^*$ un gruppo di $m$ curve $K^*$, sempre distinte fra loro. Sulla $F^*$ le curve $K^*$, birazionalmente identiche alle $K$, formano \textit{un fascio ellittico} $(K^*)$.

È facile vedere che la superficie $F^*$ ha, come $F$, il genere numerico $p_a=-1$ e il genere lineare $p^{(1)}=1$, d’accordo colla formula che dà l’invariante di Zeuthen-Segre di $F^*$ in relazione al fascio ellittico delle $K$, prive di punti doppi.

Ciò posto si può dire per la $F^*$ quel che ---~nell’ipotesi I~--- si diceva per la $F$, giacchè sulla $F^*$, per ogni curva $K^*$ (di genere $\pi$), è data \textit{una} serie semibicanonica $\bar g$, razionalmente e linearmente definita dagli iperpiani di $S_R$. Si deduce che la $F^*$ contiene una curva semiparabicanonica ellittica $D^*$, cui risponderà su $F$ una curva $D$, egualmente ellittica, semipara-$2m$-canonica.

\textit{Osservazione.} -- Nel discorso che precede si è esclusa l’ipotesi $\pi=2$, in cui, tuttavia, il discorso stesso potrebbe ripetersi con qualche modificazione. Ma basti per questo caso avvertire che, se le $K$ sono di genere $\pi=2$, su ciascuna di esse viene determinato il gruppo dei 6 punti doppi della $g_2^1$, sempre distinti fra loro, che ---~al variare di $K$~--- descriveranno una curva ellittica semiparasesticanonica

\Sec{sec.X.8}{8}{Secondo caso: il genere $\pi$ delle curve $K$ sia dispari.}{Secondo caso: il genere π delle curve K sia dispari}

Designeremo con $s$ un numero primo (dispari) divisore di $\pi$, e considereremo su una $K$ qualsiasi una fra le serie non speciali $\bar g = g_{2\pi-2}^{\pi-2}$ che si ottengono dalla divisione per $s$ della serie $s$-canonica. Introduciamo, provvisoriamente, due ipotesi semplificative analoghe alle I e II del paragrafo precedente.

\leavevmode \Pg{390}\textit{Ipotesi I}: che si possa determinare univocamente, cioè razionalmente, sulla $K$ variabile del fascio $(K)$ una serie $\bar g$.

\textit{Ipotesi II}: che, data razionalmente sopra ogni $K$ una $\bar g$, si possa determinare razionalmente \textit{un} gruppo, che così venga definito univocamente al variare di $K$ in $(K)$; in altre parole che la $\bar g$, data razionalmente, possa definirsi linearmente (dando luogo ad \textit{una} $K_{\pi-2}\Sic{260}$ in $S_\pi$). \NP{} In base a queste ipotesi si può costruire su $F$ una curva $L$ che seghi ciascuna $K$ in un gruppo di $\bar g$; ed $|L|$, che è definito a meno di addendi eguali a $K$, costituirà un sistema lineare ampio quanto sivuole\Sic{261}. \NP{} Indichiamo con $|L'|$ il sistema lineare, d’ordine $4\pi-4$ aggiunto di $|L|$, e con $|K''|$ il secondo aggiunto ad una $K$, che è del medesimo ordine.

Confrontiamo, rispetto al solito criterio d’equivalenza, i due sistemi $|sL'|$ e $|sK''|$; essi differiranno per un certo numero di curve del fascio $(K)$ da sommare al sistema meno ampio $|sK''|$; anzi è lecito assumere che la curva sommanda a questo sistema minore sia formata da un certo numero di curve $s$-ple
\[ sK_1,\quad sK_2,\quad \Dots\quad sK_r \] ed eventualmente anche da una curva $tK_o$, $t$-pla, del detto fascio, dove $t<s$:
\[ |sL'|=|sK''+s(K_1+\Dots+K_r)+tK_o|. \]

Ma si prova che
\[ t=0, \] perchè la curva virtuale
\[ \left(\frac{t}{s}K_o\right)=|L'-K''-(K_1+\Dots+K_r)| \] dovrebbe avere un genere $\varrho$ intero, mentre il genere di $tK_o$ (di grado 0) vale
\[ t\pi-t+1=s\varrho-s+1 \] sicchè
\[ t(\pi-1)=s(\varrho-1): \] questa relazione non può sussistere con $\varrho$ intero, perchè $s$ (divisore primo di $\pi$) è primo con $\pi-1$ e con $t$.

Si avrà dunque
\[ |sL'|=|sK''+s(K_1+\Dots+K_r)| \] e
\[ |sL'-s(K_1+\Dots+K_r)|=|sK''|. \]

\leavevmode \Pg{391}Quindi
\[ |L'-(K_1+\Dots+K_r)|\quad \text{e}\quad |K''| \] avranno i medesimi caratteri (grado $8\pi-8$ e genere $5\pi-4$) e perciò la stessa dimensione virtuale $3\pi-4$, che è la dimensione della serie da essi segata su una $K$. Si deduce che, nel sistema continuo $\infty^{3\pi-3}\{L'-(K_1+\Dots+K_r)\}$ vi è una curva spezzata in una $K$ e in una residua curva $D$, che (come la parabicanonica $C = |K''-\bar K|$) sarà ellittica, d’ordine $4\pi-4$; e la $sD$, come la $sC$, sarà una curva para-$2s$-canonica, le due curve segando le $K$ in gruppi ($2s$-canonici) equivalenti. \NP{} Quando non si avverino le ipotesi II e I il ragionamento precdente\Sic{262} può tuttavia ripetersi con qualche modificazione.

\textit{Se non si avveri l’ipotesi II}, cioè non si possa determinare univocamente un gruppo della serie non speciale $\bar g=g_{2\pi-2}^{\pi-2}$, $s$-ma parte della serie $s$-canonica, che si suppone razionalmente data secondo l’ipotesi I, converrà considerare su $K$, al posto della serie non speciale $\bar g$, $s$-ma parte della serie $s$-canonica, la serie
\[ \bar{\bar g}=(2\pi-2)\bar g-(\pi-2)g, \] di cui si definisce razionalmente un gruppo prendendo la somma dei gruppi $\bar G_{2\pi-2}$ di $\bar g$ che hanno come $(\pi-2)$-plo un punto di un gruppo (canonico) $G_{2\pi-2}$ di $g$ e staccandone poi il $G_{2\pi-2}$ contato $\pi-2$ volte: è essenziale notare che la $\bar{\bar g}$, il cui $s$-plo è una serie $s\pi$-canonica, non è una serie $\pi$-canonica, perchè altrimenti dalle relazioni
\[ (2\pi-2)\bar g-(\pi-2)g=\pi g \] ossia
\[ (2\pi-2)\bar g=(2\pi-2)g \] e
\[ s\bar g=sg, \] essendo $2\pi-2$ ed $s$ numeri primi fra loro, si ricaverebbe\NoteText{1}{s208R-1}{Basta risolvere l’equazione d’analisi indeterminata $(2\pi-2)x-sy=1$; si dedurrà quindi
\[ [(2\pi-2)x-sy]\bar g=[(2\pi-2)x-sy]g. \]}
\[ \bar g=g\NoteMark{1}{s208R-1}. \]

Ora, al posto di $|L|$ o meglio di $|L'|$, costruiremo un sistema lineare $|M|$, abbastanza ampio, che seghi sopra ciascuna $K$ la serie $\bar{\bar g}$ (costruita in funzione della $\bar g$ che si suppone razionalmente data). Confrontiamo $|sM|$ col sistema lineare $|sK^\pi|$ multiplo di $|K^\pi|$, \Pg{392}$\pi$-mo aggiunto ad una $K$; designando con $K_o,\,K_1\,\Dots\,K_r$ curve particolari del fascio $(K)$, avremo
\[ |sM|=|sK^\pi+s(K_1+\Dots+K_r)+tK_o|, \] dove $t=0$ e perciò
\[ |sM|=|sK^\pi+s(K_1+\Dots+K_r)|. \]

Di qui si deduce che il sistema lineare
\[ |M-(K_1+\Dots+K_r)| \] ha gli stessi caratteri ---~grado, genere e dimensione virtuale~--- di $|K^\pi|$ e perciò appartiene ad un sistema continuo la cui dimensione supera di 1 quella della serie $\bar{\bar g}$, entro cui si troverà dunque una curva spezzata in una $K$ e in una residua curva ellittica $D$, d’ordine $\pi(2\pi-2)$, il cui multiplo secondo $s$ costituirà una curva para-$s\pi$-canonica.

Infine discutiamo ciò che può farsi se per la superficie \textit{non si avveri l’ipotesi I}: vuol dire che sopra una curva $K$ variabile non ci è dato determinare razionalmente \textit{una serie non speciale} $\bar g$, fra quelle il cui $s$-plo costituisce la serie $s$-canonica, ma soltanto un gruppo di $m$ $(>1)$ serie $\bar g$, scambiabili fra loro per una circolazione di $K$ nel fascio $(K)$. Come già abbiam visto nel primo caso ($\pi$ pari ed $s=2$) conviene allora passare dalla superficie $F$ ad una $F^*$, cogli stessi caratteri, rappresentata sulla $F$ $m$-pla senza curva di diramazione, per la quale $F^*$ si verifichi l’ipotesi II\Sic{263}. Quindi si costruirà su $F^*$ una curva ellittica $D^*$, d’un certo ordine $(2\pi-2)$, o più in generale $\pi(2\pi-2)$, a cui risponderà su $F$ una $D$, d’ordine $m\pi(2\pi-2)$ parimente ellittica: e la $D$, $s$-ma parte di una curva para-$sm\pi$-canonica, conterrà certo qualche componente distinta da quelle di una $C$ para-$m\pi$-canonica, costruita su $F$ secondo il \S~5.

\Sec{sec.X.9}{9}{Lemma III.}{Lemma III}

\textit{Sopra una superficie $F$, di generi $p_g=0$ e $p_a=-1$, possedente un fascio ellittico di curve di genere $\pi>1$, si abbia una curva $E$, la quale seghi le $K$ in gruppi di punti equivalenti a quelli segati da una curva para-$i$-canonica $C$; se, a prescindere da eventuali componenti comuni colla $C$, la $E$ non ha punti comuni colla $C$, essa è come la $C$ una curva para-$i$-canonica ellittica.}

Si confrontino la $E$ e la $C$ in ordine al secondo criterio d’equivalenza (qui precisato col lemma del \S~3): esse saranno curve \Pg{393}equivalenti a meno della differenza $K_1-K_2$ di due curve del fascio $(K)$:
\[ |E|=|C+K_1-K_2|. \]

Quindi la $E$ avrà lo stesso genere \textit{uno} e lo stesso grado \textit{zero} della $C$ e sarà, com’essa, una curva para-$i$-canonica.

\Sec{sec.X.10}{10}{Conclusione: le superficie $F$ posseggono anche un fascio lineare di curve ellittiche.}{Conclusione: le superficie F posseggono anche un fascio lineare di curve ellittiche}

I lemmi I, II e III, stabiliti nei precedenti paragrafi ci conducono ora ad un teorema che conchiude l’analisi delle nostre superficie $F$.

\textit{Le superficie $F$, di genere $p_g=0$ e $p_a=-1$, aventi un fascio ellittico di curve $K$ di genere $\pi>1$, posseggono altresì un fascio lineare, senza punti base, di curve ellittiche.}

Invero si costruiscano su $F$ (lemma II) due curve ellittiche para-$i$-canoniche $C$ e $D$, secanti le $K$ in gruppi equivalenti di $n=i(2\pi-2)$ punti. Su ciascuna $K$ le dette curve determinano una serie lineare $g_n^1$, la quale possiederà un certo numero
\[ m\leq2n+2\pi-2 \] di gruppi $G_n$ dotati d’un punto doppio, all’infuori di quelli che possono essere assorbiti dai gruppi sezioni di $C$ e di $D$. Il luogo dei detti gruppi $G_n$ è una curva $E$ che ha (rispetto alle $K$) lo stesso ordine $mn$ delle $mC$ e $mD$, e sega le $K$ secondo gruppi equivalenti alle sezioni di codeste curve; inoltre, al variare di $K$ nel fascio $(K)$, non può mai accadere che un gruppo $G_n$ venga a coincidere col gruppo sezione di $C$, perchè ciò importerebbe l’esistenza di punti doppi per l’involuzione ellittica segata dalle $K$ su una componente ellittica della detta $C$. Quindi la curva $E$ ha zero intersezioni colla $mC$, e di conseguenza è anch’essa una curva para-$mi$-canonica come la $mC$ e $mD$.

Ciò posto si rappresenti la $F$ su una rigata ellittica $n$-pla, $\Phi$, in modo che alle $K$ rispondano le generatrici, ognuna delle quali rappresenti la $g_n^1$ definita, come sopra, dalle sezioni di $C$ e $D$. La $\Phi$ si potrà realizzare come rigata di un certo spazio $S_r$, su cui si abbiano due direttrici minime rispondenti a $C$ e $D$, appartenenti a due spazi complementari $\gamma_1$ e $\gamma_2$, di $s$ e $r-s-1$ dimensioni; per esempio si può riferire $\Phi$ ad un cono il cui vertice risponda a $C$ e di cui $D$ sia una sezione iperpiana. E sulla $\Phi$ si avrà una curva ellittica $E$, non avente punti comuni con $\gamma_1$ e $\gamma_2$. Ora le $\infty^1$ omografie dello $S_r$ che hanno come spazi di punti uniti $\gamma_1$ e $\gamma_2$, trasformeranno l’immagine di $E$ in un sistema razionale $\infty^1$ di curve ellittiche di grado 0, e perciò in un fascio lineare di curve ellittiche, senza punti base; \Pg{394}a questo fascio della $\Phi$ $n$-pla risponderà similmente su $F$ un fascio lineare di curve ellittiche $C$, senza punti base, di cui in tal guisa viene provata l’esistenza, \Qed{c. d. d.}

Non è escluso che le $C$ sieno riducibili: in ogni caso le loro componenti variabili \textit{irriducibili} formeranno un \textit{fascio lineare, che torniamo a indicare con} $|C|$.

Aggiungasi che il calcolo dell’invariante di Zeuthen-Segre per questo fascio lineare irriducibile $|C|$, ci dà
\[ \delta-4=12p_a-p^{(1)}+9=-4, \] e quindi $\delta=0$: vuol dire che le curve ellittiche $C$, che variando in $|C|$ non acquistano mai un punto doppio, hanno tutte lo stesso modulo, cioè sono birazionalmente identiche.

\Sec{sec.X.11}{11}{Superficie di generi $p_g=0$ e $p_a=-1$ con un fascio ellittico di curve di genere $\pi=1$.}{Superficie di generi p\textunderscore{}g=0 e p\textunderscore{}a=-1 con un fascio ellittico di curve di genere π=1}

Il teorema che afferma l’esistenza di un fascio lineare di curve ellittiche sopra le superficie con $p_g=0$ e $p_a=-1$ possedenti un fascio ellittico di curve $K$ di genere $\pi>1$, si estende ora alle superficie $F$ coi medesimi caratteri ($p_g=0,\ p_a=-1$ e $p^{(1)}=1$) che posseggono un fascio ellittico di curve $K$ di genere $\pi=1$.

Giova partire dall’osservazione che, per essere l’invariante di Zeuthen-Segre
\[ \Delta-4=12p_a-p^{(1)}+9=-4, \] deve aversi
\[ \Delta=0; \] e quindi le $K$ ellittiche, che variando in $(K)$ non acquistano mai un punto doppio, sono fra loro birazionalmente identiche.

Si trasformi la $F$, su cui le $K$ siano realizzate proiettivamente come curve d’ordine $m$, in una superficie d’un conveniente iperspazio, che torniamo a chiamare $F$, in guisa che le $K$ diventino curve ellittiche normali $K_m$, dello stesso ordine $m$ appartenenti ciascuna ad uno spazio $S_{m-1}$: ogni $K$ della primitiva $F$ sarà, in generale, proiezione della corrispondente $K_m$. Ora due $K_m$, curve ellittiche normali collo stesso modulo, saranno fra loro proiettive in un certo numero $n$ di modi diversi: sarà precisamente $n=2m^2$ se le dette curve sono di modulo generale, ed invece $n=4m^2$ o risp. $n=6m^2$, se esse sono armoniche o equianarmoniche. Così fra le due $K_m$ suddette viene definito razionalmente l’insieme $\Gamma_n$ di $n$ omografie iperspaziali; tenendo fissa una delle due $K_m$ e sopra di essa un punto $P$, resta quindi definita una curva $C$ che passa per $P$ ed incontra l’altra $K_m$ \Pg{395}variabile negli $n$ punti corrispondenti a $P$ rispetto alle $n$ omografie del $\Gamma_n$.

Sembra, a prima vista, che ---~le $K_m$ essendo fra loro identiche~--- le suddette omografie si mantengano sempre distinte fra loro e facciano corrispondere ad un punto $P$, fissato come sopra, $n$ punti pure distinti; così la curva $C$, contenendo un’involuzione ellittica $\gamma_n^1$, priva di punti doppi, risulterebbe senz’altro ellittica e, al variare di $P$, ci darebbe un fascio lineare $|C|$ di curve ellittiche, direttrici del fascio ellittico.

Queste curve potranno essere riducibili; in tal caso torneremo a indicare con $C$ le loro componenti irriducibili, che sono ancora ellittiche senza punti comuni, e torneremo pure a indicare con $n$ il numero delle loro intersezioni colle $K=K_m$. Avremo così, sopra la superficie d’irregolarità $p_g-p_a=1$, possedente il fascio ellittico di curve ellittiche $(K)$, un altro fascio $|C|$ di curve ellittiche direttrici delle $K$, fascio necessariamente razionale\Note{1}{s210R-1}{Cfr. cap.~IX, \S~11.}.

Ma al discorso fatto per dimostrare che le $C$ sono di genere uno, si può muovere un’obiezione che cade soltanto di fronte ad un esame approfondito, in cui si tenga conto che trattiamo di superficie di genere $p_a=-1$. Infatti non è escluso a priori che le omografie intercedenti fra due $K_m$ variabili vengano a degenerare, e così ---~supponendo per esempio $n\Sic{264}=6$~--- che si abbia un fascio di sestiche $K_6$, normali, in $S_5$, entro a cui si trovino sestiche degeneri in cubiche piane doppie $K_3^2$: allora tra una $K_6$ generica e la $K_3$ intercederanno, non più 36, ma 18 omografie degeneri, che portano fra le due curve altrettante corrispondenze $[1,\,2]$. \NP{} A priori non è nemmeno escluso che fra le $K_m$ d’un fascio ellittico, fra loro generalmente proiettive, vi siano delle curve dotate di cuspide o spezzate, in più parti semplici o multiple; ma questo caso non può incontrarsi sulla nostra superficie di genere $p_a=-1$, (e $p^{(1)}=1$) dove abbiamo visto che il numero delle $K_m$ dotate di punto doppio deve essere
\[ \Delta=13+12p_a-p^{(1)}=0. \]

Essendo $p_a=-1$, si tratta dunque di rimuovere soltanto l’eccezione in cui il fascio $(K_m)$ contenga delle curve ellittiche multiple che, in ordine all’invariante di Zeuthen Segre, hanno la valenza zero nel computo di $\Delta$ (cfr.~\S~3).

A tal uopo si osservi che, in rapporto ai due fasci $(K)$ e $|C|$, la nostra superficie $F$ si può rappresentare sopra un cilindro cubico $n$-plo, $\Phi$, dove le $C$ rispondano alle sezioni piane normali $c$ di $\Phi$ e le $K$ alle rette sue generatrici: si avrà su $\Phi$ una curva di \Pg{396}diramazione formata di un certo numero di sezioni piane $c$ rispondenti a curve multiple $C=sC_s$ e (eventualmente) anche da un certo numero di generatrici $k$, rispondenti a $K$ degeneri in curve ellittiche multiple $K=rK_r$. Se $p_a=-1$, e quindi (per le $K$) $\Delta=0$, il cilindro multiplo $\Phi$ offre la rappresentazione d’una $F$, che può supporsi priva di singolarità, su cui una $C_s$ e una $K_r$ s’incontrano in $\frac{n}{rs}$ punti (punti semplici della superficie), che rispondono al punto $A=ck$ di $\Phi$: invero se qualcuno, $A'$, fra i detti punti intersezione di $C_s$ e $K_r$, fosse doppio o multiplo per $F$, la curva degenere limite di una $K$ sarebbe, non già (come si è supposto) $rK_r$, bensì $rK_r$ aumentata dell’intorno di $A'$, sicchè (\S\ 3) ne seguirebbe $\Delta>0$. Ma ora si dimostra all’opposto che, se al punto $A$ del cilindro $n$-plo $\Phi$ risponda un punto della superficie $F$, questo deve essere un punto singolare (doppio o multiplo) di $F$, sicchè l’ipotesi di una $K$ degenere in $rK_r$ viene ridotta all’assurdo. Invero si consideri un piano $\bar{\alpha}$, obliquo alle generatrici di $\Phi$, che passi per $A$, e un piano variabile $\alpha$ che non passi per $A$ ma tenda ad $\bar{\alpha}$. La sezione di $\Phi$ col piano $\alpha$ è una curva multipla $l$, $n$-pla, su cui si hanno due punti di diramazione $A_1$ e $A_2$ intersezioni di $c$ e $k$. Sopra la riemaniana della $l$ multipla si descriva un cammino chiuso $\nu\Sic{265}$ che avvolga $A_1$ e $A_2$, il quale può ritenersi somma di due cappi elementari avvolgenti $A_1$ e $A_2$. Al primo cappio risponde una sostituzione sui rami equivalente al prodotto di \[ (s-1)\frac{n}{s} \] trasposizioni, e al secondo una sostituzione equivalente a
\[ (r-1)\frac{n}{r} \] trasposizioni. Quindi al cammino chiuso $\gamma$, che al limite ---~per $\alpha\to\bar{\alpha}$~--- diventa un cappio avvolgente $A$, risponde una sostituzione formata di almeno $n$ trasposizioni: vuol dire che la curva $L$ omologa alla $l$ non può avere punti semplici in corrispondenza ad $A$, giacchè nel caso più sfavorevole questa curva darebbe luogo ad un ramo d’ordine $n$, cui risponderebbe sulla riemanniana $l$ ad $n$ fogli, una sostituzione sui rami formata da $n-1$ trasposizioni!

Concludiamo pertanto:

\textit{Le superficie $F$ di generi $p_g=0$ e $p_a=-1$, possedenti un fascio ellittico di curve ellittiche $K$, possiedono altresì un fascio lineare di curve ellittiche $C$, direttrici delle $K$.}

\textit{Nota.} -- Nel ragionamento svolto innanzi si è fatto uso del fecondo concetto delle singolarità delle curve esposto da \textsc{O.~Chisini} \Pg{397}nella Memoria «\,Le singolarità di un ramo superlineare di curva piana definite mediante un prodotto di sostituzioni\,»\Note{1}{s211R-1}{Atti del R. Istituto Veneto di Scienze, Lettere ed Arti, t.~XXX\Sic{266}, parte 2\textsuperscript{a}, 1921. Questa memoria posteriore alla pubblicazione del secondo volume delle \textit{Lezioni} di \textsc{Enriques-Chisini}, reca alla teoria ivi svolta un ulteriore contributo importante.}.

Giova rilevare esplicitamente che, se si lascia cadere l’ipotesi $p_a=-1$, si hanno di fatto superficie possedenti un fascio ellittico di curve ellittiche $K$, cui appartengono curve spezzate: diciamo superficie $F$ per cui $p_a\geq0$ e $p_g=p_a+1$, contenenti un fascio lineare di curve $C$, direttrici di $(K)$, di genere $\pi>1$. Se alle superficie con $p_g=0$ e $p_a=-1$ studiate nei precedenti paragrafi diamo il nome di \textit{ellittiche} (per un motivo che verrà esposto più avanti) queste nuove $F$ che presentano con esse alcune notevoli analogie, potranno denominarsi \textit{paraellittiche}. La principale analogia è che sulle superficie paraellittiche, come sulle ellittiche con $p_a=-1$, si hanno \textit{due fasci di curve birazionalmente identiche}: \textit{un fascio ellittico} di curve ellittiche $(K)$ e \textit{un fascio lineare} di curve, che qui non sono ellittiche ma di genere $\pi>1$. Però, mentre le superficie ellittiche ammettono ---~come vedremo~--- un gruppo $\infty^1$ di trasformazioni birazionali in sè stesse, questa proprietà non sussiste per le superficie paraellittiche.

Ci limitiamo qui a indicare due esempi di superficie paraellittiche, costruite a partire da un cilindro cubico multiplo $f(xy)=0$:
\[ \begin{aligned} &u^2=(z-a)(z-b)(z-c)(z-d)\,\psi(xy)\\ &\qquad f(xy)=0\quad(p_a=3\Sic{267},\quad p_g=4); \end{aligned} \tag*{1)} \] $\psi=0$ rappresenta un cilindro quadrico parallelo ad $f$, che sega $f=0$ in 6 generatrici di diramazione, da aggiungere alle 4 cubiche di diramazione
\[ z=a,\quad z=b,\quad z=c,\quad z=d; \]
\[ \begin{aligned} &u^3=(z-a)(z-b)(z-c)\,\psi(xy)\\ &f(xy)=0\quad(p_a=0,\quad p_g=1); \end{aligned} \tag*{2)} \] $\psi=0$ designa un cilindro cubico che ha con $f$ un contratto\Sic{268} tripunto lungo tre generatrici, e lo tocca secondo un’altra generatrice $k$ segandolo ulteriormente in una generatrice $k'$: la curva di diramazione del cilindro triplo $f$ consta dunque delle tre cubiche \[ z=a,\quad z=b,\quad z=c, \] e delle due generatrici
\[ k\qquad\text{e}\qquad k'. \] Infine, segnaliamo ai giovani ricercatori questo interessante oggetto \Pg{398}di studio: \textit{determinare e classificare tutte le superficie paraellittiche}; e rimandiamo alle Note a pag.~123 e 134 delle «\,Lezioni\,» di \textsc{Enriques-Campedelli} nei Rendiconti del Seminario Matematico della R. Università di Roma (1934): dalle quali il lettore potrà raccogliere qualche osservazione e suggestione utile.

\Sec{sec.X.12}{12}{Superficie ellittiche.}{Superficie ellittiche}

Riassumiamo i risultati ottenuti nei precedenti paragrafi: \textit{Ogni superficie irregolare $F$ di genere $p_g=0$ che non appartenga alla famiglia delle rigate} (razionali o meno) \textit{ha il genere numerico $p_a=-1$ e contiene un fascio ellittico $(K)$ di curve di genere $\pi\geq1$, e un fascio lineare di curve ellittiche $|C|$}; quindi essa può rappresentarsi sopra un \textit{cilindro cubico $\Phi$ multiplo secondo il numero $n=CK$, con una curva di diramazione costituita di sezioni piane normali a $\Phi$.}

Viceversa un \textit{cilindro cubico $n$-plo $\Phi$}, con curva di diramazione costituita di sezioni piane normali (fissate in guisa da soddisfare alle condizioni d’esistenza di una superficie $F$ irriducibile), \textit{non} rappresenta \textit{sempre una superficie di genere $p_g=0$}, perchè le immagini delle sezioni piane di $\Phi$ possono essere curve ellittiche riducibili le cui componenti costituiscono un fascio $(C)$, non lineare, \textit{di genere $\varrho\geq1$}.

Qui appare che le nostre superficie, con $p_g=0$ e $p_a=-1$, non riferibili a rigate, rientrano in una \textit{famiglia più generale di superficie $F$}, con $p_a=-1$, che posseggono un \textit{fascio ellittico di curve $K$} di genere $\pi\geq1$ e un \textit{fascio di genere $\varrho\geq0$ di curve ellittiche $C$}, per le quali $F$ \textit{il genere geometrico sarà $p_g=\varrho$}.

Invero l’esistenza dei due fasci $(C)$ e $(K)$ che caratterizzano le dette $F$ più generali, essendo $p_a=-1$, porta che l’irregolarità di $F$ sia
\[ q\geq\varrho+1 \] e quindi
\[ p_g\geq\varrho; \] ma, d’altra parte, le curve canoniche di $F$, formate di curve $C$, debbono segare ogni $K$ in gruppi della $g_{2\pi-2}^{\pi-1}$ composti con l’involuzione di genere $\varrho$ segata da $(C)$, priva di punti doppi\Note{1}{s212L-1}{Teorema di Painlevé-Castelnuovo. Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}. Libro V, cap.~I, \S\ 9 (vol.~III, pag.~72).}, e perciò debbono appartenere alla serie canonica $g_{2\varrho-2}^{\varrho-1}$ entro il fascio $(C)$. Resulterà dunque:
\[ p_g\leq\varrho \] e pertanto
\[ p_g=\varrho, \] \Qed{c. d. d.}

\leavevmode \Pg{399}Le superficie $F$ più generali, caratterizzate ---~come sopra è detto~--- dall’avere il genere numerico $p_a=-1$ e dal possedere due fasci $(K)$ e $(C)$ di curve irriducibili, cioè

1) un fascio ellittico di curve $K$ di un certo genere $\pi\geq0$ (per cui dall’essere $p_a=-1$ segue $\Delta=0$);

2) e un fascio di genere $p_g$ di curve ellittiche $C$, secantisi in $n=CK\geq1$ punti, si diranno \textit{superficie ellittiche}: e, più precisamente superficie ellittiche \textit{proprie} quelle, per $\pi\geq1$, che non sono riferibili a rigate, e \textit{improprie} quelle, per $\pi=0$, che si riducono a rigate di genere 1.

Il detto nome «\,ellittiche\,» deriva da una rappresentazione parametrica delle superficie nominate che è in rapporto col gruppo $\infty^1$ delle loro trasformazioni in sè di cui discorriamo più avanti, e che è stata indicata da \textsc{P.~Painlevé}\Note{1}{s212R-1}{\textsc{P.~Painlevé}, \textit{\Lang{french}{Leçons sur la théorie analytique des équations differentielles\Sic{269}}}. (Paris, Hermann, 1897).}.

Per riguardo a questa rappresentazione parametrica il numero $n=CK$ riceve il nome di \textit{determinante} della superficie.

La rappresentazione parametrica sopra accennata si traduce nella seguente proprietà geometrica: \textit{Ogni superficie ellittica $F$ ammette un gruppo ellittico $\infty^1$ di trasformazioni birazionali in se stessa, che ha come traiettorie le curve del fascio $(C)$.}

Dimostriamo il teorema, facendo vedere che esiste una trasformazione birazionale di $F$ ---~che lascia invariate tutte le curve $C$~--- in cui si corrispondono due punti $P_o$ e $P'_o$ arbitrariamente scelti sopra una di tali curve, $C_o$. \NP{} Invero si consideri un’altra curva $C$ dello stesso fascio $(C)$ e su di essa si scelga un punto $P$. Se le $C$, fra loro birazionalmente identiche, sono curve ellittiche di modulo generale, vi sono ---~com’è noto~--- \textit{due} trasformazioni di $C_o$ in $C$, che mutano $P_o$ in $P$\Note{2}{s212R-2}{Cfr. p. es. \textsc{Enriques-Chisini}, \textit{Lezioni}. Libro V, cap.~III, \S\ 27 (vol.~III, pag.~262).}; e tra queste trasformazioni una sola\Note{3}{s212R-3}{Cfr.~\textsc{Enriques-Chisini}, l. c., cap.~IV, \S\ 39 (vol.~III, pag.~446).} (razionalmente determinata) fa corrispondere i gruppi sezioni delle curve $K$, che formano su ciascuna una involuzione ellittica $\gamma_n^1$. Pertanto, essendo data su $C_o$ la trasformazione di prima specie $(P_oP'_o)$, viene anche determinata razionalmente con essa \textit{una} trasformazione di prima specie della $C$, in cui ad un punto $P$ risponderà un punto $P'$, per modo che la $(PP')$ si ridurrà alla $(P_oP'_o)$ quando la $C$ si riduca a $C_o$. \NP{} La dimostrazione si estende senza difficoltà ai casi in cui le $C$ sieno curve ellittiche armoniche o equianarmoniche.

\leavevmode \Pg{400}Giova anche osservare che la proprietà stabilita per le superficie ellittiche è caratteristica:

\textit{Ogni superficie $F$ che ammetta un gruppo ellittico $\infty^1$ $\Gamma$ di trasformazioni birazionali in se stessa, è una superficie ellittica, di genere numerico $p_a=-1$, propria o impropria, possedente un fascio ellittico di curve $K$ di genere $\pi(\geq0)$ e un fascio di genere $p_g$ di curve ellittiche $C$.}

Infatti la $F$ dovrà possedere in primo luogo un fascio $(C)$, di un certo genere $\varrho\geq0$, formato dalle traiettorie del gruppo $\Gamma$, che saranno curve ellittiche identiche allo stesso gruppo $\Gamma$. Ma, in secondo luogo, si costruirà su $F$ un fascio ellittico $(K)$, colla costruzione seguente: si consideri sopra $F$ una curva (irriducibile) $L$ e la serie ellittica $\infty^1$ $\{L\}$ costituita dalle sue trasformate mercè le trasformazioni del gruppo $\Gamma$; le curve $L$ della detta serie saranno certo disequivalenti, dovendo segare su una $K$\Sic{270} gruppi di punti disequivalenti, che si corrispondono in una trasformazione di prima specie; però fra i gruppi di curve $L$ uscenti da un punto $P$ variabile sopra $F$, ve ne saranno $\infty^1$ fra loro equivalenti: ciò significa che vi è su $F$ un fascio ellittico di curve su cui le $L$ della serie $\{L\}$ segano gruppi equivalenti. (Cfr.~Cap.~IX, \S\ 11).

Dopo avere costruiti in tal guisa su $F$ i due fasci $(C)$ e $(K)$, si determinano agevolmente i caratteri della superficie. Anzitutto il calcolo dell’invariante di Zeuthen-Segre per $(K)$ ci dà
\[ \Delta=13-12p_a\Sic{271}-p^{(1)}\geq0 \] e quindi
\[ p_a\geq-1\qquad\qquad(p^{(1)}\geq1). \]

D’altra parte la presenza di un fascio ellittico $(K)$ e d’un fascio $(C)$ di genere $\varrho$, porta che (esista su $F$ una serie di $\infty^{\varrho+1}$ curve disequivalenti, e quindi che sia)
\[ \begin{aligned} &p_g-p_a\geq\varrho+1\\ &p_g\geq\varrho. \end{aligned} \]

Infine una considerazione già fatta innanzi vale a stabilire che le curve canoniche di $F$ ---~che per $\varrho>0$ sono formate con $2\varrho-2$ curve $C$~--- debbono dare entro il fascio $(C)$ una serie contenuta nella serie canonica $g_{2\varrho-2}^{\varrho-1}$; dal confronto segue
\[ p_g=\varrho,\qquad p_a=-1. \] \Qed{c. d. d.}

\textit{Osservazione.} -- Da ciò che abbiamo detto si deduce che sopra una superficie ellittica $F$ di determinante $n>1$ si ha una \textit{involuzione, $I_n$, formata dai gruppi di $n$ punti comuni alle $C$ e $K$, che viene \Pg{401}generata da un gruppo abeliano $\Gamma_n$ di trasformazioni birazionali} (permutabili), precisamente dalle trasformazioni del gruppo $\Gamma$ della superficie che lasciano ferme le $C$ e le $K$. Se i gruppi di punti della $I_n$ si assumono come elementi (punti) di una nuova superficie $f$, si ottiene una superficie ellittica di determinante 1, sopra la quale la $F$ viene rappresentata in modo multiplo, secondo $n$; quando sia $p_g=0$, questa superficie ellittica impropria si riduce ad una rigata ellittica, e se si vuole ad un cilindro cubico $f(xy)=0$.

Qui giova rilevare che le \textit{superficie ellittiche $f$ di determinante 1} si definiscono in generale come rappresentative della \textit{varietà $\infty^2$ delle coppie di punti appartenenti ad una curva ellittica $C$ e ad una curva $K$ di genere $\pi$ $(\geq0)$.}

A partire da queste superficie, mediante l’introduzione di irrazionalità algebriche atte a risolvere il gruppo abeliano $\Gamma_n$, si potranno costruire le superficie ellittiche di determinante $n>1$. A tal uopo si può dire, a priori, che occorreranno \textit{un solo radicale} ovvero \textit{due radicali non sovrapposti}, secondo che il detto gruppo $\Gamma_n$ sia \textit{ciclico ovvero abeliano a base due}. Perchè il $\Gamma_n$, che è un gruppo finito di trasformazioni in sè di una curva ellittica $C$, non può avere una base $>2$\Note{1}{s213R-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}. Libro V, cap.~III, \S\ 28 (vol.~III, pag.~271) e cap.~IV, \S\ 39 (vol.~III, pag.~446-451).}. Nel paragrafo seguente, limitandoci in particolare all’ipotesi $p_g=0$, e poi ancora, più precisamente, nel \S\ 16, spieghiamo il senso di questa costruzione, che vale a stabilire l’\textit{esistenza} delle superficie ellittiche, e le condizioni che vi si riferiscono.

\Sec{sec.X.13}{13}{Costruzione delle superficie ellittiche di genere $p_g=0$.}{Costruzione delle superficie ellittiche di genere p\textunderscore{}g=0}

Per costruire le superficie ellittiche (proprie) $F$ di genere $p_g=0$, aventi un qualsiasi determinante $n>1$, prendiamo le mosse dal cilindro cubico $f(xy)=0$, che realizza ---~come si è detto~--- la superficie ellittica (impropria) di genere $p_g=0$ e di determinante 1.

Mediante i due fasci di curve irriducibili $|C|$ e $(K)$, che la caratterizzano, la superficie $F$ si lascerà rappresentare sopra un cilindro $n$-plo $f$, con curva di diramazione composta di un certo numero di sezioni piane normali $c$, per modo che le $K$ abbiano come immagini le generatrici $k$ del cilindro, e le $C$ (traiettorie del gruppo $\infty^1$ di trasformazioni della $F$) rispondano alle sezioni piane normali $c$ dello stesso cilindro. La curva di diramazione del cilindro $n$-plo sarà costituita da un certo numero di curve $c$, cui risponderanno curve multiple del tipo $C=sC_s$.

\leavevmode \Pg{402}Quindi la rappresentazione della superficie ellittica $F$ sul cilindro $n$-plo $f$ deve soddisfare alle seguenti condizioni:

1) che la curva $K$ definita da una $k$ $n$-pla sia irriducibile e contenga una involuzione $g_n$ del tipo ciclico ovvero abeliano (propriamente detto) a base 2;

2) che le curve $C$ corrispondenti alle sezioni piane normali $c$ di $f$, curve $n$-ple senza punti di diramazione, siano generalmente irriducibili.

Osserviamo invero che, se questa condizione 2) non sia soddisfatta, la superficie $F$, rappresentata dal cilindro $n$-plo, non sarà più una superficie (ellittica) di determinante $n$, ma avrà un determinante $<n$, e riuscirà, in generale, di genere $p_g>0$. Così accade, per esempio, per la superficie
\[ \left\{ \begin{aligned} u^2&=(z-a)(z-b)(z-e)(z-d)\,\psi^2(xy)\\ f(xy)&=0 \end{aligned} \right. \] che è una superficie irriducibile $F$ rappresentata sul cilindro doppio, con curva di diramazione composta dalle sezioni piane $z=a$, $z=b$, $z=d$, $z=e$.

Infatti ad una sezione normale generica $c$:
\[ z=c\qquad(c=\text{cost.}) \] risponde sulla detta $F$ una coppia di curve ellittiche distinte
\[ u=\pm\sqrt{(c-a)(c-b)(c-d)(c-e)}\,\psi, \] sicchè le curve $C$ irriducibili che compongono le immagini delle $c$ formano ora un fascio (non più lineare, ma ellittico) di curve unisecanti le $K$; e pertanto il genere geometrico di $F$ vale:
\[ p_g=1. \]

Qui conviene richiamare i criteri perchè una curva ellittica $n$-pla, senza punti di diramazione, sia irriducibile\Note{1}{s214L-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}, Libro V, cap.~IV, \S\ 39 (vol.~III, pag.~446).}. Vi sono due casi possibili: il caso \textit{ciclico} e il caso \textit{abeliano} (base 2). Nel primo caso la curva $n$-pla si costruisce, a partire p. es. da una cubica $f(xy)=0$, estraendo su di essa un radicale $n$-mo che porta sopra un polinomio $\varphi(xy)=0$,
\[ \left\{ \begin{aligned} u^n&=\varphi(xy)\\ f(xy)&=0; \end{aligned} \right. \] affinchè la curva multipla non abbia punti di diramazione, bisogna che i \textit{punti critici}
\[ f=0,\qquad\varphi=0, \] \Pg{403}siano \textit{apparenti}, e perciò che la $\varphi$ presa p. es. d’ordine $n$, abbia tre contatti $n$-punti con $f$. Quindi l’\textit{irriducibilità} della detta curva multipla dipende da ciò che «\,la serie $g_3^2$ a cui appartiene la terna dei punti critici apparenti sia diversa dalla serie segata su $f$ dalle rette del piano\,».

Nel caso abeliano (in cui $n=pq$) la costruzione della curva $n$-pla richiede l’estrazione di due radicali d’indice $p$ e $q$ non sovrapposti, portanti rispettivamente su due polinomi $\varphi(xy)$ e $\psi(xy)$, che è lecito supporre d’ordine $p$ e $q$: affinchè la curva multipla non abbia punti di diramazione, bisogna che le curve $\varphi$ e $\psi$ abbiano con $f$ tre punti di contatto rispettivamente d’ordine $p-1$ e $q-1$, i quali formano così due terne di punti critici apparenti; l’irriducibilità della detta curva multipla importa che le dette terne non appartengono alla $g_3^2$ segata su $f$ dalle rette del piano, ed inoltre che esse soddisfino ad una certa condizione di dissomiglianza.

Sviluppiamo la costruzione indicata nel \textit{caso ciclico}, che s’incontra in particolare quando il determinante $n$ sia un numero primo. Abbiamo dunque che sopra la superficie $F$ l’involuzione $I_n$ costituita dai gruppi $CK$, viene generata da un gruppo ciclico di trasformazioni $\Gamma_n$, d’ordine $n$.

A partire dal cilindro cubico $n$-plo
\[ f(xy)=0, \] fissiamo le sezioni piane normali di diramazione
\[ z=a_1,\quad z=a_2,\quad \Dots\quad z=a_t; \] gli $n$ punti del gruppo $G_n$ che risponde ad un punto generico di $f$ potranno darsi mediante i valori di un radicale
\[ u=\sqrt[n]{(z-a_1)^{r_1}(z-a_2)^{r_2}\,\Dots\,(z-a_t)^{r_t}\cdot\varphi(xy)}, \] soddisfacendo alle condizioni seguenti:

1) Per gli esponenti $r_i<n$ si avrà
\[ r_1+r_2+\Dots+r_t\equiv0\qquad(\mathrm{mod.}\ n), \] altrimenti nascerebbe sulle generatrici del cilindro $f$ un punto di diramazione all’infinito.

2) Se $h_i$ è il massimo comune divisore di $n$ ed $r_i$, sicchè
\[ n=h_i s_i,\qquad r_i=h_i\varrho_i \] nella espressione di $u$ appare il fattore
\[ \sqrt[n]{(z-a_i)^{r_i}}=\sqrt[s_i]{\varepsilon_i(z-a_i)^{\varrho_i}}, \] dove $\varepsilon_i$ è una radice $h_i$-ma dell’unità.

\leavevmode \Pg{404}Così sulla generatrice $n$-pla del cilindro $f$, il punto
\[ z=a_i \] è un punto di diramazione a cui corrisponde sulla $K$ omologa un gruppo $G_n$ (della $g_n$ segata dalle $C$) costituito da $h_i$ gruppi di $s_i$ punti coincidenti. In altre parole, il \textit{punto $z=a_i$} è per la $k$ multipla un punto di \textit{diramazione d’ordine $s_i$}, con
\[ s_i=\frac{n}{h_i}, \] e si ha quindi
\[ \sum\frac{n}{s}(s-1)=2n+2\pi-2 \] (sommatoria estesa ai valori di $s=s_1,\ s_2\,\Dots\,s_t$) designando $\pi$ $(\geq1)$ il genere delle $K$.

3) Ciascuno dei numeri $s_i(i=1,2,\ \Dots\ t)$ è un divisore del minimo comune multiplo dei rimanenti.

Questa proprietà risulta in generale dal carattere abeliano del $\Gamma_n$. Infatti, sulla retta multipla $k$, non essendovi diramazioni all’infinito, il prodotto delle sostituzioni cicliche sui rami della funzione algebrica $u(xyz)$, in ordine ai punti di diramazione $a_i$, equivale all’identità:
\[ S_t\,\Dots\,S_2S_1=1 \] sicchè, per esempio,
\[ S_1^{-1}=S_t\,\Dots\,S_3S_2, \] ossia
\[ S_1^{s_1-1}=S_t\,\Dots\,S_3S_2. \] Ma la sostituzione $S_1^{s_1-1}$ è ciclica di periodo $s_1$ mentre il prodotto $S_t\,\Dots\,S_3S_2$ è ciclico con periodo divisore del minimo comune multiplo di $s_2,s_3,\Dots,s_t$\Note{1}{s215L-1}{Cfr. p. es. \textsc{L.~Bianchi}, \textit{Lezioni sulla teoria dei gruppi di sostituzioni e delle equazioni algebriche secondo Galois} (Pisa, 1900), cap.~III, \S\ 30.}, avendosi
\[ S_t^{s_t}\,\Dots\,S_3^{s_3}S_2^{s_2} =(S_t\,\Dots\,S_3S_2)^{s_2s_3\,\Dots\,s_t}=1. \]

4) Poichè il cilindro $n$-plo $f$ non possiede generatrici di diramazione, il polinomio $\varphi(xy)$ che figura sotto il radicale, nell’espressione di $u$, deve rappresentare un cilindro avente con $f$ un contatto $n$-punto lungo ogni generatrice comune. E perchè le curve $C$ rappresentate dalle $z=\text{cost.}$ siano irriducibili, bisognerà che il gruppo delle generatrici critiche apparenti, non sia equivalente ad un multiplo delle terne di generatrici sezioni dei piani
\[ \alpha x+\beta y+\gamma=0. \]

\leavevmode \Pg{405}Potremo anzi prendere $\varphi$ di ordine $n$, in guisa che $\varphi=0$ tocchi $f=0$ lungo tre generatrici (non giacenti in un piano) con contatto $n$-punto. Invero si riconosce facilmente che, facendo variare $\varphi$ con continuità, la superficie $F$ si conserva birazionalmente identica a se stessa, conservandosi le curve $C$ e $K$ rappresentate rispettivamente dalle sezioni piane $z=\text{cost.}$ e dalle generatrici di $f$. Quindi, se si assume al posto del cilindro $\varphi$ un cilindro $\psi$ d’ordine $nh$, con $h>1$, potremo sostituire a $\psi(xy)$ un polinomio spezzato in un fattore semplice $\varphi$ d’ordine $n$ e in un fattore $n$-plo $\varphi_1^n$ con $\varphi_1$ d’ordine $h-1$:
\[ \psi=\varphi_1^n\varphi; \] così risulterà
\[ u=\varphi_1\sqrt[n]{\varphi(xy)\cdot(z-a_1)^{r_1}\,\Dots\,(z-a_t)^{r_t}}, \] da cui ---~cambiando $u$ in $u\varphi_1$~--- si ottiene appunto l’espressione che volevasi stabilire.

In conclusione: \textit{come tipo delle superficie ellittiche di determinante $n$, appartenenti al caso ciclico, si ha la superficie}
\[ \left\{ \begin{aligned} u&=\sqrt[n]{(z-a\Sic{272})^{r_1}\,\Dots\,(z-a_t)^{r_t}\cdot\varphi(xy)}\\ f(xy)&=0 \end{aligned} \right. \] \textit{dove gli esponenti $r_i$ soddisfano alle condizioni dette innanzi e $\varphi(xy)=0$ è un cilindro d’ordine $n$ che tocca $f$, con contatto $n$-punto, secondo tre generatrici non appartenenti ad un piano.}

La costruzione delle superficie $F$, a partire da un cilindro cubico $n$-plo $f(xy)=0$, si ripete con poche modificazioni nel caso in cui il gruppo sia \textit{abeliano} (a base 2). Senonchè, in luogo di un solo radicale, si avranno ora nell’\textit{espressione di $u$ due radicali non sovrapposti}. Non c’indugeremo su questa costruzione, che più avanti (\S\ 16) sviluppiamo, riferendoci alla famiglia delle superficie $F$ per cui le $K$ come le $C$ siano curve ellittiche. Qui basti avvertire che ancora, come nel caso ciclico, si avrà l’eguaglianza
\[ \sum\frac{n(s-1)}{s}=2n-2\pi\Sic{273}-2, \] e sempre \textit{ciascuno dei numeri $s_i$ dovrà dividere il minimo comune multiplo dei rimanenti.}

\Sec{sec.X.14}{14}{Superficie coi plurigeneri nulli: caratterizzazione delle rigate.}{Superficie coi plurigeneri nulli: caratterizzazione delle rigate}

Abbiamo dimostrato che «\,le superficie irregolari di genere geometrico $p_g=0$, non appartenenti alla famiglia delle rigate, sono superficie ellittiche, di genere numerico $p_a=-1$\,». Vogliamo ora determinare i plurigeneri di queste superficie ellittiche e verificare che codesti \Pg{406}caratteri non possono essere tutti nulli, come accade per le rigate (razionali o no). In tal guisa, ricordando le condizioni di razionalità di Castelnuovo, date dall’annullamento del genere numerico e del bigenere (Cap.~VI, \S~4): $p_a=P_2=0$, la famiglia delle rigate verrà definita dall’annullamento dei plurigeneri, e più precisamente dal seguente teorema: \textit{Condizione necessaria e sufficiente perchè una superficie sia riferibile ad una rigata è che si annullino per essa il quadrigenere e il sestigenere:}
\[ P_4=P_6=0. \]

Consideriamo una superficie (propriamente) ellittica $F$, di genere $p_g=0$ e di determinante $n\geq2$, rappresentata sul cilindro cubico $n$-plo $f(xy)=0$, nel modo innanzi definito, in rapporto ai due fasci caratteristici di essa $(K)$ e $|C|$. Si può determinare la curva canonica virtuale di $F$ sommando alla trasformata della curva canonica del cilindro $f$ la corrispondente della curva di diramazione data su questo cilindro multiplo (cfr.~Cap.~V, \S~7).

Ora la curva canonica virtuale di $f$ si ottiene sottraendo il sistema lineare $2c$, costituito da due sezioni piane normali al cilindro, dal suo sistema aggiunto, che consta delle tre rette sezioni col piano all’infinito; e poichè queste rette sono immagini di curve eccezionali, sopra la $F$, si avrà soltanto da sommare alla trasformata della curva di diramazione la curva virtuale $-2C$ che risponde a $-2c$. Pertanto, designando con $z=a_i$ le componenti della curva di diramazione a ciascuna delle quali risponde una curva multipla $C=s_iC_i$, la curva canonica pura di $F$ verrà data da \[ D-2C=\Sigma(s-1)C_s-2C. \]

Essendo le curve $C$ omologhe alle $c$, irriducibili, si vede tosto che la sottrazione indicata dalla formula precedente non è possibile, e così si conferma che l’anzidetta irriducibilità porta che il genere di $F$ sia $p_g=0$.

Infatti il sistema lineare $|D|$, definito dalla $D=\Sigma(s-1)C_s$, ha la dimensione $x=0$ e perciò non può contenere entro di sè il sistema $|C|$ e tanto meno $|2C|$. Per giustificare questa asserzione si avverta che la curva $D$ essendo formata di componenti ellittiche di grado $0$ dovrà definire a priori un sistema lineare composto colle curve del fascio $|C|$ e con componenti parti aliquote di tali curve:
\[ |D|=|\Sigma(s-1)C_s|=|xC+\Sigma h_sC_s|. \]

Di qui si ricava
\[ |xC|=|\Sigma k_sC_s|, \] con
\[ 0\leq k_s<s\Sic{274}-1, \] \Pg{407}ed è chiaro che una tale relazione non può sussistere per $x>0$ (essendo le $C$ generiche irriducibili) perchè si contraddirebbe al \textit{principio di spezzamento}, in quanto una curva variabile di $(C)$ (irriducibile e perciò connessa) verrebbe a degenerare in parti $C_s$ non connesse fra loro.

Ora dalla formula scritta innanzi passiamo all’espressione delle curve pluricanoniche e quindi al calcolo dei plurigeneri di $F$.

In generale le curve $m$-canoniche saranno date da
\[ |m\Sigma(s-1)C_s-2mC|=|m(t-2)C-m\Sigma C_s|, \] dove la sommatoria si estende ai diversi valori di $s$ che corrispondono alle $t$ curve multiple del fascio $|C|$:
\[ s=s_1,\ s_2,\ \Dots,\ s_t. \]

Se si designa con $x=P_m-1$ la dimensione del sistema $m$-canonico completo, questo sistema si comporrà di $x$ curve $C$ (irriducibili) variabili e di componenti fisse $C_s$, ciascuna da contare un certo numero di volte
\[ h<s. \]

Avremo dunque
\[ |m(t-2)C-m\Sigma C_s|=|xC+\Sigma hC_s|, \] con $0\leq h<s$, la sommatoria essendo estesa ai valori
\[ s=s_1,\ s_2,\ \Dots,\ s_t \] e ai corrispondenti valori di
\[ h=h_1,\ h_2,\ \Dots,\ h_t. \]

Ora dalla precedente relazione, essendo $sC_s=C$, si ricava
\[ |(m(t-2)-x)C|=\left|\Sigma\frac{m+h}{s}C\right|: \] vuol dire che le frazioni $\dfrac{m+h}{s}$ equivalgono a numeri interi:
\[ \frac{m+h}{s}=\varrho, \] ciascuno di questi interi ($\varrho=\varrho_1,\ \varrho_2,\ \Dots,\ \varrho_t$) esprimendo il valore per eccesso della frazione $\dfrac{m}{s}$, ovvero il massimo intero
\[ \left[\frac{m+s-1}{s}\right] \] contenuto in $\dfrac{m+s-1}{s}$.

\leavevmode \Pg{408}In conclusione avremo
\[ x=m(t-2)-\Sigma\left[\frac{m+s-1}{s}\right], \] e quindi \textit{il plurigenere d’ordine $m(\geq2)$ è dato dalla formula} \[ P_m=1+m(t-2)-\Sigma\left[\frac{m+s-1}{s}\right], \] dove si dovrà prendere $P_m=0$ quando la sua espressione risulti negativa.

Facciamo qui $m=2$, tenendo conto che ---~per $s=s_1,s_2,\Dots,s_t$~--- si ha sempre
\[ s\geq2; \] avremo
\[ \left[\frac{s+1}{s}\right]=1,\qquad \Sigma\left[\frac{s+1}{s}\right]=t, \] e quindi \textit{il bigenere vale:}
\[ P_2=t-3. \]

Ora, per $t>3$, si ha certo $P_2>0$ e perciò anche $P_4>0$, $P_6>0$ ecc. Se invece $P_2=0$, essendo esclusa l’ipotesi $t=2$ che porta ad una $F$ riferibile a rigata, si avrà
\[ t=3. \]

Ma, designando con $n$ il determinante di $F$, si ha l’eguaglianza
\[ \Sigma n\Sic{275}(s-1)=2n+2\pi-2, \] da cui (per essere $s_i\geq2$, $\pi\geq1$)
\[ \Sigma\left(1-\frac{1}{s}\right)\geq1\Sic{276}, \] ossia
\[ \begin{aligned} &t-\Sigma\frac{1}{s}\geq1\Sic{277}\\ &\Sigma\frac{1}{s}\leq t-1\Sic{278}. \end{aligned} \]

Per $t=3$ si avrà dunque
\[ \Sigma\frac{1}{s}=\frac{1}{s_1}+\frac{1}{s_2}+\frac{1}{s_3}\leq1. \]

Poniamo che i numeri (interi e positivi) $s_1$, $s_2$, $s_3$ siano in ordine non decrescente:
\[ s_3\geq s_2\geq s_1; \] \Pg{409}la precedente diseguaglianza ci dà
\[ s_1=2,\qquad s_2=3,\qquad s_3\geq6 \] oppure
\[ s_1=2\qquad s_3\geq s_2\geq4, \] ovvero
\[ s_1\geq3\Sic{279},\qquad s_3\geq s_2\geq3, \] o infine
\[ s_3\geq s_2\geq s_1\geq4. \]

Nel primo e nel secondo caso:
\[ \left[\frac{s_1+2}{s_1}\right]=2,\qquad \left[\frac{s_2+2}{s_2}\right]=\left[\frac{s_3+2}{s_3}\right]=1 \] e quindi
\[ P_3=0, \] mentre nel terzo e quarto caso:
\[ \left[\frac{s_1+2}{s_1}\right]=\left[\frac{s_2+2}{s_2}\right]=\left[\frac{s_3+2}{s_3}\right]=1, \] e
\[ P_3=1. \]

Invece, calcolando il quadrigenere
\[ P_4=5-\Sigma\left[\frac{s+3}{s}\right], \] avremo:

nel primo e terzo caso
\[ P_4=0, \]
nel secondo caso
\[ P_4=1 \]
e nel quarto
\[ P_4=2. \]

E per il sestigenere
\[ P_6=7-\Sigma\left[\frac{s+5}{s}\right] \] si troverà:

nel primo e terzo caso
\[ P_6=1, \]
nel secondo caso
\[ P_6=0 \]
e nel quarto
\[ P_6=2. \]

\leavevmode \Pg{410}Per il nostro scopo è sufficiente rilevare che quando $P_2=P_4=0$ (primo e terzo caso della discussione precedente) risulta
\[ P_6\geq1. \]

In conclusione per una superficie ellittica, non riferibile a rigata, uno almeno dei due plurigeneri $P_4$ o $P_6$ sarà diverso da zero:
\[ P_4+P_6\geq1, \] \Qed{c. d. d.}

\textit{Osservazione. -- Le condizioni perchè una superficie sia riferibile ad una rigata si possono anche esprimere annullando il genere d’ordine $12$:}
\[ P_{12}=0. \]

Infatti per le superficie ellittiche, aventi il $P_4\geq1$ o il $P_6\geq1$, risulta certo
\[ P_{12}\geq1. \]

Giova anche rilevare che si avrà
\[ P_{12}=1 \] per le \textit{superficie ellittiche} (con curva canonica virtuale d’ordine zero) possedenti un \textit{fascio ellittico di curve $K$ ellittiche}, ed invece
\[ P_{12}>1 \] per le \textit{superficie ellittiche} possedenti un \textit{fascio ellittico di curve $K$ di genere $\pi>1$}, le cui curve canoniche virtuali segano le $K$ in $2\pi-2$ punti.

Invero la differenza fra le due specie di superficie $F$ consiste in ciò che:

nel caso delle $K$ di genere $\pi=1$ si ha l’\textit{eguaglianza}
\[ 2n=\Sigma\frac{s-1}{s}n \] cioè
\[ t-2=\Sigma\frac{1}{s}, \tag*{1)} \] mentre nel caso delle $K$ di genere $\pi>1$ sussiste la
\[ 2n+2\pi-2=\Sigma\frac{s-1}{s}n \] che porta la \textit{diseguaglianza}
\[ t-2>\Sigma\frac{1}{s}. \tag*{2)} \]

Che nel caso 1) si abbia
\[ P_{12}=1 \] e non $P_{12}>1$, risulta subito, non soltanto dalla formula del $P_{12}$, \Pg{411}sì anche dall’osservare che sulla superficie $F$ possedente due fasci di curve ellittiche non possono aversi curve pluricanoniche (pure) d’ordine $>0$.

Dimostriamo ora che, se sussiste la diseguaglianza 2), si ha necessariamente
\[ P_{12}>1 \] e non $P_{12}=1$. Questa dimostrazione non è una semplice deduzione dalla formula del $P_{12}$, ma esige altresì che si tenga conto di una condizione d’esistenza delle superficie ellittiche (attinente al carattere abeliano del gruppo $\Gamma_n$) già avvertita nel \S~13, cioè che «\,ciascuno dei numeri interi $s_i$ deve dividere il minimo comune multiplo dei rimanenti\,»\Note{1}{s218R-1}{Così appunto la diseguaglianza $P_{12}>1$ viene stabilita nel \S~15 delle Lezioni di \textsc{Enriques-Campedelli} (Seminario mat. di Roma, 1934). Ma nella Nota originale di \textsc{Enriques}, \textit{Sulla classificazione delle superficie algebriche ecc.} (Rendic. Lincei, febbraio 1914) la cosa non è chiarita, per modo che è naturale ritenere trattarsi di una semplice deduzione dalla formula generale che dà il $P_{12}$. Ora questa deduzione sarebbe erronea, come ha osservato \textsc{H.~Geppert} nel suo Bericht \textit{\Lang{ngerman}{Die Klassification der algebraischen Flaechen}} (Jahresbericht der Mathematische Vereinigung, 1931); invero, facendo, per esempio $s\Sic{280}=2$, $s_2=s_3=5$, si trova $P_{12}=1$. \NP{} Perciò il \textsc{Geppert} propone di considerare il $P_{24}$ al posto del $P_{12}$. Ma in realtà per le superficie ellittiche con curve pluricanoniche d’ordine $>0$ si ha già $P_{12}>1$. Il caso di eccezione segnalato non risponde ad un’effettiva superficie ellittica, perchè il $2$ non è divisore del $5$!}.

Scriviamo la formula
\[ P_{12}=12t-23-\Sigma\Sic{281}\frac{s+11}{s}, \] e discutiamo i casi che possono presentarsi per $t>4$, per $t=4$ e per $t=3$.

Per $t>4$ cioè $t\geq5$, si ha
\[ \left[\frac{s_i+11}{s_i}\right]\leq6 \] e perciò è certo
\[ \begin{aligned} &\Sigma\left[\frac{s_i+11}{s_i}\right]\leq24\Sic{282},\\ &P_{12}\geq12t\Sic{283}-47\geq12(t-4)+1>1. \end{aligned} \]

Per $t=4$ il valore minimo del $P_{12}$:
\[ P_{12}=12(t-4)+1=1, \] \Pg{412}si raggiunge soltanto quando tutti e quattro i numeri $s_i$ siano eguali a $2$:
\[ s_1=s_2=s_3=s_4=2, \] sicchè sussista l’eguaglianza 1), perchè solo in questo caso sarà per ciascuno di essi
\[ \left[\frac{s_i+11}{s_i}\right]=6; \] se invece uno di codesti numeri supera $2$, come è richiesto dalla diseguaglianza 2), per esempio se
\[ s_4\geq3, \] si ha
\[ \left[\frac{s_4+11}{s_4}\right]\leq4 \] e quindi
\[ P_{12}\geq3. \]

Sia infine $t=3$, e si scrivano tutte le soluzioni intere della diseguaglianza
\[ \begin{aligned} &\frac{1}{s_1}+\frac{1}{s_2}+\frac{1}{s_3}<1\\ &(s_1\leq s_2\leq s_3), \end{aligned} \] soddisfacenti alla condizione che ciascuno degli $s_i$ divida il comune multiplo dei rimanenti. Si avrà
\[ \left\{ \begin{aligned} s_1&=2,&\qquad s_2&=4,&\qquad s_3&=8,\\ s_1&=2,& s_2&=5,& s_3&=10,\\ s_1&=2,& s_2&\geq6,& s_3&\geq s_2,\\ s_1&=3,& s_2&\geq3,& s_3&>3,\\ s_1&>4\Sic{284},& s_2&\geq s_1,& s_3&\geq s_2. \end{aligned} \right. \]

In tutti questi casi si ha
\[ \begin{aligned} &\Sigma\left[\frac{s+11}{s}\right]<12\\ &P_{12}>1, \end{aligned} \] \Qed{c. d. d.}

\Sec{sec.X.15}{15}{Nota storica.}{Nota storica}

La classificazione delle superficie irregolari di genere $p_g=0$ ($p_a<0$), la dimostrazione che quelle che non siano riferibili a rigate sono superficie ellittiche, contenenti un fascio ellittico di curve \Pg{413}ammettenti un gruppo $\infty^1$ di trasformazioni in se stesse, infine\Sic{285} $K$ di genere $\pi\geq1$ e un secondo fascio lineare di curve ellittiche $C$, la caratterizzazione delle rigate coll’annullamento del quadrigenere e del sestigenere, costituiscono l’oggetto della memoria di \textsc{F.~Enriques} «\,Sulle superficie algebriche di genere geometrico zero\,», pubblicata nei Rendiconti del Circolo matematico di Palermo, del 1905. Tuttavia (a prescindere da qualche imprecisione minore) la dimostrazione di questi risultati lasciava una lacuna, per quel che si riferisce al lemma II dei \S\S~6, 7, 8; giacchè l’esistenza di una seconda curva ellittica essenzialmente distinta dalla parabicanonica $C$, veniva inferita semplicemente da ciò che le curve del sistema $\{K''\}$, secondo paraggiunto ad una $K$, passanti per un gruppo bicanonico di questa, debbono formare un sistema $\infty^1$ d’indice $>1$: infatti non è escluso che le curve spezzate di codesto sistema che contengono come parte la detta $K$, si riducano ad una sola da contarsi più volte. \NP{} Per colmare questa lacuna lo stesso autore ha escogitato il ragionamento che si appoggia sulla costruzione di curve secanti le $K$ in gruppi della serie semiquadricanonica o, in generale, parte aliquota di un multiplo della serie canonica. Questo procedimento è stato esposto da lui in una Nota dell’Accademia dei Lincei, del 1930\Note{1}{s219R-1}{\textsc{Enriques}, \textit{Sopra le superficie algebriche trasformabili in rigate.} (Luglio, 1930).} e quindi da \textsc{Enriques-Campedelli}, nelle «\,Lezioni sulla classificazione delle superficie algebriche particolarmente di genere zero\,». (Seminario matematico di Roma, 1934).

Ma anche nella nuova dimostrazione rimane un punto debole d’ordine delicato, perchè non è lecito ritenere a priori, come si fà provvisoriamente coll’ipotesi II dei \S\S~6, 7 e 8, che, essendo data o aggiunta al campo di razionalità di una curva $K$, una serie lineare, si possa determinarne razionalmente \textit{un} gruppo. Fortunatamente ci è riuscito di superare la difficoltà riconoscendo che l’ipotesi II è verificata per qualche multiplo della serie suddetta, in guisa da giustificare il procedimento costruttivo di curve parapluricanoniche essenzialmente distinte.

Dobbiamo ancora aggiungere un rilievo concernente il caso in cui le nostre superficie posseggano un fascio ellittico di curve $K$ ellittiche (birazionalmente identiche); per essere rigorosa la costruzione delle traiettorie $C$, o meglio la dimostrazione che anch’esse sono ellittiche, si deve escludere il dubbio che talune fra codeste $K$ possano degenerare in curve multiple (dimostrazione che, per $p_a=-1$, non possono aversi superficie paraellittiche): questa \Pg{414}precisazione~--- che si basa sull’analisi della singolarità nascente dall’incrocio di due curve di diramazione (\textsc{Chisini}) trovasi nelle «\,Lezioni\,» di \textsc{Enriques-Campedelli} del 1934 (\S~12).

Infine per quel che concerne la costruzione effettiva delle superficie ellittiche, la Memoria originale di \textsc{Enriques} del 1905 contemplava soltanto il caso ciclico. I primi esempi relativi al caso abeliano (a base due) sono stati messi in luce da \textsc{G.~Bagnera} e \textsc{M.~De Franchis} nel loro studio «\,Sopra le superficie algebriche che danno\Sic{286} le coordinate del punto generico esprimibili con funzioni meromorfe quadruplamente periodiche di due parametri\,»\Note{1}{s220L-1}{R. Accademia dei Lincei, $1907_1$.}.

Infine, la costruzione generale di tutte le superficie ellittiche (che si riconduce alla risoluzione di equazioni abeliane con gruppo a base due) è stata sviluppata da \textsc{O.~Chisini} nelle Note su «\,Le superficie ellittiche il cui determinante è un numero composto\,» del 1921\Note{2}{s220L-2}{R. Accademia dei Lincei, $1921_2$.}.

\Sec{sec.X.16}{16}{Superficie con curve pluricanoniche d’ordine zero: tipi con curve ellittiche $K$ di modulo generale.}{Superficie con curve pluricanoniche d’ordine zero: tipi con curve ellittiche K di modulo generale}

Nel \S~14, e in particolare nell’Osservazione che lo chiude, abbiamo dimostrato che:

\textit{Le superficie propriamente ellittiche di generi $p_g=0$ e $p_a=-1$, si distinguono dalle rigate per avere il 12-genere.}
\[ P_{12}>0, \] \textit{anzichè}
\[ P_{12}=0. \]

\textit{Più precisamente le superficie ellittiche con $p_g=0$ e $p_a=-1$ danno luogo a due famiglie:}

1) \textit{superficie con curva canonica virtuale d’ordine zero, caratterizzate dal possesso di un fascio ellittico di curve $K$ di genere $\pi=1$;}

2) \textit{superficie con curva canonica virtuale d’ordine $2\pi-2$, che contengono un fascio ellittico di curve $K$ di genere $\pi>1$.}

\textit{Le prime} (su cui ogni sistema lineare puro di genere $p$ ha il grado $n=2p-2$) \textit{hanno il}
\[ P_{12}=1, \] \Pg{415}\textit{mentre le seconde} (per cui $n<2p-2$) \textit{posseggono sistemi lineari di dimensione $r>0$ di curve pluricanonice\Sic{287}} (di genere $p^{(1)}=1$) \textit{ed hanno il} \[ P_{12}\geq2. \]

Ora vogliamo stringere più da vicino la classificazione delle superficie 1) per cui $P_{12}=1$, mostrando che esse danno luogo a pochi tipi ben determinati, di cui possiamo scrivere le equazioni.

Riferiamoci alle superficie ellittiche $F$ della famiglia 1); conviene distinguere i casi in cui:

\textit{Le curve ellittiche $K$} (fra loro birazionalmente identiche) \textit{hanno modulo generale}, ovvero \textit{le $K$ sono armoniche}, o \textit{sono equianarmoniche}.

Incominciamo qui dal \textit{caso generale}: proveremo che la superficie $F$ ha il \textit{determinante} $n=2$ (caso ciclico) oppure $n=4$ (caso abeliano).

A tal uopo occorre considerare l’involuzione $g_n^1$ segata sopra una curva ellittica $K$ dalle traiettorie $C$. Questa involuzione è generata da un gruppo abeliano $\Gamma_n$ e, per essere razionale (anzichè di genere $1$), dovrà contenere qualche trasformazione involutoria $I$ di seconda specie ($g_2^1$). Ora, se il gruppo $\Gamma_n$ non si riduce al $\Gamma_2$ costituito da una $I$ e dall’identità (siccome i prodotti di due $I$ sono trasformazioni $\pi$ di prima specie) il $\Gamma_n$ dovrà contenere tante trasformazioni $\pi$ quante $I$, diciamo $m$ delle une e delle altre: $n=2m$. Più precisamente le $\pi$ permutabili con una $I$ saranno involutorie, e quindi il gruppo abeliano $\Gamma_n$ generato dalle dette $\pi$ ed $I$ sarà il $\Gamma_4$ diedrico formato da due involuzioni $I$, una involuzione $\pi$ e l’identità.

Dunque la nostra superficie $F$ con un fascio di \textit{curve ellittiche $K$ di modulo generale sarà di determinante $n=2$ o $n=4$, e la relativa $g_n^1$ definita sopra una $K$ apparterrà ad uno dei due tipi seguenti:}

\textit{a)} $n=2,\quad g_n^1=g_2^1,$

\textit{b)} $n=4,\quad g_n^1=g_4^1$ \textit{abeliana e diedrica, generata da due trasformazioni di seconda specie permutabili, il cui prodotto è una $\gamma_2^1$ di prima serie\Sic{288}.} \NP{} Nel primo caso si può assumere come \textit{tipo della superficie $F$ di determinante $n=2$, quello che è definito dalle equazioni:}
\[ \left\{ \begin{aligned} u&=\sqrt{(z-a_1)(z-a_2)(z-a_3)(z-a_4)\varphi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{I}_a$} \] dove $f$ è un cilindro cubico e $\varphi$ un cilindro quadrico che ha con esso un contatto bipunto lungo tre generatrici, non giacenti in un piano.

Nel secondo caso si tratta di costruire, nel piano $(u\,z)$, la curva \Pg{416}ellittica $K$ contenente una $g_4^1$ diedrica, a partire dalla corrispondente rappresentazione sopra la retta quadrupla $k$ ($u=0$).

Questa costruzione si può spiegare in rapporto alla teoria generale delle equazioni abeliane\Note{1}{s221L-1}{Cfr. p. es. L.~\textsc{Bianchi}, op. cit., cap.~IV, \S~76.}, ovvero riferendosi più specialmente alle nozioni che concernono le curve ellittiche\Note{2}{s221L-2}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~IV, \S~39 (vol.~III).}, come qui faremo.

Osserviamo che la nostra $g_4^1$ diedrica (su $K$) possiede 8 punti doppi che si distribuiscono in due quaterne: una quaterna di punti doppi della prima $g_2^1$ costituita da due coppie di punti coniugati della seconda
\[ A_1\,A_2 \qquad \text{e} \qquad B_1\,B_2, \] ed una quaterna di punti doppi della seconda $g_2^1$ costituita da due coppie della prima
\[ D_1\,D_2 \qquad \text{e} \qquad E_1\,E_2. \]

Quindi la retta quadrupla $k$ avrà 4 punti di diramazione (doppi):
\[ a\,b\,d\,e, \] e il campo di razionalità della $K$ si potrà definire ponendo
\[ u=\sqrt{\varphi\cdot(z-a)(x\Sic{289}-b)}\pm\sqrt{\psi\cdot(z-d)(z-e)}, \] (con $\varphi$ e $\psi$ costanti rispetto a $z$ ed $u$) in guisa che ai due punti di diramazione $a$ e $b$ rispondano le coppie di punti doppi $A_1\,A_2$ e $B_1\,B_2$, e ai punti $d$ ed $e$ rispondano le coppie di punti doppi $D_1\,D_2$ e $E_1\,E_2$.

Che, effettivamente, l’equazione sopra scritta rappresenti la $K$ ellittica rispondente alla nostra $k$ quadrupla, si prova da ciò che la curva rappresentata possiede una $g_4^1$ con 8 punti doppi, e d’altronde ---~liberando l’equazione stessa dai radicali~--- si ha un’equazione di 4\textsuperscript{o} grado in $z$ ed $u$, che è di 2\textsuperscript{o} grado in $z$, e definisce una quartica avente un punto doppio nel punto all’infinito dell’asse $z$ ed un altro punto doppio infinitamente vicino. Aggiungasi che le due trasformazioni di seconda specie, cioè le $g_2^1$ dotate ciascuna di 4 punti doppi, da cui è formata la $g_4^1$ diedrica, si lasciano rappresentare mediante equazioni
\[ \begin{aligned} u'&=\frac{\varphi\cdot(z-a)(z-b)-\psi\cdot(z-e)(z-d)}{u}\\ u''&=\frac{\psi\cdot(z-d)(z-e)-\varphi\cdot(z-a)(z-b)}{u}, \end{aligned} \] \Pg{417}come risulta dall’identità:
\[ \begin{aligned} &\frac{\varphi\cdot(z-a)(z-b)-\psi\cdot(z-d)(z-e)} {\sqrt{\varphi\cdot(z-a)(z-b)}+\sqrt{\psi\cdot(z-d)(z-e)}}\\ &=\sqrt{\varphi\cdot(z-a)(z-b)}-\sqrt{\psi\cdot(z-d)(z-e)}. \end{aligned} \]

Pertanto le equazioni della \textit{superficie ellittica $F$ di determinante $n=4$, con $K$ di modulo generale, si potranno ridurre al tipo:}
\[ \left\{ \begin{aligned} u&=\sqrt{(z-a)(z-b)\cdot\varphi(xy)}+\sqrt{(z-d)(z-e)\cdot\psi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{I}_b$} \] dove $f$ è un cilindro cubico e $\varphi$ e $\psi$ sono due cilindri quadrici che toccano $f$ secondo due terne di generatrici, non giacenti in un piano e non equivalenti.

\Sec{sec.X.17}{17}{Segue: Caso armonico.}{Segue: Caso armonico}

Nel caso armonico oltre alla $g_2^1$ e alla $g_4^1$ del caso generale, si potrà avere sopra la curva ellittica $K$ una $g_n^1$ ciclica o abeliana, i cui gruppi di $n$ punti siano trasformati in sè da una trasformazione singolare del quart’ordine. Infatti le curve ellittiche armoniche posseggono, oltre le trasformazioni ordinarie di prima e seconda specie, $\pi$ ed $I$, due serie continue $\infty^1$ di trasformazioni singolari del 4\textsuperscript{o} ordine, $\omega$ e $\tau$, le quattro specie di trasformazioni essendo legate fra loro dalle relazioni seguenti\Note{1}{s221R-1}{Cfr. p. es. \textsc{Enriques-Chisini}, \textit{Lezioni}, Libro V, cap.~III, \S~27 (vol.~III, pag.~260).}: \[ \begin{aligned} \pi\omega&=\omega_1 & \omega_1\omega&=I & I\omega&=\tau & \tau\omega&=\pi\\ \pi I&=I_1 & I_1I&=\pi & \omega I&=\tau & \tau I&=\omega\\ \pi\tau&=\tau_1 & \tau_1\tau&=I & I\tau&=\omega & \omega\tau&=\pi\\ \pi_1\pi&=\pi_2 & I\pi&=I_1 & \omega\pi&=\omega_1 & \tau\pi&=\tau_1. \end{aligned} \]

Si possono classificare i varii tipi di $g_n^1$ ciclica o abeliana appartenenti ad una curva ellittica armonica $K$, partendo dall’osservazione che, se il relativo gruppo $\Gamma_n$ non è generato da sole trasformazioni ordinarie (corrispondenti a $K$ di modulo generale), esso dovrà contenere un sottogruppo invariante $\Gamma_4$ generato da una trasformazione singolare $\omega$ o $\tau$. Ora questo $\Gamma_4$ dà luogo ad una $g_4^1$ con due punti quadrupli $A$ e $B$ e a una coppia di punti doppi $D_1$ e $D_2$ (formanti un gruppo della $g_4^1$), la quale conduce a rappresentare la $K$ sopra una retta quadrupla $k$ ($u=0$) con due punti di diramazione quadrupli: $z=a$ e $z=b$, e un punto di diramazione doppio: $z=d$.

\Goon{} \Pg{418}Se la $g_n^1$ non è esaurita dalla detta $g_4^1$ (cioè se $n>4$), il gruppo $\Gamma_n$ dovrà contenere le trasformazioni che rispondono alle proiettività della retta quadrupla trasformanti in sè il punto $d$ e permutanti i due punti $A$ e $B$\Sic{290}: e queste trasformazioni generano un $\Gamma_8$ abeliano, formato da 4 trasformazioni singolari del 4\textsuperscript{o} ordine, due $\omega$ e due $\tau$, da 2 involuzioni di seconda specie $I$, e da 2 trasformazioni $\pi$ di prima specie: una involuzione $\gamma_2^1$ e l’identità. \NP{} In conclusione la $g_n^1$ non generata da sole trasformazioni ordinarie, sulla \textit{curva ellittica armonica $K$}, apparterrà ad uno dei due tipi seguenti:

\textit{a}) $n=4$, $g_4^1$ ciclica generata da una trasformazione singolare del 4\textsuperscript{o} ordine: $\omega$ o $\tau$; e

\textit{b}) $n=8$, $g_8^1$ generata da un gruppo abeliano $\Gamma_8$ contenente 4 trasformazioni singolari cicliche del 4\textsuperscript{o} ordine (due $\omega$ e due $\tau$) e 4 trasformazioni ordinarie: due $I$ e due $\pi$, (cioè una $\gamma_2^1$ e l’identità).

Nel \textit{primo caso} la $K$ ellittica rappresentata sulla $k$ quadrupla, coi punti di diramazione $a$, $b$ e $d$, si realizza nel piano ($z\,u$) scrivendo, per esempio:
\[ u=\sqrt[4]{\varphi\cdot(z-a)(z-b)(z-d)^2} \] con $\varphi$ costante (rispetto a $z$ ed $u$).

L’equazione scritta risponde ad una certa scelta delle sostituzioni sui rami della funzione algebrica $u(z)$, in rapporto alle curve di diramazione $z=a,\ b,\ d$; se invece si assumono le sostituzioni inverse avremo il \textit{tipo simile} ma birazionalmente distinto:
\[ u=\sqrt[4]{\varphi\cdot(z-a)^3(z-b)^3(z-d)^2}. \]

Quindi \textit{le superficie ellittiche armoniche di determinante $n=4$, caso ciclico, possono ridursi al tipo rappresentato dalle equazioni:}
\[ \left\{ \begin{aligned} u&=\sqrt[4]{(z-a)(z-b)(z-d)^2\cdot\varphi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{II}_a$} \] o ad un \textit{tipo simile}: dove $f$ è un cilindro cubico e $\varphi$ un cilindro del quarto ordine toccante $f$ con contatto quadripunto lungo tre generatrici, non giacenti in un piano. I tipi simili che diversificano, come si è detto, per la scelta delle sostituzioni sui rami di $u$, pur essendo birazionalmente distinti, hanno però i medesimi caratteri.

Nel caso propriamente abeliano possiamo ancora realizzare nel piano ($uz$) un tipo della curva ellittica $K$, che contenga una $g_8^1$ con due gruppi costituiti ciascuno di due punti quadrupli e un gruppo costituito di quattro punti doppi: per ciò si tratta di costruire una \Pg{419}retta 8-pla con tre punti di diramazione
\[ z=a,\qquad z=b,\qquad z=d \] in modo che ai primi due risponda una sostituzione sui rami ciclica del 4\textsuperscript{o} ordine, mentre al terzo risponda una semplice sostituzione di periodo 2.

Questa costruzione si effettua secondo i principii generali della teoria delle equazioni abeliane\Note{1}{s222R-1}{Cfr. p. es., L.~\textsc{Bianchi}, \textit{Lezioni sulla teoria dei gruppi di sostituzioni e delle equazioni algebriche secondo Galois.} (Pisa, 1900) cap.~III, \S~30.}, e d’altronde la formula che così si ottiene si giustifica a posteriori\Note{2}{s222R-2}{Cfr.~O.~\textsc{Chisini}, \textit{Le superficie ellittiche il cui determinante è un numero composto.} Rendic. Lincei, s. V, vol.~XXX, $1921_2$.} riconoscendo le sostituzioni sui rami che corrispondono ai punti di diramazione, di cui si è detto innanzi.

Diciamo che la curva $K$ può ridursi al tipo rappresentato dalle equazioni
\[ u=\sqrt{(z-b)(z-d)\cdot\varphi}+\sqrt[4]{(z-a)(z-b)^3\cdot\psi} \] o ad un \textit{tipo simile} (che ne differisce per una diversa scelta delle sostituzioni anzidette): dove si designano con $\varphi$ e $\psi$ delle costanti (rispetto ad $u$ e $z$).

Per giustificare l’asserto, si distinguano gli 8 rami di $u$ con due indici:
\[ \begin{aligned} &u_{11}\qquad u_{12}\qquad u_{13}\qquad u_{14}\\ &u_{21}\qquad u_{22}\qquad u_{23}\qquad u_{24}, \end{aligned} \] facendo corrispondere il primo indice ai due valori $+\sqrt{}$ e $-\sqrt{}$, del radicale quadratico che entra nell’espressione di $u$, e il secondo ai quattro valori $+\sqrt[4]{},\ i\sqrt[4]{},\ -\sqrt[4]{},\ -i\sqrt[4]{}$ del radicale del 4\textsuperscript{o} ordine.

Al punto di diramazione $z=a$ risponderà la sostituzione sui rami
\[ S_a=(u_{11}\,u_{12}\,u_{13}\,u_{14})(u_{21}\,u_{22}\,u_{23}\,u_{24}). \]

E al punto $z=b$ risponderà egualmente una sostituzione ciclica del 4\textsuperscript{o} ordine, cioè la
\[ S_b=(u_{11}\,u_{24}\,u_{13}\,u_{22})(u_{12}\,u_{21}\,u_{14}\,u_{23}). \]

Invece al punto $z=d$ risponderà la sostituzione a periodo 2:
\[ S_d=(u_{11}\,u_{21})(u_{12}\,u_{22})(u_{13}\,u_{23})(u_{14}\,u_{24}). \]

Si ottengono così tre sostituzioni che, per moltiplicazione, generano un gruppo abeliano d’ordine 8, avente la struttura del nostro $\Gamma_8$ sopra indicato.

\leavevmode \Pg{420}Si aggiunga che le sostituzioni anzidette soddisfano alla condizione d’esistenza\Note{1}{s223L-1}{Cfr. p. es., \textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~IV, \S~38 (vol.~III, pag.~429).} della funzione algebrica $u(z)$, (non diramata nel punto $z=\infty$), cioè che
\[ S_d\,S_b\,S_a=1; \] appunto in vista di tale condizione si è dovuto attribuire l’esponente 3 (anzichè 1) al termine $z-b$ che figura sotto il radicale del 4\textsuperscript{o} ordine.

In tal guisa la funzione $u(z)$ realizza la richiesta curva ellittica $K$ con $g_8^1$ abeliana, e ne porge anzi il \textit{tipo}, sebbene possa aversi anche un altro \textit{tipo simile}, irriducibile per trasformazioni birazionali, quale è dato da\NoteText{2}{s223L-2}{Dal punto di vista proiettivo la curva $K$ rappresentativa della funzione $u(z)$ avrà: in corrispondenza al punto di diramazione $z=a$ una tangente (parallela all’asse $u$) con due contatti quadripunti, e in corrispondenza a $z=b$ un tacnodo in cui si toccano due rami lineari con contatto quadripunto (che così importa \textit{due} punti quadrupli della $g_8^1$), infine corrispondentemente a $z=d$ una tangente quadrupla, con quattro contatti semplici.}
\[ u=\sqrt{(z-a)(z-b)^3\cdot\varphi}\Sic{291}+\sqrt[4]{(z-a)(z-d)\cdot\psi}\,\NoteMark{2}{s223L-2}: \] altri tipi che apparentemente si presentano, si riducono a quelli qui indicati, con semplici scambi dei nomi delle curve di diramazione.

Conviene aggiungere che le due sostituzioni sui rami della $u$ nell’intorno dei punti di diramazione $z=a$ e $z=b$ si estendono in trasformazioni birazionali, dello stesso ordine 4, fra i punti della curva $K$ la cui equazione
\[ \theta(zu)=0 \] si ottiene eliminando i radicali che figurano nell’espressione di $u$; e analogamente si dica per la sostituzione di periodo 2 relativa al punto $z=d$.

Infatti si può provare, per esempio, che $u_{12}$ è funzione razionale di $u_{11}$ e di $z$; ciò segue dal considerare le due equazioni soddisfatte per un medesimo valore di $z$:
\[ \theta(uz)=0,\qquad\theta(u'z)=0 \] e la loro resultante
\[ R(uu')=0: \] questa, insieme alla $\theta(uz)=0$, definisce $u'(uz)$, come funzione razionale.

\leavevmode \Pg{421}Ora possiamo scrivere le \textit{equazioni di una superficie ellittica, tipo armonico, di determinante $n=8$:}
\[ \left\{ \begin{aligned} u&=\sqrt[2]{(z-a)(z-b)^3\cdot\varphi(xy)}\Sic{292}+\sqrt[4]{(z-b)(z-d)\cdot\psi(xy)},\\ f(xy)&=0 \end{aligned} \right. \tag*{$\mathrm{II}_b$} \] dove $f$ rappresenta un cilindro cubico e $\varphi$ e $\psi$ possono supporsi due cilindri, l’uno del 2\textsuperscript{o} e l’altro del 4\textsuperscript{o} ordine, il primo tangente ad $f$ secondo 3 generatrici e il secondo tangente ad esso con contatto quadripunto secondo altre 3 generatrici. Perchè la superficie $F$ risulti proprio di determinante $n=8$ (irriducibilità delle curve $C$ che rispondono su di essa a $z=\text{cost.}$) converrà supporre che le due terne di generatrici di contatto di $f$ e $\varphi$ e di $f$ e $\psi$ non giacciano in piani, sicchè per $z=\text{cost.}$ risultino irriducibili le due curve
\[ u=\sqrt[2]{(z-a)(z-b)^3\cdot\varphi(xy)}\Sic{293},\qquad f(xy)=0 \] ed
\[ u=\sqrt[4]{(z-b)(z-d)\cdot\psi(xy)}\Sic{294},\qquad f(xy)=0, \] e ancora che le due curve
\[ u=\sqrt[2]{(z-a)(z-b)^3\cdot\varphi(xy)}\Sic{295} \qquad\text{ed}\qquad u=\sqrt[4]{(z-b)(z-d)\cdot\psi(xy)} \] siano birazionalmente distinte\Note{1}{s223R-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~IV, \S~33 (vol.~III, pag.~452).}: ciò importa che la terna $g_1\,g_2\,g_3$ delle generatrici di contatto quadripunto di $\psi$ con $f$ sia \textit{dissimile} dalla terna $g'_1\,g'_2\,g'_3$ delle generatrici di contatto di $\varphi$ ed $f$, cioè contata due volte, costituisca una sestina non equivalente a quella che si ottiene sommando alla $g'_1\,g'_2\,g'_3$ tre generatrici di $f$ che giacciano in un piano.

\Sec{sec.X.18}{18}{Caso equinarmonico\Sic{296}.}{Caso equinarmonico}

Nel caso equianarmonico, se la curva ellittica $K$ contiene una $g_n^1$ che non sia generata da semplici trasformazioni ordinarie ($n=2,\ 4$), essa dovrà venir generata da un gruppo $\Gamma_n$ di trasformazioni, ciclico o abeliano (a base due), che contenga qualche trasformazione singolare del 3\textsuperscript{o} o del 6\textsuperscript{o} ordine. Infatti le curve ellittiche equianarmoniche posseggono, oltre le trasformazioni ordinarie di prima e di seconda specie, $\pi$ ed $I$, due serie continue $\infty^1$ di trasformazioni singolari cicliche del 3\textsuperscript{o} ordine, $\omega$ e $\tau$, e altre due serie di trasformazioni singolari cicliche del 6\textsuperscript{o} ordine, $\sigma$ e $\varrho$\Note{2}{s223R-2}{\textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~III, \S~27 (vol.~III, pag.~260-63).}. E le \Pg{422}trasformazioni dei vari tipi sono legate fra loro dalle seguenti relazioni:
\[ \left\{ \begin{aligned} \pi\sigma&=\sigma_1 & \sigma_1\sigma&=\tau & \tau\sigma&=I & I\sigma&=\omega & \omega\sigma&=\varrho & \varrho\sigma&=\pi\\ \pi\tau&=\tau_1 & \tau_1\tau&=\omega & \omega\tau&=\pi & \sigma\tau&=I & I\tau&=\varrho & \varrho\tau&=\sigma\\ \pi I&=I_1 & I_1I&=\pi & \sigma I&=\omega & \omega I&=\sigma & \tau I&=\varrho & \varrho I&=\tau\\ \pi\omega&=\omega_1 & \omega_1\omega&=\tau & \pi\Sic{297}\omega&=\pi & \sigma\omega&=\varrho & \varrho\omega&=I & I\omega&=\sigma\\ \pi\varrho&=\varrho_1 & \varrho_1\varrho&=\omega & \omega\varrho&=I & I\varrho&=\tau & \tau\varrho&=\sigma & \sigma\varrho&=\pi. \end{aligned} \right. \]

Ora per la $g_n$ abeliana non generata da trasformazioni ordinarie sulla \textit{curva $K$ equianarmonica}, saranno possibili \textit{tre casi}:

\textit{a}) $n=3$, $g_3^1$ ciclica generata da una trasformazione singolare del 3\textsuperscript{o} ordine, $\omega$ o $\tau$;

\textit{b}) $n=6$, $g_6^1$ ciclica, generata da una trasformazione singolare del 6\textsuperscript{o} ordine, $\sigma$ o $\varrho$;

\textit{c}) $n=9$, $g_9^1$ abeliana (a base due) il cui gruppo contiene tre trasformazioni singolari cicliche del 3\textsuperscript{o} ordine, fra loro permutabili, diciamo $\omega\,\omega_1\,\omega_2$, altre tre trasformazioni cicliche c. s. $\tau=\omega^2,\ \tau_1=\omega_1^2,\ \tau_2=\omega_2^2$, ed infine tre trasformazioni ordinarie di prima specie $\pi,\ \pi^2,\ \pi^3=1$.

Questa classificazione può essere facilmente giustificata a partire dall’osservazione che il gruppo $\Gamma_n$ deve contenere un sottogruppo ciclico invariante $\Gamma_3$, generato da una trasformazione singolare $\omega$ o $\tau$. Siccome il $\Gamma_3$ genera una $g_3^1$ ciclica con tre punti tripli, siamo condotti ad esaminare le trasformazioni di $K$ che rispondono alle proiettività mutanti in sè una retta tripla del tipo
\[ u^3=(z-a)(z-b)(z-d); \] le quali sono:

1) le involuzioni, p. es. $(ab)(dd)$, che danno come doppio un punto della terna $(abd)$ e che scambiano fra loro gli altri due punti; e

2) le proiettività cicliche $(abd)$ o $(adb)$.

Ora l’aggiunta al $\Gamma_3$ di una trasformazione del tipo 1) riesce ad ampliare il $\Gamma_3$ stesso in un $\Gamma_6$ ciclico (con un punto sestuplo, due punti tripli e tre punti doppi) che non è contenuto in un gruppo abeliano più ampio; mentre l’aggiunta di una trasformazione $(abd)$ del tipo 2) porta ad un $\Gamma_9$ abeliano, contenente tre trasformazioni singolari del terz’ordine, il quale non è a sua volta contenuto in un gruppo abeliano più ampio.

Possiamo costruire facilmente le curve equianarmoniche $K$ che rispondono alle anzidette $g_n^1$ abeliane, per
\[ n=3,\qquad 6,\qquad 9, \] e quindi le corrispondenti superficie ellittiche.

\leavevmode \Pg{423}Avremo come \textit{tipo delle superficie ellittiche equianarmoniche di determinante $n=3$} (caso ciclico) \textit{le superficie}:
\[ \left\{ \begin{aligned} u&=\sqrt[3]{(z-a)(z-b)(z-d)\cdot\varphi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{III}_a$} \] dove $f$ è un cilindro cubico e $\varphi$ un altro cilindro dello stesso ordine, che tocchi $f$ con contatto tripunto secondo tre generatrici non giacenti in un piano.

E avremo come \textit{tipo delle superficie ellittiche equianarmoniche di determinante $n=6$} (caso ciclico) \textit{le superficie}:
\[ \left\{ \begin{aligned} u&=\sqrt[6]{(z-a)(z-b)^2(z-d)^3\cdot\varphi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{III}_b$} \] dove $f$ designa un cilindro cubico e $\varphi$ un altro cilindro del 6\textsuperscript{o} ordine che tocca $f$ con contatto sestipunto, secondo tre generatrici non appartenenti ad un piano.

Nel caso propriamente abeliano, in cui si tratta delle superficie ellittiche equianarmoniche $F$ di determinante $n=9$, si può riuscire alla costruzione di un tipo della $F$, in modo analogo a quello tenuto pel caso armonico ($n=8$).

A tal uopo occorre costruire la curva ellittica equianarmonica $K$ del piano ($uz$) che viene rappresentata sopra una retta multipla d’ordine 9 ($u=0$), immagine della nostra $g_9^1$ abeliana, generata da due trasformazioni singolari del 3\textsuperscript{o} ordine, fra loro permutabili. Come tipo si potrà assumere la curva
\[ u=\sqrt[3]{(z-a)^2(z-d)\cdot\varphi}+\sqrt[3]{(z-b)(z-d)^2\cdot\psi} \] con $\varphi$ e $\psi$ costanti.

Per dimostrare che la $u(z)$ così definita risponde effettivamente ad una curva ellittica equianarmonica contenente la sopra indicata $g_9^1$ abeliana, converrà calcolare le sostituzioni sui rami della $u$ in ordine ai punti di diramazione
\[ z=a,\qquad z=b,\qquad z=d. \]

A tal uopo si designeranno i rami con due indici, il primo dei quali assumerà i valori 1, 2, 3 in relazione ai valori del primo radicale cubico
\[ \sqrt[3]{},\qquad \varepsilon\sqrt[3]{},\qquad \varepsilon^2\sqrt[3]{} \qquad \left(\varepsilon=e^{\frac{2\pi i}{3}}\right) \] che figura nell’espressione di $u(z)$, mentre il secondo assumerà similmente tre valori in rapporto a quelli del secondo radicale cubico. \Pg{424}Avremo, in ordine ai tre punti di diramazione, le sostituzioni seguenti:

per $z=a$
\[ S_a=(u_{11}\,u_{31}\,u_{21})(u_{12}\,u_{32}\,u_{22})(u_{13}\,u_{33}\,u_{23}); \]
per $z=b$
\[ S_b=(u_{11}\,u_{12}\,u_{13})(u_{31}\,u_{32}\,u_{33})(u_{21}\,u_{22}\,u_{23}) \]
e per $z=d$
\[ S_d=(u_{11}\,u_{23}\,u_{32})(u_{12}\,u_{21}\,u_{33})(u_{13}\,u_{22}\,u_{31}). \]

La terza sostituzione è l’inversa del prodotto delle altre due, di guisa che viene soddisfatta la condizione d’esistenza della retta multipla $u=0$, non diramata nel punto all’infinito $z=\infty$\Note{1}{s225L-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~IV, \S~38 (vol.~III, pag.~429).}: $S_dS_bS_a=1$.

Quindi si riconosce che le dette sostituzioni generano un gruppo abeliano $\Gamma_9$, che dà luogo ad una $g_9^1$, egualmente abeliana, sopra una curva ellittica equianarmonica.

Così si è condotti a dimostrare che le \textit{superficie ellittiche equianarmoniche di determinante $n=9$} (caso abeliano) \textit{danno luogo al tipo}
\[ \left\{ \begin{aligned} u&=\sqrt[3]{(z-a)^2(z-d)\cdot\varphi(xy)}+\sqrt[3]{(z-b)(z-d)^2\psi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{III}_c$} \] dove $f$ è un cilindro cubico e $\varphi$ e $\psi$ possono supporsi del pari cilindri cubici osculanti $f$ secondo due terne di generatrici non equivalenti, che non giacciano in uno stesso piano.

\Sec{sec.X.19}{19}{Riassunto.}{Riassunto}

Possiamo riassumere l’analisi delle superficie ellittiche di genere $p_g=0$ con curva canonica virtuale d’ordine zero, enunciando il seguente teorema:

\textit{Le superficie ellittiche di genere $p_g=0$ e $p_a=-1$ con curva canonica virtuale d’ordine zero, caratterizzate dal valore del $P_{12}=1$,} cioè le superficie con $p_a=-1$ possedenti un fascio ellittico di curve ellittiche $K$ e un secondo fascio lineare di curve ellittiche $C$, \textit{si distribuiscono in sette famiglie di determinante $n=2,\ 4;\ 4,\ 8;\ 3,\ 6,\ 9$, rappresentate da uno dei tipi d’equazioni $I_a I_b II_a II_b III_a III_b III_c$, ovvero da un tipo simile.}

I tipi $I_a$ e $I_b$ (risp. tipo \textit{ciclico} e tipo \textit{abeliano}) rispondono a curve ellittiche $C\Sic{298}$ di \textit{modulo generale}; $II_a$ e $II_b$ (tipo \textit{ciclico} e tipo \textit{abeliano}) \Pg{425}a curve $C\Sic{299}$ \textit{armoniche}, ed infine $III_a$ e $III_b$ a un tipo \textit{ciclico} con $C$ \textit{equianarmoniche} e $III_c$ \textit{a un tipo equianarmonico abeliano.}

Le superficie ellittiche predette si distinguono anche, fino ad un certo punto, mediante i valori dei plurigeneri inferiori al $P_{12}$, calcolabili colla formula del \S~14. Le superficie $I_a$ e $I_b$ (determinante 2 e 4) hanno i caratteri:
\[ P_2=1,\qquad P_4=1,\qquad P_{12}=1; \] le superficie di tipo armonico $II_a$ e $II_b$ (determinante 4 e 8) hanno:
\[ (P_2=0),\qquad P_4=1,\qquad P_6=0,\qquad P_{12}=1; \] ed infine le superficie del tipo equianarmonico $III_a$ (determinante 3) hanno
\[ P_2=0,\qquad P_3=1,\qquad P_4=1\Sic{300},\qquad P_{12}=1, \] mentre le $III_b$ e $III_c$ (determinante 6 e 9) hanno
\[ P_2=0,\qquad P_3=0,\qquad P_4=1\Sic{301},\qquad P_{12}=1. \]

\textit{Notizia.} -- Le superficie ellittiche con curva canonica virtuale d’ordine zero, già osservate da \textsc{Enriques} nel suo studio sulle superficie di genere zero (1905), si presentano come particolari superficie iperellittiche (più precisamente come involuzioni sopra la superficie di Jacobi che corrisponde ad una curva degenere di genere due), ed in questo senso sono state incontrate da G.~\textsc{Bagnera} e M.~\textsc{De Franchis} nella memoria del 1907 «\,Sopra le superficie algebriche che hanno le coordinate del punto generico esprimibili con funzioni meromorfe quadruplamente periodiche di due parametri\,»\Note{1}{s225R-1}{Rendic. Lincei, s. V, vol.~XVI, $1907_1$.}.

I detti autori scoprono che tali superficie danno luogo a un numero finito di tipi e riescono a classificarle assegnandone le rappresentazioni parametriche iperellittiche, che rispondono alle nostre 7 equazioni tipiche.

Indipendentemente da \textsc{Bagnera} e \textsc{De Franchis}, ma dopo di loro, anche \textsc{Enriques} e \textsc{Severi} hanno ritrovato in altro modo codesto risultato, sempre partendo dalla rappresentazione parametrica delle nostre superficie mediante funzioni iperellittiche\Note{2}{s225R-2}{F.~\textsc{Enriques} e F.~\textsc{Severi}, \textit{Intorno alle superficie iperellittiche irregolari.} Rendic. Lincei, s. V, vol.~XVII, $1908_1$ (cfr. degli stessi autori ibidem, vol.~XVI, $1907_1$). \textit{\Lang{french}{Mémoire sur les surfaces hyperellyptiques\Sic{302}.}} Acta Mathem., t.~32 e 33 (1909). Vedansi in ispecie i \S\S~56 e 57.}.

In codesta trattazione ci sembra particolarmente notevole il concetto di costruire la superficie iperellittica o abeliana propria, come superficie ellittica multipla priva di curve di diramazione, calcolandone i caratteri che valgono a definirla ($p_a=-1,\ p_g=1,$ \Pg{426}$P_4=1$ secondo un teorema di Picard-Enriques). Per esempio, riferendoci alla superficie ellittica più semplice, del tipo $I_a$, si avrà una $F_m$ d’un certo ordine $m$ in $S_3$, possedente una superficie biaggiunta $\varphi_{2n-8}\Sic{303}$ e si otterrà una superficie iperellittica propria ($p_a=-1$, $p_g=1$) estraendo la $\sqrt[2]{\varphi_{2n-8}}$ sopra la $F_m$. \NP{} La presente trattazione del problema, cioè la classificazione algebrica delle nostre superficie ellittiche (che, nella parte costruttiva, utilizza il citato lavoro di O.~\textsc{Chisini}), ha formato oggetto di una Nota di \textsc{Enriques} «\,Sulle superficie ellittiche di genere zero\,»\Note{3}{s226L-1}{Rendic. Lincei, s. VI, vol.~XIX, 18 febbraio 1934.} del 1934, e si trova poi esposta nelle «\,Lezioni\,» di \textsc{Enriques-Campedelli} del Seminario Matematico di Roma (1934).

\Opens{427}\Chapter{15}{XI}{CLASSIFICAZIONE GENERALE DELLE SUPERFICIE}{Classificazione generale delle superficie}

\Sec{sec.XI.1}{1}{Introduzione.}{Introduzione}

Il lettore che abbia seguito gli sviluppi di questo trattato, se ---~come spesso accade fra i matematici~--- porta amore soprattutto alle verità generali, può averne ritratto l’impressione che l’autore abbia dato troppo posto ad esempi e casi particolari, lasciandosi in qualche modo guidare dal sentimento di curiosità del naturalista che raccoglie in un museo i più diversi tipi di animali o di piante o di minerali.

Ma come il museo riesce a dare un’idea della ricchezza di forme della vita e conduce quindi a problemi generali della biologia, anche la raccolta di esempi, in questo campo delle matematiche, assume un significato essenziale sotto l’aspetto euristico o storico-costruttivo della scienza. Possiamo illustrarne il valore ripetendo le parole con cui G.~\textsc{Castelnuovo} rendeva conto dei nostri sforzi, fatti in comune, per dissipare le oscurità che incontravamo agl’inizi della teoria delle superficie\Note{1}{s226R-1}{\textit{La geometria algebrica e la scuola italiana.} Conferenza tenuta al Congresso Internazionale dei Matematici, Bologna, settembre 1928.}.

«\,Avevamo costruito, in senso astratto s’intende, un gran numero di modelli di superficie del nostro spazio o di spazi superiori; e questi modelli avevamo distribuito, per dir così, in due vetrine. Una conteneva le superficie regolari per le quali tutto procedeva come nel migliore dei mondi possibili; l’analogia permetteva di trasportare ad esse le proprietà più salienti delle curve piane. Ma quando cercavamo di verificare queste proprietà sulle superficie dell’altra vetrina, le irregolari, cominciavano i guai, e si presentavano eccezioni d’ogni specie. Alla fine lo studio assiduo dei nostri modelli ci aveva condotto a divinare alcune proprietà che dovevano sussistere, con modificazioni opportune, per le superficie di ambedue \Pg{428}le vetrine; mettevamo poi a cimento queste proprietà colla costruzione di nuovi modelli. Se resistevano alla prova ne cercavamo, ultima fase, la giustificazione logica\,».

Ma ora possiamo dire di più: le determinazioni di particolari famiglie o classi di superficie su cui ci siamo indugiati, non danno semplici esempi, il cui significato si lasci superare nel processo induttivo della scienza; poichè esse si ravvicinano in una sintesi che riesce a ciò che può dirsi scopo principale di questa teoria algebrico-geometrica; cioè alla classificazione generale delle superficie algebriche.

A tale proposito conviene notare che la geometria algebrica è, in sostanza, un’aritmetica superiore, dove il criterio stesso della generalità ha soltanto un significato relativo. C’è qui un’osservazione assai profonda, che risale al \textsc{Poncelet} e al \textsc{Noether}: da un punto di vista puramente logico non può dirsi, per esempio, che la famiglia delle superficie non riferibili a rigate sia più ampia di quella delle rigate. Se si procede a classificare le superficie (dello spazio ordinario o di un iperspazio) secondo il loro ordine $n$, si presenta come più generale il caso di superficie non riferibili a rigate le cui sezioni iperpiane sono di genere $\pi$ con
\[ n\leq 2\pi-2; \] ma se invece si procede a classificare le superficie secondo il genere $\pi$ delle loro sezioni iperpiane, apparirà più generale il caso in cui l’ordine
\[ n>2\pi-2, \] cioè il caso che risponde a superficie riferibili a rigate.

Da ciò che si è detto non vogliamo trarre conclusioni paradossali. Ma se continueremo a ritenere lo studio delle superficie non appartenenti alla famiglia delle rigate come \textit{più generale} di quello delle rigate, questo giudizio, piuttosto che un’affermazione di fatto, sarà un \textit{giudizio di valore}, in cui si soppesano ---~per così dire~--- i problemi che si riferiscono all’uno e all’altro tipo, la ricchezza di casi cui danno luogo, la possibilità di subordinare l’una all’altra famiglia da punti di vista più significativi. Da ciò conviene trarre questo insegnamento: che ogni famiglia o classe di superficie, la quale presenti caratteri propri che la distinguono dalle rimanenti, costituisce un oggetto di studio altrettanto degno di essere perseguito, e che la definizione di una tale famiglia in ordine a caratteri interi invarianti importa spesso un interesse d’ordine generale. Per esempio la definizione della famiglia delle rigate mediante l’annullamento del quadrigenere e del sestigenere costituisce, non tanto un risultato particolare interessante codesta famiglia, quanto un teorema significativo della \Pg{429}teoria generale; che c’insegna l’esistenza di curve canoniche o pluricanoniche (d’ordine $\geq 0$) sopra qualsiasi superficie non riferibile a rigata.

La nostra classificazione, raccogliendo in una sintesi i risultati delle analisi precedenti, riesce a distinguere 4 famiglie di superficie, che hanno proprietà essenzialmente diverse e che si definiscono col valore del $P_{12}$ e ---~subordinatamente~--- del $p^{(1)}$. Sono:

\textit{A}) le rigate (esistenza di sistemi lineari di genere $\pi$ e grado $n>2\pi-2$, infinite curve eccezionali non eliminabili, ed anche ---~come vedremo~--- serie continue di trasformazioni birazionali non formanti un gruppo di dimensione finita);

\textit{B}) le superficie (prive di curve eccezionali) con curve pluricanoniche d’ordine zero (sistemi lineari puri di grado $n=2\pi-2$);

\textit{C}) le superficie ($n<2\pi-2$ per $\pi>1$) aventi curve canoniche o pluricanoniche composte colle curve ellittiche d’un fascio ($p^{(1)}=1$);

\textit{D}) le superficie ($n<2\pi-2$) con $p^{(1)}>1$, che danno luogo a superficie canoniche o pluricanoniche porgenti un modello le cui proprietà proiettive rispecchiano le proprietà invariantive della classe di superficie.

Ognuna di queste famiglie costituisce un oggetto di studio interessante di per sè, ma il rilievo delle proprietà caratteristiche che la distinguono dalle altre ha, come abbiam detto, un valore in ordine alla teoria generale.

Ora, perchè la classificazione assuma il suo proprio significato, conviene estendere alle superficie di genere $p_g>0$ alcune osservazioni fatte per il caso $p_g=0$; e per questo scopo giova anzitutto approfondire lo studio delle superficie che ammettono una serie continua di trasformazioni birazionali in se stesse.

\Sec{sec.XI.2}{2}{Superficie che ammettono una serie continua di trasformazioni birazionali in se stesse: casi che conducono alle rigate.}{Superficie che ammettono una serie continua di trasformazioni birazionali in se stesse: casi che conducono alle rigate}

Sappiamo che le superficie riferibili a rigate posseggono serie continue di trasformazioni birazionali in se stesse; in particolare sopra una superficie razionale, ovvero sul piano, si conoscono\Note{1}{s227R-1}{\textsc{Enriques}, 1893. Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~II, \S~28 (vol.~III, pag.~200).} i tipi di gruppi continui di trasformazioni cremoniane, e d’altra parte si hanno pure serie continue di trasformazioni, come sono le quadratiche, che non generano per moltiplicazione gruppi continui di dimensioni finite. E serie simili si possono anche riconoscere sopra una superficie rigata di genere $p>0$; dove tuttavia si avranno serie \Pg{430}di trasformazioni operanti sulla superficie in modo non transitivo, se sia $p>1$.

Con qualche restrizione aggiuntiva, le osservazioni precedenti si invertono, cioè il possesso di un’infinità continua di trasformazioni birazionali permette di caratterizzare la famiglia delle rigate. Ciò può farsi da quattro punti di vista:

1) appartiene alla \textit{famiglia delle rigate} ogni superficie che possegga un \textit{gruppo razionale} $\infty^1$ \textit{di trasformazioni in sè}.

2) appartiene alla \textit{famiglia delle rigate} ogni superficie che possegga un \textit{gruppo continuo} (algebrico o trascendente) \textit{di trasformazioni in sè}, che lasci transitivamente\Note{1}{s228L-1}{S’intende che permuti in infiniti modi gli elementi (curve) di $|L|$.} invariato un \textit{sistema lineare}, $|L|$, $\infty^1$ almeno, di curve.

3) appartiene alla \textit{famiglia delle rigate} ogni superficie $F$ che possegga un \textit{gruppo continuo} di trasformazioni in sè, \textit{di dimensione} $r\geq 2$, che operi \textit{intransitivamente} sui punti di $F$, ovvero di \textit{dimensione} $r\geq 3$ che operi \textit{transitivamente} su di essa.

4) appartiene alla \textit{famiglia delle rigate} ogni superficie che possegga una \textit{serie continua} di trasformazioni in sè, \textit{non generante un gruppo} di dimensione finita.

Il teorema I)\Sic{304} discende direttamente dal teorema di Noether-Enriques (1898)\Note{2}{s228L-2}{Cfr. p. es. \textsc{Conforto}, \textit{Le superficie razionali.} Libro II, cap.~I, \S\S~4, 5, 6 (pag.~245, 260, 262).} concernente le superficie con un fascio di genere $p\geq 0$ di curve razionali; perchè le traiettorie del gruppo razionale $\infty^1$ formano appunto un fascio di curve razionali. Ma convien dire che il risultato di cui si tratta è stato conseguito da P.~\textsc{Painlevé} prima che \textsc{Enriques} avesse esteso al caso $p>0$ il teorema dato da \textsc{Noether} per $p=0$: infatti la circostanza che le curve razionali $C$ d’un fascio sono traiettorie d’un gruppo $\infty^1$ permette, agevolmente, di costruire una curva direttrice unisecante le $C$, mercè cui le $C$ stesse si trasformano razionalmente in rette.

Il teorema 2) enuncia, in sostanza, che «\,una superficie trasformata in sè da un gruppo continuo di omografie, è razionale o riferibile a rigata\,», e sotto questa forma proiettiva fu dato con qualche restrizione, da \textsc{Enriques} (1893), ed ha ricevuto la più completa dimostrazione da \textsc{Fano} (1895, 96, 97)\Note{3}{s228L-3}{Cfr.~\textsc{Conforto}, \textit{Le superficie razionali.} Op. cit. Libro II, cap.~II, \S~37 (pagina 496).}.

Tuttavia conviene porgere una nuova dimostrazione del teorema stesso, che contempli anche il caso di un gruppo $\Gamma$ per cui resti invariato un sistema lineare $|L|$ ($\infty^2$ almeno) appartenente ad una \Pg{431}involuzione, e il caso di un $\Gamma$ che lasci invariato un fascio lineare $|L|$; anzi la dimostrazione che proponiamo ricondurrà il teorema generale proprio a quest’ultimo caso.

Prendiamo le mosse dall’osservazione (di \textsc{Picard}) che «\,un gruppo continuo di trasformazioni birazionali di una superficie algebrica in sè è sempre contenuto in un \textit{gruppo continuo algebrico}\,»\Note{1}{s228R-1}{Invero le condizioni perchè una superficie $F$ venga trasformata in sè da trasformazioni birazionali di un dato ordine, sono algebriche, e quindi valgono a definire un gruppo algebrico, continuo o misto. In questa seconda ipotesi il gruppo misto contiene entro di sè un gruppo continuo.}.

Se la superficie $F$ ammette un gruppo continuo algebrico di trasformazioni in sè, che lasci invariato transitivamente un fascio lineare di curve $|L|$, si può supporre che le curve $L$ sieno permutate da $\Gamma$ secondo un gruppo $\infty^1$, poichè altrimenti basterebbe porre al posto di $\Gamma$ il sottogruppo delle sue trasformazioni che lascin ferme una ovvero due particolari curve $L$.

Ciò posto converrà distinguere le seguenti ipotesi:

\textit{a}) il gruppo $\Gamma$ è $\infty^1$; allora le sue traiettorie, ammettendo $\infty^1$ trasformazioni in sè, sono curve $K$ (a priori razionali o ellittiche)\Note{2}{s228R-2}{Teorema di \textsc{Schwartz\Sic{305}}. Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~III, \S~31 (vol.~III, pag.~309).} su cui le $L$ segano un’involuzione razionale invariante e perciò sono razionali\Note{3}{s228R-3}{Le curve che ammettono infinite trasformazioni in sè che lascino invariata una $g^1$, si riducono mercè un multiplo di questa serie a curve (di un certo spazio) con infinite trasformazioni proiettive e perciò sono razionali. Cfr. p. es. \textsc{Enriques-Chisini}, op. cit. Libro V, cap.~III.}: segue che la $F$ è riferibile ad una rigata. \NP{} \textit{b}) il gruppo $\Gamma$ è $\infty^1\Sic{306}$ almeno, ed opera transitivamente sui punti della superficie. Allora le curve del fascio $|L|$, trasformate in sè da $\infty^1$ trasformazioni del $\Gamma$, sono razionali o ellittiche.

Se sono razionali la $F$ si lascia trasformare in una rigata. Se invece le $L$ sono ellittiche, si consideri la serie $\infty^1$ ellittica $\{D\}$ che è costituita dalle trasformate di una curva $D$, scelta in modo affatto generale, sopra la $F$: per ogni punto $P$ di $f\Sic{307}$ vi è un certo numero $i$ di curve $D$ di $\{D\}$, e $P$ è suscettibile di variare sopra una curva $K$ in modo che i gruppi di $i\,D$ uscenti da esso risultino equivalenti; perciò le $K$ così definite debbono formare un fascio ellittico $(K)$, senza punti base\Note{4}{s228R-4}{Cfr.~Cap.~IX, 12.}. \NP{} Quindi, fra le trasformazioni del nostro $\Gamma$ permutanti gli elementi (curve) di $(K)$ vi saranno $\infty^1$ trasformazioni, formanti un sottogruppo $\Gamma'$, che avranno come traiettorie le $K$. A priori, per il teorema di \textsc{Schwarz}, queste $K$ risulterebbero razionali o ellittiche; ma il \Pg{432}secondo caso si esclude, osservando che le trasformazioni di $\Gamma'$ debbono lasciare invariata la serie lineare $g_n^1$ segata su una $K$ dalle $L$ di $|L|$. Si deduce che la $F$ è riferibile ad una rigata, \Qed{c. d. d.}

Dopo avere così stabilito il teor. 2) pel caso in cui il sistema lineare $|L|$, invariante pel gruppo $\Gamma$, sia un fascio, è facile estendere la dimostrazione al caso in cui $|L|$ sia un sistema lineare, $\infty^r$, con $r>1$. Infatti le trasformazioni di $\Gamma$ (che può supporsi gruppo continuo algebrico) operano sugli elementi (curve) di $|L|$ come omografie di un $S_r$, formanti del pari un gruppo algebrico $\Gamma'$ e saranno pure algebrici i sottogruppi di dimensione $\geq 1$ formati da tutte le trasformazioni di $\Gamma'$ permutabili con una data $\omega$. Ora un sottogruppo siffatto, diciamo $\overline{\Gamma}'$, lascia fermi gli stessi punti uniti di $\omega$ e quindi anche una retta unita, non tutta costituita di punti uniti: alla quale corrisponde un fascio lineare di curve $L$, transitivamente invariante per $\overline{\Gamma}'$. Si ricade così nel caso trattato innanzi.

Il teorema 3)\Note{1}{s229L-1}{Cfr.~\textsc{Castelnuovo-Enriques}, \textit{\Lang{french}{Sur les surfaces algébriques admettant un groupe continu de transformations birationelles\Sic{308} en elles-mêmes.}} (Comptes rendus, Paris, 29 Luglio 1895).} si dimostra come segue. \NP{} Pongasi dapprima che il gruppo $\Gamma$, $\infty^r$, delle trasformazioni di $F$ operi intransitivamente sulla superficie, vale a dire trasformi in sè le curve $C$ d’un fascio sopra di essa. Se il $\Gamma$ è (come può supporsi) un gruppo algebrico $\infty^r$ con $r\geq 2$, si otterrà un suo sottogruppo algebrico $\infty^1$, $\Gamma'$, imponendo alle trasformazioni di $\Gamma$ di lasciar fermi $r-1$ punti generici di $F$: diciamo $O, O'\ldots$.

Ora il gruppo $\Gamma'$ ---~serie algebrica $\infty^1$ di elementi con infinite trasformazioni in sè~--- sarà, a priori, razionale o ellittico. Ma non può essere ellittico perchè contiene una serie $g_n^1$ invariante, d’un certo ordine $n>1$, che risponde alla serie dei punti di $F$ infinitamente vicini ad $O$. Dunque è razionale e (conforme al teor. 1) la $F$ è riferibile ad una rigata.

A dir vero il ragionamento precedente darebbe luogo ad un’eccezione se le trasformazioni di $\Gamma'$ lasciassero fermi tutti i punti di $F$ infinitamente vicini ad $O$; ma in tal caso si ripeterà lo stesso discorso per riguardo all’intorno successivo di un punto $O_1$ vicino ad $O$ nell’intorno del prim’ordine, e similmente ---~ove occorra~--- per il primo intorno di un punto $O_s$ vicino ad $O$ nell’intorno d’ordine $s$, che non sia tutto costituito di punti uniti pel $\Gamma'$.

In modo analogo si dimostra il secondo caso del teorema, dove si ha un gruppo algebrico $\Gamma$, $\infty^3$ almeno, che opera transitivamente sui punti di $F$. Riferendoci all’ipotesi più semplice, in cui il $\Gamma$ abbia la dimensione 3, si otterrà un sottogruppo algebrico $\infty^1$, $\Gamma'$, imponendo alle trasformazioni di $\Gamma$ di lasciar fermo un punto $O$, e \Pg{433}--- come nel caso precedente~--- si riconoscerà che il $\Gamma'$ è un gruppo \textit{razionale}.

Se invece il $\Gamma$ abbia una dimensione $r>3$, si otterrà similmente un suo sottogruppo $\Gamma'$, razionale $\infty^1$, imponendo alle trasformazioni di $\Gamma$ di lasciar fermo un punto $O$ di $F$, e poi ancora un punto $O_1$, infinitamente vicino ad $O$ ecc.

Finalmente dimostriamo il teorema 4) che risponde ad una questione più riposta, sollevata da E.~\textsc{Picard}\Note{1}{s229R-1}{\textsc{Castelnuovo-Enriques}, \textit{Sopra alcune questioni fondamentali nella teoria delle superficie algebriche.} Annali di Mat., 1901 (n.~19).}.

Se la superficie $F$ ammette una serie continua $\Gamma$ ---~poniamo $\infty^1$~--- di trasformazioni in sè, che non generi un gruppo (di dimensione finita), vuol dire che i prodotti delle trasformazioni di $\Gamma$, prese $r$ ad $r$, costituiranno in generale le trasformazioni di una serie $\infty^r$, $\Gamma_r$, dove $r$ è suscettibile di diventare grande ad arbitrio. Quindi le trasformazioni di $\Gamma_r$ muteranno una curva $C$, scelta nel modo più generale su $F$, nelle curve $C_r$ di un sistema continuo $\{C_r\}$ di dimensione $r$. Se la curva $C$ appartiene ad un sistema lineare privo di punti base, di genere $\pi$ e grado $n$, il $\{C_r\}$ sarà formato di sistemi lineari $|C_r|$ dello stesso genere e grado, aventi un certo numero di punti base di molteplicità $i$\Sic{309} ($i=1,\,2\,\ldots.$); e il grado e il genere virtuali di un $|C_r|$ saranno dati rispettivamente da \[ N_r=n+\Sigma h_i^2 \] e
\[ \Pi_r=\pi+\Sigma\frac{h_i(h_i-1)}{2} \]

Pertanto si avrà
\[ N_r-2\Pi_r=n-2\pi+\Sigma h_i. \]

Ma, siccome il grado $N_r$ di $\{C_r\}$ (che a priori è $\geq r-1$) cresce con $r$ quanto si vuole, si potrà scegliere $r$ in modo che sia
\[ \Sigma h_i^2>(2\pi-n)^2 \] e quindi
\[ \Sigma h_i\geq\sqrt{\Sigma h_i^2}>2\pi-n. \]

Così appare che la superficie $F$ possiede curve di genere $\Pi_r$ e di grado $N_r>2\Pi_r-2$ e perciò\Note{2}{s229R-2}{Cfr.~Cap.~X, \S~2.} è riferibile ad una rigata. \Qed{c. d. d.}

\Sec{sec.XI.3}{3}{Superficie ellittiche e iperellittiche.}{Superficie ellittiche e iperellittiche}

L’analisi del precedente paragrafo ci permette ora di «\,determinare tutte le superficie $F$, non riferibili a rigate, che ammettono un gruppo continuo di trasformazioni in se stesse\,».

\leavevmode \Pg{434}Anzitutto si può supporre che questo gruppo $\Gamma$ (non contenuto in un gruppo più ampio) sia \textit{algebrico}; quindi il gruppo darà luogo a uno dei casi seguenti:

1) $\Gamma$ opera intransitivamente sui punti della superficie $F$, ed è allora (\S~2) un gruppo $\infty^1$ ellittico che muta in sè le curve ellittiche $C$ d’un fascio, avente un certo genere $\varrho\geq 0$;

2) ovvero $\Gamma$ è un gruppo $\infty^2$ di trasformazioni, che opera transitivamente sui punti di $F$.

\textit{Primo caso.} -- Nel primo caso \textit{la superficie $F$ che ammette un gruppo algebrico $\infty^1$ di trasformazioni birazionali è una superficie ellittica, ed ha genere numerico $p_a=-1$, il genere geometrico $p_g=\varrho$, e il genere lineare $p^{(1)}=1$.}

Infatti le $\infty^1$ trasformazioni di $\Gamma$ portano una curva $L$, scelta in modo generale su $F$, nelle $\infty^1$ curve di una serie ellittica $\{L\}$; per ogni punto $P$ vi sarà un certo numero $i$ di curve $L$ e $P$ potrà muoversi in $F$ sopra una curva $K$ in modo che il gruppo delle $i\,L$ suddette si mantenga equivalente a se stesso; quindi le curve $K$ formeranno su $F$ un fascio ellittico $(K)$, sulle curve del quale le $L$ segano gruppi equivalenti: per questo motivo le curve $K$ sono essenzialmente distinte dalle $C$, traiettorie del $\Gamma$.

Ora la superficie $F$, che contiene un fascio di genere $\varrho$ di curve $C$ ellittiche e un fascio ellittico di curve $K$ (di genere $>0$) è ellittica (Cap.~X, \S~12) e possiede i caratteri anzidetti, che si lasciano facilmente valutare. \NP{} A tale scopo si calcoli il numero $\Delta$ delle curve di $(K)$ dotate di punto doppio e si esprima per mezzo dell’invariante di Zeuthen-Segre. Poichè $(K)$ è un fascio ellittico si troverà
\[ \Delta-4=12p_a-p^{(1)}+9. \]

E poichè le curve di $(K)$ sono trasformate l’una nell’altra dalle trasformazioni di $\Gamma$ che non ne lasciano ferma alcuna:
\[ \Delta=0; \] quindi
\[ \begin{aligned} &12\,p_a-p^{(1)}+13=0,\\ &\quad p_a=-1,\qquad p^{(1)}=1. \end{aligned} \]

Infine, se $\varrho=0$ segue $p_g=0$, e se $\varrho>0$ i gruppi della $g_{2\varrho-2}^{\varrho-1}$ entro il fascio $(C)$ costituiranno le curve canoniche di $F$ (Cap.~X, \S~12); perciò sarà, in ogni caso
\[ p_g=\varrho. \]

\textit{Nota.} -- Il più semplice esempio di superficie ellittiche di genere $p_g>0$ è quello delle superficie $F$ di determinante 1, rappresentative delle coppie di punti di una curva ellittica e di una curva di genere \Pg{435}$p_g$, le quali si lasciano d’altra parte rappresentare sopra un cilindro cubico multiplo $\Phi$ (cfr.~Cap.~X, \S~13). Le superficie ellittiche di genere $p_g>0$ e di determinante $n>1$ si possono costruire partendo dalla $F$ di determinante 1 multipla, o anche da un cilindro cubico multiplo. In sostanza si ripetono con poche modifiche le considerazioni svolte pel caso $p_g=0$.

Appare pertanto che \textit{le superficie ellittiche per $p_g>0$ danno luogo ad infinite famiglie corrispondenti ai seguenti caratteri interi}, fino ad un certo punto indipendenti:

\textit{a}) il \textit{genere geometrico} $p_g$, genere del fascio di curve ellittiche $(K)$;

\textit{b}) il \textit{determinante} $n$, numero delle intersezioni di una curva $K$ con una curva del fascio ellittico $(C)$ (costituito dalle curve direttrici delle $K$);

\textit{c}) il numero delle \textit{curve ellittiche multiple} ($K=sK_s$) che appartengono al \textit{fascio} $(K)$ e i relativi ordini di molteplicità $(s_i)$: come per $p_g=0$ si può mettere in relazione questi numeri coi plurigeneri della superficie\Note{1}{s230R-1}{Qui si presentano interessanti problemi classificatori: per esempio «\,determinare le superficie ellittiche corrispondenti ai primi valori di $\pi$\,». Per $\pi=2$, $p_g=0$, citiamo la Memoria di L.~\textsc{Campedelli}, \textit{Intorno alle superficie ellittiche con un fascio di curve di genere due.} Rendic. Seminario Mat. di Padova, 1935.}.

\textit{d}) il genere $\pi$ delle curve del fascio ellittico $(C)$: \NoteMark{1}{s230R-1}
\[ \pi=1+n(p_g-1)+\Sigma\frac{(s_i-1)n}{2s_i}; \]

\textit{Secondo caso.} -- Dopo aver esaurito la discussione del caso 1), esaminiamo ora il caso 2), ove si tratta delle superficie che ammettono un gruppo continuo, $\infty^2$, $\Gamma$ di trasformazioni in sè.

Anzitutto rileviamo che, ove le trasformazioni di $\Gamma$ non siano tutte permutabili fra loro, quelle trasformazioni che sono permutabili con una data formeranno un sottogruppo algebrico $\infty^1$ di $\Gamma$, e quindi si sarà ricondotti a particolarizzazioni del caso 1).

Pertanto si può supporre che il $\Gamma$ sia un gruppo $\infty^2$, transitivo su $F$, costituito da trasformazioni permutabili. Ed ancora è lecito aggiungere che esso sia transitivo \textit{senza eccezio. i\Sic{310}} sopra la superficie $F$ priva di curve eccezionali: altrimenti si avrebbe su $F$ almeno un punto unito $O$ o una curva unita $\chi$ e, fissando un punto vicino ad $O$ ovvero un punto della curva $\chi$, si otterrebbe entro $\Gamma$ un sottogruppo algebrico $\infty^1$ con un punto unito, onde la $F$ potrebbe trasformarsi in una rigata (\S~2). \NP{} Infine è agevole riconoscere che il nostro $\Gamma$ opera in modo \textit{semplicemente} transitivo sui punti della $F$, cioè che non può aversi un \Pg{436}numero finito $n>1$ di trasformazioni di $\Gamma$ in cui ad un punto $A$ corrisponda un medesimo punto $A'$ della superficie. Invero questa ipotesi si riduce all’assurdo come segue.

Ammesso che l’ipotesi sia verificata, si consideri, accanto alla $F$, la superficie $F'$ (che offre la rappresentazione \textit{parametrica} del gruppo $\Gamma$ secondo S.~\textsc{Lie}) i cui punti rispondono, senza eccezione, agli elementi (trasformazioni) di $\Gamma$; le trasformazioni di $\Gamma$ operando le une sulle altre per moltiplicazione, il $\Gamma$ opererà su $F'$ in modo semplicemente transitivo: la $F'$ è dunque una superficie iperellittica, cioè abeliana (Cap.~IX, \S~9). D’altronde vi è fra $F$ ed $F'$ una corrispondenza $(1,n)$ in cui ai punti di $F$ rispondono su $F'$ i gruppi d’una involuzione $I_n$; e così la $F'$ è rappresentata sulla $F$ $n$-pla senza punti di diramazione. Segue di qui che l’involuzione $I_n$ su $F'$ è generata da un gruppo finito abeliano $G_n$ di trasformazioni del $\Gamma$, invariante per le $\infty^2$ trasformazioni del $\Gamma$ stesso; e pertanto alle $n$ trasformazioni del $\Gamma$ che fanno corrispondere due gruppi dell’involuzione $I_n$, risponderà una sola trasformazione di $F$ in cui si corrispondono i punti omologhi $A$ ed $A'$, contro l’ipotesi, da cui siano\Sic{311} partiti, che avessero $n$ trasformazioni del $\Gamma$ portanti $A$ in $A'$.

In conclusione possiam dire che \textit{le superficie $F$, non riferibili a rigate, che ammettono un gruppo $\infty^2$ di trasformazioni birazionali} (caso 2) sono \textit{superficie iperellittiche} cioè varietà a due dimensioni \textit{abeliane}, secondo la definizione del Cap.~IX, \S~9.

Di queste superficie abbiamo già valutato il genere (Cap.~IX, \S~10) che è
\[ p_g=1, \] ed è agevole trovare gli altri caratteri.

Anzitutto la \textit{superficie iperellittica $F$} (priva di curve eccezionali) \textit{non può possedere curve canoniche $K$ d’ordine $>0$.}

Infatti il gruppo $\infty^2$ delle trasformazioni di $F$, lasciando ferma la $K$, non porterebbe più i punti di essa in altri punti della superficie, avendosi così un’eccezione alla transitività del $\Gamma$. Qui giova anche avvertire che, a priori, la $F'$\Sic{312} non può possedere un sistema canonico di dimensione $p_g-1>0$, perchè, questo sistema lineare essendo trasformato in sè dalle trasformazioni del $\Gamma$, la $F$ stessa resulterebbe riducibile ad una rigata (\S~2).

Ora, la superficie $F$ possedendo una curva canonica d’ordine zero, il suo genere lineare (assoluto) sarà
\[ p^{(1)}=1. \]

Resta da valutarne il genere numerico $p_a$. A tal uopo converrà dimostrare che l’irregolarità di $F$ vale
\[ q=p_g-p_a=2, \] sicchè
\[ p_a=-1. \]

\leavevmode \Pg{437}Cominciamo dal dimostrare che «\,la varietà di Jacobi $V_p$, corrispondente ad una curva $C$ di genere $p$ che appare subito avere una \textit{irregolarità} $\geq 0$\Sic{313}, ha precisamente l’irregolarità \textit{$p$ e non superiore}, cioè che non può aversi in $V_p$ una serie $\infty^r$ con $r>p$ di varietà $V_{p-1}$ disequivalenti\,».

Questa proposizione consegue dal terzo criterio d’equivalenza (Cap.~III, \S~13) che dalle superficie si estende agevolmente alle varietà a più dimensioni. In base a questo criterio è lecito affermare che due varietà $V_{p-1}$ appartenenti alla $V_p$, che sieno disequivalenti, dovranno segare $V_{p-2}$ disequivalenti sopra la $V_{p-1}$ che risponde alla serie dei gruppi di $p$ punti di $C$ con un punto fisso $A_1$, e quindi ancora $V_{p-3}$ disequivalenti sulla $V_{p-2}$ che risponde ai gruppi di $p$ punti di $C$ con due punti fissi $A_1$ e $A_2$ ecc.

Pertanto si dimostrerà la proposizione enunciata ove si riconosca che la $V_2$, rispondente alla serie dei gruppi di $p$ punti di $C$ con $p-2$ punti fissi $A_1 A_2 \Dots A_{p-2}$, cioè la superficie rappresentativa delle coppie di punti della curva $C$ di genere $p$, ha proprio l’irregolarità $p$ e non $>p$.

E per ciò basta osservare che una serie $\infty^r$ di curve disequivalenti su tale superficie, dà luogo sopra la $C$ ad una serie $\infty^r$ di gruppi di punti disequivalenti, sicchè si ha certo
\[ r\leq p \] \Qed{c. d. d.}

Una volta stabilita la proposizione sulla irregolarità di una varietà di Jacobi $V_p$, si deduce che «\,una varietà abeliana a $q$ dimensioni, $V_q$, contenuta imprimitivamente nella varietà di Jacobi $V_p$ $(q<p)$, cioè trasformata in sè da un sottogruppo $\infty^p\Sic{314}$ del gruppo $\infty^q$ della $V_p$, ha pure l’irregolarità $q$\,». \NP{} Siccome una $V_{q-1}$ di $V_q$ è trasformata dal relativo gruppo abeliano $\Gamma_q$ nelle $V_{q-1}$ di una schiera $\infty^q$, l’irregolarità di $V_q$ è certo $\geq q$, e basterà dimostrare che non può essere $>q$.

Invero, se una $V_p$ contiene una siffatta $V_q$, sicchè il gruppo $\Gamma_p$ delle $\infty^p$ trasformazioni permutabili della $V_p$ contenga un sottogruppo algebrico $\Gamma_q$, $\infty^q$, che trasformi in sè le varietà $V_q$ di una schiera $\infty^{p-q}$ d’imprimitività, il $\Gamma_p$ conterrà altresì un sottogruppo algebrico $\Gamma_{p-q}$, $\infty^{p-q}$, che lascierà invariate le $V_{p-q}$ di una schiera $\infty^q$\Note{1}{s231R-1}{Questo teorema (già enunciato in Cap.~IX, \S~9) deriva, come si è detto, dall’interpretazione geometrica di un teorema di \textsc{Picard-Poincaré} relativo agli integrali abeliani riducibili sopra una curva, interpretazione dovuta a \textsc{Castelnuovo}. Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}. L.~VI. Cap.~III. \S~38 (vol.~IV, pag.~237-241).}.

Ora, se una delle anzidette $V_q$ entro $V_p$ possiede un sistema continuo $\infty^r$ di $V_{q-1}$ disequivalenti, queste, mediante le $\infty^{p-q}$ \Pg{438}trasformazioni del $\Gamma_{p-q}$, genereranno un sistema continuo di dimensione $r+p-q$ di $V_{p-1}$ disequivalenti, sicchè si avrà
\[ \begin{aligned} r+p-q&\leq p,\\ r&\leq q. \end{aligned} \]

Dunque: la $V_q$, contenuta in $V_p$, ha l’irregolarità $q$ e non $>q$.

In particolare per $q=2$, una $V_2$ abeliana, ossia una superficie iperellittica $F$ che appartenga imprimitivamente ad una $V_p$ di Jacobi $(p\geq 2)$, essendo trasformata in sè transitivamente da $\infty^2$ trasformazioni del relativo $\Gamma_p$, avrà l’irregolarità
\[ p_g-p_a=2 \] e quindi
\[ p_a=-1. \]

Ma (Cap.~X\Sic{315}, \S~9) qualunque superficie iperellittica $F'$ si può sempre ridurre ad una tale $F$, semplice o multipla, contenuta imprimitivamente in $V_p$, e se si ha una $F$ multipla secondo un certo numero $n>1$, questa è, in ogni caso, priva di curva di diramazione; pertanto si può valutare il genere numerico di $F'$ adoprando la formula di Severi che lega i generi numerici $p_a=-1$ e $p'_a$ delle due superficie $F$ e $F'$ in corrispondenza $(1,n)$ (Cap.~V, \S~28\Sic{316}); mancando la curva di diramazione della $F$ multipla, codesta formula si scrive \[ 24(p'_a+1)=24n(p_a+1), \] e dà quindi
\[ p'_a=p_a=-1. \]

In conclusione \textit{una superficie iperellittica ha i caratteri}
\[ p_g=1,\qquad p^{(1)}=1,\qquad p_a=-1. \]

Inoltre, possedendo soltanto una curva canonica d’ordine zero i suoi \textit{plurigeneri saranno tutti eguali ad uno.}

\Sec{sec.XI.4}{4}{Caratterizzazione delle superficie ellittiche e iperellittiche mediante i valori dei generi.}{Caratterizzazione delle superficie ellittiche e iperellittiche mediante i valori dei generi}

I valori dei generi $(p_a,p_g,p^{(1)},P_4)$, che abbiamo trovato appartenere alle superficie ellittiche e iperellittiche, permettono reciprocamente di definire queste superficie (non riferibili a rigate) e quindi l’intera famiglia delle superficie possedenti un gruppo continuo di trasformazioni birazionali in se stesse.

Dimostriamo dapprima che \textit{una superficie $F$ coi generi}
\[ p_a=-1,\qquad p_g>1,\qquad p^{(1)}=1, \] \textit{è una superficie ellittica.}

\leavevmode \Pg{439}Infatti le $\infty^{p_g-1}$ curve canoniche di $F$ saranno composte colle curve ellittiche $K$ d’un fascio $(K)$, avente un certo genere $\varrho$; e a priori le $\infty^q$ $(q=p_g-p_a)$ curve $L$ disequivalenti d’un sistema completo $\infty^q$, costruito su $F$, segheranno sulle $K$ $\infty^q$ gruppi equivalenti ovvero appartenenti ad una serie formata di $\infty^1$ serie lineari: nel primo caso le $L$ di $\{L\}$ si ottengono l’una dall’altra per somma e sottrazione di curve $K$ di $(K)$ e si deduce
\[ \varrho=q=p_g+1; \] nel secondo caso il sistema $\{L\}$ viene formato da $\infty^1$ sistemi continui $\infty^{q-1}$, ciascuno dei quali si deduce da una sua curva sommando e sottraendo curve $K$ di $(K)$, sicchè
\[ \varrho=p_g, \] e oltre $(K)$ ---~come più volte abbiamo fatto innanzi~--- si costruisce su $F$ un secondo fascio irrazionale, ellittico, di curve direttrici delle $K$. Di conseguenza la superficie $F$ risulta essere ellittica (Cap.~X, \S~12).

Ora vediamo che proprio si avvera questo secondo caso e non il primo.

A tal uopo calcoliamo l’invariante di Zeuthen-Segre della $F$ in ordine al fascio di curve ellittiche $K$: si avrà
\[ \Delta-4=12p_a-p^{(1)}+9=-4, \] e perciò
\[ \Delta=0; \] onde si trae che le $K$ di $(K)$, non acquistando mai punti doppi, sono fra loro birazionalmente identiche; in $(K)$ si troverà un certo numero di curve ellittiche multiple collo stesso modulo
\[ s_1K_1,\quad s_2K_2,\quad \Dots \] dove
\[ s_i>1. \]

Ciò posto, il procedimento spiegato nel \S~11 del Cap.~X (pel caso d’un fascio di genere $\varrho=1$) permette di costruire un fascio (a priori razionale o ellittico) di curve direttrici $C$, di genere $\pi>\varrho$, senza punti base. Sopra una $C$ le curve canoniche di $F$ segheranno la serie canonica $g_{2\pi-2}$ (in generale non completa). Siccome le $K$ segano su una $C$ un’involuzione di genere $\varrho$, che ha per punti $s_i$-pli le intersezioni colle $K_i$, le curve canoniche di $F$ saranno formate dai gruppi della $g^{\varrho-1}_{2\varrho-2}$ entro il fascio $(K)$ di genere $\varrho$, cui si sommino le curve $(s_i-1)K_i$. E da ciò risulta il genere di $F$
\[ p_g=\varrho \] \Qed{c. d. d.}

\leavevmode \Pg{440}Anche per $p_g=0$ e $p_a=-1$, $p^{(1)}=1$, come per $p_g>1$ e $p^{(1)}=1$, la superficie $F$ risulta ellittica (Cap.~X, \S~12) salvo che essa può essere ellittica impropria, riducendosi ad una rigata ellittica $(P_{12} = 0)$\Note{1}{s233L-1}{Cfr.~X, 14.}. \NP{} Ma il caso $p_g=1$ dà luogo ad una eccezione: le superficie i cui generi valgono
\[ p_a=-1,\qquad p_g=1,\qquad p^{(1)}=1, \] si distribuiscono in due famiglie:

1) superficie con curva canonica ellittica d’ordine maggiore di zero;

2) superficie con curva canonica pura d’ordine zero.

Le superficie della prima famiglia sono ellittiche, cioè ammettono un gruppo ellittico $\infty^1$ di trasformazioni in sè, mentre le superficie della seconda famiglia sono iperellittiche, e non in generale ellittiche: vuol dire che esse ammettono un gruppo abeliano $\infty^2$, $\Gamma$, di trasformazioni in sè, ma soltanto per moduli particolari esiste in $\Gamma$ un sottogruppo algebrico (ellittico) $\infty^1$.

Per giustificare ciò che si è detto, intorno ai casi 1) e 2), conviene stabilire un

\textit{Lemma sulla superficie di irregolarità $q=2$:} «\,una superficie $F$ di irregolarità $q=p_g-p_a=2$, non contenente un fascio di genere due di curve, si lascia rappresentare sopra una superficie iperellittica $\Phi$, semplice o multipla\,».

Per dimostrare questo lemma si consideri su $F$ un sistema continuo (semplice) $\{C\}$, formato di $\infty^2$ curve disequivalenti, e si ritengano gli elementi (curve) di $\{C\}$ come «\,punti\,» di una superficie $\Phi$: la quale (come varietà di Picard della $F$) sarà una superficie iperellittica. Fra le superficie $F$ e $\Phi$ intercederà una corrispondenza, in cui ai punti di $F$ (ossia ai sistemi $\infty^1$ di curve $C$ passanti per essi) risponderanno le curve $L$ di un sistema $\infty^2$ $\{L\}$ sopra $F\Sic{317}$. Diciamo che le $\infty^2$ $L$ su $\Phi$ non possono essere tra loro equivalenti. Altrimenti le $\infty^1$ $C$ di $\{C\}$ passanti per un punto $O$ di $F$ segherebbero sopra un’altra $C=\bar{C}$ gruppi equivalenti e, per il terzo criterio d’equivalenza (Cap.~III, \S~13), risulterebbero fra loro equivalenti. \NP{} Per giustificare l’asserto conviene considerare sulla superficie $F$ la serie dei gruppi di punti $G$ sezioni di una particolare $C=\bar{C}$, non passante per $O$, colle $\infty^1$ $C$ per $O$; se si designa con $i$ l’indice di codesta serie, si avranno $i$ gruppi $G$ aventi comune un punto $P$ di $\bar{C}$ e $i$ gruppi $G$ aventi a comune un altro punto $P'$ della stessa curva; e in virtù di un criterio di \textsc{Severi-Castelnuovo}\Note{2}{s233L-2}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}. Libro V, cap.~IV, \S~42 (vol.~III, pag.~483).}, occorre \Pg{441}e basta dimostrare che i due insiemi di gruppi $G$, $P(G)$ e $P'(G)$, così definiti sulla $\bar{C}$ sono equivalenti. A tal uopo si consideri su $\Phi$ la curva $\bar{L}$ che risponde al punto $O$ (o meglio alla serie $C(O)$ delle $C$ per $O$) e il punto $A$ che risponde alla curva $\bar{C}$: se, come supponiamo, le $\infty^1$ $L$ per $A$ sono equivalenti su $\Phi$, esse segheranno su $\bar{L}$ gruppi di punti equivalenti e così in ispecie saranno equivalenti, sopra la detta curva, i gruppi sezioni delle due $L$ ---~diciamo $L_P$ e $L_{P'}$~--- corrispondenti ai punti $P$ e $P'$ di $F$. Ma ---~ritornando alla superficie $F$~--- ciò significa che i due gruppi di curve $C$ per $O$ e $P$ e per $O$ e $P'$ secanti su $\bar{C}$ i gruppi di punti $P(G)$ e $P'(G)$, sono equivalenti \textit{entro la serie delle $C$ per $O$} e così fanno parte di una serie razionale $\infty^1$ di gruppi di curve $C$; ricordando che una serie razionale di gruppi di punti sopra una curva è sempre costituita di gruppi equivalenti\Note{1}{s233R-1}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni}. Libro V, cap.~I, \S~10, Nota (vol.~III, pag.~78).}, si deduce che $P(G)$ e $P'(G)$, sezioni di $\bar{C}$ con codesti gruppi di $C$, sono equivalenti \textit{sopra la detta $\bar{C}$.} \NP{} Ora, avendo dimostrato che le $\infty^2$ curve $L$ di $\Phi$ (corrispondenti ai punti di $F$) non possono essere tutte equivalenti, dobbiamo ancora esaminare l’ipotesi che ogni $L$ di $\{L\}$ faccia parte di una serie $\infty^1$ di curve $L$ equivalenti, e riconoscere che, in tale ipotesi, la superficie $F$ contiene un fascio di genere due. Invero nella detta ipotesi si troverà su $F$ un fascio di curve $K$ ai cui punti rispondono curve $L$ equivalenti, e si può stabilire che le $C$ di una serie $C(O)$, passanti per un punto qualunque $O$ della superficie, e quindi tutte le $C$, segano su una $K$ gruppi equivalenti: a tal uopo basta ripetere il ragionamento fatto innanzi, mostrando che sono equivalenti (entro la serie $C(O)$) i gruppi di curve comuni a $C(O)\ C(P)$ e $C(O)\ C(P')$, e quindi sono anche equivalenti, sulla curva $K$, i gruppi di punti $P(G)$ e $P'(G)$ sezioni della $K$ colle $C$ di $C(O)$.

In tal guisa si verifica che le $\infty^2$ curve $C$ di $F$, fra loro disequivalenti, segano su ogni $K$ gruppi equivalenti; quindi il sistema continuo $\infty^2$ $\{C\}$ si costruisce a partire da un sistema lineare $|C|$, o da una curva $C$, sommando e sottraendo curve $K$ del fascio $(K)$: il quale risulta perciò di genere ($\varrho\geq 2$ e quindi) $p_g-p_a=2$.

Così è giustificato l’enunciato \textit{Lemma}.

Ora si può aggiungere che: \textit{le superficie d’irregolarità $q=2$, con $p_g>0$, contenenti un fascio di genere due di curve} (di genere $\pi>0$) \textit{hanno il $p_a\geq 0$.}

Infatti se sia data una superficie $F$, di genere numerico $p_a=-1$, la quale contenga un fascio di genere due di curve $K$, dimostriamo che si ha per essa: $p_g>1$.

\leavevmode \Pg{442}Calcolando l’invariante di Zeuthen-Segre in relazione al fascio $(K)$, si trova
\[ \Delta-4+8\Sic{318}(\pi-1)=12p_a-p^{(1)}+9=-3-p^{(1)} \] e quindi
\[ p^{(1)}=1,\qquad \Delta=0,\qquad \pi=1; \] perciò le curve ellittiche del fascio $(K)$ risultano fra loro birazionalmente identiche. Allora (come in Cap.~X, \S~11) si può costruire un fascio (che a priori sarebbe razionale o ellittico e risulterà poi ellittico) di curve $C$, senza punti base, direttrici delle $K$: quindi\Note{1}{s234L-1}{Cfr. l’osservazione al \S~8 del Cap.~IX.} le curve canoniche di $F$ saranno composte coi gruppi canonici delle $K$ di $(K)$ ed eventualmente anche da parti fisse (in modo più preciso da $(s-1)C_s$ dove $sC_s=C$\Sic{319} sia una curva multipla $s$-pla del fascio $(C)$); si deduce \[ p_g\geq 2 \] \Qed{c. d. d.}

In base al lemma sulle superficie d’irregolarità $q=2$, e all’osservazione che le superficie con $q=2$ contenenti un fascio di genere due hanno il $p_g\geq 2$, e quindi $p_a\geq 0$, possiamo dire che, una superficie $F$ con $p_a=-1$ e $p_g=1$ si lascia rappresentare sopra una superficie iperellittica $\Phi$, semplice o multipla, che avrà una certa curva di diramazione $D$. Alla $D$ risponde su $F$ la curva canonica; perciò, se il genere lineare di $F$ vale $p^{(1)}=1$, si avvererà uno dei due casi seguenti, che ci riporteranno ai casi 1) e 2) menzionati innanzi:

1) la $D$ è una curva ellittica d’ordine maggiore di zero, ovvero

2) la $D$ è una curva d’ordine zero.

1) Nel primo caso le $\infty^2$ trasformazioni in sè della superficie iperellittica $\Phi$, appartenenti al gruppo continuo $\Gamma$, mutano la $D$ (di grado zero) nelle curve d’un fascio, e ciascuna $D$ di questo (o ciascuna componente irriducibile della $D$) è invariante per un sottogruppo ellittico $\infty^1$ del $\Gamma$. Segue di qui che la superficie $\Phi$ multipla ammette un gruppo ellittico $\infty^1$ di trasformazioni, ossia è una superficie ellittica, c. d. d.

2) Se invece sopra la superficie multipla $\Phi$ (privata di curve eccezionali) non vi è curva di diramazione, la $F$ è, come la $\Phi$, una superficie abeliana, ossia iperellittica (Cap.~IX, \S~9); e si avvera dunque il caso 2).

Si possono distinguere i due casi 1) e 2) osservando che, nel caso 1) (per essere $p_g=1$ e non $p_g>1$) alle curve ellittiche del fascio $(D)$ di $\Phi$, o meglio alle loro componenti irriducibili, rispondono su \Pg{443}$F$ le curve $K$ d’un fascio ellittico di curve ellittiche, in cui il numero delle curve dotate di punto doppio vale $\Delta=0$.

Pertanto in questo fascio $(K)$, formato di curve birazionalmente identiche, vi sarà tutt’al più un certo numero di curve multiple $D_i$ da contare ciascuna $s_i$ $(>1)$ volte, e la particolare curva $D$ che costituisce la curva di diramazione della $\Phi$ multipla sarà composta di un certo numero $r$ di codeste curve:
\[ D=\Sigma(s_i-1)D_i. \]

Segue di qui che nel fascio $(K)$ sopra $F$ la curva canonica, rispondente alla $D$, è
\[ \Sigma\frac{s_i-1}{s_i}K. \]

Quindi, se $r>1$, si avrà su $F$ un sistema bicanonico di dimensione $\geq r-1$:
\[ |rK+\Sigma\frac{s_i-2}{s_i}K|, \] aventi\Sic{320} come componenti fisse le curve che rispondono alle $D_i$ di molteplicità $s_i>2$, contate $s_i-2$ volte; e, in ogni caso, ove sia $r=1$, si avrà su $F$ un sistema quadricanonico $\infty^1$ almeno, di cui le componenti variabili sono coppie di curve $K$, formanti una $g^1_2$ entro il $(K)$ ellittico. \NP{} In conclusione, nel caso 1), la superficie ellittica $F$ $(p_a=-1,\ p_g=1,\ p^{(1)}=1)$ ha il quadrigenere
\[ P_4>1, \] mentre la superficie iperellittica (cogli stessi $p_a=-1$, $p_g=1$ e $p^{(1)}=1$, ma con curva canonica d’ordine zero) avrà tutti i plurigeneri eguali ad uno e, in particolare il \textit{quadrigenere}:
\[ P_4=1. \]

Riassumiamo i risultati ottenuti:

\textit{Le superficie, non riferibili a rigate} ($P_4+P_6>0$ o $P_{12}>0$), \textit{che ammettono un gruppo continuo di trasformazioni birazionali in sè stesse, sono caratterizzate globalmente dai valori dei generi:}
\[ p_a=-1,\qquad p^{(1)}=1; \] \textit{esse sono sempre o superficie ellittiche (con un gruppo $\infty^1$) e $p_g>1$ ovvero $p_g=1$ e $P_4>1$; o superficie iperellittiche (con un gruppo $\infty^2$) se}
\[ p_g=P_4=1. \]

\leavevmode \Pg{444}Che le superficie iperellitiche\Sic{321} non siano in generale anche ellittiche, cioè che il loro gruppo $\infty^2$ non contenga generalmente alcun sottogruppo $\infty^1$ algebrico (ellittico), si può vedere riferendosi alla superficie di Jacobi che risponde ad una curva $C$ di genere due (superficie $F$ rappresentativa delle coppie di punti di $C$), o similmente alle involuzioni abeliane sopra $F$ o alle $F$ multiple senza curva di diramazione.

La $F$ iperellittica così costruita non contiene curve ellittiche, ove la $C$ non contenga una involuzione ellittica $\gamma_n^1$, d’un certo ordine $n>1$, ovvero degeneri in una coppia di curve ellittiche; nel caso particolare in cui la detta $F$ contenga una curva ellittica $C$, questa sarà portata dalle trasformazioni del gruppo $\Gamma$ di $F$ nelle curve d’un fascio ellittico $(C)$ e (d’accordo col teorema sugli integrali riducibili di Picard-Poincaré, interpretato geometricamente da \textsc{Castelnuovo}) vi sarà su $F$ un secondo fascio ellittico $(K)$ pure di curve ellittiche: le quali si costruiscono come direttrici del fascio $(C)$ nel modo indicato nel \S~11 del Cap.~X. Pertanto la $F$ si potrà ritenere in due modi diversi come superficie ellittica, ammettendo due gruppi ellittici $\infty^1$ di trasformazioni, sottogruppi del $\Gamma$ $\infty^2$, che hanno come traiettorie le $C$ e le $K$. Infine aggiungiamo che la detta $F$, due volte ellittica, di determinante $n>1$ (ove le $C$ e le $K$ si seghino in $n$ punti), si lascia rappresentare sopra la particolare superficie iperellittica (e due volte ellittica di determinante \textit{uno}) che è la superficie di Jacobi corrispondente alla curva di genere due degenere in due curve ellittiche, superficie da prendersi come multipla secondo $n$. \NP{} \textit{Osservazione.} -- Le condizioni con cui abbiamo definito la famiglia delle superficie ellittiche ed iperellittiche ($p_a=-1\quad p^{(1)}=1$) contengono qualcosa di sovrabbondante:

\Keepline{\textit{la condizione $p^{(1)}=1$ è conseguenza della $p_a=-1$.}}

Dimostreremo ciò, per le superficie ellittiche con $p_g$ qualunque, nel \S~8; qui l’affermazione verrà giustificata per quanto concerne le superficie col $p_g=1$, cioè essenzialmente pel caso iperellittico.

Partiamo dalla conclusione acquisita innanzi che: «\,le superficie $F$ coi generi $p_a=-1$ e $p_g=1$ si lasciano rappresentare sopra una superficie iperellittica $\Phi$, semplice o multipla\,». Se si ha una $\Phi$ multipla, vi sarà su questa una curva di diramazione $D$ di genere $p^{(1)}$ eguale al genere lineare di $F$, e si tratta di accertare che dall’ipotesi $p^{(1)}>1$ segue
\[ p_a\geq 0. \]

Dimostriamo la cosa nell’ipotesi più semplice in cui la curva di diramazione $D$ della $\Phi$ sia una curva semplice, di genere $\varrho=p^{(1)}$, dotata di un certo numero $\delta$ di nodi e di un certo numero $\tau$ di \Pg{445}cuspidi, caso a cui si riferisce la formula di Severi\Note{1}{s235R-1}{Per completare la dimostrazione occorre dunque estendere questa formula al caso in cui la detta curva di diramazione sia comunque composta di parti multiple. \NP{} Che in tal guisa si pervenga al risultato enunciato siamo accertati \textit{a priori} da una considerazione (che riposa in parte sulla teoria degli integrali semplici di prima specie appartenenti ad una superficie), quale ci viene gentilmente comunicata da G.~\textsc{Castelnuovo}. Ed è che, per le superficie irregolari non riferibili a rigate, designando con $I$ l’invariante di Zeuthen-Segre, si ha
\[ I+4=13+12p_a-p^{(1)}\geq 0. \] \NP{} Infatti per $p_a<0$ (cioè $p_a=-1$) segue
\[ p^{(1)}=1. \]} che lega i generi numerici $p'_a$ e $p_a$ delle due superficie $\Phi$ ed $F$ in corrispondenza $(1,n)$ (cfr.~Cap.~V, \S~8). La detta formula ci dà\NoteText{2}{s235R-2}{Il caso in cui vale la diseguaglianza risponde all’ipotesi in cui si abbiano su $D$ dei punti fondamentali per la corrispondenza $(1,n)$.}
\[ 24(p_a+1)\geq 24n(p'_a+1)+6(\varrho-1)-2\tau,\NoteMark{2}{s235R-2} \] dove
\[ p'_a=-1,\qquad \varrho>1, \] cioè
\[ 24(p_a+1)\geq 6(\varrho-1)-2\tau. \]

Ma, sopra la superficie iperellittica $\Phi$ la $D$ appartiene almeno ad un sistema $\infty^2$, e possiede una serie caratteristica (segata dalle curve infinitamente vicine) di grado \[ 2\delta+3\tau\leq 2(\varrho+\delta+\tau-1). \]

Pertanto si avrà
\[ \tau\leq 2(\varrho-1) \] e
\[ 24(p_a+1)>0, \] cioè
\[ p_a\geq 0. \] \Qed{c. d. d.}

Riassumendo: \textit{Le superficie coi generi}
\[ p_a=-1\qquad \text{e}\qquad p_g=1 \] \textit{hanno il genere lineare}
\[ p^{(1)}=1 \] \textit{e, dove posseggano una curva canonica d’ordine zero (ciò che accade per $P_4=1$) sono superficie iperellittiche.}

\textit{Notizia.} -- L’analisi delle superficie, non riferibili a rigate, che ammettono un gruppo continuo di trasformazioni in se stesse, \Pg{446}s’inizia collo studio delle superficie iperellittiche fatto da \textsc{Picard} sotto l’aspetto trascendente\Note{1}{s236L-1}{E.~\textsc{Picard}, \textit{\Lang{french}{Mémoire sur la théorie des fonctions algébriques de deux variables indépendantes.}} Journal de Mathématiques, 1889. (Cap.~III). Cfr. il t.~II del Traité di \textsc{Picard} e \textsc{Simart}, Parigi 1906.}.

Una brillante applicazione degli integrali semplici di differenziali totali che egli stesso ha introdotto nella scienza, conduce l’autore a caratterizzare le superficie, della specie indicata, che posseggono un gruppo $\infty^2$ di trasformazioni permutabili, mercè:

1) l’esistenza di due integrali semplici di prima specie;

2) l’esistenza di un integrale doppio di prima specie (che, secondo \textsc{Clebsch} e \textsc{Noether}, vuol dire $p_g=1$);

3) e la mancanza di una curva canonica (pura) d’ordine maggiore di zero.

La condizione 3) (che il \textsc{Picard}, ha avvertito ma, ingannato da un errore di \textsc{Noether}, riteneva superflua) porta l’invertibilità dei due integrali semplici e quindi la rappresentazione parametrica della superficie con funzioni (iperellittiche) quattro volte periodiche di due variabili indipendenti. \NP{} Da questo risultato \textsc{Enriques}\Note{2}{s236L-2}{\textit{Sulle superficie algebriche che ammettono un gruppo continuo di trasformazioni birazionali in se stesse.} Rendic. Circolo Mat. di Palermo, 1905.} ha tratto la caratterizzazione delle superficie iperellittiche mediante i valori dei generi $p_a=-1$, $p_g=P_4=1$.

Più tardi \textsc{Severi}\Note{3}{s236L-3}{\textit{Sulle superficie algebriche che ammettono un gruppo continuo permutabile a due parametri di trasformazioni birazionali.} Atti Istituto Veneto, 1908.} ha tradotto la dimostrazione del teorema di Picard in forma geometrica, deducendo direttamente l’esistenza del gruppo $\infty^2$ di trasformazioni dalle condizioni $p_a=-1$, $p_g=1$ e curva canonica d’ordine zero, come anche qui si è fatto.

Il caso delle superficie con un gruppo ellittico $\infty^1$, già incontrato da \textsc{Picard}, viene esaurito, sotto l’aspetto trascendente, dall’analisi di \textsc{Painlevé}\Note{4}{s236L-4}{P.~\textsc{Painlevé}, \textit{\Lang{french}{Leçons sur la théorie analytique des équations différentielles.}} Stoccolma, 1895 (pag.~270).} che definisce le superficie ellittiche mediante una rappresentazione parametrica con funzioni ellittiche d’un parametro e algebriche d’un altro, e riesce quindi a classificare tutte le superficie, non riferibili a rigate, possedenti un gruppo continuo di trasformazioni in sè. La traduzione geometrica di questo risultato e la classificazione dell’intera famiglia di superficie mediante i valori dei generi, è stata conseguita da \textsc{Enriques} nella citata Memoria del 1905\Note{5}{s236L-5}{\textit{Sulle superficie algebriche che ammettono un gruppo continuo ecc.} l. c. In parte già nella precedente Memoria, pubblicata egualmente nei Rendiconti del Circolo Mat. di Palermo: \textit{Sulle superficie di genere zero} (1905).}.

\Opens{447}%
\Sec{sec.XI.5}{5}{Superficie coi generi $p_g=1$ e $p^{(1)}=1$.}{Superficie coi generi p\textunderscore{}g=1 e p⁽¹⁾=1}

I risultati stabiliti nei precedenti paragrafi ci permettono ora di classificare le superficie di genere geometrico $p_g=1$, aventi il genere lineare $p^{(1)}=1$. Queste superficie si possono distribuire in tre famiglie:

1) Superficie regolari di genere $p_a=p_g=1$ con curva canonica d’ordine zero (caratterizzate dal valore del bigenere $P_2=1$), che danno luogo a infinite classi di superficie (con 19 moduli) a sezioni iperpiane canoniche di genere $\pi$, d’ordine $n=2\pi-2$, nello spazio $S_\pi(\pi=2,\ 3\Dots)$ (Cfr.~Cap.~VII, \S~2).

2) Superficie iperellittiche coi generi $p_a=-1$ e $p_g=1$, possedenti del pari una curva canonica d’ordine zero (caratterizzate dal valore del quadrigenere $P_4=1$), che danno luogo ancora ad infinite classi di superficie normali a curve sezioni canoniche di genere $\pi$, d’ordine $n=2\pi-2$ nello spazio $S_{\pi-2}$ (queste classi dipendendo, come diremo, da tre moduli).

3) Superficie possedenti un fascio (razionale o ellittico) di curve ellittiche: questa proprietà appartiene alle superficie 1) e 2) soltanto per valori particolari dei loro moduli.

Per dimostrare che «\,\textit{le tre famiglie di superficie} 1), 2), 3) \textit{esauriscono le superficie aventi i generi $p_g=1$ e $p^{(1)}=1$}\,» conviene in parte richiamare osservazioni già fatte innanzi in questo trattato, in parte riconoscere alcuni fatti non ancora osservati. Si tratta delle proposizioni seguenti:

\textit{a}) le superficie di genere geometrico $p_g=1$ hanno il genere numerico
\[ p_a\ge -1, \] cioè
\[ p_a=1 \qquad \text{o} \qquad p_a=0 \qquad \text{o} \qquad p_a=-1; \]

\textit{b}) le superficie (regolari) per cui $p_g=p_a=1$ con curva canonica d’ordine zero, sono definite dal valore del bigenere $P_2=1$ (Cap.~VII, \S~2); invece le superficie di questa famiglia che hanno il genere lineare $p^{(1)}=1$, e posseggono una curva canonica (pura) d’ordine maggiore di zero, avendo il $P_2>1$, conterranno anche un fascio (lineare) di curve ellittiche, bicanoniche o componenti delle bicanoniche;

\textit{c}) le superficie per cui $p_g=1$, con curva canonica d’ordine zero hanno il genere numerico $p_a=1$ ovvero $p_a=-1$ (Cap.~IX, \S~8) e, se $p_a=-1$ hanno pure il genere lineare $p^{(1)}=1$, e sono \Pg{448}superficie iperellittiche o superficie ellittiche, con un fascio di curve ellittiche, secondochè $P_4=1$ o $P_4>1$ (\S~4);

\textit{d}) le superficie per cui $p_g=1$, $p_a=0$ e $p^{(1)}=1$ (che per la \textit{b}\Sic{322}) debbono contenere una curva canonica d’ordine maggiore di zero) posseggono un fascio ellittico di curve paracanoniche, ed hanno quindi il bigenere $P_2>1$.

Fra queste proposizioni la \textit{b}) e \textit{c}) richiamano conoscenze già acquisite, perciò basterà dimostrare le \textit{a}) e \textit{d}) che portano qualcosa di nuovo.

La prop. \textit{a}) essendo già stabilita per le superficie ellittiche e iperellittiche, basterà dimostrarla nell’ipotesi che la superficie $F$ (di genere $p_g=1$) non possegga un gruppo continuo di trasformazioni in sè (più avanti, \S~7\Sic{323}, questa proposizione apparirà come caso particolare d’un teorema più generale per cui il genere numerico delle superficie non riferibili a rigate vale sempre $p_a\ge-1$).

Sia $F$ una superficie di genere $p_g=1$, che non ammetta un gruppo continuo di trasformazioni, e sia $q=p_g-p_a$ la sua irregolarità: si vuol ridurre all’assurdo l’ipotesi
\[ q>2, \] cioè
\[ p_a<-1. \]

A tal uopo, assumendo $q>2$, si consideri la varietà di Picard $V_q$ corrispondente ad un sistema continuo $\infty^q$ di curve $C$ disequivalenti, preso sulla nostra $F$. Come abbiamo veduto (Cap.~IX, \S~11), ove la $F$ non contenga un fascio irrazionale di curve $K$, una serie $\infty^1$ di curve $C$ di $\{C\}$ conduce a costruire una superficie, semplice o multipla, identica ad $F$ entro la detta $V_q$. Anzi, in vista di mostrare che $p_g\ge q$, si può ritenere che si abbia in $V_q$ una superficie semplice identica ad $F$: giacchè nel caso di una superficie multipla, richiamando l’\textit{osservazione} del \S~4, si vede che se questa superficie ammette un gruppo continuo di trasformazioni in sè, mentre la $F$ non possiede un tal gruppo, il genere numerico della $F$ risulta $p_a\ge0$, e di conseguenza per la $F$ medesima, $p_g\ge q$.

Ordunque si abbia in $V_q$ una superficie identica ad $F$ (che torniamo a indicare con $F$) la quale non ammetta un gruppo continuo di trasformazioni in sè; mediante le $\infty^q$ trasformazioni della $V_q$ la nostra $F$ viene trasformata in una serie $\infty^q$ di superficie analoghe, diciamo $\{F\}$. Per semplicità supponiamo dapprima $q=3$. Siccome la $V_q=V_3$ ha il genere geometrico uno, il sistema lineare $\infty^2$ caratteristico di $F$, segato sopra una $F$ dalle superficie infinitamente vicine, sarà costituito di curve speciali (residue dell’intersezione colla varietà canonica di $V_3$ e, quindi, canoniche), sicchè risulterà per la $F$
\[ p_g\ge3. \]

\leavevmode \Pg{449}Il ragionamento si estende al caso $q>3$. In questo caso si assumerà entro la serie $\{F\}$ una serie $\infty^{q-3}$ di superficie $F$, che costituisce una varietà $V_{q-1}$, e si supporrà in generale che tale varietà sia contenuta in un sistema lineare $|V_{q-1}|$ di dimensione $r$ (grande quanto si vuole); quindi si costruirà il sistema continuo $\infty^{r+q}$ $\{V_{q-1}\}$ generato da $|V_{q-1}|$ mediante le $\infty^q$ trasformazioni della $V_q$. Questo sistema continuo ha un sistema lineare caratteristico $\infty^{r+q-1}$ di varietà speciali o canoniche, segato sopra una $V_{q-1}$ dalle varietà infinitamente vicine; perciò le dette $V_{q-1}$ hanno il genere
\[ P\ge r+q. \]

Ora si valuti l’infinità delle $V_{q-1}$ di $\{V_{q-1}\}$ che contengono una $F$: vi sono $\infty^q F$, e $\infty^{r+q}V_{q-1}$ contenenti ciascuna $\infty^{q-3}F$, sicchè la dimensione del sistema $\{F\}$ risulta (nell’ipotesi più sfavorevole):
\[ r+2q-3-x=q \] dove $x$ indica l’infinità del sistema delle $V_{q-1}$ contenenti una $F$: $x=r+q-3$. Segue di qui che il sistema caratteristico di $\{V_{q-1}\}$ in una $V_q$\Sic{324} sega sopra una $F$ in essa contenuta, un sistema lineare (speciale o canonico) la cui dimensione è almeno:
\[ r+q-1-(x-1)=3. \]

E pertanto si deduce che il genere di $F$ vale
\[ p_g\ge4. \]

In conclusione abbiamo dimostrato che una superficie $F$ di genere $p_g<3$, che non contenga un fascio irrazionale di curve, non può avere l’irregolarità
\[ q>2; \] in particolare una $F$ di genere $p_g=1$ avrà il genere numerico
\[ p_a\ge-1. \]

La conclusione si estende all’ipotesi che la $F$ contenga un fascio irrazionale di curve $(C)$, perchè il computo dell’invariante di Zeuthen-Segre dà, in rapporto a questo fascio,
\[ \begin{aligned} \Delta-4&\ge12p_a\Sic{325}-p^{(1)}+9,\\ 12(p_a+1)-p^{(1)}\Sic{326}&\le0,\\ p_a&\ge-1 \end{aligned} \] e per $p_a=1\Sic{327}$, $p^{(1)}=1$. \NP{} Il teorema \textit{d}) si dimostra come segue.

Si consideri sopra $F$ un sistema lineare (irriducibile) $|C|$, di un certo genere $\pi$.

Il suo sistema aggiunto $|C'|$ avrà la dimensione
\[ p_a+\pi-1=\pi-1, \] \Pg{450}e segherà sopra una $C$ una serie $g^{\pi-2}_{2\pi-2}$, di deficienza uno, contenuta nella serie canonica. Inoltre il detto $|C'|$ sarà contenuto in una serie $\infty^1$ di sistemi lineari paraggiunti $|\overline{C}'|$, secanti egualmente su $C$ una serie $g^{\pi-2}_{2\pi-2}$. Pertanto vi sarà una curva paracanonica ellittica definita come differenza
\[ \overline{C}'-C, \] e le curve paracanoniche analoghe $K$ formeranno su $F$ un fascio ellittico: aggiungasi che ogni curva $2K$ apparterrà quindi ad un sistema lineare $\infty^1$ (almeno) e perciò $P_2>1$, \Qed{c. d. d.}

\textit{Osservazione.} -- Un esempio di superficie avente i generi $p_a=0$, $p_g=1$, $p^{(1)}=1$, e possedente un fascio ellittico di curve ellittiche, è dato dalle più semplici superficie paraellittiche, che abbiamo incontrato nel \S~11 del Cap.~X.

Può essere interessante di studiare e classificare le superficie con $p_a=0$ e $p_g=1$, aventi il genere lineare $p^{(1)}=1$, o anche $p^{(1)}=2\Dots$

I risultati conseguiti si lasciano riassumere dicendo: \textit{Le superficie, non riferibili a rigate $(P_{12}>0)$, che posseggono una curva canonica o pluricanonica d’ordine zero} (e quindi sistemi lineari senza punti base di genere $\pi$ e grado $n=2\pi-2$) \textit{sono definite dalla condizione}
\[ P_{12}=1, \] \textit{che porta}
\[ p^{(1)}=1 \] \textit{e dà luogo alle seguenti famiglie:}

1) \textit{$p_g=0$ e $p_a=0$, superficie regolari con curva bicanonica d’ordine zero $(P_2=1)$, rappresentate dalla superficie del 6\textsuperscript{o} ordine che passa doppiamente per gli spigoli d’un tetraedro} (Cap.~VII, \S~1);

2) \textit{$p_g=0$ e $p_a=-1$, superficie ellittica dei tipi} $\mathrm{I}_a\ \mathrm{I}_b\ \mathrm{II}_a\ \mathrm{II}_b\ \mathrm{III}_a\ \mathrm{III}_b\ \mathrm{III}_c$ (Cap.~X, \S\S~16-19); \NP{} 3) \textit{$p_g=1$ e $p_a=1$ $(P_2=1)$, superficie regolari coi generi uno} (Cap.~VII, \S~2);

4) \textit{$p_g=1$ e $p_a=-1$ $(P_4=1)$ superficie iperellittiche} (\S\S~4 e 6 di questo capitolo).

\Sec{sec.XI.6}{6}{Nota sulla teoria geometrica delle superficie iperellittiche.}{Nota sulla teoria geometrica delle superficie iperellittiche}

Fra le famiglie di superficie col $P_{12}=1$, contrassegnate coi nn. 1) 2) 3) 4) alla fine del precedente paragrafo, conviene distinguere: da una parte le superficie di genere $p_g=1$, che sono le 3) e 4) ($p_g=1$, \Pg{451}$p_a=1$ e $p_a=-1$) e dall’altra le superficie di genere $p_g=0$ (regolari con $P_2=1$, ovvero ellittiche) che sono le 1) e 2). Queste ultime costituiscono un numero finito di famiglie a ciascuna delle quali appartiene un certo numero di moduli: precisamente: 10 moduli alle 1), 2 moduli o 1 modulo alle 2). Invece le superficie 3) e 4) danno luogo a \textit{infinite famiglie} distinte dai valori di (almeno) un carattere aritmetico, a ciascuna delle quali appartiene un certo numero di moduli.

Ciò che qui si asserisce è stato dimostrato per le superficie con tutti i generi uno (le 3)) nel Cap.~XII\Sic{328}, \S~2; ma sussiste anche per le superficie iperellittiche 4), come occorre qui spiegare. \NP{} La \textit{classificazione delle superficie iperellittiche} risulta anzitutto, sotto l’aspetto trascendente, dalla rappresentazione parametrica di esse mediante funzioni 4 volte periodiche di due variabili indipendenti\Note{1}{s239R-1}{Cfr. p. es. \textsc{Enriques-Chisini}, \textit{Lezioni.} Libro VI, cap.~III, \S~39 (vol.~IV, pag.~242).}. I periodi normali primitivi di esse si possono ridurre alla tavola
\[ \begin{tabular}{cccc} $1$ & $0$ & $g$ & $h$ \\ $0$ & $\dfrac{1}{\delta}$ & $h$ & $g',$ \end{tabular} \] dove $\delta$ è un carattere intero (il cosidetto \textit{divisore} delle corrispondenti superficie). Ora per $\delta=1$ si ha la \textit{superficie tipo}, che è la superficie di Jacobi, $F_j$, rappresentativa della varietà delle \textit{coppie di punti della curva di genere due}; invece per $\delta>1$ si ha una $F_j$ multipla secondo $\delta$ senza curva di diramazione, ovvero un’involuzione d’ordine $\delta$ sulla stessa superficie $F_j$.

La classificazione delle superficie iperellittiche così ottenuta ha un significato algebrico-geometrico, e si pone quindi il problema di giustificarla sotto questo aspetto. Diciamo in breve a quale\Sic{329} ordini di considerazioni si venga condotti in tal guisa. \NP{} Anzitutto si possono determinare i caratteri della superficie di Jacobi $F_j$:
\[ p_g=1,\qquad p_a=-1 \] e curva canonica d’ordine zero (quindi $P_4=1$). Ciò si ottiene rappresentando la $F_j$ sopra la superficie doppia di Kummer, del 4\textsuperscript{o} ordine con 16 punti doppi, come si è visto nel \S~8 del Cap.~V\Note{2}{s239R-2}{Cfr. anche \textsc{Enriques-Chisini}, \textit{Lezioni.} L.~V.\Sic{330} Cap.~III, \S~40 (Vol.~IV pag.~24\Sic{331}).}. Questa rappresentazione si basa sulla conoscenza delle trasformazioni (involutorie) di 2\textsuperscript{a} specie della varietà delle coppie di punti della curva $C$ di genere due, quali si ottengono associando le \Pg{452}coppie residue l’una all’altra rispetto ad una $g^2_4$ presa su $C$: un’involuzione così definita è birazionalmente identica ad una superficie di Kummer, del 4\textsuperscript{o} ordine, avente 16 punti doppi che corrispondono alle 16 coppie di punti della $C$ provenienti dalla bisezione della $g^2_4$.

Ora sulla superficie di Jacobi $F_j$ i prodotti delle dette involuzioni $I$ danno luogo alle trasformazioni di un gruppo continuo abeliano $\Gamma$; e vi sono trasformazioni cicliche del $\Gamma$ che generano gruppi finiti $G_\delta$ in esso contenuti: un tale $G_\delta$ (sia p. es. un $G_\delta$ ciclico) dà luogo su $F_j$ ad una involuzione $I_\delta$ d’ordine $\delta$, priva di punti doppi, cui risponde in generale una superficie iperellittica $F_\delta$ diversa dalla $F_j$. Si ottengono così le superficie iperellittiche di divisore $\delta>1$. E si può vedere che esse possono anche prodursi a partire dalla $F_j$ multipla secondo $\delta$, senza curva di diramazione; a tale scopo occorre riconoscere che coi gruppi di un’involuzione $I_\delta$, si può costruire una involuzione d’ordine superiore, diciamo $r\delta$, che riesca birazionalmente identica alla $F_j$.

In ciò che si è detto viene esposto il disegno di una \textit{teoria geometrica delle superficie iperellittiche}, basata sullo studio delle trasformazioni cicliche appartenenti al gruppo $\Gamma$ della superficie di Jacobi $F_j$: un tale studio si presenta come una estensione dello studio delle involuzioni cicliche sulle curve ellittiche, che si trova sviluppato nelle «\,Lezioni\,» di \textsc{Enriques-Chisini}\Note{1}{s240L-1}{Libro V, cap.~III, \S\S~27-28 (vol.~III, pagg.~251-298).}.

Ma la considerazione delle superficie iperellittiche sotto l’aspetto geometrico ci mette di fronte anche ad altri problemi interessanti.

Invero noi abbiamo dimostrato (Cap.~IX, \S~9) che una varietà abeliana $V_q$ si può ritenere identica ad una varietà semplice o multipla contenuta imprimitivamente entro la varietà di Jacobi $V_p$ che risponde ad una curva di genere $p\ge q$; ma non sussiste in generale che possa prendersi sempre $p=q$, perchè il numero dei moduli da cui dipende la $V_q$ è maggiore di quello, $3q-3$, delle curve di genere $q$\Note{2}{s240L-2}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~III, \S~33 (vol.~III, pag.~355) e Libro VI, cap.~III, \S~35 (vol.~IV, pag.~216).}. Ora la teoria trascendente ci mostra che le superficie iperellittiche (con un dato divisore) dipendono da \textit{tre moduli}, e perciò si riducono tutte al tipo della superficie di Jacobi $F_j$ semplice o multipla, e, in quest’ultimo caso, anche ad involuzioni (prive di punti doppi) sopra la $F_j$.

La cosa si può riconoscere sotto l’aspetto geometrico, nel modo che brevemente accenniamo. Sopra una superficie iperellittica $F$ (per cui $p_a=-1$) una curva di genere $\pi$ appartiene, in generale, ad un sistema lineare di dimensione $\pi-2$, in cui sarà contenuto \Pg{453}un numero finito di curve $C$, dotate di $\pi-2$ punti doppi, e perciò di genere due.

Mercè le trasformazioni di prima specie della $F$, appartenenti al gruppo $\Gamma$, si otterrà quindi su $F$ un sistema continuo $\infty^2$ $\{C\}$ di curve di genere due, fra loro birazionalmente identiche, i cui \textit{tre moduli} forniranno i moduli della $F$. Ora una $C$ di codesto sistema è invariante per \textit{una} trasformazione (involutoria) di seconda specie\Note{1}{s240R-1}{Riferendosi alla rappresentazione parametrica del gruppo $\Gamma$ una trasformazione di seconda specie si può fare rispondere a quella in cui una $\pi$ di $\Gamma$ si muta nell’inversa $\pi^{-1}$. È facile persuadersi che, anche nel caso in cui la curva $C$ di genere due possegga trasformazioni singolari in sè, non vi possono essere più trasformazioni di 2\textsuperscript{a} specie di $F$ che la lascino invariata.} della $F$, che subordina sulla $C$ la sua $g^1_2$; quindi il gruppo $\Gamma$ è birazionalmente identico, sia alla superficie $F$ (concepita come luogo di punti) sia al sistema $\{C\}$ ritenuto come varietà $\infty^2$ di elementi (curve $C$). Segue di qui che la $F$ riesce birazionalmente identica alla serie $\infty^2$ dei gruppi di punti segati dalle curve di $\{C\}$ sopra una $C$ particolare: se i gruppi di questa serie sono tutti disequivalenti la $F$ risulta identica alla superficie di Jacobi che risponde alla detta $C$; se invece per ogni gruppo della detta serie vi è un certo numero $\delta$ di gruppi equivalenti, la \textit{superficie} iperellittica $F$ risulta birazionalmente \textit{identica ad una involuzione $I_\delta$ d\Sic{332} ordine $\delta$ sopra la superficie di Jacobi.} \NP{} Il teorema stabilito assume un significato geometrico interessante in relazione a diverse costruzioni che possono darsi delle superficie iperellittiche. Invero si può costruire una superficie iperellittica a partire dalla varietà di Jacobi corrispondente ad una curva $C_p$ di genere $p$. Quando su questa $C_p$ si trovino due integrali abeliani riducibili a 4 periodi (secondo l’interpretazione geometrica del teorema di Picard-Poincaré dovuta a \textsc{Castelnuovo})\Note{2}{s240R-2}{Cfr.~\textsc{Enriques-Chisini}, \textit{Lezioni.} Libro VI, cap.~III, \S~38 (vol.~IV, pag.~234).} la relativa varietà di Jacobi $V_p$ conterrà un sottogruppo algebrico $\infty^2$ del gruppo $\Gamma$ delle trasformazioni di prima specie, e si avrà quindi una varietà abeliana (cioè una superficie iperellittica) contenuta imprimitivamente in $V_p$. Il teorema precedente ci dice che le superficie iperellittiche costruite in tal guisa si possono anche ritrovare come superficie di Jacobi semplici o multiple, ovvero come involuzioni sulle superficie di Jacobi, corrispondenti alla curva di genere $p=2$.

Giova illustrare questa proprietà riferendosi al caso più semplice in cui si tratti delle superficie iperellittiche contenute imprimitivamente entro la varietà di Jacobi $V_3$, che risponde ad una curva $C_3$ di genere tre. Qui il gruppo $\Gamma$ delle trasformazioni di \Pg{454}prima specie della $V_3$, conterrà due sottogruppi algebrici complementari: un $\Gamma_2\ \infty^2$ che dà luogo ad una schiera d’imprimitività costituita da $\infty^1$ superficie iperellittiche $F_2$, e un $\Gamma_1\ \infty^1$ che dà luogo ad una schiera d’imprimitività costituita da $\infty^2$ curve ellittiche $C_1$, le $F_2$ e le $C_1$ incontrandosi in un certo numero di punti. Ed è agevole dimostrare che ciascuna $C_1$ è una trasformata unirazionale della $C_3$, cioè corrisponde ad una involuzione ellittica $\gamma_n^1$ (di un certo ordine $n$) appartenente alla $C_3$.

Pertanto si potrà costruire una superficie iperellittica $F_2$, contenuta imprimitivamente in una varietà di Jacobi $V_3$, a partire da una curva $C_3$ di genere tre, cui appartenga una involuzione ellittica $\gamma_n^1$; a tal uopo basterà costruire la $C_3$ che risponde ad una cubica $K$ multipla secondo il numero $n$, sulla quale si assumano ad arbitrio 4 punti di diramazione colle relative sostituzioni fra i rami\Note{1}{s241L-1}{Cfr. il teorema d’esistenza per le curve multiple in \textsc{Enriques-Chisini}, \textit{Lezioni.} Libro V, cap.~IV, \S~38 (vol.~III, pag.~427).}. Si noterà che le $C_3$ contenenti una $\gamma_n^1$ ellittica dipenderanno da 4 moduli: l’invariante assoluto della $K$ e le \textit{distanze} di 3 punti di diramazione del\Sic{333} rimanente, sulla stessa curva ellittica $K$.

Tolto l’invariante assoluto di $K$, che risponde a quello delle $C_1$ sulla $V_3$, restano 3 moduli appartenenti alle superficie complementari $F_2$.

Aggiungasi che la $V_3$ di Jacobi costruita innanzi conterrà, in generale, una involuzione costituita dai gruppi di punti sezioni delle $F_2$ e delle $C_1$: la varietà $\overline{V}_3$ rappresentativa di codesti gruppi, che è trasformata unirazionale della $V_3$, sarà la varietà di Jacobi di una curva di genere 3 degenere in una curva ellittica e in una curva di genere due; così dunque (d’accordo col teorema sopra esposto), le superficie iperellittiche $F_2$, che formano un sistema d’imprimitività per il gruppo delle trasformazioni di prima specie della $V_3$, risultano birazionalmente identiche ad una involuzione su una delle analoghe $\overline{F}_2$, che è la superficie di Jacobi corrispondente alla predetta curva di genere due.

I cenni dati innanzi bastino a segnalare l’interesse, la bellezza e la ricchezza delle proprietà, che appartengono alle superficie iperellittiche.

Aggiungeremo soltanto che lo studio delle involuzioni irregolari iperellittiche sopra una superficie iperellittica $F$ (e in ispecie sulla superficie di Jacobi $F_j$) si prolunga naturalmente in quello di altre involuzioni irregolari ellittiche o regolari coi generi uno, che possono appartenere alla $F$ e conducono a superficie cui spetta ancora una \Pg{455}rappresentazione parametrica con funzioni iperellittiche \textit{di rango} $r>1$\Note{1}{s241R-1}{Dove ad ogni punto della superficie rispondono $r$ punti entro il prismatoide dei periodi.}.

Le involuzioni irregolari ellittiche (che appartengono ad $F$ con moduli particolari) danno luogo alle superficie ellittiche con $p_a=-1$, $p_g=0$ e $P_{12}=1$, possedenti una curva canonica virtuale d’ordine zero, come già si è accennato nei \S\S~16-19 del Cap.~X.

Le involuzioni regolari d’ordine 2 appartenenti ad una superficie iperellittica di divisore $\delta\geq1$ conducono in generale a superficie (iperellittiche in senso esteso) di rango $r=2$, e precisamente: per $\delta=1$ alle superficie di Kummer del 4\textsuperscript{o} ordine con 16 punti doppi (Cap.~V, \S~8); e per $\delta>1$ ad una serie di superficie analoghe d’ordine $n=2\pi-2$ a sezioni iperpiane canoniche di genere $\pi$ nello spazio $S_\pi$ $(\pi=4,5,6,\Dots)$, dotate di 16 punti doppi. Ma per moduli particolari si presentano pure sopra una $F$ \textit{involuzioni regolari singolari}, le quali vengono generate da un gruppo finito di trasformazioni birazionali della detta $F$; e in base a questa generazione (dimostrata da \textsc{Enriques-Severi}) sono state classificate nella loro integrità dalle memorie già citate, che vicendevolmente si completano, di \textsc{Enriques} e \textsc{Severi}\Note{2}{s241R-2}{\textit{\Lang{french}{Mémoire sur les surfaces hyperellyptiques\Sic{334}.}} Acta Mathemat., t.~32 e 33 (1908).} e di \textsc{Bagnera} e \textsc{De Franchis}\Note{3}{s241R-3}{\textit{Le superficie algebriche le quali ammettono una rappresentazione parametrica mediante funzioni iperellittiche di due argomenti.} Memorie della Soc. It. d. Scienze (detta dei XL), 1908.}. \NP{} Infine ricorderemo che questo ordine di considerazioni si estende, dalle superficie iperellittiche alle superficie regolari con tutti i generi uno, sulle quali è dato pure di trovare involuzioni regolari dello stesso genere $p_g=1$ (o con $p_g=0$ e bigenere $P_2=1$), che vengono generate da un gruppo finito di trasformazioni birazionali. In proposito basterà menzionare i lavori interessanti della scuola belga, e particolarmente di \textsc{Godeaux}.

\Sec{sec.XI.7}{7}{Classificazione generale delle superficie algebriche\Note{4}{s241R-4}{Cfr.~\textsc{Enriques}, \textit{Sulla classificazione delle superficie algebriche in particolare di genere lineare $p^{(1)}=1$.} Rendic. Acc. Lincei, Febbraio 1914.}.}{Classificazione generale delle superficie algebriche}

Siamo ora in grado di raccogliere in una sintesi i risultati principali della teoria delle superficie, esponendo una classificazione generale delle superficie algebriche, secondo il valore del dodici-genere $P_{12}$: nel seguito questa classificazione potrà stringersi più da vicino, come vedremo nei \S\S~8 e 9.

\leavevmode \Pg{456}Distinguiamo le superficie algebriche secondo i valori del $P_{12}$ e ---~subordinatamente~--- del genere lineare (assoluto) $p^{(1)}$.

Avremo \textit{quattro grandi famiglie di superficie}:

$A)$ \textit{per $P_{12}=0$ le superficie riferibili a rigate} (razionali o meno);

$B)$ \textit{per $P_{12}=1$ la superficie con curva canonica}, effettiva o virtuale, \textit{d’ordine zero};

$C)$ \textit{per $P_{12}>1$ e $p^{(1)}=1$ le superficie che contengono sistemi lineari infiniti di curve canoniche o pluricanoniche composte colle curve ellittiche d’un fascio};

$D)$ \textit{per $P_{12}>1$ e $p^{(1)}>1$, le superficie che ammettono come modello proiettivo superficie canoniche o pluricanoniche.}

Conviene richiamare e spiegare le \textit{proprietà fondamentali e caratteristiche} che distinguono queste quattro famiglie di superficie:

$A)$ $P_{12}=0$. Superficie riferibili a rigate (razionali o no): posseggono sistemi lineari di curve di genere $\pi$ e grado $n>2\pi-2$, curve eccezionali in numero infinito non eliminabili, gruppi razionali $\infty^1$ di trasformazioni e serie continue di trasformazioni birazionali in sè non formanti gruppo. Si dividono in

$A')$ superficie razionali (regolari) caratterizzate dalle condizioni
\[ p_a=P_2=0, \] e

$A'')$ rigate irrazionali, per cui
\[ p_a<0; \] le rigate di genere $p=-p_a>1$ sono caratterizzate (come vedremo nel \S~8) dalla semplice condizione
\[ p_a<-1, \] mentre le rigate di genere $p=1$ si distinguono dalle superficie propriamente ellittiche con $p_a=-1$ per avere $P_4=P_6=P_{12}=0$). \NP{} $B)$ $P_{12}=1,\ p^{(1)}=1$ ($p_a\geq-1$). Superficie possedenti una curva canonica o pluricanonica d’ordine zero. Per ogni sistema senza punti base di genere $\pi$ e grado $n$, sopra la superficie privata di curve eccezionali, si ha
\[ n=2\pi-2, \] sicchè si ottengono, in generale, come immagini proiettive di questo tipo, superficie $F_n$ a sezioni piane o iperpiane di genere $\pi$ d’ordine $n=2\pi-2$, in uno spazio ad $r=\pi,\ \pi-1$ o $\pi-2$ dimensioni (i tre valori di $r$ rispondendo ai tre casi: $p_a=p_g=1$, $p_a=p_g=0$, e $p_a=-1$).

Le superficie $F_n$ della famiglia $B)$ si dividono in due categorie:

$B')$ superficie a sezioni (piane o iperpiane) canoniche, che hanno il genere geometrico $p_g=1$ e il genere numerico $p_a=1$ ovvero \Pg{457}$p_a=-1$, cioè superficie regolari con tutti i generi uno (Cap.~VII, \S~2) e superficie iperellittiche;

$B'')$ superficie le cui sezioni sono curve non canoniche ma rappresentative di serie lineari che provengono dalla divisione per $s$ della serie $s$-canonica ($s=2,3,4,6$).

Queste sono le superficie regolari di genere $p_a=p_g=0$ e $P_2=1$ ($P_3=0$) riducibili alla sestica $F_6$ che passa doppiamente per gli spigoli d’un tetraedro (Cap.~VII, \S~1) e le superficie ellittiche con $p_a=-1$ e $p_g=0$ contenenti un fascio lineare di curve ellittiche, che abbiamo distinti\Sic{335} in sette tipi $I_a\,I_b\,II_a\,II_b\,III_a\,III_b\,III_c$ nei \S\S~16-19 del Cap.~X. \NP{} Fra le superficie $B'$ e le $B''$ intercede questa differenza: che, mentre le $B''$ danno luogo ad un numero finito di tipi, le $B'$ danno luogo a un numero infinito di famiglie di superficie, dipendenti (almeno) da un carattere intero, suscettibile di assumere infiniti valori.

Ciò è stato dimostrato per le superficie regolari con tutti i generi uno nel \S~2 del Cap.~VII; (dove si è pur visto che ad ogni famiglia appartengono 19 moduli); ma è pur vero per le superficie iperellittiche, dove, accanto alla superficie di Jacobi $F_j$ corrispondente alla curva di genere due, vi sono le infinite altre che rispondono ad involuzioni d’ordine $\delta$ su $F_j$ ovvero a $F_j$ multiple secondo $\delta$, senza curva di diramazione: ogni classe essendo definita entro la rispettiva famiglia da 3 moduli (cfr.~\S~6).

Invece le superficie $B'\Sic{336})$ danno luogo, come si è detto, a un numero finito, e precisamente ad 8 famiglie, nettamente caratterizzate e contenenti: la prima (superficie regolari) 10 moduli (Cap.~VII, \S~1) e le altre (ellittiche) 2 moduli (le $I_a\,I_b$) o 1 modulo (le rimanenti del tipo armonico o equianarmonico). \NP{} Aggiungasi che le superficie $B'\Sic{337})$ contengono sempre fasci di curve ellittiche e perciò si ravvicinano alle superficie $C)$, in confronto alle $B'')$ che non contengono in generale simili fasci. \NP{} $C)$ $P_{12}>1$ e $p^{(1)}=1$. Superficie possedenti un fascio (razionale o irrazionale) di curve ellittiche $K$, componenti di curve canoniche o pluricanoniche. Insieme alle $B'')$ queste superficie formano la vasta famiglia delle \textit{superficie che contengono un fascio di curve ellittiche.}

Queste superficie si lasciano classificare, come abbiam visto nel caso regolare (Cap.~VII, \S~4), secondo alcuni caratteri interi, cioè:

1) il genere numerico $p_a$;

2) il determinante $n$, cioè l’ordine del più piccolo gruppo di punti che può determinarsi razionalmente su una $K$;

\leavevmode \Pg{458}3) il numero delle curve del fascio che si riducono ad una curva multipla; cui si aggiunge nel caso irregolare

4) il genere $\varrho$ del fascio che vale, in generale (\textit{Osservazione}, Cap.~IX, \S~8) \[ \begin{aligned} &\varrho=p_g-p_a\\ &\quad(p_a\geq0) \end{aligned} \] e, invece,
\[ \varrho=p_g-p_a-1 \] nel caso in cui la superficie contenga oltre $(K)$ un secondo fascio ellittico di curve, caso che porta $p_a=-1$ e conduce alle superficie ellittiche.

Per le superficie $C)$ regolari abbiamo riconosciuto che le infinite famiglie di esse, dipendenti dai caratteri sopra indicati si lasciano distinguere mediante i valori dei plurigeneri (Cap.~VII, \S~4).

Questi risultati sembrano, in gran parte, estendersi anche alle \textit{superficie irregolari}: $p_a<p_g$. Ad ogni modo vi è qui un \textit{oggetto di studio}, che segnaliamo all’attenzione dei giovani cultori della geometria.

$D)$ $P_{12}>1,\ p^{(1)}>1$. Queste superficie, che debbonsi ritenere costituenti il \textit{caso più generale}, a differenza delle precedenti $A)\ B)$ e $C)$ danno luogo, per dati valori dei caratteri $p_a,\ p_g,\ p^{(1)}$, ad un \textit{numero finito di famiglie}, ciascuna delle quali contiene un sistema continuo di classi, dipendenti da un \textit{certo numero} di \textit{parametri} o \textit{moduli}. Infatti alle superficie $D)$ risponde un tipo di superficie canonica o pluricanonica, il cui ordine è $p^{(1)}-1$ o risp. un multiplo di $p^{(1)}-1$, la quale offre un modello proiettivo delle superficie stesse, riguardate di fronte alle trasformazioni birazionali: la classificazione delle superficie di un dato ordine, con alcuni caratteri dati, non può condurre che ad un numero finito di tipi aritmeticamente distinti.

Abbiamo già avuto occasione di studiare il \textit{problema generale della classificazione delle superficie con $p^{(1)}>1$ nel caso regolare} (Cap.~VIII). Le considerazioni svolte si estendono, in gran parte, al caso in cui si lasci cadere l’ipotesi $p_a=p_g$; in ogni modo vi è qui un \textit{oggetto di ricerca} per gli studiosi. È degno di nota che quando si procede a costruire le superficie canoniche o pluricanoniche con dati $p_g$ e $p^{(1)}$ s’incontrino di solito superficie regolari e solo in via d’eccezione appaia la possibilità di superficie irregolari; così riescono regolari le superficie canoniche per $p_a\geq4$, che si costruiscono nei primi casi $p^{(1)}=5,6,7\Dots$, (Cap.~VIII), e similmente sembra risultino necessariamente regolari anche le superficie tricanoniche per $p^{(1)}=2$ e le bicanoniche per $p^{(1)}=3$ che si costruiscono in \Pg{459}corrispondenza ad un $p_a>0$, secondo il procedimento dei \S\S~14-20 del Cap.~VIII\Note{1}{s243R-1}{Considerazioni che si completano coi teoremi sugli integrali semplici appartenenti ad una superficie conducono in generale ad affermare che le superficie, il cui sistema canonico non è composto con le curve di un fascio, di irregolarità $q\geq3$ col $p_a\geq0$ hanno il genere lineare $p^{(1)}\geq6p_a+4$; se invece $q=2$ e $p_a\geq0$, allora $p^{(1)}\geq3p_a+4$. \NP{} Perciò resterebbero da esaminare soltanto le superficie di irregolarità $q=1$ possedenti un fascio ellittico di curve (Comunicazione gentilmente fattaci da G.~\textsc{Castelnuovo}, Novembre 1942).}. \NP{} Qui conviene aggiungere che in forza di una diseguaglianza di cui discorriamo nel seguente paragrafo, le superficie $D)$ (con $p^{(1)}>1$) hanno tutte il genere numerico: $p_a\geq0$.

\Sec{sec.XI.8}{8}{Superficie di genere numerico negativo.}{Superficie di genere numerico negativo}

La classificazione che abbiamo esposta nel precedente paragrafo può essere stretta più da vicino sulla base di una diseguaglianza fra l’irregolarità e il genere geometrico, che fino ad oggi non si è riusciti a dimostrare in modo algebrico-geometrico, e che perciò occorre attingere alla teoria trascendente (cfr.~Notizia, pag.~463\Sic{338}). Sussiste il teorema: \textit{Per ogni superficie di genere $p_g$ e irregolarità $q=p_g-p_a$, che non contenga un fascio irrazionale di curve, si ha} \[ p_g>2(q-2) \] ossia
\[ p_g<2p_a+4. \] Dunque: \textit{se $p_g\geq2p_a+4$, la superficie contiene un fascio irrazionale di curve $(C)$}.

La precedente diseguaglianza è certo soddisfatta se il genere numerico
\[ p_a<-1\quad(p_g\geq0). \]

Pertanto si può affermare che le superficie $F$ di genere numerico $p_a<-1$ contengono un fascio irrazionale $(C)$: fascio di genere $p>0$ formato di curve $C$ di un certo genere $\pi$. Ma si riconosce agevolmente che $\pi=0$ e quindi la $F$ si può trasformare in una rigata (di genere $p=-p_a$).

A tal uopo ragioniamo per assurdo: se $\pi>0$, la $F$ si può ridurre ad una superficie priva di curve eccezionali, di genere lineare assoluto $p^{(1)}\geq1$; quindi ---~calcolando il suo invariante di Zeuthen-Segre in relazione a $(C)$~--- si trova (come nel Cap.~X, \S~4)
\[ \begin{aligned} &\Delta-4=12p_a-p^{(1)}+9,\\ &\Delta\geq0\\ &p_a\geq-1\ ! \end{aligned} \]

\leavevmode \Pg{460}Concludiamo dunque che \textit{le superficie di genere numerico $p_a<-1$ sono tutte riferibili a rigate} (di genere $p=-p_a$): nel teorema (Cap.~X, \S~4) che assegna a tal uopo le condizioni $p_a=-p$ e $p_g=0$, la condizione $p_g=0$ è superflua, risultando come conseguenza dall’altra.

Facciamo $p_a=-1$. Se la superficie $F$ ha il genere geometrico
\[ p_g>1, \] la diseguaglianza
\[ p_g\geq2p_a+4 \] è ancora soddisfatta e quindi la $F$ possiede un fascio irrazionale di curve $C$ (di genere $\pi>0$). Ma, in relazione a questo fascio si trova l’invariante di Zeuthen-Segre
\[ \begin{aligned} &\Delta-4=12p_a-p^{(1)}+9\\ &\quad p_a=-1,\quad\Delta\geq0 \end{aligned} \] e quindi
\[ p^{(1)}=1. \]

Così la condizione $p^{(1)}=1$, che ---~in aggiunta alle $p_a=-1$ e $p_g>1$~--- caratterizza le superficie ellittiche (Cap.~XI, \S~4) è una conseguenza delle altre due condizioni. E, siccome per $p_g=0$ e $p_a=-1$ si ha ancora $p^{(1)}=1$ e la $F$ risulta una superficie ellittica (propria o impropria), possiamo enunciare che: \textit{le superficie di genere numerico $p_a=-1$ e di genere geometrico $p_g\ne1$ sono ellittiche} (superficie ellittiche proprie o rigate di genere uno).

Infine esaminiamo il caso:
\[ p_a=-1,\quad p_g=1. \]

In questo caso abbiamo veduto (Cap.~X\Sic{339}, \S~4) che la $F$ è iperellittica (con $P_4=1$) ovvero si può ridurre ad una superficie iperellittica $\Phi$, multipla con curva di diramazione ellittica ed allora è, essa stessa, una superficie ellittica (con $P_4>1$).

Così possiamo completare i teoremi stabiliti nel \S~4 del Cap.~X, nel senso già ivi annunciato dicendo che:

\textit{Le superficie ellittiche ed iperellittiche sono caratterizzate globalmente dalla condizione}
\[ p_a=-1 \] (congiunta a quelle che escludono le superficie ellittiche improprie, riferibili a rigate: $P_4+P_6=0$, o $P_{12}=0$).

\textit{Le superficie iperellittiche} (che solo per moduli particolari sono anche ---~in doppio modo~--- ellittiche) \textit{vengono distinte dalle ellittiche dalle condizioni}
\[ p_g=P_4=1 \] (anzichè
\[ p_g=1,\quad P_4>1). \]

\leavevmode \Pg{461}Si possono riassumere i risultati ottenuti enunciando il teorema:

\textit{Le superficie di genere numerico negativo} ($p_a<0$) \textit{sono}:

1) \textit{riferibili a rigate} (irrazionali)

2) \textit{ovvero superficie ellittiche o iperellittiche} (in quest’ultimo caso: $p_g=1$). \NP{} Od anche:

\textit{Il genere numerico negativo vale a definire l’intera famiglia delle superficie, non razionali, che ammettono un gruppo continuo di trasformazioni birazionali.}

\textit{Notizia.} -- La diseguaglianza fondamentale $p_g<2p_a+4$, per le superficie che non contengono un fascio irrazionale di curve, deriva ---~come si è detto~--- da considerazioni d’ordine trascendente. Premettiamo che il genere $p_g$ di una superficie $F$ è il numero degli integrali doppi di prima specie, linearmente indipendenti, che appartengono ad $F$, e d’altra parte che l’irregolarità $q$ è il numero degli integrali semplici di prima specie della medesima $F$, e ricordiamo che \textsc{Nöether} ha rilevato come si possa «\,costruire un integrale doppio di prima specie a partire da due integrali semplici che non siano funzioni l’uno dell’altro\,».

Ora il fatto che la superficie $F$ possegga due integrali semplici, $I_1$ e $I_2$, funzioni l’uno dell’altro, significa che la $F$ contiene un fascio irrazionale di curve algebriche $C$, su cui $I_1$ e $I_2$ si mantengono costanti.

Questa osservazione si è presentata per la prima volta a \textsc{Castelnuovo}, nei riguardi delle superficie di genere $p_g=0$ (cfr.~Cap.~IX, \S~6); più tardi (1905), per le superficie di genere $p_g$ qualunque, a \textsc{De Franchis}\Note{1}{s244R-1}{\textit{Sulle superficie algebriche le quali contengono un fascio irrazionale di curve,} Rendic. Circolo Mat. di Palermo (25 Aprile 1905).}, \textsc{Castelnuovo}\Note{2}{s244R-2}{\textit{Sulle superficie aventi il genere aritmetico negativo.} Ib., 14 Maggio 1905 (Memorie scelte, XXVII, pag.~501).} ed \textsc{Enriques}\Note{3}{s244R-3}{\textit{Sulle superficie algebriche che ammettono un gruppo continuo di trasformazioni ecc.} (Ibid., 14 Maggio 1905).} i quali hanno scorto qui il mezzo di studio appropriato per classificare le superficie di genere $p_a<0$.

La relazione fra il genere $p_g$ e l’irregolarità $q$, o fra il $p_g$ e il $p_a$, è stata precisata e dimostrata nel modo più semplice da \textsc{Castelnuovo} colla diseguaglianza anzidetta
\[ p_g<2p_a+4, \] valida per le superficie $F$ che non contengono un fascio irrazionale di curve. Frattanto, sulla base di codesta relazione, \textsc{De Franchis} \Pg{462}enunciava che le $F$ di genere $p_a<-1$ posseggono un fascio irrazionale di curve\Note{1}{s245L-1}{Aggiungasi che \textsc{De Franchis} (precisando un risultato anteriore, del 1904) stabilisce che «\,\textit{ogni piano doppio irregolare possiede un fascio ellittico o iperellittico di curve}\,».} mentre \textsc{Castelnuovo} ed \textsc{Enriques} ---~facendo uso di un ragionamento già adoperato nell’ipotesi $p_g=0$ (Cap.~X, \S~4)~--- riconoscevano che codeste \textit{superficie sono riferibili a rigate, di genere $p=-p_a$ $(>1)$}.

Infine \textsc{Enriques} approfondiva l’analisi delle superficie per cui $p_a=-1$, riuscendo a riconoscere che esse sono superficie ellittiche o iperellittiche.

Gli sviluppi di cui si è discorso hanno avuto un seguito negli importanti lavori di A.~\textsc{Rosenblatt}\Note{2}{s245L-2}{\textit{\Lang{french}{Sur les surfaces irrégulières ecc.}} Rendic. Circolo Mat. di Palermo, 1913.} e A.~\textsc{Comessatti}\Note{3}{s245L-3}{Rendic. Acc. Lincei, 1919. e \textit{Intorno alle superficie algebriche irregolari ecc.} Rendic. Circolo Mat. di Palermo, t.~XLVI, 1922.} che portano la classificazione delle superficie per cui
\[ p_g\geq2p_a+4. \]

Già \textsc{Rosenblatt} (1913) riconosce che esse possono ridursi a pochi tipi. \textsc{Comessatti} (1919 e 1922) riprende l’analisi di \textsc{Castelnuovo} trattando il problema più generale di «\,determinare i legami in termini finiti che passano tra più funzioni di due variabili quando i loro mutui Jacobiani soddisfino a un numero sufficiente di equazioni lineari omogenee a coefficienti costanti\,».

Di qui trae, in particolare, la classificazione delle superficie algebriche per cui
\[ p_g\geq2p_a+4, \] dimostrando che esse appartengono ai seguenti tipi:

1) rigate di genere $p>1$;

2) superficie ellittiche con $p_g>1$ e $p_a=-1$;

3) superficie rappresentative delle coppie di punti di due curve di genere 2 e $\pi$: $p_g=2\pi,\ p_a=\pi-2$;

4) particolari superficie di genere lineare $p^{(1)}=1$ col $p_a\geq0$.

Anche di questi brillanti risultati, come della diseguaglianza di \textsc{Castelnuovo}, è desiderabile si riesca a dare una dimostrazione algebrico-geometrica.

\Opens{463}%
\Sec{sec.XI.9}{9}{Riassunto della classificazione precisata.}{Riassunto della classificazione precisata}

I teoremi esposti sulle superficie di genere numerico negativo, valgono a stringere più da vicino la classificazione generale delle superficie, in particolare portando che per $p^{(1)}>1$ deve essere $p_a\geq0$.

Questa deduzione ha un significato d’ordine generale: per le superficie $D$ ($P_{12}>1,\ p^{(1)}>1$), essendo $p_a\geq0$, si ottiene un sistema bicanonico di dimensione $P_2-1=p_a+p^{(1)}-1$, e quindi ---~per $p^{(1)}>3$~--- riesce $P_2-1\geq3$. Così, a prescindere da un dubbio che deve essere criticamente esaminato\Note{1}{s245R-1}{Come si è fatto per le superficie regolari nei \S\S~18-20 del cap.~IV\Sic{340}.} circa la riducibilità delle curve bicanoniche, le superficie per cui $p^{(1)}>3$ ammettono come modello proiettivo una superficie bicanonica (che, in casi particolari, potrà essere multipla).

Ed appare quindi l’interesse speciale di possedere una classificazione completa delle superficie per cui $p^{(1)}=2$ e $p^{(1)}=3$, cui si riferiscono gli studi da noi esposti nei \S\S~14-20 del Cap.~VIII; tanto più se avvenga di trovare che per tali superficie (a prescindere forse da qualche eccezione) si avveri a posteriori l’ipotesi della regolarità, che nei nostri studi è stata ammessa a priori\Note{2}{s245R-2}{Cfr. la nota a piè di pagina in fine al \S~7 di questo Capitolo.}.

Riassumiamo i risultati più precisi conseguiti nella classificazione generale delle superficie algebriche, valendoci anche di qualche formula il cui significato è stato spiegato innanzi, nel \S~7.
\[ \begin{aligned} &\begin{tabular}{@{}l@{}l@{}} \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.365\linewidth}@{}} $P_{12}=0$: rigate $n>2\pi-2$, curve eccezionali non eliminabili, schiera continua di trasformazioni non formanti gruppo. \end{tabular} & $\left\{ \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.58\linewidth}@{}} $p_a=0$ superficie razionali $(p_a=P_2=0)$\\ $p_a=-1$ rigate ellittiche $(p_a=-1,$\newline $\qquad P_4=P_6=0)$\\ $p_a<-1$ rigate di genere $p=-p_a>1$. \end{tabular} \right.$ \end{tabular} \end{aligned} \]

\[ \begin{aligned} &\begin{tabular}{@{}l@{}l@{}} \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\linewidth}@{}} $P_{12}=1$: curva canonica virtuale d’ord. 0,\\ $\qquad n=2\pi-2$\\ $(p^{(1)}=1)$ \end{tabular} & $\left\{ \begin{tabular}{@{}l@{}l@{}} $p_g=1$ & $\left\{ \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.62\linewidth}@{}} $p_a=1,$ infinite famiglie di superficie $(p_a=P_2=1)$\\ $p_a=-1,$ infinite famiglie di superficie iperellittiche di divisore $\delta=1,\ 2,\ \Dots$\newline $\qquad(p_a=-1,\ p_g=P_4=1).$ \end{tabular} \right.$ \\ $p_g=0$ & $\left\{ \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.62\linewidth}@{}} $p_a=0,$ superficie del 6\textsuperscript{o} ordine passanti doppiamente per gli spigoli d’un tetraedro $(p_a=P_3=0,\ P_2=1).$\\ $p_a=-1,$ superficie ellittiche $I_a\,I_b\,II_a\,II_b$\newline $\qquad III_a\,III_b\,III_c$ $(P_2=0,1,\ P_4=0,1,$\newline $\qquad P_3=0,1,\ P_4\Sic{341}=0,1).$ \end{tabular} \right.$ \end{tabular} \right.$ \end{tabular} \end{aligned} \]

\Pg{464}\[ \begin{aligned} \begin{gathered} P_{12}>1\\ (n<2\pi-2) \end{gathered} \; \left\{ \begin{aligned} p^{(1)}=1\ &\left\{ \begin{aligned} &p_a=-1,\ \text{superficie ellittiche con un fascio}\\ &\quad\text{di genere }p_g\ \text{di curve ellittiche}\\ &\quad(p_a=-1,\ P_4\ne1).\\[1ex] &p_a\ge0,\ \text{superficie le cui curve canoniche e}\\ &\quad\text{pluricanoniche sono composte colle curve}\\ &\quad\text{ellittiche d’un fascio di genere}\\ &\quad p_g-p_a:\ \text{dipendono da più caratteri interi}\\ &\quad\text{arbitrarii.} \end{aligned} \right.\\[1ex] p^{(1)}>1\ &\left\{ \begin{aligned} &p_a\ge0,\ \text{superficie che ammettono un modello}\\ &\quad\text{proiettivo canonico }(p_g>3)\ \text{o}\\ &\quad\text{bicanonico }(p^{(1)}>3)\ \text{ecc.: un numero}\\ &\quad\text{finito di tipi per un dato valore del}\\ &\quad p^{(1)}. \end{aligned} \right. \end{aligned} \right. \end{aligned} \]

A questo punto ci sia consentito fermarci un istante, come in un’ascensione alpina si ama sostare sul picco conseguito e di là contemplare lo spettacolo della Natura che si offre alla vista.

Cinquant’anni or sono s’iniziava in Italia lo studio di queste teorie, appena abbozzate dal genio di un precursore (\textsc{Max Noether}); allora, scherzando sulle difficoltà e le eccezioni che s’incontravano da ogni parte, si soleva dire che, mentre le curve algebriche (già composte in una teoria armonica) sono create da Dio, le superficie invece sono opera del Demonio.

Ora si palesa invece che piacque a Dio di creare per le superficie un ordine di armonie più riposte ove rifulge una meravigliosa bellezza, e ch’Ei volle in esse ---~diciamo col Poeta~--- \begin{verse} del creator suo spirito\\ più vasta orma stampar. \end{verse}

La ricchezza delle proprietà e la bellezza, lungamente nascosta, che qui si palesano, non debbono costituire ragione di vano orgoglio per la scuola geometrica italiana o per i matematici stranieri che hanno collaborato a scoprirle, ma piuttosto debbono suscitare un senso di reverenza per quell’ordine meraviglioso degli enti matematici, che il pensiero trova innanzi a sè e quasi raccoglie, al pari delle specie viventi, dalla Natura Madre; e così alimentare la fede dei giovani ricercatori che dietro alle difficoltà, alle eccezioni, alle apparenti incongruenze, c’è realmente in questo mondo di enti, una divina armonia, che gli sforzi concordi degli studiosi riusciranno sempre meglio a mettere in luce.

%% file: enriques_english.tex
\Division{english}%
\Front*{1}{[Preface by \textsc{G. Castelnuovo}]}{Preface by G. Castelnuovo}
\leavevmode \Pg{V}\textit{The volume appearing today contains, reworked and set in order, the greater part of Federigo Enriques's mathematical work: the theory of algebraic surfaces, to which his name will always be linked. This work, begun in \textup{1893}, just after he graduated, and pursued for more than half a century until his death, with brief interruptions when problems in philosophy and the history of science occupied his all-embracing mind, lies scattered through some fifty notes and memoirs published in various collections.}

\textit{This volume will help bring out the great value of the work, which opened up a vast and fertile field that was almost unexplored when Enriques began his research. It will enable those who study algebraic geometry, and university students in particular, to find their way through this broad territory.}

\textit{The late author had already felt the need for a systematic account of geometry on algebraic surfaces after his appointment at the University of Rome, where he could devote himself entirely to advanced courses in mathematics and where he had more students. Working with Luigi Campedelli, then his assistant and mine, now a professor at the University of Florence, he gathered the general part of the theory into a lithographed volume, which appeared in \textup{1932}; a second part, on particular classes of surfaces, was published in print two years later by the Mathematical Seminar of the University of Rome, with the help of the same collaborator.}

\textit{When the two volumes sold out in a few years, the author had to think about a second edition. During the leisure forced upon him by the racial laws and then by the war and persecution, he considered how to recast the whole work, with the aim of simplifying some proofs or putting them beyond criticism, of completing or extending classifications of particular types of surfaces, and of taking account of the latest results he or other researchers had reached.}

\textit{Fortunately, the manuscript was complete when death took Federigo Enriques, his mind still perfectly clear.}

\leavevmode \Pg{VI}\textit{The author had reserved certain final corrections for the printer's proofs, but unfortunately fate did not give him time for the task. His last students, Pompilj and Franchetta, took it on with the subtlety of their minds, with the memory of their teacher's lessons, and with the affection of sons. And I, who helped them with their doubts about points where the text was obscure or less satisfactory, can say that the task was arduous and that to carry it out in full would have taken not months but years of research. In the very preface the author takes care to say that the treatise aspires less to set out a doctrine that is already static and crystallized than to awaken in the reader a desire to add to and refine various theories. And where the ground is less solid, the author warns the student.}

\textit{Of these points still in flux, the hardest and the most interesting for the general theory of surfaces is the subject of Chapter~IX, which deals with the continuous systems of algebraic curves (not contained in linear systems) that exist on every irregular surface. A brilliant intuition led Enriques in \textup{1904} to state and establish this characteristic property of irregular surfaces; later work of fundamental importance rested on it. Yet careful scrutiny showed, several years later, that Enriques's proof is not satisfactory. The property is true, at least under some restriction, as Henri Poincaré's research by transcendental methods shows. But all subsequent attempts by Enriques and others to prove it by algebraic-geometric arguments have run up against difficulties that have yet to be overcome. This is stated explicitly in Chapter~IX, where the author also offers suggestions about a route to try in order to reach the goal. I must confess that I do not see how that route can be turned into an impeccable procedure.}

\textit{Some points in Chapters~VII, VIII, and X, which deal with the classification and construction of very special types of surfaces, may give rise to other doubts of far less consequence. Here we should recall that Enriques's fundamental research can be divided into two groups:}

\textit{\textup{a)} the general theory of algebraic surfaces, and in particular finding the characters invariant under birational transformations: essentially, the \textup{genera;}}

\textit{\textup{b)} the classification of surfaces of the first few genera.}

\textit{This second group led the author to discover some very interesting and unexpected families of surfaces, and also provided conceptual models that pointed toward the discovery of hidden properties in the general theory. But every researcher knows the pitfalls that lie in very detailed classifications, where some hidden cases easily escape notice, while others, thought at \Pg{VII}first to be realizable, turn out not to exist on closer examination.}

\textit{Here, then, as the author himself suggests, the student has a first field of inquiry. After becoming familiar with the delicate arguments the subject entails, they will be in a position to tackle the more serious difficulties of the general theory. These are not confined to the question we alluded to above; they arise whenever we try to bring into clear view the links between the algebraic and the transcendental (or topological) treatment of algebraic surfaces. Naturally, for this last line of research the student will first have to go deeper into the transcendental theory by reading the treatises by Picard and Simart, by Lefschetz, by Zariski, and by Hodge, the memoir by Poincaré already cited, and Severi's important algebraic-transcendental papers, which set out research that goes beyond the scope of this volume.}

\textit{Will someone soon come along to carry on the work of the Italian and French schools and succeed in bringing the theory of algebraic surfaces to the perfection that the theory of algebraic curves has reached? I hope so, but I doubt it.}

\textit{What feeds my doubts is the observation that mathematics has taken a very different direction in this century from the one that prevailed in the last. Imagination, intuition, which guided research then, are looked on with suspicion today, out of dread of the errors they can lead to. Theories arose in response to the mathematician's need to outline and make precise objects of thought that were already present, in vague form, in their mind. It was the exploration of a vast territory glimpsed from a distant summit. That is how the last century fashioned those jewels we call the theories of analytic functions, elliptic functions, abelian functions, minimal surfaces, cubic surfaces\Dots{} Today people care less about the ground to be explored than about the road that leads to it, and at times this road is strewn with artificial obstacles, at times it soars among the clouds.}

\textit{The comparison with a similar phenomenon in the plastic arts and in music leads one to believe that this tendency will not be short-lived. Here too imagination is banished as a survival from the Romantic era; here too the content of the work of art matters less than the technique or the means of expression the artist uses. Several eminent critics think this amounts to a decline in art and see in it dark omens for the future of our civilization.}

\textit{It would be rash to extend these pessimistic judgments to the changes mathematics is undergoing. And yet when we compare the half century now drawing to a close with the corresponding period of the last century, \Pg{VIII}when Gauss, Abel, Jacobi, Cauchy, and so many other towering figures flourished, we cannot hide our concerns about the future of our science.}

\textit{One day, though, whether soon or far off, love for the great theories whose foundations our nineteenth-century teachers laid will be reborn. And on that day Federigo Enriques's treatise will be read and pondered as the account of an exploration in a territory where many gems have already been gathered and many others await those worthy of discovering them.}

\Signed{G. Castelnuovo}{Rome, January 1949.}

\Opens{IX}\Front{2}{Preface}{Preface}

\textit{In this treatise we set out to present the theory of algebraic surfaces, particularly in its algebraic-geometric aspect, as it has matured over half a century, especially in the Italian school of geometry. For many years we have worked on this account, revising and sometimes redoing, or at least rearranging, the older proofs so as to give the theory itself as rigorous and as simple a form as possible.} \NP{} \textit{This work of revision and reordering began with the courses of lectures we gave at the University of Rome. A first version of the lectures was collected by Luigi Campedelli, now a professor at the University of Florence, to whom we are glad once again to express our gratitude. The Enriques--Campedelli lectures were published in two volumes: the first part, entitled ``\Lang{italian}{Lezioni sulla teoria delle superficie algebriche, raccolte dal Dott. Luigi Campedelli}'', in a lithographed edition issued by the publisher Cedam in Padua in \textup{1932}, and the second part in \textup{1934}, under the title ``\Lang{italian}{Sulla classificazione delle superficie algebriche, particolarmente di genere zero, lezioni raccolte dal Dott. Luigi Campedelli}'', in the Rendiconti del Seminario Matematico della R. Università di Roma.} \NP{} \textit{These volumes are still the foundation of our work of putting the theory in order, work that has nevertheless continued since then, both in our university teaching and in the quiet of the last few years, after October \textup{1938}.}

\textit{We have taken up Campedelli's exposition again, correcting or simplifying a point here and there, but above all extending the theory itself by drawing on the contributions made to science by some young geometers. Among them we are glad to recall the names of other students of ours who, after our colleague in Florence, have helped us in this reconstruction, going more deeply into certain points or prompting us to think them over again by discussing our ideas and explanations: they are Professor Giuseppe Pompilj---who soon left for military service---and Dr.~Alfredo Franchetta (two young hopes of our science), who will be cited in the course of these Lectures. We wish to express our gratitude to them publicly.}

\leavevmode \Pg{X}\textit{We need not explain the plan of the work at greater length, since it is already clear from the general table of contents. But we do want to point out that we have tried not only to give the theories presented here a logical order but also (as in earlier works) to offer a historical perspective on their development. In this way we mean to offer the reader not the gift of something perfect to be contemplated from the outside, but a view of an achievement and an advance whose reasons they must understand, and which they are invited to win back by themselves and for themselves, finding in the book a tool to work with. That is precisely why we give special prominence to the inductive course of science, which starts from examples and particular cases, and sometimes even to the errors that had to be overcome and corrected.}

\textit{We add that, for the preliminary theories the reader needs to know (algebraic curves, rational surfaces), we refer particularly to the account given in other lectures of ours, collected in the four Enriques--Chisini volumes ``\Lang{italian}{Teoria geometrica delle equazioni e delle funzioni algebriche}''\Note{1}{s005L-1}{\textup{Bologna, Zanichelli 1915, 1918, 1924, 1934.}} and in Fabio Conforto's volume on ``Le superficie razionali'', which was likewise based on our lectures\Note{2}{s005L-2}{\textup{Bologna, Zanichelli, 1939.}}.}

\textit{The text we offer the reader was written and reached its final form by the end of April \textup{1942}, when fascist persecution in our country forbade even the most innocent mathematical publications, while publishing abroad raised difficulties that we later had to face. The text referred to some notes, especially notes we had sent (as a corresponding member) to the Academy of Sciences in Madrid, and we have not been able to find out whether they actually appeared in that academy's proceedings.}

\textit{Now, out of the stormy period of the war and about to hand the manuscript to the printer, we still find it hard to get an accurate picture of the scientific literature of the last three years. At the same time the demands of new work keep us from going back over what we have done and reexamining it in the light of some studies that we came to know, more or less imperfectly, only later. We are therefore keeping the text of these lectures in the form we gave it, as we have said, in \textup{1942}, except to fill in a few bibliographical details and to point out in a few notes the gaps that would call for a fresh examination.}

\Signed{F. Enriques}{Rome, September 1945.}

\Opens{1}\Front{4}{Introduction}{Introduction}

\Sec{sec.intro.1}{1}{Review of elementary notions.}{Review of elementary notions}

In these lectures we generally consider an algebraic surface in ordinary space, which we assume to be irreducible. The surface $f$ will be defined by an equation in Cartesian coordinates
\[ f(x,y,z)=0 \]
or in homogeneous coordinates
\[ f(x_1,x_2,x_3,x_4)=0: \]
in the first case $f$ denotes a polynomial in the variables $x,y,z$, and in the second a homogeneous polynomial, or form.

We assume the reader knows the elements of the projective theory of surfaces, including the notions of order, class, polar surfaces, etc.\Note{1}{s008R-1}{Cf.~\textsc{Enriques--Chisini}, \textit{\Lang{italian}{Teoria geometrica delle equazioni e delle funzioni algebriche.}} Book~III, vol.~II. Bologna, Zanichelli, 1918.} And we recall some properties that we will use later.

A \textit{point} $O$ of the surface $f$, taken to be of order $n$, is \textit{simple} on it if the lines through $O$ meet the surface in $n-1$ points away from $O$. The neighborhood of a simple point of the surface can be represented simply on a plane to as high an order of approximation as we please, that is, by taking into account infinitesimals of orders $1,2,\ldots$, etc. First of all, it is clear that to the first order of approximation we can replace the surface by its tangent plane there; but if we want to take the second order into account, and suppose the Cartesian axes have been suitably chosen, we will replace it instead by the osculating paraboloid of that order $z=\varphi_2(xy)$, which can be projected one-to-one onto the plane $(x,y)$ from the point at infinity of the $z$-axis. And the same applies in turn to the neighborhood of the third order, etc. Thus, given a curve on the surface with any singularity at $O$, we may \Pg{2}treat the singularity as made up of infinitely near multiple points, just as in the plane\Note{1}{s009L-1}{Cf.~\textsc{Enriques--Chisini}, Op. cit., Book~IV, vol.~II.}.

The singular or multiple points of the surface $f$ are defined as follows: a \textit{multiple point $O$ of order $r$} $(r>1)$ is one such that the lines through $O$ meet the surface in $n-r$ residual points. We should distinguish \textit{multiple curves} from \textit{isolated multiple points}, without ruling out the study of notable multiple points on a multiple curve. These occur as a superposition of the two cases, and we will have occasion to shed some light on them later. A multiple curve of order $r$ can in general be viewed as the intersection of $r$ surfaces or \textit{sheets} distinct to first order at a generic point of the curve, corresponding to the $r$ tangent planes there. An isolated multiple point, by contrast, appears as a rule to be conical: the lines having $r+1$ coincident intersections with the surface form a cone of order $r$, in general irreducible.

But there can be special cases. For instance, two or more sheets of the surface along a multiple curve may touch or even merge into a \textit{sheet of higher order}: the simplest example is a cuspidal double curve. On the other hand, the tangent cone at an isolated $r$-fold point may break up or even reduce to a plane counted $r$ times: the simplest example is the uniplanar double point.

To get control of all the complications that the singularities of a surface can give rise to, it is best to define \textit{infinitely near multiple points} and the \textit{curves} (\textit{proper} or \textit{infinitesimal}) they form, as we do by means of the branches of curves issuing from a point\Note{2}{s009L-2}{Cf.~\textsc{Enriques--Chisini}, Op. cit. Book~IV, Chapter~IV.}. On this view a uniplanar point appears as a double point with three infinitely near double points in distinct directions. The simplest example of an infinitesimal double curve (a line), infinitely near an isolated multiple point, is the \textit{tacnode}: that is, a double point $O$ such that the plane sections through $O$ have, beside $O$, another double point infinitely near it. But we do not want to dwell on this subject, for which we refer the reader to the lectures by \textsc{Enriques--Chisini} already cited.

\Sec{sec.intro.2}{2}{Rational transformations.}{Rational transformations}

We define a rational transformation of the space to which the surface $f$ belongs by taking the coordinates $X,Y,Z$ to be rational functions of $x,y,z$:
\[ X=\frac{\varphi_1(xyz)}{\varphi_0(xyz)}\qquad Y=\frac{\varphi_2(xyz)}{\varphi_0(xyz)}\qquad Z=\frac{\varphi_3(xyz)}{\varphi_0(xyz)}, \tag*{(1)} \]
\Pg{3}where the $\varphi$ are polynomials that we may assume to be of the same degree. Under this transformation, which we assume to be nondegenerate, each generic point of the space $(xyz)$ has a corresponding point of the space $(XYZ)$, and conversely a point $(XYZ)$ has in general a certain finite number $n$ $(\geq 1)$ of corresponding points $(xyz)$, found by solving equations (1) with the $XYZ$ taken as given and the $xyz$ as unknowns. For $n>1$ the groups of points so found will form, in the space $(xyz)$, an involution $I_n$ of order $n$, that is, a series of groups of $n$ points such that each point in general belongs to one group.

Now transformation (1) will in general take the $\infty^2$ points of the surface $f(x,y,z)=0$ to $\infty^2$ distinct points, forming a surface $F(X,Y,Z)=0$, the transform of $f$. A generic point of $f$ will thus correspond to \textit{one} point of $F$, and conversely a generic point of $F$ will as a rule correspond to \textit{one} point of $f$; the transformation thus has a one-valued inverse for the points of the surface $F$\Note{1}{s009R-1}{Hence the distinction between a birational transformation between two surfaces and a birational or Cremona transformation that can be extended to the space containing them.}. This invertibility, and the particular circumstances in which it ceases to hold, call for an explanation. We have seen, in fact, that transformation (1), considered between the two spaces $(xyz)$ and $(XYZ)$, does not in general have a one-valued inverse; rather, it leads from the points $(XYZ)$ to groups of $n$ points of an involution $I_n$ in the space $(xyz)$. But if $f$ is chosen generically in this space, it will not belong to the involution $I_n$, so a point of $f$ will be conjugate in $I_n$ to $n-1$ points outside the surface. A generic point of $F$ will therefore correspond under (1) to one point of $f$ and $n-1$ points outside it, which trace out the surface conjugate to it with respect to $I_n$.

Only if $f\Sic{1}$ belongs to the involution $I_n$, or to an involution partly contained in it, will its transform reduce to a multiple surface, in $[1,n]$ or $[1,m]$ $(m<n)$ correspondence with $f$. \NP{} Now, returning to the general case in which $f$ and $F$ are in one-to-one correspondence, we should also point out that transformation (1) in general allows exceptions\Note{2}{s009R-2}{Keep in mind the analogous considerations for transformations of curves: cf.~\textsc{Enriques--Chisini}, Op. cit., Book~V, vol.~III.}. Indeed, the transformation formulas become indeterminate at all points $(xyz)$ where the $\varphi$ vanish together (that is, at the base points of the transforming system defined by the surfaces $\varphi_0=0,\ \varphi_1=0,\ \varphi_2=0,\ \varphi_3=0$). Such an exception may arise first of all \Pg{4}at a simple point of $f$; this point then transforms in general into a line or a curve of $F$, the transform of a simple point, which will be called an \textit{exceptional curve} of the surface $F$.

On the other hand, a base point of the transforming system of the $\varphi$ may lie at a singular point of $f$. And if there is a multiple curve of $f$ on which all the $\varphi$ vanish at once, the curve will in general transform into a simple curve, with each $r$-fold point of the curve corresponding to $r$ distinct points, one for each of the $r$ sheets of $f$ that pass through it. If instead a base point of the $\varphi$ lies at an isolated multiple point $O$ of $f$, then in general that point transforms into a curve whose points correspond to the points infinitely near $O$.

These assertions fail when multiple points and curves infinitely near the singular points in question come into play. In these cases the general effect of the transformation is to turn infinitely near multiple points of the first order into proper multiple points, and in general to simplify the singularity by lowering the order of the neighborhoods of the points in question from $r$ to $r-1$, at least if we suppose that the surfaces $\varphi$ passing through a point $O$ have no fixed tangent in common.

Yet the transformation that succeeds in simplifying the singularities of a surface in general introduces new ones, because in general there will be $\infty^1$ pairs of points of $f$ at which $X,Y,Z$ take the same values, so that the corresponding points lie on a double curve of $F$.

This follows, in essence, from a simple count of constants. If $X,Y,Z$ are to take the same values at the points $(x,y,z)$ and $(x',y',z')$, the following 5 equations in 6 unknowns must hold:
\[ \begin{aligned} &\varphi_1(xyz)\varphi_0(x'y'z')-\varphi_1(x'y'z')\varphi_0(xyz)=0\\ &\varphi_2(xyz)\varphi_0(x'y'z')-\varphi_2(x'y'z')\varphi_0(xyz)=0\\ &\varphi_3(xyz)\varphi_0(x'y'z')-\varphi_3(x'y'z')\varphi_0(xyz)=0\\ &f(xyz)=0\\ &f(x'y'z')=0. \end{aligned} \]
In general they will admit $\infty^1$ solutions $(xyzx'y'z')$, apart from the $\infty^2$ trivial solutions\NoteText{1}{s010L-1}{The first three equations define three hypersurfaces in the space $S_6$ that have the $S_3$ $(x=x',y=y',z=z')$ in common and, outside it, a certain three-dimensional variety $V$; the variety $V$ is met by the cylindrical varieties $f(xyz)=0$ and $f(x'y'z')=0$ in a curve.}
\[ x=x'\qquad y=y'\qquad z=z'\NoteMark{1}{s010L-1}. \]

In special cases there may be $\infty^1$ groups of more than two points of $f$ corresponding to the points of a multiple curve of $F$. But \Pg{5}there may also be curves of $f$ along which $XYZ$ stay constant, corresponding to isolated multiple points of $F$. And as the singularities of $f$ grow more complicated and other special circumstances come into play, we cannot rule out the formation of higher singularities of $F$.

\Sec{sec.intro.3}{3}{Surfaces in hyperspace: resolving the singularities.}{Surfaces in hyperspace: resolving the singularities}

The transformation of ordinary space that we have just considered can be extended by defining a transformation that takes the surface $f$ into a higher-dimensional space $S_r$:
\[ X_1=\frac{\varphi_1(xyz)}{\varphi_0(xyz)}\qquad X_2=\frac{\varphi_2(xyz)}{\varphi_0(xyz)}\ldots\qquad X_r=\frac{\varphi_r(xyz)}{\varphi_0(xyz)}; \]
the surface $f(xyz)=0$ will transform into a surface $F$ in the space $S_r$, defined by the formulas above but also definable in various ways as a partial intersection of varieties in hyperspace\Note{1}{s010R-1}{Cf.~\textsc{Enriques--Chisini}, Op. cit., Book~I, \S~23.}. \NP{} Much of what we said about a transformation of the space $S_3$ applies here too: that in general the transformation is one-to-one for the points of the two surfaces (and not for the spaces containing them), and that an ordinary multiple curve of $f$ that is a base curve for the transforming system of the surfaces $\varphi$ in general resolves into the locus of the $r$ simple points corresponding to the $r$-fold points of $f$ that make it up; and similarly for isolated multiple points, which turn into curves, etc.

But here, at least for $r\geq5$, no new singular points of $F$ are produced in general, precisely because for $r\geq5$ there are in general no pairs of points of $f$ at which $X_1,X_2,\ldots,X_r$ take the same values, whereas for $r=4$ there are in general finitely many such pairs, giving rise to just as many double points of $F$.

We can see intuitively, then, that it will always be possible to resolve the singularities of a surface $f$ and transform it into another surface in $S_r$ entirely free of singularities, that is, having only simple points. But this reduction, which is easy for surfaces having only ordinary multiple curves and points (multiple curves with distinct sheets, and isolated multiple points with an entirely general osculating cone), calls for closer examination when $f$ has infinitely near singularities, however complicated. The analysis needed for this can, however, be divided into two parts: an analysis in the sense of differential geometry, where the task is to resolve the singularities defined in the neighborhood of a point $O$ of a curve in ordinary space, and where we may use birational or Cremona transformations \Pg{6}of the whole space $S_3$; and then a critical examination of the new singularities that the transformation itself can produce. But we can avoid this last step, which involves intricate difficulties when the singularities are reduced by birational transformations of $S_3$\Note{1}{s011L-1}{Problem solved by \textsc{O. Chisini}, in Memorie Acc. Bologna, 1921.}, thanks to a simple observation of \textsc{B. Levi}: if the surface $f(xyz) = 0$ is transformed into another, $F(XYZ) = 0$, the surface in six-dimensional space traced out by the points $(x, y, z, X, Y, Z)$ will have only singularities corresponding to singularities common to $f$ and $F$.

We do not intend to pause here to explain the reduction of singularities of surfaces, first carried out rigorously by \textsc{B. Levi}. We will simply state the fundamental result this leads to, referring the reader for the proof to the principal memoirs that contain it and develop it in different ways\Note{2}{s011L-2}{\textsc{B. Levi}, \textit{\Lang{italian}{Risoluzione delle singolarità puntuali delle superficie algebriche.}} Atti Acc. Torino, 1897 (cf.~Ann. di Mat. 1897). \NP{} \textsc{O. Chisini}, \textit{\Lang{italian}{La risoluzione delle singolarità delle superficie mediante trasformazioni birazionali dello spazio.}} Memorie Acc. Bologna, 1921. \NP{} \textsc{G. Albanese}, \textit{\Lang{italian}{Trasformazione birazionale di una superficie algebrica qualunque in un'altra priva di punti multipli.}} Circ. Mat. Palermo, 1924. \NP{} \textsc{R. J. Walker}, \textit{Reduction of singularities of an algebraic surface.} Annals of Math., 1935. \NP{} \textsc{O. Zariski}, \textit{The reduction of the singularities of an algebraic surface.} Ann. of Math., 1939. Cf.~Annals of Math., 1941.}.

\textit{A surface $f$ with arbitrary singularities can always be transformed birationally into another surface, free of singularities, in a five-dimensional space.}

\Sec{sec.intro.4}{4}{Surfaces with normal singularities.}{Surfaces with normal singularities}

Given a surface with arbitrary singularities, we first transform it into a surface $F$ in the space $S_5$ entirely free of multiple points. Projecting $F$ successively from two points down to ordinary space will give us an image $\Phi$ of the given surface there. We have to examine what singularities $\Phi$ will have when $F$ is projected from two generic points. We want to prove that $\Phi$ will have only a nodal double curve (with tangent planes in general distinct), with triple points that are triple points of the surface as well.

First of all, it is clear that this is the type of \textit{normal singularities} that a surface in ordinary space will in general have when it is the projection of a nonsingular surface in a space of higher dimension; this follows from a simple count of \Pg{7}constants. Note that the chords of a surface in $S_r$ are always $\infty^4$, so for $r = 5$ there are finitely many chords through a point, whereas for $r = 4$ there are $\infty^1$. Thus, if we project $F$ from a generic point of $S_5$, the projected surface $F'$ will acquire a finite number of double points corresponding to the chords of $F$ through the center. If we then project $F'$ from a generic point of $S_4$, the projected surface will acquire an (apparent) double curve on which the double points of $F'$ will fall. In other words, through two points of $S_5$, or through the line joining them, there will pass an $\infty^1$ series of planes that meet $F$ in two points and a finite number of planes that meet it in three points. Thus the projection of $F$ from these centers will indeed have a nodal double curve with triple points that are triple for both the double curve and the surface.

One might wonder, however, whether for some particular surface in $S_5$, even one free of multiple points, projection from two generic points of $S_5$ might produce higher singularities: a multiple curve rather than a double curve, or points of the double curve of multiplicity greater than three. To put the first doubt to rest, it is enough to note that the $\infty^4$ chords of a surface in any space of more than three dimensions cannot all be trisecants, since otherwise the chords of a space curve cut out on the surface by a hyperplane would also be trisecants, which is impossible\Note{1}{s011R-1}{Cf.~\textsc{Enriques--Chisini}, Op. cit., Book~III, Chapter~IV, \S~43, vol.~II, p.~289.}. It follows that a generic point of $S_5$ can lie on no trisecant of $F$, and that when $F$ is projected from a generic point to a surface $F'$ in $S_4$, only finitely many trisecants can pass through a generic point of that space.

It remains to prove that, when we choose the centers of projection generically in $S_5$, the trisecant planes through those centers cannot meet the surface $F$ in more than three points and thus give the double curve of the projection $\Phi$ points of higher multiplicity in place of triple points\Note{2}{s011R-2}{Cf.~\textsc{F. Enriques}, \textit{\Lang{italian}{Sulle singolarità che nascono per proiezione di una superficie o varietà algebrica}}, in Scritti matematici offerti a \textsc{Luigi Berzolari}, Pavia, 1936, p.~351.}. For this it is enough to rule out the possibility that all planes required to meet the surface in three points consequently meet it in four or more points. Indeed, if every trisecant plane to $F$ turns out to be quadrisecant, the same will be true for every space curve cut out on $F$ by a hyperplane (the curve cannot lie in an $S_3$). So projecting this curve from one of its points onto $S_3$ must give a curve every chord of which is a trisecant, which we have already recalled to be impossible.

\leavevmode \Pg{8}This gives a rigorous proof of a fundamental theorem already recognized by \textsc{Noether} (1888):

\textit{A surface with arbitrary singularities can always be transformed into another in ordinary space having only normal singularities, that is, a nodal double curve which in general has a finite number of triple points that are also triple points of the surface.} \NP{} This double curve may also have a finite number of double points (\textit{crossings}), arising when chords of the surface in $S_4$, as it is projected onto $S_3$, are double in the cone of projecting chords.

We should also recall that on this \textit{nodal curve} there will in general be a finite number of \textit{cuspidal points} (pinch-points) at which the two linear sheets of the surface merge into a sheet of the second order, and which turn out to be simple base points of the variable curves of intersection of the polar surfaces.

In what follows, as we develop a theory of surfaces in which we look for properties invariant under birational transformations, we can always work with a nonsingular model surface in space of 5 dimensions, or with a surface in ordinary space having the normal singularities of the preceding statement. In the latter case we must treat a biplanar point of the double curve as the superposition of two simple points, whose neighborhoods correspond to the two sheets, just as in the theory of invariants of curves we treat a node as the superposition of two points belonging to the two branches.

\par\begingroup\linespread{0.975}\selectfont
\Sec{sec.intro.5}{5}{Note.}{Note}

What we have said about transforming a surface into another in ordinary space with normal singularities can be made more precise: we may assume that the \textit{transform of any surface has an irreducible double curve}, which, as we said, has a certain number of triple points, triple both for the surface and for its nodal curve.

We will give the proof of this property\Note{1}{s012L-1}{Cf.~\textsc{A. Franchetta}, \textit{\Lang{italian}{Sulla curva doppia della proiezione di una superficie generale dello $S_4$ da un punto generico su uno $S_3$.}} Rendic. R. Acc. d'Italia, 1941, see also Rend. dell'Acc. dei Lincei, ser.~VIII, vol.~II, no.~3, 1947.}, assuming the reader knows the principles of the theory of linear systems, which are set out in the first sections of these lectures.

For this purpose we should start with a nonsingular surface in $S_5$, or better, with a surface $F$ that is its generic projection into $S_4$ and thus has only improper double points, all of them \Pg{9}\textit{ordinary}; each can be treated as an apparent singularity representing a pair of superposed \textit{distinct} points. We should examine the singularities of a surface $\Phi$ in ordinary space, the projection of $F$ from a generic point $O$ of $S_4$: in what cases can the double curve of $\Phi$ turn out to be reducible for every position of the center of projection $O$?

This examination leads to the following result: if a surface $F$ in $S_4$ with ordinary improper double points is projected from a generic point to a surface $\Phi$ in $S_3$ whose double curve is reducible, then $F$ is a projection of the Veronese surface (a surface of the fourth order in $S_5$, represented on the plane by the $\infty^5$ system of conics).

To reach this result we first need the following:

\textit{Lemma}: There is no surface in $S_4$ with $\infty^3$ pairs of tangent planes meeting in a line such that the lines joining their points of contact fill the whole space.

Let $P$ be a generic point of $F$ and $\pi$ the tangent plane there. By hypothesis there are $\infty^1$ planes tangent to $F$ and meeting $\pi$ in lines; their points of contact form a curve, possibly reducible, of which we consider a component $C$. Let $Q$ be a point of this component, and $Q'$ the point infinitely near $Q$ on $C$. The planes tangent to $F$ at $Q$ and $Q'$ meet $\pi$ in lines, so each lies in an $S_3$ with $\pi$. But the tangent plane at $Q'$ contains $Q$, so the two planes together with $\pi$ determine a single $S_3$ tangent to $F$ at every point of $C$. As $P$ varies, the curve $C$ traces out a system that is (at least) $\infty^1$; and if, as we have assumed, the surface $F$ does not lie in an $S_3$, each of these curves $C$ must lie both in the $S_3$ it determines and in the $S_3$ determined by the infinitely near curve, so it is contained in a plane (and may, in particular, reduce to a line); the planes of two infinitely near curves $C$ lie in an $S_3$. We conclude that a surface for which the hypothesis holds is ruled or contains $\infty^1$ plane curves whose planes form a developable. In the first case the lines joining the points of contact of two planes meeting in a line are the generators of the ruled surface; in the second they are the lines in the planes of the developable; in neither case do they fill $S_4$. \NP{} With this established, suppose there is in $S_4$ a surface $F$ with only a finite number of ordinary improper double points, whose projection $\Phi$ from a generic point $O$ has a reducible double curve. We say first that this curve must be connected, that is, made up of two or more parts with some point in common. Indeed, the apparent double curves
\[ C = \Sigma K \]
corresponding to the collections of these parts $K$ form a \Pg{10}rational (or at least unirational) system whose elements correspond to the points $O$ of the space $S_4$, so the curves $C$ belong to a linear system of curves on $F$\Note{1}{s013L-1}{A theorem proved for rational series of groups of points on a curve and extended to varieties by \textsc{Enriques}. Cf.~\textsc{Enriques--Chisini}, op. cit., Book~V, Chapter~I, \S~9, vol.~III, p.~78 (cf. p.~485).}. If this system is irreducible, the reducible curves $C$ belonging to it must be connected\Note{2}{s013L-2}{Principle of degeneration. Cf.~\textsc{Enriques--Chisini}, Op. cit., Book~V, Chapter~III, \S~36, vol.~III, p.~405.}; if instead all the curves $C$ in that linear system are reducible, they are composed with the curves $K$ of a pencil, which have no variable intersections with one another.

But this case cannot arise, because two curves $K$ that contain two pairs of points of $F$ such as $AA_1$ and $AA_2$ certainly have a point in common (at $A$); and note that the two curves cannot coincide, since as $A_2$ varied this one curve would come to contain every point of the surface.

We are thus led to examine whether and how the surface $\Phi$, the projection of $F$ from a generic point $O$, can have a double curve made up of two or more parts connected to one another.

A point where these parts meet can be:

1) a simple crossing, that is, a double point common to two simple branches and therefore a tacnode of the surface, or

2) a triple point through which three branches of the double curve pass, two of which may a priori even belong to the same irreducible component.

1) A point $\bar{P}$ common to two simple branches of the double curve $\bar{C}$ of $\Phi$ will in general be the projection of two points $P$ and $P'$ collinear with the center $O$ in $S_4$. We see at once that the planes tangent to $F$ at $P$ and $P'$ lie in the same hyperplane, whose trace is the plane tangent to $\Phi$ at $\bar{P}$, so they meet in a line. But since the double point $\bar{P}$ of $\bar{C}$ is assumed to exist for every position of the center $O$, the surface $F$ would have to have $\infty^3$ pairs of intersecting tangent planes, and the lines joining the points of contact of these pairs of planes would have to fill the whole space. The lemma above rules this out.

The case in which the points $P$ and $P'$ are infinitely near calls for separate examination: they are then the points that a tangent through $O$ has in common with the surface $F$. In this case the point $\bar{P}$, where the two branches of the double curve of $\Phi$ cross, will always be a tacnode of $\Phi$, so that every plane through $\bar{P}$ will meet $\Phi$ in a curve that has another double point infinitely near $\bar{P}$. It follows that \Pg{11}the hyperplane projecting the tacnodal plane of $\Phi$ from $O$ must meet $F$ in a curve that has four intersections with every plane through the tangent $P\,P'$ and thus has $P$ and $P'$ as double points, except that we still have to examine the special cases in which the effective multiplicity of $P$ rises above the virtual multiplicity 2 while the multiplicity of $P'$ falls. The hypothesis we are discussing implies that, as $O$ moves through the space $S_4$, there is always a tangent through it, say $p$, meeting $F$ in two infinitely near points that would be double points of the section by the hyperplane tangent at $P$; hence each of the $\infty^3$ tangent hyperplanes to $F$ would have to touch the surface at two infinitely near points $P$ and $P'$. But it is easy to see that a surface $F$ in $S_4$ cannot have this property. Indeed, in a generic projection onto $S_3$ every tangent plane to the projected surface would also be tangent to it at an infinitely near point, so it would turn out to be a developable. Then the surface in $S_4$ of which it is a projection would have to be developable as well, yet a developable in $S_4$ has only $\infty^2\Sic{2}$ and not $\infty^3$ hyperplanes that touch it at two infinitely near points.

This argument shows that our hypothesis is impossible, namely that projecting our surface $F$ from a generic point $O$ of $S_4$ gives a surface $\Phi$ whose double curve is made up of two components that cross at a point $\bar{P}$, the image of two infinitely near points $P$ and $P'$ of $F$. But we still have to examine the special case mentioned earlier: instead of a hyperplane tangent at $P$ whose intersection with $F$ has two double points $P$ and $P'$, we may find a tangent hyperplane whose section has a triple point at $P$ and a simple point at $P'$, or has only a quadruple point, at $P$. Of the two cases that arise here the first is no exception to the preceding argument, because there would still have to be $\infty^3$ hyperplanes tangent to $F$ that touch it also (virtually) at an infinitely near point. The second hypothesis, by contrast, calls for a moment's attention: we would have a priori no longer $\infty^3$, but $\infty^2$ hyperplanes meeting $F$ in curves with a quadruple point. In fact this hypothesis cannot arise, because a surface in $S_4$ such that for every point of that space there is a tangent hyperplane meeting it in a curve with a quadruple point, such a surface---we say---cannot lie in $S_4$ but lies entirely in a space $S_3$. For the curves cut out on it by hyperplanes are such that the osculating plane at any point has four-point contact with the curve itself, and hence they are plane curves. \NP{} 2) A point $\bar{P}$ that is triple for the double curve $\bar{C}\Sic{3}$ of $\Phi$ and at which irreducible components of this curve meet may be: \NP{}\leavevmode \Pg{12}$a)$ a simple point common to three irreducible components of $\bar{C}$, or

$b)$ a simple point on one irreducible component of $\bar{C}$ and a double point on another.

$a)$ In case $a)$ the point $\bar{P}$ will be the projection of three points of $F$, say $P_1$, $P_2$, $P_3$; and the components $\bar{K}_1$, $\bar{K}_2$, $\bar{K}_3$ of $\bar{C}\Sic{4}$ that make $\bar{P}$ a triple point will be projections of three curves, $K_1$, $K_2$, $K_3$, in that order. We may take the first to pass through the points $P_2$ and $P_3$, the second through $P_1$ and $P_3$, and the third through $P_1$ and $P_2$. \NP{} Recall that the surface $\Phi$, the projection of $F$, must have a singularity like $\bar{P}$ no matter how the center of projection $O$ varies in $S_4$, and in particular if we make it move along the line $P_1P_2P_3$. Now as $O$ varies in this way, the apparent double curves $K_1K_2K_3$ on $F$ may stay fixed, or they may vary with $O$. If one of them, for example $K_1$, stays fixed, we conclude that it is a conic. Indeed, for the curve $K_1$ always to project to the same curve, every line joining a point of $K_1\Sic{5}$ to a point on the line $P_2P_3$ must meet $K_1$ at another point. So $K_1$ lies in a plane through the line $P_2P_3$; a plane curve that projects as this one does to a double curve (and not to one of higher multiplicity) must be a conic, and therefore the surface $F$, having $\infty^2$ conics, must be a projection of a Veronese surface. \NP{} We should now examine the hypothesis that the curve $K_1$ varies as $O$ varies on the line $P_2P_3$. In that case, for a suitable position of $O$, $K_1$ will pass through the point $P_1$ of that line as well, and the corresponding surface $\Phi$ will have a special triple point $\bar{P}$ at which two sheets, for example those corresponding to the neighborhoods of $P_1$ and $P_2$, turn out to be tangent to one another. But this implies that the planes tangent to $F$ at $P_1$ and $P_2$ meet in a line. Under our hypotheses, then, $F$ will have $\infty^3$ pairs of intersecting tangent planes such that the lines joining the points of contact of these pairs of planes fill the space $S_4$; and the lemma rules this out.

$b)$ Let us now examine the hypothesis in which the triple point $\bar{P}$ of $\Phi$ is simple on one component $\bar{K}_1$ and double on another component $\bar{K}_2$ of the double curve. The components $\bar{K}_1$ and $\bar{K}_2$ will be projections of two apparent double curves $K_1$ and $K_2$ of $F$. We may assume that the first passes simply through $P_2$ and $P_3$, while the second passes simply through $P_2$ and $P_3$ and doubly through $P_1$. Now if we let the center of projection $O$ vary on the line $P_1P_2P_3$, the curve $K_1$ may stay fixed or vary with $O$. If it stays fixed, we conclude as before that it is a plane curve and hence a conic, from which it follows that $\Phi$ is a projection of a Veronese surface. If instead $K_1$ varies with \Pg{13}$O$, then for some position of the center it will pass through $P_1$ as well. The singularity that $\Phi$ has at $\bar{P}$ now turns out to be a triple point at which at least two sheets touch, so the planes tangent to $F$ at two points such as $P_1$ and $P_2$ will turn out to meet in a line. Thus $F$ has $\infty^3$ pairs of intersecting tangent planes, and we are back in the case already ruled out.

It follows from all this that \textit{the projection into the space $S_3$ of a nonsingular surface in $S_5$ in general has an irreducible double curve; the only exception is a Veronese surface, which does in fact project to the Steiner surface, with three double lines passing through a triple point.}
\par\endgroup

\Opens{15}\Chapter{5}{I}{Linear systems of curves}{Linear systems of curves}

\Sec{sec.I.1}{1}{Linear pencils.}{Linear pencils}

Let $F$ be a surface which, to keep the discussion simple, we will suppose lies in ordinary space and has the normal singularities defined in the preceding introduction.

Consider a rational function $t$ of the variable point on $F$ that does not reduce to a constant:
\[ t = \frac{\varphi(xyz)}{\psi(xyz)}. \tag*{(1)} \]

For every specified value $t = t_0$ there will be points of $F$ at which $t$ takes that value: their locus $C$ is called a \textit{level curve} of the rational function $t$ on $F$. As $t$ varies, we get on $F$ a single infinity of level curves, which are said to form a \textit{linear pencil}. Among the $C$ of the pencil are the \textit{curve of zeros}, that is, the curve $\varphi = 0$ corresponding to $t = 0$, and the \textit{curve of poles}, that is, $\psi = 0$, for which $t = \infty$.

If these two curves have a part $K$ in common, then $K$, on which $t$ has an indeterminate form, can either be treated as a fixed component of the $C$ or removed from all the $C$.

The definitions just given are exactly analogous to those for curves and the series $g_n^1$ on them, and lead to similar observations. The pencil of the $C$ defined by (1) is equally given by the rational function
\[ \tau = \frac{\alpha t + \beta}{\gamma t + \delta}; \]
the rational substitution does nothing but change the value of $t$ corresponding to each individual curve $C$. Thus all the $C$ stand on an equal footing in the pencil, and neither the curve of zeros nor the curve of poles has any special significance for it. Given the \Pg{16}pencil, a corresponding rational function is determined by the arbitrary choice of the curves $\tau=0$ and $\tau=\infty$, together with the unit curve $\tau=1$, since this choice determines the preceding substitution. If two functions $t$ and $\tau$ have the same curves of zeros and of poles, they differ by a constant factor.

Note also that the rational function (1) is defined only \textit{modulo $F$}. Thus two different functions $\frac{\varphi}{\psi}$ and $\frac{\varphi_1}{\psi_1}$ must be taken to be identical on $F$ if at every point of $F$ we have
\[ \frac{\varphi}{\psi}=\frac{\varphi_1}{\psi_1}, \]
that is,
\[ \varphi\psi_1-\psi\varphi_1\equiv 0 \qquad (\mathrm{mod.}\ F), \tag*{(2)} \]
or in other words
\[ \varphi\psi_1-\psi\varphi_1=AF, \]
where $A$ is a polynomial.

The curves $C$ of a linear pencil all have the same order; if the order of one of them appears to drop, it means that the curve has broken up and contains a part at infinity. To remove this apparent drop without making a projective transformation of the surface, we need only use homogeneous coordinates $x_1, x_2, x_3, x_4$. For example, in (1), if the polynomial $\varphi$ was of lower degree than $\psi$, then on passing to homogeneous coordinates $\varphi$ is multiplied by a suitable power of $x_4$, and it becomes clear that the curve of zeros also contains the section of $F$ by the plane at $\infty$ ($x_4=0$), counted a certain number of times.

The definition of a linear pencil of curves $C$ has a simple projective meaning: indeed, the equation
\[ \varphi(xyz)-t\psi(xyz)=0 \tag*{(3)} \]
represents a pencil of surfaces that meet $F$ along the curves $C$; and (2) says that \textit{the same pencil of curves can be cut out on $F$ by different pencils of surfaces.}

The pencil of surfaces (3) will have a base curve $\Gamma$ which in general will not lie on $F$ and will meet $F$ in finitely many points. These \textit{base points of the linear pencil} of curves $C$ are points of essential indeterminacy for the rational function (1).

Indeed, the function, which takes the form $\frac{0}{0}$ at a base point, has a singularity there that cannot be removed: for if we try to define its value there by taking a limit, the value so defined by continuity will be different when we approach the base point along different curves $C$.

\leavevmode \Pg{17}A base point of the curves $C$ of a linear pencil may have a certain multiplicity $i>1$ on the $C$, in which case it is called an \textit{$i$-fold base point of the pencil.}

Finally, it may happen that the base curve $\Gamma$ of the pencil (3), or a part $K$ of it if it is reducible, lies on $F$; then (as we have already said) $K$ can be treated as a fixed component of the curves $C$ of the (\textit{reducible}) pencil, but we can also leave $K$ out and take the pencil of the $C$ to consist only of the variable intersections of $F$ with the surfaces (3).

\Sec{sec.I.2}{2}{Irrational pencils.}{Irrational pencils}

A linear pencil of curves $C$ on $F$ is characterized geometrically by the following properties:

1) it is an (algebraic) $\infty^1$ series of \textit{index} 1, that is, a single $C$ passes through each generic point of $F$;

2) the series is \textit{rational}, that is, it can be put in one-to-one algebraic correspondence with a point range on a line, or with the series of values of a parameter $t$.

Indeed, the $t$ so defined is a single-valued and hence rational function of the points of $F$, and the curves $C$ are its level curves.

If we call a series of curves $C$ a \textit{pencil} when it has index 1, that is, when it has property~1), we can therefore say that \textit{every rational pencil is linear.}

But a surface can also have \textit{irrational pencils}, whose curves are the elements of an algebraic entity that is not rational and has a certain genus $p>0$. So, for example, the generators of a ruled surface (whose plane sections are) of genus $p$ form just such an irrational pencil of lines.

We can construct an example of a surface with an irrational genus-$p$ pencil of curves by intersecting a cone of the second kind with an arbitrary variety in $S_4$, the cone consisting of the planes in that same $S_4$ that project the points of a curve of genus $p$ from a line.

It is useful to observe that a \textit{pencil of curves on the surface $F$ is certainly rational if it has a base point at a simple point of the surface.}

Indeed, if the base point $O$ is simple for the curves $C$ of a pencil, the series of the $C$ is in one-to-one correspondence with the pencil of tangents at $O$. If instead the point is $i$-fold for the $C$ ($i>1$), then in general the $C$ correspond to the groups of an involution of order $i$ in that pencil of tangents, and this involution is rational (Lüroth's theorem)\Note{1}{s016R-1}{Cf.~\textsc{Enriques--Chisini}, op. cit., Book~II, Chapter~I, \S~3, vol.~I, p.~167.}.

\leavevmode \Pg{18}This argument can fail, however, if the curves $C$ have fixed tangents at $O$, that is, if their base points include not only $O$ but also other points infinitely near it. To dispose of this exception we need only observe that, by following a branch of a $C$ to a sufficiently high order $r$, we will find a first point $O_r$ in the $r$th-order neighborhood of $O$ that can range freely over the neighborhood of the base point $O_{r-1}$, which, like the neighborhood of $O$, is a rational entity. If $O_{r-1}$ is a simple base point, the curves $C$ correspond one-to-one to the points $O_r$ of that neighborhood; if $O_{r-1}$ is $i$-fold and is followed by several points $O_r$ free to vary, the $C$ correspond to the groups of an involution traced out by these groups of points.

\Sec{sec.I.3}{3}{Linear systems.}{Linear systems}

The definition of a linear pencil of curves on $F$ can be generalized by considering \textit{linear systems of dimension $r>1$}.

An $\infty^r$ linear system of curves $C$ is cut out on $F$ by a linear system of surfaces (or hypersurfaces):
\[ \lambda_0\varphi_0+\lambda_1\varphi_1+\ldots+\lambda_R\varphi_R=0. \tag*{(1)} \]
The \textit{dimension} $r$ is less than $R$ when the system (1) contains $\infty^h$ surfaces that contain $F$ as a part, and then $r=R-h-1$.

For linear systems $|C|$ of more than one dimension, as for the pencil, we define the curves that are \textit{fixed components} of the $C$ and the \textit{base points} of $|C|$; a base point is a point common to all the $C$, where the $\varphi$ vanish simultaneously. \NP{} A linear system $|C|$ can be defined intrinsically, independently of the projective character of the surface, just as we did for the linear pencil. To do so, consider $r$ rational functions of the variable point of $F$ that all have the same curve of poles and that we will suppose are represented by
\[ t_1=\frac{\varphi_1}{\varphi_0}\qquad t_2=\frac{\varphi_2}{\varphi_0}\qquad \ldots \qquad t_r=\frac{\varphi_r}{\varphi_0}, \]
assuming for simplicity that they are linearly independent on $F$, so that \textit{it is not possible} to find $r+1$ constants (not all zero) $a_0, a_1, \ldots, a_r$ for which we have identically
\[ a_0\varphi_0+a_1\varphi_1+\ldots+a_r\varphi_r\equiv 0 \qquad (\mathrm{mod.}\ F). \]

Then the level curve of the function
\[ t_0=\lambda_1t_1+\lambda_2t_2+\ldots+\lambda_rt_r \]
traces out the linear system $|C|$ of dimension $r$.

The curve of poles $\varphi_0$ seems to have a special position here; but any curve of the \Pg{19}system can be chosen as such, since to one and the same system $|C|$ there correspond infinitely many linear systems of functions that are obtained from one another by linear substitutions.

The dimension $r$ of the linear system $|C|$ is defined geometrically by the following property: \textit{through $r$ generic points of the surface there passes one and only one curve of the system.}

A linear system $|C|\Sic{6}$ is called \textit{irreducible} if its generic curve $C$ is irreducible. For an irreducible linear system $|C|$ we call the genus of its generic curve the \textit{effective genus}, and the number of variable intersections of two generic $C$ the \textit{effective degree}. For $r=1$ the degree is zero, since every point common to two curves of the pencil is a base point that belongs to all the $C$. \NP{} Between the dimension $r$ and the degree $n$ of a linear system $|C|$ we have the inequality $r\leq n+1$; indeed, the series cut out on any $C$ of $|C|$ by the other curves of the system, away from the base points, is a $g_n^{r-1}$, so that $r-1\leq n$.

The linear series $g_n^{r-1}$ defined on a generic curve $C$ is of fundamental importance in the study of the linear system and is called the \textit{characteristic series} of $|C|$\Note{1}{s018R-1}{The characteristic series of a linear system was introduced by \textsc{C. Segre} and \textsc{G. Castelnuovo} around 1890. The name \textit{characteristic series} was first used by \textsc{G. Castelnuovo} in ``\textit{\Lang{italian}{Ricerche generali sopra i sistemi lineari di curve piane}}''. Memorie dell'Acc. di Torino, ser.~II, vol.~XLII, 1891, reprinted on p.~137 ff. of the ``Memorie scelte'', Zanichelli, Bologna, 1937.}.

The effective degree of a linear system of curves is also defined for a system of reducible curves with no fixed parts. Now it can be proved that the degree is $n>0$ unless the system itself is a linear pencil or its curves are composed with those of a pencil (rational or not).

Indeed, if $n=0$, all the curves $C$ of the system that pass through a generic point must coincide in a single curve (dimension $r=1$); or else they must have a curve $K$ in common, and the set of the $K$ will form a pencil, rational or not, with which the $C$ are composed.

\Sec{sec.I.4}{4}{The characteristic property of linear systems.}{The characteristic property of linear systems}

We have observed that if $|C|$ is a linear system of dimension $r$ on the surface $F$, one and only one curve $C$ passes through $r$ generic points of $F$. This property is characteristic for $r>1$\Note{2}{s018R-2}{\textsc{F. Enriques}, \textit{\Lang{italian}{Una questione sulla linearità ecc.}} Atti Acc. Lincei, 1893. Cf.~\textsc{C. Segre}, \textit{\Lang{italian}{Introduzione alla geometria sopra un ente algebrico semplicemente infinito.}} Ann. di Mat., ser.~II, vol.~22 (1894).}, \Pg{20}whereas for $r=1$ we have seen that there can also be pencils that are not linear.

The theorem is proved as follows.

For simplicity, suppose that the curves of the system $|C|$ are irreducible, and consider first the case $r=2$. Taken two at a time, the $\infty^2$ curves meet in the groups of an involution $I_n$ of order $n$ equal to the degree of $|C|$. Take these groups as the elements (points) of a new surface $F'$; on $F'$ we then have an $\infty^2$ system of curves $C'$, the transform of $|C|$, whose curves meet two at a time in one point. The curves $C'$ through a point $A'$ form a pencil with a base point, and are therefore a rational pencil (cf. the preceding \S~). Alongside this pencil, consider another with a base point $B'$. The two pencils of $C'$ with centers $A'$ and $B'$ can be put in correspondence with two pencils of lines $A$ and $B$ in the plane, respectively, by projectivities that both assign the line $AB$ to the curve $C'$ joining $A'$ and $B'$. This matching gives a one-to-one correspondence between the points of $F'$ and the points of the plane, in which the lines of the plane correspond to the curves $C'$ and the pencils of lines to the pencils of $C'$; it follows that the $C'$ on $F'$, and hence the $C$ on $F$, form a linear system (a \textit{net}). The theorem, thus established for nets, extends to $\infty^3$ linear systems, and so on in general, by passing from dimension $r$ to dimension $r+1$. If $|C|$ is an $\infty^3$ system of curves such that a single $C$ passes through three generic points, the $C$ through a fixed point $A$ will form a net. Now the nets defined by two base points $A$ and $B$ can be put in projective correspondence with two stars of planes $A'$ and $B'$ in ordinary space, so that the $C$ of the pencil common to the two nets correspond in both cases to the same planes common to the two stars. This gives a one-to-one (homographic) correspondence between the system of the $C$ and the planes of the space $S_3$, in which the planes of a pencil correspond to the $C$ of a pencil, and the planes of a star to the $C$ of a net. It follows that the system $|C|$ is a linear system, Q.E.D.

\Sec{sec.I.5}{5}{Extension of Bertini's theorems.}{Extension of Bertini's theorems}

\textsc{E. Bertini} gave two fundamental theorems for linear systems of plane curves\Note{1}{s020L-1}{Rendic. Istituto Lombardo, 1880.}: the first says that the curves of a linear system cannot have variable double or multiple points that do not belong to a fixed component; the second, which is a corollary of the first, says that if the variable parts of a linear system are reducible, they are composed with the curves of a pencil.

\leavevmode \Pg{21}These theorems extend easily to linear systems of curves on any surface\Note{1}{s020R-1}{Cf.~\textsc{F. Enriques}, \textit{\Lang{italian}{Ricerche di Geometria ecc.}} Memorie Acc. di Torino, 1893, and \textit{\Lang{italian}{Introduzione alla geometria sopra una superficie algebrica.}} Società Italiana delle Scienze (known as the Society of the XL), 1896. The reducibility theorem was already observed by Noether, Math. Ann., VIII, 1874.}.

If we follow the proof given in the lectures of \textsc{Enriques--Chisini}\Note{2}{s020R-2}{Op. cit., Book~II, Chapter~I, \S~5, vol.~I, p.~180.}, the extension is immediate.

If the generic curve $C$ of the linear system $|C|$ has a variable double or multiple point $O$, the curve $C$ has at least two intersections coinciding at $O$ with every infinitely near curve, and hence with the curves of all the pencils to which it belongs. This means that $O$ is a base point or a point on a curve $K$ that is a fixed component of the $C$.

We therefore state that: \textit{the curves of a linear system on a surface cannot have variable double or multiple points} (away from the base points) \textit{that do not belong to a fixed component.}

Bertini's second theorem follows as a corollary.

Suppose the curves $C$ of $|C|$ (which have no fixed components) are reducible, for example into two (variable) parts $K$ and $K'$. If $K$ and $K'$ do not belong to the same pencil with which the curves $C$ are composed, then through a generic point $O$ there will pass at least one curve $K$ and one curve $K'$ distinct from $K$. Consequently the $K$ and $K'$ must meet in at least one variable point, and the $C$ must have at least one double point free to vary over the surface, which is absurd. Indeed, if the points common to the $K$ and $K'$ that compose a $C$ always fell at base points of the system $|C|$, all the $K$ and all the $K'$ would pass through those fixed points and would have no variable intersections. Nor can the complementary curves $K$ and $K'$ meet at points of a fixed curve, because that curve would turn out to be a fixed component of the $C$, which we have assumed does not exist.

We therefore state: \textit{if the generic curve of a linear system $|C|$ on $F$ is reducible:}

1) \textit{$C$ contains a fixed part, whose removal leaves an irreducible system,} or

2) \textit{the curves $C$ are composed with $r>1$ curves varying in a pencil, rational or not} (and on this pencil, viewed as an $\infty^1$ entity, they form a $g_r$), or finally

3) \textit{the $C$ are composed, as in case~2), with the curves of a pencil, and also with fixed curves added to them.}

Cases 2) and 3) between them include all linear systems of dimension $r>1$ and degree $n=0$ (cf.~\S~3).

\Opens{22}%
\Sec{sec.I.6}{6}{Surfaces as images of linear systems.}{Surfaces as images of linear systems}

Consider an irreducible linear system $|C|$ of dimension $r \geq 3$ and therefore of degree $n > 0$. By putting $|C|$ in projective correspondence with the system of hyperplanes of a space $S_r$, we transform our surface $F$ into a surface $F'$ of order $n$, on which the hyperplanes cut out the transforms of the $C$. Indeed, the $C$ can be regarded abstractly as the elements (hyperplanes) of a space $S_r$, so the indicated projectivity matches the $\infty^{r-1}$ linear system of the $C$ through a point $P$ with a star of hyperplanes through a point $P'$ of $S_r$; as $P$ varies on $F$, the point $P'$ varies and traces out a surface $F'$.

The one-valued correspondence between $F$ and $F'$ can in general be inverted uniquely, because the star with center $P'$ will correspond to a linear system of curves $C$ with a (variable) base point $P$, and this system will not in general have other base points forced by the presence of $P$.

In fact, we cannot rule out that requiring the $C$ to pass through a generic point of $F$ also makes them pass through other points $P_1P_2\ldots P_{m-1}$. The groups analogous to $PP_1\ldots P_{m-1}$ will then form on $F$ an \textit{involution of order $m$ to which the $C$ belong}; and the surface $F'$ of $S_r$ determined above will turn out to be a surface of order $\dfrac{n}{m}$, to be counted with multiplicity $m$.

A simple count of constants shows that belonging to an involution really is a special circumstance for a linear system $|C|$ of dimension $r \geq 3$: there are at least 3 linearly independent curves through $P$, and in general there is no reason for one of them to pass through the intersection of the other two. By contrast, an $\infty^2$ linear system (that is, a net) always belongs to an involution of order $n$ if it has degree $n > 1$; for only two linearly independent $C$ pass through a point $P$, and all the other $C$ through $P$ form a pencil whose base points are their intersections. Thus a net $|C|$ of degree $n$ leads to a \textit{multiple plane of order $n$}, where the images of the $C$ are $n$-fold lines and where the \textit{branch curve} has special importance: it is the locus of the points of the plane that correspond to groups of the involution with a double point.

We can give an example of a linear system $|C|$ of dimension $r \geq 3$ belonging to an involution by taking the system of curves $C$ in which the surface $F$ meets the cones of a given order $n$ with vertex at a fixed point of space. The system $|C|$ then belongs to an involution of order $m$ and has degree $mn^2\Sic{7}$, where $m$ denotes the order of the surface $F$. \NP{}\leavevmode \Pg{23}When we want to \textit{rule out membership in an involution} for a system $|C|$, we will simply call it a \textit{simple system}.

Returning to the transformation of the surface $F$ given by a linear system $|C|$ of dimension $r \geq 3$ in general, we note that the projective correspondence discussed above can be written in formulas as follows: if the system $|C|$ is represented by
\[ \lambda_0\varphi_0 + \lambda_1\varphi_1 + \ldots + \lambda_r\varphi_r = 0, \]
we must take as the coordinates of the points of $S_r$:
\[ X_0 \equiv \varphi_0 \quad X_1 \equiv \varphi_1 \quad \ldots \quad X_r \equiv \varphi_r. \]

We will conclude by stating a theorem that extends to surfaces a familiar observation about curves and the linear series on them:

\textit{the geometry of birational transformations on surfaces, when we look for invariant relations involving a simple linear system that is at least $\infty^3$, is reflected in the projective geometry of the image surface of the system.}

Thus the relation between two linear systems $|C|$ and $|K|$ (simple and at least $\infty^3$) on $F$, the first containing the second, is reflected in the fact that the image surface of $|K|$ can be viewed as a projection of the image surface of $|C|$ from a certain linear space. In general this space will meet that surface in a group of points if $|K|$ is obtained from $|C|$ by imposing those base points; it will instead meet the surface along a curve $L$ if $|K|$ is partially contained in $|C|$ in such a way that adding the fixed curve $L$ to the $K$ gives curves $C$.

As for base points, it will help to keep the following observations in mind. If $O$ is an $i$-fold base point of $|C|$ on the surface $F$ (simple on $F$), it will be a fundamental point of the transformation taking $F$ to $\Phi$, whose hyperplane sections are the $C$; and if the $C$ have no fixed tangent at $O$, there will correspond to $O$ on $\Phi$ \textit{an exceptional curve} of order $i$. If instead $O$ is an $i$-fold base point of $|C|$ with $i \geq 1$ and the $C$ have a fixed tangent at $O$ (that is, a simple base point $O_1$ infinitely near $O$), with no higher contact, we can still say that $O$ corresponds on $\Phi$ to an exceptional curve of order $i$, but in general it will consist of a curve of order $i-1$, whose points correspond to the variable points in the neighborhood of the first order of $O$, and a line that is the image of the neighborhood of $O_1$ (whose points belong to the neighborhood of the second order of $O$). In particular, if $i=1$, the entire neighborhood of the simple point $O$ will have as its image on $\Phi$ the neighborhood of a conical double point, together with the exceptional line that is the image of $O_1$ (think, for example, of the plane representation of the quadric cone).

\leavevmode \Pg{24}\textsc{Note.} -- In general, if the simple point $O$ of the surface $F$ is a singularity, however complicated, of the curves $C$ of $|C|$, we can resolve this singularity by transforming $F$ into a surface $\Phi$ on which the neighborhood of the point $O$ (taken in its entirety) is represented by an exceptional curve with as many parts as there are branches (linear or not) making up the singularity of the $C$ at $O$. The way these parts are connected reflects how the singularity is made up of infinitely near multiple or simple points and what their proximity relations are\Note{1}{s022L-1}{\textsc{Enriques--Chisini}, op. cit., Book~IV, vol.~II, p.~327 ff.}, in a way studied by \textsc{S. F. Barber}\Sic{8} and \textsc{O. Zariski}\Note{2}{s022L-2}{Cf.~\textsc{Barber} and \textsc{Zariski}, \textit{Reducible exceptional curves of the first Kind.} American Journal of Mathematics, 1935 (p.~119). \textsc{P. Du Val}, American Journal of Math., 1936.}. But we will have occasion to return to the subject.

\Sec{sec.I.7}{7}{Equivalent curves and complete linear systems.}{Equivalent curves and complete linear systems}

The considerations that follow extend, step by step, to linear systems of curves on a surface what is said about equivalent groups of points and complete linear series on a curve\Note{3}{s022L-3}{Cf.~\textsc{Enriques--Chisini}, op. cit., Book~V, vol.~III (1924).}.

On the surface $F$ two curves (of the same order) are called \textit{equivalent} when they belong to the same linear system of dimension $r \geq 0$. If they are distinct, this means they belong to a linear pencil; allowing systems of dimension zero means that a curve must be taken to be equivalent to itself.

We express the equivalence of two curves $C$ and $K$ by writing
\[ C \equiv K \qquad \text{or also} \qquad C = K. \]

Two equivalent curves $C$ and $K$ can always be taken as the curve of zeros and the curve of poles of a rational function $t$ on $F$; the two curves are interchanged if we replace the function $t$ by $\dfrac{1}{t}$.

The equivalence relation between curves on a surface has the three fundamental properties of equality: \begin{enumerate} \item[1)] the \textit{reflexive} property, expressed by $C \equiv C$, \item[2)] the \textit{symmetric} property: if $C \equiv K$, then also $K \equiv C$, \item[3)] the \textit{transitive} property: if $C \equiv K$ and $K \equiv L$, then also $C \equiv L$. \end{enumerate}

To prove the last property, construct a rational function $t$ whose curve of zeros is $K$ and whose curve of poles is \Pg{25}$C$, and then a rational function $\tau$ that has $K$ as its curve of zeros and $L$ as its curve of poles. The function $\dfrac{\tau}{t}$ will then have $C$ as its curve of zeros and $L$ as its curve of poles. This proves that $C$ and $L$ are indeed equivalent.

From these properties we get the fundamental theorem:

\textit{On a surface $F$ all the curves equivalent to a given curve $C$ form a linear system, called complete.}

This system consists of the level curves of the rational function formed by combining linearly the independent rational functions whose curve of poles is $C$.

The \textit{complete} system $C$ thus defined will in general have \textit{no base points}, and in any case, unless otherwise stated, it will be understood to have \textit{virtually} no base points, in a sense we will make precise later. But we can also define the complete system relative to a \textit{group of assigned base points} on $C$. Note that if we transform the surface so that the base points of $C$ become (exceptional) curves, we must strip these curves from the transform of $C$, since otherwise they would appear as fixed components of the transformed system. And so the notion of a complete system relative to a group of base points reduces in general to that of a complete system without base points on a transformed surface.

In either case, the complete irreducible system, with or without base points, is determined from a linear system (at least $\infty^2$) contained in it as the largest system of the same degree that contains the given system.

It follows from the transitive property of equivalence that the complete linear system $|C|$, with or without assigned base points, is defined equally well starting from any one of its curves.

It is obvious that the complete system $|C|$ can be constructed as follows.

First construct any linear system that contains $C$ (as a whole), and then enlarge that system successively as long as possible. Since the dimension cannot exceed the degree plus one, we will arrive in this way at a system $|C|$ that is not contained in any larger linear system of the same order, and this will be the complete linear system defined by $C$. Thus, however we go about constructing the successively larger systems just described, we will end up with the same complete linear system.

The concept that corresponds to a complete linear system is that of a \textit{normal surface}, a surface in a space $S_r$ that cannot be the projection of another surface of the same order in a higher-dimensional space. For the surface to be normal means that the \Pg{26}(irreducible) system of its hyperplane sections is complete, and conversely.

Here, then, is the projective meaning of the theorem on complete systems. Consider, for example in ordinary space, a surface $F$ of a certain order $n$. It may happen that $F$ can be obtained by projecting two surfaces of the same order in $S_4$, $F_1$ and $F'_1$, from two points $O$ and $O'$ respectively. Now if $F_1$ and $F'_1$ are normal surfaces, they will be projectively equivalent, that is, projectively identical. If this is not so, then $F_1$ can be viewed as the projection of a surface $F_2$ in $S_5$ and $F'_1$ as the projection of a surface $F'_2$ in $S_5$, and so on. Proceeding in any way from one surface to another in a higher-dimensional space, we will finally arrive at a surface $F_r$ in the space $S_{r+3}$ that is normal; and this $F_r$ will always be projectively determined, however we arrive at it through different sequences of surfaces ($F_1, F_2, \ldots,$ or $F'_1, F'_2, \ldots$) obtained from one another by projection.

Examples of normal surfaces already occur in the theory of rational surfaces\Note{1}{s023L-1}{Cf.~\textsc{Enriques--Conforto}, \textit{Le superficie razionali}, Bologna, 1939 (1945).}.

Thus a surface $F_5$ of the fifth order in ordinary space, with elliptic plane sections and a double curve of the fifth order lying on a quadric cone and having a triple point at the vertex of that cone, a point triple also on the surface, can be viewed as the projection of several surfaces $F_5$ of the same order in $S_4$ that are not projectively equivalent to one another. But these are projections of a single projectively determined normal surface in $S_5$. These assertions can be justified by starting from the plane representation of $F_5$ by means of an $\infty^3$ linear system of cubics $C_3$ with 4 simple base points $A_1A_2A_3A_4$.

Indeed, such an $\infty^3$ system is contained in $\infty^1$ different $\infty^4$ linear systems of $C_3$ with the same base points $A_1A_2A_3A_4$. In the plane these systems are distinct under homographies (and even under birational transformations), and so they represent surfaces $F_5$ in $S_4$ that are not projectively equivalent to one another. By contrast, the normal surface in $S_5$ of which these $F_5$ are projections (from an external point) is projectively determined by the complete system of the $C_3$ through $A_1A_2A_3A_4$.

\Sec{sec.I.8}{8}{Sum and difference of linear systems: the residue theorem.}{Sum and difference of linear systems: the residue theorem}

Curves made up of equivalent curves, that is, \textit{sums of equivalent curves, are equivalent.}

Indeed, let $C_1$ and $C_2$, and $K_1$ and $K_2$, be two pairs of equivalent curves, and take $t$ to be the rational function with $C_1$ as its curve of poles \Pg{27}and $C_2$ as its curve of zeros, and $\tau$ to be the rational function with $K_1$ as its curve of poles and $K_2$ as its curve of zeros. Then the function $\tau t$ will have $C_1+K_1$ as its curve of poles and $C_2+K_2$ as its curve of zeros. Thus from
\[ C_1 \equiv C_2,\qquad K_1 \equiv K_2 \]
we deduce
\[ C_1+K_1 \equiv C_2+K_2. \]

It follows that, given any two linear systems $|C|$ and $|K|$, there is a uniquely determined complete system $|C+K|$ that contains the composite curves $C+K$ in their entirety; we call it the \textit{complete sum} of $|C|$ and $|K|$.

Note that if $|C|$ and $|K|$ are irreducible linear systems of positive dimension and do not coincide in one and the same pencil, the complete system $|C+K|$ is irreducible. Moreover, if the irreducible systems $|C|$ and $|K|$ have assigned base points, these are always base points of $|C+K|$. Here we have an obvious consequence of the extension of Bertini's theorem. In particular, the double, and in general the $s$-fold multiple $|sC|$ of the system $|C|$, is irreducible except when $|C|$ is a pencil.

Still supposing that $|C|$ and $|K|$ are two systems that do not coincide in one and the same pencil, consider the composite curves $C+K$. We have said that they are contained in the complete system $|C+K|$; but in general they can also be contained in systems of lower dimension, and in particular there will be a \textit{minimal sum} of the two given systems. \NP{} For example, take a surface $F$ of order $n$ in ordinary space with no singularities. Through a point $O$ of it there pass $\infty^2$ planes that cut out a complete net. Its minimal double is the $\infty^5$ system cut out by quadric cones with vertex at $O$; but this system, which has $O$ as a double base point, is not complete, since it is contained in the $\infty^6$ system cut out on $F$ by the quadrics tangent to it at $O$.

The \textit{subtraction} of two linear systems, one of which partially contains the other, is defined as the \textit{inverse operation of addition}, more precisely as follows.

Let $|C|$ be a linear system that includes the reducible curve $C \equiv L+K$; the \textit{residual} system of the curve $K$ with respect to $|C|$ is then the system of all curves $L$ that, together with $K$, make up a curve of $|C|$. By the properties of equivalent curves we can say that:

if a particular curve $C=L+K$ of the complete system $|C|$ contains a $K$ as a part, every other curve equivalent to $K$ is part of a $C$. And so we have the \textit{residue theorem}: \textit{the \Pg{28}linear system $|L|$ that is residual to a $K$ with respect to a system $|C|$ is also residual to every other curve equivalent to $K$.}

In short, the \textit{complete difference} of $|C|$ and $|K|$,
\[ |L| = |C-K|, \]
is defined by the relation
\[ |C| = |L+K|. \]

\textsc{Note.} -- The theorem just stated has a projective complement that we will prove later. \textit{We will see, in fact, that on a surface $F$ in ordinary space with normal singularities, the (adjoint) surfaces of a given order that pass through the double curve cut out a complete linear system away from it.}

In particular, on a surface in ordinary space with no singularities, the surfaces $\varphi$ of a given order cut out a complete system.

If, returning to the general case, we take the $\varphi$ of a given order that pass through a curve $C$ on $F$, and consider the residual intersections $K$ of these adjoint surfaces with $F$, \textit{every curve $C$ of the complete system $|C|$ will likewise be residual to every $K$}, with respect to the system cut out by the $\varphi$ (away from the double curve), and conversely every $K$ is residual to every $C$.

This is the form of \textsc{M. Noether}'s \textit{Restsatz}\Note{1}{s024L-1}{\textit{Mathematische Annalen}, vol.~VIII. Cf. for curves: \textsc{Brill} and \textsc{Noether}, \textit{Math. Ann.}, vol.~VII; \textsc{Enriques--Chisini}, op. cit., Book~V.}, which, as in the geometry on a curve (an observation of \textsc{G. Castelnuovo}, 1890), contains two distinct assertions: the first concerns the subtraction of complete systems, and the other supplies a projective complement to it, concerning the completeness of the system cut out on a surface $F$ in $S_3$ by its adjoints $\varphi$ of a given order.

Now while addition generally leads, as we have said, from irreducible linear systems to irreducible systems, the same is not true of subtraction: when a curve $K$ (irreducible or not) is subtracted from an irreducible system $|C|$, the complete residual system $|C-K|$ may turn out to be reducible. A simple example comes from considering a linear pencil $|L|$, which for simplicity we suppose has no base points, and a linear system $|K|$. If we add $|K|$ to $|2L|$, we get a system $|C|=|K+2L|$. And subtracting $|K|$ from this gives the double of $|L|$, a reducible system composed with the curves of the pencil $|L|$.

It can also happen that subtracting a $K$ from the \Pg{29}irreducible system $|C|$ gives a linear system containing a fixed part $K'$ whose splitting off from the $C$ is a consequence of splitting off $K$. Similarly, it can also happen that when a curve $K$ is subtracted from $|C|$, the residual system $|L|$ acquires a new base point $O$, in addition to the base points of $|C|$ that do not belong to $K$. This case reduces to the preceding one by a transformation of the surface that turns $O$ into an exceptional curve, because on the transformed surface that curve will appear as a fixed part of $|L|$.

\textit{Remark.} -- The definition of the system $|L|=|C-K|$ rests on an existence assumption, since the difference has an effective meaning only if the system $|C|$ partially contains $|K|$. But in what follows it will also be useful to speak of \textit{virtual curves} defined by subtraction, even when that subtraction is not actually possible. We will therefore take the symbolic relation
\[ |C-K| = |L-M| \]
to be equivalent to
\[ |C+M| = |K+L|. \]

Virtual curves are defined like negative numbers in Peano's theory of operators, that is, as possible summands. To add the virtual curve $C-K$ to a system $|D|$ will mean adding $C$ to it and subtracting $K$ from it, which will generally be possible for sufficiently large systems. In any case, the equivalence of the virtual curves $C-K$ and $L-M$ means that the linear systems
\[ |D+C-K| = |D+L-M| \]
are equivalent, with
\[ |D+(C-K)| = |D+C-K|. \]

We can, however, give a narrower meaning to virtual curves: curves with no effective existence, but whose double or some multiple does exist, as we will see later. This conception is closer to that of \textit{ideals}, which occur in the theory of algebraic number fields, than to that of negative numbers.

\textit{Historical note.} -- The idea, if not the name, of ``virtual curves'' occurred to \textsc{Enriques} in connection with canonical curves: the idea that the curve $C-K$, defined by means of the difference of two linear systems, stands for a mathematical entity with a certain reality even when the subtraction does not lead to an effective curve. Indeed, it is the chief reason for the new development he gave the theory in passing from the \textit{Ricerche} of 1893 to the \textit{Introduzione} of 1896, where he is in essence looking for the broader meaning that the invariance of these canonical curves takes on, even in \Pg{30}genus $p=0$. The author defines the virtual characters, degree and genus, of the difference curve $C-K$ (cf.~\S~10), and points out that even when the curve itself is absent, its double can have effective existence. The term ``virtual'', applied to the curve as well as to its characters (which \textsc{Enriques} had called virtual), appears in a note by \textsc{Severi}, \textit{\Lang{italian}{Sulle curve algebriche virtuali appartenenti ad una superficie algebrica}} (Rendic. Istituto Lombardo, 1905). \textsc{S. Lefschetz} pointed out the topological interpretation of virtual curves as two-dimensional cycles.

\Sec{sec.I.9}{9}{The image surface of a sum of systems.}{The image surface of a sum of systems}

Suppose we have two irreducible linear systems $|C|$ and $|K|$ on the surface $F$, of dimensions $r$ and $s$ respectively, with $r \geq 1$ and $s \geq 1$. In general we can construct a transformed surface $\Phi$, the image of the sum $|C+K|$, in a space of $R$ dimensions, with $R > r+s$. The sum in question may be the minimal sum or, if we wish, the complete system.

In either case there will be two linear series of spaces in $S_R\Sic{11}$, one of dimension $R-r-1$ cutting out the $K$ and the other of dimension $R-s-1$ cutting out the $C$. The $\infty^r$ hyperplanes through an $S_{R-r-1}$ of the first series will cut out the $C$ and contain the $S_{R-s-1}$ to which those curves belong, and conversely for the hyperplanes through an $S_{R-s-1}$ of the second series. \NP{} Fix an $S_{R-r-1}$ of the first series cutting out a curve $K$ of $|K|$ and an $S_{R-s-1}$ of the second cutting out a curve $C$ of $|C\Sic{12}|$; these will lie in a hyperplane of $S_R$ and so will have an $S_{R-r-s-1}$ in common. Projecting from that common space onto an $S_{r+s}$, we get in that space an image $F$ of the given surface that contains a particular $K$ cut out by an $S_{s-1}$ and a particular $C$ cut out by an $S_{r-1}$. On this image the hyperplanes through the $S_{s-1}$ cut out the $\infty^r$ curves $C$, and the hyperplanes through the $S_{r-1}$ cut out the $\infty^s$ curves $K$.

Take in particular $r=2$, $s=1$. We are led to a surface in ordinary space on which the net of curves $C$ is cut out by the planes through a point $O$, and the pencil of the $K$ by the planes through a line $a$ (not passing through $O$). The resulting surface is certainly in one-to-one correspondence with the one we started from if $|C|$ and $|K|$ do not belong to the same involution.

We can also construct the surface $F$ directly by putting the net $|C|$ in projective correspondence with the star of planes $O$, and the pencil $|K|$ with the pencil of planes $a$. The $\overline{K}$ added to the $C$ of the net thus corresponds to the neighborhood of the multiple point $O$, which will be exactly $i$-fold if we denote \Pg{31}by $i$ the number of intersections of a $C$ and a $K$; for the neighborhood of $O$ must have (like $\overline{K}$) $i$ points in common with a plane section $C$. By contrast, the $\overline{C}$ added to the $K$ of the pencil will correspond to the multiple line $a$ on $F$, which will be exactly $n$-fold, with $n$ denoting the degree of $|C|$. The plane $Oa$ will meet the surface $F$, away from $a$, in $i$ exceptional lines issuing from $O$. The surface $F$ will therefore be of order $n+i$, and we see that it is the image of a particular $\infty^3$ system contained in $|C+K|$, with $i$ base points at the points common to $C$ and $K$: these are the points that give rise to the exceptional lines through $O$ just mentioned.

If we now want to construct on $F$ the sum of the net $|C|$ and the pencil $|K|$, clearly we should use the system of surfaces we get by adding a plane through $O$ to a plane through $a$, and thus the $\infty^5$ linear system of quadrics through $O$ and $a$. This gives the minimal sum $|C+K|$.

\Sec{sec.I.10}{10}{Virtual characters.}{Virtual characters}

Let $|C_1|$ and $|C_2|$ be two irreducible linear systems on the surface $F$, and let $n_1$ and $n_2$ denote their respective effective degrees, $\pi_1$ and $\pi_2$ their genera, and $i$ the number of variable intersections of a $C_1$ with a $C_2$. The \textit{degree of the system} $|C_1+C_2|$ will be the number of intersections
\[ (C_1+C_2)^2 = C_1^2+C_2^2+2C_1C_2, \]
and so will be
\[ n = n_1+n_2+2i. \]

The \textit{genus of the sum} will be
\[ \pi = \pi_1+\pi_2+i-1, \]
since this is the expression for the genus of a curve that breaks up into two parts, the expression determined by \textsc{Noether} by requiring continuity\Note{1}{s025R-1}{Cf.~\textsc{Enriques--Chisini}, op. cit., Book~V, vol.~III, p.~399.}.

These formulas lead us to define \textit{the virtual degree and genus of a curve $C$} on $F$, whether or not the $\infty^0$ linear system it determines can be enlarged. For this purpose, associate to $C$ an irreducible system $|K|$ such that the system $|C+K|$ is irreducible. This is easy to do by passing surfaces of sufficiently high order through $C$ and taking the residual curves as the curves $K$. Now let $n$ be the degree of $C$ that is to be \Pg{32}defined, $m$ the degree of $K$, and $i$ the number of intersections of a $C$ with a $K$. The degree of $|C+K|$ will be given by
\[ N=n+m+2i, \]
from which we get
\[ n=N-m-2i. \]

\textit{The virtual degree of $C$} thus defined \textit{is independent of the choice of the auxiliary system $|K|$ associated to it.} Indeed, let $|K_1|$ and $|K_2|$ be two auxiliary systems satisfying the stated conditions, of degrees $m_1$ and $m_2$, and let $i_1$ and $i_2$ be the numbers of intersections $CK_1$ and $CK_2$, and $j$ the number of variable intersections of a $K_1$ and a $K_2$.

We can compare the degree $n_1$ defined using $|K_1|$ with the degree $n_2$ defined using $|K_2|$ by computing the degree of the system
\[ |(C+K_1)+K_2|=|(C+K_2)+K_1|=|C+(K_1+K_2)|. \]

We will then have
\[ \begin{aligned} N&=(n_1+m_1+2i_1)+m_2+(2j+2i_2)\\ &=(n_2+m_2+2i_2)+m_1+(2j+2i_1), \end{aligned} \]
from which it follows that
\[ n_1=n_2. \]

In just the same way we can define the \textit{virtual genus} $\pi$ of an isolated curve $C$, and this character retains a meaning even when $C$ is a multiple curve or a reducible curve containing some multiple part.

We add that the definition of the virtual \textit{characters} (degree and genus) also extends to a \textit{virtual curve} $C-K$ defined as a difference, whether or not it actually exists (\S~8). We need only add to $C-K$ a curve $L$ such that $|M|=|C-K+L|$ is an irreducible linear system, and then compute the characters of the difference $|M-L|$, which turn out to be independent of $|L|$.

Returning to effective curves, we note now that the notion of the virtual characters of a curve $C$ leads to some observations that tend to give these characters a meaning invariant under birational transformations of the surface.

Transform $F$ into another surface $\bar F$ so that to a point $O$ of the curve $C$ there corresponds an exceptional curve $o$ on $\bar F$. We can then take the transform of $C$ to be either the composite curve $\bar C+o$ or just $\bar C$, leaving out the $o$ that corresponds to a fundamental point of the transformation. The choice we can make here reflects two ways of looking at the point $O$ on \Pg{33}the curve $C$: if $C$ can belong to an irreducible linear system of dimension $>0$ with base point $O$, the transform of this system is the equally irreducible system $|\bar C|$, in which $o$ does not appear as a fixed part. But if $|C|$ can instead be enlarged so that it no longer has the base point $O$, its transform will contain in particular the system $o+|\bar C|$, in which $o$ appears as a fixed part. In other words, the exceptional curve $o$ corresponding to $O$ is or is not to be counted as a component of the transform of $C$, depending on whether we mean to treat $C$ as a curve of a linear system without or with $O$ as a base point. Whether a system $|C|$ without the base point $O$ actually exists may be taken as incidental to this discussion. The \textit{virtual degree} of $C$, allowing for possible transformations of its points into exceptional curves, will therefore be defined \textit{in general} on the assumption that the system does \textit{not} have \textit{base points}, or else by stating which \textit{base points} are to be assigned on the curve. Apart from those, every other point of $|C|$ that turns out to be a \textit{base point} of an actually constructed $|C|$ must be treated as \textit{virtually nonexistent}. If, moreover, $C$ has a multiple point (simple on the surface) of multiplicity $\geq i$, we may virtually take it to be $i$-fold for the curve $C$, even if it actually has a higher multiplicity, and even if that higher multiplicity is the effective multiplicity in the largest system $|C|$ required to have that point as an $i$-fold point.

Thus, in particular, if the curve $C$ on the surface $F$ has an $i$-fold point that we do not wish to count as an assigned base point of the system $|C|$, it must be treated as \textit{virtually nonexistent}. Hence the \textit{virtual genus} of $C$ is found by adding to the effective genus $\pi$ the quantity $\dfrac{i(i-1)}{2}$, precisely the amount by which the genus of an irreducible curve decreases when the curve acquires an $i$-fold point.

Similarly, we compute the \textit{virtual degree} of $C$ by adding $i^2$ to the effective number of intersections of two $C$ away from that point, since $i^2$ is just the amount by which the number of intersections of two curves drops when they acquire a common $i$-fold point.

\Sec{sec.I.11}{11}{Exceptional curves.}{Exceptional curves}

It follows from what we have said that the neighborhood of a (simple) point of the surface $F$, when it is a base point of a linear system of curves, can be treated as an \textit{infinitesimal curve} that a transformation of the surface turns into a curve proper (an exceptional curve). Conversely, an exceptional curve is a \Pg{34}curve drawn on the surface $F$ that can be turned into the neighborhood of a simple point.

To examine exceptional curves more closely, we will first make the following distinction:

an \textit{irreducible} curve $\omega$ on the surface $F$ is called an \textit{exceptional curve of the first kind} if it can be transformed into a simple point by a linear system $|C|$ that has no base points on $\omega$. By contrast, a curve $\omega$ is called an \textit{exceptional curve of the second kind} if it can be transformed into a point by a linear system $|C|$ that has some base point on it. \NP{} The 27 lines on a general cubic surface $F_3$ are examples of exceptional curves of the first kind. Indeed, we can represent $F_3$ on the plane so that any one of these lines corresponds to the neighborhood of one of the 6 base points of the system of cubics giving the representation. In the plane, on the other hand, there are no exceptional curves of the first kind. But lines, conics, and in general the plane curves fundamental for a Cremona transformation are exceptional curves of the second kind: a line can be turned into a point by means of a homaloidal net (of conics, for example) with two base points on the line; and a conic can be turned into a point by taking, for example, a homaloidal net of cubics with one double base point and four simple base points on the conic.

These examples already show that the distinction between exceptional curves of the first and second kinds is only projective in character, or has \textit{relative invariance} under transformations without base points. Indeed, an \textit{exceptional curve of the second kind} $\omega$ on a surface $F$ \textit{can always be turned into an exceptional curve of the first kind} on a transformed surface $\Phi$. To do this, consider the transforming linear system $|C|$ that turns $\omega$ into a point. By hypothesis it has a certain number $s$ of base points on $\omega$, with certain multiplicities $i_1,i_2,\ldots,i_s$, and the number of intersections with $\omega$ is exactly the sum $i_1+i_2+\ldots+i_s$. Now if we add to $|C|$ a linear system $|L|$ without base points and for which $\omega$ is not a fundamental curve, the system $|C+L|$ will turn $\omega$ into a curve that is fundamental for the transform of the system $|C|$ (with no base points on that curve), and thus turns out to be an exceptional curve of the first kind.

Let us try to compute the genus and degree of an irreducible exceptional curve of the first kind $\omega$ by referring to the simple point $O$ whose neighborhood on a transformed surface corresponds to $\omega$. Take on that surface any linear system $|C|$ for which $O$ is not a base point. Imposing the base point $O$ reduces the degree of $|C|$ by one; moreover, the $C$ through $O$ have one point in common with \Pg{35}the neighborhood of $O$ itself. Thus, if $n$ and $\pi$ denote the degree and genus of $|C|$, and $\nu$ and $\varrho$ the degree and genus of the infinitesimal curve that constitutes the neighborhood of $O$, that is, of the exceptional curve $\omega$, we will have
\[ \begin{aligned} n&=n-1+\nu+2\cdot1\\ \pi&=\pi+\varrho+1-1, \end{aligned} \]
and hence
\[ \nu=-1\qquad\text{and}\qquad\varrho=0. \]
The formula $\varrho=0$ follows a priori in any case, since the neighborhood of $O$ is rational.

Naturally, we can repeat the same calculation on the surface $\Phi$, the transform of $F$ containing $\omega$. Here we have a system $|C|$ for which $\omega$ is a \textit{fundamental curve} (not meeting the variable $C$), and the $C$ passing through a point of $\omega$ break up into $\omega$ and a residual curve $C_1$ that meets $\omega$ in one point. Writing down the degree and genus of $|C|=|\omega+C_1|$ gives the preceding formulas again. \NP{} We therefore state that: \textit{an irreducible exceptional curve of the first kind has virtual genus $\varrho=0$ and virtual degree $\nu=-1$.}

Turning now to exceptional curves of the second kind, we need only recall that such a curve $\omega$ can be transformed into an exceptional curve of the first kind if we remove from it points to be taken as assigned base points of a transforming system $|C|$. Thus \textit{the virtual genus and degree of an exceptional curve of the second kind are given by}
\[ \varrho=0\qquad\text{and}\qquad\nu\geq0. \]

For example, the degree of the generators of a ruled surface is
\[ \nu=0; \]
the degree of a line in the plane is
\[ \nu=1, \]
that of a conic
\[ \nu=4,\ \text{etc.} \]

Note now that the requirement that the virtual \textit{genus} of an \textit{exceptional curve be} $\varrho=0$ implies that an \textit{irreducible exceptional curve} of the first kind $\omega$ \textit{cannot} have \textit{double} or multiple \textit{points}. Indeed, the virtual genus $\varrho$ is found by computing the genus of the sum $|C|=|C_1+\omega|$, and so any double point of the component $\omega$, not being a base point of $|C|$, must be treated as nonexistent. Then, since we already have $\varrho=0$, the curve $\omega$ would turn out to be reducible.

Anticipating some notions we will acquire later, we want to say here that exceptional curves are determined by the \Pg{36}virtual characters found above. If $\omega$ is an irreducible curve of genus $\varrho=0$ and degree $\nu=-1$ on the surface $F$, it can be transformed into a simple point as follows. Choose on $F$, quite generally, a linear system $\infty^3|C|$ with no base points on $F$, of a certain genus $\pi$ and degree $n$, whose curves meet $\omega$ in $i$ points. Adding $\omega$ to $|C|$ gives a system $|C+\omega|$ of curves meeting $\omega$ in $(i-1)$ points, of degree $n+2i-1$ and genus $\pi+i-1$, so that the difference between the degree and twice the genus, $n-2\pi$, goes up by one. And, as we will see later, this increase has an effective meaning, because adding $\omega$ really does enlarge the system $|C|$: the dimension of the irreducible system $|C+\omega|$ turns out to be greater than that of $|C|$. With this established, we can add $\omega$ again to the resulting system and continue in this way until we reach a system $|C+i\omega|$ with no base points on $F$ for which $\omega$ turns out to be fundamental. By means of this system we can transform the surface $F$ into a surface $\Phi$ in which $\omega$ corresponds to the neighborhood of a simple point $O$. In conclusion, $\omega$ is an exceptional curve of the first kind.

The transformation procedure used here leads to the following result:

if the surface $F$ contains a certain number $s$ of exceptional curves that meet the $C$ in $i_1,i_2,\ldots,i_s$ points, respectively, where
\[ i_1+i_2+\ldots+i_s>2\pi-2-n, \]
we can construct on $F$ an irreducible linear system of degree $N$ and genus $\Pi$ for which
\[ N>2\Pi-2. \]

We will see later that the existence of systems whose characters satisfy such an inequality defines a particular family of surfaces; indeed, it characterizes the family of rational surfaces and those birationally equivalent to ruled surfaces. On a surface outside this particular family, every linear system of genus $\pi$ and degree $n$ satisfies the fundamental inequality
\[ n\leq2\pi-2. \]

One consequence of what we have said will be this: \textit{a surface outside the family of ruled surfaces can always be transformed into another surface with no exceptional curves at all.}

At the same time we will see that ``a surface containing exceptional curves of the second kind belongs to the family of ruled surfaces''.

Indeed, first transform, as we have said, an exceptional curve \Pg{37}of the second kind into a curve $\omega$ of genus $\varrho=0$ and degree $\nu\geq0$. Here, since $\nu\geq0$, the process of adding $\omega$ to a system $|C|$ never comes to an end, because the number of intersections of the curves of the system with $\omega$ increases or at least does not decrease. So we will certainly arrive at a linear system of genus $\Pi$ and degree $N$ for which
\[ N>2\Pi-2. \]

\Sec{sec.I.12}{12}{Note on reducible exceptional curves.}{Note on reducible exceptional curves}

When we transform a surface $F$ into another surface $\Phi$ by means of a linear system $|C|$ that has distinct base points $O,O_1,O_2,\ldots$ on $F$, the exceptional curves corresponding to these points, which are at the same time fundamental for the same system $|L|$ (the transform of the plane sections of $F$), are irreducible curves disjoint from one another. But what happens when the points $O,O_1,O_2,\ldots$ become infinitely near?

Suppose these points $O,O_1,O_2,\ldots$ have certain multiplicities $i,i_1,i_2,\ldots$ for $|C|$, with $i>i_1>i_2\ldots$, and suppose the differences $i-i_1,\ i_1-i_2,\ldots$ are as large as necessary. In general these points correspond on $\Phi$ to exceptional curves $\Omega,\Omega_1,\Omega_2,\ldots$ of orders $i,i_1,i_2,\ldots$, respectively. But if the point $O_1$ becomes infinitely near to $O$, the curve $\Omega$ of order $i$ breaks up into two parts $\omega$ and $\omega_1(=\Omega_1)$, the first of order $i-i_1$, corresponding to the neighborhood of the point $O$ with $O_1$ removed, and the second of order $i_1$, the limit of the exceptional curve corresponding to $O_1$.

In general, if several points $O_1O_2\ldots$ become infinitely near to a proper point $O$, following one another on one or more branches, linear or superlinear, the exceptional curve corresponding to the point $O$ will break up into several parts connected to one another and including the exceptional curves that arise from the successive points. We can make this more precise by considering the characteristic case in which $O,O_1,O_2,\ldots$ follow one another on a single branch, beginning with the simplest examples. If $O,O_1,O_2,\ldots,O_s$ follow one another on a linear branch, the exceptional curve of order $i$ corresponding to $O$ becomes a composite curve of order $(i-i_1)+(i_1-i_2)+\ldots+(i_{s-1}-i_s)+i_s$:
\[ \Omega=\omega+\omega_1+\omega_2+\ldots+\omega_s, \]
while the curves arising from $O_1O_2\ldots$ become
\[ \begin{aligned} \Omega_1&=\omega_1+\omega_2+\ldots+\omega_s\Sic{16}\\ \ldotp\quad&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\\ \Omega_{s-1}&=\omega_{s-1}+\omega_s\\ \Omega_s&=\omega_s. \end{aligned} \]
\Pg{38}And by the principle of continuity these composite curves must be treated as exceptional curves, whereas their parts (for example $\omega_1\omega_2\ldots\omega_{s-1}$) will not be \textit{whole} exceptional curves, but only \textit{components} of them. Indeed, the component $\omega$ will be in one-to-one correspondence not with the neighborhood of $O$ (taken in its entirety) but with that neighborhood minus the point $O_1$; and likewise $\omega_1$ will correspond to the neighborhood of $O_1$ minus the point $O_2$, etc. We can pass from the surface $F$ to $\Phi$ by several successive transformations, from $F$ to $F_1$, from $F_1$ to $F_2$, $\ldots$, from $F_{s-1}$ to $F_s=\Phi$. The first of these transformations will turn $O$ into a curve $\omega$, the second will turn a point $O_1$ of $\omega$ into a curve $\omega_1$, the third will turn a point $O_2$ of $\omega_1$ (different from the point common to $\omega$ and $\omega_1$) into a curve $\omega_2$, etc. Hence each $\omega_i$ (for $i<s$) will be connected at one point to the next $\omega_{i+1}$, and its degree (which is $-1$ on $F_i$) will become $-1-1=-2$ on $F_{i+1}$ and on $\Phi$. Consequently the \textit{composite exceptional curve} $\Omega=\omega+\omega_1+\ldots+\omega_s$, corresponding to a series of \textit{infinitely near points} $O\,O_1\ldots O_s$ \textit{following one another on a linear branch}, will have \textit{genus}
\[ \varrho=0+0+\ldots+0+(s-1)-(s-1)=0 \]
and \textit{degree}
\[ \nu=-2-2\ldots-2-1+2(s-1)=-1. \]
In short, we recover the characters of the irreducible exceptional curves of which the composite curves $\Omega,\Omega_1,\Omega_2,\ldots,\Omega_s$ appear as limits.

The characters will still have to agree when the points $O,O_1,O_2,\ldots,O_s$ follow one another on a superlinear branch, but in defining the limiting curves we come upon a surprise: in general the components of the curves $\Omega_i$ become multiple curves!

For simplicity, consider the case of three points $O,O_1,O_2$ following one another on a cuspidal branch. We can treat this case by taking the cuspidal branch to be the limit of a linear branch in which $O_2$, varying in the neighborhood of $O_1$, takes up the position of its satellite point. Here the curve of order $i-i_1$, the transform of the neighborhood of $O$ (with $O_1$ removed), reduces to a curve $\omega$ of order $i-i_1-i_2$ together with the curve $\omega_2$, of order $i_2$, corresponding to the neighborhood of $O_2$. Consequently the latter curve occurs twice in
\[ \omega+\omega_1+2\omega_2. \]

To understand more clearly why this happens, make three successive transformations of the surface $F$, \Pg{39}turning first $O$ into $\omega$, then a point $O_1$ of $\omega$ into $\omega_1$, and finally the point $O_2$ common to $\omega$ and $\omega_1$ into $\omega_2$. The position of $O_2$ so defined corresponds to the satellite point of $O_1$ on the surface $F$. But since $O_2$ is a double point of the curve $\omega+\omega_1$, the transformed exceptional curve $\omega_2\Sic{17}$ must be counted twice, in agreement with what we have just said. The multiplicities of the composite exceptional curves corresponding to the successive points of a superlinear branch were determined by \textsc{S. F. Barber}\Sic{18} and \textsc{O. Zariski}\Note{1}{s029R-1}{\textsc{Barber} and \textsc{Zariski}, loc. cit., Amer. Journ.\Sic{19} of Math., 1935.}, who also noted the order of the connections of these curves and so illustrated the theory of singularities of \textsc{Enriques}\NoteMark{3}{s029R-3}\Sic{20} from a new point of view. We will give only the following general rule: \textit{the composite exceptional curve $\Omega$ corresponding to a series of points $O_1,\ldots,O_s$ infinitely near to a proper point $O$ and following one another on a superlinear branch has $s+1$ components, and the component $\omega_i^{h_i}$ in position $i$ occurs in it with multiplicity $h_i$ equal to the minimum order of a branch issuing from $O$\Note{2}{s029R-2}{When we speak of a branch issuing from the point $O_1$ (or from $O_2$, etc.), it is understood that we have first made the transformation that turns $O_1$ into a proper point.} that contains the $i$ points $O_1,O_2,\ldots,O_i$.} \NP{} The same rule applies to the composite exceptional curves $\Omega_1,\Omega_2,\ldots,\Omega_s$\Note{3}{s029R-3}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni ecc.}, Book~IV\Sic{21}, vol.~II.}. Moreover, the curve $\omega_i$ is \textit{connected} not always to the next curve $\omega_{i+1}$ but, in general, to the curve $\omega_{i+t}$ \textit{that follows it after $t$ places}, corresponding to the case in which \textit{the points $O_{i+1}\ldots O_{i+t}$ are proximate to $O_i$} (as is also evident from the diagram of the branch $O_{i+1}\ldots O_{i+t}$). The curve $\omega_i$, we may add, turns out to have \textit{degree} $-1-t$, as we see from the fact that it represents the neighborhood of a point $O_i$ with $t$ proximate points removed. Taking into account the multiplicities of the curves $\omega_i$ in $\Omega_i$, the composite exceptional curves $\Omega,\Omega_1,\ldots,\Omega_s$ always turn out to have degree $\nu=-1$ and genus $\varrho=0$, like the irreducible exceptional curves of which they are limits.

Finally, we note that the collection of mutually disjoint irreducible exceptional curves whose limit we are considering as $O_1,O_2,\ldots$ approach $O$ tends to a curve
\[ \Omega+\Omega_1+\ldots+\Omega_s \]
made up of $\omega,\omega_1,\omega_2,\ldots,\omega_s$, each counted with a multiplicity equal to the sum of the multiplicities with which it occurs in the $\Omega_i$ to which it belongs. We will see the meaning of this observation later.

\Opens{40}%
\Sec{sec.I.13}{13}{The virtual characteristic series.}{The virtual characteristic series}

We have explained how to determine the virtual characters, and in particular the degree $n$, of a curve $C$ drawn on the surface $F$, even if it is an \textit{isolated curve}, not contained in a system $|C|$ of dimension $r>0$. The procedure that gives $n$\Note{1}{s030L-1}{Cf.~\textsc{F. Enriques}, \textit{Introduzione ecc.}, 1896: nos.~15 and 16.} also leads, for $n>0$, to a definition of the characteristic series of $C$, whether or not it belongs to a larger system\Note{2}{s030L-2}{\textsc{F. Severi}, \textit{\Lang{italian}{Osservazioni sui sistemi continui di curve.}} Atti Acc. Torino, 1904.}.

Indeed, associate with $C$ an irreducible linear system $|K|$ chosen so that $|C+K|$ is irreducible: the characteristic series of $C$ will be defined by the curves of $|C+K|$ that pass through the intersections of a $C$ with a $K$. This series is in fact independent of the choice of $|K|$, as we see by comparing the series defined using the two systems $|C+K|$ and $|C+L|$ with the series defined using $|C+K+L|$. Notice that, as we shall have occasion to explain later, we can always choose $|K|$ so that the curves of $|C+K|$ cut out a complete series on $C$, giving the entire \textit{virtual characteristic series} on $C$.

The importance of this series is seen above all in the study of continuous systems of curves $C$ not made up of equivalent curves. In that case the virtual characteristic series of the $C$ is cut out (in whole or in part) by the curves of the system infinitely near to it. \NP{} \textsc{Note.} -- It was in this way that the characteristic series of a $C$ belonging to a continuous system arose implicitly for \textsc{G. Castelnuovo}, as can be seen from a letter of his to \textsc{Enriques}\Note{3}{s030L-3}{Cf.~Rendic. Circolo Matematico di Palermo, Dec. 25, 1898 (no.~4).}. Later \textsc{Castelnuovo} himself pointed out its meaning explicitly in connection with the (hyperelliptic) surface that represents pairs of points of a curve of genus two, and drew \textsc{Severi}'s attention to this example. This led \textsc{Severi} to the definition given above, as he himself mentions in a footnote on the first page of his paper.

\Opens{41}\Chapter{6}{II}{Covariant and invariant systems}{Covariant and invariant systems}

\Sec{sec.II.1}{1}{Jacobian curves.}{Jacobian curves}

On the surface $F$, which we may suppose to be in hyperspace and free of any singularities, consider an irreducible linear system $|C|$ of dimension 2, that is, a \textit{net}. The locus of the points of the surface that are double points of a curve of the net is an algebraic curve $C_j$, which we shall call the \textit{Jacobian} of the net. The $C_j$ can also be defined as the locus of points of contact of two curves of the net; for the pencil they determine contains a curve that has a double point at the point of contact. In the plane the Jacobian of a net of curves of order $n\ (>1)$ is a curve of order $3n-3$; and an $i$-fold base point of the net has in general multiplicity $3i-1$ on the Jacobian. Thus a simple base point $O$ is in general a double point of the Jacobian, but if the curves of the net have a fixed tangent at $O$, the Jacobian has a triple point there, with that fixed tangent\Note{1}{s030R-1}{Cf.~\textsc{Enriques--Chisini}, Op. cit., Book~III, vol.~II, Chapter~I, \S~5.}. These properties remain unchanged even for nets given on any surface $F$, since the multiplicities of a base point $O$ on the Jacobian of a net $|C|$ depend only on the differential characters of the curves $C$ in question and of the surface that contains them. This surface can be approximated to as high an order as we like by an osculating paraboloid at $O$, which in turn can be represented point for point on the plane. For the Jacobian curves of nets taken from a larger linear system $|C|$, the following theorem holds:

\textit{The Jacobians of nets contained in the same irreducible linear system $|C|$ of dimension $r>2$ are equivalent.}

Let us take any two nets from $|C|$ and compare their Jacobians, supposing first that the two nets have \Pg{42}a pencil in common and therefore lie together in a linear system $\infty^3$\Note{1}{s031L-1}{This system is determined by the common pencil and two curves, one taken from each of the two nets, outside the pencil.}. A generic point $P$ of the surface $F$ is a double point of a curve $\overline{C}$ of that system $\infty^3$, and this $\overline{C}$, together with the pencil common to the two nets, determines a net of curves $C$ whose Jacobian passes through $P$. We thus see that the Jacobians of the $\infty^1$ nets of curves $C$ contained in the system $\infty^3$ and having a pencil in common form a pencil (each point of $F$ lies on one of them). But this pencil is certainly linear, for it is rational, being in one-to-one correspondence with the pencil of nets of a linear system $\infty^3$ that have a pencil in common\Note{2}{s031L-2}{A family that can be likened to a pencil of planes in $S_3$.}. Now if we take in $|C|$ (assumed to have dimension $r>3$) two nets of curves with a curve $\overline{C}$ in common, we can construct an auxiliary net that contains $\overline{C}$ and has a pencil in common with each of the two nets. The Jacobian of the auxiliary net will be equivalent to the Jacobian of each of the two nets; and so, by transitivity of equivalence, their Jacobians will be equivalent to each other.

Finally, if we have two nets in $|C|$ with no curve in common (the system $|C|$ having dimension $r>4$), we can compare their Jacobians by constructing an auxiliary net that has a curve in common with each of them. The Jacobians of the two nets will therefore be equivalent, Q.E.D.

\Sec{sec.II.2}{2}{The Jacobian system.}{The Jacobian system}

From what we have proved above it follows that:

\textit{The Jacobians of the nets of curves contained in an irreducible linear system $|C|$ on the surface $F$ belong to a single complete linear system, which will be called the Jacobian system $|C_j|$ of $|C|$.} For the time being we assume the dimension of $|C|$ to be $\geq 2$.

The preceding definition is entirely satisfactory as it stands when $|C|$ has no base points, it being understood that the system of Jacobians $C_j$ is to be completed without imposing any base points. If, on the other hand, $|C|$ has an \textit{$i$-fold base point}, it is to be assigned as a \textit{point of multiplicity $3i-1$} to the complete system $|C_j|$, since, as we have said, $3i-1$ is in general the multiplicity of the Jacobian of a net contained in $|C|$.

This holds even when the base points are infinitely near. For example, if $|C|$ has a simple base point with a fixed tangent, that is, two infinitely near simple base points $O,O_1$, \Pg{43}the Jacobians of the nets it contains will actually have a triple point at $O$ with the fixed tangent $OO_1$\Note{1}{s031R-1}{Cf.~\S~1.}, but the system of these curves will generally be contained in a larger system with two double base points $O$ and $O_1$, which will be our complete Jacobian system $|C_j|$. Even if the enlargement is not actually possible, the singularity made up of a triple point and an infinitely near simple point must virtually be taken to consist of the two double points $O$ and $O_1$. So far we have supposed that the system $|C|$ was irreducible, but it is clear how the definition must be extended to the case where $|C|$ contains a fixed part $K$ (which we shall assume is simple). Here every point of $K$ appears as a base point with a fixed tangent for any net contained in $|C|$, so the curve $K$ will split off three times from the Jacobians of all the nets contained in $|C|$. It must be added three times to those Jacobians, and the reducible system so defined will in general be contained in the larger complete irreducible system $|C_j|$. \NP{} Strictly speaking, this proves that $K$ splits off \textit{at least} three times from the Jacobians of the nets of $|C|$. To see that it does not in fact split off more than three times, we can reduce the question from the surface to the plane by replacing $F$ with a suitable osculating paraboloid at a point of the curve $K$, or even with a rational surface having contact of very high order with $F$ all along the curve $K$\Note{2}{s031R-2}{Cf.~\textsc{Enriques--Chisini}, Book~IV\Sic{22}, Chapter~IV, \S~39, vol.~II, p.~634 ff.}. We see in this way that a curve $K$ added as a \textit{fixed component} of a \textit{net} of irreducible curves $C$ \textit{occurs three times in the Jacobian} of this net; it cannot occur more than 3 times unless it is part of the Jacobian of $|C|$.

\textsc{Note.} -- We can verify directly by analysis the theorem we have arrived at. To do so, we need to know how a complete linear system is cut out on a surface $F$ (with normal singularities) in ordinary space, namely that ``the surfaces $\varphi$ adjoint to $f$, that is, those passing through the double curve of $f$ with multiplicity one, cut out complete systems on $f$''\Note{3}{s031R-3}{Cf. the note to \S~4 and Chapter~III.}. For simplicity we shall suppose that $f$ is a surface of order $n$ entirely free of singularities, so that its complete intersections with all the surfaces of a given order $m$ form a complete system.

Given on $f$ a net of irreducible curves $|C|$ that are not complete intersections, to which a fixed component $K$ is added, we can always suppose that the net $|C|$ is residual with respect to a curve $L$ not containing $K$ as a part, so that the $C+L$ are \Pg{44}complete intersections with surfaces $\varphi_i$ of order $m$. The net $|K+C|$ is therefore partially contained in the net represented by an equation of the form
\[ \varphi(x_1x_2x_3x_4)[\lambda_1\varphi_1(x_1x_2x_3x_4)+\lambda_2\varphi_2(x_1x_2x_3x_4)+\lambda_3\varphi_3(x_1x_2x_3x_4)]=0, \]
where, by our hypotheses, $\varphi_1,\varphi_2,\varphi_3$ do not vanish simultaneously on $K$, which instead is part of $\varphi=0$, whose order we shall denote by $s$. The question now is to write the equation of the Jacobian of the net so represented and see that the curve $\varphi=0$, and in particular $K$, which is part of it, occurs in the Jacobian three times as a component. The points of the Jacobian are points of contact between a surface of the system that cuts out the net and $f$. Writing down the conditions for contact, we get a system of linear equations; for them to be compatible the determinant must vanish:
\[ D(x_1x_2x_3x_4)= \begin{vmatrix} \dfrac{\partial(\varphi\varphi_1)}{\partial x_1} & \dfrac{\partial(\varphi\varphi_2)}{\partial x_1} & \dfrac{\partial(\varphi\varphi_3)}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \dfrac{\partial(\varphi\varphi_1)}{\partial x_2} & \dfrac{\partial(\varphi\varphi_2)}{\partial x_2} & \dfrac{\partial(\varphi\varphi_3)}{\partial x_2} & \dfrac{\partial f}{\partial x_2} \\[11pt] \dfrac{\partial(\varphi\varphi_1)}{\partial x_3} & \dfrac{\partial(\varphi\varphi_2)}{\partial x_3} & \dfrac{\partial(\varphi\varphi_3)}{\partial x_3} & \dfrac{\partial f}{\partial x_3} \\[11pt] \dfrac{\partial(\varphi\varphi_1)}{\partial x_4} & \dfrac{\partial(\varphi\varphi_2)}{\partial x_4} & \dfrac{\partial(\varphi\varphi_3)}{\partial x_4}\Sic{23} & \dfrac{\partial f}{\partial x_4} \end{vmatrix} =0. \]

Now when we have taken the derivatives of $\varphi\varphi_1,\varphi\varphi_2,\varphi\varphi_3$, we are led to break up the determinant $D$ into a sum of determinants. Leaving aside the determinants that are identically zero, the others have a common factor $\varphi^2$; when we take it out, four determinants are left, one of which still contains the factor $\varphi$. What we need to prove is that the sum of the other 3 determinants vanishes (simply) at the points of the common curve $\varphi=0$. In fact this sum is easily turned into a single determinant. Let us write:
\begin{gather*} \Phi=\varphi_1
\begin{vmatrix} \dfrac{\partial\varphi}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \dfrac{\partial\varphi}{\partial x_2} & \dfrac{\partial\varphi_2}{\partial x_2} & \dfrac{\partial\varphi_3}{\partial x_2} & \dfrac{\partial f}{\partial x_2} \\[11pt] \dfrac{\partial\varphi}{\partial x_3} & \dfrac{\partial\varphi_2}{\partial x_3} & \dfrac{\partial\varphi_3}{\partial x_3} & \dfrac{\partial f}{\partial x_3} \\[11pt] \dfrac{\partial\varphi}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial f}{\partial x_4} \end{vmatrix} \\[12pt] \noalign{\PgRow{45}} +\varphi_2 \begin{vmatrix} \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_2} & \dfrac{\partial\varphi}{\partial x_2} & \dfrac{\partial\varphi_3}{\partial x_2} & \dfrac{\partial f}{\partial x_2} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_3} & \dfrac{\partial\varphi}{\partial x_3} & \dfrac{\partial\varphi_3}{\partial x_3} & \dfrac{\partial f}{\partial x_3} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial f}{\partial x_4} \end{vmatrix} \\[12pt] +\varphi_3 \begin{vmatrix} \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_2} & \dfrac{\partial\varphi_2}{\partial x_2} & \dfrac{\partial\varphi}{\partial x_2} & \dfrac{\partial f}{\partial x_2} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_3} & \dfrac{\partial\varphi_2}{\partial x_3} & \dfrac{\partial\varphi}{\partial x_3} & \dfrac{\partial f}{\partial x_3} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi}{\partial x_4} & \dfrac{\partial f}{\partial x_4} \end{vmatrix}. \end{gather*}
If we interchange the first column with the third in the first determinant, and the second with the third in the second determinant, and take the signs into account, we see here the expansion of the fifth-order determinant:
\[ \Phi= \begin{vmatrix} \varphi_1 & \varphi_2 & \varphi_3 & 0 & 0 \\[11pt] \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial\varphi}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_2} & \dfrac{\partial\varphi_2}{\partial x_2} & \dfrac{\partial\varphi_3}{\partial x_2} & \dfrac{\partial\varphi}{\partial x_2} & \dfrac{\partial f}{\partial x_2} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_3} & \dfrac{\partial\varphi_2}{\partial x_3} & \dfrac{\partial\varphi_3}{\partial x_3} & \dfrac{\partial\varphi}{\partial x_3} & \dfrac{\partial f}{\partial x_3} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial\varphi}{\partial x_4} & \dfrac{\partial f}{\partial x_4} \end{vmatrix}. \]

If we take the first row multiplied by $m$ and subtract the second multiplied by $x_1$, the third by $x_2$, the fourth by $x_3$, and the fifth by $x_4$, then, by Euler's theorem, we can replace the first row by
\[ 0,\ 0,\ 0,\ -s\varphi,\ -nf, \]
since we have denoted the orders of $f$, the $\varphi_i$, and $\varphi$ by $n,m,s$, respectively.

It is clear that the determinant with this row vanishes when $\varphi=0$ and $f=0$ simultaneously, for when these terms vanish the first row is identically zero, Q.E.D.

\leavevmode \Pg{46}Let us add that $K$ cannot split off more than three times from the Jacobian of the net; or at least, if it does, $K$ is part of the Jacobian of the net with its fixed part $K$ removed. \NP{} Indeed, for $K$ to split off again, the surfaces $f$ and $\Phi$ would have to be in contact all along the curve $K$. Now suppose that at a point $P$ of this curve the tangent planes to $f$ and $\Phi$ coincide. We must have
\[ \varrho\frac{\partial f}{\partial x_i}=\frac{\partial\Phi}{\partial x_i}, \qquad (i=1,2,3,4). \]
Let us calculate $\dfrac{\partial\Phi}{\partial x_i}$. We can differentiate column by column; the derivative will then be expressed as a sum of determinants obtained by replacing one of the columns with its derivatives with respect to $x_i$. Now it is clear that at a point where $\varphi=0,f=0$, the determinants we get by differentiating the first three columns are zero. Thus what remains is:
\[ \begin{aligned} m\left(\frac{\partial\Phi}{\partial x_i}\right)_P &= \begin{vmatrix} 0 & 0 & 0 & -s\dfrac{\partial\varphi}{\partial x_i} & 0 \\[11pt] \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial^2\varphi}{\partial x_1\partial x_i} & \dfrac{\partial f}{\partial x_1} \\[11pt] \cdots & \cdots & \cdots & \cdots & \cdots \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial^2\varphi}{\partial x_4\partial x_i} & \dfrac{\partial f}{\partial x_4} \end{vmatrix} \\[12pt] &+ \begin{vmatrix} 0 & 0 & 0 & 0 & -n\dfrac{\partial f}{\partial x_i} \\[11pt] \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial\varphi}{\partial x_1} & \dfrac{\partial^2 f}{\partial x_1\partial x_i} \\[11pt] \cdots & \cdots & \cdots & \cdots & \cdots \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial\varphi}{\partial x_4} & \dfrac{\partial^2 f}{\partial x_4\partial x_i} \end{vmatrix}. \end{aligned} \]

Expanding the two determinants along the first row gives:
\begin{gather*} m\left(\frac{\partial\Phi}{\partial x_i}\right)_P =\varrho m\left(\frac{\partial f}{\partial x_i}\right)_P \\[ 10pt] =s\frac{\partial\varphi}{\partial x_i} \begin{vmatrix} \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial f}{\partial x_1} \\[11pt] \cdots & \cdots & \cdots & \cdots \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial f}{\partial x_4} \end{vmatrix}\Sic{24} \\[10pt] \noalign{\PgRow{47}} -n\frac{\partial f}{\partial x_i} \begin{vmatrix} \dfrac{\partial\varphi_1}{\partial x_1} & \dfrac{\partial\varphi_2}{\partial x_1} & \dfrac{\partial\varphi_3}{\partial x_1} & \dfrac{\partial\varphi}{\partial x_1} \\[11pt] \cdots & \cdots & \cdots & \cdots \\[11pt] \dfrac{\partial\varphi_1}{\partial x_4} & \dfrac{\partial\varphi_2}{\partial x_4} & \dfrac{\partial\varphi_3}{\partial x_4} & \dfrac{\partial\varphi}{\partial x_4} \end{vmatrix} \qquad (i=1,2,3,4). \end{gather*}
Writing $A$ for the first determinant on the right-hand side and $B$ for the second, we can write this equation as
\[ m\varrho\frac{\partial f}{\partial x_i} =s\frac{\partial\varphi}{\partial x_i}A -n\frac{\partial f}{\partial x_i}B, \qquad (i=1,2,3,4), \]
which a priori offers two possibilities:

1) $\dfrac{\partial f}{\partial x_i}=\lambda\dfrac{\partial\varphi}{\partial x_i}$, that is, the surfaces $f=0$ and $\varphi=0$ touch, contrary to the hypotheses; or

2) $A=0$, and then, as we can see at once from the form of the determinant $A$, the point $P$ lies on the Jacobian of the net.

The algebraic procedure we have developed here can be illustrated by a few simple geometric considerations that we shall only sketch. We shall refer to the simplest case, where $f$ is a surface of order $n$ free of singularities in ordinary space, $\varphi_1,\varphi_2,\varphi_3$ are three linearly independent surfaces of order $m>n$, and $\varphi$ is a surface of order $s$.

Notice that the surface $f$, taken together with a surface $\psi$ of order $m-n$, can be combined linearly with the $\varphi_1,\varphi_2,\varphi_3$. We shall then construct the Jacobian surface of the linear system $\infty^3$ so determined, that is, the locus of double points of the surfaces of the system, which will be a surface $D$ of order $(4m-4)$\Note{1}{s033R-1}{This is an immediate extension of the Jacobian of a net of plane curves. Cf.~\textsc{Enriques--Chisini}, Op. cit., Book~III, Chapter~I, \S~5, vol.~II, p.~31.}. Now $D$ meets $f$ in a curve of order $(4m-4)n$ that turns out to be made up of the Jacobian of the net of curves $|C|$ cut out by
\[ \lambda_1\varphi_1+\lambda_2\varphi_2+\lambda_3\varphi_3=0 \]
and the curve $L$, the intersection of $f$ and $\psi$. Since the latter is of order $n(m-n)$, the Jacobian of the net $|C|$ will be of order $n(3m+n-4)$.

With this in place, add to the net
\[ \lambda_1\varphi_1+\lambda_2\varphi_2+\lambda_3\varphi_3=0 \]
a surface $\varphi$ of order $s$, meeting $f$ in a curve $K$ of order $ns$. By adding $\varphi$ to $f$ as well, we shall have a linear system $\infty^3$ of \Pg{48}surfaces of order $m+s$ in which $\varphi$ occurs as a fixed part. Thus this $\varphi$ will split off 4 times from the Jacobian $D$ of the system; its intersection with $f$ (of order $ns$) will occur once in the curve of intersection of $f$ with $\psi+\varphi$, and will therefore occur 3 times in the Jacobian curve of the net $|K+C|$, which is now of order
\[ n[3(m+s)+n-4]. \]

\Sec{sec.II.3}{3}{The fundamental theorem.}{The fundamental theorem}

The preceding observations give the

\textsc{Fundamental theorem:} \textit{Given two irreducible linear systems $|C|$ and $|L|$ on the surface $F$, which we always assume to be virtually free of base points and of dimension not less than $2$, the Jacobian system $|C+L|_j$ of their sum is given by}
\[ |C+L|_j=|C_j+3L|=|3C+L_j|. \]

Indeed, the system $|C+L|$ contains the system $|C|+L$ with a fixed curve $L$, and the system $C+|L|$ with a fixed curve $C$. Their complete Jacobian systems are, respectively, the systems
\[ |C_j+3L|\quad\text{and}\quad |L_j+3C|, \]
which therefore coincide in the system $|C+L|_j$.

The fundamental theorem now lets us define the complete Jacobian system of a linear system $|C|$ of fewer than two dimensions, which is thus a pencil or even an isolated curve $C$. Indeed, we need only add to $C$ an auxiliary system $|L|$, at least $\infty^2$, and set
\[ |C_j|=|3C+L_j-3L|. \]

The fundamental theorem thus extends to the Jacobian systems of linear systems, however reducible they may be. There is only one caution to bear in mind when considering linear systems $|C|$ and $|L|$ with \textit{assigned base points} on the surface $F$. If $|C|$ has an $i$-fold base point $O$ that is not a base point of $|L|$, and $|L|$ has an $s$-fold base point $O'$ that is not a base point of $|C|$, the Jacobian system $|C+L|_j$ will have (virtual) multiplicity $3i-1$ at $O$ and multiplicity $3s-1$ at $O'$, whereas $O$ will have multiplicity $3i$ for $|3C+L_j|$ and $O'$ multiplicity $3s$ for $|3L+C_j|$. Hence the equivalence between the two systems $|C_j+3L|$ and $|3C+L_j|$ will hold only when we add to the two systems the neighborhoods of $O'$ and $O$\Sic{25}, respectively. That is, we shall have:
\[ |3C+L_j+O|=|3L+C_j+O'|; \]
\Pg{49}and the equivalence thus made precise has the meaning given by our conventions: when we change the surface $F$, turning $O$ and $O'$ into exceptional curves, these are to be added to the transforms of the two systems $|L_j+3C|$ and $|C_j+3L|$\Sic{26}, respectively.

Let us now return to the case we shall generally be dealing with in what follows, that of \textit{complete systems virtually free of base points} on the surface $F$. The equivalence $|C_j+3L|=|L_j+3C|$ can be reduced to
\[ |C_j-3C|=|L_j-3L|=|K|, \]
which in words means: \textit{if the Jacobian $|C_j|$ of a system $|C|$ contains three times that system, then the Jacobian $|L_j|$ of any other system $|L|$ will also contain three times $|L|$, and the system $|K|$ found by subtraction will turn out to be independent of the system we start from.} This system $|K|$ will be defined as the (\textit{impure}) \textit{canonical system} of the surface $F$.

But the symbolic equivalence we have written does not lose its meaning even if $|C_j|$ does not contain $|3C|$, that is, if the system given by the difference $|C_j-3C|$ has only virtual existence. In every case the meaning of equivalence between virtual systems is given here by the relation that expresses the fundamental theorem on Jacobian systems; it is simply a difference of language.

It is also convenient to put the equivalence of virtual systems given above into a simpler form. We shall therefore define the \textit{linear system $|C'|$ adjoint to $|C|$} by the relation
\[ |C'|=|C_j-2C|, \]
bearing in mind that $|C'|$ (unlike $|K|$) will in general have an \textit{effective existence} for systems $|C|$ drawn on any surface. This holds already in the plane for linear systems of curves of order $m$ and genus $\pi>0$, since the $C'$ are then the curves of order $m-3$ passing $i-1$ times through each $i$-fold base point of $|C|$; and we shall see later that it holds for linear systems whose genus exceeds a certain bound.

With the introduction of the adjoint system, the canonical system is given by:
\[ |K|=|C'-C|=|L'-L|\quad .\,.\,.\,, \]
and the equivalence of effective or virtual systems expressed in this way means
\[ |C'+L|=|L'+C|, \]
which is the \textit{fundamental relation for adjoint systems} (free of base points), simply a restatement of the relation given above for Jacobian systems.

\Opens{50}%
\Sec{sec.II.4}{4}{Canonical curves.}{Canonical curves}

We have seen how, starting from a linear system $|C|$ given on a surface $F$, we construct the adjoint linear system $|C'|$ and hence the canonical system $|K|=|C'-C|$, which may have effective or virtual existence; and we have seen that this last system is independent of the choice of $|C|$, assumed free of base points on $F$. Even if $|C|$ has an $i$-fold base point $O$ that is simple on $F$, the system $|C'-C|$ can still be taken to be identical to $|K|$ if we leave aside the infinitesimal curve that constitutes the neighborhood of $O$, which, being $(i-1)$-fold for $|C'|$, would have to be added to the $K$. The independence of $|K|$ from the choice of $|C|$ means that the canonical system $|K|$ has a meaning invariant under birational transformations of the surface.

To explain this better, consider two surfaces in ordinary space, $F$ and $\Phi$, of orders $n$ and $m$, respectively, with normal singularities, and suppose that there is a birational correspondence between them. Assume first, in addition, that it has no fundamental points on either surface. The plane sections of the surface $F$ form a linear system $|C|$ whose transform has no base points on $\Phi$, and the plane sections $L$ of $\Phi$ likewise form a linear system on $\Phi$ whose transform has no base points on $F$. Now we can construct the canonical system $|K|$ on $F$ starting either from the system $|C|$ of plane sections or from the system $|L|$, and we shall have
\[ |K|=|C'-C|=|L'-L|. \]
The same system can be constructed on $\Phi$, starting either from the system $|L|$ of plane sections or from the system $|C|$, again giving
\[ |K|=|L'-L|=|C'-C|. \]
Thus the curves of the canonical system $|K|$ constructed on $F$ from the system of plane sections are transformed into the curves of the canonical system of $\Phi$ constructed from the system $|L|$ of plane sections. It remains to see what this construction amounts to.

We can construct the canonical system on $F$ by first constructing the Jacobian system of $|C|$. For this purpose we shall observe that a star of plane sections of $F$, with any point $O$ of space as its center, forms a net. Its Jacobian is the intersection of $F$ with the polar surface of $O$, of order $n-1$, taking the further intersection outside the nodal curve.

The Jacobians of the nets contained in the system $|C|$ of plane sections will thus form a linear system $\infty^3$ cut out on $F$ by the polars, outside the nodal curve; but this system will have as \Pg{51}simple base points the cuspidal points on that nodal curve. It is easy to see why these points must be taken as ``simple points'' of the surface and therefore, under our conventions, must be removed to give the complete Jacobian system $|C_j|$. Indeed, if we refer to a transformed surface on which the nodal curve of $F$ is represented by the curve of neutral pairs with respect to the system $|C|$, the cuspidal points will give on that curve base points of contact for a net of the $C$ and hence double base points for a pencil of the $C$: these points therefore occur with multiplicity one on the Jacobians of all the nets contained in the system $\infty^3$ of the $C$.

With this understood, the complete Jacobian system $|C_j|$, free of base points at least virtually, will contain the entire system of curves cut out on $F$ by the surfaces of order $n-1$ that pass through its double curve (\textit{adjoint} surfaces). If we now subtract 3 planes from these surfaces, we shall see that the surfaces of order $n-4$ (assuming they exist) passing through the double curve of $F$ cut out canonical curves on $F$.

Similarly, the adjoint surfaces of order $m-4$, passing through the double curve of $\Phi$, will cut out canonical curves on $\Phi$.

Thus the invariance of the canonical system under birational transformations will mean that ``the curves cut out on $F$ by the adjoint surfaces of order $n-4$ are changed, under the birational transformation, into curves equivalent to the sections of $\Phi$ by its adjoint surfaces of order $m-4$''.

The theorem takes a more expressive form if we anticipate a result to be established in the next chapter, namely that ``the adjoint surfaces of any order, and in particular those of order $n-4$, cut out a complete linear system on the surface $F$ of order $n$'', that is, in this case, the entire canonical system $|K|$.

We shall therefore have: \textit{the curves} (canonical) \textit{in which the surface $F$ meets its adjoints of order $n-4$} (outside the nodal curve) \textit{are changed under a birational transformation into the sections of $\Phi$ by its adjoint surfaces of order $m-4$.}

To be sure, we have supposed that the birational correspondence between $F$ and $\Phi$ is without exceptions, that is, that the system $|L|$ has no base points on $F$, and $|C|$ no base points on $\Phi$. But if, for example, $|L|$ has an $i$-fold base point $O$ on $F$, the theorem will still hold with the following modification: the \textit{exceptional curve} $\omega$ corresponding to the point $O$ of $F$ will be added to the transforms of the curves of $|K|$, appearing as a \textit{fixed part of the impure canonical system} made up of the sections of $\Phi$ by its adjoint surfaces of order $m-4$.

\textsc{Note.} -- We have supposed that $F$ and $\Phi$ have only normal singularities (that is, a double curve with triple points); but the \Pg{52}theorem extends even if this restriction is dropped, provided the \textit{adjoint surfaces} to a given surface are defined in terms of the higher singularities it has. It is enough to mention here that an ordinary $i$-fold curve of $F$ must be $(i-1)$-fold for the adjoint surfaces, and a conical point of order $s$, outside the multiple curve, must in general have multiplicity $s-2$ for these adjoints. But more on this later.

\Sec{sec.II.5}{5}{Properties of the canonical curves.}{Properties of the canonical curves}

The canonical curves on a surface $F$ (I mean the \textit{impure} canonical curves, the sections of $F$ of order $n$ by the adjoint surfaces of order $n-4$, outside the double curve) have a property that we want to bring out explicitly here and that, in the simplest circumstances, also serves to characterize them, as we shall see in the next chapter.

Consider on $F$ an irreducible linear system $|C|$, free of base points, of dimension $r\geq 2$, genus $\pi$, and degree $n$. The Jacobian of a net of curves $C$ cuts out on a $C$ the group of the $2n+2\pi-2$ double points of the characteristic $g_n^1$, and this group belongs to the sum of the canonical series and twice the $g_n^1$. Subtracting $2C$ from $|C_j|$ gives curves $C'$ adjoint to $|C|$, cutting out canonical groups on $C$; and subtracting a further $C$ shows that the canonical curves $K$ cut out on $C$ groups residual to the characteristic series.

We therefore state:

\textit{The adjoint curves $C'$ cut out canonical groups on the curves of the system $|C|$. The canonical curves $K$ cut out on the curves $C$ groups residual to the characteristic series.}

It follows that the adjoints $C'$ meet a curve $C$ of virtual genus $\pi$ in $2\pi-2$ points, and the canonical curves $K$, effective or virtual, meet it in
\[ i=2\pi-2-n \]
points.

\textit{This equality holds for any curve $C$, even an isolated one, whether irreducible or reducible,} still referring to the virtual characters, defined on the assumption that $C$ has no assigned base points on $F$. Indeed, add to $C$ a suitable curve $L$ of genus $\varrho$ and degree $\nu$ that meets it in $s$ points, so that the complete linear system $|C+L|$ is irreducible and of dimension $>2$; for the system $|L|$ we need only take the system cut out by surfaces of sufficiently high order passing through $C$. Now the curves $C'+L$ belonging to the system $|(C+L)'|$ will meet a $C+L$ in
\[ 2(\pi+\varrho+s-1)-2 \]
\Pg{53}points. Subtracting their intersections with $L$, of which there are $2\varrho-2+s$, and then the $s$ intersections with $L$, we find
\[ (CC')=2\pi-2. \]
Similarly, the virtual number of intersections of $C$ and $K$ is always $(CK)=2\pi-2-n$.

\textsc{Note.} -- Let us add that for an irreducible curve $C$ with no multiple points on $F$, the group cut out on it by an adjoint $C'$ will always be a canonical group, and the group cut out by a $K$ will be residual to the characteristic series (effective or virtual). It is enough to prove the assertion for a curve $C$ that is part of a composite curve $C+L$ belonging to an irreducible net. Taking up the earlier argument, we now find that a curve of
\[ |C_j|=|(C+L)_j-3L| \]
cuts out on $C$ a group belonging to the sum of the canonical series and twice the virtual characteristic series of $C$ itself.

\Sec{sec.II.6}{6}{Surface genus and linear genus.}{Surface genus and linear genus}

The invariance of the canonical system under birational transformations of the surface implies that its characters likewise have a meaning invariant under such transformations. We must, however, distinguish:

1) \textit{absolute invariants}, which do not change under any transformation, and

2) \textit{relative invariants}, which keep the same value under birational transformations without exceptions, but change under transformations with fundamental points that turn a (simple) point of one surface into an exceptional curve of the other.

The dimension of the canonical system, or rather the number of linearly independent canonical curves, gives us just such an absolute invariant, called the \textit{geometric surface genus} ($p$ or $p_g$), or simply the ``genus'', of the surface.

Once it has been proved that the complete canonical system on a surface $F$ of order $n$ in ordinary space is cut out by its adjoints $\varphi_{n-4}$ of order $n-4$ (cf.~Chapter~III), it follows that the genus of a general surface of order $n$ (which is the number of linearly independent $\varphi_{n-4}$) is
\[ p=\frac{(n-3)(n-2)(n-1)}{6}. \]

\leavevmode \Pg{54}Thus the genus of the plane, of quadrics, and of cubic surfaces is
\[ p=0. \]
For the plane this can be seen directly by noting that the system $|C|$ of general curves of order $n\geq 3$ contains its adjoint $|C'|$, made up of curves of order $n-3$. Thus, since $|C|$ is larger than $|C'|$, $|C'|$ cannot contain $|C|$: $C'-C$ has no effective existence, which means that $p=0$.

Since the genus of the plane is zero, it follows that all \textit{rational surfaces} (which can be represented point for point on the plane) likewise have \textit{genus zero}. Among these are the quadrics and cubics mentioned above (at least those that are not cones).

Another family of surfaces with \textit{zero} (geometric) \textit{genus} is that of \textit{ruled surfaces}, and hence of their transforms as well. To see this, note that a generator of a ruled surface $F$ cannot have an adjoint system, since this would have to cut out the canonical series on the generator. In general the system $|C'|$ adjoint to a linear system $|C|$ on the ruled surface cannot contain $|C|$, for when the $C$ meet the generators in $n$ points, the $C'$ meet them in $n-2$ points (cf.~Chapter~III, \S~3).

Let us return to arbitrary surfaces of genus $p\geq 0$. The genus of the canonical curves (effective or virtual) gives a relative invariant, called the \textit{linear genus} $p^{(1)}$, or the \textit{relative} linear genus. It decreases by 1 for each point of the surface $F$ that is changed into an exceptional curve, and conversely increases by 1 for each exceptional curve that is changed into a point. For we have seen that when a point $O$ of the surface $F$ is changed into an exceptional curve $\omega$ of $\Phi$, this $\omega$ is added to the $\bar{K}$, the transforms of the canonical curves $K$. Now such a curve is disconnected from those $K$, that is, its virtual number of intersections with them is zero, since $O$ is not---at least virtually---a base point of $|K|$, the system $|K|$ having no assigned base point on $F$. Thus, when we add to the $\bar{K}$ the curve $\omega$ of genus zero and degree $-1$, disconnected from them, the genus of those curves decreases by 1.

Here we see why it is convenient, at least for surfaces of genus $p>0$ where the canonical system has effective existence, to consider, alongside the relative linear genus $p^{(1)}$, the genus of the \textit{pure canonical system}, stripped of its fixed exceptional components. This is then the genus of the canonical curves on a transformed surface free of exceptional curves, as we shall explain in the following \S~7; in this way we get an absolute invariant, which we shall call the \textit{absolute linear genus} of the given surface. Its value is
\[ \bar{p}^{(1)}=p^{(1)}+\sigma, \]
\Pg{55}where $\sigma$ denotes the number of exceptional curves belonging to the surface.

In the next section we shall make precise the statement that these curves are always exceptional curves of the first kind (at least for $p>0$), disconnected from one another, and examine in particular the case of reducible exceptional curves.

Like the genus of the canonical system, its degree gives a relative invariant of the surface, which we may denote by $p^{(2)}$. When a transformation of the surface $F$ adds to the $\bar{K}$ an exceptional curve $\omega$ of degree $-1$ disconnected from the $K$, $p^{(2)}$ also decreases by 1. Here too, alongside the degree of the impure canonical system, we can define the degree of the pure canonical system, which will be an absolute invariant, defined at least for surfaces of genus $p>0$. But $p^{(2)}$ does not give us a new invariant character beyond the linear genus. Indeed, \textit{the following relation holds between the genus and the degree of the impure canonical system:}
\[ p^{(2)}=p^{(1)}-1. \]
To prove it, we need only note that the system adjoint to the canonical system $|K|$ is
\[ |K'|=|2K|; \]
so the number of intersections of $K$ with $2K$ is $2p^{(1)}-2$, and therefore
\[ (KK)=p^{(1)}-1. \]
In the case $p>0$ (and in all cases where the absolute characters in question can be defined, that is, when the surface can be transformed into another free of exceptional curves), \textit{the preceding relation still holds between the genus and the degree of the pure canonical system, which are}
\[ p^{(1)}+\sigma\quad\text{and}\quad p^{(2)}+\sigma. \]

\textsc{Note.} -- It will turn out later that the only surfaces for which the absolute linear genus cannot be defined (by referring to a transform free of exceptional curves) are those belonging to the family of ruled surfaces (rational or not). Even for these, however, we can arrive at an absolute invariant by taking, following \textsc{Castelnuovo}\Note{1}{s037R-1}{\textit{\Lang{italian}{Sul genere lineare di una superficie e sulla classificazione a cui esso dà luogo.}} Rendic. Acc. Lincei, vol.~VI, 1897. ``Memorie scelte''; p.~443.}, the maximum of the relative linear genus over all possible transforms of the given surface.

This is a good place to calculate the linear genus of the plane and of irrational ruled surfaces of genus $p$ ($>0$), since these give precisely that maximum.

\leavevmode \Pg{56}We can calculate the linear genus of the plane by using a linear system of plane quartics $|C|$, of genus $\pi=3$ and degree $n=16$: the genus $\pi'=0$ of the adjoint system, which is the net of lines, is given by the formula
\[ \pi'=\pi+p^{(1)}+2\pi-2-n-1. \]
Setting $\pi=3$, $n=16$, $\pi'=0$ here, we find that the linear genus of the plane is
\[ p^{(1)}=10. \]

Let us turn to a ruled surface of order $m$ and genus $p>0$. Twice the system of plane sections (cut out by quadrics) has genus
\[ \pi=2p+m-1 \]
and degree
\[ n=4m. \]

Its adjoint system is made up of groups of $m+2p-2$ lines\Note{1}{s038L-1}{This can be checked in several ways; we refer the reader to Chapter~III.}, so it has genus
\[ \pi'=-(m+2p-2)+1=-m-2p+3. \]

Thus the formula
\[ \pi'=\pi+p^{(1)}+2\pi-2-n-1 \]
shows that \textit{the linear genus of ruled surfaces of genus $p>0$} is
\[ p^{(1)}=-8(p-1)+1. \]

\Sec{sec.II.7}{7}{The exceptional curves as fixed parts of the canonical system.}{The exceptional curves as fixed parts of the canonical system}

It will be useful to come back and clarify a few points about the exceptional curves belonging to a surface of genus $p>0$, and about their place as fixed parts of the canonical system $|K|$.

That an exceptional curve of the first kind, $\omega$, on the surface $F$ is a fixed component of the system $|K|$ follows directly from the fact that it has genus $\varrho=0$ and degree $\nu=-1$. Indeed, $\omega$ must meet the $K$ in
\[ 2\varrho-2-\nu=-1 \]
points; since this (virtual) number is negative, $\omega$ must be part of every $K$. We can say more: on the surface $F$, of genus $p>0$, there cannot be two irreducible exceptional curves of the first kind connected to each other, that is, having a point in common. For if \Pg{57}there are two such curves, $\omega$ and $\omega'$, of genus 0 and degree $-1$, with $i(\geq 1)$ points in common, they must occur as fixed parts, each counted a certain finite number of times, in all the canonical curves $K$. But if the first splits off $r$ times and the second $s$ times, the numbers of intersections of $\omega$ and $\omega'$ with the residual curves are, respectively,
\[ \begin{aligned} (K\omega)-r(\omega\omega)-s(\omega\omega')&=-1+r-si,\\ (K\omega')-s(\omega'\omega')-r(\omega\omega')&=-1+s-ri. \end{aligned} \]
Now at least one of these two numbers, whose sum is negative, is negative; so the corresponding curve, $\omega$ or $\omega'$, would have to split off again from the $K$, contrary to the assumption.

The same argument shows that the surface $F$, of genus $p>0$, cannot contain an exceptional curve of the second kind $\omega$. To see this, it is useful to refer to a surface $\Phi$, a transform of $F$, on which $\omega$ becomes a curve of degree $\nu\geq 0$ while still having genus $\varrho=0$. On this surface $\omega$ would have to have in common with a canonical curve $K$ the virtual number of points
\[ 2\varrho-2-\nu=-2-\nu, \]
which is negative. Hence $\omega$ splits off from the $K$ as a fixed part, but it would have to split off infinitely many times, which is absurd. Indeed, if we suppose it splits off $s$ times, the number of intersections with the residual curves will be
\[ (K\omega)-s(\omega\omega)=-2-(s+1)\nu, \]
which is always negative.

We shall sum up our results by stating the theorem:

\textit{On a surface of genus $p>0$ there can be at most finitely many irreducible exceptional curves of the first kind, disconnected from one another, and there are never any exceptional curves of the second kind.}

Note that if there are only irreducible exceptional curves of the first kind, each of them, $\omega$, splits off once from the canonical system, remaining fundamental for the residual system $|K-\omega|$. Nevertheless, we cannot rule out the possibility that $\omega$ splits off again from $|K-\omega|$, occurring twice as a fixed part of $|K|$. This means that when $\omega$ is changed into a point $O$, the latter turns out to be a \textit{base point common} to all the curves of the \textit{transformed canonical system}. But since this base point is not assigned, it must be treated as virtually nonexistent; so on the given surface $\omega$ too must still be counted as \textit{part of the pure canonical curves} that we get by splitting off one copy of each of the exceptional curves that are fixed parts of the \textit{impure canonical system}. \NP{} \textsc{Note I.} -- Special mention should be made of the case of \textit{reducible exceptional curves arising from \Pg{58}infinitely near base points} of a transformed surface. Here the \textit{multiplicities of the exceptional curves} as fixed parts of the impure canonical system can be determined by the principle of continuity, since we know that the case in question arises as a limit when the base points of a transforming system come indefinitely close to one another. Recalling the observation that closes \S~12 of the preceding chapter, we can now see what it means: \textit{Each component $\omega_i$ of a reducible exceptional curve}
\[ \Omega=\omega+\omega_1+h_2\omega_2+\ldots+h_i\omega_i+\ldots+h_s\omega_s \]
\textit{splits off from the impure canonical system as many times as the sum of the multiplicities with which it occurs in the exceptional curves of which it is a part}\Note{1}{s039L-1}{\textsc{A. Franchetta}, \textit{\Lang{italian}{Sulle curve eccezionali riducibili di prima specie.}} Boll. dell'Unione Mat. It., Bologna, 1940.}.

For example, suppose we have an exceptional curve made up of three components, each connected to the next, corresponding to three successive infinitely near points on a linear branch. These components give rise to three composite exceptional curves
\[ \omega+\omega_1+\omega_2,\qquad \omega_1+\omega_2,\qquad \omega_2; \]
then $\omega$ will occur as a simple fixed part of the canonical system $|K|$, $\omega_1$ will occur in it counted twice, and $\omega_2$ three times.

If instead these three components come from successive points on a cuspidal branch (so that $\omega$ and $\omega_1$ are connected to $\omega_2$ but not to each other), we shall have three exceptional curves
\[ \omega+\omega_1+2\omega_2,\qquad \omega_1+\omega_2,\qquad \omega_2; \]
thus $\omega$ will again occur with multiplicity one as a fixed part of the canonical system $|K|$, $\omega_1$ will occur twice, and $\omega_2$ as a quadruple curve.

The theorem that a surface $F$ of genus $p>0$ in general has only irreducible exceptional curves of the first kind, disconnected from one another, makes it seem evident that $F$ can be transformed into another surface entirely free of exceptional curves, as \textsc{Enriques} indicated in his ``Introduzione'' of 1896. But the simplest way to prove this rigorously is to follow \textsc{Castelnuovo--Enriques} (1901) and use the so-called Riemann--Roch theorem for surfaces, under broader conditions that cover (as we have already mentioned) all surfaces outside the family of ruled surfaces. We therefore leave its development until later. Here we only want to point out that the case where \Pg{59}there is an exceptional curve made up of $s$ parts presents no difficulty, because one of its components is an irreducible exceptional curve, which can always be eliminated, reducing the number of parts from $s$ to $s-1$.

\textsc{Note II.} -- Let us bring out more explicitly what is contained in the characteristic property of the canonical curves, that they cut out a group of $2\pi-2-n$ points on a curve $C$ of degree $n$ and genus $\pi$. It is just because of this property that the difference
\[ 2\pi-2-n \]
(which is in general positive, but must be considered even if virtually negative) appears as an additive character for systems of curves $|C|$ on the surface. Its additivity can also be seen directly from the formulas for the degree and genus of composite curves, independently of the effective or virtual meaning that makes it evident here. With this in hand we can state that: \textit{On a surface of genus $p>0$, an irreducible curve $C$ of degree $n$ and genus $\pi$ for which}
\[ n>2\pi-2 \]
\textit{can only be an exceptional curve of the first kind:}
\[ \pi=0,\qquad n=-1. \]
Indeed, if $2\pi-2-n$ is less than zero, $C$ must split off from all the canonical curves $K$; but if we suppose it splits off $s$ times, the number of intersections of $C$ with the residual curves will be
\[ 2\pi-2-(s+1)n \]
and is therefore always negative, unless $n=-1$, and consequently $\pi=0$.

This theorem extends to curves made up in any way, since a sum of negative or zero characters $n_i-(2\pi_i-2)$ can never be positive. But we run into a somewhat delicate analysis in the case of composite exceptional curves. We can avoid the difficulty by going to a transformed surface free of exceptional curves. Here is the result: \textit{On a surface of genus $p>0$ there are no curves (however composed) of genus $\pi$ and degree $n>2\pi-2$, other than those we get by adding to curves with $n\leq 2\pi-2$ exceptional curves disconnected from them} (having a virtual number of points in common with those curves equal to zero).

In particular it follows that an exceptional curve of the first kind, however composed, belonging to a surface of genus $p>0$, \Pg{60}is characterized as a ``connected curve of genus $\varrho=0$ and degree $\nu=-1$''\Note{1}{s040L-1}{With a small restriction, namely, excluding the case where the curve belongs to a linear pencil of rational curves (with some fixed component), the theorem extends to all surfaces ($p\geq 0$). Cf.~\textsc{A. Franchetta}, \textit{\Lang{italian}{Sulla caratterizzazione delle curve eccezionali ecc.}} Boll. Unione Mat. It., 1941.}.

\textsc{Exercise.} -- The reader is invited to resolve the following paradox: start with a surface of the fourth order (of genus $p=1$) $F_4$ containing a line $a$; consider on $F_4$ a cubic $C$, a plane section through $a$, and carry out a transformation of $F_4$ into a surface $\Phi$ by means of a linear system with a base point $O$ on $C$. We shall then have on $\Phi$ an elliptic curve $C$ to which is added an exceptional curve $\omega$ meeting it in one point. Now consider the sum
\[ C+2\omega; \]
it is a curve of virtual genus $\varrho=0$ and degree $\nu=-1$, and yet it is not an exceptional curve!

\Sec{sec.II.8}{8}{Bicanonical and pluricanonical curves.}{Bicanonical and pluricanonical curves}

We have seen that the virtual existence of the canonical system
\[ |K|=|C'-C| \]
constructed from a system $|C|$ without base points on a surface $F$ implies the existence of numerical characters such as $p^{(1)}$ and $p^{(2)}$, which are defined independently of the effective existence of $|K|$. But the idea of a virtual canonical system without effective existence takes on a more concrete meaning when the nonexistent system happens to give rise to a double or a multiple that actually exists and can be defined directly by the relation
\[ |2K|=|2C'-2C| \]
or else
\[ |iK|=|iC'-iC|, \]
since the fundamental theorem for adjoints gives in every case
\[ |iC'-iC|=|iL'-iL|. \]
Note also that the bicanonical system can be defined by subtracting the system $|C|$ from its second adjoint:
\[ |(C+C')'|=|C+C''|=|2C'|;\qquad |2K|=|C''-C|. \]

The simplest example of a surface of genus $p=0$ to which a bicanonical curve (of order zero) belongs, and also the first \Pg{61}to come to light, is the surface of the sixth order $F_6$ that passes through the edges of a tetrahedron with multiplicity two; we shall have occasion to return to it later. The plane sections of $F_6$ are sextics $C$ of genus 4; their adjoint curves are sextic space curves $C'$ cut out by the cubic surfaces that pass through the edges of that tetrahedron with multiplicity one. The curves $C$ and $C'$ are inequivalent, but their doubles are equivalent, that is,
\[ |2C'|=|2C|; \]
indeed, the complete system $|2C|=|2C'|$ is cut out on $F_6$ by the surfaces of the sixth order that likewise have the edges of our tetrahedron as double lines.

The $F_6$ contains no exceptional curves, but if it is transformed into a surface $\Phi$ so that one of its points $O$ is changed into a curve $\omega$, the exceptional curve $\omega$, counted twice, will by itself constitute the bicanonical curve of $\Phi$.

The characters of the bicanonical system, and likewise those of the pluricanonical systems, give invariants of the surface $F$. First of all, the dimension of the bicanonical system, or rather this dimension increased by one, that is, the \textit{number of linearly independent bicanonical curves}, is an absolute invariant that will be called the \textit{bigenus} $P=P_2$. The genus and degree of the bicanonical system, on the other hand, give relative invariants of the surface. But it is clear that these characters can be expressed in terms of the (relative) linear genus $p^{(1)}$.

Indeed, if we denote by $|K|$ the virtual canonical system of genus $p^{(1)}$ and degree $p^{(2)}=p^{(1)}-1$, the genus of the bicanonical system $|2K|$ is given by
\[ 2p^{(1)}+p^{(2)}-1=3p^{(1)}-2, \]
and its degree is
\[ 4p^{(2)}=4(p^{(1)}-1). \]

Similarly, the $i$-canonical system of the surface $F$, whether or not the pluricanonical systems of lower order have effective existence, will give us an absolute invariant, the $i$-genus $P_i$, that is, the number of linearly independent $i$-canonical curves, and relative invariants expressing its genus and degree. But these depend on the linear genus $p^{(1)}$ of the surface; to be precise, the genus of the $i$-canonical system is
\[ \frac{i(i+1)}{2}(p^{(1)}-1)+1, \]
and its degree is
\[ i^2(p^{(1)}-1). \]

\leavevmode \Pg{62}The considerations of the preceding section about exceptional curves on a surface of genus $p>0$ now extend to surfaces of genus $p=0$ whose bigenus is $P>0$, or, in general, that have a $P_i>0$. Indeed, the effective existence of bicanonical or $i$-canonical curves of $|iK|=|K_i|$ always implies that a curve of genus $\pi$ and degree $n$ with $n>2\pi-2$ must split off as a fixed part from the $K_i$. In particular, exceptional curves of the first kind will occur as fixed parts of the $K_i$, each counted in general $i$ times. And as in the case $p>0$, the only exceptional curves the surface can have are of the first kind, disconnected from one another. We shall not stop to discuss composite exceptional curves in particular, since they give rise to no new observations.

Let us point out only that, as a consequence of what we have said for surfaces with a plurigenus $P_i>0$ (even when $p=0$), the \textit{absolute linear genus} will always be defined; it is, moreover, $p^{(1)}+\sigma$, where $p^{(1)}$ denotes the relative linear genus and $\sigma$ the number of exceptional curves. Besides, a surface with $p=0$ and some nonzero plurigenus can be transformed into another with no exceptional curves, and the linear genus of this latter surface will give us precisely the absolute linear genus.

\Sec{sec.II.9}{9}{Historical note.}{Historical note}

The genus of an algebraic surface $F$ was first encountered by \textsc{A. Clebsch}\Note{1}{s041L-1}{\textit{\Lang{french}{Comptes-rendus de l'Académie des Sciences de Paris}}, 1868.} as the ``number of double integrals of the first kind (that is, everywhere finite) belonging to $F$''. If we suppose that $F$ is of order $n$ in ordinary space, the algebraic integrands of the first kind are formed from the adjoint surfaces $\varphi_{n-4}$, of order $n-4$, just as the integrands of the first kind for a plane curve of order $n$ are formed from the adjoint curves of order $n-3$. It thus appears that these $\varphi$, or rather the (canonical) curves in which they meet $F$ outside the double curve, have a character invariant under birational transformations of the surface. The first algebraic proof of their invariance was given by \textsc{M. Noether}\Note{2}{s041L-2}{\textit{\Lang{ngerman}{Zur Theorie des eindeutigen Entsprechens algebraischer Gebilde.}} Math. Annalen, vol.~2 (1869), vol.~8 (1874).}. Then \textsc{Noether} himself pointed out that the canonical system $|K|$ gives, besides the genus $p$ (the dimension increased by one), a second invariant character of the surface, namely the genus of the $K$, or linear genus $p^{(1)}$, defined at least for $p>0$, and called by him ``Kurvengeschlecht'' as opposed \Pg{63}to ``Flächengeschlecht''. As for the degree $p^{(2)}$ of the canonical system, he saw that it is expressed in terms of $p^{(1)}$ by the formula
\[ p^{(2)}=p^{(1)}-1, \]
a consequence of the fundamental property of the $K$ that they cut out, on the generic curve of a linear system $|C|$, groups residual to the characteristic series. This formula, which \textsc{Noether} thought was always valid for the effective characters, in fact holds without exception for the virtual characters defined by \textsc{Enriques}.

\textsc{F. Enriques}, taking up again after twenty years the general study of algebraic surfaces from the point of view of birational transformations\Note{1}{s041R-1}{\textit{\Lang{italian}{Ricerche di geometria sulle superficie algebriche.}} Memorie della R. Accademia delle Scienze di Torino, 1893.}, sets out first to see how far the fundamental property of the canonical curves $K$, assumed to hold for a particular system $|C|$, serves to characterize these $K$. It does indeed characterize them (with one exception) if $|C|$ is an irreducible linear system at least $\infty^2$, free of proper fundamental curves (which lower the genus of the residual curves). From this the author draws a geometric proof of the invariance of the $K$ under birational transformations, by breaking down a birational transformation of the surface into successive transformations, each of which preserves the plane sections of a star. These and other topics treated in the ``Ricerche'' just cited (which we shall have occasion to recall later) are taken up again by \textsc{F. Enriques} in the ``\textit{\Lang{italian}{Introduzione alla Geometria sopra le superficie algebriche}}'' of 1896\Note{2}{s041R-2}{Memorie della Società Italiana delle Scienze (detta dei XL), series III, vol.~X, 1896.}. As for the canonical system $|K|$, the most important point is the extension of the invariance theorem to the case $p_g=0$, where $|K|$ no longer has effective existence. Already in the ``Ricerche'' the author had considered the system $|C'|$ \textit{adjoint} to a system $|C|$, which---for $p>0$---appears as the sum $|C'| = |C+K|$. He now studies this system more deeply, independently of the existence of $|K|$ (that is, for $p=0$). The curves $C'$ adjoint to $|C|$ on a surface $F$ (like the curves of order $n-3$ adjoint to a plane curve of order $n$) cut out canonical groups on a generic $C$. But this property alone does not characterize them if $|C|$ has proper fundamental curves. Nevertheless, they can be defined in every case so that the following functional condition is satisfied for any two linear systems (free of base points):
\[ |C+D'|=|C'+D|. \]

\leavevmode \Pg{64}This \textit{fundamental property of adjunction} contains within it, for $p>0$, the invariance of the canonical system:
\[ |K|=|C'-C|=|D'-D|, \]
and is a generalization of that same invariance theorem, which still has meaning even when $|K|$, defined as a difference (and therefore a priori as \textit{virtual}), has no effective existence. \textsc{Enriques} brings out this meaning in several ways:

1) The fundamental relation between adjoint systems gives a unique definition of the \textit{virtual characters} of the canonical system, $p^{(1)}$ and $p^{(2)}$, independently of its existence; and, as we have said, they are related by
\[ p^{(2)}=p^{(1)}-1. \]

2) It may happen that, although $|C|$ is not contained in $|C'|$, its double or a multiple $|sC|$ is contained in $|sC'|$; this means that \textit{a virtual canonical curve, which has no effective existence, can give rise to a multiple system that actually exists.}

We have already mentioned examples illustrating this possibility. We shall see later how useful the new characters can be, particularly in problems of classification. They depend on the dimensions of the multiple systems of the canonical system and are the \textit{bigenus} and the \textit{plurigenera}.

The theory of invariants sketched in this way by \textsc{Enriques} was to take a notable step forward in method with an idea that occurred to the same author a few years later\Note{1}{s042L-1}{Presented in a course of lectures at the University of Bologna in 1897--98. Cf. the \textit{Programma} published in the Bollettino di bibliografia e storia delle Matematiche, no.~13 (1899). \NP{} For surfaces cf.~\textit{\Lang{italian}{Intorno ai fondamenti della geometria sopra le superficie algebriche.}} Atti Accademia di Torino, 37, p.~19 (1901).}: to define the adjoint systems and the canonical system simply by means of the Jacobians. The idea is so simple, so easy to carry out, and so wide in scope for the theory of varieties of any number of dimensions, that to some people (and not only to mathematicians who went through \textsc{Enriques}'s school) it may have seemed to belong to the common stock of geometers, something one would expect to have been known for a long time, at least for curves. But anyone who rereads the 1894 accounts of the geometry on a curve by \textsc{C. Segre} and \textsc{E. Bertini}\Note{2}{s042L-2}{\textsc{C. Segre}, \textit{\Lang{italian}{Introduzione alla Geometria sopra un ente algebrico semplicemente infinito.}} Ann. di Mat., series II, vol.~22. \NP{} \textsc{E. Bertini}, \textit{\Lang{italian}{La geometria delle serie lineari sopra una curva piana secondo il metodo algebrico.}} Annali di Matematica, ser.~II, vol.~22.} will in fact find no other \Pg{65}proof of the invariance of the canonical series on a curve than that of \textsc{Brill} and \textsc{Noether}, tied to the \textsc{Riemann--Roch} theorem, according to which this series is the only $g_{2p-2}^{p-1}$ belonging to a curve of genus $p$\Note{1}{s042R-1}{Cf.~\textsc{C. Segre}, loc. cit., no.~75; \textsc{Bertini}, loc. cit., no.~21 \textit{b}) and \textit{g}).}. And if this were not so, if the definition of the canonical series and the proof of its invariance based on the property of the Jacobian series of the $g_n$ had been known at the time, the more laborious development of the theory of canonical curves of a surface given by \textsc{Enriques} in the ``Ricerche'' of 1893 and the ``Introduzione'' of 1896 would indeed be incomprehensible.

Let us add that the idea of Jacobian systems can be carried out in different ways and thus gives rise to certain variants in other authors' expositions.

The form adopted here, which in fact does not differ much from the one in the ``Fondamenti'', corresponds to the development of the theory of curves set out in the ``Lezioni'' of \textsc{Enriques--Chisini}\Note{2}{s042R-2}{Vol.~III. See also, for the analytic treatment: \textsc{F. Enriques}, \textit{\Lang{italian}{Sul teorema d'invarianza della serie canonica $g_{2p-2}^{p-1}$ ecc.}} Memorie R. Accademia di Bologna, 1914.} and---if we are not mistaken---achieves the greatest possible simplicity.

\Opens{67}\Chapter{7}{III}{Adjoint surfaces}{Adjoint surfaces}

We have seen that on a surface $F$ the curves $C'$ adjoint to an irreducible linear system $|C|$ cut out canonical groups on its curves. We now want to see whether, and how far, this property characterizes the curves $C'$. The question is connected with another of a projective nature: how the curves adjoint to the system of plane sections $C$ are cut out on the surface $F$, taken in ordinary space, by certain surfaces that we will call \textit{adjoint} to it, required to pass $i-1$ times through every $i$-fold curve of $F$ and to behave suitably at the isolated multiple points of $F$.

\Sec{sec.III.1}{1}{Surfaces of order $n-3$ adjoint to a surface of order $n$ without proper multiple points.}{Surfaces of order n-3 adjoint to a surface of order n without proper multiple points}

Consider a surface $F$ of some order $n$ in ordinary space, and denote its plane sections by $C$. There may be two kinds of singularities on $F$:

1) one or more multiple curves, for example a double curve corresponding, on a transform of $F$, to a locus of pairs of points neutral for the transform of the linear system $|C|$, or an $i$-fold curve corresponding to a locus of neutral groups of $i$ points, etc.;

2) some particularly noteworthy multiple points, either isolated points or points of the multiple curve whose singularity does not arise from that curve passing through them.

As for the multiple curve, to keep the discussion simple we will as a rule speak of ordinary multiple curves, and sometimes of a nodal curve as well. But it will be easy to see that what we say applies equally to any curve of nonordinary singularity, provided we take account of the infinitely near multiple curves that define it.

\leavevmode \Pg{68}As for the noteworthy point singularities that we need to take into account in this chapter, we will make the distinction precise by using the following criterion: a multiple point $O$ of $F$ will be called \textit{improper} if a plane section through $O$ has the same genus as the sections by planes that do not pass through $O$. A \textit{proper multiple point}, on the other hand, is a singular point of $F$ that \textit{lowers the genus of the plane sections.}

If we pass to a transform of $F$ on which the multiple curve corresponds to a locus of groups of points neutral for $|C|$, then an improper multiple point $O$ of $F$ will in general correspond to a \textit{neutral} group $G$ of points (imposing only one condition on the $C$ required to contain them). Thus, for example, a point triple for both the surface $F$ and its double curve corresponds in general to a neutral triple of points; a point that is $(i+1)$-fold for both $F$ and one of its $i$-fold curves corresponds to a neutral group of $i+1$ points, etc.

Under a transformation of $F$, however, the point $O$ may give rise to a curve $\theta$ fundamental for the system $|C|$, which may in general be made up of as many disconnected exceptional parts as there are points in the group $G$ discussed above. Notice that what characterizes this makeup of $\theta$ is precisely that it is an \textit{improper fundamental curve}, one that does not lower the genus of the $C$. Indeed, this property implies that each connected part of $\theta$ has genus zero and has just one point in common with a residual curve with respect to $|C|$ (or a multiple of it), and this characterizes that part as an exceptional curve. \NP{} With this in mind, take a surface $F$ that \textit{is not ruled}, whose plane sections $C$ have order $n$ and genus $\pi>1$, and on $F$ a curve $L$ that cuts out canonical groups on the $C$. In a generic plane the group of points cut out by $L$ will lie on a curve $\varphi_{n-3}$ of order $n-3$ adjoint to the plane section $C$ of $F$, and will form the complete intersection with that section away from the multiple points (where an $i$-fold point of $C$ absorbs $i(i-1)$ intersections). The $C$ cannot meet $\varphi_{n-3}$ anywhere else off $L$ unless it is reducible.

Take a generic line $a$ in space and, in each plane through it, the $\varphi_{n-3}$ adjoint to the plane section, determined by the group of points where $L$ meets the plane. As the plane varies through $a$, the $\varphi_{n-3}$ will trace out a surface $\Phi$ passing $i-1$ times through every $i$-fold curve of $F$\Note{1}{s044L-1}{The assertion can be checked analytically by reducing it to the case of a surface traced out by translating a plane curve with an $s$-fold point ($s=i-1$) in the direction normal to its plane. There it is obvious that the $s$-fold point traces out an $s$-fold line.}, which we may suppose a priori to be of order $n-3+h$, with the line $a$ as an $h$-fold line. \NP{}\leavevmode \Pg{69}Now if $h>0$, the total intersection of $F$ with $\Phi$ must contain the points common to $a$ and $F$, which lie off $L$ (and off the multiple curve). If $A$ is one of these points, there will be at least one plane tangent to $\Phi$ at $A$ whose section of $F$ is met by the adjoint $\varphi_{n-3}$ at $A$, outside the canonical group on $L$; that section therefore turns out to be reducible. But by the well-known \textsc{Kronecker--Castelnuovo} theorem\Note{1}{s044R-1}{Cf.~\textsc{Enriques--Conforto}, op. cit., Book~II, Chapter~II, \S~7, p.~273.}, $F$, then having $\infty^2$ reducible plane sections, would have to be a \textsc{Steiner} surface with plane sections of genus zero, contrary to our hypotheses. We conclude that the curves $L$ cutting out canonical groups on the plane sections $C$ are the intersections of $F$, away from the multiple curve, with adjoint surfaces $\Phi_{n-3}$ of order $n-3$. The curves $C'$ adjoint to $|C|$ must therefore occur (wholly or in part) in the system $|L|$. Now the $C'$ and the $L$ are curves of the same order $2\pi-2$, that is, they have the same number of intersections with the $C$, and so can differ only by fundamental curves of $|C|$. This means that the system $|C'|$ (if it is smaller than $|L|$) must be derived from $|L|$ by imposing some base point that falls at a multiple point $O$ of $F$. But the $C'$ are not required to have any base point at an improper multiple point $O$, because even the adjoints to the plane sections $C$ through $O$, which still have genus $\pi$, meet those sections in $2\pi-2$ points (at least virtually) away from $O$.

We can make this clearer by passing to a transform of $F$ on which the point $O$ corresponds to a neutral group of simple points, $G$. Here the system $|C'_1|$ adjoint to $|C_1|$ (which is derived from $|C|$ by imposing simple points) is no different from $|C'|$. We can therefore state the theorem:

\textit{On a surface $F$ of order $n$ in ordinary space that is not ruled and has no proper multiple points, the curves adjoint to the plane sections $C$ are characterized by the property of cutting out canonical groups on those $C$. The complete system of these adjoints is cut out on $F$ by the surfaces $\Phi_{n-3}$ of order $n-3$ (adjoint to it) passing $i-1$ times through every $i$-fold curve of $F$.}

\Sec{sec.III.2}{2}{Adjoint surfaces of any order.}{Adjoint surfaces of any order}

This result extends to curves $L$ that cut out on the plane sections $C$ of $F$ groups belonging to the sum or difference of the canonical series and a multiple, by any integer $r$, of the characteristic series. Under the same conditions as before ($F$ is not ruled and has no proper multiple points), the $L$ are cut out on $F$ (away from the multiple curve) by surfaces $\Phi_{n-3+r}$ of order $n-3+r$ adjoint \Pg{70}to it. First let $r>0$. We need only repeat the preceding argument, with one point to watch: when $r\geq3$, infinitely many curves $\varphi_{n-3+r}$ adjoint to the section $C$ of a plane through the line $a$ pass through the group $\varphi$ cut out by $L$ on that plane. They form a linear system of dimension $\dfrac{(r-1)(r-2)}{2}$, and we should single out one of these curves by prescribing, for example, a suitable number of its points on $a$ and then a certain number of tangents and osculating curves. If instead $r<0$, add to $L$ the curve $H$ cut out on $F$ by a generic surface $\Psi$ of order $|r|$. The curve $L+H$ then cuts out groups of the canonical series on the plane sections of $F$, so there is a $\Phi_{n-3}$ adjoint to $F$ that passes through it. But this $\Phi_{n-3}$, having in common with $\Psi$ the curve $H$ of order $|r|n > |r|(n-3)$, breaks up into $\Psi$ itself and a $\Phi_{n-3+r}$ still adjoint to $F$ and passing through $L$. \NP{} In particular, it follows that:

\textit{On a surface of order $n$ in ordinary space that is not ruled and has no proper multiple points, the surfaces $\Phi_{n-4}$ passing $i-1$ times through every $i$-fold curve of $F$} (that is, \textit{adjoint} to it) \textit{cut out the complete system $|K|$ of canonical curves} (\textit{impure}), as we announced in Chapter~II, \S~4. \textit{More generally, the $\Phi_{n-4+r}$ with $r>0$ cut out on $F$ the whole system adjoint to the $r$-fold system of plane sections, the latter as a rule being cut out only in part by the system of all surfaces of order $r$.}

\textit{Moreover, this system $|(rC)'|=|C'+(r-1)C|=|K+rC|$ is characterized by the property that its curves cut out on the plane sections $C$ of $F$ groups belonging to the sum of the canonical series and the $(r-1)$-fold\Sic{31} characteristic series.}

\Sec{sec.III.3}{3}{Ruled surfaces.}{Ruled surfaces}

The preceding theorem was proved under two restrictive hypotheses:

1) that $F$ is neither ruled nor a Steiner surface, and

2) that it has no proper multiple points.

We can see at once that the restriction that the surface not be ruled really is essential. If $F$ is a \textit{ruled surface of order $n$ and genus $\pi>0$} (which for simplicity we will assume has only a double curve), \textit{there are no curves $C'$ adjoint to the plane sections $C$, nor any adjoint surfaces $\Phi_{n-3}$, but there are groups of $2\pi-2$ generators cutting out canonical groups on the $C$.}

Indeed, on introducing the virtual canonical system $|K|$, we can write
\[ |C'|=|C+K|; \]
\Pg{71}the $C$ meet each generator once, and the $K$ meet them in $-2$ points\Note{1}{s045R-1}{The curves of the system $|2C+K|$ break up into $2\pi-2+n$ generators and meet them in zero points; the curves $K$ therefore meet the generators in $-2$ points.}, so the $C'$ would have to meet the generators in
\[ 1-2=-1 \]
points. They would therefore have to contain them, which is absurd.

On the other hand, we can also see that there can be no surfaces $\Phi_{n-3}$ of order $n-3$ passing through the double curve of $F$, since this curve meets the generators in $n-2$ points.

We can add that on the ruled surface $F$ there are also groups of $2\pi-2+(r-1)n$ generators cutting out on the plane sections $C$ groups of the series that is the sum of the canonical series and the $(r-1)$-fold\Sic{32} characteristic series. But except when $r=2$, these groups are not curves adjoint to $|rC|$ and are not intersections with adjoint surfaces $\Phi_{n-4+r}$, since the curves of $|(rC)'|$ must meet the generators of $F$ in $r-2$ points (not in zero points).

In contrast, for $r\geq2$, \textit{the surfaces $\Phi_{n-4+r}$ passing through the double curve cut out on the ruled surface curves adjoint to the $r$-fold system of plane sections.} To prove this, observe that these curves must cut out canonical groups on the curves of $|rC|$, at least on those cut out on $F$ by general surfaces of order $r$, $\Phi_r$. Indeed, on a $\Phi_r$ the curves cut out by the $\Phi_{n-4+r}=\Phi_{r+n-4}$ are adjoint to those cut out by $F$.

As for the fact that the \textit{system cut out on the ruled surface $F$ by the $\Phi_{n-4+r}$ is always complete}, we will prove it later, when we learn how to find its dimension.

\Sec{sec.III.4}{4}{The characteristic property of the canonical curves and of the curves adjoint to a linear system.}{The characteristic property of the canonical curves and of the curves adjoint to a linear system}

To state our results in invariant form, we must start with a surface $F$ and an irreducible linear system $|C|$ on it, and characterize the canonical curves and the curves adjoint to the $C$ in terms of $|C|$. But before giving the statement, we should get rid of an unnecessary restriction. We have assumed, in fact, that the system $|C|$ is not only irreducible but also \textit{simple of dimension $r\geq3$}, so that $\infty^3 C$ can appear as the plane sections of a transform of the surface.

We can dispense with this restriction.

If $|C|$ is (or contains) a net of irreducible curves of genus \Pg{72}$\pi$ and degree $n$, we can suppose that this net is cut out on a surface $F$ of order $m>n$ by the planes of a star centered at an $s$-fold point $O$ $(m=n+s)$. \NP{} Starting with a curve $L$ that cuts out canonical groups on the $C$, and using a pencil of planes whose axis $a$ passes through $O$, we will then construct, as before, an adjoint surface $\Phi_{m-3}$ that cuts out $L$ on $F$. It will pass $i-1$ times through every $i$-fold curve of $F$ and have multiplicity $s-1$ at the $s$-fold point $O$; it will follow that $L=C'$. \NP{} But this construction is possible under two hypotheses:

1) that there are not $\infty^1$ reducible plane sections through $O$;

2) that $F$ has no proper multiple points (even infinitely near $O$) or multiple lines through $O$, which might have lower multiplicity on the $\Phi_{m-3}$ we have constructed.

From the invariant point of view, the two restrictions can be combined into one: the net of the $C$ must not contain $\infty^1$ reducible curves. Indeed, the presence of a fundamental curve for a linear system $\infty^r|C|$ means that $\infty^{r-1}$ reducible curves belong to it.

With that understood, we can state the following theorem:

\textit{If an irreducible linear system $|C|$ of dimension $r>1$ is given on a surface $F$, and it does not contain $\infty^{r-1}$ reducible curves, then the curves $C'$ adjoint to it are characterized by the property of cutting out canonical groups on the $C$. And the canonical curves of $F$ are defined by the property of cutting out on the $C$ groups residual to the characteristic series.}

The curves adjoint to a multiple of $|C|$ can also be defined by the groups they cut out on the $C$. This is clear without dwelling on it.

\Sec{sec.III.5}{5}{Isolated multiple points.}{Isolated multiple points}

Let us return to the projective study of the plane sections of a surface in ordinary space.

We want to see how far our results extend to the case where the surface $F$ has proper multiple points that lower the genus of the sections through them. For simplicity it will be enough to consider the curves $C'$ adjoint to the system of plane sections $C$. The question, then, is how far these curves are characterized by the simple property of cutting out canonical groups on the plane sections $C$ of $F$. On the surface $F$ of order $n$, viewed projectively, a curve $L$ that meets the $C$ in canonical groups is still, as we saw before, the intersection with a $\Phi_{n-3}$ of order $n-3$ passing $i-1$ times through \Pg{73}every $i$-fold curve of $F$. But the system $|L|$ need not coincide with $|C'|$, even though it contains the latter in part. In any case we will have $|L|=|C'+\theta|$, where $\theta$ denotes a curve or a collection of proper fundamental curves of $|C|$. In projective terms, the $\Phi_{n-3}$ that cut out the $C'$ will differ from the $\Phi_{n-3}$ that cut out the $L$ (which are required only to pass $i-1$ times through every $i$-fold curve of $F$) in that they must also pass through certain multiple points of $F$.

To see how this works, suppose that $F$ has an \textit{isolated} $s$-fold point, that is, one off the multiple curve. Consider the planes in space that pass through a point $P$. Their sections form a net in $|C|$, and from the projective point of view the Jacobian curve of the net is cut out by the polar surface of $P$, of order $n-1$, which in general passes $i-1$ times through every $i$-fold curve of $F$ and similarly has multiplicity $s-1$ at the $s$-fold point $O$. But notice that the neighborhood of the $s$-fold point $O$ corresponds (on a transform of the surface) to a curve $\theta$ fundamental for $|C|$, which is part of the Jacobian curve $C_j$ (in general counted once)\Note{1}{s046R-1}{By hypothesis $\theta$ has no variable intersections with the $C$. Take a generic point $A$ on $\theta$. The $C$ required to pass through $A$ break up into $\theta$ and the residual curves $C_1$ of a pencil. Among these there is a $C_1$ through $A$ which, together with $\theta$, makes up a curve of the net that has a double point at $A$.}. To get a whole Jacobian curve we must therefore add the neighborhood of $O$ to the intersection with this polar, so the system $|C_j|$ is in fact cut out by surfaces of order $n-1$ passing $i-1$ times through every $i$-fold curve of the surface $F$ and with multiplicity $s-2$ at the $s$-fold point $O$. It follows that \textit{the curves $C'$ adjoint to the plane sections will be cut out by the surfaces $\Phi_{n-3}$ required to pass $i-1$ times through every $i$-fold curve of $F$ and $s-2$ times through the isolated $s$-fold point.}

The same argument can be repeated for a proper $s$-fold point on the multiple curve of $F$: the $s$-fold point is (in general and at least) an $(s-2)$-fold point of the surfaces that cut out on $F$ the adjoints $C'$ to the plane sections.

\Sec{sec.III.6}{6}{Adjoints and subadjoints.}{Adjoints and subadjoints}

The preceding analysis, for a surface $F$ with proper multiple points, leads us to distinguish two classes of surfaces associated with it:

1) surfaces required to pass $i-1$ times through every $i$-fold curve of $F$, and

2) surfaces that, besides passing $i-1$ times through every $i$-fold curve of $F$, must also satisfy particular conditions on how they pass \Pg{74}through its proper multiple points, so that (at an arbitrarily high order) they cut out curves adjoint to a multiple of the plane sections.

Reserving the name \textit{adjoint surfaces} for the latter, we will call the former \textit{subadjoint surfaces}, and so \textit{curves subadjoint} to the plane sections $C$ will mean the curves defined by cutting out canonical groups on the $C$. We can then ask, for each particular kind of proper multiple point, what further conditions it imposes on the subadjoint surfaces if they are to become adjoints. Here we should note that the conditions at a multiple point on adjoints of a given order may turn out to depend in part on the other conditions imposed by the multiple curves or by other multiple points. But we can assume for now (and will see more precisely later) that this does not happen for surfaces of sufficiently high order. In any case, if we count these conditions without taking account of the possible dependencies just mentioned, we will get a number that is always the same\Note{1}{s047L-1}{When we require surfaces $\varphi$ of sufficiently high order to have a given point singularity $O$, we are led to impose a certain multiplicity on the $\varphi$ at $O$ and at a finite number of points infinitely near $O$ in its successive neighborhoods. As a consequence the $\varphi$ may acquire the assigned multiplicities along infinitesimal curves in those neighborhoods. Thus the number of conditions imposed on the $\varphi$ will be independent of their order.} for adjoint surfaces of any order. If it does in fact correspond to the number of adjoint $\Phi_{n-4}$ of order $n-4$, it will express the \textit{decrease in the genus} of $F$ caused by this multiple point. In any event, when we say that the multiple point lowers the genus of the surface by so much, we will mean the \textit{virtual decrease} in that genus. We will see what this means later, when we recognize that the virtual expression for the genus gives another invariant character of the surface (its \textit{arithmetic genus}), which can turn out to be less than the (\textit{geometric}) genus introduced earlier.

In the language we have introduced, we will say that:

\textit{A proper $s$-fold point $O$ of the surface $F$} (whether or not it lies on the multiple curve) \textit{is} (in general and at least) \textit{an $(s-2)$-fold point of the adjoint surfaces.}

In the simplest case, where $O$ is isolated and has a tangent cone of genus $\dfrac{(s-1)(s-2)}{2}$, the multiplicity of $O$ on the adjoint surfaces is precisely $s-2$, while the subadjoints are under no condition to pass through it. We can therefore say that it imposes a priori \Pg{75}$\dfrac{s(s-1)(s-2)}{6}$ linear conditions on the adjoint surfaces of order $n-4$, and thus \textit{lowers the genus} by $\dfrac{s(s-1)(s-2)}{6}$.

In particular, a \textit{conical double point does not affect the genus} of the surface.

\textit{Examples.} -- The nonsingular surface $F_4$ of the fourth order has (surface) genus $p=1$, having \textit{one} canonical curve of order zero, cut out by the adjoint surface of order $n-4=0$. If $F_4$ acquires a triple point, its genus drops by 1 and so becomes $p=0$, in agreement with the fact that $F_4$ with a triple point is rational.

The $F_4$ with a conical double point still has genus 1 and is therefore certainly not rational. But there are rational surfaces of the fourth order with a (single) double point\Note{1}{s047R-1}{Surfaces determined by \textsc{M. Noether}. Cf.~\textsc{Enriques--Conforto}, op. cit., Book~I, Chapter~VIII.}: the first type is the $F_4$ with a tacnode. This example already shows that ``double points of a special kind (among those whose tangent cone reduces to a double plane) can lower the genus of the surface'': a reason to look more closely.

The nonsingular surface $F_5$ of the fifth order $(n=5)$ has genus $p=4$, having $\infty^3$ canonical curves, namely the sections by the planes in space (adjoint to $F_5$). If $F_5$ acquires a quadruple point $(s=4)$, its genus drops by $\dfrac{s(s-1)(s-2)}{6}=4$, in agreement with the fact that it becomes rational.

The $F_5$ with a double line $a$ has genus $p=2$. Its canonical curves are the $\infty^1$ cubics cut out by the (adjoint) planes through $a$. If it acquires a triple point $O$ off $a$, its genus drops to 1. In this case there is \textit{one} adjoint plane, namely the plane $Oa$, which cuts out on $F_5$ the \textit{impure canonical curve} made up of \textit{three lines} through $O$. These lines are \textit{exceptional} for $F_5$. Indeed, one can see that the quadrics through $O$ and $a$ cut out on $F_5$ a linear system $|C|$ of genus 5 and degree 8, by means of which $F_5$ is transformed into an $F_8$ in $S_5$ containing a plane cubic $C_3$, the image of $O$, while the three lines of the impure canonical curve are transformed into three collinear points of $C_3$ that are simple points of the surface $F_8$: projecting $F_8$ from the line containing these three points of $C_3$ gives us back $F_5$. Since the hyperplane sections of $F_8$ are canonical curves of genus 5 in $S_4$, their system is its own adjoint, and this verifies that the genus of the surface is 1.

\Opens{76}%
\Sec{sec.III.7}{7}{Multiple points of the first kind.}{Multiple points of the first kind}

To look more closely at the conditions that a singular point of $F$ imposes on the adjoint surfaces, we should first distinguish \textit{multiple points of the first kind} from those of higher kind. We will call a singular point $O$ of $F$, which we assume lowers the genus of the plane sections $C$, a point ``of the first kind'' if no other multiple point infinitely near it lowers the genus of the $C$ through $O$. On a suitable transform of $F$, the point $O$ becomes a curve $\theta$ fundamental for the system $|C|$, and what characterizes $\theta$ as a \textit{fundamental curve of the first kind} is that ``no part of it is a fundamental curve of the residual system $|C-\theta|$''.

The conditions imposed on the \textit{adjoint surfaces $\Phi$ by a multiple point $O$ of the first kind} of $F$ can be stated simply: \textit{the planes through $O$ must cut the $\Phi$ in curves that become adjoint to the sections of $F$ when a line through $O$ is added to them.}

The simplest way to prove this is to use the $\Phi_{n-4}$ of order $n-4$ and suppose that the net of the $C$ cut out on $F$ by planes through $O$ does not contain $\infty^1$ reducible curves. For it is then obvious that the $\Phi_{n-4}$ just described cut out on the $C$ groups residual to the characteristic series, a property that, under our hypotheses, defines the canonical curves. The same argument works for the $\Phi_{n-4+r}$ with $r>0$, even if there are no $\Phi_{n-4}$.

\textit{Examples.} -- Let $F$ be a surface with a \textit{tacnode} $O$, that is, a point $O$ such that the plane sections through it have two infinitely near double points at $O$\Note{1}{s048L-1}{Cf.~\textsc{Enriques--Chisini}, op. cit., Book~IV.}. By the preceding criterion, the sections of the $\Phi_{n-4}$ by planes through $O$, taken together with a line through $O$, must form curves adjoint to the sections of $F$. This implies that \textit{these adjoints must pass simply through the tacnode $O$.} \NP{} If instead we have an \textit{oscnode}, that is, a point $O$ such that the plane sections through it have three infinitely near double points at $O$, we find in the same way that \textit{the adjoints must pass simply through the oscnode and be tangent there to the tangent plane of $F$.}

\textit{Exercise.} -- Let $F_5$ be a surface of the fifth order with a double line $a$ and a tacnode $O$. The adjoints of order $n-4=1$ to this surface reduce to the plane $Oa$, so $p=1$. \Pg{77}The intersection of $F_5$ with the plane $Oa$ (off $a$) will consist of two exceptional curves: a conic and the line $b$, which are tangent to one another at $O$.

These assertions can be checked by transforming $F_5$ into a nonsingular surface $F_4$ of the fourth order containing a line $a'$. This surface (on which the system of plane sections is its own adjoint) has genus $p=1$ and has a canonical curve of order zero. \NP{} To carry out the transformation, use a special quadratic transformation of space of the first kind, defined by the homaloidal system of quadrics that pass through two intersecting lines and are tangent to a given plane at a point on one of them. The base lines will be $a$ and the line $b$ in which the tacnodal plane at $O$ meets the plane $Oa$, and the tacnodal plane at $O$ will be the fixed tangent plane just mentioned. Under this transformation the surface $F_5$ will become a surface $F_4$ of the fourth order, and the quartic that the tacnodal plane cuts out on $F_5$ apart from the line $b$ will become a line $a'$ of $F_4$. The exceptional conic of $F_5$ will become a point $O'$ of $F_4$ and the exceptional line $b$ a point $B$. The transforms of the plane sections of $F_5$ will be curves $C_7$ of order 7, the remaining intersections of $F_4$ with the quadrics through $a'$, with a double base point at $O'$ and a simple base point at $B$.

Conversely, if we take an arbitrary surface $F_4$ containing a line $a'$, and a generic point $O'$ on $F_4$ (lying on a cubic $K$ cut out by a plane through $a'$), we can transform $F_4$ into an $F_5$ with a double line and a tacnode. For this it is useful to take the homaloidal system of quadrics that pass through $a'$ and through the line $b'$ tangent at $O'$ to the cubic $K$, and are tangent at $O'$ to $F_4$. Here we must observe that imposing a double point $O'$ on the curves $C_7\Sic{33}$ that are the partial intersections with the quadrics through the line $a'$ also imposes a simple base point at the tangential of $O'$ on $K$. Thus the complete system of the $C_7\Sic{34}$ without base points, which has genus 6, dimension 6, and degree 10, gives rise to a superabundant system with a double base point and a simple one, of genus 5, degree 5, and dimension 3.

\Sec{sec.III.8}{8}{Double planes.}{Double planes}

Let us make a short digression to look at a noteworthy family of surfaces that the preceding considerations help to explain. Consider the surface $F$ defined by the equation $z^2=f(xy)$, where $f$ is a curve of even order $2n$. By projection from the point at infinity $O$ of the $z$ axis, $F$ is represented on \textit{the double plane with branch curve $f$.} An arbitrary $f$ of even order, considered up to birational transformations of the plane, \Pg{78}defines a class of surfaces to which $F$ belongs. If $f$ is of odd order, we add the line at infinity of the plane as a branch curve\Note{1}{s049L-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}, Book~V, \S~12, vol.~III, p.~90.}.

The surface $F$ has order $2n$ and, if $f$ is nonsingular, has only one proper multiple point, at $O$. To analyze this singularity, we need only analyze the singularity at the point at infinity of the $z$ axis on the hyperelliptic curve cut out by a plane parallel to that axis, for example on the hyperelliptic curve $z^2=f(x)$, with $f$ of order $2n$. We know\Note{2}{s049L-2}{Cf.~\textsc{Enriques--Chisini}, op. cit., Book~V, \S~12 note, vol.~III, p.~93.} that this curve has a $(2n-2)$-fold point at $O$, with $n-1$ double points infinitely near and proximate to it on a branch of order $n-1$ tangent to the line at infinity of the plane.

The surface $F$ therefore has a $(2n-2)$-fold singular point at $O$, defined by the property that every plane section through it must have $n-1$ double points proximate to $O$.

With this in mind, consider the surfaces of order $2n-4$ adjoint to $F$. These are cones (or, more properly, cylinders) with vertex $O$, since adding a plane makes them cut out curves adjoint to the sections of $F$. But these cones are also required to contain the double points of $F$ near $O$, so the plane at infinity splits off from them counted $n-1$ times. We conclude that the surfaces of order $2n-4$ adjoint to $z^2=f(xy)$ consist of the plane at infinity counted $n-1$ times and cones of order $n-3$ with vertex $O$. \textit{The plane at infinity meets $F$ in $2n$ exceptional lines. The canonical curves of the double plane with a general branch curve of order $2n$ are represented on it by curves $C_{n-3}$ of order $n-3$. The genus of the double plane is}
\[ p=\frac{n(n-3)}{2}+1=\frac{(n-1)(n-2)}{2}. \]

Now notice that a quadruple point of the branch curve $f$ is a tacnode of the surface $z^2=f(xy)$, with $z=0$ as its tacnodal plane, where the lines through the origin have four intersections with the surface. We deduce that \textit{a quadruple point of the branch curve lowers the genus of the double plane by 1.}

Likewise a sextuple point of the branch curve gives rise to an oscnode of $F$ and is therefore a double point for the canonical $C_{n-3}$. In general, a \textit{$2i$-fold point of the branch curve is an $(i-1)$-fold point for the canonical $C_{n-3}$ and so lowers the genus of the double plane by $\dfrac{i(i-1)}{2}$.}

\leavevmode \Pg{79}A multiple point $A$ of $f$, \textit{of odd order $2i+1$}, must in general \textit{be counted as being of order $2i$}, since birational transformations of the plane with a fundamental point at $A\Sic{35}$ turn the neighborhood of this point into a curve that forms part of the transform of the branch curve. But for the same reason a multiple point of $f$ of odd order $2s+1$ that lies infinitely near $A$ must be counted as $(2s+2)$-fold. Thus, in particular, if there are two infinitely near multiple points $A$ and $A_1$ of the same odd order $2i+1$, the canonical $C_{n-3}$ must pass $i$ times through $A$ (instead of $i-1$) and $i-1$ times through $A_1$. The first example occurs for $i=1$: \textit{the singularity $[3,3]$, defined in this way, lowers the genus of the double plane by 1}, just as a quadruple point does. In \S~10 we will find this result again by examining the singular double point that corresponds to it on the surface $F$.

\textit{Historical note.} -- The notion of double planes goes back to \textsc{A. Clebsch}, ``\Lang{ngerman}{Ueber den Zusammenhang einer Klasse von Flächenabbildungen mit der Zweitheilung der Abelschen Funktionen}''\Note{1}{s049R-1}{Math. Annalen, vol.~III, 1870\Sic{37}. Cf. also: Crelle's Journal, 63.}, who represented on the single plane the double planes with branch curves of order 2 and 4 (the latter coming, according to \textsc{Geiser}, from a projection of the cubic surface), and those with a sextic branch curve with a quadruple point, which come by projection from a surface of the fourth order with a double line. Then (1878) \textsc{M. Noether}\Note{2}{s049R-2}{\textit{\Lang{ngerman}{Ueber die Einzweideutigen Ebenentransformationen.}} Sitzungsberichte d. Phys-med. Societät zu Erlangen, 10.} systematically investigated all rational double planes, reducing them to three birationally distinct types which, by means of a $(1,2)$ transformation of \textsc{R. De Paolis}, give rise to the types of involutions of \textsc{E. Bertini}. Noether's third type is the double plane with a sextic branch curve with two infinitely near triple points.

Later (1896), when \textsc{Enriques} began to study various classes of nonrational double planes\Note{3}{s049R-3}{In particular in the memoir \textit{\Lang{italian}{Sui piani doppi di genere uno.}} Memorie della Società It. d. Scienze (detta dei XL), 1896. \NP{} The theory of rational double planes and plane involutions of the second order, developed and systematized in the teaching of \textsc{Enriques}, is presented in the \textit{Lezioni} of \textsc{Enriques--Campedelli} (Chapter~5, \S\S~57--63) and in the treatise \textit{Le superficie razionali} by \textsc{Enriques--Conforto} (Book~II, Chapters~IV and V).}, he showed explicitly how to get the images of the canonical and pluricanonical curves on the double plane (cf.~Chapter~III, \S~11 and Chapter~V, \S~7).

\Opens{80}%
\Sec{sec.III.9}{9}{The genus of the fundamental curves and its influence on the adjoints.}{The genus of the fundamental curves and its influence on the adjoints}

Let us return to the multiple points of the first kind of the surface $F$ that correspond to \textit{irreducible fundamental curves} of the system $|C|$ of plane sections. Such a fundamental curve $\theta$ has genus $\varrho$ and degree $-s$ (both virtual); $s$ will denote, as we will see, the multiplicity of the point $O$ on $F$, and $\varrho$ the genus of the tangent cone (simple or multiple) at $O$ (taking account of the tangents to the branches of the double curve through $O$, and treating any other double generators of this cone as virtually nonexistent).

We know that, because of the multiple point $O$, the system $|C'|$ adjoint to the system of plane sections $C$ differs from the subadjoint system $|L|$ by the splitting off of $\theta$ counted a certain number of times. We want to find the number $x$ for which $|L|=|C'+x\theta|$.

To express that $\theta$ is a fundamental curve, with no intersections with the curves of $|C|=|C_1+\theta|$, we write
\[ (\theta C_1)+(\theta\theta)=0, \]
and hence
\[ (\theta C_1)=s: \]
the number $s$, which is necessarily positive, is the number of intersections of $\theta$ with the curves $C_1$ residual to it with respect to $|C|$, that is, in general, the multiplicity of the point $O$ on $F$, as we mentioned before. With this in mind, to find the number $x$ just defined, we can start with $|C'|$ and try to enlarge it by repeatedly adding $\theta$ for as long as we can.

This successive enlargement certainly reaches a limit when the number of intersections of $\theta$ with the curves to which it is to be added becomes zero or negative. Thus we must have:
\[ (\theta C')+x(\theta\theta)\geq 0. \]

Let us write
\[ \begin{aligned} |C|&=|C_1+\theta|,\quad |C'|=|C_1+\theta'|\\ (\theta C')&=(\theta C_1)+(\theta\theta')=s+2\varrho-2; \end{aligned} \]
the preceding inequality becomes
\[ 2\varrho-2-(x-1)s\geq 0, \]
which sets an upper bound on the value of $x$:
\[ x\leq 1+\frac{2\varrho-2}{s}. \]

\leavevmode \Pg{81}From the preceding inequality we see first that if $\varrho=0$, then $x=0$ as well. Thus the irreducible fundamental curves of the first kind and of genus zero of a linear system $|C|$ do not affect the definition of the adjoint curves. Or, in projective terms: \textit{a multiple point of the first kind with an irreducible tangent cone} (simple or multiple) \textit{of (virtual) genus zero does not affect the genus of the surface.}

This class of multiple points includes, first of all, the conical double point discussed earlier, and then a triple point that is simple for the double curve of $F$, etc. If we set $\varrho=1$ in the preceding inequality, we get $x\leq 1$. Here we can always take $x=1$. Indeed, consider an $F$ with a double curve on which there is an $s$-fold point through which $\dfrac{(s-1)(s-2)}{2}-1$ branches of that curve pass. The $s$-fold point $O$ in question corresponds precisely to a fundamental curve of genus $\varrho=1$. Now the tangent cone to $F$ at $O$ is a cone of order $s$ admitting an adjoint cone of order $s-3$. This means that the subadjoint surfaces (of very high order), which must pass through the double curve, will have multiplicity $s-3$ at $O$, whereas the adjoints must have multiplicity $s-2$ there.

Among the multiple points with $\varrho=1$ is also the \textit{tacnode}, where the irreducible curve $\theta$ reduces to the neighborhood of $O$ on the tacnodal plane counted twice. Indeed, $\theta$ is represented here on the double pencil of tangents, with four branch lines corresponding to the cuspidal plane sections through the tacnode. We thus recover the result proved in the preceding section, that the tacnode lowers the genus of the surface by 1.

Similarly, we see that the \textit{oscnode} corresponds to a fundamental curve $\theta$ of genus $\varrho=2$, and here the value of $x$ turns out to be $x=2$, in agreement with what we have seen: the oscnode lowers the genus of the surface by 3.

Now, for an irreducible fundamental curve of the first kind of any genus $\varrho$, we can ask whether the system $|C'|$ can always be enlarged by repeatedly adding $\theta$ as long as $x$ satisfies the preceding inequality, as it can in the case of an isolated multiple point. The answer is no: the upper bound on $x$ is not always a maximum that is actually attained. One example is enough to see this. Suppose that $F$ has a double curve with six branches through a sextuple point $O$, whose tangent cone will therefore have genus $\varrho=4$. In general the tangents to these branches will not lie on a quadric cone, so a surface subadjoint to $F$ must have multiplicity 3 at $O$, with a tangent cone of the third order there adjoint to the tangent cone \Pg{82}of $F$. The point $O$ will have multiplicity $4$ on the adjoint surfaces, so the system adjoint to the plane sections is derived from the larger subadjoint system by splitting off just one curve $\theta$ corresponding to the neighborhood of $O$. The value $1$ is less than the bound on $x$ given by the preceding inequality:
\[ 6-(x-1)6\geq 0, \]
which gives as the maximum value of $x$, $x=2$.

\Sec{sec.III.10}{10}{Point singularities of higher kind.}{Point singularities of higher kind}

To analyze point singularities of higher kind and their effect on the genus of the surface, we need to identify the multiple points that may lie infinitely near a proper singular point and that are not defined by the passage of singular curves, whether proper or infinitesimal.

If we imagine the point singularity of a surface $F$ at a point $O$ completely resolved, the system of plane sections of $F$, or equally a multiple of it (which we can take to have as large a dimension as we like), will give us on the transform of $F$ a linear system $|C|$ with a fundamental curve corresponding to the neighborhood of $O$. If the singularity at $O$ is of the first kind, so is this fundamental curve: when we split it off from $|C|$, no part of it remains fundamental for the residual system. In contrast, we will define a \textit{fundamental curve of the second kind} (corresponding to a multiple point $O$ of the second kind) as a fundamental curve containing parts that are fundamental curves of the first kind for the residual system. And so, in general, we will define fundamental curves of \textit{kind $s$} inductively, reducing the notion to that of curves of kind $s-1$.

It follows from this definition that the problem of finding the effect of a multiple point of kind $s$ on the genus of the surface $F$ reduces to the corresponding problem for singularities of kind $s-1$. Thus to find the conditions imposed by a fundamental curve of the system $|C|$ on subadjoint curves that are to be adjoint to $|C|$, we can find the corresponding conditions for the system we get by splitting off that curve.

For simplicity, let us consider a fundamental curve of the second kind of the system $|C|$.

On the surface $F$ whose plane sections are the $C$, we have a multiple point $O$ with certain (proper) multiple points $O_1, O_2, \ldots\ldotp$ infinitely near it in its neighborhood of the \Pg{83}first order. On a transform of the surface, the point $O$ will correspond to a curve $\theta$ fundamental for $|C|$; to $O_1$ will correspond a fundamental curve $\theta_1$, etc. Now it is interesting to note that the curves $\theta_1, \theta_2, \ldots\ldotp$ necessarily appear as parts of the fundamental curve $\theta$, so that in general we will have
\[ \theta=\theta_0+\theta_1+\theta_2+\ldots\ldotp. \]

Indeed, the transformation applied to the surface $F$ can be carried out in stages. We first take a transforming system of surfaces with a simple base point at $O$, so that the neighborhood of $O$ becomes a curve $\theta_0$ (simple or multiple) on which the singular points $O_1, O_2, \ldots\ldotp$ lie. We then transform each of the points $O_1, O_2, \ldots\ldotp$ in turn into a curve that will in general be connected to $\theta_0$. Because of these connections, when we split off the curve $\theta_0$ from $|C|$, the $\theta_1, \theta_2, \ldots\ldotp$ split off as well, for they too are fundamental curves (with no intersections with the $C$). In other words, the sum
\[ \theta=\theta_0+\theta_1+\ldots\ldotp \]
forms a \textit{monovalent} fundamental curve for $|C|$, and splitting it off from $|C|$ imposes only one condition. The residual system $(C-\theta)$, on the other hand, will still have the fundamental curves $\theta_1, \theta_2, \ldots\ldotp$, so we may say that the curves
\[ \theta_0+2\theta_1+\theta_2+\ldots\ldotp \]
and
\[ \theta_0+\theta_1+2\theta_2+\ldots\ldotp, \]
etc., are \textit{bivalent} fundamental curves of $|C|$, each imposing \textit{two conditions} when split off from $|C|$.

Take, for example, an (isolated) \textit{uniplanar double point}. This is a double point $O$ at which the tangent cone reduces to a plane counted twice. The lines through $O$ in that plane generally have three-point contact with the surface, except for three lines with four-point contact that define three double points $O_1, O_2, O_3$ infinitely near $O$\Note{1}{s051R-1}{Cf., for example, \textsc{Enriques--Chisini}, op. cit., Book~IV.}. For simplicity we will assume that the surface $F$ to which the uniplanar point $O$ belongs is a cubic surface $F_3$, and will therefore illustrate what we have said by using its plane representation.

To represent $F_3$, we can take in the plane a linear system $\infty^3$ of cubics $C_3$ passing through three collinear base points $O_1, O_2, O_3$ and through three further points infinitely near \Pg{84}them, $O'_1, O'_2, O'_3$. The line on which $O_1, O_2, O_3$ lie corresponds to the uniplanar point $O$ and to the part $\theta_0$ of its neighborhood. Let us transform our system of $C_3$ by a Cremona transformation of the fourth order, taking as our transforming net a net of quartics with a triple base point, three simple base points $O_1, O_2, O_3$, and three other simple base points. The system $|C_3|$ will become another system of curves $|C_9|$, with a sextuple base point $P$, three collinear triple points $A_1, A_2, A_3$, three other double points $B_1, B_2, B_3$, and three simple points $O_1, O_2, O_3$ that will lie on the lines $PB_1, PB_2, PB_3$, respectively. The line $A_1A_2A_3$ counted twice represents the curve $\theta_0$, while the $PB_1, PB_2, PB_3$ are the images of $\theta_1, \theta_2, \theta_3$. We see at once that the group of lines $\theta_0+\theta_1+\theta_2+\theta_3$ forms a monovalent fundamental curve for the system $|C|$. For when the line $\theta_0$ splits off, the lines $\theta_1, \theta_2, \theta_3$ that meet it, each at a point other than the base points, split off with it, and in consequence the line $A_1A_2A_3$ just named splits off a second time. The system residual to $\theta=\theta_0+\theta_1+\theta_2+\theta_3$ thus consists of the quartics $C_4$ passing three times through $P$, simply through $B_1, B_2, B_3$, and also simply through $A_1, A_2, A_3$. For this residual system $\theta_0$ is no longer a fundamental line; the lines $PB_1, PB_2, PB_3$ still are.

By analyzing the singularity of the second kind that a surface $F$ has at an \textit{ordinary uniplanar point $O$}, we can see that this point \textit{has no effect on the adjoint surfaces or on the genus}.

Indeed, consider the system $|C|$ of plane sections of $F$ (for which we may, if necessary, substitute a multiple). The plane sections $C_1$ through $O$ form a linear system whose only fundamental curves are the curves of the first kind and of genus zero $\theta_1, \theta_2, \theta_3$, corresponding to the double points $O_1, O_2, O_3$ infinitely near $O$. These double points therefore do not affect the canonical curves, which are still defined by the property of cutting out on the $C_1$ groups residual to the characteristic series, that is, groups lying on a curve of order $n-3$ adjoint to a $C_1$ and made up of a $\varphi_{n-4}$ and a line through $O$. Thus the curves adjoint to the $C_1$ are cut out by the adjoint surfaces $\Phi_{n-3}$ that pass simply through $O$. And when we add the curve $\theta$ representing its neighborhood, the curves $C'$ adjoint to the plane sections of $F$ will be cut out by $\Phi_{n-3}$ that are no longer required to pass through $O$. \NP{} While the ordinary uniplanar double point $O$ does not affect the genus of a surface $F$, there can be special cases of this singularity that do affect the genus. We have already seen that this happens for the tacnode, characterized by the fact that \Pg{85}the tangent lines through $O$ have four-point contact with $F$, so that it lowers the genus of the plane sections through it by two instead of one. But more wonderful still is the case of a uniplanar point $O$ that lowers the genus of the plane sections through it by only $1$ and has a tacnode $O_1$ infinitely near it, so that the genus of the plane sections through $OO_1$ drops by $3$ instead of $2$. In this case the system $|C_1|$ of plane sections through $O$ has a fundamental curve $\theta$ of genus $1$ whose image is the tacnode $O_1$. This implies that the surfaces $\Phi_{n-4}$ must pass simply through $O_1$, hence, by unloading, through $O$. It follows that \textit{a uniplanar double point} that lowers the genus of the plane sections through it by only $1$ and \textit{has an infinitely near tacnode lowers the genus of the surface by $1$}.

\textit{Note.} -- Noether has indicated two types of surfaces of the fourth order that turn out to be rational because they have the singularity just described\Note{1}{s052R-1}{Cf.~\textsc{Enriques--Conforto}, \textit{Le superficie razionali}, op. cit., pp.~196 and 204.}. The rationality of these surfaces agrees with the fact that this singular point lowers the genus of a surface of the fourth order by $1$, thus reducing it to zero. The two types of Noether surfaces give plane representations as follows:

1) with the representative system of $\infty^3$ curves $C_7$ of the seventh order having a triple base point and $9$ double base points on a fundamental cubic; and

2) with the representative system of $\infty^3$ curves $C_9$ of the ninth order having $8$ triple base points, one double and one simple, on a fundamental cubic.

In both cases the fundamental cubic of the representative system forms a $\theta$ of the second kind, which is fundamental for the residual system as well.

And the representation just given makes it clear that this $\theta$ is a curve of genus $1$ and degree $-1$ on the surface $F_4$, or on a transform on which the singularity is resolved without introducing new exceptional curves: indeed, a plane cubic with $10$ base points removed is precisely a curve of degree $-1$\Note{2}{s052R-2}{Here we should point out that type 2) of Noether's surfaces has a projective complication: the tacnodal plane at $O_1$ passes through $O$, so the plane sections through $OO_1$ contain a third fixed double point collinear with $OO_1$ and break up into the line $OO_1$ and a cubic of genus $1$, to which the line is an inflectional tangent. As a result, the singularity must be analyzed using a system cut out by surfaces of higher order rather than the system of plane sections. Cf.~\textsc{Enriques--Conforto}, op. cit., pp.~206--7.}.

\leavevmode \Pg{86}In this respect the analysis of the singularity on Noether's surfaces $F_4$ extends to similar singularities on any surface: \textit{the singularity of the second kind consisting of a double point with an infinitely near tacnode corresponds in general to a fundamental curve of genus $1$ and degree $-1$ for the linear system $|C|$ of plane sections of the surface}\Note{1}{s053L-1}{Cf.~D. \textsc{Pedoe}, \textit{On the canonical System of certain algebraic Surfaces.} Proc. Phil. Soc. Cambridge, vol.~33 (1937).}.

The assertion can be proved directly (without relying on the possibility of approximating the given surface by an $F_4$ with the same singularity): first show that a fundamental curve of genus $1$ and degree $-1$ of a linear system $|C|$ produces this singularity on a surface that has $\infty^3$ $C$ as its plane sections; then, conversely, start with an $F$ that has the singularity, resolve it, and compute the characters of the corresponding fundamental curve.

Let $\theta$ be a fundamental curve for a system $|C|$ of genus $\pi$ and degree $n$, and let the curve itself have genus $\varrho=1$ and degree $\nu=-1$. We see at once that the number of intersections is given by
\[ (C-\theta)\theta=C\theta-\theta\theta=-\nu=1, \]
that is, the curves of the residual system $|C_1|=|C-\theta|$ have \textit{one} intersection, necessarily fixed, with $\theta$ ($C_1\theta=1$). Consequently the genus $x$ of $|C_1|$ is given by the equation
\[ \pi=x+1+1-1=x+1, \]
that is,
\[ x=\pi-1, \]
and its (virtual) degree can be calculated from the formula
\[ n=CC=(C_1+\theta)(C_1+\theta)=C_1C_1+\theta\theta+2, \]
which gives
\[ C_1C_1=n-1 \]
(the effective degree of $|C_1|$, on the other hand, is $n-2$, since there is a base point on $\theta$).

On the surface $F$ that has $\infty^3$ $C$ as its plane sections, then, the image of $\theta$ will be a point $O$ that lowers by $1$ the genus of the plane sections through it and is therefore a double point of $F$. And infinitely near $O$ there will be a singular point $O_1$ that lowers by two the genus of the sections (by planes or by surfaces) through it, and is therefore a tacnode.

Conversely, if we start with a surface $F$ with a double point $O$ and an infinitely near tacnode $O_1$, then to the point $O$ \Pg{87}there will correspond, on a suitable transform of $F$, a curve $\theta$ fundamental for the system of plane sections $C$. It will a priori consist of two parts $\theta_0$ and $\theta_1$, the first of genus zero, corresponding to the neighborhood of the first order of $O$ (apart from the tacnode), the second of genus $1$, corresponding to the neighborhood of $O_1$. The curve
\[ \theta=\theta_0+\theta_1, \]
fundamental for $|C|$ and necessarily connected, will represent the full neighborhood of the point $O$.

We can now find the genus $\varrho$ and degree $\nu\Sic{40}$ of the curve $\theta$. To express that splitting it off from the system $|C|$ of genus $\pi$ lowers the genus of the $C$ by $1$, we write
\[ \begin{aligned} |C|&=|C_1+\theta|\\ \pi&=(\pi-1)+\varrho+x-1, \end{aligned} \]
where $x\geq 1$ denotes the number of points of connection in the reducible $C$ that lie on both $\theta$ and $C_1$. From this we deduce
\[ x=1 \qquad \text{and} \qquad \varrho=1. \]

Then, expressing the number of intersections $\theta C_1$ in terms of the degree of $\theta$, we have
\[ C_1\theta=(C-\theta)\theta=-\theta\theta=-\nu=1. \]

Next we find the degree $-\nu_1$ of $\theta_1$ by writing that requiring the sections $C_1$ of $F$ to pass through $O_1$ lowers their genus by $2$. We have
\[ \begin{aligned} |C_1|&=|C_2+\theta_1|\\ \pi-1&=\pi-3+1+y-1, \end{aligned} \]
where $y$ denotes the number of intersections
\[ C_2\theta_1=(C_1-\theta_1)\theta_1=-\theta_1\theta_1=\nu_1, \]
and from this we get
\[ \nu_1=y=2. \]

Now, denoting the degree of $\theta_0$ by $-\nu_0$, we have
\[ \nu\Sic{41}=-\nu_0-\nu_1+2=-1, \]
and hence
\[ \begin{aligned} \nu_0+\nu_1&=3,\\ \nu_0&=1. \end{aligned} \]

In conclusion, the curve $\theta_0$ of genus $0$ and degree $-1$ turns out to be an exceptional curve that can be transformed into a simple point of the curve $\theta_1$ of genus $1$. The latter thus becomes a $\theta$ of degree
\[ \nu=-1 \]
(retaining its genus $\varrho=1$).

\leavevmode \Pg{88}The singularity consisting of a double point with a tacnode near it occurs in the study of double planes when the branch curve has two infinitely near triple points $O, O_1$, or, as we say, a $[3,3]$ point. In this case consider, for example, the system of curves $C$ of a certain genus $\pi$ represented on the double plane by the $\infty^5$ system of conics. The conics through $O$ represent curves $C_1$ of genus $\pi-1$, but those through $O$ and $O_1$ represent curves of genus $\pi-3$. Thus the point $O$ is a double point of the surface $z^2=f(xy)$ that lowers by only $1$ the genus of the sections (by planes or by surfaces) through it, while the point $O_1$ near it lowers the genus of those sections by a further two and is therefore a tacnode. We thus recover the result that \textit{a $[3,3]$ point of the branch curve of order $2n$ of a double plane} must be counted as a simple base point for the curves of order $n-3$ that are the images of the canonical curves (cf.~\S~8\Sic{42}), and so \textit{lowers the genus of the double plane by $1$}.

The two \textit{rational} surfaces of the fourth order of Noether that we recalled above project from their singular point onto a double plane with a branch curve of the sixth order, which has a quadruple point for the first type and a $[3,3]$ point for the second. This confirms that the singularity of those surfaces lowers the genus of surfaces of the fourth order by $1$.

\textit{Exercises.}

1) Verify that the (isolated) singularity consisting of two infinitely near triple points $OO_1$ imposes two simple base points on the adjoints and therefore has the same effect on the genus of the surface as two distinct triple points.

Then compute the genus of a surface $F_5$ of the fifth order with a double line and two infinitely near triple points $OO_1$ off the line: you will find
\[ p=0. \]

This conclusion agrees with the fact that $F_5$ is rational, since it has a pencil of rational quartics cut out by the planes through $OO_1$.

We can get the plane representation of the $F_5$ just described by using a quadratic transformation of the second kind, given by the homaloidal system of quadrics passing through the double line of $F_5$ and three other points on the surface, two of which are the infinitely near triple points $O$ and $O_1$. In this way $F_5$ will be transformed into a surface of the fourth order $F_4$ with a double line.

2) Take a nonsingular surface $F_4$ of the fourth order containing a line $a$. Adding the linear system of plane sections to twice the pencil of cubics $K_3$ cut out by planes through $a$ gives a linear system of curves $C$ of genus $3+1+1+(3-1)$ \Pg{89}${}+(3-1)=9$, and it is easy to find that its degree is $16$ and its dimension is $9$. Require the $C$ to have a triple point at a point $P$ of $F_4$ off $a$ that is an inflection point of the $K_3$ through it. We thus get an $\infty^3$ linear system of curves of genus $6$ and degree $7$, with the fundamental curve $K_3$ of genus $1$ and degree $-1$. This system transforms $F_4$ into a surface $F_7$ of the seventh order with a quadruple line, a triple line (which reduces the genus of the plane sections to $6$), and a double point with an infinitely near tacnode. For $F_7$ we thus recover the genus of $F_4$, which is $p=1$. There is an adjoint surface of order $7-4=3$, which reduces to the plane containing the quadruple and triple lines, counted twice, and the plane projecting the isolated double point from the quadruple line, which cuts $F_7$ in an exceptional cubic.

Find the inverse transformation from $F_7$ to $F_4$.

\textit{Note.} -- In what precedes we have made a few observations about some interesting examples, but we do not at all claim to have exhausted the theory of fundamental curves of linear systems in their relation to singularities. We need, then, to examine and think through a fuller series of examples and see what complications they give rise to. To pursue questions of this kind, we invite the reader to consider certain singularities, quite simple ones, that can occur on the branch curve of a double plane: infinitely near quadruple points, sequences of $4$ or $6$ etc. infinitely near triple points, sequences of triple points infinitely near quadruple points, etc. The task is to define these cases by characterizing the fundamental curve of the system of plane sections of the surface $F$ that corresponds to these singular points, and what happens when it splits off\Note{1}{s054R-1}{Cf.~A. \textsc{Franchetta}, \textit{\Lang{italian}{Sui punti doppi isolati delle superficie algebriche.}} Rend. Acc. Lincei, 1945. Notes I and II.}.

\Sec{sec.III.11}{11}{Bicanonical curves and biadjoint surfaces.}{Bicanonical curves and biadjoint surfaces}

Given a surface $F$ of some order $n$ in ordinary space, we have learned to construct its canonical curves by intersecting it with surfaces $\Phi_{n-4}$ of order $n-4$ adjoint to $F$, and more generally to construct the curves adjoint to the $r$-fold system of plane sections $C$ by means of the adjoint surfaces $\Phi_{n-4+r}$, which always cut out a complete linear system on $F$. It will now be easy to find on $F$ the bicanonical curves and also the second adjoint curves of the \Pg{90}$r$-fold system of $|C|$, using surfaces \textit{biadjoint} to $F$, $\psi_{2n-8}$ and $\psi_{2n-8+r}$, of orders $2n-8$ and $2n-8+r$, respectively.

For simplicity, let us consider the case of genus $p>0$, in which the adjoints $\Phi_{n-4}$ and the canonical curves they cut out actually exist. The behavior of the biadjoint surfaces $\psi_{2n-8}$ at the singularities of $F$ is as a rule defined by the behavior of two $\Phi_{n-4}$ which, taken together, make up precisely a $\psi_{2n-8}$. But we must say more precisely what this behavior is, as we do in the following observations.

If $F$ has only a double curve and no proper multiple points, the $\Phi_{n-4}$ pass simply through that curve and the $\psi_{2n-8}$ pass through it twice. The linear system cut out by these $\psi_{2n-8}$ is complete because it is derived from the system cut out by the adjoints $\Phi_{2n-8}$ (which we already know is complete) by splitting off the neighborhood of the double curve.

But if $F$ has a curve of multiplicity $i>2$, the biadjoint surfaces $\psi_{2n-8}$ (and likewise the $\psi_{2n-8+r}$) must pass through that curve not with multiplicity $2i-2$, but with multiplicity $i$, with suitable contact with the sheets of the surface $F$ along it. For example, if $i=3$, the $\psi$ will have the triple curve of $F$ as a triple curve and will have simple contact with the sheets of $F$. Indeed, for a surface $\psi$ that passes four times through a triple curve of $F$ we can always substitute a linear combination of $\psi$ and $F$ that passes three times through that curve and is tangent to the sheets of $F$. We can say of the $\psi$ thus subject to less restrictive conditions that they certainly cut out on $F$ a linear system given by the adjoints of the same order after splitting off the neighborhood of the multiple curve a certain number of times. On the other hand, the $\psi$ passing four times through a triple curve of $F$ will not in general give a complete system.

Similarly, an isolated $s$-fold point of the surface $F(s>2)$, which is in general $(s-2)$-fold for the adjoint surfaces $\Phi$, must be multiple for the biadjoint surfaces $\psi$, not with multiplicity $2s-4$, but with multiplicity $s$, with the further condition that they touch $F$ at that point $s-4$ times.

Thus if $O$ is an isolated triple point of $F$, the $\psi$ must pass through it twice. If instead $O$ is a quadruple point, the $\psi$ need only have a quadruple point there. But if $O$ is a quintuple point of $F$, it need only be quintuple for the $\psi$, which must, however, have the same tangent cone there.

We must give special attention to how the biadjoint surfaces behave at a tacnode of the surface $F$. At first sight we might think that such a point, being simple for the adjoint surfaces $\Phi_{n-4}$, should be double for the $\psi_{2n-8}$, \Pg{91}as it is for surfaces made up of two $\Phi_{n-4}$. But consider how we establish the behavior of the surfaces $\Phi_{n-4}$ at a tacnode $O$: a plane section through $O$ has two infinitely near double points $O$ and $O_1$, and the section of a $\Phi_{n-4}$ must, together with a line through $O$, form an adjoint $\varphi_{n-3}\Sic{43}$ to the section of $F$. The $\Phi_{n-4}$ is therefore required a priori to pass through the point $O_1$ infinitely near $O$, and only as a result of \textit{unloading} does it come to pass through the proper point $O$. Similarly, a plane through $O$ will meet a biadjoint surface $\psi_{2n-8}$ in a curve that a priori must pass twice through $O_1$ and, after unloading, will pass simply through $O$ and $O_1$. So \textit{the conditions that a tacnode imposes on the biadjoint surfaces are only that they pass through the point and be tangent there to the tacnodal plane}: thus the tacnode \textit{lowers the bigenus by three}. We can also check these conditions by observing that they imply, for the bicanonical curves cut out by the $\psi_{2n-8}$, the characteristic property of cutting out on the generic curve of a linear system $|C|$ (for example, the net of plane sections through $O$) groups of points belonging to twice the series residual to the characteristic series.

Let us now turn our attention to the case of the Noetherian singularity made up of a double point $O$ with an infinitely near tacnode $O_1$. Here too, the $\Phi_{n-4}$ pass through $O$ as a consequence of the principle of unloading singularities: a priori, the $\Phi_{n-4}$ ought to pass through the infinitely near point $O_1$. So the $\psi_{2n-8}$ required to pass twice through $O_1$ will in effect be determined by the condition of passing through the two infinitely near points $O$ and $O_1$. Thus \textit{a double point with an infinitely near tacnode generally requires the biadjoint surfaces to pass simply through the two infinitely near points $O$ and $O_1$}, and therefore \textit{diminishes the bigenus of the surface by only two}. It is easy to verify these results by turning to a double plane with a branch curve $f(xy)=0$ of a certain order $2n$, that is, to the surface $z^2=f(xy)$. We have seen that a quadruple point of $f=0$ is a tacnode of the surface $F$ and that, in the plane, the canonical curves of $F$ are represented by curves of order $n-3$ passing simply through $O$. Now the curves of order $2n-6$ passing doubly through $O$ will represent bicanonical curves of $F$, although the system of these curves is not, in general, complete\Note{1}{s055R-1}{A complete linear system of curves $|C|$ on the double plane represents on the surface $F$ not a complete system, but a system of curves belonging to the involution $I$ whose pairs correspond to the points of the double plane; and this system can in general be extended to a larger one whose curves no longer belong to the involution $I$. We see this already in the case of the double plane with branch curve $f_4=0$ of the fourth order, obtained by projecting, from the point at infinity $O$ on the $z$-axis, the fourth-order surface $F_4$ with equation $z^2=f_4(xy)$, which has at $O$ a tacnode whose tacnodal plane is at infinity. Here the $\infty^5$ conics of the plane are the images of the curves cut out on $F_4$ by the quadric cones through $O$, hyperelliptic curves that belong to the involution $I$. But the $\infty^5$ system of these curves is contained in the complete linear system $\infty^6$ cut out on $F_4$ by the quadrics tangent at $O$ to the tacnodal plane. \NP{} As for whether the system of bicanonical curves whose images on the double plane are curves of order $2n-6$ can be extended, the question depends on how the biadjoint surfaces behave at the point at infinity of the $z$-axis, where $F$ has a familiar singularity. It is enough to say that in general the $\psi_{4n-8}\Sic{45}$ will have multiplicity $2n-2$ at that point and have suitable contact with the surface. We see from this that while the canonical curves of a surface birationally equivalent to a double plane always belong to the involution whose pairs correspond to the points of this plane, the same is not true in general of the bicanonical curves (cf.~Chapter~V, \S~7).}. We can thus verify that a tacnode diminishes the bigenus of $F$ by $3$.

\leavevmode \Pg{92}From here we pass to the case of the Noetherian singularity corresponding to a $[3,3]$ point of the branch curve $f$. The $[3,3]$ point is to be taken as a double point $O$ with an infinitely near quadruple point $O_1$. The images of the bicanonical curves are thus required to pass doubly through $O_1$, or---by unloading---the images of the bicanonical curves will have to pass simply through $O$ and $O_1$, and so \textit{a $[3,3]$ point of the branch curve of a double plane diminishes the bigenus of the surface by $2$.}

\Sec{sec.III.12}{12}{Surfaces of genus $p=0$ and bigenus $P>0$.}{Surfaces of genus p=0 and bigenus P>0}

What we have said makes it easy to construct examples of surfaces of genus $p=0$ and bigenus $P>0$, which are therefore certainly not rational.

The first example presented itself to \textsc{Enriques} in 1896\Note{1}{s056L-1}{\textit{Introduzione ecc.}, loc. cit.}. It is the sixth-order surface $F_6$ that passes doubly through the edges of a tetrahedron. Taking this tetrahedron as the fundamental tetrahedron for a system of projective coordinates, we can represent $F_6$ by an equation of the form
\[ F_6=\varphi(x_2x_3x_4,\ x_3x_4x_1,\ x_4x_1x_2,\ x_1x_2x_3)+x_1x_2x_3x_4f(x_1x_2x_3x_4)=0, \]
where $f$ and $\varphi$ are quadratic forms, the former in $x_1x_2x_3x_4$ and the latter in the products of triples of these variables. After all, $F_6$ belongs to the double of the linear system made up of the cubic surfaces that pass simply through the edges of the tetrahedron.

\leavevmode \Pg{93}The genus of $F_6$ is $p=0$, because there are no quadrics adjoint to it, that is, no quadrics passing through the edges of the tetrahedron. But the bigenus of $F_6$ is $P=1$, because there is a biadjoint surface of order $2\cdot6-8=4$, namely our tetrahedron. This $\psi_4$ cuts out on $F_6$ \textit{a bicanonical curve of order zero.} The linear system $|C|$ of plane sections of $F_6$ has genus $\pi=4$ and degree $n=2\pi-2=6$; its characteristic series is a complete, non-special $g_6$, whose double gives the double of the canonical series. The system $|C'|$ adjoint to $|C|$ is cut out on $F_6$ by the cubic surfaces $\Phi_3$ passing simply through the edges of the tetrahedron; like $|C|$, it is a system of sextics of genus 4 and degree 6. And here is the remarkable thing: the doubles of the two systems $|C|$ and $|C'|$ coincide:
\[ |2C|=|2C'|; \]
this coincidence expresses the concrete meaning of the existence of the bicanonical system of order zero $|2C'-2C|$.

Moreover, since
\[ |(2C)''|=|2C'|=|C+C''|, \]
we deduce that
\[ |C''-C|=|2C'-2C|=|2C-2C|, \]
and hence
\[ |C''|=|C|; \]
in words, the system of plane sections of $F_6$ is in turn the adjoint of its adjoint system, cut out by the surfaces $\Phi_3$ that pass through the edges of the tetrahedron.

Let us find the linear genus $p^{(1)}$ of $F_6$ by computing the virtual genus of the curves of $|C'-C|$ as in \S~10 of Chapter~I. Writing $\pi$ and $n$ for the genus and degree of $|C|$, and $x$ and $y$ for the genus and degree of the virtual curve $K=C'-C$ of order zero, which has $i=0$ intersections with the $C$, we can write the genus and degree of $|C+K|=|C'|$ as
\[ \begin{aligned} \pi'&=\pi+x+0-1=\pi\\ n'&=n+y+2\cdot0=n, \end{aligned} \]
from which we get
\[ x=1,\qquad y=0: \]
the linear genus of $F_6$ is $p^{(1)}=1$.

A second example of a surface of genus $p=0$ and bigenus $P>0$ was pointed out by \textsc{Castelnuovo}, also in 1896\Note{1}{s056R-1}{G. \textsc{Castelnuovo}, \textit{\Lang{italian}{Sulle superficie di genere zero.}} Memorie della Soc. It. delle Scienze (detta dei XL), series III, vol.~10, 1896.}. It is the seventh-order surface $F_7$ that passes three times through a line $r$, twice through a conic $\Gamma$ (not meeting $r$), and also has three tacnodes whose tacnodal planes pass through $r$.

\leavevmode \Pg{94}Such an (irreducible) surface does exist and can be constructed as follows. First take a cubic surface $F_3$ that passes simply through the line $r$ and the conic $\Gamma$, and consider three planes $\alpha_1\alpha_2\alpha_3$ through the line $r$, tangent to $F_3$ at the points $A_1,A_2,A_3$ respectively (off $r$). It is easy to see that there is an irreducible fourth-order surface $F_4$ passing doubly through the conic $\Gamma$ and tangent to the planes $\alpha_1\alpha_2\alpha_3$ at the corresponding points $A_1,A_2,A_3$: this surface together with the three planes $\alpha_1\alpha_2\alpha_3$ makes up a particular reducible $F_7$ that passes twice through the conic $\Gamma$, three times through the line $r$, and has the tacnodes $A_1,A_2,A_3$ with tacnodal planes $\alpha_1\alpha_2\alpha_3$. But we get a second reducible surface satisfying the same conditions by adding a plane through the line $r$ to $F_3$ counted twice; so, by forming the pencil of the two reducible surfaces $F_7$, we will get an irreducible $F_7$ with the singularities just described.

There are no surfaces $\Phi_3$ adjoint to $F_7$: indeed, a $\Phi_3$ that has to pass through the conic $\Gamma$ and doubly through the line $r$, which does not meet it, must break up from the outset, with the plane of $\Gamma$ as one of its parts. But the residual quadric is required first of all to pass doubly through $r$ and so must break up into two planes through $r$, and it must also pass through the tacnodes $A_1,A_2,A_3$; that means three conditions that cannot be satisfied. We conclude that the genus of $F_7$ is
\[ p=0. \]

Now let us find the surfaces $\psi_{2\cdot7-8}=\psi_6$ biadjoint to $F_7$. They certainly include the surfaces made up of the plane of $\Gamma$ counted twice and four planes through the line $r$, three of which are required to pass through the tacnodes $A_1,A_2,A_3$ and therefore coincide with the planes $\alpha_1\alpha_2\alpha_3$; in this way we get $\infty^1$ biadjoint surfaces $\psi_6$ with a generic plane through $r$ as their variable part, cutting out on $F_7$ $\infty^1$ bicanonical quartics of genus 1 that form a pencil without base points. It is clear that this bicanonical system of degree zero cannot be enlarged. So the requirement that the biadjoint surfaces $\psi_6$ pass three times through the line $r$ and be tangent to the sheets of $F_7$ through it has the consequence here that $\psi_6$ has $r$ as a quadruple line.

To sum up: \textit{Castelnuovo's surface $F_7$ has genus $p=0$ and bigenus $P=2$, and contains a pencil of bicanonical plane quartics of genus $1$ and degree $0$.} \NP{} It is easy to find the linear genus of $F_7$, that is, the (virtual) genus $p^{(1)}$ of its virtual canonical curves $K$; indeed, since the degree of $|K|$ is $p^{(1)}-1$, the genus and degree of $|2K|$ will be, respectively,
\[ 3p^{(1)}-2\qquad \text{and}\qquad 4p^{(1)}-4. \]

\leavevmode \Pg{95}From $3p^{(1)}-2=1$ and $4p^{(1)}-4=0$ we again find that the \textit{linear genus} is $p^{(1)}=1$.

For many years no other examples of surfaces of genus $p=0$ and bigenus $P>0$ came to light, and in particular the question remained unanswered whether among such surfaces there were any with linear genus $p^{(1)}>1$ and an irreducible bicanonical system of dimension $>1$. The answer now comes from the examples actually constructed, simultaneously and independently of one another, by L. \textsc{Godeaux}\Note{1}{s057R-1}{Cf.~L. \textsc{Godeaux}, \textit{\Lang{french}{Sur une surface algébrique de genre zéro et de bigenre deux.}} Rend. Acc. dei Lincei, vol.~XIV, 1931.} and L. \textsc{Campedelli}\Note{2}{s057R-2}{L. \textsc{Campedelli}, \textit{\Lang{italian}{Sui piani doppi con curva di diramazione del decimo ordine,}} Ibidem, vol.~XV, 1932.} in 1931--32.

We will confine ourselves to describing the example constructed by Campedelli, which is a double plane with a branch curve of order 10 having 6 $[3,3]$ points (each a pair of infinitely near triple points). One can actually construct such a curve $f_{10}$, at least as a curve made up of three conics bitangent in pairs and a quartic $f_4$ that touches them at their 6 points of contact. Indeed, we get 3 mutually bitangent conics by taking, for example, two concentric circles (which touch at the circular points of the plane) and an ellipse that touches the smaller circle at the ends of a diameter and the larger one at the ends of the perpendicular diameter. The 6 points of contact of the conics thus found impose 12 linear conditions on a quartic. If we put one of these quartics together with the three conics to form the branch curve $f_{10}$ of a double plane, we find that:

1) there is no canonical curve on the double plane: it would have to be a conic through the 6 singular points of $f_{10}$, whereas in the example we have constructed it is clear that these 6 points do not lie on a conic (circle); hence the genus of the double plane is
\[ p=0; \]

2) there is a net of quartics that, like the quartic $f_4$ which is a component of the branch curve $f_{10}$, pass through its 12 triple points. They represent $\infty^2$ bicanonical curves of the surface, belonging to the involution whose pairs have the points of the plane as their images, and one can see that they form the complete bicanonical system, so that the bigenus of the surface is
\[ P=3. \]

\textit{Note.} -- The proof that $P=3$, and not $P>3$, will follow later from the expression for $P$ in terms of the linear genus, which here gives $P=p+p^{(1)}=p^{(1)}=3$, where the value of $p^{(1)}$ follows \Pg{96}directly from the observation that the virtual double conic making up the canonical curve would have 8 branch points: 6 at the triple points of $f_{10}$ and two more elsewhere. If we do not want to appeal to the virtual canonical curve, we need only note that the degree of the bicanonical system is twice the degree of the system of quartics, so that
\[ 4(p^{(1)}-1)=2\cdot4=8,\qquad p^{(1)}=3. \]
If we do not want to use the relation between the bigenus and the linear genus, we can still prove directly that, for our surface, the net of double quartics that are the images of the bicanonical curves is complete. For this it is enough to note that $f_4$, a component of the branch curve, is part of only one bicanonical curve, which consists of the curve itself counted twice, and that the $\infty^2$ quartics through the triple points of $f_{10}$ cut out on this $f_4$ a complete, non-special $g_4$: indeed, if this series were the canonical series of $f_4$, the 12 triple points of $f_{10}$ would have to lie on a cubic, which is easily seen to be impossible.

\Sec{sec.III.13}{13}{Criteria of equivalence.}{Criteria of equivalence}

The construction of the subadjoint and adjoint surfaces of a nonruled surface $F$ in ordinary space contains a \textit{criterion of equivalence}: two curves $L$ and $M$ that cut out on the plane sections $C$ of $F$ groups of the series that is the sum (or difference) of the canonical series of $C$ and a multiple of the characteristic series are equivalent up to fundamental curves of the system $|C|$; they are equivalent without qualification if $|C|$ has no proper fundamental curves. And we may note that the equivalence of the two curves $L$ and $M$ can be inferred from the mere condition that they cut out equivalent groups on the $C$, even if the series to which the groups belong is not the sum of the canonical series and a multiple of the characteristic series, provided that the system $|C|$ has, as we have said, no proper fundamental curves.

Indeed, take a surface adjoint to $F$ of sufficiently high order through $L$, and there will be a further curve of intersection $D$. Now $L+D$ and $M+D$ cut out on a $C$ equivalent groups of the series that is the sum of the canonical series and a multiple of the characteristic series. They are therefore equivalent, and so $L$ and $M$ are equivalent too.

The criteria of equivalence can be developed independently of the theory of adjoint and subadjoint surfaces, as F. \textsc{Severi} has done in an interesting way\Note{1}{s058L-1}{Cf.~F. \textsc{Severi}, \textit{\Lang{italian}{Il teorema d'Abel sulle superficie algebriche.}} Ann. di Mat., (3), 12, 1905. \textit{\Lang{italian}{Osservazioni varie di geometria sopra una superficie algebrica.}} Atti Ist. Veneto, 65, part II, 1906. \textit{\Lang{italian}{Alcune relazioni di equivalenza ecc.}} Ibidem, 70, 1911.}. Let us briefly outline \Pg{97}these developments. To begin with, let there be on a surface $F$ a linear \textit{pencil} of curves $C$ with at least one \textit{simple base point} $O$ and \textit{no reducible curves.} Then \textit{if two curves $K_0$ and $K_\infty$ that do not pass through $O$ cut out equivalent groups of points on the $C$, they are equivalent.}

Indeed, on any $C$ of the pencil we can take the groups cut out by $K_0$ and $K_\infty$ as the groups of zeros and poles of a rational function $\varphi$, which is determined up to a multiplicative constant; we can fix this constant too by requiring $\varphi$ to take the value 1 at the point $O$.

As $C$ varies in its pencil, $\varphi$ gives us a rational function of the points of the surface with $K_0$ as its curve of zeros and $K_\infty$ as its curve of poles, so these curves are equivalent, Q.E.D. To make the deduction rigorous, however, we must prove that $K_0$ is the whole curve of zeros of our function, and likewise that $K_\infty$ is its whole curve of poles. To this end, note that in the opposite case we would have to add to $K_0$ a curve which, having no variable intersections with the irreducible $C$ of the pencil, would have to be made up of one or more $C$; but then, on such a $C$, the point $O$ would be a point of indeterminacy of the function, where it would have the values zero and 1 at the same time. This is impossible, since $O$ belongs neither to the group of zeros nor to the group of poles that determine the induced rational function on $C$. \NP{} The preceding criterion of equivalence can be generalized. \textit{Let $|C|$ be a pencil of curves, rational or irrational, with no reducible curves: two curves $K_0$ and $K_\infty$ that cut out equivalent groups on the $C$ are equivalent to one another up to curves of the pencil}, that is, we have
\[ K_0+\Sigma C\equiv K_\infty+\Sigma'C. \]

To prove this \textit{second criterion of equivalence}, we proceed as before to construct a rational function $\varphi$ with $K_0$ as its curve of zeros and $K_\infty$ as its curve of poles. We know that $\varphi$ is defined up to a multiplicative constant on each $C$ of the pencil, and so (writing $t$ for the parameter of the $C$ of the pencil) we get a function of the points of the surface, $\lambda(t)\varphi$, in which $\lambda$ remains to be determined. For this we do not need to pick out a point on each $C$, as we did in the proof of the first criterion; it is enough to pick out on it a group of a certain number $m$ of points, given by the intersections of $C$ itself with an auxiliary curve $L$ drawn on the surface. We then prescribe the sum of the values
\[ \lambda\varphi_1+\lambda\varphi_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+\lambda\varphi_m \]
\Pg{98}that $\varphi$ takes at the points of this group. More simply, instead of $\varphi$ we need only take the function
\[ f=\frac{\varphi}{\varphi_1+\varphi_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+\varphi_m}, \]
which is a rational function of the points of the surface, independent of $\lambda$.

It is obvious that $K_0$ is part of the curve of zeros of $f$ and $K_\infty$ is part of its curve of poles, but there is more to these curves. To $K_0$ we must add a group $\Sigma C$ made up of the $C$ that pass through the points of intersection of $L$ with $K_\infty$; indeed, on these $C$ the denominator of $f$ becomes $\infty$, and hence $f$ vanishes everywhere. Similarly, to $K_\infty$ we must add a group $\Sigma'C$ made up of the $C$ that pass through the intersections of $L$ with $K_0$, as we see by interchanging the roles of the curves $K_0$ and $K_\infty$ and replacing $f$ by $\frac{1}{f}$.

We will therefore have
\[ K_0+\Sigma C\equiv K_\infty+\Sigma'C. \]
To prove that $K_0+\Sigma C$ really is the whole curve of zeros of $f$ (and similarly for $K_\infty+\Sigma'C$), note that this curve of zeros can contain, apart from $K_0$, only a certain number of curves with no variable intersections with the $C$, and hence a group of (irreducible) $C$. But we can have $f=0$ identically on a $C$ only when the sum $\varphi_1+\varphi_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+\varphi_m$, and hence one of the $\varphi_i$, becomes infinite, which means that this $C$ must pass through a point common to $L$ and $K_\infty$.

Let us add two observations. The first is that when the pencil of curves $C$ is rational, its $C$ are equivalent, and so there is a difference $\Sigma C-\Sigma'C$ consisting of a group of a certain number $s$ of curves $C$ taken positively or negatively, so that we have
\[ K_0\equiv K_\infty-sC \]
or
\[ K_\infty\equiv K_0+sC. \]

And if in particular the pencil of the $C$ has base points, we have outright equivalence
\[ K_0\equiv K_\infty \]
when the equivalence between the two groups $(CK_0)$ and $(CK_\infty)$ holds with the points that fall at the base points counted as well.

Indeed, from, for example,
\[ K_0\equiv K_\infty-sC \]
\Pg{99}it follows that
\[ (CK_0)\equiv(CK_\infty)-s(CC). \]
But we also have
\[ (CK_0)\equiv(CK_\infty), \]
and hence, if the group $(CC)$ is not zero, we must have $s=0$.

Let us turn to the \textit{third criterion of equivalence: if on a surface $F$ we are given an $\infty^1$ system of index}\Note{1}{s059R-1}{This means that $\nu$ curves of the system pass through a generic point of the surface.} \textit{$\nu>1$ whose curves are all irreducible, then two curves $K_0$ and $K_\infty$ that meet the $C$ in equivalent groups are equivalent.}

To prove this, we construct as before, on each curve $C$, a rational function $\varphi$ that has its zeros at the intersections with $K_0$ and its poles at the intersections with $K_\infty$; it is determined up to a multiplicative constant $\lambda$. Then we take an auxiliary curve $L$ on $F$ with a certain number $m$ of intersections with the $C$, and---for each $C$---we consider the sum of the values that $\varphi$ takes at these $m$ points:
\[ \varphi_1+\varphi_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+\varphi_m. \]
In this way we fix on each $C$ the rational function
\[ f=\frac{\varphi}{\varphi_1+\varphi_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+\varphi_m}. \]
Next we define a rational function $\psi$ of the points of the surface $F$ by giving it at a point $P$ the sum of the values $f_1,f_2,\ \ldotp\,\ldotp\,\ldotp\,\ldotp\ f_\nu$ that $f$ takes on the $\nu$ curves $C$ through $P$:
\[ \psi=f_1+f_2+\ldotp\,\ldotp\,\ldotp\,\ldotp+f_\nu. \]
We can denote the values of the $f_i$ just mentioned by using a superscript; then we write
\[ f_i=\frac{\varphi^{(i)}}{\varphi_1^{(i)}+\ldotp\,\ldotp\,\ldotp\,\ldotp+\varphi_m^{(i)}}. \]

The rational function $\psi$ evidently vanishes on the curve $K_0$, where all the $\varphi^{(i)}$ are zero, and its poles must lie on $K_\infty$; but it is not a priori evident that every point of $K_\infty$ is a pole of the rational function $\psi$, since a sum of infinities need not be infinite. What we can say is that the curve $\overline{K}_0$ of zeros of $\psi$ is of the form $\overline{K}_0=K_0+A$, while, if we call the curve of poles $\overline{K}_\infty$, we have $K_\infty=\overline{K}_\infty+B$. Intersecting the curves $\overline{K}_0$ and $\overline{K}_\infty$ with the generic $C$, we have
\[ (K_0,C)+(A,C)\equiv(K_\infty,C)-(B,C). \]
\Pg{100}But by hypothesis $(K_0,C)\equiv(K_\infty,C)$, and hence the curves $A$ and $B$ would have no intersections with the generic curve $C$, whereas our hypotheses rule out curves of this kind. In conclusion, we have
\[ \overline{K}_0=K_0,\quad \overline{K}_\infty=K_\infty, \]
and this proves the equivalence of the curves $K_0$ and $K_\infty$.

\textit{Remark.} -- Up to now we have dealt with criteria for recognizing the equivalence of two (isolated) curves on the surface $F$. There are more telling criteria that concern a continuous series (at least $\infty^1$) of curves $|C|$ given on $F$. The first criterion of this kind was established by \textsc{Enriques} in 1895. A \textit{rational series} of curves $|C|$ always consists of \textit{equivalent curves}, that is, it is contained in a linear system. We prove this as we do for rational series of groups of points on a curve\Note{1}{s060L-1}{Cf.~\textsc{Enriques--Chisini}, Op. cit., Book~V, Chapter~I, note to \S~10, vol.~III, p.~73 (and p.~485).}, unless we prefer to reduce it to that case by means of the criteria given above. A second notable criterion was brought out by \textsc{Severi} (1905)\Note{2}{s060L-2}{\textit{Osservazioni ecc.}, loc. cit.}. In general, we can say that \textit{a series $\infty^1$} (at least) \textit{of curves $C$ consists of equivalent curves if the $C$ cut out equivalent groups on just one generic curve of a continuous system $\{D\}$ of index $\nu>1$.}

Indeed, following Castelnuovo, the condition for an $\infty^1$ series of groups of points on a curve to consist of equivalent groups (that is, to be contained in a linear series) can be expressed by a numerical criterion that involves the number of double points of the series itself (this number must attain its maximum value)\Note{3}{s060L-3}{Cf.~\textsc{Enriques--Chisini}, op. cit., Book~V, Chapter~IV, 42 (vol.~III, p.~482).}. Now, if this criterion is satisfied by the groups cut out by intersecting the $C$ with a $D$, then by continuity it will also be satisfied for the other $D$, and so we are brought back to the third criterion given above.

Let us add that the criterion of equivalence for $\infty^1$ series of groups of points on a curve, which we recalled above as due to \textsc{Castelnuovo}, extends to surfaces as well, as R. \textsc{Torelli} has shown. He writes down an inequality satisfied by the number $d$ of curves with a double point that belong to an $\infty^1$ series (the Zeuthen--Segre invariant of the surface appears in the inequality: cf.~Chapter~V); the maximum of this number $d$ corresponds to the case in which the series consists of equivalent curves\Note{4}{s060L-4}{Cf.~R. \textsc{Torelli}, \textit{\Lang{italian}{Sui sistemi algebrici di curve appartenenti ad una superficie algebrica.}} Atti R. Accademia delle Scienze, Torino, 1907.}.

\Opens{101}\Chapter{8}{IV}{The arithmetic genus and the Riemann--Roch theorem for surfaces}{The arithmetic genus and the Riemann--Roch theorem for surfaces}

\Sec{sec.IV.1}{1}{Introduction.}{Introduction}

To see what the developments that follow are about, we should recall the problems that arise in the theory of curves and find their natural extension here\Note{1}{s060R-1}{Cf., for example, \textsc{Enriques--Chisini}, Op. cit., Book~V, vol.~III.}.

Once we have defined linear series on a curve and the elementary operations on them, and recognized the invariance of the canonical series, the question arises of how to find the dimension $r$ of the complete series determined on a curve of genus $p$ by a group of $n$ points. The first answer we get, namely $r\geq n-p$, comes from calculating the dimension of the system of curves, of sufficiently high order, adjoint to the plane curve $C$ of order $m$ and genus $p$. Since the system of these adjoints $\varphi_{m-3+s}$ always cuts out a complete series on $C$ (whatever $s$ is, positive or negative), and for sufficiently high $s$ the double points of $C$ impose
\[ d=\frac{(m-1)(m-2)}{2}-p \]
independent linear conditions on the curves of order $m-3+s$ that have to contain them, the series of degree $n=2p-2+sm$ cut out on $C$ by these adjoints has dimension
\[ n-p. \]

It is therefore clear that any series cut out on $C$ by the $\varphi_{m-3+s}$ through a group $G$ of points that imposes conditions on them that are all independent will have dimension equal to its degree minus the genus $p$. These results are then made more precise: the canonical series, of degree $2p-2$, cut out on $C$ by the \Pg{102}adjoints $\varphi_{m-3}$, always has dimension $p-1$, as follows from the number of conditions the double points of $C$ impose on the curves of order $m-3$ that are to contain them, these conditions turning out to be independent of one another. Finally, the Riemann--Roch theorem proper answers in full generality the question of how to find the dimension of the complete series determined on $C$ by a group of $n$ points: if we write $i$ ($\geq 0$) for the index of speciality of the group, that is, the number of linearly independent canonical groups that contain it, the dimension of the series is exactly
\[ r=n-p+i. \]
Now, if we want to extend this range of problems to surfaces, we will be led first to ask, for the surface $F$ of order $n$ in ordinary space, what the dimension is of the linear system cut out by the adjoint surfaces $\Phi_{n-3+s}$, for sufficiently high $s$, and to relate the result to the calculation of the surface genus of $F$, for which we will thus have a virtual expression. This approach will lead us to find the dimension of linear systems that arise as adjoints of other systems, giving us a ``Riemann--Roch theorem for adjoint systems'', and then to examine the case of an arbitrary linear system that no longer arises as the adjoint of another.

To find the dimension of the system of $\Phi_{n-3+s}$ adjoint to a surface $F$, we need to recall the so-called postulation formulas of Cayley (1870) and Noether (1871), which give the number of independent linear conditions imposed by a curve on surfaces of sufficiently high order that are required to pass through it once or more.

\Sec{sec.IV.2}{2}{The conditions imposed on a surface by passing through a curve: postulation formulas.}{The conditions imposed on a surface by passing through a curve: postulation formulas}

Consider in ordinary space an (irreducible) space curve $C$ of a certain order $m$ and a certain genus $p$, without multiple points. The surfaces $\Phi$ of any order $n$ cut out on $C$ a linear series $g_{mn}^{r}$ of order $mn$, whose dimension we denote by $r$. If the series is complete and non-special, we may write
\[ r=mn-p. \]

On this assumption we find at once the postulation of the curve $C$ with respect to surfaces of order $n$, that is, the number of independent linear conditions that $C$ imposes on the $\Phi$ that are to contain it; indeed, the number of these conditions will be
\[ r+1=mn-p+1. \]

\leavevmode \Pg{103}This would give the simplest answer to our question, except that two factors can alter the result in opposite directions: the series $g_{mn}^{r}$ can be special, and so of dimension $r>mn-p$, and it can be deficient, that is, have smaller dimension than the complete series. Because of the first circumstance the postulation of $C$ for the $\Phi$ can turn out to be $>mn-p+1$, and because of the second it can turn out smaller. But we can eliminate one of these two complications at once by taking surfaces $\Phi$ of sufficiently high order $n$: it is enough to take $n$ so that
\[ mn>2p-2. \]
Thus we can say that for surfaces $\Phi$ of sufficiently high order $n$, the space curve $C$, of order $m\Sic{52}$ and genus $p$, has postulation $\leq nm-p+1$; this means that through $C$ there pass \textit{at least}
\[ \frac{(n+3)(n+2)(n+1)}{6}-nm+p-1 \]
linearly independent surfaces $\Phi$.

We can sharpen this result by proving that for sufficiently high $n$, $n\geq m-2$, the series $g_{mn}^{r}$ is complete\Note{1}{s061R-1}{The proof that follows is due to \textsc{G. Castelnuovo}, \textit{\Lang{italian}{Sui multipli di una serie lineare di gruppi di punti appartenente ad una curva algebrica.}} Rend. Circolo Mat. di Palermo, vol.~VII, 1893. Reprinted in ``Memorie Scelte'', p.~95.}. To do this, project the curve $C$ onto a plane from a generic point $O$ of space: we get a curve of order $m$ with $d=\frac{(m-1)(m-2)}{2}-p$ double points, on which the adjoint curves of order $\geq m-2$ cut out a complete, non-special series. It follows that the cones of order $m-2$ (or higher) with vertex $O$ that contain the $d$ chords of $C$ through $O$ cut out a complete series on $C$ away from the points where those chords meet it. A fortiori, the surfaces of order $n\geq m-2$ through the same points cut out a complete series on $C$ away from them. This series grows larger if we enlarge the system of surfaces just described to include all the surfaces $\Phi_n$ of order $n$ in space. Now, to prove that these cut out a complete series on $C$, it is enough to show that the group $G$ of $2d$ points where $C$ meets its chords through $O$ imposes independent linear conditions on the $\Phi_n$, so that adding the points of $G$ takes us from a complete (non-special) series of dimension
\[ mn-2d-p \]
to a complete series of dimension
\[ mn-p. \]

\leavevmode \Pg{104}For this purpose, taking the case $n=m-2$ for simplicity, it is enough to construct a surface of order $m-2$ that passes through $2d-1$ points of $G$ but not through the remaining one. We get such a surface by taking a cone of order $m-3$ that passes through $d-1$ of the chords of $C$ issuing from $O$ but not through the remaining chord, and adding a plane that passes through one of the two points where the remaining chord meets the curve, but not through the other. We know that there is such a cone of order $m-3$ from the familiar theorem that the double points of a plane curve of order $m$ (the projection of $C$) impose independent conditions on the curves of order $m-3$ required to be adjoint to it.

We conclude, then: \textit{an irreducible space curve of order $m$ and genus $p$, without multiple points, imposes}
\[ mn-p+1 \]
\textit{linear conditions on surfaces of order $n\geq m-2$ that are to contain it.}

With slight modifications, the calculation of the postulation of a curve given above extends to space curves with multiple points, and to reducible curves as well. Let us first consider the case most important for us, that of a \textit{curve $C$} (of order $m$ and genus $p$) \textit{with a certain number $t$ of triple points,} whose tangents do not lie in the same plane; we will still assume the curve to be irreducible. Here we first prove that the $t$ points just mentioned impose $4t$ independent linear conditions on the surfaces $\Phi$ of sufficiently high order $n$ that are required to have them as double points, and then that the $\Phi$ passing doubly through the $t$ triple points of $C$ cut out on $C$ (away from these points) a complete (non-special) series, so that \textit{the postulation of the curve $C$ for the $\Phi$ of sufficiently high order $n$ is}
\[ 4t+nm-6t-p+1=nm-2t-p+1. \]

The first assertion is evident, since assigning a double point at a given position imposes $4$ linear conditions that the surface must satisfy; the second is justified by the same reasoning as for the curves $C$ without multiple points.

We find the postulation of $C$ in much the same way when \textit{$C$ has a certain number $\tau$ of double points} (nodes): here too it is best to have the $\Phi$ first pass through these $\tau$ points, which imposes $\tau$ linear conditions and reduces the number of intersections with $C$ by $2\tau$; thus \textit{the postulation} of $C$ for the $\Phi$ of order $n$ is
\[ \tau+nm-2t-2\tau-p+1=nm-2t-\tau-p+1. \]

\leavevmode \Pg{105}Finally, we want to extend this formula to the case where the curve $C$ breaks up into several parts, with orders $m_1, m_2, \Dots$ and corresponding genera $p_1, p_2, \Dots$.

For simplicity, let us take the case of only two components $C_1$ and $C_2$, which may be connected at simple crossings, that is, double points of the composite curve $C=C_1+C_2$, or at some of the triple points of $C$ that are double for one component and simple for the other. First note that the surfaces $\Phi$, of sufficiently high order $n$, passing doubly through the triple points of $C$ and simply through its double points, cut out complete (non-special) series on both $C_1$ and $C_2$. Indeed, drop the conditions on the $\Phi$ that concern passing through the double or triple points of $C_2$: the resulting $\overline{\Phi}$ will cut out a complete series on $C_1$. But we may always suppose that so large a system of surfaces $\overline{\Phi}$ passes through a group of this series that we can satisfy the omitted conditions and so find a $\Phi$ passing through that group. We can say more: not only are the series cut out by the $\Phi$ on $C_1$ and $C_2$ each complete on its own, but the series we get on the reducible curve is also complete, since we can pair any group of the given series on $C_1$ with a group on $C_2$; in other words, when we consider the $\Phi$ passing through a group of the series on $C_1$ and another group paired with it from the series on $C_2$, the two taken arbitrarily, this does not force these $\Phi$ to contain either curve. To see this, we can go back to the plane by the same procedure we used when $C$ was irreducible, invoking the proposition that ``on a reducible plane curve the adjoint curves of sufficiently high order always cut out a complete series''.

We have thus shown that for the surfaces $\Phi$ of sufficiently high order, passing as we have said through the points of connection of the components of $C$, the postulation of the curve $C$ is the sum of the postulations of its components. It remains only to compute these postulations. To that end let $m_1$ and $m_2$ be the orders, and $p_1$ and $p_2$ the genera, of these components. If we disregard the fixed points assigned to the $\Phi$, the series cut out on $C_1$ and $C_2$ would have orders $nm_1$ and $nm_2$, and dimensions $nm_1-p_1$ and $nm_2-p_2$. But a double point of $C=C_1+C_2$ lowers the dimension of the system of $\Phi$ by $1$ and lowers the sum of the orders of the two series cut out on $C_1$ and $C_2$ by $2$ in all, whether it is a double point of one of the irreducible components of $C$ or a simple point common to both. Similarly, a triple point of the composite curve $C$, since it must be \Pg{106}double for the $\Phi$, lowers the dimension of the system of $\Phi$ by $4$ and lowers the sum of the orders of the series the system cuts out on $C_1$ and $C_2$ by $6$ in all, whether it is double for one and simple for the other, or triple for one of them. In short, we see that the $t$ triple points of the curve $C$ and its $\tau$ double points have the same effect as in the case of an irreducible curve $C$. So the postulation of $C$ is given by the same formula as before, involving the $t$ triple points of $C$ and its $\tau$ double points, with the following changes. In place of the series of order $x=mn-6t-2\tau$ cut out by the $\Phi$ on the irreducible curve $C$, we must consider the two series cut out on $C_1$ and $C_2$, whose orders we denote by $x_1$ and $x_2$; and in place of the dimension $x-p$ of that series we have the sum of the dimensions of the two series on $C_1$ and $C_2$, namely
\[ x_1-p_1+x_2-p_2. \]
But whereas in the earlier case the postulation of $C$ was given by $x-p+1$, now we get this postulation by adding the postulations of $C_1$ and $C_2$, so it will be
\[ x_1-p_1+1+x_2-p_2+1=x-(p_1+p_2)+2. \]

In conclusion, the postulation of the curve $C=C_1+C_2$ for surfaces of sufficiently high order $n$ is given by
\[ mn-2t-\tau-(p_1+p_2)+2. \]

This formula reduces to the one we wrote for irreducible $C$ if, in place of the genera $p_1$ and $p_2$ of the components $C_1$ and $C_2$ of $C$, we introduce the genus $p$ of the composite curve, calculated, following Noether, on the assumption that the components have no points of connection\Note{1}{s064L-1}{As it is, these points have been removed by assigning them as base points to the $\Phi$.}:
\[ p=p_1+p_2-1. \]

Here is the general result for \textit{a curve of order $m$ made up of $h$ irreducible curves of genera $p_1, p_2, \Dots p_h$, with $t$ triple points (with generic tangents) and $\tau$ double points; the postulation of the curve for surfaces of sufficiently high order $n$ is}
\[ nm-2t-\tau-p+1, \]
\textit{where}
\[ p=p_1+p_2+\Dots+p_h-h+1 \]
\textit{denotes the genus of the composite curve on the assumption that its parts are not connected to one another.}

\Opens{107}%
\Sec{sec.IV.3}{3}{The dimension of the systems of surfaces adjoint to a given one.}{The dimension of the systems of surfaces adjoint to a given one}

Take a surface $F$ of a certain order $n$ in ordinary space, with normal singularities: a nodal double curve with triple points whose tangents are not coplanar and, if we wish, double points as well\Note{1}{s064R-1}{We may assume from the outset that the given surface $F$ has an irreducible double curve with no crossings: $\tau=0$ (cf.~\textit{Introduzione, ecc.}, \S~5). It can be useful, however, to develop the formulas also in the case $\tau>0$.}. Let us find the number $N_m$ of linearly independent surfaces adjoint to $F$ of sufficiently high order $m=n-4+s$. Denoting these surfaces again by $\Phi_m$, and writing $d$ for the order of the double curve of $F$, $\varrho$ for its genus, $t$ for the number of triple points, and $\tau$ for the number of double points, we find that the number $N_m$ of $\Phi_m$ is
\[ N_m=\binom{m+3}{3}-(dm-2t-\tau-\varrho+1); \]
so the difference $N_m-N_{m-1}$ is given by
\[ N_m-N_{m-1}=\binom{m+2}{2}-d. \]

The meaning of this relation is that \textit{the adjoint surfaces $\Phi_m$ of sufficiently high order cut out on a plane the complete linear system of curves $\varphi_m$ adjoint to the section of $F$.}

Indeed, we can get the dimension $N_{m-1}-1$ of the system $\lvert\Phi_{m-1}\rvert$ from the dimension $N_m-1$ of the system of $\Phi_m$ by splitting off a plane from the latter; splitting off the plane imposes exactly $r+1$ linear conditions when $r$ is the dimension of the system cut out by the $\Phi_m$. In this case, then, we find
\[ \begin{aligned} r+1&=\binom{m+2}{2}-d,\\ r&=\frac{m(m+3)}{2}-d, \end{aligned} \]
which is the dimension of the complete system of $\varphi_m$ adjoint to the plane section of $F$.

From now on we will say that the number $N_m$ defined by the formula above gives, in every case, the \textit{virtual number of surfaces $\Phi_m$ adjoint to $F$}: we know that when $m$ is sufficiently high, the virtual number equals the effective number of $\Phi_m$, whereas for smaller values of $m$ they can differ. It is important to note, however, that \textit{for $m\geq n-4$ the effective number of surfaces adjoint to $F$ is always $\geq N_m$.}

\leavevmode \Pg{108}To prove this, we start from a value of the order $m$ for which the effective number of $\Phi_m$ equals the virtual number $N_m$ and for which $m\geq n-3$.

From the number of $\Phi_m$ adjoint to $F$, we get the number of $\Phi_{m-1}$ by subtracting the dimension $r$ of the system cut out by the $\Phi_m$ on a plane, plus one. If this system is the complete system of $\varphi_m$ adjoint to the plane section, the effective number of $\Phi_{m-1}$ still equals the virtual number. If instead there is a difference, the system of $\varphi_m$ cut out by the $\Phi_m$ on a plane cannot be complete, and then
\[ r<\frac{m(m+3)}{2}-d, \]
so the effective number of $\Phi_{m-1}$ turns out to be greater than $N_{m-1}$. We can apply this reasoning as long as $m\geq n-3$, since on this assumption the complete system of curves adjoint to the plane section of $F$, of order $n$, is regular, that is, has dimension $\frac{m(m+3)}{2}-d$ and no larger, the double points of the plane section of $F$ imposing independent conditions on the curves $\varphi_m$ that have to pass through them. But if we take $m=n-4$, the system of $\varphi_{n-4}$ adjoint to the section of $F$ turns out to be superabundant, so the preceding reasoning no longer applies.

We will call the virtual number of linearly independent canonical curves, that is, the number $N_{n-4}$ of adjoint surfaces $\Phi_{n-4}$, the \textit{numerical} or \textit{arithmetic genus} $p_a$ of the surface $F$; where necessary, we will distinguish the surface genus of the same $F$, which we defined in the preceding chapter, from the arithmetic genus by calling it the \textit{geometric genus}: $p_g$.

From what we have seen above we can say that \textit{the arithmetic genus of the surface $F$ is in every case less than or equal to the geometric genus:}
\[ p_a\leq p_g. \]

We will see shortly that the arithmetic genus is invariant under birational transformations of the surface $F$. For now let us write the value of this character in terms of the postulation formulas established above:
\[ p_a=\binom{n-1}{3}-(n-4)d+2t+\tau+\varrho-1. \]

Consequently, the number of linearly independent surfaces $\Phi_{n-4+s}$ adjoint to $F$ can be expressed as \Pg{109}follows:
\[ \begin{aligned} N_{n-4+s}&=\binom{n-1+s}{3}-(n-4+s)d+2t+\tau+\varrho-1\\ &=p_a+\binom{n-1+s}{3}-\binom{n-1}{3}-sd. \end{aligned} \]

So the linear system of intersections of these adjoints $\Phi_{n-4+s}$ with $F$ will in general have dimension
\[ N_{n-4+s}-1-\binom{s-1}{3} =p_a+\binom{n-1+s}{3}-\binom{n-1}{3}-\binom{s-1}{3}-sd-1, \]
since $\binom{s-1}{3}$ (which vanishes for $s=1,2,3$) is the number of linearly independent surfaces of order $s-4(\geq 0)$, that is, the dimension of the system of surfaces $\Phi_{n-4+s}$ that pass through one and the same intersection with the surface $F$ of order $n$. The dimension we have just written for the system of sections made by the $\Phi_{n-4+s}$ can be put in a very simple form by introducing the genus $\pi_s$ of the curves cut out on $F$ by surfaces of order $s$. Let us first compute this $\pi_s$ from the genus $\pi$ ($=\pi_1$) of the plane sections of $F\Sic{55}$. We have
\[ \pi_s=s\pi+\frac{s(s-1)}{2}n-s+1, \]
and if we substitute for $\pi$ its value
\[ \pi=\frac{(n-1)(n-2)}{2}-d, \]
we get
\[ \begin{aligned} \pi_s&=s\left[\frac{(n-1)(n-2)}{2}-d\right]+\frac{s(s-1)}{2}n-s+1\\ &=\frac{s(n-1)(n-2)}{2}+\frac{s(s-1)}{2}n-s+1-sd. \end{aligned} \]

But we have
\[ \begin{aligned} \frac{s(n-1)(n-2)}{2}+\frac{s(s-1)}{2}n\Sic{56}-s+1&{}\\ &=\binom{n-1+s}{3}-\binom{n-1}{3}-\binom{s-1}{3}, \end{aligned} \]
so
\[ N_{n-4+s}-1-\binom{s-1}{3}=p_a+\pi_s-1. \]

We conclude that \textit{the linear system cut out on $F$ by the surfaces $\Phi_{n-4+s}$ of order $n-4+s$, the adjoint of the system \Pg{110}$|C_s|$ cut out by surfaces of order $s$, has dimension, for sufficiently high $s$,}
\[ p_a+\pi_s-1, \]
where $\pi_s$ denotes the genus of $|C_s|$, the $s$-fold multiple of the system of plane sections.

\Sec{sec.IV.4}{4}{The arithmetic genus.}{The arithmetic genus}

Let us stay with a surface $F$ in ordinary space, of a certain order $n$ and with normal singularities. We want to find the dimension of the system $|C'|$ adjoint to an irreducible linear system $|C|$ on $F$. First recall that the adjoint curves $C'$ cut out canonical groups on a $C$; when we split off $C$ from $|C'|$, we get the canonical system $|K|$ of dimension $p_g-1$, so there must be $\infty^{p_g}$ curves $C'$ through the canonical group of intersection of a $C'$ with a $C$. It follows that the dimension of the system $|C'|$ is in every case given by
\[ r=p_g+\pi-1-\delta(C), \]
where $\delta(C)$ denotes the deficiency of the series cut out by the $C'$ on a $C$; in particular, we have $\delta(C)=0$ and
\[ r=p_g+\pi-1 \]
if $|C'|$ cuts out on $C$ the complete series $g^{\pi-1}_{2\pi-2}$.

A priori the deficiency $\delta(C)$ depends on the choice of the system $|C|$; but we can see a fundamental inequality by considering the sum of two irreducible linear systems (at least $\infty^1$)\Note{1}{s066L-1}{If they are two pencils, they are understood to be distinct, so that $|C+L|$ is also irreducible.}, $|C|$ and $|L|$.

Indeed, we have
\[ \delta(C)\leq\delta(C+L). \]

For simplicity we will suppose that the systems $|C|$ and $|L|$ have no base points on the surface $F$. We start from the fundamental relation
\[ |(L+C)'|=|L+C'|=|L'+C|. \]

By this relation we get the system $|C'|$ from $|(L+C)'|$ by splitting off the curve $L$, and this imposes a number of linear conditions equal to the dimension of the series cut out by $|(L+C)'|$ on $L$, plus one.

\leavevmode \Pg{111}Now the series in question on $L$ is the sum of the canonical series $(LL')$ and the series cut out by $|C|$, which certainly has order greater than zero, since both systems $|C|$ and $|L|$ have dimension greater than or equal to one. \NP{} With this in mind, let $\pi$ denote the genus of $|C|$, $\varrho$ the genus of $|L|$, and $i$ the number of intersections $(LC)$. Then the genus of $|L+C|$ will be
\[ \pi'=\pi+\varrho+i-1, \]
and the dimension of $|(L+C)'|$ will therefore be
\[ p_g+\pi'-1-\delta(L+C)=p_g+\pi+\varrho+i-2-\delta(L+C). \]

The dimension of $|C'|$, on the other hand, is
\[ p_g+\pi-1-\delta(C). \]

As we said, the difference between the two dimensions is the dimension of the non-special series $g$ that $|(L+C)'|$ cuts out on $L$\Sic{58}, plus one. If the series $g$ is complete and thus has dimension
\[ 2\varrho-2+i-\varrho=\varrho+i-2, \]
we have at once
\[ \delta(C)=\delta(L+C); \]
if instead $g$ is deficient, its deficiency gives the difference $\delta(L+C)-\delta(C)$. In either case we have:
\[ \delta(C)\leq\delta(L+C). \]

The reasoning still holds when the two systems $|C|$ and $|L|$ have base points on $F$. The base points common to the two systems, or the base points of $|C|$ that do not belong to $|L|$, have no effect a priori. If there is a base point of $|L|$ that does not belong to $|C|$, and so, at least virtually, not to $|C'|$ either, the neighborhood of the point (viewed as an infinitesimal curve) would have to be added to $|C'|$, which does not increase its dimension; so the preceding conclusion extends to this case too.

Let us note further that our assumption that $L$\Sic{59} belongs to an irreducible system of at least $\infty^1$ is more than we need: in fact, $L$ may even be an isolated curve made up of several parts $L_1, L_2, \ldots$, provided none is fundamental for the system $|C|$ and provided that adding $L_1, L_2, \Dots$ to $|C|$ in turn gives irreducible linear systems of higher dimension. Indeed, we can split off $L$ from $|(L+C)'|$ by splitting off its parts $L_1, L_2 \ldots$ in turn, and if these are not fundamental for $|C|$, the series cut out on them, whose dimensions we need, will always be non-special, since they contain the canonical series.

\leavevmode \Pg{112}Now recall that we calculated the dimension of the system cut out on $F$ by the adjoint surfaces for sufficiently high $s$: we will do well to denote this system, which is the adjoint of the $s$-fold system of plane sections, by $|L'_s\Sic{60}|$ here. Writing $\pi_s$ for the genus of $|L_s|$, we found that the dimension of the system $|L'_s|$ is
\[ p_a+\pi_s-1. \]

On the other hand, it can be expressed in terms of the geometric genus $p_g$ and the deficiency of the series cut out by $|L'_s|$ on $L_s$, for it is
\[ p_g+\pi_s-1-\delta(L_s). \]

From this it follows that
\[ \delta(L_s)=p_g-p_a, \]
where $s$, as we said, is sufficiently large.

With this in hand, take on $F$ any irreducible system of at least $\infty^1$, $|C|$, of a certain genus $\pi$, which, as usual, we suppose has no base points. Clearly, for sufficiently high $s$ there are surfaces of order $s$ through a $C$, and so $|C|$ is contained in $|L_s|$, which in fact is the sum of $|C|$ and another irreducible system $|M|=|L_s-C|$.

We therefore conclude that
\[ \delta(C)\leq\delta(L_s). \]

This conclusion extends easily to the case where $|C|$ has base points of certain multiplicities $i_1, i_2, \ldots$. Indeed, for a sufficiently high value of $s$, we can always require the system $|L_s|$ to have the same base points as $|C|$ with the same multiplicities, thus constructing a system $|\bar{L}_s|$ that contains $|C|$ and is such that the residual system $|M|=|\bar{L}_s-C|$ is in fact an irreducible linear system. Now we may suppose that the base points of $|\bar{L}_s|$ impose $\frac{i(i-1)}{2}$ independent linear conditions on the adjoint curves $L'_s$ required to pass through an $i$-fold point with multiplicity $i-1$. We will thus have a linear system $|\bar{L}_s|$ with the same base points as $|C|$ for which we still have
\[ \delta(\bar{L}_s)=p_g-p_a. \]
And as before we deduce that
\[ \delta(C)\leq\delta(\bar{L}_s). \]

In this way we have proved the following: \textit{on the surface $F$ the deficiency of the} (canonical) \textit{series that the system adjoint to an irreducible linear system $|C|$ cuts out on a generic $C$ has a maximum value, \Pg{113}which is an intrinsic character of the surface and equals the difference $p_g-p_a$ between its geometric and arithmetic genera.} This \textit{maximum} is reached for a class of linear systems on $F$ that in any case includes the \textit{sufficiently large systems}, that is, those that contain a multiple of very high order of another irreducible system. In fact, this class is defined in such a way that ``every irreducible linear system \textit{larger} than another in the class (that is, one that contains it in part) belongs to the same class''.

A priori the only other possibility is a second, restricted class of linear systems $|C|$ for which the deficiency of the (canonical) series cut out on $C$ by $|C'|$ stays below the maximum.

It follows from what we have said that \textit{the arithmetic genus $p_a$ of a surface}, defined directly by the postulation formulas~(on the given surface or on a transform with normal singularities), is a character of the surface itself, \textit{invariant under birational transformations}, not only when $p_a=p_g$ but also when $p_a<p_g$.

We should, however, distinguish the two cases by calling \textit{regular surfaces} those for which $p_a=p_g$, and \textit{irregular} (of irregularity $p_g-p_a$) those for which $p_a<p_g$.

For both kinds of surface the result we have reached contains the extension (from series on a curve to systems on a surface) of the Riemann--Roch theorem, so far limited to linear systems $|C'|$ that are adjoint to other irreducible systems $|C|$ (of genus $\pi$ and degree $n$). The dimension of $|C'|$, or at least a lower bound for it, is calculated in terms of the genus of $|C|$ by the formula:
\[ r'\geq p_a+\pi-1. \]

But the same $r'$ is easy to express in terms of the characters, genus $\pi'$ and degree $n'$, of the system $|C'|$. Indeed---writing $p^{(1)}$ for the (relative) linear genus of the surface $F$, and supposing for simplicity that $|C|$ and $|C'|=|C+K|$ have no base points on $F$---we have
\[ \begin{aligned} \pi'&=\pi+p^{(1)}+2\pi-2-n-1=3\pi-3-n+p^{(1)}\\ n'&=n+(p^{(1)}-1)+4\pi-4-2n=4\pi-5-n+p^{(1)}, \end{aligned} \]
and hence
\[ \pi-1=n'-\pi'+1. \]

Thus the dimension of the system $|C'|$ is
\[ r'\geq p_a+n'-\pi'+1, \]
\Pg{114}and similarly, if $|C|$ itself is adjoint to another irreducible system, its dimension will be
\[ r\geq p_a+n-\pi+1. \]

We will see later how this \textit{fundamental inequality}, which constitutes the \textit{Riemann--Roch theorem for adjoint linear systems}, extends, with a slight modification, to all linear systems on a surface of arithmetic genus $p_a$. We will therefore call \textit{regular} any complete non-special linear system whose dimension is given by \textit{equality} in the preceding formula, and \textit{superabundant} a system for which the \textit{inequality} is strict.

\Sec{sec.IV.5}{5}{Supplements.}{Supplements}

In the developments above, we dealt with a surface $F$ in ordinary space with normal singularities: on this assumption we found the postulation of the adjoint surfaces, which are required to pass simply through the double curve of $F$. But there is no difficulty in extending our considerations to surfaces with higher singularities as well. If we follow the route taken in the preceding sections, we will be led first of all to extend the postulation formulas by determining (with Noether) the number of conditions a curve of order $m$ and genus $p$ imposes on surfaces of sufficiently high order $n$ required to contain it with multiplicity $s$. This number is\Note{1}{s068L-1}{Cf. also \textsc{L. Campedelli}, \textit{\Lang{italian}{Sulla postulazione di una curva $i$-pla.}} (Rend. Circolo Matematico di Palermo, vol.~55, 1931).}:
\[ \frac{s(s+1)}{6}[(3n-4s+4)m-(2s+1)(p-1)]. \]\Note{2}{s068L-2}{This must be modified if the curve has multiple points.}

Similarly, we must find the number of conditions imposed on surfaces of a given order by having an isolated multiple point; for an $s$-fold point it is
\[ \binom{s+2}{3}. \]

But as the singularities of $F$ become more complicated, the postulation on which the dimension of the systems of adjoint surfaces depends becomes harder to calculate, as we can already see from what we said about the virtual effect of the proper multiple points of $F$ on the genus. It is therefore useful to point out a quicker route, independent of the nature of the singularities of the surface $F$. \Pg{115}In every case we will write $n$ for the order of $F$, $\pi$ for the genus of its plane sections, and $n_s$ and $\pi_s$ for the characters of the $s$-fold system cut out on $F$ by surfaces of order $s$.

Let us first note that if the arithmetic genus $p_a$ has been found (by reference to a transform of $F$ with normal singularities), we know a priori the dimension of the systems of surfaces adjoint to $F$, and we can say that the adjoint surfaces $\Phi_{n-3+s}$ for sufficiently large $s$ cut out on $F$ a complete linear system of dimension
\[ p_a+\pi_{s+1}\Sic{61}-1, \]
which in turn cuts out a complete series of order $2\pi-2+sn$ on the plane section $C$ of $F$. The $\Phi_{n-3+s}$ therefore cut out on every plane the complete system of curves of order $n-3+s$ adjoint to the plane section $C$.

With this in hand we see that \textit{the dimensions of the linear systems of surfaces $\Phi_{n-3+s}$ adjoint to $F$, for sufficiently large $s$, form a third-order arithmetic progression whose difference is}
\[ \pi+sn+\frac{s(s-3)}{2}. \]

Continuing this progression to smaller values of $s$ defines in every case the \textit{virtual expression} for the number of linearly independent adjoint surfaces of a given order, and in particular for the \textit{arithmetic genus} $p_a$.

In this sense, we can say that this arithmetic progression, itself a consequence of the postulation formulas, takes the place of actually knowing those formulas\Note{1}{s068R-1}{Whether or not the base group assigned to the $\Phi$ consists of the singularities of a surface $F$ to which the $\Phi$ are required to be adjoint, one can prove that the numbers giving the dimension of the system of surfaces $\Phi$ of sufficiently high order required to pass with certain multiplicities through the points and curves of an assigned base group always form a similar third-order arithmetic progression. Knowing this progression can in many cases make up for not actually knowing the postulation formulas. Cf.~\textsc{G. Castelnuovo}, \textit{\Lang{italian}{Alcuni risultati sui sistemi lineari di curve appartenenti ad una superficie algebrica.}} Mem. Soc. It. delle scienze (detta dei XL), series III, vol.~10, 1896. Reprinted in ``Memorie scelte'', p.~335.}. \NP{} Let us return to the systems of surfaces $\Phi_{n-3+s}$ adjoint to $F$.

Let $h\geq0$ be the smallest number such that for $s\geq h$ these systems cut out on a plane all the adjoint curves of the same order. This means that, unless $h=0$, the system of $\Phi_{n-3+h-1}$ (which is of order greater than or equal to $n-3$) cuts out on a plane an incomplete system of adjoint curves, with \Pg{116}deficiency $\delta_{h-1}>0$. For $s<h-1$ the systems of $\Phi_{n-3+s}$ ($s=0, 1, \Dots\ h-2$) cut out on the same plane systems of adjoint curves, complete or not, that a priori we may suppose have deficiencies
\[ \delta_0\geq0,\quad \delta_1\geq0,\quad \Dots,\quad \delta_{h-2}\geq0. \]

Now we have seen that corresponding to the deficiency $\delta_{h-1}$ there is an increase of exactly $\delta_{h-1}$ over the virtual expression for the dimension of the system of adjoint surfaces of order $n-3+h-2$ and for that of the system of curves they cut out on $F$; the latter dimension is
\[ p_a+\pi_{h-1}\Sic{63}-1+\delta_{h-1}. \]

Similarly, if $\delta_{h-2}>0$, there is a like increase of $\delta_{h-2}$ in the dimension of the system cut out by the $\Phi_{n-3+h-3}$, which will be
\[ p_a+\pi_{h-2}-1\Sic{64}+\delta_{h-2}+\delta_{h-1}. \]

Finally, the dimension of the canonical system cut out by the $\Phi_{n-4}$ is
\[ p_g-1=p_a-1+\delta_0+\delta_1+\Dots+\delta_{h-1}. \]

That is, \textit{the irregularity $p_g-p_a$ of the surface equals the sum of the deficiencies of the systems of curves cut out on a plane by the surfaces adjoint to $F$, of order}
\[ n-3+s\qquad \text{for}\qquad s=0,1\Sic{65},2,\Dots. \]

We can make the preceding statements a little more precise by first proving that \textit{if the adjoint surfaces of an order greater than or equal to $n-2$ cut out on a plane the complete system of adjoint curves of the same order, the same holds for all linear systems of adjoint surfaces of higher order.} (We will then see how the statement extends to $s=0$, that is, to the case where the adjoint surfaces of order $n-3$ cut out on a plane the complete system of adjoints of this order.)

To prove the theorem just stated, we can pass from the systems of surfaces $\Phi$ to the systems of curves they cut out on $F$, and then to the series these systems cut out on a plane section $C$ of $F$. It is enough to establish that ``if the curves of the system $|sC+C'|$, for $s\geq1$, cut out the complete series on $C$, the series cut out on $C$ by the curves of $|(s+1)C+C'|$ is certainly complete as well''.

Let us first suppose that $s>1$ and, for simplicity, take $s=2$. Our hypothesis, then, is that the curves of $|2C+C'|$, the sections of the adjoints $\Phi_{n-1}$, cut out on $C$ the complete series $g$ of order $2\pi-2+2n$ determined by the adjoint curves $\varphi_{n-1}$. And clearly it is enough to show that the minimal sum of this $g$ and the series cut out by lines is necessarily complete.

\leavevmode \Pg{117}In short, what we need to establish (with \textsc{Castelnuovo}) is the following:

\textit{Lemma on the completeness of the sum of two series on a curve.}

On a curve of genus $\pi$, add to a complete, non-special series $g_m$ of a certain order $m$ a series $g_n$ of at least $\infty^1$ with no fixed points, contained in $g_m$ and whose residual series with respect to it is non-special; the minimal sum of $g_m$ and $g_n$ is necessarily complete.

Indeed, add to $g_m$, which has dimension $m-\pi$, two groups $G$ and $G'$ of $g_n$, taking them as fixed: we get two linear series of order $n+m$ and dimension $m-\pi$ whose common series consists of the $2n$ fixed points making up the group $G+G'$ and the groups of $|g_m-g_n|$, which is a series of order $m-n$, assumed to be non-special and hence of dimension
\[ m-n-\pi. \]

Thus our two series, with the groups $G$ and $G'$ fixed, will be contained in a series of minimum dimension
\[ m+n-\pi, \]
which therefore turns out to be complete, Q.E.D.

This lemma applies immediately to the case $h\geq2$. But with a slight modification the reasoning extends to $h=1$ (though not to $h=0$). What we need to prove is that, on adding the series cut out by lines to the series $g_{2\pi-2+n}$ cut out on $C$ by the adjoint curves $\varphi_{n-2}$, we always get, as the minimal sum, the complete series cut out by the $\varphi_{n-1}$.

Indeed, add to $g_{2\pi-2+n}$ two fixed groups $G$ and $G'$ cut out by two lines $a$ and $a'$ of the plane. We get two linear series of dimension $\pi-2+n$ whose common series is the canonical $g^{\pi-1}_{2\pi-2}$ (not of dimension $\pi-2$, but of dimension $\pi-1$): the minimal sum of the two series with the two fixed groups $G$ and $G'$ is now a series of order $2\pi-2+2n$ and dimension $\pi-2+2n-1$ rather than $\pi-2+2n\Sic{66}$. This incomplete series is cut out on $C$ by the system of all the $\varphi_{n-1}$ through the common point of the lines $a$ and $a'$. Now the smallest linear system that contains two systems of $\varphi_{n-1}$ with different base points is the complete system of all the $\varphi_{n-1}$. It follows that the minimal sum of the series $g_{2\pi-2+n}$ and the series cut out by the lines of the plane is necessarily the complete series cut out by the $\varphi_{n-1}$.

\Sec{sec.IV.6}{6}{Note on the conditions for a surface to be regular.}{Note on the conditions for a surface to be regular}

We have seen that, given a surface $F$ of order $n$ in ordinary space, which for simplicity we suppose has \Pg{118}normal singularities, if the $\Phi_{n-2}$ adjoint to it, of order $n-2$, cut out on a plane the complete system of curves adjoint to the section of $F$, the same holds for the adjoint surfaces $\Phi_{n-2+r}$ of order $>n-2$; in this case, then, the irregularity $p_g-p_a$ of the surface equals the deficiency of the (canonical) series cut out on the plane sections $C$ of $F$ by the $\Phi_{n-3}$. In particular, if the $\Phi_{n-3}$ cut out the complete canonical series on these $C$, the irregularity $p_g-p_a=0$, that is, the surface $F$ is regular.

But the criterion of regularity established in this way by \textsc{Enriques} can be reduced to a simpler one.

\textit{The surface $F$, of order $n$ in ordinary space, is regular $(p_a=p_g)$ if the surfaces $\Phi_{n-3}$ of order $n-3$ adjoint to it cut out the complete canonical series on a plane section.}

We will give a brief sketch of the proof that \textsc{Castelnuovo}\Note{1}{s070L-1}{\textit{\Lang{italian}{Alcune proprietà fondamentali dei sistemi lineari di curve tracciati sopra una superficie algebrica.}} Annali di Mat., series II, vol.~25 (1897). Cf.~\textit{Memorie scelte.} XXIII.} gave of this theorem. We should first establish the

\textit{Lemma.} -- If a group of $m<n$ points of our surface $F$, chosen from the $n$ points cut out by a line $a$, belongs to a special series $g_m^h$ of dimension $h\geq1$ on a plane section $C$ through $a$, the same holds for every other section of $F$ by any plane through $a$.

This follows at once from the assumption that the $\Phi_{n-3}$ cut out the complete canonical series on the plane sections $C$ of $F$. Indeed, by the Riemann--Roch theorem, a group of this $g_m^h$ on $C$ imposes exactly $m-h$ conditions on the canonical groups of $C$ required to contain it, or equally on the $C'$ required to contain it. But the number of such conditions is independent of which particular $C$ we choose from the pencil cut out on $F$ by the planes through $a$.

On the strength of this lemma we can see that ``if the $\Phi_{n-3}$ cut out the complete canonical series on the plane sections $C$ of $F\Sic{67}$, the characteristic series of the complete system $|C|$ turns out to be complete''. \NP{} We know that the complete system $|C|$ can be constructed on $F$ by means of the linear system of all the adjoints $\Phi_{n-2}$ that pass through the section $C'$ of a $\Phi_{n-3}$ (the residue theorem). So it is enough to show that these $\Phi_{n-2}$ through a $C'$ cut out on a plane the complete series of curves $\varphi_{n-2}$ of order $n-2$ adjoint to the section of $F$.

To this end, let us try to construct a surface $\Phi_{n-2}$ adjoint to $F$ as the locus of a curve $\varphi_{n-2}$ of the same order $n-2$, adjoint to the section $C$ by a plane $\alpha$ varying in a pencil whose axis is a generic line $a$ in space not meeting $C'$. We require $\varphi_{n-2}$: \Pg{119}1) to pass through the $2\pi-2$ points of a canonical group cut out by $C'$; \NP{} 2) to pass through $s-1$ points, $A_1, A_2, \Dots A_{s-1}$, chosen from the $n$ points common to $C$ and the line $a$, where $s$ denotes the dimension of the completed characteristic series of $C$, that is, the dimension of the complete series to which the $g_n$ cut out on $C$ by the lines of the plane $\alpha$ belongs;

3) and finally to be tangent to a plane $\gamma$ passing through a point $A_1$ of this group of $s-1$ points and not containing $a$.

In a generic plane through $a$, conditions 1) and 2) determine a pencil of curves $\varphi_{n-2}$ that includes the curve consisting of the line $a$ and the $\varphi_{n-3}$ through the canonical group on $C$ cut out by $C'$. Adding condition 3) determines \textit{one} curve $\varphi_{n-2}$ in the plane; as this plane varies, the $\varphi_{n-2}$ so constructed will trace out a surface $\Phi_{n-2+h}$ adjoint to $F$ which a priori may be of order $n-2+h>n-2$, passing $h$ ($>0$) times through the line $a$. For our purpose we must prove that $h=0$. We therefore assume $h>0$ and show that this leads to a contradiction.

To this end, notice that, since $h>0$, at a point $A_s$ of $a$ there will be $h$ planes tangent to $\Phi_{n-2+h}$, any one of which, $\bar{\alpha}$, will cut this surface in a curve consisting of the line $a$ counted $h$ times and a $\varphi_{n-2}$ through the $s$ points $A_1A_2\Dots A_{s-1}A_s$. Now we can put $A_s$ at one of the $n-(s-1)$ intersections of the surface $F$, or of the curve $\bar{C}$ cut out by $\bar{\alpha}$, with $a$, other than $A_1A_2\Dots A_{s-1}$: since the $\bar{\varphi}_{n-3}$ cut out by $\bar{\alpha}$ does not pass through $A_1$ (as $a$ does not meet $C'$), the group of points $A_1A_2\Dots A_s$ must belong not just to one curve but to a pencil of curves $\varphi_{n-2}$ adjoint to the section $\bar{C}$ of $F$ by $\bar{\alpha}$, and hence the group must belong to a special $g_s^1$, of dimension (at least) 1. But this cannot happen in a particular plane $\bar{\alpha}$ through $a$ without happening in all the planes $\alpha$. We conclude, therefore, that $h=0$, and so we succeed in constructing a surface $\Phi_{n-2}$ adjoint to $F$ that satisfies the following conditions:

1) to pass through a curve $C'$ cut out on $F\Sic{69}$ by an adjoint $\Phi_{n-3}$; \NP{} 2) to pass through $s-1$ of the $n$ points of intersection of $F$ with a line $a$;

3) to be tangent to a plane $\gamma$ through one of these points.

By varying the points in condition 2), we can get $\infty^{s+1}$ $\Phi_{n-2}$ through $C'$, which cut out on a generic plane $\alpha$ $\infty^s$ curves $\varphi_{n-2}$, that is, all the adjoint curves $\varphi_{n-2}$ through the canonical group $G_{2\pi-2}$ cut out by $C'$. This means that the $\Phi_{n-2}$ through $C'$ cut out on $F$ a linear system $|C|$ of dimension $s+1$ with a complete characteristic series. Q.E.D.

To establish Castelnuovo's theorem, it now suffices to note that ``on a curve $C$ of genus $\pi(>0)$, the minimal sum of the \Pg{120}canonical series $g_{2\pi-2}^{\pi-1}$ and another complete series $g_n^s$, free of fixed points and not composed with an involution, is always complete''.

This follows by observing that a group $G_n$ of the second series imposes $s$ independent conditions on a group of the same $g_n^s$ required to contain it and $n-s$ conditions on a group of the canonical series, hence\Note{1}{s071L-1}{Cf.~\textsc{Castelnuovo}, \textit{\Lang{italian}{Sui multipli di una serie lineare di gruppi di punti appartenente ad una curva algebrica.}} Rendic. Circolo di Palermo, 1893. \textit{Memorie scelte}, VIII.} at least
\[ s+n-s-1=n-1 \]
conditions on a group of the minimal sum series $g_{2\pi-2+n}=g_{2\pi-2}^{\pi-1}+g_n^s$; the dimension of this series therefore exceeds that of the canonical series by (at least) $n-1$, and so is
\[ (n-1)+\pi-1=n+\pi-2: \]
in other words, the minimal series $g_{2\pi-2}^{\pi-1}+g_n^s$ has the dimension of the complete series $g_{2\pi-2+n}^{\pi-2+n}$, and thus coincides with it.

\textit{Note.} -- Castelnuovo's theorem, which expresses the conditions for a surface to be regular in terms of the system $|C|$ of its plane sections, extends readily to irreducible linear systems $|C|$ even when they are not simple, as the author himself observed. We shall therefore have:

\textit{The necessary and sufficient condition for a surface to be regular $(p_a=p_g)$ is that the system $|C'|$ adjoint to an irreducible linear system $|C|$, of genus $\pi>0$ and at least $\infty^2$, cut out the complete canonical series on the generic $C$, that is, that it be of dimension $p_g+\pi-1$.}

\textit{Every complete irreducible linear system on a regular surface has a complete characteristic series.}

We shall meet this last theorem again later as a special case of a property of the deficiency of the characteristic series of complete linear systems on irregular surfaces.

\Sec{sec.IV.7}{7}{Examples of irregular surfaces.}{Examples of irregular surfaces}

The preceding developments can be illustrated by a few examples. For the general surface of order $n$, with no singularities, the adjoint surfaces $\Phi_{n-4}$ are all the surfaces of order $n-4$; the effective number of linearly independent surfaces among them is equal to the virtual number\NoteText{2}{s071L-2}{If we wish to apply the general postulation formulas, we must take the double curve of order $d\Sic{70}=0$ to have genus $\varrho=1$.}
\[ p_g=p_a=\binom{n-1}{3}=\frac{(n-1)(n-2)(n-3)}{6}\NoteMark{2}{s071L-2}. \]

\leavevmode \Pg{121}Thus general surfaces of a given order are regular; in particular, planes, quadrics, and cubic surfaces that are not cones, and hence all rational surfaces, have surface genus
\[ p_g=p_a=0. \]

Now if we require a surface of order $n$ to have a double curve of relatively low order, we again get regular surfaces; if instead we want the surface to have a double curve of rather high order, we find a priori a number of conditions exceeding the number of parameters on which a surface of the given order depends. It is therefore difficult to get examples of irregular surfaces in this way.

But consider a cone $F$ of order $n>2$ and genus $p>0$, and let $O$ be its vertex (an $n$-fold point). Here there are certainly no adjoint surfaces of order $n-4$, since they would have to pass through the point $O$ with multiplicity $n-2>n-4$, so that (as we already know)
\[ p_g=0. \]

For the same reason there are no surfaces $\Phi_{n-3}$ adjoint to $F$, which would have to cut out on it $p_a+p$ linearly independent curves adjoint to the plane sections, so that
\[ p_a+p\leq 0, \]
that is,
\[ p_a\leq -p. \]

But there are adjoint cones $\Phi_{n-2}$ (with $O$ an $(n-2)$-fold point) that cut out on a plane the complete system of curves of order $n-2$ adjoint to the section of $F$. Our results therefore allow us to say that the arithmetic genus is
\[ p_a=-p. \]

We conclude that \textit{ruled surfaces of genus $p$ have arithmetic genus $-p$ and irregularity}
\[ p_g-p_a=p. \]

This theorem is proved by transforming the ruled surface into a cone; but even without making this transformation we can repeat the preceding argument, based on two facts: first, that there are no curves on the surface adjoint to the plane sections $C$; and second, that the curves of $|C+C'|$ (sections cut out by the adjoints $\Phi_{n-2}$) cut out the complete series on a $C$.

The example of ruled surfaces has been known since the early studies of A. \textsc{Cayley}\Note{1}{s071R-1}{\textit{On the deficiency of certain surfaces.} Math. Annalen, vol.~III.} \Pg{122}(1871) and M. \textsc{Noether}, who found that the virtual expression for the genus becomes negative in this case. Later, the first example of an irregular surface with $p_g>0$ was given by G. \textsc{Castelnuovo}\Note{1}{s072L-1}{Cf.~G. \textsc{Castelnuovo}, \textit{\Lang{italian}{Osservazioni intorno alla geometria sopra una superficie.}} Rend. Ist. Lombardo, 1891. Note I. ``Memorie scelte'' no.~XVII.}.

Let us require a surface $F_6$ of order 6 to have 8 triple points $A_1,A_2,\ldots,A_8$ in arbitrarily assigned positions in space. The $F_6$ depend on 83 constants, and imposing a triple point entails 10 linear conditions, so the $F_6$ that pass triply through $A_1,\mathinner{\Dots},A_8$ will be $\infty^3$, and will break up into triples of quadrics (belonging to a pencil) through those 8 points. But instead of taking $A_1,A_2,\mathinner{\Dots},A_8$ in arbitrary positions, suppose they form the base group of a net of quadrics $\Phi_2$. In this case, by taking linear combinations of triples of $\Phi_2$, we get a linear system of irreducible $F_6$, of dimension 9\Note{2}{s072L-2}{It can be proved that the system of $F_6$ with the eight triple points cannot have dimension $r>9$, by calculating $r$ from the dimension of the system that these $F_6$ cut out on a quadric of the net.}. \NP{} Now the $F_6$ constructed in this way turn out to have genus $p_g=3$, since their adjoints of order $6-4=2$ are the quadrics $\Phi_2$ of the net in question. But the 8 base points $A_1,A_2,\mathinner{\Dots},A_8$ impose on the $\Phi_2$ seven independent linear conditions instead of eight, the virtual number of these conditions. The arithmetic genus of the $F_6$ is therefore
\[ p_a=p_g-1=2. \]

It is interesting to note that the example we have constructed is the first in a series of similar examples. In general, one can construct irreducible surfaces of order $2n$ $(n\geq 3)$ that have 8 $n$-fold points at the base points of a net of quadrics: these $F_{2n}$ turn out to be irregular, with genera
\[ p_g=\frac{n(n-1)}{2} \]
and
\[ p_a=n-1. \]

What matters here is that the quadrics of the net cut out on an $F_{2n}$ a linear system composed with elliptic quartics, and these quartics form on $F_{2n}$ an irrational pencil of genus
\[ p_g-p_a=\frac{(n-1)(n-2)}{2}; \]
indeed, the genus of the pencil equals the genus of the osculating cone of the $F_{2n}$ at one of the points $A$, which is itself a base point of the pencil of quartics.

\leavevmode \Pg{123}Let us add that the series of examples just described, given by \textsc{Castelnuovo}, can be generalized, as L. \textsc{Campedelli} (1936)\Note{1}{s072R-1}{L. \textsc{Campedelli}, in Atti R. Accademia di Torino, 1936.} has shown.

The construction of an irreducible $F_{2n}$ with 8 $n$-fold points does in fact depend on constructing a linear pencil of elliptic curves of an order $4m$, where $m$ divides $n$ $(n=ms)$, with 8 $m$-fold\Sic{71} base points on a quadric: this group of base points always lies on an elliptic quartic and gives on it a group that comes from dividing by $n$ the series cut out on the curve by all surfaces of order $2n$. The pencil of elliptic curves in question can be projected from one of its base points onto the plane as a Halphen pencil of curves $C_{3m}$ with 9 $m$-fold base points.

Starting from the pencil just described on a quadric, we get irregular surfaces $F_{2n}$ with 8 $n$-fold points that always have an irrational pencil of genus $p_g-p_a$.

\textit{Note.} -- From the theorem in \S~6 asserting the completeness of the characteristic series of a complete linear system on a regular surface, we see in general that ``a surface with an irrational pencil (of genus $\pi>0$) of curves is irregular''.

More precisely, we shall find that the surface has irregularity $p_g-p_a\geq\pi$. But more of this later.

\Sec{sec.IV.8}{8}{The Riemann--Roch theorem for surfaces: systems larger than the canonical system.}{The Riemann--Roch theorem for surfaces: systems larger than the canonical system}

We have seen that a linear system of degree $n$ and genus $\pi$ adjoint to another, irreducible system on a surface of arithmetic genus $p_a$ has dimension
\[ r\geq p_a+n-\pi+1; \]
even under the restrictive conditions assumed here, this fundamental inequality extends to surfaces the familiar Riemann--Roch theorem for curves. We should first understand what it means to require $|C|$ to be adjoint to another irreducible system. To simplify the discussion, let us suppose that $|C|$ has no base points on the surface $F$, and that the same is true of the system $|L|$ to which it is adjoint. Denoting the canonical system by $|K|$, we have
\[ |C|=|L+K|. \]

\leavevmode \Pg{124}So to require that $|C|$ be adjoint to another system amounts to saying that it contains the canonical system, leaving a residual system $|L|$ of order greater than zero, or, as we shall say, that it is \textit{larger} than the canonical system.

A system $|C|$ larger than the canonical system $|K|$ can always be taken as the adjoint of the system
\[ |L|=|C-K|, \]
but we cannot say a priori that $|L|$ is irreducible. Indeed, there are cases in which, even if we increase the dimension of $|C|$ by multiplying it by an arbitrarily large number, the system $|L|$ always turns out to be reducible, with fixed components not connected to the variable components. This is what happens if $|C|$ is the system of plane sections of a surface $F$ that has a proper multiple point affecting the genus, for example, an isolated multiple point of order $\nu\geq 3$ that represents a fundamental curve $\theta$ of $|C|$, though here it is easy to see that the inequality in question (dimension of $|C|\geq p_a+n-\pi+1$) holds a fortiori. Indeed, if we denote by $\bar{n}$ and $\bar{\pi}$ the characters of the system $|\bar{C}|\Sic{72}=|C-\theta|$, then $|\bar{C}|$ is adjoint to the irreducible system $|\bar{L}|=|L-\theta|$:
\[ |\bar{C}|=|\bar{L}'|. \]
Hence the dimension of $|\bar{C}|$ is
\[ \bar{r}\geq p_a+\bar{n}-\bar{\pi}+1; \]
now the degree of $\theta$ is $-\nu$ and its genus is $\varrho=\frac{(\nu-1)(\nu-2)}{2}\geq 1$, so we have
\[ \begin{aligned} n&=\bar{n}+\nu\Sic{73}\\ \pi&=\bar{\pi}+\varrho+\nu-1, \end{aligned} \]
and consequently the dimension of $|C|$, $r>\bar{r}$, satisfies
\[ r>p_a+n-\pi+1. \]

But to proceed rigorously in full generality, we shall prove that every linear system $|C|$ larger than the canonical system $|K|$ has dimension $r\geq p_a+n-\pi+1$, by using other considerations that apply equally to reducible and irreducible systems $|C|$.

Given a curve $C$, irreducible or reducible, on the surface $F$, we can always assume that requiring the surfaces $\Phi_{n-4+s}$ adjoint to $F$ (of sufficiently high order $n-4+s$) to pass through $C$ does not force them to pass through another curve or through points \Pg{125}outside $C$ and the double curve\Note{1}{s074R-1}{This follows by observing that in the postulation formulas for a composite curve (or for a curve and a group of points), each component imposes an effective number of conditions.}. This being so, the curve $C$ is contained in the system $|L'_s|$ cut out on $F$ by the $\Phi_{n-4+s}$, and gives an irreducible residual system (without base points) with respect to it:
\[ |D|=|L'_s-C|. \]

Now, denoting the dimension of $|L'_s|$ by $r'_s$, and its genus and degree by $\pi'_s$ and $n'_s$, we have found that
\[ r'_s\geq p_a+n'_s-\pi'_s+1 \]
(in fact, here equality holds). By splitting off a curve $D$, we find that the residual system $|C|=|L'_s-D|$ must have dimension
\[ r\geq p_a+n-\pi+1, \]
provided we know that the series cut out by $|L'_s|$ on $D$ is non-special. This is so when $|C|$ is larger than the canonical system $|K|$, whose curves cut out on $D$ groups residual to the characteristic series of $D$.

Let us carry out the calculation, introducing the characters of $D$, its genus $\varrho$ and degree $\nu$, and the number $t$ of intersections of $C$ and $D$. The series cut out by $|L'_s|$ on $D$ has order $\nu+t$ and (if it is complete) dimension $\nu+t-\varrho$, so splitting off $D$ decreases the dimension $r'_s$ of $|L'_s|$ by at most $\nu+t-\varrho+1$; it follows that
\[ r\geq r'_s-(\nu+t-\varrho+1). \]

On the other hand,
\[ \begin{aligned} n'_s&=n+\nu+2t\\ \pi'_s&=\pi+\varrho+t-1, \end{aligned} \]
so that
\[ n'_s-\pi'_s=n-\pi+\nu-\varrho+t+1; \]
consequently
\[ r\geq p_a+n-\pi+1. \]

We have thus proved that \textit{for irreducible or reducible linear systems of degree $n$ and genus $\pi$ larger than the canonical system, the dimension always satisfies}
\[ r\geq p_a+n-\pi+1. \]

This inequality constitutes the so-called Riemann--Roch theorem for surfaces, which will then be extended, in the way we shall see, to arbitrary linear systems.

\leavevmode \Pg{126}For now, in speaking of \textit{systems larger than the canonical system}, we shall distinguish:

1) \textit{regular} systems, for which equality holds:
\[ r=p_a+n-\pi+1; \]

2) and \textit{superabundant} systems, for which instead
\[ r>p_a+n-\pi+1. \]

We have already seen that certain regular systems exist: the adjoints of very high multiples of an irreducible system $|L|$ are such systems.

The result we have obtained has some immediate and notable consequences.

Let $|C|$ be an \textit{irreducible linear system} of genus $\pi$ and degree $n$, \textit{larger than the canonical system and regular} on the surface $F$, and let us add to it an irreducible curve $D$ of genus $\varrho$ and degree $\nu$ that meets the $C$ in a certain number $m$ $(>0)$ of points.

The degree of $|C+D|$ is
\[ n+\nu+2m \]
and its genus is
\[ \pi+\varrho+m-1; \]
their difference is therefore
\[ (n-\pi)+(\nu-\varrho)+m+1>n-\pi \]
if
\[ m\geq\varrho-\nu. \]

It follows that \textit{the system $|C+D|$ has, under this hypothesis, dimension greater than}
\[ p_a+n-\pi+1, \]
which is the dimension of $|C|$; it is therefore certainly \textit{irreducible}.

Moreover, this system $|C+D|$ will be \textit{regular} and must cut out on $D$ a complete (non-special) series; otherwise, by splitting off $D$ we would get a superabundant system $|C|$.

Notice that this enlargement of $|C|$ would be impossible for $m=0$, that is, if the curve $D$ were fundamental for $|C|$. We must then have $\nu-\varrho<0$, which follows a priori from the fact that a fundamental curve $D$ of genus $\varrho\geq 0$ must have negative degree: $\nu<0$, since $-\nu$ is the number of intersections of $D$ with its residual curves (in $|C-D|$).

If in the preceding observation we reverse the roles of $|C|$ and $|D|$, we are led to the following statement: \textit{given on the surface $F$ a linear system} (virtually free of base points) $|C|$, \textit{however reducible, \Pg{127}we can always add an irreducible regular linear system $|D|$ to it so that $|D+C|$ is irreducible and regular as well.}

It is enough to take as the system $|D|$ the multiple $|L_s|=|sL|$ of a regular system $|L|$ free of fundamental curves, so that the number of intersections with the $C$ (or with their components) grows large with $s$. If the curves $C$ are reducible, say $C=C_1+C_2+\mathinner{\Dots}$, we first add a multiple of $|L|$ to $C_1$, then add the irreducible system we have just formed (which can be as large as we wish) to $C_2$, and so on until we reach an irreducible system $|sL+C|$.

\Sec{sec.IV.9}{9}{Elimination of the exceptional curves.}{Elimination of the exceptional curves}

Let us return to the observations of the previous section about adding a curve to a regular linear system $|C|$ on a surface $F$. And let us take as the curve to be added to $|C|$ an exceptional curve $\omega$ of genus $\varrho=0$ and degree $\nu\geq -1$. If it is not fundamental for $|C|$, and so meets the $C$ in $m>0$ points, adding it to $|C|$ will always give a system of higher dimension, irreducible and regular like $|C|$. And the curves of this sum will meet it in $m+\nu$ points. Thus $\omega$ can be added to $|C|$ repeatedly, and we get an unlimited sequence of systems of increasing dimension if $\nu\geq 0$, that is, if $\omega$ is an exceptional curve of the second kind. If instead $\omega$ is of the first kind $(\nu=-1)$, the resulting sequence stops at the system $|C+m\omega|$, for which $\omega$ becomes fundamental.

Now, for each linear system $|C|$ of degree $n$ and genus $\pi$ on the surface $F$, consider the difference $2\pi-2-n$ (the number of intersections of its curves with the virtual canonical curves), which gives an \textit{additive character} $a(C)$ of the systems on the same $F$. This difference decreases by at least one each time $\omega$ is added to $|C|$ or to one of the successive systems, so if the sequence of these systems is unlimited the difference is bound to become negative, and $F$ will then have systems of genus $\pi$ and degree $n>2\pi-2$. \NP{} With this in mind, we shall suppose that \textit{the surface $F$ contains no systems for which the difference $-a(C)=n-(2\pi-2)>0$.} Under this assumption it will contain no exceptional curves of the second kind and can contain only a finite number $s$ of exceptional curves of the first kind.

For simplicity, we shall discuss these on the assumption that they are irreducible exceptional curves, leaving until later what must be said in the case we have set aside (which corresponds to exceptional curves that are images of infinitely near points).

\leavevmode \Pg{128}Let us assume that the (irreducible regular) system $|C|$ is not only virtually but actually free of base points on $F$. If, as we said earlier, the $C$ meet the exceptional curve $\omega$ in $m$ points, then $\omega$ will be a fundamental curve (of degree $-1$, and so decreasing the degree of the residual curves by $1$) for the system $|C+m\omega|$. And if we transform the surface $F$ into another surface $F'$ by means of this system, $\omega$ will turn into a simple point $O$ of $F'$.

Now each of the other $s-1$ exceptional curves on $F$ will be disjoint from $\omega$ and hence will again give on $F'$ an exceptional curve of the first kind (or a simple point of the surface); otherwise we would get on $F'$ exceptional curves of degree $\geq 0$ (that is, of the second kind), and then we could construct systems $|C|$ on the surface $F'$ and also on $F$ for which the character satisfies
\[ -a(C)>0. \]

Thus the transformation from $F$ to $F'$ decreases the number of exceptional curves on the surface, so after $s$ transformations we shall have a surface $\Phi$ with no exceptional curves at all.

To be sure, we simplified the discussion by assuming that the exceptional curves on $F$ were all irreducible. But if there is on $F$ an exceptional curve of the first kind made up of $h$ parts (given in a certain order $\omega,\,\omega' \Dots \omega^{(h-1)}$), the last of these components is always an exceptional curve of degree $\nu=-1$, and when this curve is reduced to a point by the transformation that takes $F$ to $F'$, the component that precedes it becomes an exceptional curve (of the first kind) of degree $\nu=-1$. Thus the exceptional curve made up of $h$ parts (with which we can form $h$ exceptional curves of $F$, one irreducible and $h-1$ reducible) becomes on $F'$ an exceptional curve made up of $h-1$ parts. And finally it disappears after $h$ transformations, shrinking (on $\Phi$) to a group of $h$ infinitely near simple points. \NP{} We conclude, therefore: \textit{A surface can generally be transformed into another with no exceptional curves. This transformation fails only for surfaces} (of genus $p_g=0$, bigenus $P=0$, etc.) \textit{on which there are linear systems $|C|$ for which the character satisfies} $-a(C)=n-(2\pi-2)>0$, that is, as we shall see, for \textit{surfaces that belong to the family of ruled surfaces.}

\Sec{sec.IV.10}{10}{Completeness of the series that a small linear system cuts out on the curves of a large system.}{Completeness of the series that a small linear system cuts out on the curves of a large system}

The simplest way to extend the Riemann--Roch theorem to arbitrary linear systems (even to ``special'' systems, which are smaller than the \Pg{129}canonical system) is to start from the completeness of the series that a ``\textit{small}'' linear system cuts out on the generic curve of a ``\textit{normally large}'' system. ``Small'' and ``large'' are relative terms, defined as follows: we call a linear system $|D|$ ``large'' relative to a given linear system $|C|$ (virtually free of base points on the surface $F$) if it contains $|C|$ in such a way that the difference $|D-C|$ equals the multiple $|sL|$ of an irreducible linear system $|L|$ without base points, for an integer $s$ as large as we wish, or is a system ``larger'' than $|sL|$. And we say that $|D|$ is \textit{normally} large relative to $|C|$ if the preceding condition is satisfied for a system $|L|$ \textit{free of fundamental curves}, so that by choosing $s$ sufficiently large we can make the system $|B|=|D-C|$ irreducible\Note{1}{s076R-1}{This is no longer true if $|L|$, and hence $|L_s\Sic{75}|=|D|$, has a fundamental curve $\theta$ that is not fundamental for $|C|$, since then $\theta$ splits off from $|D-C|$ as a fixed part. Thus the fundamental lemma no longer holds for $|C|$ in relation to this (\textit{not} normally) large system $|D|$ either: for example, the canonical system $|K|$ no longer cuts out, in general, the complete series (cut out by $|K+\theta|$) on a $D$.}. \NP{} We wish to prove the \textit{Fundamental Lemma.}

\textit{A complete linear system $|C|$, irreducible or reducible, cuts out a complete series on the irreducible curve of a linear system $|D|$ that is normally large relative to it.}

To establish this lemma, take on a $D$ an arbitrary group $G$ of the complete series $CD$ cut out by $|C|$, and associate with it a group $G'$, whose existence will be proved below, satisfying the following two properties:

1) $G+G'$ is a group of the characteristic series (in general not complete) cut out on $D$ by the other curves of $|D|$;

2) $G'$ is a group of the series cut out on $D$ by an irreducible curve $B$ of $|D-C|$.

Then $G+G'$ will form the base group of a pencil of curves $D$, and for this pencil we have an irreducible fundamental curve $B$ through $G'$. Consequently, the pencil will contain a reducible curve $D$ made up of $B$ and a $C$ through $G$; every group $G$ of the complete series $CD$ on $D$ is thus a group cut out by a $C$.

It remains only to see that, when $|D|$ is very large relative to $|C|$, there really is for each group $G$ of the complete series $CD$ a group $G'$ that can be associated with it and satisfies properties~1) and 2). To this end, we should show that the two linear series $DD-G$ and $BD$, not assumed complete, cut out on $D$ by the $D$ through $G$ and by the $B$, respectively, and contained in the same \Pg{130}complete series, do have an actual linear series in common, traced out by the groups $G'$. For this it is enough to show that the deficiencies of these two series are less than their dimensions, since then, as is easy to see, the sum of their dimensions is greater than the dimension of the complete series. \NP{} Now this last condition is certainly satisfied: as $s$ grows large and tends to infinity, the dimension of the characteristic series of $|D|$ on $D$, and hence also the dimension of the series $DD-G$, grows without bound to the second order, like $\dfrac{s^2}{2}\,n$ ($n$ is the degree of $|L|$), and the same is true of the dimension of the series $BD$; but the deficiency of the characteristic series $DD$, and hence also that of $DD-G$, even if it grows indefinitely with $s$, cannot a priori grow to infinity to an order higher than the first.

We shall carry out this simple calculation only in the case where
\[ |D|=|L_s| \qquad |C|=|L|. \]

Denoting the degree and genus of $|C|$ by $n$ and $\pi$, and the degree and genus of $|L_s|$ by $n_s$ and $\pi_s$, we get the dimension $r_s$ of $|L_s|$ from the Riemann--Roch theorem:
\[ r_s\geq p_a+n_s-\pi_s+1, \]
where
\[ n_s=s^2n,\qquad \pi_s=s\pi+\frac{s(s-1)}{2}n-s+1, \]
and hence
\[ r_s\geq p_a+\frac{s^2}{2}n-s\pi+\frac{s}{2}n+s\Sic{77}. \]
Thus the effective dimension of the characteristic series $|DD|=(L_sL_s)$ is
\[ r_s-1\geq \frac{s^2}{2}n+\Dots, \]
leaving out the terms of order $s$. And since the group $G=CL_s$ consists of $sn$ points, the dimension of the effective series $DD-G$ is also
\[ \frac{s^2}{2}n+\Dots, \]
leaving out terms of order less than the second.

On the other hand, the dimension of the series cut out on $D=L_s$ by the curves $B$ of $|L_{s-1}|=|L_s-C|$ is also
\[ \frac{s^2}{2}n+\Dots. \]

Now we can estimate the deficiency of these series, or at least an upper bound for it, which depends on the deficiency of the \Pg{131}characteristic series $DD$ and thus on its index of speciality. If this series is complete (of dimension $r_s-1=p_a+n_s-\pi_s$), its index of speciality is $p_a$; if instead it has deficiency $d$, its index of speciality is
\[ i=d+p_a. \]

In any case this index $i$ is less than the order of the residual series, that is, the number of intersections of $D=L_s$ with a canonical curve $K$:
\[ DK=s(2\pi-2-n); \]
consequently the deficiency of the series $DD$ just considered, and hence the deficiencies of $DD-G$ and $BD$ as well, cannot grow to infinity with $s$ to an order higher than the first. \Qed{Q.E.D.}

The same calculation extends, with slight changes, to the case where $|L|$ has no fundamental curves and we still have $|D|=|L_s|=|sL|$ and $|L|=|B+C|$, or to the case where
\[ |D|=|L_s+E|, \]
and $|C|$ coincides with $|L|$ or is contained in it as a part:
\[ |L|=|B+C|. \]

We reach the same conclusion: the complete system $|C|$ cuts out a complete series on the curve $D$ of a normally large system.

\Sec{sec.IV.11}{11}{The Riemann--Roch theorem for arbitrary linear systems.}{The Riemann--Roch theorem for arbitrary linear systems}

In place of the linear system $|C|$ considered in the preceding section, take the canonical system $|K|$, thus assuming $p_g>0$, and construct an irreducible linear system $|D|$ that is normally large relative to $|K|$. We can then say that $|K|$ cuts out, on a generic curve $D$ of $|D|$, the complete series residual to the characteristic series.

This assertion holds also for $p_g=0$, in the sense that ``on a surface of genus $p_g=0$, the \textit{characteristic series} of a normally large system $|D|$ is a \textit{non-special} series''. To prove it, take an auxiliary linear system $|C|$ and consider, \textit{together} with it, its adjoint system $|C'|$. If $|D|$ is large enough relative to $|C|$ and $|C'|$, both systems cut out complete series on a generic $D$: call them $g$ and $g'$. If the characteristic series $DD$ is special and hence contained in the canonical series $DD'$, where $|D'|=|D+C'-C|$, then the series $g$ will be contained in $g'$; more precisely, a group $G$ of $g$ will be part of a group $G'=G+G_1$ of $g'$. We must see that, under this hypothesis, $|C'|$ also contains $|C|$, and hence $p_g>0$, contrary to the assumption.

\leavevmode \Pg{132}For this it suffices to observe that the curve $C$ through $G$ (and, if it is reducible, each of its components) has more intersections with the (normally large) $D$ than $CC'$, and so is part of the $C'$ through $G+G_1$.

Thus we have established that \textit{on a surface of genus $p_g\geq 0$, the characteristic series of a normally large linear system} (relative to the canonical system) \textit{has index of speciality $p_g$.}

Now consider on the surface $F$ a linear system $|C|$ of arbitrary speciality, with index $i$ $(\geq 0)$, and a system $|D|$ normally large relative to it. We wish to see that ``the index of speciality of the series cut out on a $D$ by the system $|D+C|$ is equal to the index of speciality of $|C|$, that is, to the number $i$ of linearly independent canonical curves $K$ of which a $C$ is a part''.

Indeed, since the series cut out by $|K|$ on $D$ is complete, as many linearly independent canonical curves $K$ pass through a group $G$ of the series $CD$ on a $D$ as the index of speciality of the series cut out on that same $D$ by $|D+C|$; each of these $K$ has $CD>CK$ intersections with $C$ (or, if it is reducible, with any component of $C$), and therefore contains the whole of $C$.

We can now deduce the dimension $r$ of the system $|C|$ of degree $n$, genus $\pi$, and index of speciality $i$, which we get by splitting off a $D$ from the system $|D+C|$. For this we must subtract from the dimension of the latter system, which is regular, the dimension of the series cut out on $D$ by $|D+C|$, whose index of speciality $i$ we know, but which need not be complete. In this way we find a lower bound for $r$: specifically, as for systems larger than the canonical system, we find $r\geq p_a+n-\pi+1$ when $i=0$, that is, for all \textit{non-special} systems $|C|$, and in general
\[ r\geq p_a+n-\pi+1-i \]
\textit{for special systems of index $i$.}

\textit{This inequality is the most general expression of the Riemann--Roch theorem for surfaces.}

Since we have established it for complete irreducible or reducible linear systems $|C|$ without base points on the surface $F$, it follows that it holds for any linear system with assigned base points of any kind: indeed, imposing an $i$-fold base point on the $C$ lowers their degree by $i^2$, their genus by $\dfrac{i(i-1)}{2}$, and their dimension by at most
\[ \frac{i(i+1)}{2}=i^2-\frac{i(i-1)}{2}. \]

\leavevmode \Pg{133}Linear systems for which the dimension $r$ is given by $r=p_a+n-\pi+1-i$ will be called \textit{regular}; they will be called \textit{superabundant} if
\[ r>p_a+n-\pi+1-i. \]

The Riemann--Roch theorem for curves of genus $p$ gives the dimension of the complete special series $g_n^r$ in terms of the dimension of its residual series with respect to the canonical $g_{2p-2}^{p-1}$. An obvious complement to this theorem is the observation that the residual series of the $g_n^r$ has order $2p-2-n$. For special linear systems on a surface, we can likewise complement the Riemann--Roch theorem by expressing the characters genus and degree of the residual system in terms of those of the given system. Indeed, let $|C_1|$ and $|C_2|$ be two linear systems residual to one another with respect to the canonical system $|K|$. Let $n_1$ and $\pi_1$ be the characters, degree and genus\Sic{79}, of the first system, $n_2$ and $\pi_2$ the characters of the second, and let $m$ denote the number of intersections of $|C_1|$ and $|C_2|$. Introducing the linear genus $p^{(1)}$ of the surface, we can express the genus and degree of $|K|$ by the formulas
\[ \begin{aligned} p^{(1)}&=\pi_1+\pi_2+m-1\\ p^{(1)}-1&=n_1+n_2+2m. \end{aligned} \]

But we can calculate $m$ by noting that $|K|$ cuts out on $C_1$ a group of
\[ 2\pi_1-2-n_1=n_1+m \]
points, so that
\[ m=2\pi_1-2-2n_1. \]
We shall therefore have
\[ \begin{aligned} p^{(1)}&=\pi_1+\pi_2+2\pi_1-2-2n_1-1=3\pi_1+\pi_2-2n_1-3\\ p^{(1)}-1&=n_1+n_2+4\pi_1-4-4n_1=4\pi_1-3n_1+n_2-4, \end{aligned} \]
from which we get
\[ \begin{aligned} \pi_2&=p^{(1)}-3\pi_1+2n_1+3\\ n_2&=p^{(1)}+3n_1-4\pi_1+3. \end{aligned} \]

\textit{These formulas express the characters of the system $|C_2|$ residual to the special system $|C_1|$ with respect to the canonical system, in terms of the characters of $|C_1|$.}

Notice that the dimensions of the two systems residual to one another, $|C_1|$ and $|C_2|$, are given by
\[ \begin{aligned} r_1&=p_a+n_1-\pi_1-r_2+\omega_1\\ r_2&=p_a+n_2-\pi_2-r_1+\omega_2, \end{aligned} \]
\Pg{134}with $\omega_1$ and $\omega_2$ denoting their respective \textit{superabundances}. From the preceding formulas we therefore get
\[ \omega_1=\omega_2. \]
That is: \textit{two special systems residual to one another with respect to the canonical system have the same superabundance.}

\Sec{sec.IV.12}{12}{The deficiency of the characteristic series.}{The deficiency of the characteristic series}

On the surface $F$ of arithmetic genus $p_a$ and geometric genus $p_g\geq p_a$, consider an irreducible linear system $|C|$ of genus $\pi$, degree $n$, and dimension $r$, which for simplicity we suppose to be non-special. On the generic curve $C$ we have two linear series residual to one another with respect to the canonical series: the characteristic series $g_n^{r-1}$, cut out by the other curves $C$, and the series of order $2\pi-2-n$ and dimension $p_g-1$ cut out by the canonical curves $K$. If these series have deficiencies $d$ and $d'$, respectively, they are contained in two complete series of dimensions
\[ r-1+d \qquad \text{and} \qquad p_g-1+d'. \]

Applying the Riemann--Roch theorem on the curve, we have
\[ r-1+d=n-\pi+p_g-1+d'+1, \]
that is,
\[ r=n-\pi+p_g+d'-d+1. \]
Hence if $d'=0$,
\[ r=p_g-d+n-\pi+1. \]

Now, if $|C|$ is a regular system, normally large relative to the canonical system, its dimension is
\[ r=p_a+n-\pi+1; \]
on the other hand, we know that the canonical curves $K$ cut out the complete series on $C$, so $d'=0$.

It follows that
\[ d=p_g-p_a. \]

In words: \textit{the characteristic series of a complete irreducible linear system, normally large, that is regular}\Note{1}{s079L-1}{We shall see later that ``every normally large linear system is regular''.} \textit{has deficiency}
\[ d=p_g-p_a. \]

\leavevmode \Pg{135}With this established, we want to prove that the characteristic series of any irreducible linear system $|C|$ on the surface $F$ always has deficiency
\[ d\leq p_g-p_a. \]

To reach this result we shall establish the following

\textit{Lemma}: If a linear system
\[ |C|=|C_1+C_2|, \]
the sum of two irreducible systems, cuts out the complete series on a curve of the system $|C_1|$, the deficiency $d_1$ of the characteristic series of $|C_1|$ is less than or equal to the deficiency $d_2$ of $|C_2|$:
\[ d_1\leq d_2. \]

Let $n_1,\ \pi_1,\ n_2,\ \pi_2$ denote the characters of $|C_1|$ and $|C_2|$, let $r_1$ and $r_2$ be their respective dimensions, and let $s$ be the number of intersections of a $C_1$ with a $C_2$; finally, let $r$ be the dimension of $|C|$. By hypothesis the series cut out by $|C|$ on a $C_1$ is complete. Therefore the $C$ through the group $G$ of the $s$ points common to a $C_1$ and a $C_2$ will also cut out on $C_1$ a complete series of dimension $r_1-1+d_1$.

On the other hand, the dimension of the complete series cut out by $C$ on $C_1$ is
\[ r-r_2-1, \]
so the dimension of the series cut out on $C_1$ by the $C$ through $G$ will be
\[ r-r_2-1-(s-\varepsilon), \]
where $s-\varepsilon$ denotes the number of linearly independent conditions that the group of $s$ points $G$ imposes on the $C$ required to contain it. Thus we have
\[ r_1-1+d_1=r-r_2-1-(s-\varepsilon), \]
that is,
\[ d_1=r-(r_1+r_2)-(s-\varepsilon). \]

This equality holds even without the hypothesis that $|C|$ cuts out the complete series on $|C_1|$, provided we replace $d_1$ by the deficiency $d'_1$ of the characteristic series of $|C_1|$ relative to the series cut out by the $C$ through $G$ $(d'_1\leq d_1)$; applying the same argument to the system $|C_2|$, we find
\[ d_2\geq d'_2=r-(r_1+r_2)-(s-\varepsilon). \]

Comparing the expressions for $d_1$ and $d_2$, we find in any case that
\[ d_1\leq d_2. \] \Qed{Q.E.D.}

\leavevmode \Pg{136}With this in hand, given any irreducible linear system $|C|$ on the surface $F$, at least $\infty^1$, of degree $n$ and genus $\pi$, construct on $F$ another irreducible linear system $|D|$, regular and large enough that the deficiency of its characteristic series is $p_g-p_a$.

We know (\S~8) that adding $|C|$ to $|D|$ (since the number of intersections $(CD)$ is greater than $\pi-n$\Sic{80}) gives another regular system $|C+D|$ that cuts out the complete series on $C$. Thus the deficiency $d$ of the characteristic series of $|C|$ must satisfy
\[ d\leq p_g-p_a. \]

In words: \textit{the characteristic series of an irreducible linear system on a surface of genera $p_a$ and $p_g\geq p_a$ has deficiency}
\[ d\leq p_g-p_a. \]

So \textit{the irregularity} $p_g-p_a$ of a surface can also be \textit{defined} as the \textit{maximum value of the deficiency of the characteristic series} for the irreducible linear systems on it.

\textit{On a regular surface} $(p_g=p_a)$ \textit{every complete irreducible linear system has a complete characteristic series.} Or, from the projective point of view: a regular surface normal in a given space has normal curves as its hyperplane sections. If the sections of a normal surface are not normal, we conclude that
\[ p_a<p_g. \]

We can illustrate what we have said with the example of \textit{ruled surfaces.}

We know that ruled surfaces of genus $p$ (the genus of their sections) have geometric genus $p_g=0$ and arithmetic genus $p_a=-p$. Hence normal ruled surfaces of order $n$ must in general lie in spaces of dimension $r=n-2p+1$, and indeed \textsc{C. Segre}\Note{1}{s080L-1}{\textsc{C. Segre}, \textit{\Lang{french}{Courbes et surfaces réglées.}} Math. Annalen, 1889\Sic{81}.} recognized as early as 1890 that a non-special ruled surface of order $n$ and genus $p$ that is not a cone lies precisely in a space $S_{n-2p+1}$; a \textit{special} ruled surface, on the other hand, whose plane or hyperplane sections are special curves of index $i$, is normal in a space of dimension $n-2p+1+i$ (still excluding the case of the cone, in which the system of sections turns out to be superabundant); thus the characteristic series of the system of hyperplane sections has deficiency $p$ in either case.

\textit{Remark.} -- The theorem on the deficiency of the characteristic series of complete linear systems led \textsc{G. Castelnuovo} to recognize that \textit{every surface containing an irrational pencil of genus $p$ $(>0)$ of curves is irregular, with irregularity}
\[ p_g-p_a\geq p. \]

\leavevmode \Pg{137}This theorem falls under a more general one established by \textsc{F. Enriques}\Note{1}{s080R-1}{\textit{\Lang{italian}{Una proprietà delle serie continue di curve appartenenti ad una superficie algebrica regolare.}} Rendic. Circolo Mat. Palermo, vol.~XIII, 1899.}: \textit{a surface that contains an irreducible algebraic system $\{C\}$ of inequivalent curves is irregular}; more precisely, \textit{if $\{C\}$ contains $\infty^d$ $(d>0)$ inequivalent curves, the irregularity of the surface satisfies}
\[ p_g-p_a\geq d. \]

\textsc{Enriques} recognized the deficiency of the (canonical) series cut out on a $C$ by the adjoint system $|C'|$. On that occasion \textsc{Castelnuovo}---to whom he had communicated the result---noticed the deficiency of the characteristic series of the complete linear system to which a $C$ belongs. The proof takes its simplest form in the exposition given by \textsc{F. Severi}\Note{2}{s080R-2}{\textit{\Lang{italian}{Osservazioni sui sistemi continui di curve appartenenti ad una superficie algebrica.}} Atti R. Accad. Scienze di Torino, 1904.}. Indeed, one need only note that the complete continuous system $\{C\}$ is made up of $\infty^d$ linear systems $|C|$ that in general have a certain dimension $r$: the characteristic series of $|C|$ on a generic $C$ will thus have dimension $r-1$ and will be contained in the characteristic series of the continuous system, of dimension $r-1+d$, that is, in the series cut out on $C$ by the infinitely near curves of $\{C\}$.

Let us point out explicitly that the theorem on an irrational pencil falls under the one just established: it is enough to note that by subtracting from a sufficiently large linear system the groups of $p$ curves of a pencil of genus $p$, we get a continuous system made up of $\infty^p$ inequivalent linear systems.

\Sec{sec.IV.13}{13}{Historical note.}{Historical note}

The arithmetic genus of a surface came under consideration as early as the first studies of \textsc{A. Cayley}, \textsc{H. G. Zeuthen}, and \textsc{M. Noether}. Once \textsc{Noether} had defined the (geometric) genus $p$ of a surface $F_n$ of order $n$ as the number of linearly independent adjoint surfaces $\Phi_{n-4}$, it was natural to look for an expression for $p$ in terms of the characters of the double curve of $F_n$; and \textsc{Cayley}'s postulation formulas served this purpose. This same mathematician\Note{3}{s080R-3}{\textsc{A. Cayley}, \textit{On the deficiency of certain Surfaces.} Math. Annalen, vol.~III (1871).} noticed that, for ruled surfaces of genus $p$, the calculation just mentioned leads to the negative value $-p$, whereas the geometrically defined genus cannot by its nature fall below zero and in this case is precisely zero.

\leavevmode \Pg{138}Meanwhile, a study of correspondences between algebraic surfaces led \textsc{Zeuthen} to prove (though with some restriction on the singularities) that ``the arithmetic (virtual) expression for the genus, according to \textsc{Cayley}, remains unchanged under birational transformations of the surface, and this independently both of its (supposed) geometric meaning and of \textsc{Noether}'s proof of the invariance of the canonical system''.

These results were interpreted by \textsc{Noether}\Note{1}{s081L-1}{\textit{Mathematische Annalen.} Vol.~VIII (1875).} as meaning that the genus of a surface $F_n$ of order $n$ can be defined in two ways: \textit{geometrically}, as the effective number of linearly independent adjoint surfaces $\Phi_{n-4}$, and \textit{arithmetically}, by means of the postulation formulas. This introduces the \textit{geometric genus} and the \textit{arithmetic genus} of the surface, both a priori invariant under birational transformations, but presumed to coincide, except that the arithmetic genus can become negative (for ruled surfaces) and thus seems to absorb the other into a character of more general meaning.

But \textsc{Noether}'s presumption that $p_a=p_g$ for nonnegative $p_a$ fell with the new examples of irregular surfaces that came to join the example of ruled surfaces. As we have said, the first of these was given by G. \textsc{Castelnuovo} in a note of the Istituto Lombardo in 1891. Other examples emerged from the research of E. \textsc{Picard} and G. \textsc{Humbert} on surfaces having integrals of total differentials of the first kind, and in particular on hyperelliptic surfaces, for which $p_g=1$ and $p_a=-1$.

Later studies brought to light broad classes of irregular surfaces, as indicated in the Remark in \S~7.

Meanwhile, the investigations begun in 1893 and continued in 1896 (in the ``Introduzione'' cited above) led F. \textsc{Enriques} to recognize the geometric meaning of the difference $p_g-p_a$ in relation to the deficiency of the (canonical) series that the system $|C'|$ adjoint to an irreducible linear system $|C|$ cuts out on the generic curve of $|C|$: this gives a fully general proof of the invariance of $p_a$, the invariance of $p_g$ having already been established. For \textsc{Enriques}, the irregularity $p_g-p_a$ is the maximum value of this deficiency, and it remains possible a priori that there are systems $|C|$ for which the deficiency is $<p_g-p_a$. Here E. \textsc{Picard} completed the theory by proving (by transcendental means) that the system $|C'|$ adjoint to a simple irreducible system $|C|$ (at least $\infty^3$) is always regular, so $p_g-p_a$ is simply defined as the deficiency of the series cut out on a plane section of a \Pg{139}surface $F_n$ by the adjoint surfaces $\Phi_{n-3}$\Note{1}{s081R-1}{E. \textsc{Picard}, \textit{\Lang{french}{Sur quelques questions se rattachant à la connexion linéaire dans la théorie des fonctions algébriques de deux variables indépendantes.}} See Crelle, vol.~129, 1905. Cf.~\textsc{Picard} and \textsc{Simart}, \textit{Traité}, vol.~II, p.~437. An algebraic-geometric proof of the theorem (and also an extension of the conditions under which it holds) was given by \textsc{Severi}, in the note \textit{\Lang{italian}{Sulla regolarità del sistema aggiunto}} (Lincei, November 8, 1908), though it relies on the theorem that the characteristic series of a continuous system is complete.}. For this theorem, which for $p_g=p_a$ includes Castelnuovo's theorem presented in \S~6, see the developments in the next section.

The extension of the Riemann--Roch theorem to surfaces was first suggested by M. \textsc{Noether} in 1886\Note{2}{s081R-2}{\textit{\Lang{french}{Extension du théorème de Riemann--Roch aux surfaces algébriques.}} Comptes Rendus de l'Académie des Sciences, Paris, vol.~103.}. The author considers a complete irreducible linear system $|C|$ of dimension $r$, degree $n$, and genus $\pi$, with a certain index of speciality $i\geq 0$, on a surface of (geometric) genus $p$. The characteristic series of $|C|$, cut out by $|C|$ on a generic $C$, is a $g_n^{r-1}$ residual to the series $g_{2\pi-2-n}^{p-i-1}\Sic{82}$ cut out by the canonical system $|K|$; and \textsc{Noether}, without saying so explicitly, assumes that the two series (cut out by complete systems) are complete. Under this assumption the Riemann--Roch theorem for the curve $C$ gives the equality
\[ r=p+n-\pi+1-i. \]

The question was taken up again by \textsc{Enriques} as early as the ``Ricerche'' of 1893, in which he succeeds in proving that for \textit{regular} surfaces of genus $p>1$ the characteristic series of a complete system is always complete if the characteristic series of the canonical system is so. Under this assumption (which will turn out to impose an unnecessary restriction), the inequality
\[ r\geq p+n-\pi+1 \]
is thus proved, and the author points out that it cannot be turned into an equality, that is, there certainly are \textit{superabundant} systems, for which it suffices that there be fundamental curves of genus $\varrho>0$. \NP{} In the ``Introduzione'' of 1896, with the new definition of arithmetic genus, \textsc{Enriques} extended the Riemann--Roch theorem for all surfaces, regular or not, to adjoint systems, which means, in substance, to systems larger than the canonical system.

To extend the theorem to arbitrary linear systems, it seemed necessary to find the maximum deficiency of the characteristic series and to prove that it is given by $p_g-p_a$. This result \Pg{140}is precisely what G. \textsc{Castelnuovo} achieved in two memoirs\Note{1}{s082L-1}{\textit{\Lang{italian}{Alcuni risultati sui sistemi lineari di curve appartenenti ad una superficie algebrica.}} Memorie della Società Italiana delle Scienze, detta dei XL (1896, vol.~X). \textit{\Lang{italian}{Alcune proprietà fondamentali dei sistemi lineari di curve tracciati sopra una superficie algebrica.}} Annali di Matematica, series II, vol.~XXV. Reprinted in ``Memorie scelte'', XXII and XXIII.} of 1896 and 1897.

The procedure used for this purpose rests on a suitable extension of the idea that leads us to find the simplest conditions for a surface to be regular, as we explained in \S~6. These methods seem capable of further fruitful applications, but they turn out to be rather laborious.

F. \textsc{Severi} made a notable simplification in these questions in two notes of 1903 and 1905\Note{2}{s082L-2}{\textit{\Lang{italian}{Sulla serie caratteristica di un sistema lineare di curve appartenente ad una superficie algebrica.}} Rendiconti R. Accademia dei Lincei, series V, vol.~XII (1903). \textit{\Lang{italian}{Sul teorema di Riemann--Roch e sulle serie continue di curve appartenenti ad una superficie algebrica.}} Atti Accademia delle Scienze di Torino, vol.~XL (1905).}; in the second note in particular, the author manages to reverse the order of the deductions, first justifying the Riemann--Roch theorem and then deducing from it the maximum deficiency of the characteristic series of irreducible systems.

The starting point of these developments is Noether's familiar $Af+B\varphi$ theorem, extended to surfaces in the following form:

Any surface $f_m(xyz)=0$, of order $m$, not containing the plane $z=0$, that passes through the points of the group $G$ common to the plane $z=0$ and the curve $D_s$ of order $ns$, the complete intersection of the surface $f_n$ of order $n$, without proper multiple points, with a surface $f_s$ of order $s$, has an equation of the form
\[ f_m=Af_n+Bf_s+zf_{m-1}=0, \]
where $f_{m-1}$ is a polynomial of order $m-1$ and $A$ and $B$ are polynomials in $x$, $y$, of degree $m-n$ and $m-s$, respectively.

If we even allow the surface $f_n$ to have normal singularities, it follows from this theorem that the surfaces $f_m$ of any order that pass through the double points of a $D_s$ cut out the complete series on $D_s$: in fact, one proves that the proposition holds for $m-1$ if it holds for $m$.

From this \textsc{Severi} draws the following

\textit{Lemma.} -- For $s>n-4$, the surfaces $\Phi_{n-4}$ adjoint to $f_n$ cut out a complete series on the curve $D_s$ (the complete intersection of $f_n$ and $f_s$).

Indeed, the surfaces of order $n-4$ through the double points \Pg{141}of $D_s$ must contain the whole double curve of $f_n$, and so turn out to be adjoint to it.

It follows from the preceding lemma that ``the canonical curves $K$, and then also the curves of a complete (special) system $|C|$ contained in $|K|$, cut out the complete series on the curves $D_s$''. And so, by splitting off $D_s$ from the complete system $|D_s+C|$, we get for the dimension of $|C|$ the inequality that expresses the Riemann--Roch theorem. \NP{} On the other hand, the same lemma stated above, once we have verified that the complete system $|D_s|=|sD|$ (free of proper fundamental curves) is regular (cf.~\S~15), implies that the characteristic series of a $D_s$ has deficiency $p_g-p_a$.

From this we deduce (as in the preceding section) that the characteristic series of any irreducible linear system $|C|$, at least $\infty^1$, has deficiency $\leq p_g-p_a$.

The argument leading to this result is the very one \textsc{Enriques} used in the ``Ricerche'' to pass, on a regular surface, from the characteristic series of the canonical system to that of any other linear system, and that \textsc{Castelnuovo} took up again in its more general form as an entirely secondary means of establishing the theorem on the deficiency of the characteristic series in the special cases that escaped his direct proof (systems that are not simple).

The new proof of the Riemann--Roch theorem for arbitrary linear systems, as given in this treatise\Note{1}{s082R-1}{Cf.~F. \textsc{Enriques}, \textit{\Lang{french}{Sur l'extension du théorème de Riemann--Roch aux systèmes linéaires de courbes appartenant à une surface algébrique.}} Bull. des Sciences Mathématiques, 1940 (cf. no.~5 in particular).}, is at least as simple in conception as \textsc{Severi}'s. In our eyes, it has the advantage of pointing out the underlying reason why the canonical curves $K$ (or the curves of a special system) cut out a complete series on the $D_s$: the point is not that the $D_s$ are complete intersections of the given surface $F_n$ with an $F_s$, but that $|K|$ is very small relative to the system $|D_s|$. Moreover, our procedure gives the most direct proof of the theorem at hand, keeping to the same line of thought as in the preliminary case of adjoint systems or systems larger than the canonical system, without having to bring in some new idea, as seemed necessary when following the paths of \textsc{Castelnuovo} and \textsc{Severi}.

And further, since the Riemann--Roch theorem for a linear system $|C|$ is reached by considering the series that a system $|L|=|C+D|$ cuts out on a curve $D$ that we shall split off \Pg{142}from $|L|$, it is established \textit{for the system} $|C|=|L-D|$ however \textit{reducible} it may be.

Now, the idea of splitting off a $D$ from $|L|$ already occurs in \textsc{Enriques}'s ``Ricerche'' (of 1893)\Note{1}{s083L-1}{Loc. cit., IV, 4.}, and so we may take it that \textsc{Enriques} himself, and \textsc{Castelnuovo} with him, realized quite early, at least implicitly, that the Riemann--Roch theorem could be extended to reducible systems. Given their inductive cast of mind, they were to make this realization explicit when concrete cases arose. The extension to reducible systems is formulated in a joint memoir of theirs from 1900\Note{2}{s083L-2}{\textsc{Castelnuovo--Enriques}, \textit{\Lang{italian}{Sopra alcune questioni fondamentali nella teoria delle superficie algebriche.}} Annali di Mat., vol.~VI, series III, no.~4.}.

The Riemann--Roch theorem also gives notable criteria for the effective existence of \textit{virtual curves}, as we shall explain in the next section.

\Sec{sec.IV.14}{14}{Virtual curves.}{Virtual curves}

Let us keep in mind that the dimension of a linear system $|C|=|A-B|$, residual to a $B$ with respect to a regular non-special system $|A|$, was calculated by estimating the dimension of the series cut out by $|A|$ on this curve $B$. We can see from this that the Riemann--Roch theorem, which expresses the result of that calculation, must also give a criterion for the effective existence of the virtual curves of $|A-B|$. This is clear first of all when $|A|$ cuts out a non-special series on a $B$.

The formula giving the dimension of the system adjoint to another of genus $\pi$,
\[ r\geq p_a+\pi-1, \]
is a first application of this criterion, already made in \textsc{Enriques}'s ``Introduzione'' of 1896. A second application is the formula giving the dimension of the $i$-canonical system on a surface of linear genus $p^{(1)}$:
\[ P_i-1\geq p_a+\frac{i(i-1)}{2}(p^{(1)}-1) \qquad (i>1), \]
as found in a note by \textsc{Castelnuovo} from 1897\Note{3}{s083L-3}{\textit{\Lang{italian}{Sul genere lineare di una superficie ecc.}} Rend. R. Acc. dei Lincei, 1897; reprinted in ``Memorie scelte'', XXIV.} and in the \textsc{Castelnuovo--Enriques} memoir of 1900\Note{4}{s083L-4}{\textit{\Lang{italian}{Sopra alcune questioni fondamentali nella teoria delle superficie.}} Ann. di Matematica, 1900.}. Indeed, the \Pg{143}$i$-canonical system $|iK|$ can be deduced from a regular system $|A|=|B+iK|$, the $i$th adjoint of a regular system $|B|$, by splitting off $|B|$, and $B+iK$ does cut out a non-special series on a $B$. \NP{} A third application of the Riemann--Roch theorem as a criterion for the effective existence of virtual curves was given by \textsc{Severi} (1905) and deals in general with the case in which $|A|$ cuts out a series of any speciality on a curve $B$, as we shall explain later.

In asking whether the curves of the difference $|C|=|A-B|$ exist, we may suppose that the two systems $|A|$ and $|B|$ that define the virtual curves $C$ are both \textit{irreducible, regular, and free of fundamental curves}, as well as free of base points on a surface $F$ that is itself free of singularities; for we can always add to both systems another regular system without fundamental curves.

With this understood, we observe that:

1) The effective existence of the virtual curves of $|C|=|A-B|$ first requires that the degree of the minuend system be greater than or equal to that of the subtrahend:
\[ A^2\geq B^2. \]

Indeed, if $A^2<B^2$, the curves $C$ must have a negative number of intersections with the curves of the system $|A+B|$, since $(A+B)(A-B)=A^2-B^2$, and so they would have to be fixed components of this system, which under our assumptions is irreducible.

2) In the second place, for curves of $|A-B|$ to exist, the number of intersections of the curves $A$ and $B$ must lie between the degrees of the two systems, $|A|$ and $|B|$:
\[ B^2\leq AB\leq A^2. \]

Otherwise the curves $C$ would have a negative number of intersections with the curves $B$ or the curves $A$: for $AB<B^2$ we have
\[ B(A-B)<0, \]
and for $AB>A^2$ we have
\[ A(A-B)<0. \]

Conditions 1) and 2) are \textit{necessary} both for the effective existence of $|C|=|A-B|$ and for that of a multiple $|i(A-B)|$. In fact, if
\[ A^2>B^2, \]
we must have
\[ B^2<AB<A^2; \]
otherwise the $C$ (or the $iC$), which are not curves of order zero in the absolute sense, would have zero intersections with the $B$ or with the $A$, and \Pg{144}so would be fundamental curves for the corresponding system (which we have assumed has no such curves).

The two necessary conditions just stated are matched by a \textit{sufficient condition} for the existence of a multiple of $|C|$:

\textit{If the virtual degree of $|C|=|A-B|$ is positive and $A^2>AB>B^2$, then the curves of the multiple system $|iC|$, for sufficiently large $i$, always have effective existence.} \NP{} Indeed, consider the series cut out by the system $|iA-(i-1)B|$ on a curve $B$ (assuming that such a system has effective existence); this series has order
\[ AB+(i-1)(AB-B^2), \]
which, for sufficiently large $i$, comes to exceed the order of the canonical groups of $B$. The series is therefore non-special, and we can calculate the dimension of the residual system
\[ |iA-(i-1)B-B|=|iA-iB| \]
by the formula
\[ r_i\geq p_a+n_i-\pi_i+1, \]
where
\[ \begin{aligned} n_i&=i^2n\\ \pi_i&=i\pi+\frac{i(i-1)}{2}n-i+1 \end{aligned} \]
($n=(A-B)^2=$ virtual degree of $|C|$; $\pi=$ virtual genus of $|C|$).

It follows from the preceding formula that $r_i>0$ for sufficiently large values of $i$, and hence that the curves of $|iC|$ have effective existence.

However, in the preceding argument we assumed a priori the existence of the system $|iA-(i-1)B|$; this assumption is justified for the values of $i$ that make $r_i>0$, since under these conditions we can calculate in succession the virtual dimensions of $|iA-B|$, $|iA-B-B|=|iA-2B|$, ..., up to $|iA-(i-1)B|$, all of which turn out, a fortiori, to be greater than $r_i$: indeed, for those values of $i$, the dimension of the series cut out by $|iA-(i-2)B|$ on $B$ will a fortiori exceed that of the canonical series, and it is therefore non-special, etc. \NP{} The criterion for the effective existence of virtual curves that we have just proved applies to the pluricanonical system of a surface whose linear genus is $p^{(1)}>1$, so that the virtual degree of the canonical system is
\[ p^{(2)}=p^{(1)}-1>0. \]

We thus find the formula already written above:
\[ P_i\geq p_a+\frac{i(i-1)}{2}(p^{(1)}-1)+1. \]

\leavevmode \Pg{145}Notice that the criterion gives no decisive answer about the existence of the multiple $|iC|$ of a virtual system of degree $n=0$, and so it does not allow us to assert a priori the existence of pluricanonical curves for $p^{(1)}=1$, although this existence will later be proved by other considerations for surfaces without exceptional curves (not belonging to the family of ruled surfaces).

The case in which the degree of $|C|$ is $n<0$ remains undecided a fortiori; we cannot say whether the two systems $|A|$ and $|B|$, or their multiples $|iA|$ and $|iB|$, for sufficiently large $i$, give an effective difference or not.

To round out this discussion, we still want to consider the case in which the systems $|A|$ and $|B|$ have the same degree:
\[ A^2=B^2. \]

In this case the difference $|A-B|$ or a multiple of it cannot have effective existence if the number of intersections of the $A$ and the $B$ is different from $A^2$; thus we have the necessary condition for existence
\[ AB=A^2=B^2, \]
and the virtual degree of $|C|=|A-B|$ is
\[ n=(A-B)^2=0. \]

Now the curve $C$ can have effective existence only as a curve of order zero, when $A\equiv B$. On the other hand, the curve of $|iC|$ will have effective existence, again as a curve of order zero, when
\[ iA\equiv iB. \]

Here we may observe that if there is no value of $i$ for which $iA\equiv iB$, we can construct on the surface (whose plane or hyperplane sections we may suppose are the curves $B$) an unlimited sequence of systems $|iA-(i-1)B|$, all made up of curves of the same order and consequently contained in one or more continuous series of inequivalent curves. This implies that the surface is irregular:
\[ p_g>p_a. \]

We can therefore state that:

\textit{On a regular surface two linear systems of curves $|A|$ and $|B|$ of the same degree, meeting in}
\[ AB=A^2=B^2 \]
\textit{points, are aliquot parts of the same multiple system:}
\[ |iA|=|iB|, \]
\Pg{146}so that the multiple of their difference by $i$ is the effective curve of order zero: $iA-iA$.

If we drop the assumption that the surface is regular, we can say in general that ``if two curves $A$ and $B$ of the same degree $n$ meet in $n$ points, two multiples of them belong to the same continuous series of curves, or, as we say, are \textit{algebraically equivalent}''\Note{1}{s085L-1}{Cf.~F. \textsc{Severi}, Math. Annalen, 62 (1906), p.~194. A. \textsc{Todd}, Proc. of the Cambridge Phil. Soc., March 23, 1939. For the connections with a theorem of W. V. D. \textsc{Hodge} on the basis, J. London Math. Soc. 12, 1937, cf.~B. \textsc{Segre}, Ann. di Mat., 1937 and J. \textsc{Bronowski}, J. London Math. Soc., 1938.}.

The criterion for the effective existence of $|C|=|A-B|$ that, as we said, was given by \textsc{Severi}\Note{2}{s085L-2}{\textit{\Lang{italian}{Sulle curve algebriche virtuali appartenenti ad una superficie algebrica.}} Rendic. Ist. Lombardo II, 38 (1905).} consists in simply \textit{extending the Riemann--Roch theorem formally to virtual curves}, by defining the \textit{index of speciality} $i$ of $|C|$ as the ``number of linearly independent curves from the residual system of $|C|$ itself with respect to the (impure) canonical system $|K|$'', that is, the dimension of the system
\[ |K-C|=|B+K-A| \]
plus one.

Let $n$ and $\pi$ denote the virtual characters of $|C|$. The inequality
\[ r\geq p_a+n-\pi+1-i \]
gives a lower bound for the dimension $r$ of $|C|$ and thus assures us of the effective existence of the system when
\[ p_a+n-\pi+1-i\geq 0. \]

To justify what we have said within our line of argument (and restricting ourselves, for simplicity, to the assumption $i>0$), we need only keep in mind the lemma that led us to the Riemann--Roch theorem for special systems, and observe that the system $|B+K-A|$ can be taken as a small system relative to the normally large system $|sB|$ for sufficiently large $s$. Thus $|B+K-A|$ will cut out on the curve of that system a complete series of dimension $i-1$, and hence the series\Sic{86} cut out on that same curve by $|A+(s-1)B|$ will have precisely the index of speciality $i$. From this we deduce the formula written above, which gives a lower bound for the dimension $r$ of
\[ |A+(s-1)B-sB|=|A-B|. \]

\leavevmode \Pg{147}Here we should add that the index of speciality $i$ of a virtual curve $C$ can turn out to be as large as we please, unlike the index of an effective curve, which always satisfies
\[ i\leq p_g. \]

Indeed, the residual system of $C$ with respect to $|K|$,
\[ |B+K-A|, \]
is not necessarily contained in $|K|$ a priori: in fact, its being contained there expresses, in another way, the necessary and sufficient condition for a special virtual curve to have effective existence.

\Sec{sec.IV.15}{15}{Regular and superabundant linear systems.}{Regular and superabundant linear systems}

Suppose that on a surface of arithmetic genus $p_a$ we have a complete irreducible linear system of genus $\pi$, degree $n$, and index of speciality $i$. Its dimension satisfies the inequality that constitutes the Riemann--Roch theorem:
\[ r\geq p_a+n-\pi+1-i, \]
or equivalently
\[ r=p_a+n-\pi+1-i+\omega \]
with
\[ \omega\geq 0. \]
We have called the system \textit{regular} if $\omega=0$, and \textit{superabundant} if $\omega>0$; in the latter case $\omega$ denotes its \textit{superabundance}.

We may now ask whether there are criteria for estimating the superabundance of a system $|C|$, or at least for deciding whether $|C|$ is regular or not.

The most important result in this direction concerns the regularity of the system adjoint to an irreducible linear system $|C|$, which we have proved for a sufficiently large multiple of $|C|$ ($\infty^3$ or at least $\infty^2$) and which, as we said, was established by Picard (\S~13) for the system adjoint to $|C|$ itself.

Here we can establish \textit{Picard's theorem} very simply, provided, however, that we add an unnecessary restriction:

\textit{The system $|C'|$ adjoint to an irreducible linear system $|C|$ of dimension $r\geq p_g-p_a$ is certainly regular} (of dimension $p_a+\pi-1$).\Note{1}{s085R-1}{Cf.~\textsc{Enriques}, Bull. de Sc. Math., loc. cit., 1940.}

The proof rests on a

\textit{Lemma.} -- Let $\lvert C\rvert$ and $\lvert D\rvert$ be two irreducible linear systems, say, for simplicity, of dimension greater than one. We can \Pg{148}see that ``$\lvert C\rvert$ cuts out a complete series on a curve of the sum $\lvert C+D\rvert$ of the systems if the dimension of $\lvert D\rvert$ exceeds $p_g-p_a$''. Indeed, take on the curve $L$ of $\lvert L\rvert=\lvert C+D\rvert$ a group $G$ in the complete series that contains the groups cut out by the curves $C$. Since the characteristic series of $\lvert L\rvert$ has deficiency $\delta\leq p_g-p_a$, among the $\infty^r$ groups $LD$ there will be $\infty^{r-(p_g-p_a)}$ that, when joined to $G$, form groups of the characteristic series of $\lvert L\rvert$: let $G'$ be one of them. Now a pencil of curves $L$ passes through $G+G'$, and the curve $D$ through $G'$ is fundamental for this pencil: splitting it off leaves a curve of $\lvert C\rvert$ that passes through $G$. Thus the complete series of groups $G$ is cut out on $L$ by the system $\lvert C\rvert$.

Given this, take on a surface an irreducible linear system $\lvert C\rvert$ of some genus $\pi$ and of dimension greater than $p_g-p_a$. We want to prove that its adjoint $\lvert C+K\rvert$ (where $K$ denotes the canonical system) is regular, of dimension $p_a+\pi-1$.

To this end, choose along with $\lvert C\rvert$ an irreducible linear system $\lvert D\rvert$ of dimension greater than $p_g-p_a$ whose adjoint is regular, and form the system
\[ \lvert L\rvert=\lvert C+D+K\rvert. \]

On a curve $L$, both the system $\lvert C+K\rvert$ and the system $\lvert D+K\rvert$ will cut out complete series, which must be residual to one another with respect to the canonical series. Since we know the dimension of the series cut out by $\lvert D+K\rvert$, which is equal to the dimension of the system $\lvert D+K\rvert$, we can deduce the dimension of the series cut out by $\lvert C+K\rvert$, which is that of\Sic{87} this very system.

Indeed, let $\varrho$ and $m$ be the genus and degree of $\lvert D+K\rvert$, and let $s$ be the number of intersections of a $C$ with a $D+K$. The dimension of the series cut out by $\lvert D+K\rvert$ on $L$ is
\[ p_a+m-\varrho+1, \]
and its order is $m+s$, while the genus of $L$ is
\[ \bar{\pi}=\pi+\varrho+s-1. \]

Thus the Riemann--Roch theorem gives the dimension of the series cut out on the same $L$ by $\lvert C+K\rvert$ as
\[ p_a+m-\varrho+1-(m+s-\bar{\pi})-1=p_a+\pi-1. \]

Another criterion for regularity (useful in questions of the postulation of a surface with respect to the varieties $V_{n-1}$ of a space $S_n$ of $n>3$ dimensions) concerns multiples of a linear system: \textit{Multiples of sufficiently high order of an irreducible system, at least $\infty^2$, $\lvert C\rvert$, with no fundamental curves, are regular.}

\leavevmode \Pg{149}Take a value of $h$ for which the system $\lvert hC\rvert$ contains the canonical system $\lvert K\rvert$ as a partial system, so that
\[ \lvert hC-K\rvert=\lvert D\rvert. \]

We know that for sufficiently large $s$ the system adjoint to $\lvert sC\rvert$, namely $\lvert sC+K\rvert$, is regular. Now we will have
\[ \lvert(s+h)C\rvert=\lvert sC+K+D\rvert, \]
where $D$ will be a curve generally made up of several components, simple or multiple, of positive or negative degree. What we have to show, then, is that the regular system $\lvert sC+K\rvert$ is enlarged at each step to a regular system (by the criterion of \S~8) when we add to it the irreducible components of $D$.

Indeed, let $L$ be an irreducible component of $D$, with characters $\varrho$ and $\nu$. Since in any case $\varrho\geq0$, we see that the number of intersections of $L$ with the curves we are adding to it from $\lvert sC+K\rvert$ (where $s$ is as large as we please) is
\[ m=st+2\varrho-2-\nu\Sic{88}>\varrho-\nu, \]
with $t>0$ because $L$ is not a fundamental curve for $\lvert C\rvert$. The analogous inequality always holds for the number of intersections of the curves of $\lvert sC+K+L\rvert$ with a component of $D$, and so on as we add to $\lvert sC+K\rvert$ all the irreducible components of $\lvert D\rvert$.

In the end, the system $\lvert sC+K+D\rvert$, which is the multiple system $\lvert(s+h)C\rvert$, turns out to be regular when $s+h$ is sufficiently large. Q.E.D.

It will be enough to explain this in the first significant case, where we are to add $\lvert sC+K+L\rvert$ to $L$ itself, which we suppose occurs as a double component of a curve $D$ and has genus $\varrho\geq0$ and negative degree $\nu=-\nu'$. We say, then, that in this case the number of intersections of $L$ with the curves of $\lvert sC+K+L\rvert$ is
\[ st+2\varrho-2+\nu'-\nu'=st+2\varrho-2>\varrho+\nu', \]
for $s$ sufficiently large compared with $\nu'=-\nu$.

The theorem just proved can be stated as follows:

\textit{Every normally large linear system} (with respect to the canonical system) \textit{is regular.}

Let us point out explicitly that the \textit{property does not hold} for large systems that are \textit{not} \textit{normally} large.

The simplest example is given by linear systems that have proper fundamental curves:

\textit{If the linear system $\lvert C\rvert$ has a proper fundamental curve $\theta$} \Pg{150}\textit{of genus $\varrho>0$, then however large the multiples of $\lvert C\rvert$ may be, they have superabundance}\NoteText{1}{s087L-1}{Cf.~\textsc{Enriques}, \textit{Ricerche ecc.}, 1893.}
\[ \omega\geq\varrho\NoteMark{1}{s087L-1}. \]

Indeed, splitting off a $\theta$ of degree $-\nu$ from $\lvert sC\rvert$ reduces the effective dimension of the system by 1, its degree by $\nu$, and its genus by $\nu+\varrho-1$, and hence raises\Sic{89} its virtual dimension by $\varrho-1$. This means that the superabundance $\omega$ of $\lvert sC\rvert$ exceeds the superabundance $\omega'$ of $\lvert sC-\theta\rvert$ by $\varrho$:
\[ \omega=\omega'+\varrho. \]

Notice that in general (for $\varrho>1$) we also have $\omega'>0$, so that the genus $\varrho$ of the fundamental curve is only a lower bound for the superabundance of $\lvert sC\rvert$. Here a simple projective example is instructive: a surface $F$ of order $n$ (with plane sections $C$), with an isolated multiple point of order $i>3$, on which the surfaces $\varphi_s$ (of sufficiently high order $s$) cut out the linear system $\lvert sC\rvert$.

We see at once not only that the general $\varphi_s$ cut out on $F$ a superabundant system (with the fundamental curve $\theta$ represented by the neighborhood of $O$), but also that the systems cut out on $F$ by the $\varphi_s$ passing through $O$ with multiplicities $1,\,2,\,\Dots\,i-3$ are superabundant, whereas the system cut out by the adjoint $\varphi_s$ that pass $i-2$ times through $O$ is regular. From this we can easily calculate the superabundance $\omega$ of $\lvert sC\rvert$.

\Sec{sec.IV.16}{16}{More precise results on the regularity of the system adjoint to a curve on a regular surface.}{More precise results on the regularity of the system adjoint to a curve on a regular surface}

We want to look more closely at the question of regularity or superabundance for linear systems larger than the canonical system, taking the simple case of \textit{regular surfaces} with $p_g=p_a=p>0$.

If $\lvert C\rvert$ is a linear system larger than the canonical system $\lvert K\rvert$, we have
\[ \lvert C-K\rvert=\lvert L\rvert, \]
where $\lvert L\rvert$ denotes an effective system, and hence
\[ \lvert C\rvert=\lvert L+K\rvert=\lvert L'\rvert. \]

Thus $\lvert C\rvert$ can be viewed as the system adjoint to an effective curve $L$. Now \textit{if $L$ is irreducible}, of genus $\pi>0$, \textit{its adjoint system is certainly regular}, of dimension $p+\pi-1$, since it cuts out on $L$ a (complete) series that cannot exceed the canonical series $g^{\pi-1}_{2\pi-2}$.

\leavevmode \Pg{151}The same conclusion---\textit{regularity of the system adjoint to $L$}---extends to the case where $L$ is a \textit{connected curve broken up in any way into simple parts}.

A \textit{connected curve} made up of simple components means a ``curve that, however it is divided into two parts, gives curves with some point (of connection) in common'', or, in topological terms, a ``curve or Riemann surface on which there is always a continuous path joining any two points''.

For connected curves made up of simple components, as just defined, we have the following

\textit{Lemma on the geometric composition of connected curves.} A connected curve $L$ made up of $s$ simple components can always be formed by adding to a connected part made up of $s-1$ components $L_1+L_2+\Dots+L_{s-1}$ an $s$th component $L_s$ that has some point (of connection) in common with it.

The proof is by mathematical induction: suppose the given $L$ contains a connected part made up of $h$ simple irreducible components with $h<s$. This part must be connected to the rest, and hence to at least one of its components; adding that component gives a connected part of $L$ made up of $h+1$ components.

As a \textit{corollary}: given a connected curve $L$ made up of $s$ simple components, we can take them in an order $L_1,\,L_2,\,\Dots,\,L_s$ so that in
\[ L=L_1+L_2+\Dots+L_s \]
all the parts $L_1+L_2+\Dots+L_h$ ($h=1,\,2,\,\Dots,\,s$) are connected.

From this property it is easy to see that ``the adjoint system $\lvert L'\rvert$ is regular'', as we stated above. Indeed, let $\pi_h$ be the genus of $L_1+\Dots+L_h$, let $\bar{\pi}_h$ be the genus of $L_h$, and let $i_h$ be the number of intersections $(L_1+\Dots+L_{h-1})L_h$. The genus of
\[ L=L_1+\Dots+L_s=(L_1+\Dots+L_{s-1})+L_s \]
will then be
\[ \pi_s=\bar{\pi}_s+\pi_{s-1}+i_s-1, \]
and the series cut out by $\lvert L'\rvert$ on $L_s$ will be of order
\[ n_s=2\bar{\pi}_s-2+i_s \]
and dimension
\[ r_s\leq\bar{\pi}_s-2+i_s; \]
splitting off $L_s$ from $\lvert L'\rvert$ will therefore impose
\[ r_s+1\leq\bar{\pi}_s+i_s-1 \]
conditions.

\leavevmode \Pg{152}It follows, then, that if the system $\lvert(L_1+\Dots+L_{s-1})'\rvert$ adjoint to $\lvert L_1+\Dots+L_{s-1}\rvert$ is regular, we have exactly
\[ r_s+1=\bar{\pi}_s+i_s-1, \]
and the system $\lvert L'\rvert$ adjoint to $\lvert L\rvert=\lvert L_1+\Dots+L_s\rvert$ is regular as well. The stated theorem holds for an $L$ made up of $s$ components (simple and connected to one another) if it holds for a curve made up of $s-1$ components. And this gives the proof in general, since $\lvert L'_1\rvert$ is regular.

Unlike what happens for connected curves, the systems adjoint to disconnected reducible curves are not regular but superabundant. More precisely:

\textit{The system $\lvert L'\rvert$ adjoint to a curve $L$ made up of $s$ simple irreducible parts with no points in common has superabundance $s-1$.}

The proof uses the same inductive argument as for connected curves. Take, for example, a curve $L$ (of genus $\pi$) made up of two parts $L_1$ and $L_2$, of genera $\pi_1$ and $\pi_2$, with no points in common ($\pi=\pi_1+\pi_2-1$). Then the adjoint system $\lvert L'\rvert=\lvert(L_1+L_2)'\rvert$ cuts out on $L_1$ the complete canonical series $g^{\pi_1-1}_{2\pi_1-2}$, and the residual system to $L_1$ with respect to it---which is $\lvert L'_2\rvert$---cuts out on $L_2$ the canonical series $g^{\pi_2-1}_{2\pi_2-2}$; the latter system $\lvert L'_2\rvert$ is regular, so $\lvert L'\rvert$ is superabundant, of dimension
\[ p+\pi=p+(\pi_1+\pi_2-1)-1+\omega, \]
with
\[ \omega=1. \]

After this it is also easy to evaluate the superabundance of the system $\lvert(L+\Sigma s_i\theta_i)'\rvert$ adjoint to a disconnected curve $L+\Sigma s_i\theta_i$ made up of an irreducible curve $L$ of degree $>0$, say, for simplicity, a curve varying in a linear system $\infty^2$, and several irreducible curves $\theta_i$ of degree $\nu_i<0$, fundamental for this system $\lvert L\rvert$, each counted a certain number $s_i$ of times.

\Sec{sec.IV.17}{17}{Continued: the system adjoint to a connected curve with multiple components on a regular surface.}{Continued: the system adjoint to a connected curve with multiple components on a regular surface}

The results just given do not settle the whole question of the regularity or superabundance of the system adjoint to a curve $L$ on a regular surface when $L$ is made up in any way of simple and multiple parts. The difficulty here lies in the very notion of a ``connected curve'', which has to be extended to an arbitrary $L$ composed as above. \NP{} We call a curve $L$ an \textit{(arithmetically) connected curve}, however it is made up of simple and multiple irreducible components, \Pg{153}when any two parts $L_1$ and $L_2$ into which it is divided always have a (virtual) number of points in common satisfying
\[ L_1L_2>0: \]
it is not ruled out that some part of $L_1$ may have a negative number $-n$ of points in common with $L_2$ (containing at least one multiple component of $L_2$, of negative degree), provided the remaining part then has more than $n$ points in common with the same $L_2$.

Considering connected curves made up in any way with multiple parts brings up difficulties that A. \textsc{Franchetta}\Note{1}{s088R-1}{\textit{\Lang{italian}{Sulla caratterizzazione delle curve eccezionali riducibili di prima specie}}, in Boll. dell'Unione Mat., Bologna, 1941.} has set out and that we should point out here.

Contrary to what intuition suggests in the case of simple parts (which have a number $\geq0$ of points in common with other parts), we can \textit{not} say in general that adding to a connected curve $L$ a component $C$ that meets it in $n>0$ points always gives a connected curve $L+C$.

Indeed, \textsc{Franchetta} gives \textit{examples of disconnected curves made up of $s$ components that can be decomposed into a connected curve made up of $s-1$ components and a component that meets it in a positive number of points.}

With this, the proof of the lemma (\textit{on geometric composition}) that we established in the preceding section for connected curves made up of simple components also falls through: we cannot say in general that an arithmetically connected curve of $s$ components can always be formed by adding an irreducible component to a connected curve of $s-1$ components.

Arithmetically connected curves do, however, have certain properties, brought to light by \textsc{Franchetta}\Note{2}{s088R-2}{l. c.}, which take the place of the preceding ones and are stated in the following theorems:

\textit{Theorem~I.} -- A curve $L$ (made up in any way of simple or multiple irreducible components) is arithmetically connected if each connected part of it is connected to the rest (that is, it has a virtual number $>0$ of points in common with it).

Indeed, if $L=A+B$ is not connected, so that $AB\leq0$, either $A$ is connected and we have a connected part of $L$ that meets the residual part in a number $\leq0$ of points, or $A$ can be decomposed into two parts $A_1$ and $A_2$ not connected to one another:
\[ A=A_1+A_2,\qquad A_1A_2\leq0. \]
\Pg{154}Now since $AB\leq0$, at least one of the two curves, say $A_1$, has a nonpositive number of intersections with $B$; but in that case we have
\[ L=A_1+(A_2+B) \]
with
\[ A_1(A_2+B)=A_1A_2+A_1B\leq0, \]
that is, there is a part $A_1$ of $A$, within $L$, disconnected from the residual part. Now either $A_1$ is connected or it will contain a part $A_{11}$ disconnected from the residual curve $(L-A_{11})$, and so on. But the sequence of successive parts $A,\,A_1,\,A_{11},\,\Dots$, whose number of components keeps decreasing, will end with a connected curve made up of one or more irreducible components: the last part so obtained would be a curve connected in itself and disconnected from the residual curve.

\textit{Theorem~II.} -- From an (arithmetically) connected curve $L$ we can remove a connected part $B$ (made up of one or more components) so that the residual part $L-B$ is still connected.

Of all possible connected parts of $L$, choose one, $B$, that has the smallest (positive) number of points in common with the residual part $A=L-B$; we claim that $A$ is connected too. If it were not, there would be a division into disconnected parts
\[ \begin{aligned} A&=A_1+A_2:\\ A_1A_2&\leq0, \end{aligned} \]
where we may suppose that $A_1$ is connected in itself (Theorem~I). But in that case $B$ must have a positive number of intersections with each of the parts $A_1$ and $A_2$ of $A$, for otherwise we would have $(B+A_1)A_2\leq0$ or $(B+A_2)A_1\leq0$, and so $L$ would be disconnected. We will therefore have
\[ BA_1>0\qquad\text{and}\qquad BA_2>0, \]
hence
\[ BA_1<BA=B(A_1+A_2), \]
and a fortiori
\[ (B+A_2)A_1<BA; \]
thus $A_1$, a connected part of $L$, would have fewer intersections with the residual part than $B$ does, contrary to our assumption.

\textsc{Franchetta}'s theorems take the place, up to a point, of the intuitive properties that characterize connected curves made up of simple components, as we will see below.

Even so, it does not seem easy to deduce from them, without exception, the regularity of the system $\lvert L'\rvert$ adjoint to an arbitrary connected curve $L$ (with multiple components of negative degree). We can try a somewhat indirect route, closely tied to our treatment of the Riemann--Roch theorem, but it still depends on a working hypothesis that we will bring out below.

\leavevmode \Pg{155}Take on the surface $F$ a regular linear system $\lvert C\rvert$ that is a multiple of sufficiently high order of an irreducible system, at least $\infty^2$, with no fundamental curves, so that, first of all, $\lvert D\rvert=\lvert C+L\rvert$ is irreducible. We can suppose that both $\lvert L\rvert$ and its adjoint system $\lvert L'\rvert=\lvert L+K\rvert$ cut out complete series on a curve $\bar{D}$ of this normally large system $\lvert C+L\rvert$. We will now see that $\lvert C\rvert$ also cuts out a complete series on such a curve $\bar{D}$. Indeed, let $G$ be a group of the complete series $CD$, and let $\Gamma$ be a group residual to $G$ with respect to the characteristic series of $\lvert D\rvert$, a section of $D$ by $L$. Then $G+\Gamma$ is the base group of a pencil of curves $D$ that have no intersections with the components of $L$ outside $\bar{D}$.

Now if we require a $D$ of this pencil to contain a point of $L$ outside $\bar{D}$, then, since $L$ is connected, the whole connected curve will split off from $D$, leaving a $C$ through $G$. Q.E.D.

The preceding proof rests on the assumption that, because $L$ is arithmetically connected, when we require a $D$ of the pencil in question to contain a point of $L$ outside $\Gamma$, the whole of $L$ splits off, that is, each of its components splits off with the multiplicity with which it occurs in $L$.

This property seems true to us, but we have no complete proof. We will take it as a working hypothesis, with the understanding that the preceding result and the consequences we will draw from it depend on the validity of that hypothesis.

Now that we have seen that the regular system $\lvert C\rvert$ cuts out on the curve $D$ of $\lvert D\rvert=\lvert C+L\rvert$ a complete series $g$ residual to the one cut out by $\lvert L'\rvert=\lvert L+K\rvert$, we can find the dimension of the latter series (and hence of $\lvert L'\rvert$), which equals the index of speciality of $g$ less one. Denoting by $n$ the degree of $\lvert C\rvert$, by $\varrho$ its genus, and by $m$ the number of intersections $CL$, we find that the order of the series $g$ will be
\[ n+m \]
and its dimension
\[ r=p+n-\varrho+1, \]
while the genus of $D$ is
\[ \pi+\varrho+m-1. \]

Thus the index of speciality $i$ of $g$ is given by
\[ n+m-(\pi+\varrho+m-1)+i=p+n-\varrho+1, \]
and it follows that the dimension of the series $(DL'\Sic{91})$ residual to $CD$ is
\[ i-1=p+\pi-1. \]

Thus $\lvert L'\rvert$ has this same dimension and is regular.

\leavevmode \Pg{156}In conclusion: \textit{On a regular surface of genus $p>0$, the system adjoint to an arithmetically connected curve is always regular.}

\Sec{sec.IV.18}{18}{On the reducibility of the canonical system.}{On the reducibility of the canonical system}

The theorem proved in the preceding section has notable applications to the bicanonical system and the pluricanonical systems. To see what they mean, we should go back to the question of the reducibility of the canonical system.

Noether thought he could prove that the canonical system of a surface of genus $p>0$ can be reducible in only two cases:

1) when there are exceptional curves (of genus $\varrho=0$ and degree $\nu=-1$) that form fixed parts of the impure canonical system;

2) when the (absolute) linear genus is $p^{(1)}=1$, in which case the pure canonical curves are in general composed with the elliptic curves of a pencil.

Thus for $p^{(1)}>1$ the pure canonical system would always be irreducible. But Noether's deduction goes wrong, and there are actual \textit{examples of reducible} (pure) \textit{canonical curves} $K$ on surfaces of genus $p>0$ and linear genus $p^{(1)}>1$:

1) The first example is furnished by the double plane with branch curve $C_{2n}$ of order $2n$, with a $(2n-6)$-fold point $O$ ($n>4$) and two $[3,3]$ points, $A_1$ and $A_2$, collinear with $O$ on a line $a$:
\[ (p=2n-7,\qquad p^{(1)}=4n-15). \]

The canonical curves $K$ have as their (double) images the curves $C_{n-3}$ with $O$ as an $(n-4)$-fold point and passing through $A_1$ and $A_2$ with multiplicity one, and which therefore break up into $C_{n-4}$ with $O$ as an $(n-5)$-fold point and the fixed part $a$. Now this line represents an (irreducible) curve $\theta$, a fixed component of the curves $K$, which is not exceptional, since it has genus $\varrho=0$ and degree $\nu=-2$. We can also see this from the fact that it has two intersections with the residual components of the curves $K$, for the number of these intersections is
\[ \begin{aligned} &2\varrho-2-2\nu=2\\ &(\varrho=0,\qquad \nu=-2). \end{aligned} \]

2) A second example is furnished by the double plane with branch curve $C_{10}$, of order 10, with 3 points $[3,3]$ on a line $a$ that is not part of $C_{10}$. A simple count of constants gives us a linear system of $C_{10}$ with 3 assigned triple points on $a$ and as many triple points infinitely near them in given directions, a system of \Pg{157}dimension 29, which therefore does not reduce to the system $\infty^{26}$ consisting of $a$ counted twice and curves $C_8$ with 3 tacnodes and given tacnodal tangents. Now, on the double plane we have constructed, the images of the canonical curves are conics that break up into the fixed line $a$ and a variable line. The corresponding fixed part $\theta$ of the canonical system $\lvert K\rvert$ is a curve of genus $\varrho=1$ and degree $\nu=-1$; the genera of the surface $F$ are
\[ p=3,\qquad p^{(1)}=6. \]

We can calculate the degree $\nu=-1$ of $\theta$ by observing that $\theta$---a fixed part of $\lvert K\rvert$---has 2 intersections with the residual curves, so that
\[ 2\varrho-2-2\nu=-2\nu=2,\qquad \nu=-1. \]

On the other hand, the complete curve corresponding to $a$ on $F$ is a curve of genus 4 made up of 3 elliptic curves of degree $-1$ corresponding to the $[3,3]$ points and our $\theta$, which has one point in common with each of them. The total degree of this complete curve is
\[ -3-1+2.3=2. \]

3) A third example is furnished by the double plane with branch curve $C_{12}$, of order 12, with 4 points $[3,3]$ on a line $a$ (which is not part of $C_{12}$). A count of constants proves the existence of irreducible $C_{12}$ that do not contain $a$. Now the canonical curves $K$ are given on the double plane by cubics that break up into the line $a$ and a variable conic. The line $a$ corresponds to a $\theta$, a fixed component of the curves $K$, of genus $\varrho=1$ and degree $\nu=-2$; indeed, $\theta$ has 4 intersections with the residual curves, so that\NoteText{1}{s090R-1}{Let us mention one more example, an irregular surface with $p_a=2$, $p_g=3$, $p^{(1)}=11$, represented on the double plane with branch curve $C_{12}$ made up of 3 quartics $C_4$ (of a pencil) that touch one another at 8 points of a conic $C_2$. The images of the canonical curves break up into the conic $C_2$, to which a fixed $\theta$ of genus 3 corresponds, and a variable line. The surface contains an irrational (elliptic) pencil of curves, represented by the pencil of the quartics $C_4$, in agreement with a general theorem of M. \textsc{De Franchis} on irregular double planes.}
\[ 2\varrho-2-2\nu=-2\nu=4,\qquad \nu=-2\NoteMark{1}{s090R-1}. \]

The complete curve corresponding to $a$ on $F$ is a curve of genus 5 made up of 4 elliptic curves of degree $-1$ corresponding to the $[3,3]$ points and our $\theta$, which has one point in common with each of them. The total degree of this complete curve is
\[ -4-2+2.4=2. \]

\leavevmode \Pg{158}\textit{Note.} -- At present we do not know whether there are surfaces with $p^{(1)}>1$ whose canonical system is reducible in such a way that its variable parts are composed with the curves $k$ of a pencil\Note{1}{s091L-1}{Actual examples have recently been constructed by \textsc{G. Pompilj}: \textit{\Lang{italian}{Alcuni esempi di superficie algebriche a sistema canonico puro degenere}}, Rend. Acc. Lincei, ser.~8, vol.~IV, 1948.}. As for this possibility, we can prove only the following proposition:

\textit{If the pure canonical curves of a surface of genus $p>1$} (apart from fixed parts) \textit{are composed with the curves $k$ of a pencil of genus $\pi$ and degree $n$, we always have}
\[ \pi\leq p^{(1)},\qquad n\leq p^{(2)}=p^{(1)}-1. \]

Let $\theta$ denote the possible fixed components of the curves $K$:
\[ |K|=\Sigma\theta+|sk|, \]
and let $\varrho$ and $\nu$ be the characters of one such $\theta$. Let us express the degree of $|K|$ as the sum of the intersection numbers for its components $k$ (irreducible or not) and $\theta$; we will have
\[ s(2\pi-2-n)+\Sigma(2\varrho-2-\nu)=p^{(1)}-1. \]

Now, working on a transformed surface with no exceptional curves, we will have for each $\theta$
\[ 2\varrho-2-\nu\geq0, \]
and hence
\[ 2\pi-2-n\leq p^{(1)}-1. \]

On the other hand, a curve $k$ has with the residual curve $(s-1)k+\Sigma\theta$ the virtual number of intersections
\[ 2\pi-2-2n\geq0. \]

From this we deduce
\[ n\leq\pi-1 \]
and
\[ \pi\leq p^{(1)},\qquad n\leq p^{(1)}-1. \] \Qed{Q.E.D.}

\Sec{sec.IV.19}{19}{On the regularity of the bicanonical system}{On the regularity of the bicanonical system}

The possibility that the pure canonical system $|K|$ of a surface with $p>0$ and $p^{(1)}>1$ is reducible forces us to look more deeply into the question ``whether the bicanonical system and the pluricanonical systems are regular''. To do so we must prove that, however the curves $K$ may break up into simple and multiple parts, they are always connected (for $p^{(1)}>1$). The adjoint system is therefore regular,
\[ |2K|=|K'|, \]
\Pg{159}and likewise, since the curves of $|2K|$ are also connected, the tricanonical system is regular,
\[ |3K|=|(2K)'|\quad\text{etc.} \]

In words: \textit{On a regular surface of genus $p>0$ and linear genus $p^{(1)}>1$, the bigenus is exactly}
\[ P=p+p^{(1)} \]
\textit{and the $i$th genus is}
\[ P_i=p+\frac{i(i-1)}{2}(p^{(1)}-1)+1\Sic{95}. \]

To prove this important theorem, we should show, in order, that for $p>0$ and $p^{(1)}>1$: \NP{} 1) the variable parts of the bicanonical system are irreducible;

2) the canonical curves $K$, however they may break up, are always connected, of \textit{order of connection} $\geq2$ (that is, any part of $K$ has at least 2 intersections with the residual part).

3) consequently, the pure bicanonical system is regular, of dimension $p+p^{(1)}-1$ and no greater.

These conclusions extend a fortiori to pluricanonical systems of order $>2$.

1) The first proposition is easy to prove. First, if $p\geq2$ and $p^{(1)}>1$, the variable parts of the canonical curves are irreducible or made up of irreducible curves $C$, of genus $\pi>1$, belonging to a pencil. Thus the curves $C'$ adjoint to a $C$ form a linear system of dimension $p+\pi-1$ (at least), cutting out on $C$ the complete canonical series $g_{2\pi-2}^{\pi-1}$; two curves $C'$ have at least $2\pi-2$ variable intersections, so the curves $C'$ are not composed with the curves of a pencil. A fortiori the bicanonical system $|2K|$, which contains $|C'|$ as a partial system, cannot have reducible variable parts composed with the curves of a pencil.

The theorem extends to the case $p=1$. In this case, if the variable parts of the bicanonical curves are composed with the irreducible curves $C$ of a pencil, then, first of all---since $p^{(1)}>1$---their genus must be $\pi>1$\Note{1}{s091R-1}{Indeed, we will see later that if a surface has a pencil of elliptic curves and its geometric genus is positive, then its linear genus is necessarily $p^{(1)}=1$.}. Now if the components $C$ that occur in the curves of $|2K|$ are $s$ in number ($P=s+1$ being the bigenus of the surface), then, since $p=1$, there will be $s$ curves $C_{\frac{1}{2}}$ whose doubles belong to the pencil $|C|$:
\[ K=\theta+sC_{\frac{1}{2}}. \]

\leavevmode \Pg{160}Now the system $|C'_{\frac{1}{2}}|$ adjoint to a curve $C_{\frac{1}{2}}$ and contained in $|2K|$ would have to have the curves $C$ of $|C|$ as its variable parts. But this is impossible, because its dimension is not one but (at least) $p+\pi-1=\pi>1$\Note{1}{s092L-1}{Proposition 1) can also be proved in another way, by showing first that we must have $\pi=2$ and hence necessarily $p>1$. If the variable parts of the bicanonical curves $2K$ are made up of $s$ ($>1$) curves $C$ of a complete linear pencil, then, denoting the fixed parts of $|2K|$ by $\theta$, we will write
\[ |2K|=\Sigma\theta+|sC|. \]
\NP{} Now let $n$ and $\pi\Sic{96}$ denote the degree and genus of $|C|$, and $\nu$ and $\varrho$ those of a $\theta$, and let us calculate the additive character of the curves $2K$ that expresses the number of their intersections with a $K$; we will have
\[ 2K\cdot K=2p^{(1)}-2=\Sigma(2\varrho-2-\nu)+s(2\pi-2-n). \]
\NP{} But, working on a surface without exceptional curves, as we may, we have
\[ 2\varrho-2-\nu\geq0, \]
and therefore
\[ s(2\pi-2-n)\leq2p^{(1)}-2. \]
Thus, for the pencil $|C|$ to be complete, its dimension must be $r=1$; so, if $|C|$ is not contained in the canonical system $|K|$, we have
\[ p+n-\pi+1\leq1 \]
and
\[ n\leq\pi\Sic{98}-1; \]
and this inequality holds a fortiori if $|C|$ is contained in $|K|$, because in that case $|2C|$ is part of the adjoint system
\[ |C'|=|C+K|. \]
\NP{} This being so, if $\pi>2$, we will have
\[ \begin{aligned} s(\pi-1)&\leq2p^{(1)}-2\\ \pi-1&\geq2\\ p^{(1)}-1&\geq s, \end{aligned} \]
and consequently the dimension of $|2K|$ is
\[ \geq p+p^{(1)}-1>s, \]
contrary to the assumption that $|2K|$ consists of groups of $s$ curves of the pencil $|C|$ and so has dimension $s$. \NP{} Having thus proved our proposition in the case $\pi>2$, we still have to discuss the possibility $\pi=2$. \NP{} In this case the pencil of curves $C$ of genus $\pi=2$ lets us represent the surface on a double plane with branch curve $f_{2m}$ of a certain even order $2m$, with a $(2m-6)$-fold or $(2m-5)$-fold point $O$ and other elementary singularities: quadruple points and $[3,3]$ points. \NP{} In this plane the bicanonical curves have as their images curves $\Phi_{2m-6}$ adjoint to $f_{2m}$, made up of a fixed $\Phi_{2m-6-s}$ and $s$ lines through $O$. Since there is at least one canonical curve counted twice among the bicanonical curves, $\Phi_{2m-6-s}$ must be twice a curve $\Psi_{m-3-h}$ ($s=2h$) that, together with $h$ lines through $O$, makes up the image of a canonical curve. Since $h\geq1$, we deduce $p>1$, a case already dealt with in the first part of the text!}.

\leavevmode \Pg{161}2) To prove that the canonical curves $K$ are connected, it will suffice to prove that the bicanonical curves of $|2K|$ are connected, and for this we must show that the supposition that they are disconnected leads to a contradiction. Now the bicanonical system $|2K|$ will consist of a fixed part $L$ (however it may be composed) and irreducible variable parts $C$:
\[ |2K|=L+|C|. \]

If the curves of this system are disconnected, they can be divided into two parts with a number $\leq0$ of points in common. One of these parts will contain a $C$ and a (fixed) part $E$ of $L$, while the other will be a fixed $D$:
\[ L=D+E,\qquad (C+E)D\leq0. \]

Now we may take $D$ to be connected. If it were not, it could be decomposed into two parts $D_1$ and $D_2$ with zero or a negative number of points in common, and one of them---say $D_1$---would have
\[ D_1(C+E+D_2)\leq0 \]
intersections with the residual curve. By continuing in this way, we would in any case find a connected part of $L$, and hence of $C+L$, that has a number $\leq0$ of intersections with the residual curve.

Suppose, then, that $D$ is connected, and let $\varrho$ be its genus and $\nu$ its degree. Since $D$ is connected, we will have
\[ \varrho\geq0. \]\Note{1}{s092R-1}{We prove this proposition by mathematical induction for curves $D$ made up of $s$ irreducible components, assuming it has been proved for curves made up of fewer than $s$ components. Indeed, $D$ can be decomposed into two parts $D_1$ and $D_2$, each connected in itself and connected to the other, with $n>0$ points in common. Thus, if $\varrho_1$ and $\varrho_2$ denote the genera of these curves, we will have
\[ \begin{aligned} \varrho&=\varrho_1+\varrho_2+n-1,\\ \varrho_1&\geq0,\quad \varrho_2\geq0,\quad \varrho\geq0. \end{aligned} \] \Qed{Q.E.D.}}

Let us write the number of intersections of $D$ with the residual curve with respect to the bicanonical system $|2K|$:
\[ D(2K-D)=D(C+E)=4\varrho-4-3\nu\leq0. \]

From this it follows that
\[ \nu\geq\frac{4}{3}(\varrho-1). \]

Now, if $\varrho=0$, since $\nu$ is an integer, we will have
\[ \nu\geq-1; \]
\Pg{162}so either $\nu\geq0$, which implies $p=0$, or $D$ is an exceptional curve of the surface ($\varrho=0,\ \nu=-1$). We may suppose that the surface has been transformed so as to contain no such curves, and so we may discard the possibility $\varrho=0$ and take
\[ \varrho\geq1. \]

But if $\varrho=1$, then, since we cannot have $\nu>0$ (otherwise $p=0$), we will have $\nu=0$. We then find that the bicanonical and pluricanonical curves of $|iK|$ have zero intersections with $D$, while $D$ itself always has zero intersections with the residual curves of $|iK-D|$, $|iK-2D|$, etc. It follows that the curves of $|iK|$ are composed with the elliptic curves of a pencil and that the linear genus is $p^{(1)}=1$, contrary to our assumption ($p^{(1)}>1$).

In conclusion, if the bicanonical curves are disconnected, a part $D$ of them that is connected in itself and has a number $\leq0$ of intersections with the residual curves must have genus $\varrho>1$ and degree
\[ \nu\geq\frac{4}{3}(\varrho-1)>\varrho-1. \]

But this conclusion is absurd: it contradicts the assumption that $D$ is part of the fixed part $L$ of the curves of $|2K|$, since, by the Riemann--Roch theorem, the dimension of the complete system $|D|$, of index of speciality $p$, is
\[ p+\nu-(\varrho-1)-p>0. \]

Thus the curves of the bicanonical system $|2K|$, and hence the curves $K$ of the canonical system, are connected. Any part of a $K$, of genus $\varrho$ and degree $\nu$, will have an even number $>0$ of points in common with the residual part:
\[ 2\varrho-2-2\nu\geq2, \]
and so the \textit{order of connection of the curves $K$} is $\geq2$.

3) Since the pure canonical curves $K$ are connected (for $p>0$, $p^{(1)}>1$), it follows that the bicanonical system $|2K|=|K'|$ is regular. Similarly all the pluricanonical curves turn out to be connected, and so here too the corresponding systems are regular:
\[ |K_i|=|\{(i-1)K\}'|. \]

\Sec{sec.IV.20}{20}{Note on the irreducibility of the bicanonical system.}{Note on the irreducibility of the bicanonical system}

Having proved that on a regular surface with $p>0$ and $p^{(1)}>1$ \textit{the pure bicanonical system} is regular, we ask whether it is always irreducible, and---since we have ruled out the reducibility of its variable parts---what we must do is \textit{prove that it has no fixed parts} (apart from the exceptional curves).

\leavevmode \Pg{163}But the proof runs into delicate difficulties if the canonical curves are allowed to be made up of simple and multiple components in any way. We will confine ourselves to proving the theorem when \textit{the} (pure) \textit{canonical curves} $K$ \textit{are made up of simple components.}

In this case we know that a $K$ remains connected when we remove from it an (irreducible) component $K_1$ that has the minimum number $n$ ($\geq2$) of points in common with the residual curve $K_2$.

Now, if $\pi_1$ is the genus of $K_1$ and $\pi_2$ that of $K_2$, the genus of $K$ will be
\[ \pi=\pi_1+\pi_2+n-1. \]

Thus splitting off $K_1$ from $|K|$ lowers the dimension of the regular system adjoint to $|K|$ by $r_1+1=\pi_1+n-1>0$, where $r_1$ is the dimension of the series cut out by $|K'|$ on $K_1$. This means that $K_1$ cannot be a fixed part of $|K'|=|K_1+K'_2|$, since otherwise removing that part would give the system $|K'_2|$ of the same dimension.

Now---once we remove the component $K_1$---the curves of $|K_2|$ remain connected, but no longer (in general) with order of connection $\geq2$: they may have \textit{handles}, that is, components with \textit{one} point in common with the residual curve, which---if of genus 0---will be fixed parts of $|K'_2|$. Yet in any case these handles are not fixed parts of $|K'|$, for otherwise the series $g_{2\pi_1-2+n}$ cut out by $|K'|$ on $K_1$ would have fixed points and would not be complete, whereas it must have dimension
\[ r_1=\pi_1-2+n. \]

Thus, since the curves $K$ are connected curves of order of connection $\geq2$, we have seen that the adjoint system $|K'|$ can contain neither $K_1$ nor the handles of the residual curve $K_2$ as fixed parts. Now, if we strip a $K_2$ of such handles, we will have a connected curve $\overline{K}_2$, of order of connection $\geq2$, and we will prove in the same way that neither a component that can be removed without breaking the connection of the curve nor the handles of the residual curve are fixed parts of $|\overline{K}'_2|$. Continuing in this way, we find that none of the components of $K$ can be a fixed part of $|2K|=|K'|$. \Qed{Q.E.D.}

\Sec{sec.IV.21}{21}{The genera of a reducible surface.}{The genera of a reducible surface}

We would like to add a few words about reducible surfaces to what we have developed in this chapter. If a surface $F$ of a certain order $m$, which we will suppose has \Pg{164}normal singularities, breaks up into two surfaces $F_1$ and $F_2$ of orders $m_1$ and $m_2$ respectively, we ask how to determine the numerical characters of $F$ in terms of those of $F_1$ and $F_2$ and of the curve they have in common.

We should specify that the limiting surface $F_1+F_2$ will have a double curve that is the limit of the double curve of $F$ and is made up of three parts: a part of a certain order $\delta_1$, double for $F_1$ and not belonging to $F_2$; a second part, whose order we will denote by $\delta_2$, double for $F_2$ and not belonging to $F_1$; and finally a third part---of order $\delta$, say---belonging to $F_1$ and $F_2$. Apart from this there will be a curve $C$ of some genus $\pi$, the intersection of $F_1$ and $F_2$, which connects the two surfaces $F_1$ and $F_2$ whose sum we think of as the limit of $F$.

Now the question is to determine the numerical characters of the reducible surface $F=F_1+F_2$ in terms of the analogous characters of its two component surfaces and those of the common curve $C$ through which they are connected\Note{1}{s094L-1}{The fact that there must be a connecting curve of order greater than zero follows from applying the principle of degeneration to the plane section curves of $F$. Cf.~\textsc{Enriques--Chisini}, Op. cit.}. \NP{} Let us start with the arithmetic genus. We will simply write $p$ (equal to $p_a$) for the arithmetic genus of $F$, and $p_1$ and $p_2$ for the arithmetic genera of $F_1$ and $F_2$ respectively, while $\pi$, as we said, is the genus of the curve $C$.

Clearly we can calculate $p$ using the postulation formulas for the double curves of $F_1$ and $F_2$, or rather for the curves of orders $\delta_1,\delta_2\Sic{99}$ and $\delta$ that make up the limit of the double curve of $F$ as the surface degenerates into $F_1$ and $F_2$. This leads to the formula
\[ p=p_1+p_2+\pi, \]
which extends to surfaces Noether's formula for the genus of a reducible curve\Note{2}{s094L-2}{In general, for varieties of any dimension: cf.~\textsc{F. Severi}, \textit{\Lang{italian}{Fondamenti per la geometria sulle varietà algebriche.}} Rendic. Circolo Mat. di Palermo, 1909.}.

But we can justify the formula without carrying out the calculation just mentioned.

Indeed, the surfaces $\Phi_{m_1+m_2-4}$ of order $m_1+m_2-4$ adjoint to $F_1+F_2$ (for which $C$ is not to be treated as a double curve) will cut out on $F_1$ the system adjoint to $|C|$, of virtual dimension
\[ p_1+\pi-1, \]
and for each of these curves there will in general be infinitely many surfaces $\Phi_{m_1+m_2-4}$. The virtual dimension of this system of $\Phi_{m_1+m_2-4}$ \Pg{165}will be $p_2$, since there are $\infty^{p_2-1}$ $\Phi_{m_1+m_2-4}$ that break up into $F_1$ and a surface $\Phi_{m_2-4}$ adjoint to $F_2$. This gives the dimension of the system of $\Phi_{m_1+m_2-4}$ adjoint to $F_1+F_2$:
\[ p-1=p_1+p_2+\pi-1. \]

One might object that, because the surfaces $\Phi$ adjoint to $F_1+F_2$ are required to pass through a curve of order $\delta_2$ not belonging to $F_1$, they might cut out on $F_1$ a system of dimension less than that of the system $|C'|$ adjoint to $|C|$. But since we are dealing with \textit{virtual} dimensions, this does not affect our calculation, which could be replaced by a similar calculation with adjoint surfaces of higher order. \NP{} We conclude, then, that the \textit{arithmetic genus of a reducible surface whose components, of genera $p_1$ and $p_2$, are connected by a common curve of genus $\pi$ is}
\[ p=p_1+p_2+\pi. \]

Let us now find the linear genus $p^{(1)}$ of $F_1+F_2$.

To do this we need to know the linear genera $p_1^{(1)}$ and $p_2^{(1)}$ of $F_1$ and $F_2$, the genus of the connecting curve $C$, which we have already denoted by $\pi$, and the degrees $n_1$ and $n_2$ of this curve on $F_1$ and $F_2$ respectively.

\textit{The linear genus of the reducible surface is}
\[ p_1^{(1)}+p_2^{(1)}+8\pi-n_1-n_2-9. \]

Indeed, as we observed, the surfaces of order $m_1+m_2-4\Sic{100}$ adjoint to $F_1+F_2$ cut out on $F_1$ curves $C'$ adjoint to $C$, which have genus
\[ p_1^{(1)}+3\pi-3-n_1; \]
similarly, the curves that the same $\Phi$ cut out on $F_2$ have genus
\[ p_2^{(1)}+3\pi-3-n_2. \]

Now a curve of the first system on $F_1$ and a curve of the second on $F_2$ together form the intersection of $F_1+F_2$ with a $\Phi_{m_1+m_2-4}$ when they have in common a canonical group of $2\pi-2$ points formed by their intersections with $C$. Thus the genus of the curves made up of these two is
\[ p^{(1)}=p_1^{(1)}+p_2^{(1)}+8\pi-n_1-n_2-9. \] \Qed{Q.E.D.}

\Opens{167}\Chapter{9}{V}{Numerical invariants and multiple planes}{Numerical invariants and multiple planes}

\Sec{sec.V.1}{1}{The Zeuthen--Segre invariant.}{The Zeuthen--Segre invariant}

Up to this point we have introduced the invariants of surfaces defined in relation to the canonical system, following a procedure that seems a natural extension of the one that leads us to define the genus of a curve. But this last procedure can be extended in different directions, and so we can define other numerical characters of surfaces that also have an invariant meaning and can be used to advantage as the theory develops further. They are not, however, essentially new characters, since they can be expressed in terms of the arithmetic genus $p_a$ and the linear genus $p^{(1)}$, as we will have occasion to explain.

On the surface $F$, take a linear pencil of irreducible curves of genus $\pi\geq0$, with a certain number $n$ of effective base points (simple or multiple), and denote by $\delta$ the number of curves of the pencil that have a double point outside the base points.

\textit{The expression}
\[ I=\delta-n-4\pi, \]
\textit{formed from a linear pencil's number of base points, genus, and number of curves with a double point, does not depend on the arbitrary choice of pencil and so is a} (relative) \textit{invariant of the surface.}

The invariant meaning of this character was first recognized by \textsc{Zeuthen}\Note{1}{s095R-1}{\textsc{H. G. Zeuthen}, \textit{Etudes géométriques etc.} Math. Ann., IV, 1871.} for a pencil of plane sections of a surface. \textsc{C. Segre}\Note{2}{s095R-2}{\textsc{C. Segre}, \textit{\Lang{italian}{Intorno ad un carattere delle superficie ecc.}} Atti Acc. Scienze di Torino, 1896.} proved directly that the analogous characters for any two pencils on the surface are equal. Thus $I$ is usually called the \textit{Zeuthen--Segre invariant.}

\leavevmode \Pg{168}We will give Segre's proof, comparing two pencils $|C_1|$ and $|C_2|$ taken on the surface and in a completely generic relation to one another.

The first pencil will have a certain number $n_1$ of base points that we will suppose are simple and distinct. Likewise the second will have a certain number $n_2$ of base points, different from those of the first and also simple and distinct. We will denote the genera of the generic curves of the two pencils by $\pi_1$ and $\pi_2$, respectively, and the number of intersections $(C_1C_2)$ by $s$. And we will consider the curve $L$ that is the locus of points of contact of the curves $C_1$ and $C_2$, that is, the Jacobian of the two pencils.

A curve $C_1$ meets $L$ at the points of the Jacobian group of the series $g_s^1$ cut out by $|C_2|$ on $C_1$, and so at $2s+2\pi_1-2$ points, outside the $n_1$ base points that also belong to $L$. Similarly, a $C_2$ meets $L$ at $2s+2\pi_2-2$ variable points.

Now on the curve $L$, whose genus we will denote by $\pi$, we will have two $\infty^1$ series, of orders $2s+2\pi_1-2$ and $2s+2\pi_2-2$, which we will denote by $g_1$ and $g_2$, respectively. Consider the Jacobian group of $g_1$, which consists of
\[ 4s+4(\pi_1-1)+2\pi-2 \]
points.

Notice that the double points of the series $g_1$ on $L$ are the following:

1) the $\delta_1$ double points of the pencil $|C_1|$; indeed, a point of this kind is double for the group cut out by the corresponding $C_1$ on $L$;

2) the $\tau$ points where a $C_1$ and a $C_2$ have three-point contact, because at such a point there are two infinitely near points of a $C_1$ in common with $L$;

3) and finally the $n_2$ base points of the pencil $C_2$; indeed, one of these points appears as a fixed point of the series cut out by the curves $C_2$ on the $C_1$ that passes through it, and so counts twice in the Jacobian of this series; it therefore gives a simple contact of $C_1$ with $L$.

We then have \[ 4s+4(\pi_1-1)+2\pi-2=\delta_1+\tau+n_2. \]

Similarly, interchanging $|C_1|$ and $|C_2|$ gives
\[ 4s+4(\pi_2-1)+2\pi-2=\delta_2+\tau+n_1. \]

Subtracting, we get
\[ \delta_1-n_1-4\pi_1=\delta_2-n_2-4\pi_2. \] \Qed{Q.E.D.}

\textit{Remark.} -- We supposed that the base points of each of the two pencils $|C_1|$ and $|C_2|$ were simple and distinct, but we can do without these restrictions.

Suppose, for example, that a base point $O$ of $|C_2|$ is a multiple point of order $r$ greater than one, with variable tangents. It is then \Pg{169}easy to show that this point will have multiplicity $2r-1$ for the Jacobian $L$. Indeed, we can check that $L$, together with two curves $\overline{C}_1$ and $\overline{C}_2$ belonging to the two pencils respectively, forms the Jacobian curve of the net to which the two pencils
\[ \overline{C}_2+|C_1|\qquad \text{and}\qquad \overline{C}_1+|C_2| \]
belong, and so at $O$ it will have multiplicity $3r-1$; removing $C_2$ leaves $L$ with multiplicity $2r-1$ at $O$. Now when we go back to the preceding argument to find the multiplicity with which $O$ occurs in the group of points cut out on $L$ by the $C_1$ through $O$, we will find that it is $2r$, and hence that $O$ belongs $2r$ times to the Jacobian group of the $g_s^1$ on $L$. Consequently the point $O$ still counts once in calculating the order of the Jacobian series of $g_1$.

As for the case where one of our pencils has infinitely near base points, we can say that our formula still holds, as continuity requires, provided we count the curves of the pencil that acquire a double point (lowering the genus $\pi$) at a base point of the pencil itself or at a point infinitely near it. It will be enough to take the case where the pencil $|C_1|$ has a simple base point $O$ at which its curves touch. The pencil then contains a curve with a double point at $O$ and a second curve (infinitely near the first) with a double point infinitely near $O$. These two curves must be included in the count of $\delta$, which will therefore be equal to the number of curves of the pencil with a double point outside the base points, increased by 2.

We can now evaluate the equivalence of \textit{a curve $C_1$ with an $r$-fold point} outside the base points, by showing that it \textit{takes the place in general of $(r-1)^2$ curves with a double point.} Compare the pencil $|C_1|$, to which the curve with the $r$-fold point belongs, with a second, generic pencil $|C_2|$. First, as we have already noted, the $r$-fold point $P$ will be an $(r-1)$-fold point of the Jacobian of the two pencils $|C_1|$ and $|C_2|$. And on each branch of this Jacobian the point $P$ will appear as an $(r-1)$-fold point of the series cut out by the curves $C_1$\Sic{101}. Thus, repeating the preceding argument, $P$ will count $(r-1)^2$ times in calculating the invariant $I$. \NP{} Instead of a curve with a multiple point, a pencil $|C|$ may have a curve that contains a whole double or multiple component, for example, a curve
\[ C^{(0)}=2\chi+\psi, \]
where $\chi$ has a certain genus $\varrho\geq0$ and the residual curve $\psi$ (which may be absent) meets $\chi$ in a certain number $i\geq0$ of points. \Pg{170}It is not hard to evaluate the equivalence of this curve $2\chi+\psi$, that is, the number of curves $C$ with a double point that it absorbs.

This calculation is worked out in a memoir by \textsc{Castelnuovo--Enriques}\Note{1}{s097L-1}{\textsc{Castelnuovo--Enriques}, \textit{Sopra alcune questioni fondamentali ecc.} Ann. di Mat., 1901.}. We will give it here in the simplest case, without the complication of infinitely near base points, taking the pencil to have no base points, since this is the case in which we will want to apply the formula later to irrational pencils.

Comparing the linear pencil $|C|=|C_1|$ with another generic pencil $|C_2|$, we first note that $\chi$ splits off from the Jacobian $L$ of the two pencils, and that the curve $L_1$, its residual part, will pass through the $i$ points common to $\chi$ and $\psi$ that are triple points of the curve $C^{(0)}$. Following a procedure like the one we used in the general case, we must find the orders of the series cut out on $L_1$ by the curves of the pencils $|C_1|$ and $|C_2|$. \NP{} To begin with, the order of the series $g_{m_1}^1$ cut out on $L_1$ by the curves $C_1$ is
\[ m_1=2s+2\pi_1-2\qquad \text{with}\qquad s=(C_1C_2), \]
for that is the number of curves $C_2$ that touch a generic $C_1$.

To determine the order of the series $g_{m_2}^1$ cut out on $L_1$ by the curves $C_2$, we must keep in mind that the Jacobian group of the series $g_s^1$ cut out by the curves $C_1$ on a generic $C_2$ also contains the group of points where that $C_2$ meets $\chi$. Denoting the number of these points $(C_2\chi)$ by $\sigma$, we find that the number of curves $C_1$ having proper contact with a generic $C_2$ is
\[ m_2=2s+2\pi_2-2-\sigma, \]
and this is also the number of intersections $(C_2L_1\Sic{103})$. Now, if $P$ denotes the genus of the Jacobian $L_1$, the Jacobian group of the series $g_{m_1}^1$ on $L_1$ will consist of $2m_1+2P-2$ points, and that same group is made up of: \NP{} 1) the $\bar{\delta}$ double points of the remaining nodal curves of the pencil $|C_1|$;

2) the $\tau$ three-point contacts of a $C_1$ with a $C_2$;

3) the $n_2$ base points of the pencil $|C_2|$;

4) the $i$ points common to $\chi$ and $\psi$, each of which must be counted twice because it is triple for the group cut out by $C^{(0)}=2\chi+\psi$ on $L_1$;

\leavevmode \Pg{171}5) the $2\sigma+2\varrho-2$ double points of the series cut out by the pencil $|C_2|$ on $\chi$, since $L_1$ passes through these points, which are double for the group cut out by $C^{(0)}$.

We therefore have
\[ 2m_1+2P-2=\bar{\delta}+\tau+n_2+2i+2\sigma+2\varrho-2. \]

For the series cut out by the curves $C_2$ on $L_1$, on the other hand, we simply have
\[ 2m_2+2P-2=\delta_2+\tau, \]
since the pencil $|C_1|$ has no base points.

Eliminating $2P-\tau-2$ from these two relations and substituting the values of $m_1$ and $m_2$ gives
\[ \bar{\delta}-4\pi_1+2\varrho-2+2i=\delta_2-n_2-4\pi_2. \]

But if the only singular members of the pencil $|C_1|$ were curves with isolated double points, and we denoted their number by $\delta_1$, we would have
\[ I=\delta_1-4\pi_1. \]

The comparison shows that \textit{a curve $C^{(0)}$ with a double component of genus $\varrho$ that meets the residual curve in $i$ points counts as}
\[ \delta_0=2\varrho-2+2i \]
\textit{curves with a double point} in calculating the Zeuthen--Segre invariant, at least on the assumption that the \textit{pencil has no base points.}

The preceding argument extends to the case where the pencil $|C|=|C_1|$ contains a curve
\[ C^{(0)}=h\chi+\psi \]
with a component of multiplicity $h$ (greater than 1), free of double points, that meets the residual curve $\psi$ in $i$ points.

In this case we will have
\[ \delta_0=(h-1)(2\varrho-2)+hi. \]

More generally, suppose that the pencil $|C|$ contains a reducible curve
\[ C^{(0)}=h_1\chi_1+h_2\chi_2+\Dots+h_t\chi_t \]
made up of $t$ simple or multiple components $\chi$ $(h_r\geq1)$, and that the curves $\chi_r$ and $\chi_s$ have $i_{rs}$ points in common. The equivalence of this \Pg{172}curve for the purpose of calculating the Zeuthen--Segre invariant is given by \textit{Godeaux's formula}\Note{1}{s098L-1}{L. \textsc{Godeaux}, \textit{\Lang{french}{Sur le calcul de l'invariant de Zeuthen--Segre.}} Mémoires de la Société des Sciences du Hainaut, vol.~66, 1920. Cf.~Bull. de l'Académie Royale de Belgique, October 13, 1934. See also L. \textsc{Campedelli}, \textit{\Lang{italian}{Sul computo dell'invariante di Zeuthen--Segre per una superficie algebrica.}} - \textit{\Lang{italian}{Ancora sul computo ecc.}} Rend. Acc. Lincei, ser.~6, vol.~XIX, 1934.}:
\[ \delta_0=\Sigma(h_r-1)(2\varrho_r-2)+\Sigma i_{rs}(h_r+h_s-1). \]

This formula can cover all cases if we take two modifications into account:

1) If \textit{one of the curves, $\chi_1$, has a double point}, or a multiple point, $\delta_0$ must be increased accordingly: if it is a double point and we take $\varrho_1$ to be the \textit{effective genus}, we must add $2h_1-1$ to $\delta_0$; if instead $\varrho_1$ represents the \textit{virtual genus} of $\chi_1$, then $\delta_0$ is to be increased by just one.

2) If the pencil $|C|$ has infinitely near base points on a multiple component $\chi_1$ of $C^{(0)}$, we can eliminate those points by a transformation of the surface that turns them into exceptional curves. This amounts to adding to the curves $\chi_r$ one or more neighborhoods of base points. \textit{With this convention Godeaux's formula also covers the case of infinitely near base points.}

\Sec{sec.V.2}{2}{Irrational pencil.}{Irrational pencil}

The Zeuthen--Segre invariant for a surface $F$ can be calculated not only from linear pencils traced on $F$, but also from irrational pencils that belong to $F$.

More precisely, \textit{the invariant $I$, for a pencil of genus $\varrho>0$ consisting of curves of genus $\pi$ and containing $\Delta$ curves with a double point, is given by the formula}\NoteText{2}{s098L-2}{Cf.~\textsc{Castelnuovo--Enriques}, loc. cit.}
\[ I=\Delta+4(\varrho-1)(\pi-1)-4\ \NoteMark{2}{s098L-2}. \]

This formula can be proved directly by taking up again the comparison of two pencils $|C_1|$ and $|C_2|$ and replacing one of them with the irrational pencil $\{C\}$ under discussion here. But we can also reduce this proof to the case of two linear pencils, by replacing $\{C\}$ with a linear pencil made up of the groups of $n$ curves $C$ of a $g_n^1$, where $n$ is a sufficiently large integer, for example, equal to $\varrho+1$. Indeed, the fact that one of the two pencils is made up of reducible curves does not invalidate the arguments of the preceding section.

\leavevmode \Pg{173}Thus the groups of $n$ curves $C$ of the $g_n^1$ just mentioned will form a linear pencil of curves, of genus
\[ \Pi=n\pi-n+1, \]
with no base points, and in this pencil we will have:

1) $\Delta$ curves containing a $C$ with a double point, and

2) $2n+2\varrho-2$ curves containing a $C$ of genus $\pi$ counted twice, each of which is equivalent to $2\pi-2$ curves with a double point;

hence we have
\[ I=\Delta+(2\pi\Sic{105}-2)(2n+2\varrho-2)-4\Pi=\Delta+4(\varrho-1)(\pi-1)-4. \] \Qed{Q.E.D.}

\Sec{sec.V.3}{3}{The Zeuthen--Segre invariant expressed by the genera.}{The Zeuthen--Segre invariant expressed by the genera}

We said that the \textit{Zeuthen--Segre invariant $I$ is a relative invariant of the surface $F$}; indeed it \textit{increases by one when a point $O$ of $F$ is turned into an exceptional curve.} We can check this in two ways. If we take a point $O$ of $F$ that is not a base point and is simple for a curve of the pencil $|C|$, turning $O$ into an exceptional curve increases the number $\delta$ of curves with a double point by one. If instead $O$ is a base point of the pencil $|C|$, the transformation decreases the number of base points by one.

Now notice that a transformation of the surface $F$ that replaces a point with an exceptional curve changes the invariant $I$ and the linear genus $p^{(1)}$ of the surface in opposite directions, since, as we know, the latter decreases by one. Thus the sum
\[ I+p^{(1)} \]
will be an \textit{absolute invariant} of the surface. But this is not a new invariant: \textsc{Noether} proved that it is expressed in terms of the arithmetic genus by the formula\NoteText{1}{s098R-1}{\textsc{Noether}, op. cit., Math. Ann., VIII.}
\[ I+p^{(1)}=12p_a+9\ \NoteMark{1}{s098R-1}. \]

This relation is tied to a group of formulas that bring out various invariant numerical characters of surfaces. We will prove it here by following the route indicated by T. \textsc{Bonnesen}\Note{2}{s098R-2}{T. \textsc{Bonnesen}\Sic{106}, \textit{\Lang{french}{Sur les séries linéaires triplement infinies de courbes algébriques sur une surface algébrique.}} Bull. de l'Académie Royale des Sciences et des Lettres de Danemarque, 1906, no.~4.}. \NP{}\leavevmode \Pg{174}Take an irreducible simple $\infty^3$ linear system of curves $|C|$, which we can regard as plane sections of a surface $F$ with a double curve $D$. For simplicity we will assume that $D$ is irreducible and has only $t$ triple points, which are also triple points of $F$. The invariant $I$ of the surface $F$ can be calculated from a pencil of plane sections $C$ and is given by
\[ I=\delta-n-4\pi, \tag*{(1)} \]
where $n$ is the \textit{order} of $F$, $\pi$ is the genus of the curves $C$, and $\delta$ denotes the \textit{class} of the surface $F$. The class of $F$ is also given by the effective degree of the system $|C_j|$ cut out on $F$ by the polars $\Phi_{n-1}$. This system has the $\tau$ cuspidal points of $F$ on $D$ as simple base points, so that $\delta+\tau$ is equal to the degree of
\[ |C_j|=|3C+K| \]
calculated without regard to the $\tau$ base points just mentioned. Introducing the linear genus $p^{(1)}$ (the genus of the impure canonical curves $K$), we will therefore have
\[ \delta+\tau=3n+12(\pi-1)+p^{(1)}-1. \tag*{(2)} \]

Several characters are associated with the $\infty^3$ system $|C|$ (projective characters of the surface $F$), in particular the following:

$\alpha$) the order $d$ of the double curve $D$, which depends on the degree $n$ and genus $\pi$ of $|C|$:
\[ d=\frac{(n-1)(n-2)}{2}-\pi; \tag*{(3)} \]

$\beta$) the genus $\varrho$ of the double curve $D$;

$\gamma$) the number $t$ of triple points of $D$, which are also triple points of the surface $F$; further, if $\Delta$ denotes the curve that corresponds to the double curve $D$ on a nonsingular model $F'$ of the surface $F$:

$\delta$) the (effective) genus $\Pi$ of the curve of neutral pairs of $|C|$, the curve $\Delta$ that is represented two-to-one on $D$, with $\tau$ branch points at the cuspidal points. Note that the curve $\Delta$ of neutral pairs is seen to have $t$ sets of three double points corresponding to the $t$ triple points of $D$, so the \textit{virtual genus} of $\Delta$ is
\[ \Pi+3t. \]

Besides (1) and (2), there are several relations among the characters just mentioned. They show that apart from the two characters $n$ and $\pi$ of the system $|C|$, only two characters of the surface can take independent and, up to a point, arbitrary values.

First we observe that the curve $\Delta$, a covariant of the $\infty^3$ system $|C|$, is a partial curve of the system $|(n-4)C|$ on the surface $F'$ (the transform of $F$ on which we \Pg{175}resolve the double curve $D$); more precisely, adding to $\Delta$ a canonical curve $K$ gives
\[ |\Delta+K|=|(n-4)C|. \]

Thus the intersections of $\Delta$ with the curves of the adjoint system $|\Delta+K|$ will form a canonical group on the curve $\Delta$ of virtual genus $\Pi+3t$, so we will have
\[ 2(\Pi+3t)-2=2(n-4)d, \tag*{(4)} \]
where $d$ is given by formula~(3)\Sic{108}. \NP{} On the other hand, since the double curve $D$ is in $(1,2)$ correspondence with $\Delta$ and there are $\tau$ branch points on it, a well-known formula of Zeuthen gives
\[ 2(2\varrho-2)+\tau=2\Pi-2. \tag*{(5)} \]

Finally we can get a sixth relation by calculating the number of intersections of a $C_j$, the Jacobian of a net of $|C|$, with $\Delta$, or, what amounts to the same thing, with $D$. For this, observe that
\[ |C_j|=|3C+K|\qquad \text{and}\qquad |\Delta+K|=|(n-4)C|; \]
consequently the number of intersections $(C_j\Delta)=(C_jD)$ is given by
\[ (3C+K)[(n-4)C-K]=2n^2-7n+15+2\pi(n-7)-p^{(1)}\Sic{109}. \]

But this same number $(C_jD)$ can be calculated directly on the surface $F$ by finding the number $\alpha$ of intersections of $D$ with the second polar $\Phi_{n-2}$ of a generic point $O$. Indeed, the $C_j$ cut out by the polar of $O$ meets the double curve $D$ at the $\tau$ cuspidal points and at the $\alpha$ points common to $D$ and $\Phi_{n-2}$ (outside the triple points of $D$), at each of which the tangent plane to a sheet of $F$ passes through $O$. So we will have
\[ (C_jD)=\alpha+\tau, \]
where
\[ \alpha=(n-2)d-3t. \]

Consequently we can write
\[ 2n^2-7n+15-\tau\Sic{110}+2\pi(n-7)-p^{(1)}=(n-2)d-3t. \tag*{(6)} \]
\NP{} To the six relations we have written we should add a seventh, which introduces the genus $p_a$: we have
\[ \begin{aligned} p_a&=\frac{(n-1)(n-2)(n-3)}{6}-(n-4)\left[\frac{(n-1)(n-2)}{2}-\pi\right]+2t+\varrho-1=\\ &=\frac{1}{6}(n-1)(n-2)(9-2n)+\pi(n-4)+2t+\varrho-1. \end{aligned} \]

\leavevmode \Pg{176}We have found seven equations relating the eleven characters: $n,\allowbreak \pi,\allowbreak \delta,\allowbreak I,\allowbreak d,\allowbreak \varrho,\allowbreak \Pi,\allowbreak \tau,\allowbreak t,\allowbreak p_a,\allowbreak p^{(1)}$.

Of these, $n$ and $\pi$ can be chosen arbitrarily up to a point, since they depend on the choice of a system\Sic{111} $|C|$ on the surface $F$. It is therefore clear a priori that the seven characters
\[ \delta,\quad I,\quad d\Sic{112},\quad \varrho,\quad \Pi,\quad \tau,\quad t \]
can be expressed in terms of these $n$ and $\pi$ and the invariants $p_a$ and $p^{(1)}$ of the surface. In particular, $I$ is to be expressed as a function of $p_a$ and $p^{(1)}$. A priori one might suppose that this function also depends on $n$ and $\pi$, but in fact it must turn out to be independent of them, since it is an invariant character of $F$.

All that remains is to do the calculation, and since (1) and (3)\Sic{113} already give explicit expressions for $I$ and $d$, we have to solve five linear equations with parameters $n$, $\pi$, $p_a$, and $p^{(1)}$. This gives us
\[ \begin{aligned} \delta&=n+4\pi-p^{(1)}+12p_a+9\\ \varrho&=\frac{1}{2}(n^2-7n+48)+(n-12)\pi+9p_a-2p^{(1)}\\ \Pi&=n^2-6n+2(n-10)\pi+12p_a-3p^{(1)}+36\\ t&=\frac{1}{6}(n^3-9n^2+26n-78)-(n-8)\pi-4p_a+p^{(1)}\\ \tau&=2n+8\pi-12p_a+2p^{(1)}-22. \end{aligned} \]

The first of these formulas gives Noether's expression for the Zeuthen--Segre invariant:
\[ I=12p_a-p^{(1)}+9. \]

\textit{Note.} -- The four formulas for $\varrho$, $\Pi$, $t$, and $\tau$ bring out four relative invariants built from the characters of an $\infty^3$ linear system $|C|$ on the surface. The last formula, which is linear in $n$ and $\pi$, deserves particular notice. It defines the invariant
\[ 2n+8\pi-\tau=12p_a-2p^{(1)}+22. \]

Combining this formula with the first, we will get another very simple relative invariant\Note{1}{s100L-1}{Cf.~\textsc{Bonnesen}, loc. cit.}, namely\NoteText{2}{s100L-2}{Cf.~\textsc{Bonnesen}, loc. cit.}
\[ 2\delta-\tau=36p_a-4p^{(1)}+40.\ \NoteMark{2}{s100L-2}. \]

\leavevmode \Pg{177}This invariant is built from two characters of an $\infty^3$ linear system $|C|$ traced on the surface: $\delta$ denotes, in general, the number of curves $C$ of a pencil that have a double point (outside the base points), and $\tau$ denotes the number of pencils contained in the $\infty^3$ system $|C|$ that have a double base point (outside the base points of $|C|$).

\textit{Remark.} -- Expressing the Zeuthen--Segre invariant in terms of the arithmetic genus and the linear genus leads us back to the \textit{linear genus of the plane and of ruled surfaces}, which we calculated in Chapter~II, \S~6.

First we can calculate the invariant $I$ of the plane from a pencil of conics, for which we have:

the genus $\pi=0$,

the number of base points $n=4$,

and the number of curves with a double point $\delta=3$.

We will have
\[ I=\delta-n-4\pi=-1; \]
then from the formula
\[ I=12p_a-p^{(1)}+9, \]
since $p_a=0$, we get
\[ p^{(1)}=10. \]

Let us now turn to irrational ruled surfaces of genus $p_a=-p$ $(p>0)$. Here we can calculate the value of $I$ from the pencil of generating lines, which is of genus $p$ and for which
\[ \pi=0,\quad \Delta=0,\quad n=0. \]

We have
\[ I=\Delta+4(p-1)(\pi-1)-4=-4p. \]

Now from Noether's formula we deduce
\[ 12p_a-p^{(1)}+9=-4p, \]
and since $p_a=-p$, we have
\[ p^{(1)}=-8(p-1)+1. \]

We reach the same result by using a linear pencil of plane sections instead of the irrational pencil of generators.

\Sec{sec.V.4}{4}{The cuspidal curves of a net.}{The cuspidal curves of a net}

Let us return to the $\infty^3$ linear system $|C|$ and to its characters considered in the preceding section. The formulas we proved allow us \Pg{178}to determine the characters of a net of curves $|C|$, in particular the number $\chi$ of curves of a net that have a cusp.

To do this, take the surface $F$ whose plane sections are the curves $C$. The locus of points of $F$ at which the tangent plane section has a cusp is the \textit{parabolic curve} $C_h$ of $F$, the section of $F$ itself by the Hessian surface $H$. Thus the $\chi$ plane sections with a cusp that pass through a point $O$ in space will correspond to the intersections of $C_h$ with the curve $C_j$, the Jacobian of the net cut out by the planes through $O$, outside the cuspidal points of $F$, which are simple points of $C_j$ and, as we will see, double points of the parabolic curve $C_h$.

To calculate $\chi$, then, we need to:

1) determine how the Hessian behaves along the nodal double curve of the surface $F$;

2) then find the multiplicities of the curve $C_h$ at the $\tau$ cuspidal points of $F$.

The first calculation is done simply by replacing the given surface with one that we will again denote for the moment by $F$, with a biplanar double point at the origin and tangent planes $x$ and $y$. Let us write, in homogeneous coordinates $x$, $y$, $z$, $u$:
\[ F=u^{n-2}xy+u^{n-3}\varphi_3(x\,y\,z)+\Dots+\varphi_n(x\,y\,z). \]

The Hessian of $F$ is
\[ H= \begin{vmatrix} \dfrac{\partial^2 F}{\partial x^2} & \dfrac{\partial^2 F}{\partial x\partial y} & \dfrac{\partial^2 F}{\partial x\partial z} & \dfrac{\partial^2 F}{\partial x\partial u} \\[11pt] \dfrac{\partial^2 F}{\partial y\partial x} & \dfrac{\partial^2 F}{\partial y^2} & \dfrac{\partial^2 F}{\partial y\partial z} & \dfrac{\partial^2 F}{\partial y\partial u} \\[11pt] \dfrac{\partial^2 F}{\partial z\partial x} & \dfrac{\partial^2 F}{\partial z\partial y} & \dfrac{\partial^2 F}{\partial z^2} & \dfrac{\partial^2 F}{\partial z\partial u} \\[11pt] \dfrac{\partial^2 F}{\partial u\partial x} & \dfrac{\partial^2 F}{\partial u\partial y} & \dfrac{\partial^2 F}{\partial u\partial z} & \dfrac{\partial^2 F}{\partial u^2} \end{vmatrix}. \]

Carrying out the calculation, we find that the behavior of the Hessian at the origin of coordinates $(x=y=z=0,\ u=1)$ is determined by the Hessian of the third-order approximating surface. Thus $H$ has a quadruple point at the biplanar point of $F$. Returning now to our surface $F$ with a nodal curve, we deduce that its Hessian $H$, of order $4n-8$, passes four times through that nodal curve. Consequently the parabolic curve $C_h$ will belong to the linear system
\[ |4K+8C|, \]
where, as usual, $K$ denotes the canonical curves of the surface.

\leavevmode \Pg{179}Now we see that the $\tau$ cuspidal points of $F$ (simple for the curves $C_j$) are double points of the parabolic curve $C_h$. Indeed, passing to a transformed surface on which the nodal curve of $F$ is resolved, we see that a cuspidal point of $F$ gives a double base point on that surface for a pencil of $|C|$, in which there will therefore be \textit{two} curves $C$ with a cusp.

This being so, the number of cuspidal curves in a net within $|C|$ is given by
\[ \chi=(C_j\cdot C_h)-2\tau. \]

But since
\[ |C_j|=|3C+K|,\qquad |C_h|=|8C+4K|, \]
we will have
\[ (C_j\cdot C_h)=24n+20(2\pi-2-n)+4p^{(1)}-4, \]
and recalling the expression for $\tau$ from the preceding section,
\[ \tau=2n+8\pi-12p_a+2p^{(1)}-22, \]
we get
\[ \chi=24(p_a+\pi). \]

We thus arrive at the relation discovered by \textsc{Zeuthen}: \textit{the number of cuspidal curves of a net of genus $\pi$ is in general $24(p_a+\pi)$.}

To be sure, we proved this formula for a net of curves $C$ wholly contained in an $\infty^3$ system. But it is easy to extend the argument by taking an $\infty^3$ linear system $|L+C|$ that contains $|C|$ as a partial system. The formula will thus be justified in every case\Note{1}{s101R-1}{The proof of the formula given in the text can also be presented in a slightly different form, which no longer uses the properties of the Hessian. To this end, we associate to the surface $F$ its dual $F'$, the transform of $F$ that we get by making the Jacobians $C_j$ of the nets of $|C|$ correspond to the plane sections. If we now construct the dual surface of $F'$, we must come back to $F$. This means that the Jacobian curves of the nets of $C_j$ on $F$, let us call them the $C_{jj}$, must coincide with the plane sections $C$ up to a fixed component, which we recognize as the parabolic curve $C_h$. \NP{} Indeed, take the polars with respect to $F$ of the points of a plane $\alpha$, which form a net. First, it is clear that the plane section $C$ of $\alpha$ belongs to the Jacobian $C_{jj}$ of this net, because the polar of a point $P$ of $C$ meets $F$ in a curve that passes twice through $P$. Also, if we take a point $A$ on the parabolic curve $C_h$, the tangent plane at $A$ meets $\alpha$ in a line $a$, and the polars of the points of $a$ meet $F$ in the curves of a pencil that at $A$ has a base point with a fixed tangent. Among those curves, one has a double point at $A$, so the curve $C_h$ is part of the second Jacobian $C_{jj}$. \NP{} From the relation
\[ |C_{jj}|=|C_h+C| \]
it follows, then, that
\[ |C_h|=|8C+4K|. \]}.

\Opens{180}%
\Sec{sec.V.5}{5}{Historical note.}{Historical note}

The relation between the number of cuspidal curves in a net and the arithmetic genus was discovered by \textsc{H. G. Zeuthen}\Note{1}{s102L-1}{\textsc{H. G. Zeuthen}, \textit{Études géométriques etc.} Math. Ann., vol.~IV, 1871. Cf. the memoir by \textsc{Noether} in Math. Ann., VIII, also cited.}. Taking the invariance of the arithmetic genus as known (an invariance that \textsc{Zeuthen} and \textsc{Noether} recognized, though with some restriction on the singularities of the surface), \textsc{Zeuthen} was thus able to prove that the number $\chi-24\pi$, computed from a net (of plane sections), is independent of the net and is therefore an intrinsic character of the surface. In 1902 \textsc{F. Severi} gave a direct proof of this theorem by an altogether elementary method\Note{2}{s102L-2}{\textsc{F. Severi}, \textit{\Lang{italian}{Il genere aritmetico ed il genere lineare in relazione alle reti di curve tracciate sopra una superficie algebrica.}} Atti Acc. di Torino, vol.~XXXVII, 1902.}.

The proof given in the text is found in \textsc{Bonnesen}, loc. cit.\Note{3}{s102L-3}{Cf. also \textsc{M. Pannelli}, \textit{\Lang{italian}{Sui sistemi lineari triplamente infiniti di curve tracciati sopra una superficie algebrica.}} Rend. Circ. Mat. Palermo, vol.~XX, 1905. The observation about the Jacobian of a net of Jacobians that we mentioned in an earlier note is also found in \textsc{E. Caporali}.}.

We cannot close this historical note, which completes the account given in the preceding sections, without recalling a line of thought that seeks a functional geometric interpretation of the enumerative formulas discussed above. We know how this point of view entered the theory of curves, with the \textsc{Painlevé--Castelnuovo} theorem (an interpretation of Zeuthen's formula for $[1,n]$ correspondences) and with the study of the Jacobian series of a linear series, in which \textsc{Enriques} recognized the simplest way to define the canonical series and prove its invariance. \NP{} To find a similar interpretation of enumerative geometry on surfaces, \textsc{Severi}, in a succession of memoirs beginning in 1932, sought to build a theory of series of groups of points, which he calls \textit{equivalence} series and which should provide a natural extension of the theory of linear series on a curve.

For an extensive bibliography on the subject, see the book by \textsc{F. Severi}: ``\Lang{italian}{Serie, sistemi di equivalenza e corrispondenze algebriche sulle varietà algebriche}'', Rome, Cremonese, 1942.

\Sec{sec.V.6}{6}{The characters of a net, and multiple planes.}{The characters of a net, and multiple planes}

The formulas established in the preceding section also let us express the characters of a net of curves $|C|$ in terms of two \Pg{181}of them, for example the genus $\pi$ and the degree $n$, and the invariants of the surface: $p_a$ and $p^{(1)}$.

Let $|C|$ be a net of irreducible curves (of genus $\pi$ and degree $n$) without base points on the surface $F$; in general it will have the following numerical characters:

1) the number $N$ of \textit{intersections of the curves $C$ with the Jacobian curve $C_j$ of the net}:
\[ N=2n+2\pi-2; \]

2) the number $\delta$ of \textit{curves $C$ in a pencil that have a double point}, which we know is given by
\[ \delta=n+4\pi+12p_a-p^{(1)}+9; \]

3) the \textit{genus} of this \textit{Jacobian curve} $C_j$ $(=3C+K)$:
\[ P=p^{(1)}+9\pi-9; \]

4) the number $k$ of \textit{three-point contacts} of the curves $C$ of the net (base points of a pencil of osculating curves $C$);

5) the number $i$ of \textit{curves} of the net $|C|$ \textit{with a cusp};

6) the number $d$ of \textit{double contacts} of the curves $C$ of the net (base points of a pencil of bitangent curves $C$);

7) the number $t$ of curves $C$ of the net with two double points.

We may suppose that the net of curves $C$ is cut out on $F$ by a star of planes through a point $O$, which in general will be a multiple point of $F$ and will represent an irreducible curve $L$ (which, added to the curves $C$, gives the system of plane sections).

Then $F$ is projected from $O$ onto an \textit{$n$-fold plane}, whose points correspond to groups of $n$ points of $F$ belonging to the involution $I$ defined by the net $|C|$. And the characters just listed take on the following meaning:

1) $N$ is the \textit{order of the branch curve $D$} of the $n$-fold plane (the locus of points of the plane to which groups of $I$ with a coincidence correspond);

2) $P$ is the \textit{genus of the branch curve $D$};

3) $\delta$ is the \textit{class} of this \textit{curve $D$};

4) $k$ is the number of lines through $O$ that have three-point contact with the surface $F$, and hence the \textit{number of cusps} of $D$;

5) $i$ is the number of cuspidal curves that are plane sections of $F$ through $O$, and hence the \textit{number of flexes} of the \textit{branch curve $D$};

6) $d$ is the number of lines through $O$ bitangent to $F$ and hence the \textit{number of nodes of $D$};

\leavevmode \Pg{182}7) $t$ is the number of planes through $O$ bitangent to $F$ and hence the \textit{number of double tangents} (with distinct points of contact) \textit{of $D$}.

These characters are related by the \textit{Plücker formulas} for the curve $D$, which in general is irreducible and has no other singularities, either point or tangential.

In this way we arrive at the following relations:
\[ \left\{ \begin{aligned} N&=2n+2\pi-2\\ P&=p^{(1)}+9\pi-9\\ \delta&=n+4\pi+12p_a-p^{(1)}+9\\ k&=3(n+6\pi+p^{(1)}-4p_a-11)\\ i&=24(\pi+p_a)\\ d&=2[(n+\pi)^2-5n-17\pi-2p^{(1)}+6p_a+24]\\ t&=\frac{1}{2}[(n+4\pi+12p_a-p^{(1)})^2+15n-6\pi+132p_a-17p^{(1)}+74]. \end{aligned} \right. \tag*{A)} \]

\textit{These formulas give, in general, the characters of an irreducible net $|C|$ without base points on the surface $F$, or the Plücker characters of the branch curve $D$ of the corresponding multiple plane, in terms of the genus and the degree, $\pi$ and $n$, of $|C|$ and the invariants $p_a$ and $p^{(1)}$ of the surface.}

These invariants are given in terms of the characters of $D$ by the formulas:
\[ \left\{ \begin{aligned} p^{(1)}&=P-9\pi+9\\ p_a&=\frac{i}{24}-\pi\\ &\text{or also}\\ 4p_a&=n+P-3\pi-\frac{k}{3}-2\\ (\pi&=\frac{N}{2}-n+1). \end{aligned} \right. \tag*{B)} \]

\textit{Remark.} -- Among formulas $A)$, the fourth and fifth are particularly important: they bring out two invariant characters of the net $|C|$ that involve $n$ and $\pi$ linearly, namely $3(n+6\pi)-k\Sic{114}$ and $24\pi-i$. \NP{} Most important, though, is the latter of these two formulas, which gives us the absolute invariant $p_a$. As we have said, this relation between $p_a$ and the number of cuspidal curves in a net was discovered by \textsc{H. G. Zeuthen}\Sic{115}. And \textsc{F. Severi} proved directly and by elementary means that the expression $24\pi-i$ is the same for all nets without base points on the surface $F$. This gives a new proof of the invariance of $p_a$.

\Opens{183}%
\Sec{sec.V.7}{7}{$(1,n)$ correspondence between two surfaces: double planes.}{(1,n) correspondence between two surfaces: double planes}

Suppose we have a $(1,n)$ correspondence between two surfaces $f$ and $F$: to a point of $F$ there corresponds \textit{one} point on $f$, while to the points of $f$ there correspond on $F$ the groups of an \textit{involution} $I$ of order $n$ (each point of $F$ belongs to \textit{one} group of $I$). For simplicity, let us add the assumption that there are \textit{no} \textit{fundamental} points, that is, points of $f$ or $F$ to which a curve on the other surface corresponds.

To an irreducible linear system $|c|$ given on $f$ there will correspond a linear system $|C|$ on $F$ belonging to the involution $I$. To the Jacobian curve $|c_j|$ of a net contained in $|c|$ there corresponds a curve on $F$ that forms part of the Jacobian curve of the net of corresponding curves $|C|$. But to complete the Jacobian curve of this net we have to add the coincidence curve $D$, which corresponds to the branch curve on $f$. Indeed, a point of $D$ is a base point of a pencil of curves of $|C|$ within that net; the pencil has a fixed tangent and therefore contains a curve $C$ with a double point. With this in hand, and recalling the definition of the canonical curves $(|K|=|C_j-3C|)$, we deduce the theorem:

\textit{Under a $(1,n)$ correspondence between the surfaces $f$ and $F$, the transforms of the canonical curves of $f$, added to the curve corresponding to the branch curve, form canonical curves of $F$}\Note{1}{s103R-1}{Cf.~\textsc{Enriques}, \textit{Ricerche ecc.}}. \NP{} The theorem must be modified when there is on $f$ \textit{a fundamental point} to which there corresponds on $F$ a curve (or a curve and a group of points); \textit{this fundamental curve must be added to the images of the canonical curves of $f$ and to the coincidence curve} to form a canonical curve of $F$.

The theorem just stated still holds when the \textit{canonical curves} of $f$ are \textit{virtual}. We can apply it to the problem of the canonical and pluricanonical curves of a \textbf{double plane}.

Take a surface $F$ containing a rational involution $I$ of the second order, by means of which it is represented on the double plane
\[ z^2=f_{2n}(x,y), \]
where the branch curve $f_{2n}$ of order $2n$ may have singular points whose multiplicity is to be reckoned according to the conventions of Chapter~III, \S~7. On the double plane take a curve $\varphi_m$ of a linear system that has no base points outside the singular points of $f_{2n}$. To $\varphi_m$ there corresponds a curve on $F$ whose adjoints are the transforms of the curves $\varphi_{m-3}$ adjoint to $\varphi_m$ in the plane, with the coincidence curve corresponding to $f_{2n}$ added. If, instead of a first adjoint, we take a second adjoint $\varphi_{m-6}$, we have to add the coincidence curve counted twice to its transform, and so on.

\leavevmode \Pg{184}Indeed, in the plane the virtual canonical curves $K$ are defined by subtraction:
\[ |K|=|\varphi_{m-3}-\varphi_m|. \]
Thus on $F$ we get canonical curves by adding the coincidence curve $f_{2n}$ to the curves $K$; adding to these the curves corresponding to the $\varphi_m$ then gives the adjoints of those corresponding curves.

Let us apply this result by taking, in place of the $\varphi_m$, the branch curve $f_{2n}$ and its second adjoints: $f_{2n-6}$. To find on $F$ the second adjoints of the coincidence curve counted twice, which corresponds to $f_{2n}$, we need only add that curve counted twice to the transforms of the $f_{2n-6}$. Subtracting this same coincidence curve counted twice from the system thus found, we get the bicanonical curves of $F$, among them those belonging to the involution $I$ that have the $f_{2n-6}$ as their images.

Thus: \textit{the second adjoints of the branch curve of the double plane are images of bicanonical curves} belonging to the involution $I$. This deduction agrees with what we saw in Chapter~III, \S~8\Sic{116}: the canonical curves of the surface are represented by the $f_{n-3}$ belonging to half the second adjoint system of the branch curve.

The argument extends to pluricanonical curves: \textit{we get tricanonical curves of the double plane by adding the third adjoints of the branch curve to the branch curve itself}, and so on.

But let us return to the bicanonical curves and note that \textit{we can also get bicanonical curves of the double plane by adding the branch curve to the adjoints of the $f_{n-3}$, the images of the canonical curves}; we need only recall that the bicanonical system cuts out groups of the canonical series on the curves of the canonical system.

Now note that the bicanonical system is transformed into itself by the involution $I$, whereas its curves do not in general belong to this involution. We will therefore have to consider this system as a linear space of $P-1$ dimensions ($P$ denoting the bigenus of $F$), on which $I$ induces an involutory homography with two spaces of fixed points $S_r$ and $S_t$, where
\[ P-1=r+t+1. \]

One of the two spaces, say $S_r$, will correspond to the system of the $f_{2n-6}$, the second adjoints of $f_{2n}$, while the other space $S_t$ will correspond to the system formed by taking the branch curve $f_{2n}$ together with the $f_{n-6}$ adjoint to the images of the canonical curves. Thus, if we denote the genus of the $f_{n-3}$ by $\pi=t+1$, it follows that
\[ P=r+\pi+1. \]

\textit{This formula expresses the bigenus of the double plane} in terms of the genus $(r+1)$ of the curves $f_{2n-3}$ adjoint to the branch curve \Pg{185}and the genus $\pi$ of the curves that are halves of the biadjoints $f_{2n-6}$, that is, the genus of the involution of the second order that $I$ induces on a canonical curve. \NP{} What we have said extends easily to the plurigenera. We will only point out that if the plurigenera are all to vanish, all the successive adjoints of the branch curve will be absent, and so this curve can be transformed birationally into a curve of order $2n$ with a $(2n-2)$-fold point, or into a quartic, or into a sextic with two infinitely near triple points, or into a special case of one of these\Note{1}{s104R-1}{\textsc{Castelnuovo--Enriques} theorem, 1900. Cf.~\textsc{Enriques--Conforto}, \textit{Le superficie razionali}, \S~27, p.~489.}.

We can therefore say that:

\textit{A double plane with all its genera zero is rational or birationally equivalent to a hyperelliptic ruled surface.}

\Sec{sec.V.8}{8}{Correspondence formulas.}{Correspondence formulas}

The theorem we gave in the preceding section on how canonical curves are transformed in a $(1,n)$ correspondence between two surfaces $f$ and $F$ says, first of all, that in every case the genus $P_g$ of $F$ cannot be less than that of $f$:
\[ P_g\geq p_g. \]

The same theorem also leads at once to a relation between the linear genera $P^{(1)}$ and $p^{(1)}$ of the two surfaces.

First, a word about the branch curve $d$ of the correspondence on $f$. In general it will have a certain number of nodes to which there correspond, on $F$, groups of $n$ points with two distinct coincidences. The curve $d\Sic{117}$ will also have a certain number of cusps; to each of these there corresponds a group of $n$ points of which three have come together. Now, by a well-known theorem of Zeuthen, to an $n$-fold canonical curve on $f$ that meets the branch curve $d$ in $s$ points there corresponds a curve of genus
\[ n(p^{(1)}-1)+\frac{s}{2}+1. \]

This curve meets the coincidence curve $D$ in $s$ points, so if we denote the effective genus\Note{2}{s104R-2}{We assume that the curve $d$ has no singularities other than the nodes and cusps whose meaning for our correspondence was explained above.} of the latter by $\varrho$, we will have
\[ P^{(1)}=n(p^{(1)}-1)+\varrho+\frac{3}{2}s. \]

\leavevmode \Pg{186}\textit{This relation links the linear genera of the two surfaces in} $(1,n)$ \textit{correspondence}\Note{1}{s105L-1}{\textsc{Enriques}, \textit{Ricerche ecc.}, 1893.}. In it we must set $\varrho=1$ and $s=0$ \textit{when the branch curve is absent} (when it is of order zero on a nonsingular $f$).

Alongside the preceding one, we can write a second relation linking the arithmetic genera $P_a$ and $p_a$ of $F$ and $f$\Note{2}{s105L-2}{Cf.~\textsc{Severi}, \textit{\Lang{italian}{Sulle relazioni che legano i caratteri invarianti di due superficie algebriche.}} Rend. Ist. Lombardo, 1903.}.

For this purpose we take a pencil of curves $|c|$ on $f$ and the pencil of corresponding curves $|C|$ on $F$. From the characters of these two pencils we will compute the Zeuthen--Segre invariants $i$ and $I$ of the two surfaces and write down the relation between them.

Let us then denote by $m$ the number of base points of $|c|$, by $\pi$ the genus of the curves $c$, and by $\delta$ the number of curves $c$ with a double point; we will have
\[ i=\delta-m-4\pi. \]

Now the number $M$ of base points of the pencil $|C|$ and the genus $\Pi$ of the curves $C$ are given, respectively, by
\[ M=mn \]
and
\[ \Pi=n(\pi-1)+1+\frac{t}{2}, \]
where $t$ denotes the number of intersections of a curve $c$ with the branch curve $d$ on $f$. As for the number $\Delta$ of curves $C$ with a double point, we find among them, first, the $\delta$ curves that correspond to the curves $c$ with a double point; since each has $n$ double points, it must count for $n$. But in general there will be another $\Delta-n\delta$ curves arising from the curves $c$ that touch the curve $d$, except for those that have an improper contact by passing through a cusp of $d$, to which there corresponds on $F$ a point where three of the $n$ corresponding points come together.

Thus, if we denote the effective genus of the branch curve $d$ by $\varrho$ and its number of cusps by $\chi$, we have
\[ \Delta=n\delta+2t+2\varrho-2-\chi, \]
so the Zeuthen--Segre invariant of $F$ is given by
\[ I=\Delta-M-4\Pi=n\delta+2\varrho-2-\chi-nm-4n(\pi-1)-4. \]

\leavevmode \Pg{187}With this in hand, and recalling Noether's relation
\[ \begin{aligned} i&=12p_a-p^{(1)}+9\\ I&=12P_a-P^{(1)}+9, \end{aligned} \]
we deduce
\[ 24(P_a+1)=24n(p_a+1)+6\varrho-6+3s-2\chi. \]

\textit{This relation connects the arithmetic genera of the two surfaces $f$ and $F$ in a $(1,n)$ correspondence}, under the simplifying assumption that there are \textit{no} \textit{fundamental points} of the correspondence on $f$. Here too, \textit{if there is no} branch curve, we set
\[ \varrho=1,\qquad s=0. \]

The formulas relating the arithmetic and linear genera of two surfaces $f$ and $F$ in a $(1,n)$ correspondence can also be written in another form by replacing the number $s$, which denotes the number of intersections of the branch curve $d$ of $f$ with the canonical curves $k$, by the degree $\nu$ of the curve $d$. This is its virtual degree, which can be expressed in terms of $s$ and the virtual genus of $d$, $\varrho+\varepsilon+\chi$, where $\varepsilon$ denotes the number of nodes of $d$ and $\chi$ the number of its cusps. We then have
\[ s=2(\varrho+\varepsilon+\chi)-2-\nu, \]
and so \textit{the formulas relating the characters of $f$ and $F$ become}:
\[ \begin{aligned} P^{(1)}&=n(p^{(1)}-1)+4\varrho+3(\varepsilon+\chi)-\frac{3}{2}\nu-3\\ 24(P_a+1)&=24n(p_a+1)+12\varrho-12+6\varepsilon+4\chi-3\nu\Sic{118}. \end{aligned} \]

The first formula can also be deduced by comparing the degrees of the canonical system on $f$ and on $F$. Recall that we get a canonical curve $K$ of $F$ by adding to the transform of a curve $k$ of $f$ the coincidence curve $D$, which meets it in $s$ points. If we denote the degree of $D$ by $x$, we have
\[ P^{(1)}-1=n(p^{(1)}-1)+x+2s. \]

This formula agrees with the previous one if we calculate the value of $x$, which is
\[ x=\frac{\nu}{2}-(\varepsilon+\chi). \]

In particular, if on $f$ we have a branch curve or a component of one, of degree $\nu$ and entirely free of double points, the coincidence curve that corresponds to it on $F$ has degree $\dfrac{\nu}{2}$. This is especially clear in the case of a $(1,2)$ correspondence, $n=2$, where the branch curve must in general be taken to have no \Pg{188}double points: to this curve of degree $\nu$ there corresponds a double curve of degree $2\nu$, whose component therefore has degree $\frac{\nu}{2}$.

It is interesting to compare the formulas found here with those we gave in \S~6 for the arithmetic genus and the linear genus of multiple planes.

We should recover those formulas when we take into account that the (relative) linear genus of the plane is $p^{(1)} = 10$\Note{1}{s106L-1}{Cf.~Chapter~II, \S~6; Chapter~V, \S~3.}, while its arithmetic genus is $p_a = 0$.

To do so, let us return to the notation used in formulas $B)$ of \S~6, putting $P$ in place of $\varrho$, $k$ in place of $\chi$, $d$ in place of $\varepsilon$, and $N^2$ in place of $\nu$, where
\[ N = 2n + 2\pi - 2. \]

With these substitutions, our formulas give
\[ P^{(1)} = 9n + 4P + 3(d + k) - \frac{3}{2}N^2 - 3, \]
and since
\[ P = \frac{(N - 1)(N - 2)}{2} - (d + k), \]
we deduce
\[ P^{(1)} = P - 9\pi + 9, \]
which is the first of our formulas $B)$.

Similarly, the formula for $24(P_a + 1)$ becomes
\[ 24(P_a + 1) = 24n + 12(P - 1) + 6d + 4k - 3N^2, \]
from which we get
\[ 4P_a = n + P - 3\pi - \frac{k}{3} - 2, \]
which is the second of our formulas $B)$.

\textit{In this way we have recovered the formulas that give the characters of a multiple plane.}

\textit{Examples.} -- Let us return to the notation of this section and apply the formulas we have found to a few interesting examples.

Consider the \textit{Kummer surface}, the singular surface of the quadratic complex of lines in space, defined as the fourth-order surface $f_4$ with 16 double points\Note{2}{s106L-2}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni ecc.}, Book~VI, \S~40, vol.~IV, p.~246.}. It is well known that $f_4$, which is self-dual, has 16 double tangent planes, each touching it along a conic on which lie 6 double points. This follows at once from the representation of $f_4$ on a double plane with a branch sextic that breaks up into 6 lines, which we get by projecting $f_4$ from one of its double points. Now \Pg{189}consider 3 double tangent planes of $f_4$ through a double point $A$. They will meet in pairs along lines that project from $A$ three double points, $B$, $C$, $D$; it follows that the tetrahedron $ABCD$, whose vertices are double points of $f_4$, contains the remaining 12 double points of $f_4$ with multiplicity one, three on each face.

With this in hand, let $T(x, y, z) = 0$ be the equation of this tetrahedron, and let us construct in the space $S_4(x\,y\,z\,u)$ the surface $F$ with equation
\[ \begin{aligned} &u^2 = T(x\,y\,z)\\ &(f_4(x, y, z) = 0), \end{aligned} \]
which is represented on the double $f_4$.

It matters here that on this double surface there is no branch curve of order greater than zero. But there are 16 infinitesimal branch curves, formed by the neighborhoods of the 16 double points through which $T$ passes an odd number of times. It follows that our double $f_4$ is irreducible. This also follows, for that matter, from Comessatti's criterion\Note{1}{s106R-1}{Recall that by Comessatti's criterion a necessary and sufficient condition for an irreducible curve $C$, tangent to the branch curve $D_{2m}$ wherever it meets it, to be the image of a reducible curve is that the group of points of contact belong to the series cut out on $C$ by the curves $D_m$ that are halves of the branch curve.}, if we note that on each double quartic plane section of $f_4$ there are 8 apparent critical points which lie at the points of contact of a quadrilateral and do not lie on a conic. The $(1, 2)$ correspondence between $f_4$ and $F$ takes the system of plane sections of $f_4$, which has genus $\pi = 3$ and degree $n = 4$, to a linear system of genus 5 and degree $8 = (2 \cdot 5 - 2)$ on $F$. It follows that $F$, like the double $f_4$, has genus
\[ p_g = 1, \]
and like it has a canonical curve of order zero, and hence all its plurigenera are equal to one.

A priori, then, the (absolute) linear genus of $F$ will be $P^{(1)} = 1$. But let us compute it with our formula:
\[ P^{(1)} = n(p^{(1)} - 1) + 4\varrho + 3(\varepsilon + \chi) - \frac{3}{2}\nu - 3. \]

For this, note that the branch curve $d$ on $f_4$ consists of the 16 neighborhoods of the 16 double points, each of these neighborhoods an infinitesimal curve of genus zero and degree $-2$ $(\varepsilon = \chi = 0)$. We will therefore find
\[ P^{(1)} = -4 \cdot 15 + \frac{3}{2} \cdot 32 - 3 = -15. \]

\leavevmode \Pg{190}This paradoxical conclusion becomes clear if we consider that to each branch curve of genus zero and degree $-2$ there corresponds a priori a curve of genus zero and degree $-1$. This curve is exceptional and in our case appears as the neighborhood of a simple point of $F$. To construct the canonical curve of $F$ we added the transform of the branch curve to the transform of the canonical curve of order zero of $f_4$; consequently we evaluated $P^{(1)}$ by treating the neighborhoods of 16 simple points as if they were exceptional curves of $F$ for the purpose of calculating the linear genus. In other words, we evaluated the linear genus of a transform of $F$ with 16 exceptional curves. On eliminating these curves, we find, as we should:
\[ P^{(1)} = 1. \]

If we go on to compute the arithmetic genus of $F$, we have
\[ 24(P_a + 1) = 96 - 12 \cdot 15 - 12 + 3 \cdot 32 = 0, \]
that is,
\[ P_a = -1. \]

\textit{Note.} -- As \textsc{F. Klein}\Note{1}{s107L-1}{Cf.~\textsc{Enriques--Chisini}, loc. cit.} proved, the Kummer surface $f_4$ can be represented as an involution on the surface $\Phi$ whose elements are the pairs of points of a curve $C$ of genus 2. More precisely, we take as conjugate on $C$ the pairs of points residual to one another with respect to a $g_4^2$. In this way we define an involution $I$ on $\Phi$ that has 16 points of coincidence, corresponding to the 16 pairs on $C$ that come from bisecting the $g_4^2$. Now, since $I$ is represented by $f_4$, it follows that $\Phi$ is represented by this \textit{double Kummer surface, with $16$ branch points at its $16$ double points.} We deduce that the surface $\Phi$ is equivalent to the $F$ whose equation we wrote above. And so \textit{the hyperelliptic surface representing the set of pairs of points of a curve of genus $2$ has the genera}
\[ p_g = 1,\qquad p_a = -1 \]
\textit{and all its plurigenera equal to $1$.} We will have occasion to return to this surface later\Note{2}{s107L-2}{For the construction described above of the hyperelliptic surface as a double Kummer surface, with branch curve defined by the tetrahedron $T$, cf.~\textsc{Enriques--Severi}, \textit{\Lang{french}{Mémoire sur les surfaces hyperelliptiques.}} Acta Math., 1909.}. \NP{} Another interesting example for our theory comes from considering the surface of genus $p_a = p_g = 0$ and of bigenus \Pg{191}$P = 1$, namely the sextic $f_6$ that passes doubly through the edges of a tetrahedron $T$ (cf.~Chapter~II, \S~8). Let us construct the surface $F$ defined by the equations
\[ u^2 = T(x, y, z),\qquad f_6(x, y, z) = 0, \]
which is represented on the double $f_6$. Since $T$ and $f_6$ have in common the 6 edges of the tetrahedron $T$ counted twice, on $f_6$ there is no branch curve of order $> 0$. Nor are there any infinitesimal branch curves, that is, branch points. A priori these could occur only at the vertices of $T$; but one of these vertices $A$ arises on $f_6$ from the superposition of 3 simple points whose neighborhoods belong to the planes of the faces of the tetrahedron through $A$. Now, since $A$ is a $4$-fold point of the section of $f_6$ by a face $\alpha$, the points infinitely near $A$ on $\alpha$ will not be branch points of our double $f_6$. With this in hand, note that the plane sections $C$ of $f_6$ are irreducible double curves (Comessatti's criterion) and so represent on $F$ curves $C$ of genus $\pi = 7$ and degree $N = 2 \cdot 6 = 2\pi - 2$. Since the double of $|C|$ coincides with the double of the adjoint system,
\[ |2C'| = |2C|, \]
we deduce that on $F$
\[ |C'| = |C|, \]
and therefore the geometric genus of $F$ is
\[ P_g = 1. \]

$F$ has a canonical curve of order zero, so we have
\[ P^{(1)} = 1 \]
for its linear genus and $P_i = 1$ for all its plurigenera.

Let us compare the characters of $F$ with those of the double surface $f_6$, which has
\[ p_a = p_g = 0,\qquad p^{(1)} = 1 \]
(cf.~Chapter~II, \S~8\Sic{122}). Our formulas give
\[ \begin{aligned} &n = 2,\qquad \varrho = 1,\qquad \nu = 0,\qquad \varepsilon = \chi = 0,\\ &\qquad P^{(1)} = 2(p^{(1)} - 1) + 4\varrho - 3 = 1 \end{aligned} \]
and
\[ 24(P_a + 1) = 2 \cdot 24(p_a + 1) = 48, \]
from which we get
\[ P_a = 1. \]

\textit{The sextic $f_6$ passing doubly through the edges of a tetrahedron, which---taken as a simple surface---is a regular surface of genus zero and of \Pg{192}bigenus one with a bicanonical curve of order zero, can be taken as a double surface with its genera equal to $1$ and with a canonical curve of order zero}\Note{1}{s108L-1}{Cf.~\textsc{F. Enriques}, \textit{\Lang{italian}{Un'osservazione relativa alle superficie di bigenere uno.}} Rendic. Acc. Bologna, 1908.}.

\Sec{sec.V.9}{9}{Existence theorem.}{Existence theorem}

Let us return to multiple planes. When a surface $F$ with given genera $p_a$ and $p^{(1)}$ is represented on a multiple plane of a certain order $n$, corresponding to a net of curves on the surface of genus $\pi$ and degree $n$, we have learned how to compute the characters of the branch curve of the $n$-fold plane in terms of $n$, $\pi$, $p_a$ and $p^{(1)}$ (cf.~\S~8).

The formulas we have found already show that the branch curve of an $n$-fold plane, for $n > 2$, cannot be chosen arbitrarily. To be sure, given any plane curve
\[ f(x, y) = 0, \]
we can construct the (\textit{cyclic}) $n$-fold plane
\[ z^n = f(xy), \]
which has precisely $f = 0$ as its branch curve.

But the branch curve of this $n$-fold plane does not consist of the irreducible $f$ alone, but of $f$ counted $n - 1$ times, to which the line at infinity is also added, counted one or more times, when the order $m$ of $f$ is not a multiple of $n$\Note{2}{s108L-2}{To see this, we need only consider an $n$-fold line, or better, a Riemann surface with $n$ sheets, constructed by taking $m$ branch points in the plane of the complex variable, with the cyclic permutation of the branches $(1\,2\,3\ldots n)$ corresponding to each of them. A circuit enclosing all $m$ branch points gives the permutation of the branches expressed by $(1\,2\,3\ldots n)^m$. This is the permutation corresponding to a circuit around the point at infinity, which in fact turns out to be a branch point when that permutation is not the identity, that is, when $m$ is not a multiple of $n$.}. So the branch curve of a cyclic $n$-fold plane is by no means an arbitrarily given irreducible curve.

Since the branch curve of an $n$-fold plane for $n > 2$ cannot be given arbitrarily, the problem arises of ``determining the conditions for a plane curve $f(xy) = 0$ to be the branch curve of an $n$-fold plane''. These conditions will lead to an \textit{existence theorem} for multiple planes, or for algebraic functions of two variables, a theorem whose meaning is analogous to, but in a certain \Pg{193}respect different from, that of the existence theorem given by \textsc{Riemann}\Note{1}{s108R-1}{Cf. for example \textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~III, \S~33 (vol.~III, p.~355).} for $n$-fold lines, or for algebraic functions of one variable. Indeed, in Riemann's case the group of branch points can be given arbitrarily, and for each such group there is a finite number of classes of algebraic functions (or $n$-fold lines), each of which depends on assigning permutations of the branches to a system of loops around the branch points. Here, on the other hand, as we have said, the problem is to find the particular conditions that the branch curve must satisfy for the $n$-fold plane to exist, and, at least in general, when these conditions are satisfied, there will be only one class\Note{2}{s108R-2}{Cf.~\textsc{O. Chisini}, \textit{\Lang{italian}{Sulla identità birazionale delle funzioni algebriche di due variabili dotate di una medesima curva di diramazione.}} Rend. Ist. Lombardo di Scienze e Lettere, 1944.} of surfaces represented on the plane, that is, a unique $n$-fold plane, to which corresponds a definite system of permutations for the loops around the branch curve that we will discuss below.

Even so, the algebraic meaning of the question remains analogous to that of constructing an algebraic function of one variable whose branch points are given. When we project the surface $F(xyz) = 0$ from the point at infinity $Z$ of the $z$-axis onto the plane $z = 0$, we generally get in this plane a curve that is the locus of the critical points of $z(xy)$. The curve is represented by setting the discriminant of this function equal to zero:
\[ \Delta(xy) = 0. \]
This discriminant is the resultant of the two equations
\[ F(xyz) = 0,\qquad \frac{\partial F}{\partial z} = 0. \]

But this curve $\Delta = 0$ generally decomposes into two parts,
\[ \Delta = \Delta_1 \cdot \Delta_2^2, \]
one of which, $\Delta_2 = 0$, is an apparent critical curve, the projection of the double curve of $F$, while the other, $\Delta_1 = 0$ (the so-called \textit{principal part of the discriminant}), is the branch curve proper of the algebraic function $z(xy)$. Our problem is to ``specify the conditions for a plane curve to be the branch curve of an algebraic function of two variables'' and then to ``construct this algebraic function with the given branch curve''. We can make the statement of the problem more precise by assuming that the plane curve $f$ that is to be the branch \Pg{194}curve of an $n$-fold plane is a curve of even order $2m$\Note{1}{s109L-1}{If it were of odd order, the line at infinity would necessarily be added to it.}, the projection from a point $O$ of the apparent contour $C$ of a surface $F$, so that $f$ has a certain number $d$ of nodes and a certain number of cusps corresponding to apparent double points of this curve $C$. In addition to these double points, $f$ may have nodes and cusps corresponding to isolated double points (conical and biplanar points, respectively) of $F$; but we may leave these double points of $f$ aside, treating them as virtually nonexistent. \NP{} With this understood, let us consider in the plane of the given curve $f$ a pencil of lines whose center, to keep the discussion simple, we may assume does not lie on $f$; take, for instance, the pencil $y = tx$ with its center at the origin $O$. For a generic value of $t$, we have an $n$-fold line with $2m$ simple branch points marked on it. In the plane representing the complex variable $x$, we take $2m$ loops issuing from $O$ and going around these $2m$ points. We can arbitrarily assign $2m$ transpositions of the branches to these loops, provided that the group they generate is transitive and that their product is the identity. In this way we find a finite number of irreducible curves, in general birationally distinct, which are represented on the $n$-fold line $y = tx$ and are all of genus
\[ \pi = m\Sic{123} - n + 1. \]
These curves are defined up to birational transformations, that is, they correspond to definite classes of curves or algebraic functions that are generally distinct.

The number $r$ of these curves $C_1\,C_2\,\Dots\,C_r$ was determined by \textsc{Hurwitz}, but we do not need to know it here. What matters instead is that, when we vary $t$ along a closed path in the plane $\tau$ of this complex variable, the curves $C_1,\ C_2,\ \Dots,\ C_r$ (or the classes of curves to which they belong) will in general be permuted among themselves. This happens first because the $2m$ branch points where the line $y = tx$ meets $f$ are permuted among themselves, and also because the system of loops with which we construct, for example, the $n$-sheeted Riemann surface of $C_1$ can change continuously into a new system of loops, which can be brought back to the old one by changing the corresponding transpositions appropriately. Now if $f$ is the branch curve of an $n$-fold plane, the projection of a rationally determined surface $F$, then one of these curves, say $C_1$, must, as a section of $F$, be rationally \Pg{195}determined. Its Riemann surface must therefore not be exchanged with those of $C_2,\ \Dots,\ C_r$, but must always return to $C_1$ on every closed circuit traced by the point $t$ in the plane of this complex variable.

The first thing to do is to establish the \textit{conditions for the invariance of} (the class of) $C_1$ or \textit{of its Riemann surface, under all possible closed paths traced by $t$ in the plane $\tau$.} These conditions will certainly be necessary for the existence of an $n$-fold plane with $f$ as its branch curve.

Let us be precise about what we are looking for. First choose an initial value of $t$, say $t = 0$, and in the plane of the complex variable $x$ choose an ordered system of loops issuing from $O$ and going around the branch points $A_1\,A_2\,\Dots\,A_{2m}$ (the intersections of $f$ with the line $y = 0$). Then, with a given labeling of the branches $1,\ 2,\ \Dots\,n$ of the algebraic function $z(x)$, write down the transpositions corresponding to these loops $OA_i$. This defines the Riemann surface with $n$ sheets representing our $C_1$ (the one whose conditions for invariance we are seeking under the closed circuits traced by $t$ in the plane $\tau$).

Once we have defined the initial Riemann surface, one of those representing the multiple lines $y = tx$, we will vary $t$ continuously (starting from the point $t = 0$) along a closed path in the plane $\tau$ of this complex variable. As $t$ varies in this way, $C_1$ also varies continuously, and we can construct its Riemann surface from sheets laid over one another on the same plane of the complex variable $x$, since (in the language of algebraic geometry) we can in general replace the multiple line $y = tx$---whose branch points are its intersections with $f$---by its projection onto the $x$-axis from the point at infinity of the $y$-axis.

Now, as $t$ varies continuously in the plane $\tau$, if we leave out the positions of $t$ for which two points $A_r$ and $A_s$ coincide, we will see the points $A_1\,A_2\,\Dots\,A_{2m}$ move continuously in the plane of the complex variable $x$ without ever coinciding, tracing arbitrary lines (closed or open). We may vary the loops $OA_i$ that go around them continuously as well, so that---keeping their order---they remain open, untangled lines that do not cross one another.

Now consider a closed circuit in the plane $\tau$ traced by the point $t$ starting at the origin $t = 0$. If this circuit encloses no \textit{critical point} for which two points $A_i$ coincide, it can be deformed continuously to a null cycle. Consequently, on traversing it, the ordered system of loops and the corresponding permutations defining the Riemann surface $C_1$ must return to themselves. In short, this cycle imposes no condition on the invariance of $C_1$.

\leavevmode \Pg{196}The conditions for the invariance of $C_1$ therefore reduce to those corresponding to elementary circuits or loops in the plane $\tau$ going around a critical point $t$ for which two points $A_i$ coincide.

Now there are three different kinds of such circuits:

1) circuits going around a point $T$ to which there corresponds a simple tangent to the curve $f$ drawn from the external point $O$;

2) circuits going around a point $D$ to which there corresponds a line through $O$ going to a node of the curve $f$; and

3) circuits going around a point $Q$ to which there corresponds a line through $O$ going to a cusp of $f$.

In each of these three cases it is easy to determine the conditions for the invariance of the Riemann surface $C_1$, starting with the simple case in which the two points $A_1A_2$ that come to coincide at the critical point ($T$ or $D$ or $Q$) belong to loops $OA_1$ and $OA_2$ that are consecutive and \textit{honestly close}. By this we mean that in the limit (when $A_1$ and $A_2$ come together) the two lines $OA_1$ and $OA_2$, with their common endpoint $A_1 = A_2$, bound a region containing none of the other points $A_i$, so that these lines can be brought infinitely close together without crossing any other loops of the varying Riemann surface, and thus without changing the corresponding permutations of the branches of $z(x)$.

Let us examine in turn the three cases defined above:

1) If $A_1$ and $A_2$ come to coincide at a point $T$, the two branch points $A_1$ and $A_2$ disappear on the limiting multiple line $OT$, merging into an apparent critical point that is the image of a double point of $C_1$ (and after the circuit of $t$ they are exchanged with one another). This means that the two transpositions for the two loops $OA_1$ and $OA_2$ (honestly close) must be \textit{identical}. Conversely, if this happens, for example if the same transposition $(12)$ corresponds to $OA_1$ and $OA_2$, the Riemann surface $C_1$ remains invariant under the loop in the plane $\tau$ going around $T$.

2) If $A_1$ and $A_2$ come to coincide at a point $D$, the two branch points $A_1$ and $A_2$ come together on the limiting multiple line $OD$ at a point that is the image of two distinct points of $C_1$. This means that the transpositions for the two loops $OA_1$ and $OA_2$ (honestly close) must act on distinct pairs of branches, that is, they must commute and in general be \textit{disjoint}, like $(12)$ and $(34)$\Note{1}{s110L-1}{They will instead be identical, and therefore still commute, if the point $D$ is a virtually nonexistent node of $f$.}. Conversely, if this happens, the Riemann surface $C_1$ remains invariant under the loop in the plane $\tau$ going around $D$.

\leavevmode \Pg{197}3) Finally, if $A_1$ and $A_2$ come to coincide at a point $Q$, the two branch points $A_1$ and $A_2$ come together at $Q$ on the limiting multiple line $OQ$, and are exchanged with one another as $t$ goes around. But the point $Q$ becomes the image of a flex of $C_1$, so the product of the transpositions for $A_1$ and $A_2$ must be a cyclic permutation of the third order. They must therefore act on two pairs of branches with a branch in common, that is, they must be \textit{linked}, like $(12)$ and $(23)$.

Conditions 1), 2), and 3) ensure the invariance of the Riemann surface $C_1$ under circuits around the points $T$, $D$, and $Q$ in the plane $\tau$, when the two points $A_rA_s$ that come to coincide at those critical points are the endpoints of loops $OA_r$ and $OA_s$ that become honestly close. The case in which $OA_r$ and $OA_s$ do not become honestly close can be reduced to the preceding one. Indeed, in this case the two lines, which come to have the common endpoint $A_r = A_s$, form a closed line bounding a region that contains some other point $A_i$. But we can always bring the line $OA_s$ infinitely close to $OA_r$ by varying it continuously across these points $A_i$. This means that in making this reduction we change the order of the loops, and with it the transposition corresponding to the loop $OA_i$\Note{1}{s110R-1}{Cf. for example \textsc{Enriques--Chisini}, \textit{Lezioni}, Book~V, \S~3, vol.~III, p.~18.}. \NP{} We can sum up our result by saying that \textit{the conditions for the invariance of a Riemann surface $C_1$, as it varies in the pencil of $n$-fold lines $y = tx$ with branch points on the curve $f$, concern the circuits made by $t$ in the plane $\tau$ around the critical points $T$, $D$, and $Q$, respectively} (points corresponding to proper tangents and to the lines going to the nodes and cusps of the branch curve $f$). \textit{The conditions say that the transpositions corresponding to the branch points $A_r$ and $A_s$ that come to coincide at one of these critical points must be identical, or commute} (and in general be \textit{disjoint}), \textit{or be linked, respectively, when the system of loops defining the Riemann surface has been changed so that the loops $OA_r$ and $OA_s$ around the points in question are honestly close.}

The conditions just stated are \textit{necessary conditions} for the curve $f$, with nodes and cusps, to be the branch curve of an $n$-fold plane $(n > 2)$. We want to see that they are also \textit{sufficient} for such a plane to exist.

For this purpose, consider the pencil of planes through the $z$-axis whose traces in the plane $(z = 0)$ of the curve $f(xy) = 0$ are the lines $y = tx$. In each of these planes we want to construct a well-defined curve that, when projected from the point at infinity of the $z$-axis, call it $Z$, gives the $n$-fold line $C_1$ with branch points at $A_1\,A_2\Dots\,A_{2m}$, \Pg{198}the intersections with the curve $f$. As we said above, $C_1$ is defined as a Riemann surface in a way that is invariant under the closed circuits of $t$ in the plane. Thus we can construct an irreducible projective image of $C_1$, that is, a curve $C^{(n+h)}$ of sufficiently high order $n+h$ that passes $h$ times through the point $Z$ and touches the lines $ZA_i$. We can further require such a curve $C^{(n+h)}$ to pass through $n$ distinct points $O_1\,O_2\,\Dots\,O_n$ on the line $OZ$, and also to satisfy a certain number of linear conditions, depending on $h$. We will thus find a finite number of irreducible curves $C^{(n+h)}$, including a finite number $s$ of curves represented by the Riemann surface $C_1$, to which correspond $s$ algebraic functions with the same branching, $z_1(x),\,z_2(x),\,\Dots\,z_s(x)$\Note{1}{s111L-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}. Book~V, \S~33, vol.~III, p.~355.}. The sum
\[ z(x)=z_1(x)+z_2(x)+\Dots+z_s(x) \]
will then likewise correspond to an irreducible curve $C$ represented on the Riemann surface $C_1$ and rationally defined. If we vary this $C$ with the parameter $t$, we get a surface $F$ represented on the $n$-fold plane $z=0$ with branch curve $f$. It is obvious that $f$ is part of the branch curve of the $n$-fold plane that we get by projecting $F$ from the point $Z$. Still, one might wonder whether a certain number of branch lines through $O$ might be added to this curve. But if that were so, some plane through the line $OZ$ would have to touch $F$ along a curve, and that is impossible if the points $O_1O_2\ldots O_n$ are distinct, as we assumed.

In conclusion: \textit{The conditions for the existence of an $n$-fold plane $(n>2)$ with a given branch curve $f(xy)=0$ that has nodes and cusps} (and does not pass through the origin $O=[00]$) \textit{are expressed by the conditions for the invariance of one of the Riemann surfaces represented on the multiple line $y=tx$, under the closed paths that the parameter $t$ can trace, starting from the origin $O$ in the plane of its own complex variable, around the points corresponding to tangents drawn to $f$ from $O$ or to lines joining $O$ to its nodes or cusps.}

It is essential to note that the conditions required for the existence of a multiple plane with a given branch curve $f$ are \textit{qualitative conditions}, which cannot change when $f$ itself varies continuously. The existence theorem we have established therefore gives the following:

\textit{Corollary. -- Given a continuous system of curves $f$ in the plane with nodes and cusps, if one of these curves is the branch curve of an $n$-fold plane, so is every curve in the system.}

\Opens{199}%
\Sec{sec.V.10}{10}{Supplements: limiting forms of the branch curve, after Chisini.}{Supplements: limiting forms of the branch curve, after Chisini}

The existence theorem for multiple planes, with its corollary, set out in the preceding section, was established by \textsc{F. Enriques} in the memoir ``\Lang{italian}{Sulla costruzione delle funzioni algebriche di due variabili possedenti una data curva di diramazione}'', published in the Annali di Matematica, series IV, vol.~I (1923).

Some interesting developments are connected with this theorem. First, \textsc{O. Zariski}\Note{1}{s111R-1}{\textsc{O. Zariski}, \textit{On the problem of existence of algebraic functions of two variables possessing a given branch curve}. Am. J. Math., vol.~51 (1929). \textit{On the linear connection index of the algebraic surfaces $z^n=f(xy)$}. Proc. Nat. Acad.\Sic{125} Sc. U. S. A., vol.~15 (1929). \textit{On the irregularity of cyclic multiple planes}. Ann. of Math., series II, vol.~32 (1931). Cf.~\textit{Algebraic surfaces}, Berlin, Springer, 1935.} put Enriques's existence conditions in a topological group-theoretic form, from which he deduces in particular that a curve without cusps cannot be the branch curve of a multiple plane of order $n>2$, except for the case of the curve counted $n-1$ times corresponding to a cyclic $n$-fold plane. \NP{} But whether in Enriques's form or Zariski's, the existence theorem for multiple planes presents considerable difficulties in practice, giving rise to the further problem of determining the branch curves that satisfy the stated conditions. An important contribution to this problem was made by \textsc{O. Chisini}\Note{2}{s111R-2}{\textsc{O. Chisini}, \textit{\Lang{italian}{Un teorema di esistenza dei piani multipli}}. Notes I and II, Atti Acc. Lincei, VI, 19 (1934). \textit{\Lang{italian}{Un più generale teorema di esistenza dei piani multipli}}. Atti Acc. Lincei, VI, 27 (1938). \textit{\Lang{italian}{Altre curve di diramazione dei piani $n$-pli}}. Atti Acc. Lincei, VI, 29 (1939).} by investigating the \textit{limiting forms} contained in a continuous system of branch curves with a certain number of nodes and cusps.

To understand \textsc{Chisini}'s investigation, consider a surface $F$ of a certain order $m+h$, with an $h$-fold point $Z$, that breaks up into two parts $f_1$ and $f_2$ meeting the lines through $Z$ in $n$ and $s$ points, respectively $(m=n+s)$. The branch curve of the $m$-fold plane onto which $F$ is projected from $Z$ will then break up into the two branch curves of the $n$-fold plane and the $s$-fold plane corresponding to $f_1$ and $f_2$, and the double curve that is the projection of the curve common to $f_1$ and $f_2$ and becomes an apparent critical curve. This observation leads us to ask whether we can construct the branch curve of an $m$-fold plane, with $m=n+s$, by adding to the branch curves of the $n$-fold plane and the $s$-fold plane a double curve that will have to behave appropriately in relation to them, \Pg{200}so that the composite curve we construct represents the limiting curve of a continuous system of branch curves of $m$-fold planes with a certain number of nodes and cusps.

This explains how \textsc{Chisini} came to his idea. But the general search for the double curves to be added to the sum of the branch curves of an $n$-fold plane and an $s$-fold plane still presents considerable difficulties. To get around them, \textsc{Chisini} restricts himself to the case where, for instance, $s=1$, so that we have only the branch curve of an $n$-fold plane, from which we want to get the branch curve of an $(n+1)$-fold plane by adding a suitable double curve. It will be enough to explain Chisini's construction with a simple example.

Let us set out to construct the system of branch curves of the quadruple planes that arise by projecting the general surface $F_4$ of the fourth order. These branch curves are curves $C_{12}$ of order 12 with $d=12$ nodes and $k=24$ cusps.

If we make the surface $F_4$ pass through the center of projection $Z$, the branch curve $C_{12}$ of the quadruple plane degenerates into the branch curve $C_{10}$ of a triple plane, with $k'=18$ cusps (and no longer any nodes), and a line $C_1$, a double tangent to $C_{10}$, counted twice. In turn, $C_{10}$ can degenerate into an entirely general sextic $C_6$, the branch curve of a double plane, and a conic tangent to it at six points, counted twice. This corresponds to requiring $F_4$ to pass doubly through the point $Z$. Finally, if the double point $Z$ of $F_4$ becomes triple, the corresponding branch curve $C_6$ of that double plane degenerates into a cubic counted twice.

It will help to look now at what becomes of the singularities of the branch curve of the multiple plane in the successive degenerations just described.

First, when the above $C_{12}$ degenerates into $C_{10}+2C_1$, each of the two points of contact $P_1$ and $P_2$ of $C_1$ and $C_{10}$ appears as the limit of 3 cusps of $C_{12}$, and each of the other 6 points common to $C_1$ and $C_{10}$ turns out to be the limit of two nodes of $C_{12}$. To justify this, go back to the surface $F_4$ that comes to pass through the center of projection $Z$. We must take into account that the cusps of $C_{12}$ are found by projecting from $Z$ the intersections of $F_4$ with the first and second polars of the point $Z$, and that the nodes of $C_{12}$ come from the bitangents to $F_4$ through $Z$. These now become the six tangents drawn from $Z$ to the quartic section of $F_4$ by the tangent plane at $Z$, touching the quartic away from $Z$ and each counted twice.

What we noted about the degeneration of the singularities of $C_{12}$ as it becomes $C_{10}+2C_1$ still holds in \Pg{201}the case of $C_{10}$ degenerating into $C_6+2C_2$. That is, the 6 points of contact of $C_2$ with $C_6$ each come to absorb 3 cusps of $C_{10}$.

We have seen how the branch curve $C_{12}$ of a quadruple plane representing an $F_4$ can be made to degenerate successively into a $C_{10}+2C_1$, then into a $C_6+2C_2+2C_1$, and finally, if we wish, even into a $2C_3+2C_2+2C_1$, where $C_{10}$ is the branch curve of a triple plane with the line $C_1$ as a bitangent, and $C_6$ (the branch curve of a double plane) is tangent to the conic $C_2$ at six points. Now this analytic process of reduction can be reversed, giving a synthetic process for constructing multiple planes, which is precisely \textit{Chisini's existence theorem}. Indeed, the author works back from the limiting forms to more general forms of the multiple planes, recovering the triples of cusps and pairs of double points absorbed by the limiting singularities. Thus, starting from the double plane with branch sextic $C_6$ and specializing $C_6$ so that it admits a conic $C_2$ tangent at six points, we take the curve $C_6+2C_2$ as a special case of a $C_{10}$ for which Enriques's conditions explained in the preceding section will be satisfied, and which will therefore turn out to be the branch curve of a triple plane. Then, adding a bitangent $C_1$ to $C_{10}$, we will prove in the same way that $C_{10}+2C_1$ (or $C_6+2C_2+2C_1$) is a limiting form of a $C_{12}$ that is the branch curve of a quadruple plane representing a surface $F_4$ with plane sections of genus 3. Needless to say, the case we have considered is only one example, though a characteristic one, of a method that lets the author establish the conditions for the existence of a wider family of multiple planes. We do not propose to set out here \textsc{Chisini}'s more general developments. Instead, we will confine ourselves to clarifying his constructive method and the delicate questions it raises by considering a notable family of surfaces that includes the quartics $F_4$, and to which we will return later in these Lectures: we mean the surfaces with genera $p_a=p_g=1$ and $p^{(1)}=1$ having a canonical curve of order zero. \NP{} In agreement with the formulas of \S~6, we get surfaces in this family by starting from the multiple planes of order $n$, with $n=2\pi-2$, defined by a branch curve $C_{3n}=C_{6\pi-6}$ of order $2n+2\pi-2=3n=6\pi-6$, with $k(\pi)=24(\pi-2)$ cusps and $d(\pi)=18\pi^2-78\pi+84$ nodes. Indeed, such an $n$-fold plane (if it exists) has genera $p_a=p^{(1)}=1$ and also $p_g=1$, since it has a canonical curve of order zero; and the images of the lines of the plane belong to a linear system of genus $\pi$ and degree $n=2\pi-2$, and hence of dimension $\pi$. Thus the $n$-fold plane \Pg{202}can be produced by projecting a surface $F_n$ of order $n=2\pi-2$ in $S_\pi$, with canonical hyperplane sections of genus $\pi$, from external points.

We will now try to prove the existence of $n$-fold planes corresponding to the branch curves $C_{3n}$ just described, and hence of the $F_n=F_{2\pi-2}$ in $S_\pi$ with canonical sections of genus $\pi$, for all values $\pi=3,4,5\ldots$. In the preceding discussion we have already indicated how to construct the branch curve $C_{12}$ of a quadruple plane (representing an $F_4$) corresponding to $\pi=3$, starting from the double plane with branch sextic $C_6$ tangent to a conic $C_2$ at six points. Now we will proceed in the same way to construct the sextuple plane corresponding to $\pi=4$, starting from a $C_{12}$ tangent to a conic $C_2$ at six points: we will ask whether $C_{12}+2C_2$ is the degenerate form of a $C_{16}$, the branch curve of a quintuple plane, and whether, by then adding to it a bitangent line $C_1$ counted twice, we can reach a $C_{18}$, the branch curve of a sextuple plane. If this happens, while the $C_{12}$ described above has $k(\pi)=k(3)=24$ cusps and $d(\pi)=d(3)=12$ nodes, the $C_{16}$ will have 18 more cusps (3 cusps corresponding to each of the 6 contacts of $C_{12}$ with $C_2$) and 24 more nodes (2 nodes arising from each of the 12 simple intersections of $C_{12}$ with $C_2$), making 42 cusps and 36 nodes in all. Then, by adding to $C_{16}$ the bitangent $C_1$ counted twice, we will get a $C_{18}$ with a further 6 cusps and 24 nodes, and so
\[ k(4)=48\ \text{cusps} \]
and
\[ d(4)=60\ \text{nodes}. \]

In general, to continue this construction for successive values of $\pi$, it helps to anticipate a fact that will be established in the following section: the surfaces $F_n$ (with genera $p_a=p_g=p=1$, $p^{(1)}=1$) depend on at least $9p-2p^{(1)}+12=19$ essential parameters or moduli, invariant under birational transformations. Consequently, when we are given a multiple plane defined by a branch curve $C_{3n}=C_{6\pi-6}$ with the characters above, we can use one of the parameters at our disposal to specialize $C_{3n}$ so that it has a conic $C_2$ tangent at six points. And so, in following Chisini's method, we are led each time to ask whether $C_{3n}+2C_2$ can be taken as a limiting form of a $C_{3n+4}$, of order $3n+4$, with, in addition to the cusps and nodes of $C_{3n}$, 18 cusps and $12n-24=24(\pi-2)$ nodes, corresponding respectively to the 6 points of contact of $C_2$ with $C_{3n}$ and to the $6n-12$ further intersections of these curves; and whether the $C_{3n+4}$ constructed in this way turn out to be branch curves of $(n+1)$-fold planes. \NP{} If this can be done (so that the conditions for \Pg{203}invariance of the preceding section are satisfied), the $C_{3n+4}$ thus constructed will turn out to be branch curves of $(n+1)$-fold planes. And, as we will explain, by adding to them a suitable bitangent line $C_1$, we will then get the branch curve of an $(n+2)$-fold plane, representing an $F_{n+2}$ with canonical sections of genus $\pi+1$ in the space $S_{\pi+1}$.

But the question just asked does not always admit an affirmative answer. For $C_{3n}+2C_2$ actually to be a limiting form of a $C_{3n+4}$ that meets our requirements, its singularities must resolve into nodes and cusps in the way indicated, and the curve $C_{3n+4}$ so constructed must satisfy the invariance conditions that let us take it as the branch curve of an $(n+1)$-fold plane. Now these conditions are not all satisfied for just any conic tangent to $C_{3n}$ at six points. But in the case $n=4$, for example, we can satisfy them by reducing $C_{12}$ to Chisini's limiting form $C_{12}=2C_2+2C_1+C_6$ and then assuming there is a second conic tangent to $C_6$ at six points, different from $C_2$. This shows how the difficulty can be overcome for the smallest values of $n$, but it is not clear that it can be overcome for the larger ones.

In any case, if we have managed to see the curve $C_{3n}+2C_2$ as a limiting form of a $C_{3n+4}$ that is the branch curve of an $(n+1)$-fold plane, we must still add to it a bitangent line $C_1$, chosen so that the curve $C_{3n}+2C_2+2C_1$ is a limiting form of the branch curve of an $(n+2)$-fold plane. But here (without any need to invoke considerations like those that, in the case $n=4$, led us to choose $C_2$ tangent to $C_{12}$ at six points), the difficulty of choosing $C_1$ is settled at once by this simple observation: the $(n+1)$-fold plane defined by the branch curve $C_{3n+4}$ has genera one and so appears to represent an $F_{n+2}$ $(n=2\pi-2)$ with canonical sections of genus $\pi+1$, projected from a simple point on it. To this point corresponds the exceptional line, bitangent to $C_{3n+4}$, which is the required $C_1$.

What we have said explains Chisini's constructive method and, to some extent, lets us gauge its significance by examining a concrete problem. As for this problem---the existence and classification of the surfaces $F_n$ with genera one---we will solve it directly in \S~3 of Chapter~VII, where there will also be a historical account of this line of research.

Let us add a few bibliographic references to those already given. While the works cited concerned $n$-fold planes with $n>2$, we may list some studies devoted to the case of double planes: \textsc{F. Enriques}, ``\Lang{italian}{Sui piani doppi di genere 1}'', Memorie della Società It. delle Scienze, detta dei XL, Rome, 1896; ``\Lang{italian}{Sui piani doppi di genere lineare $p^{(1)}=1$}''. R. Accademia dei Lincei, 1898. \Pg{204}\textsc{L. Campedelli}, ``\Lang{italian}{Sopra i piani doppi con tutti i generi uguali all'unità}''. Rend. del Sem. mat. di Padova, vol.~XI, 1940; ``\Lang{italian}{Le superficie con i generi uguali all'unità, rappresentabili in infiniti modi sul piano doppio}'', Rend. del Sem. Mat. della R. Università di Roma, series V, vol.~I, 1940, and ``\Lang{italian}{La classificazione dei piani doppi con tutti i generi uguali all'unità}''. Atti del $2^\circ$ Congresso dell'Unione Mat. Ital., Bologna, 1940; ``\Lang{italian}{Sui piani doppi con curva di diramazione dell'ottavo ordine}''. R. Accademia dei Lincei, 1932; ``\Lang{italian}{Sui piani doppi con curva di diramazione del $10^\circ$ ordine}'', ibid., 1932; ``\Lang{italian}{Sopra alcuni piani doppi notevoli con curva di diramazione del $10^\circ$ ordine}'', ibid., 1932. \NP{} The study of those particular quadruple planes that depend on abelian equations, that is, on extracting two square roots, is in a way akin to the case of double planes: \textsc{P. Libois}, Rend. Acc. Lincei, 1934.

The following works, too, deal with notable classes of multiple planes of order $n$, with $n>2$: \textsc{B. Segre}, ``\Lang{italian}{Sulla caratterizzazione delle curve di diramazione dei piani multipli generali}'', Reale Acc. d'Italia, vol.~I, 1930. -- \textsc{G. Pompilj}, ``\Lang{italian}{Sulla rappresentazione algebrica dei piani tripli}'', Rend. Sem. mat. della R. Università di Roma, 1939; ``\Lang{italian}{Osservazioni sui piani tripli}''. R. Istituto Lombardo, 1941; ``\Lang{italian}{Sui piani multipli diedrici}''. Rend. Sem. mat. della R. Università di Roma, 1939.

\Sec{sec.V.11}{11}{The moduli of a class of algebraic surfaces.}{The moduli of a class of algebraic surfaces}

Multiple planes with a simple branch curve, on which an algebraic surface can generally be represented, together with the corresponding existence theorem we explained in the preceding section, let us say something about how many \textit{moduli}, or parameters, it takes to determine a \textit{class} of surfaces within a continuous family with certain values of the characters $p$ and $p^{(1)}$. For simplicity, let us assume that we are dealing with regular surfaces $p=p_g=p_a$ with some plurigenus $P_i>0$, which can therefore be transformed so as to eliminate the exceptional curves, so that $p^{(1)}$ becomes their \textit{absolute linear genus}.

On a surface $F$ satisfying these conditions, let us choose an arbitrary irreducible linear system $|C|$, without base points, of genus $\pi$ and degree $n\leq2\pi-2$. We will suppose it is regular and non-special, hence of dimension
\[ r=p+n-\pi+1. \]

A generic net contained in $|C|$ lets us represent $F$ on a multiple plane of order $n$, with a branch \Pg{205}curve $D$ of order $2n+2\pi-2$. This curve will have a certain number $d$ of nodes and a certain number $k$ of cusps; these numbers can be expressed in terms of $p$ and $p^{(1)}$ by the formulas of \S~6. Now if we vary the curve $D$, of order $2n+2\pi-2$, within a continuous system of curves still having $d$ nodes and $k$ cusps, we have seen that this curve is a branch curve for an $n$-fold plane corresponding to a surface with the same characters $p$ and $p^{(1)}$ as $F$. But not all the curves in this system, whose dimension satisfies
\[ s\geq(n+\pi-1)(2n+2\pi+1)-d-2k, \]
will correspond to surfaces birationally distinct from $F$. First, the $\infty^8$ homographic transforms of $D$ lead to the same $F$ and the same net of curves $|C|$ on it. Second, there are infinitely many nets in the $\infty^r$ system $|C|$, each of which depends on $3r-6$ parameters. We will therefore have at least
\[ (n+\pi-1)(2n+2\pi+1)-d-2k-8-(3r-6) \]
surfaces that must be taken as birationally distinct from $F$. Indeed, if $\infty^1$ curves $D$ that do not correspond to nets contained in $|C|$ give rise to birationally identical surfaces, this means that $F$ has a continuous series of nets of inequivalent curves containing a net of curves $C$, and this contradicts the assumption that the surface is regular $(p_a=p_g)$.

To tell the truth, one could object to this assertion that a net of curves $C$, say $|C|_2$, might arise as the limit of a net of curves $|L|_2$ of higher order with base points, just as the net of lines in the plane arises as the limit of a net of conics with three base points. But this doubt is easily dismissed for the surfaces $F$ in question, on which the degree of a linear system of curves cannot exceed twice the genus minus two, and which can therefore be taken to have no exceptional curves. Indeed, if a net $|L|_2$ of effective genus $\pi$ and effective degree $n$ has any base point of order $i\geq1$, the curves $L$ will have a virtual number of intersections with the canonical curves $K$ equal to $2\pi-2-n-\Sigma i\Sic{127}$, and in the limit they will have to break up into curves $C$ with a fixed component $\theta$ added. This component will have a negative number of intersections with $K$: $-\Sigma i$. This $\theta$ will therefore have a certain genus $\varrho$ and a degree
\[ \nu=2\varrho-2+\Sigma i>2\varrho-2, \]
and its presence on the surface $F$ contradicts the assumption on the basis of which we transformed the surface so that it has no exceptional curves. Here, to justify our count (the assertion that there will be $\infty^{3r-6+8}$ identical multiple planes), we should add that our $F$ cannot admit a continuous series of \Pg{206}birational transformations into itself. For either the complete system $|C|$ would have to belong to a larger series of inequivalent curves, contradicting the assumption $p_a=p_g$, or $|C|$ would be transformed into itself, contradicting the assumption that the surface $F$ does not belong to the family of ruled surfaces\Note{1}{s115L-1}{Indeed, surfaces with a continuous infinity of projective transformations are rational or ruled. \textsc{Enriques--Fano} theorem. Cf.~\textsc{Enriques--Conforto}, \textit{Le superficie razionali}, op. cit., Chapter~VI, \S~37, p.~496.}.

We can now write down the number $M$ of moduli on which the class of surfaces $F$ depends, or at least a lower bound for it. Indeed, we have
\[ M\geq(n+\pi-1)(2n+2\pi+1)-d-2k-8-(3r-6), \]
that is,
\[ M\geq(n+\pi-1)(2n+2\pi+1)-d-2k-3r-2. \]

In this formula we replace $d$ and $k$ by their expressions in terms of $p$ and $p^{(1)}$, given by the formulas of \S~6:
\[ \begin{aligned} d&=2[(n+\pi)^2-5n-17\pi-2p^{(1)}+6p_a+24]\\ k&=3(n+6\pi+p^{(1)}-4p_a-11); \end{aligned} \]
we also replace $r$ by its value
\[ r=p+n-\pi+1. \]

We thus find
\[ M\geq9p-2p^{(1)}+12, \]
or, more precisely,
\[ M=9p-2p^{(1)}+12+\omega, \]
where $\omega\geq0$ denotes the superabundance of the system of plane curves $D$; that is, in the continuous system of curves $D$ of order $2n+2\pi-2$ with $d+k$ double points, requiring $k$ double points to become cusps does not impose $k$ independent conditions, but conditions that depend on only $k-\omega$ of them.

For now we conclude:

\textit{Regular surfaces with some plurigenus $P_i>0$, of surface genus $p$ and absolute linear genus $p^{(1)}$, depend in general on}
\[ M=9p-2p^{(1)}+12+\omega \]
\textit{moduli, with $\omega\geq0$.}

For surfaces with $p_a<p_g$, the preceding count must be modified to take account of the characteristic property of these \Pg{207}surfaces, which we will establish later: they contain series of $\infty^{p_g-p_a}$ inequivalent linear systems. Thus for \textit{irregular surfaces the number of moduli will be}
\[ M=10p_a-p_g-2p^{(1)}+12+\omega \]
with $\omega\geq0$\Note{1}{s115R-1}{Apart from the meaning of $\omega$, the formula holds a fortiori for surfaces that admit a continuous group of transformations into themselves.}.

Let us return to regular surfaces $(p_a=p_g=p)$. For surfaces with a canonical or bicanonical curve of order zero ($p=1$, $p^{(1)}=1$, and $p=0$, $p^{(1)}=1$), we will have
\[ 9p-2p^{(1)}+12=19 \]
and
\[ 9p-2p^{(1)}+12=10, \]
respectively, and we will verify that the number of moduli is indeed, for the former,
\[ M=19, \]
and for the latter,
\[ M=10; \]
thus
\[ \omega=0. \]

But in general we will find
\[ \omega>0. \]

\Sec{sec.V.12}{12}{Digression on the completeness of the characteristic series of a complete system of plane curves with nodes and cusps.}{Digression on the completeness of the characteristic series of a complete system of plane curves with nodes and cusps}

To give a more informative formula for the count of the moduli of a surface, we should look for the meaning of the character $\omega$ that appears in the formula of the preceding section. It is easy to see that ``the superabundance $\omega$ of a continuous system of plane curves $\{D\}$ of a certain order $n$ with $d$ nodes and $k$ cusps is less than or equal to the index of speciality of its characteristic series on a generic $D$, that is, of the series cut out on it by the curves of the same order that pass simply through the $d$ nodes and the $k$ cusps and touch the cuspidal tangents at the latter points''.

Indeed, recall that, given a continuous series $\{D\}$ of plane curves $D$ of a certain order $n$ with $d$ nodes and $k$ cusps, the curves of $\{D\}$ infinitely near a given $D=D_0$ have 2 intersections with it absorbed at each node and 3 absorbed at each cusp\Note{2}{s115R-2}{An observation of De \textsc{Jonquières} and \textsc{Beck} (Math. Annalen, vol.~14, 1878). Cf.~\textsc{Enriques--Chisini}, Book~II, Chapter~II (vol.~I, p.~331; cf. vol.~II, p.~286).}. This means that the characteristic series \Pg{208}cut out on $D_0$ by the infinitely near $D$ is contained in the complete series cut out on that $D_0$ by the curves of the same order that pass through its $d$ nodes and its $k$ cusps and touch the cuspidal tangents at the latter points. Now if the continuous system $\{D\}$ has superabundance $\omega$, its dimension is not
\[ r = \frac{n(n+3)}{2} - d - 2k, \]
but
\[ r + \omega = \frac{n(n+3)}{2} - d - 2k + \omega; \]
hence the dimension of the series $g_m$ of order $m = n^2\Sic{129} - 2d - 3k$, cut out on $D_0$, of genus
\[ \pi = \frac{n(n-3)}{2} + 1 - d - k, \]
by the infinitely near $D$ is $\ge r + \omega - 1\Sic{130} = m - \pi + \omega$; that is, this characteristic series is special, with an index of speciality at least equal to $\omega$. At first sight one might be tempted to say that $\omega$ is simply equal to that index of speciality, that is, that ``the characteristic series of the complete system $\{D\}$ consisting of the plane curves of order $n$ with $d$ nodes and $k$ cusps is complete''. Indeed, it is easy to verify the following \textit{differential property}: in the pencil determined by a $D$ and an adjoint curve $\varphi_n$ that touches its cuspidal tangents at the $k$ cusps, the curve infinitely near $D$ has $d$ nodes and $k$ cusps near those of $D$ itself.

But this differential property does not imply that each of these curves near $D$ with $d$ nodes and $k$ cusps belongs to a continuous series of curves with the same number of nodes and cusps. Indeed, if we consider the variety $V$ representing the elements (curves) of the system $D$, this $V$ appears as the intersection of a variety $W$ in the space $S_R$ of $R = \frac{n(n+3)}{2}$ dimensions, representing the system of all plane curves of order $n$ with $d + k$ nodes, with $k$ hypersurfaces or linear hypersurface sheets in that space $S_R$; and it might happen, for example, that at each common point these $k$ sheets share a tangent space of $R - (k - 1)$ dimensions, even though they intersect in a variety of $R - k$ (and not $R - k + 1$) dimensions. In this case a point of $V$ (representing a curve of $\{D\}$) would have not $\infty^{r-1}$ but $\infty^r$ neighboring points belonging to $V$ (that is, images of curves of $\{D\}$).

\leavevmode \Pg{209}Although some indications and the examples we know tend to rule out this doubt, we have not managed to prove what we believe to be true, and must limit ourselves to putting forward a

\textit{Working hypothesis:} The complete continuous system of plane curves $D$ with $d$ nodes and $k$ cusps has a complete characteristic series; hence \textit{the superabundance} $\omega$ of this system $\{D\}$ \textit{equals the index of speciality} of that series, cut out on a $D$ by the infinitely near curves.

This hypothesis leads to some notable consequences and has some heuristic value for what follows.

\Sec{sec.V.13}{13}{The moduli of the regular surfaces of genus $p > 3$.}{The moduli of the regular surfaces of genus p > 3}

We have seen how to express in general the number of moduli on which a class of algebraic surfaces depends (with some plurigenus greater than zero, that is, not belonging to the family of ruled surfaces), when these surfaces are represented on multiple planes with branch curves $D$ of a certain order $n$ having a certain number of nodes and cusps. The formula found in \S~11 contains, besides the characters given by the surface genera $p_a$, $p_g$ and the absolute linear genus $p^{(1)}$, another numerical character $\omega$, which is nonnegative and is the superabundance of the continuous system of the $D$ and---according to our \textit{working hypothesis} (\S~12)---the index of speciality of the characteristic series of $\{D\}$. \NP{} Now the meaning we have assigned to $\omega$ admits another interpretation, which leads us to write a more informative formula for the number of moduli of regular surfaces of genus $p > 3$.

For this purpose, consider a surface $F = F_n$ of a certain order $n$ in ordinary space, with ordinary singularities, and its representation on an $n$-fold plane, obtained by projecting $F$ itself from a generic external point $O$. In this representation the branch curve $D$ is the projection of the Jacobian curve $C_j$ of the net of plane sections $C$ by planes through $O$. Now on the plane curve $D$ the complete characteristic series of the continuous system $\{D\}$, consisting of curves of the same order with the same number of nodes and cusps, has index of speciality precisely $\omega$. We want to recover this series, of speciality $\omega$, on the Jacobian curve $C_j$. To do so, observe that $C_j$ is the section of $F$ by the polar of the point $O$, or, denoting the canonical curves of $F$ by $K$, that it is a curve of the linear system $|3C + K|$ cut out on $F$ by its adjoint surfaces $\varphi_{n-1}$ of order $n - 1$ that pass through the $\tau$ cuspidal points of $F$; the group formed by these points, which lies on the double curve of $F$, will be denoted by $G$. The other curves $C_j$ passing through the $\tau$ cuspidal points cut out on $C_j$, away from those points, a linear series which, \Pg{210}as we will see in a moment, is projected from $O$ onto the series cut out on the branch curve $D$ by its first polars. Indeed, if $\overline{C}_j$ is the section of $F$ by the polar surface of a point $\overline{O}$, the tangent plane to $F$ at a point $P$ common to $C_j$ and $\overline{C}_j$ passes through the line $O\overline{O}$; thus the tangent to the curve $D$ at the point $P'$, the projection of $P$ from $O$, passes through the trace of the line $O\overline{O}$ on the multiple plane. \NP{} It follows that the characteristic series of $\{D\}$ on $D$, the projection of $C_j$, is the projection of the series cut out on $C_j$ by the curves of the linear system $|L| = |4C + K|$ that pass through $G$ (or, equivalently, by the adjoint surfaces $\varphi_n$ passing through the $\tau$ points of that $G$). Thus the character $\omega$, which denotes the index of speciality of the characteristic series of $\{D\}$ just described, can also be interpreted as ``the index of speciality of the series cut out on the curve $C_j$, which is a curve of $|3C + K|$ through $G$, by the curves of the linear system $|L| = |4C + K|$ that also pass through $G$''. \NP{} This \textit{projective interpretation of the character $\omega$} in terms of the surface $F$ holds equally for regular and irregular surfaces. And it leads to a way of counting the moduli on which the class of a surface $F$ depends within the largest continuous family of surfaces containing it, which agrees very well with intuition.

Indeed, consider the continuous system of all surfaces $F$ of the same order $n$ with a double curve of the same characters on which there are the same number $\tau$ of cuspidal points. The surfaces of such a system $\{F_n\}$ to which $F$ belongs determine on one of them, in particular on the given $F$, a \textit{characteristic linear system}, made up of the intersections of $F$ with the infinitely near surfaces of the system. This linear system (which one might suspect in advance is not complete) is cut out on $F$ by the adjoint surfaces $\varphi_n$ of order $n$ that are tangent at the points of the group $G$ to the cuspidal planes of $F$.

Our existence theorem, together with the working hypothesis of \S~12, assures us that the continuous system $F_n$ will cut out on an $F$ the \textit{complete characteristic linear system}; conversely, this assumption \textit{is equivalent to that working hypothesis} and gives us a way to count the moduli on which the class of $F$ depends within $\{F_n\}$. Naturally, to get surfaces with \textit{general moduli}, we should start from a projective model $F$ whose existence within a continuous family of surfaces with the given characters can be guaranteed in advance: for example, from an $F$ corresponding to a regular linear system of suitably high degree $n$ and genus $\pi$ satisfying the inequality $n > \pi - 1$, or again---except in the case of small genus or some similar exception---from a canonical surface with $\infty^3$ curves $K$ as its plane sections. Let us see where the count of moduli leads for the two choices of \Pg{211}$F$ just indicated, assuming, to keep the discussion simple, that the surface is regular.

With the first choice we recover, to begin with, the formula for the moduli of \S~11. Indeed, we have to find the dimension $R$ of the characteristic system of $\{F_n\}$ and then the number $S$ of parameters on which the $F_n$ in that continuous system that are birationally identical to a given $F$ depend; thus
\[ M = R - S. \]

To calculate $R$ we first find the dimension of the system $|L| = |4C + K|$ without base points, which we may assume cuts out a complete and non-special series on a $C_j$. We then subtract $\tau - \omega$ from this dimension, that is, the number of independent conditions that the group of $\tau$ cuspidal points of $F$ imposes on the curves $L$ required to contain it. The dimension of $|L|$ is
\[ p + 4\pi + 6n - 4, \]
and so the dimension of the characteristic system of $\{F_n\}$ is
\[ R - 1 = p + 4\pi + 6n - 4 - \tau + \omega, \]
where
\[ \tau = 2n + 8\pi - 12p + 2p^{(1)} - 22, \]
so that
\[ R = 13p + 4n - 4\pi - 2p^{(1)} + 19 + \omega. \]

On the other hand, we calculate $S$ by adding 15 (the number of parameters of a homography of space) to the number of parameters that define an $\infty^3$ linear system within the complete linear system $|C|$ of dimension $r$. We get
\[ S = 4r - 12 + 15 = 4r + 3, \]
that is,
\[ S = 4p + 4n - 4\pi + 7. \]
We therefore find
\[ M = R - S = 9p - 2p^{(1)} + 12 + \omega, \]
which is the formula given in \S~11.

But once we take account of the meaning of $\omega$ (in keeping with our working hypothesis of \S~12), we can give a more informative formula by showing that for $p > 3$ we have in general
\[ \begin{aligned} &\qquad\qquad \omega \ge p,\\ &M = 10p - 2p^{(1)} + 12 + \omega'\\ &\qquad\qquad\qquad\qquad\qquad (\omega' \ge 0). \end{aligned} \]

\leavevmode \Pg{212}For this purpose let us go back over the preceding calculation, now using a surface $F_n$ of order $n = p^{(1)} - 1$ whose plane sections are canonical curves $K$. The following changes are needed:

1) the curves $L$ of $|L| = |5K|$ cut out the complete canonical series on a $C_j = K_j$; so, if we again let $\omega$ denote the index of speciality of the series cut out on $K_j$ by the curves of $|5K|$ that pass through the group $G$, the calculation of $R$ still gives us
\[ R - 1 = p + 4\pi + 6n - 4 - \tau + \omega, \]
from which it follows that the $\tau$ cuspidal points impose not $\tau - \omega$ but $\tau - (\omega - 1)$ independent conditions on the $L$ required to contain them:

2) the system $|K|$, unlike the regular non-special system $|C|$ considered before, has dimension
\[ \begin{aligned} &\qquad p - 1 = p + n - \pi.\\ &(n = p^{(1)} - 1,\qquad \pi = p^{(1)}) \end{aligned} \]
rather than
\[ p + n - \pi + 1; \]
hence the number of surfaces $F_n$ birationally identical to a given one is
\[ 4p + 4n - 4\pi + 3 \]
instead of
\[ 4p + 4n - 4\pi + 7. \]

We will therefore find that the number of moduli of $F_n$ is given by
\[ M = 9p - 2p^{(1)} + 16 + \theta, \]
where $\theta = \omega - 4$ denotes the index of speciality of the series cut out on a $K_j$ by the curves of $|5K|$ passing through the group $G$ of cuspidal points belonging to the surface $F$ that is the image of a linear system chosen within $|K|$.

Now we can find $\omega$, or at least a lower bound for it, by observing that the group $G$ of cuspidal points is a group of points lying on the curve $K_j$, the Jacobian curve of a net of curves $K$, and is a partial intersection with a curve $L$ of the system
\[ |L| = |5K|, \]
which is adjoint to
\[ |K_j| = |4K|. \]

The group $G_\tau$ is therefore special and will impose precisely $\tau - \theta$ conditions on the curves of $|5K|$ required to contain it, if $\theta$ denotes the dimension of the complete series to which $G_\tau$ belongs on $K_j$ (Riemann--Roch theorem).

\leavevmode \Pg{213}But we get a lower bound for $\theta$ by noting that the net whose Jacobian curve is $K_j$ belongs to $\infty^{p-4}$ three-dimensional linear systems of curves $K$ contained in the canonical system. Each of these three-dimensional systems defines a group $G_\tau$ on $K_j$, the group of points that are double points of $\infty^1$ curves of the system. We therefore have
\[ \theta \ge p - 4, \]
and finally
\[ M = 10p - 2p^{(1)} + 12 + \omega' \qquad (\omega' \ge 0). \]

Let us state the result, bearing in mind that it rests on the working hypothesis of \S~12, which still needs to be proved:

\textit{The number of moduli on which a class of regular surfaces of genus $p > 3$, with an irreducible simple canonical system $(p^{(1)} > 5)$, depends is probably}
\[ M \ge 10p - 2p^{(1)} + 12. \]

In the next section we will say how this formula extends to irregular surfaces.

\Sec{sec.V.14}{14}{Historical note and supplements.}{Historical note and supplements}

The first attempt to determine the number $M$ of moduli on which a class of algebraic surfaces depends is due to M. \textsc{Noether}\Note{1}{s118R-1}{M. \textsc{Noether}, \textit{\Lang{ngerman}{Anzahl der Moduln einer Classe algebraischer Flächen.}} Sitzungsberichte der Akademie, Berlin, 1888.} (1888), who takes the following formula to hold under broad conditions:
\[ M = 10p - 2p^{(1)} + 12 \qquad (p = p_a = p_g). \]
This is precisely the formula that, according to our working hypothesis in \S~12, would give a lower bound for $M$ in general for regular surfaces with $p > 3$, corresponding to $\omega' = 0$. \textsc{Noether} arrived at this kind of divination by a flash of genius. He started from the formula for the postulation of a space curve $C$ (with triple points) for surfaces $F_n$ of order $n$ required to pass doubly through it. If the number of conditions thus imposed on $F_n$ is negative, $-R$, he supposes that $R$ gives the number of conditions for that curve $C$ to be a double curve of an $F_n$. One will then find the number of moduli of the $F_n$ with double curve $C$ by finding the number $N$ of parameters on which $C$ depends:
\[ M = N - R. \]

\leavevmode \Pg{214}The problem of the moduli of surfaces was taken up again by \textsc{Enriques} in two papers, in 1908 and 1912\Note{1}{s119L-1}{F. \textsc{Enriques}, \textit{\Lang{italian}{Sui moduli delle superficie algebriche.}} Rend. Lincei, June 1908; \textit{\Lang{italian}{Sui moduli di una classe di superficie algebriche e sul teorema d'esistenza per le funzioni algebriche di due variabili.}} Att. R. Accademia di Torino, 1912. Cf.~Annali di Mat., 1923--24.}. The count is made by considering---in ordinary space---the continuous system of surfaces $F_n$ of order $n$ with a double curve of given characters, and by assuming that the characteristic system cut out on an $F_n$ by the infinitely near $F_n$ is complete. The author did not see at the time that this assumption implicitly contains a hypothesis for which verifying the corresponding differential property is not a sufficient proof. The gap was pointed out only by \textsc{Zariski} (1935)\Note{2}{s119L-2}{O. \textsc{Zariski}, \textit{Algebraic Surfaces.} Berlin, 1935 (cf.~V, 8).}, after \textsc{Severi} (1921) had found a similar gap in the proof of the fundamental theorem expressing the characteristic property of irregular surfaces (cf.~Chapter~IX, \S~6).

In any case, drawing on the implicit hypothesis just mentioned, \textsc{Enriques} found first the formula of \S~11:
\[ M = 10p_a - p_g - 2p^{(1)} + 12 + \omega \qquad (\omega \ge 0), \]
valid for all regular and irregular surfaces that do not belong to the family of ruled surfaces (that is, with some plurigenus $P_i > 0$); and second, the more revealing formula that should hold in general for regular surfaces (with an irreducible simple canonical system) of genus $p > 3$ $(p^{(1)} \ge 6)$:
\[ M = 10p - 2p^{(1)} + 12 + \omega'; \qquad (\omega' \ge 0). \]
This formula, as we said, reduces to Noether's when $\omega'\Sic{133} = 0$. In the second note (of 1912) \textsc{Enriques} drew from the formula for the moduli some insight into the existence theorem for multiple planes, pointing out that the conditions for a plane curve with a certain number of nodes and cusps to be the branch curve of a multiple plane are purely arithmetical in nature, so that one can say that ``if a curve $D$ is the branch curve of an $n$-fold plane, the same must hold for all curves of the largest continuous system with the same number of nodes and cusps''. On that occasion the author observed that these arithmetical conditions could be determined by studying the monodromy group, as he later did in the 1923 memoir in the Annali di Matematica, and as we have set out here in \S~9.

Now it is clear that if we start---as we did above in \S~11 \Pg{215}---from the existence theorem for multiple planes, we can give the first formula for the moduli, which (apart from the family of ruled surfaces) is entirely general and so is untouched by Zariski's criticism. What that criticism does touch is the second, more revealing formula~(for $p > 3$), which in this account we have made to depend on the working hypothesis of \S~12.

The problem of the moduli of algebraic surfaces was taken up again by B. \textsc{Segre}\Note{1}{s119R-1}{B. \textsc{Segre}, \textit{\Lang{italian}{Sui moduli delle superficie algebriche irregolari.}} Rendic. Acc. Lincei, vol.~XIX (1934).} in 1934, particularly with the aim of finding a more revealing formula for irregular surfaces. In this work, however, he retains the assumption (that the characteristic system of a continuous system of surfaces $F_n$ is complete) that we have traced back to the working hypothesis of \S~12; for \textsc{Segre} had not noticed the difficulty that Zariski's criticism later brought to light.

We note here that, on this assumption, the argument given above for the general case of regular surfaces with $p > 3$ extends at once to irregular surfaces (bearing in mind their characteristic property, which we have mentioned). This would lead to the formula
\[ M = 12p_a - 2p_g - 2p^{(1)} + 12 + \omega \qquad (\omega \ge 0). \]

But \textsc{Segre} takes a different route that leads him to another, more informative formula: even in the case of regular surfaces he is led to write $\omega \ge p - 1$, and hence
\[ M \ge 10p - 2p^{(1)} + 11, \]
a formula that (subject to the restrictions mentioned above) should hold for all surfaces with some nonzero plurigenus, without any need to assume $p > 3$, irreducible canonical curves, etc.

In fact this result fits into the more general formula for the moduli of irregular surfaces. Indeed, B. \textsc{Segre} finds $\omega \ge 2p_g - p_a - 1$, and hence
\[ M = 9p_a + p_g - 2p^{(1)} + 11 + \theta. \]

To close, we give a formula communicated to us by Professor G. \textsc{Castelnuovo}, who found the following inequality for the character $\omega$:
\[ \omega \ge 2p_a + p_g + p^{(1)} - I - 3. \]

\Opens{217}\Chapter{10}{VI}{Regular surfaces: the least values of the genera and the conditions for rationality}{Regular surfaces: the least values of the genera and the conditions for rationality}

In this chapter, for simplicity, we will consider regular surfaces of genus
\[ p_g = p_a = p, \]
although many results for these surfaces will extend without difficulty to irregular surfaces, as we will often have occasion to point out.

\Sec{sec.VI.1}{1}{Lower bound for the linear genus.}{Lower bound for the linear genus}

Consider a surface $F$ of genus $p > 0$, which we may assume is free of exceptional curves (Chapter~IV, \S~9). By hypothesis $F$ has canonical curves, which we will first suppose are of order greater than zero. We want to prove that the linear genus of $F$ (which here is the absolute linear genus) satisfies
\[ p^{(1)} > 0. \]

We have to see that the assumption $p^{(1)} \le 0$ leads to a contradiction. Suppose, then, that $p^{(1)} \le 0$, so that the degree of the canonical system $|K|$ is
\[ p^{(2)} = p^{(1)} - 1 < 0. \]

We will thus have (at least) one canonical curve $K$ of negative degree, which may consist of several parts, simple or multiple:
\[ K = s_1K_1 + s_2K_2 + \mathinner{\Dots} + s_rK_r, \]
where the $K_i$ cannot be curves of virtual genus $\varrho_i = 0$ and degree $\nu_i = -1$, since these would be exceptional curves of the first kind on $F$. Intersect one of the components of $K$, say $K_1$, with $K$. The number of intersections will be
\[ 2\varrho_1 - 2 - \nu_1. \]

\leavevmode \Pg{218}This number cannot be negative. Indeed, if
\[ 2\varrho_1 - 2 - \nu_1 < 0, \]
then since $\varrho_1 \geq 0$, it follows that
\[ \nu_1 \geq -1, \]
and hence (with the pair of values $\nu_1 = -1$, $\varrho_1 = 0$ ruled out)
\[ \nu_1 \geq 0. \]

But this is impossible, because a component $K_1$ of degree $\nu_1 \geq 0$ cannot have a negative number of intersections with $K = s_1K_1 + s_2K_2 + \ldots$. Now that we have proved that the components $K_i$ of $K$ must have a nonnegative number of intersections with $K$, it is easy to deduce that $K$ itself must have degree $p^{(2)} \geq 0$. \NP{} Indeed, if we denote by $n_{ij}$ the number of intersections of two components $K_i$ and $K_j$ of $K$, the degree of $K$ is given by
\[ p^{(2)} = \Sigma s_i^2\nu_i + 2\Sigma s_i s_j n_{ij}. \]

The expression for $p^{(2)}$ now presents itself as a quadratic form in the $s_i$. Bearing in mind Euler's theorem on homogeneous functions, we see that it must be nonnegative, since its partial derivatives, which represent twice the number of intersections $(K \cdot K_i)$\Sic{134}, are
\[ \frac{\partial p^{(2)}}{\partial s_i} = 2(s_i\nu_i + \Sigma s_j n_{ij}) \geq 0. \]

The inequality $p^{(1)} > 0$ still holds when the surface $F$ has just one canonical curve of order zero $(p = 1)$. Indeed, on $F$, free of exceptional curves, take an irreducible linear system $|C|$ without base points, of genus $\pi$ and degree $n$; in this case we will have
\[ n = 2\pi - 2, \]
since the number of intersections is $(C \cdot K) = 2\pi - 2 - n = 0$. And, denoting by $|C'|$ the adjoint system of $|C|$, of genus $\pi'$ and degree $n'$, we will have
\[ |C'| = |C|. \]

Now, calculating the genus $\pi' = \pi$ of $|C'|$, we find
\[ \pi' = \pi = \pi + p^{(1)} + 2\pi - 2 - n - 1, \]
and hence
\[ p^{(1)} = 1. \]

The theorem just proved $(p^{(1)} \geq 1)$ holds also for surfaces of genus $p = 0$ that have a plurigenus $P_i > 0$. Indeed, \Pg{219}we can repeat the argument, replacing the canonical curve $K$ by the $i$-canonical curve $iK$, which, if $p^{(1)} \leq 0$, would have to have a nonnegative number of intersections with each of its components (of genus $\varrho$ and degree $\nu$), given by
\[ i(2\varrho - 2 - \nu). \]

Even in the case $(P_i = 1)$ where the $i$-canonical curve is of order zero, so that a system $|C|$ coincides with its $i$th adjoint, we conclude, as in the case $p = 1$, that
\[ p^{(1)} = 1. \]

Finally, note that the proof of our theorem is quite independent of the assumption that $F$ is regular. Let us therefore state, without restriction, that:

\textit{A surface of genus $p_g > 0$, or even of genus $p_g = 0$ if it has a plurigenus $P_i > 0$, has absolute linear genus}
\[ p^{(1)} \geq 1. \]

We want to give a second proof of the theorem just stated, based on a lemma that will have important applications later. Take a surface $F$, which we will assume is free of exceptional curves, of linear genus $p^{(1)} \leq 0$, and take on it an irreducible regular linear system $|C|$ of genus $\pi$ and degree $n \leq 2\pi - 2$. The $C$ meet a virtual canonical curve $K$ in
\[ 2\pi - 2 - n \geq 0 \]
points. The curves $C'$ of the adjoint system $(|C'| = |C + K|)$, on the other hand, meet the $K$ in
\[ 2\pi - 2 - n + p^{(1)} - 1 < 2\pi - 2 - n \]
points. Thus, as we pass from a linear system to its adjoint, the number of intersections of the curves of the system with the canonical curve decreases. But this means that the process of adjunction itself must come to an end, or that we reach linear systems of genus $\pi$ and degree $N > 2\pi - 2$; yet the existence of such a system $|L|$ in turn necessarily means that the series of adjoints $|L'|$, $|L''|$, etc., must come to an end, because the numbers of intersections satisfy $(L \cdot L) > (L' \cdot L) > (L'' \cdot L)\ldots$.

Thus the assumption $p^{(1)} \leq 0$ means that, starting from a linear system $|C|$, we get only a finite series of successive adjoints, and hence that a system $|C|$ cannot be contained in any of its adjoint systems $|C^{(i)}|$; that is, for all the plurigenera of the surface we have $P_i = 0$.

\leavevmode \Pg{220}Two observations are needed here. The first is that we assume the surface $F$ is free of exceptional curves only for the sake of the proof by contradiction. If we drop this assumption, we must admit at once that the surface $F$ has a system with $n > 2\pi - 2$, starting from which the process of adjunction dies out.

The second observation concerns the possible reducibility of the system $|C'|$ adjoint to the irreducible system $|C|$ from which we started. If the surface $F$ is regular and $|C|$ has no fundamental curves, it is clear that $|C'|$ cannot be reducible; in particular, it cannot reduce to the system $|C|$ with a fixed canonical curve added to it. But whether or not the successive adjoints to $|C|$ are irreducible, all we really need is to reach a system $|L|$, however reducible, of genus $\pi$ and degree $N > 2\pi - 2$; every multiple of this system still gives a linear system that satisfies the same inequality a fortiori. It will then be easy to construct an irreducible system that satisfies an analogous inequality by adding $|sL|$ to a suitable irreducible linear system. There is no need to dwell further on this here.

For now, we conclude by affirming the result stated above.

\Sec{sec.VI.2}{2}{The bigenus and the plurigenera.}{The bigenus and the plurigenera}

Let us consider a surface $F$ on which every linear system of genus $\pi$ has degree $n \leq 2\pi - 2$. As we have seen (Chapter~IV, \S~9), such a surface can be transformed so as to eliminate its exceptional curves. Starting from an irreducible linear system $|C|$, which may be the system of hyperplane sections of an $F$ without singularities, let us try to construct the bicanonical system of $F$. To do so we must split off a $C$ from the second adjoint system $|C''|$. Now if we suppose the difference is
\[ d = 2\pi - 2 - n \geq 0, \]
the $C''$ will cut out on $C$ a series of order $2\pi - 2 + d$ that is certainly non-special, so that splitting off $C$ from $|C''|$ imposes at most $\pi - 1 + d$ conditions. Thus, using the Riemann--Roch theorem to calculate the dimension of $|C''|$, we find that the dimension of the bicanonical system $|C'' - C|$ is given by
\[ P - 1 \geq p_a + p^{(1)} - 1; \]
we therefore have
\[ P \geq p_a + p^{(1)}. \]

This result does not depend on whether canonical curves (of order $d \geq 0$) actually exist, that is, it holds for $p_g \geq 0$. In particular, \textit{for regular surfaces $(p = p_a = p_g)$ without \Pg{221}exceptional curves, with virtual canonical curves of order $d$ $(\geq 0)$, the bigenus always satisfies}
\[ P \geq p + p^{(1)}. \tag*{1)} \]

If there are irreducible canonical curves of genus $p^{(1)} > 1$, on which the bicanonical system then cuts out the complete canonical series, we have exactly:
\[ P = p + p^{(1)}. \tag*{2)} \]

In place of equality 2) we have \textit{in general} the inequality
\[ P \geq p + 1 \qquad \text{for} \qquad p^{(1)} = 1, \tag*{3)} \]
for the \textit{canonical system} of degree $p^{(1)} - 1 = 0$ then breaks up into the \textit{elliptic curves $k$ of a pencil} (linear on the regular $F$). If a canonical curve consists of $p - 1$ curves $k$ of such a pencil, the bicanonical curves consist of $2p - 2$ curves $k$ and so give a linear system of dimension
\[ P - 1 = 2p - 2; \]
if there is some fixed curve in addition to the $p - 1$ curves $k$, twice this curve may form a curve $k$ free to vary in their pencil, and so we may have
\[ P - 1 > 2p - 2. \]

The preceding results change somewhat in the case $p = 1$, when there is \textit{an effective canonical curve of order $d = 0$}: in place of 1) we then have
\[ P = 1 \]
and
\[ p^{(1)} = 1 \qquad (P < p + p^{(1)}). \]

For if $d = 0$, the system $|C|$ considered on the surface $F$ has degree
\[ n = 2\pi - 2, \]
and since $p = 1$ we have
\[ |C| = |C'| = |C''|; \]
hence the bicanonical system coincides with the \textit{system of order zero} that constitutes the canonical system and has dimension
\[ p - 1 = P - 1 = 0. \]
The genus of that system $|K|$ is
\[ p^{(1)} = 1, \]
\Pg{222}because adding a $K$ of order zero to a $C$ gives a composite curve of genus
\[ \pi = \pi + p^{(1)} + 0 - 1. \]

Thus \textit{regular surfaces of genus $p = 1$ that have a canonical curve of order zero are distinguished from those with a canonical curve of order greater than zero in that the former have}
\[ P = 1, \]
\textit{and the latter}
\[ P \geq p + p^{(1)} \geq 2. \]

For \textit{a regular surface without exceptional curves $(n \leq 2\pi - 2)$ of genus $p = 0$, with a virtual canonical curve of order $d = 0$ $(d = 2\pi - 2 - n)$, we still have, as for $d > 0$,} the \textit{inequality} 1), \textit{that is,}
\[ P \geq p^{(1)}, \]
\textit{since we have}
\[ P = 1,\qquad p^{(1)} = 1. \]

Indeed, since $|C'|$ differs from $|C|$, $|C''|$ too will be distinct from $|C'|$ and will cut out a non-special series $g_{2\pi-2}$ on a $C$. Consequently, splitting off $C$ from $|C''|$ will impose at most $\pi - 1$ linear conditions. It follows that it imposes exactly $\pi - 1$ conditions, with the result that
\[ |C''| = |C|,\qquad P = 1,\qquad p^{(1)} = 1. \]

\textit{Remark.} -- It is important to point out that the preceding results, in particular the fundamental \textit{inequality}
\[ P \geq p + p^{(1)}, \tag*{1)} \]
\textit{fail} altogether for surfaces containing linear systems $|C|$ of genus $\pi$ and degree $n > 2\pi - 2$; that is, for surfaces with virtual canonical curves of negative order
\[ -d = (2\pi - 2) - n\Sic{137}. \]

Indeed, the system $|C''|$ will now cut out on a $C$ a series of order $2\pi - 2 - d$ that may be special.

Let the plane serve as an example, taking the linear system $|C_7|$ of general curves of the seventh order. The adjoint curves are the quartics $C_4$, and the second adjoint curves are the lines $C_1$, which cut out on a $C_7$ a series $g_7^2$, a special series with index of speciality
\[ i = 10. \]

Here we can calculate the genus (linear genus $p^{(1)}$) of the virtual canonical system
\[ |K| = |C_1 - C_4|. \]
\Pg{223}Since the $K$ meet the $C_1$ in $-d = -3$ points and the $C_4$ (of genus 3) in $-12$ points, we have
\[ 0 = p^{(1)} + 3 - 12 - 1, \]
and thus find once again that the \textit{(relative) linear genus of the plane is:}
\[ p^{(1)} = 10. \]

Meanwhile, since we cannot split off $|C|$ from $|C_1|$, there is no bicanonical system at all, and so
\[ P = 0. \]

The formulas expressing the bigenus in terms of the surface and linear genera extend to the plurigenera. When the surface $F$, free of exceptional curves, has \textit{virtual canonical curves of order $d > 0$} $(d = 2\pi - 2 - n)$, \textit{we have}
\[ P_i \geq p_a + \frac{i(i - 1)}{2}(p^{(1)} - 1) + 1, \]
and for a regular surface $(p_a = p_g = p)$ of \textit{linear genus $p^{(1)} > 1$, with irreducible $(i - 1)$-canonical curves:}
\[ P_i = p + \frac{i(i - 1)}{2}(p^{(1)} - 1) + 1. \]

\textit{The equality becomes an inequality when $p^{(1)} = 1$}, where the \textit{pluricanonical curves} of degree $i^2(p^{(1)} - 1) = 0$ are all made up of the elliptic curves of the same pencil:
\[ P_i \geq p + 1. \]

Exceptions to the fundamental inequality
\[ P_i \geq p + \frac{i(i - 1)}{2}(p^{(1)} - 1) + 1 \]
are surfaces of bigenus $P = P_2 = 1$ that have a virtual canonical curve of order $d = 0$ and an effective bicanonical curve, also of order zero. In this case the series cut out by the third adjoint $|C'''| = |C'|$\Sic{138} on a $C$ is the canonical series (of dimension $\pi - 1$), so we cannot split off the curve from $|C'''|$, since that would impose $\pi$ conditions; thus
\[ P_3 = 0. \]

Thus \textit{regular surfaces of genus zero and bigenus one with a bicanonical curve of order zero are distinguished from those with a bicanonical curve of order greater than zero in that:}

\textit{the former have trigenus}
\[ P_3 = 0, \]
\Pg{224}\textit{while the latter have}
\[ P_3 \geq 1. \]

For the former surfaces we then have
\[ P_{2i} = 1,\qquad P_{2i+1} = 0, \]
while for the latter all the plurigenera are strictly positive. Indeed, they eventually exceed one even when $p^{(1)} = 1$. For by combining a bicanonical curve counted three times with a tricanonical curve counted twice, we get a \textit{pencil of sexticanonical curves}, so that
\[ P_6 \geq 2. \]

\Sec{sec.VI.3}{3}{Examples: double planes of linear genus $p^{(1)} = 1$.}{Examples: double planes of linear genus p⁽¹⁾ = 1}

The double planes of linear genus $p^{(1)} = 1$\Note{1}{s124L-1}{Cf.~\textsc{F. Enriques}, \textit{\Lang{italian}{Sui piani doppi di genere lineare $p^{(1)} = 1$.}} Rendic. R. Acc. Lincei, April and May 1898.} offer an interesting illustration of the formulas of the preceding section. There one proves that, apart from the double plane with an entirely general branch sextic
\[ z^2 = D_6(xy), \]
which has a canonical curve of order zero (genus and plurigenera $p = P_i = 1$), the other double planes for which $p^{(1)} = 1$ and some plurigenus $P_i > 1$ contain a pencil (rational or not) of elliptic curves $L$ transformed into itself by the involution $I$ whose pairs correspond to the points of the plane. This leads us to two families of surfaces that can be represented on such double planes:

I) surfaces with a linear pencil of (irreducible) elliptic curves $L$ each transformed into itself by the involution $I$, which induces on them a linear involution $g_2^1$. These surfaces are represented on double planes with a branch curve $D_{2n}$ of order $2n$ $(n > 3)$ having a $(2n - 4)$-fold or $(2n - 3)$-fold point $O$, and possibly other singularities that lower the genus: quadruple points and points $[3, 3]$; the lines through $O$ are the images of the curves $L$ on the double plane;

II) surfaces with a pencil of irreducible elliptic curves $L$, which may be curves of a rational pencil transformed into themselves by the involution $I$, which induces on them an elliptic involution $\gamma_2^1$, or curves of a pencil (rational or not) paired off by $I$ in a rational involution of the pencil. These surfaces are represented on double planes so that the $L$ correspond to the \Pg{225}elliptic curves of a Halphen pencil\Note{1}{s124R-1}{Cf., for example, \textsc{Enriques--Conforto}, \textit{Le superficie razionali.} (Zanichelli - Bologna).} (curves $C_{3s}$ with 9 $s$-fold points), and so their branch curves (assumed free of exceptional curves) are made up of curves of that pencil and possibly also of the cubic through its nine base points.

Among the double planes of category I, noteworthy are those whose branch curve $D_{2n}$ has pairs of infinitely near triple points (points $[3, 3]$) collinear with the $(2n - 4)$-fold point $O$.

For $n = 4$ we have the double plane with branch curve $D_8$ having a 4-fold point $O$ and two infinitely near triple points $A$ and $A_1$, collinear with $O$; $\mathrm{D}_8$ consists of a $D_7$ with $O^3A^2A_1^2$ and the line $r = OA$. The genus of this double plane is
\[ p_g = p_a = p = 1, \]
with \textit{one canonical curve} represented by the line $r = OA$ (required to pass simply through $O$ and $A$). There is some difficulty in determining the linear genus $p^{(1)}$, since the double line $r = OA$ seems to correspond only to a pair of coincident, disconnected rational curves. The difficulty is resolved once we see that the surface $F$ represented by projection on the double plane has an impure canonical curve, made up of two infinitely near exceptional curves whose points correspond to the generic points of $r$, and of an infinitesimal curve represented by the neighborhood of the point $A_1$. When $F$ is transformed into a surface without singularities, this last curve becomes a curve of order greater than zero and of genus $p^{(1)} = 1$. In agreement with this, $F$ will have bigenus
\[ P = p + p^{(1)} = 2, \]
since there is a pencil of elliptic bicanonical curves represented on the double plane by the lines through $O$; on adding the exceptional curves, we get as images of the impure bicanonical curves the pairs of lines formed by $r$ and a variable line through $O$. This becomes clear if we consider the linear system $\infty^3$ of conics through $AA_1$, which lets us transform $F$ into a double quadric cone without exceptional curves. The images of these double conics, with 10 branch points, are hyperelliptic curves of genus 4 forming a linear system of degree 4 $(< 2 \cdot 4 - 2)$; the canonical curve corresponding to the neighborhood of $A_1$ meets them in 2 (conjugate) points, and the bicanonical curves meet them in 4 points, consisting of two pairs of conjugate points in the $g_2^1$. The latter curves are therefore \Pg{226}represented on the cone by the plane sections of a pencil, and on the plane by the lines through $O$. To be precise, this double quadric cone will have a branch curve $D_{10}$ of the tenth order, of which $D_7$ may be regarded as the projection from a triple point $P$ with another triple point $P_1$ infinitely near it that projects to $O$. The line $PP_1$ lies in the plane tangent to the cone along the generator $k$ through $P$, and the planes through that line cut out on the cone the images of the bicanonical curves. \NP{} Alongside the double plane mentioned above, which has a branch curve $D_8 = rD_7$ with $O^4A^3A_1^3$, we can consider the double plane with a branch curve $D_8$ passing through $O^4$ and through two pairs of infinitely near triple points collinear with $O$: $A^3A_1^3$ and $B^3B_1^3$. This $D_8$ breaks up into the two lines $r = OA$ and $s = OB$ and a $D_6(O^2A^2A_1^2B^2B_1^2)$. The genus of this double plane is
\[ p = 0, \]
and its bigenus is
\[ P = 1, \]
since there is an impure bicanonical curve represented by the pair of lines $r$ and $s$. This curve reduces to a pair of exceptional curves counted twice. If we were to calculate the trigenus of the double plane, we would find $P_3 = 0$. This follows indirectly from the observations below.

If we transform the double plane into a surface $F$ without exceptional curves, we see that the bicanonical curve of $F$ is of order zero. We can construct $F$ using the linear system $\infty^4$ of cubics through $OAA_1BB_1$, which are images of curves of genus 4 and degree 6; this leads us to a double cubic surface (normal in $S_4$) with a branch curve of the tenth order.

We will see later that $F$ can also be transformed into the surface $F_6$ of the sixth order that passes doubly through the edges of a tetrahedron.

Consider now the double planes (still of category I) with a branch curve $D_{10}$ of the tenth order having a 6-fold point $O$ and two pairs of infinitely near triple points $AA_1$ and $BB_1$ collinear with $O$: $D_{10}$ consists of the two lines $r = OA$ and $s = OB$ and a $D_8(O^4A^2A_1^2B^2B_1^2)$. Here we have an impure canonical curve represented by the two exceptional lines $r$ and $s$ and by a residual curve (which becomes of order $> 0$ on a transformed surface without singularities) made up of two elliptic components corresponding to the neighborhoods of the points $A_1$ and $B_1$, so that
\[ p_g = p_a = p = 1,\qquad p^{(1)} = 1. \]

\leavevmode \Pg{227}The bigenus $P$ must exceed one, and indeed we have a net of bicanonical curves whose images on the double plane are pairs of lines through $O$; we conclude, then, that
\[ P = 3 \qquad (> p + p^{(1)}). \]

Alongside the double plane just mentioned, consider one whose branch curve $D_{10}$ has a 6-fold point $O$ and 3 pairs of infinitely near triple points $AA_1$, $BB_1$, $EE_1$, collinear with $O$. The surface $F$ thus defined has no canonical curve, since no conic passes doubly through $O$ and simply through $A$, $B$, $E$; hence
\[ p_a = p_g = p = 0. \]

On the other hand, there are elliptic bicanonical curves represented by the lines through $O$, with the exceptional images of the branch lines
\[ r = OA,\qquad s = OB,\qquad t = OE \]
added to them; therefore
\[ p^{(1)} = 1 \]
and
\[ P = 2 \qquad (> p^{(1)}). \]

Among these bicanonical curves there are three double curves (corresponding to the three lines $r$, $s$, $t$, or rather to the neighborhoods of $A_1$, $B_1$, and $E_1$), which together, taken once each, form a tricanonical curve of the surface $F$:
\[ P_3 = 1 \qquad (= p^{(1)}). \]

Twice this tricanonical curve belongs to the triple of the bicanonical system. This gives the linear system of sexticanonical curves of $F$, whose images are triples of lines through $O$. Thus we have:
\[ P_6 = 4. \]

In category II, too, we find examples of interest for our theory. Take a double plane whose branch curve $D_{6n}$ $(n > 1)$ consists of an irreducible elliptic curve with 9 $2n$-fold points, belonging---as is well known---to a Halphen pencil\Note{1}{s125R-1}{Each (double) curve of the Halphen pencil represents two distinct curves $L$ not belonging to the involution $I$, since this happens for $D_{6n}$; moreover, this agrees with \textsc{Comessatti}'s criterion, since $D_{6n}$ can reduce by continuity to a double $\varphi_3^n$. Cf., for example, \textsc{Enriques--Chisini}, Book~V, Chapter~IV, \S~38 (vol.~III, p.~445).}. The surface $F$ thus defined has a canonical curve whose \Pg{228}image is a curve of order $3n-3$ required to pass $n-1$ times through the 9 base points of the pencil. This curve reduces to the cubic $\varphi_3$ through the 9 points counted $n-1$ times; call it $\varphi_3^{n-1}$. We therefore have
\[ p_a=p_g=p=1,\qquad p^{(1)}=1. \]

Now the branch curve $D_{6n}$, taken together with the adjoint $\varphi_3^{n-2}$ (to be counted twice) of $\varphi_3^{n-1}$, will form a bicanonical curve of $F$ (cf.~Chapter~V, \S~7), while another bicanonical curve is given by $\varphi_3^{2n-2}$ counted twice. It follows that the curves of the Halphen pencil defined by $D_{6n}$, taken together with the fixed $\varphi_3^{n-2}$, represent a pencil of bicanonical curves, which thus consist of irreducible elliptic curves $L$\Note{1}{s126L-1}{Each curve $L$ of this pencil is the image of \textit{two} distinct elliptic curves, in agreement with \textsc{Comessatti}'s criterion, because the group of apparent critical points that $D_{6n}$ cuts out on $L$ is also cut out by $D_3^{2n}$, the double of $D_3^n$. Cf.~\textsc{Enriques--Chisini}, loc. cit.} (\textit{not} belonging to the involution $I$) and a fixed part. This fixed part is a multiple elliptic curve of multiplicity $n-2$ whose component belongs to the involution $I$ and is equivalent to an $n$th\Sic{140} part of $L$. Thus we have
\[ P=2\qquad (=p+p^{(1)}). \]

It is then easy to see that the tricanonical curves are given by pairs of curves $L$, so that
\[ P_3=3. \]

Alongside the preceding example, we find, still in category II, the double plane with branch curve $D_{6n}=D_{6n-3}+D_3$, made up of an irreducible Halphen curve $D_{6n-3}$ with 9 $(2n-1)$-fold points and the cubic $D_3$ through these 9 points.

The surface $F$ thus defined has \textit{one} canonical curve represented by $D_3$ counted $n-1$ times, which we call $D_3^{n-1}$, so that
\[ p_a=p_g=p=1,\qquad p^{(1)}=1. \]

The bicanonical curves transformed into themselves by the involution $I$ are given by the double $D_3^{n-1}$, counted twice, and by the branch curve $D_{6n-3}+D_3$ taken together with the adjoint of the image of the canonical curve, which is the double $D_3^{n-2}$. Thus there is a pencil of elliptic bicanonical curves represented by the simple curves of order $6n-3$ of the Halphen pencil\Note{2}{s126L-2}{See the preceding note.}, taken together with the multiple curve represented by the double $D_3^{n-2}$:
\[ P=2. \]

\leavevmode \Pg{229}We will not dwell on the double planes of category II whose branch curves are made up in any fashion of curves of a Halphen pencil. In general they lead to irregular surfaces with
\[ p_a=1,\qquad p_g>1,\qquad p^{(1)}=1. \]

But we want to point out a double plane with $p^{(1)}=1,\ p=0,\ P=1$ and a bicanonical curve of order greater than zero. It has a pencil of elliptic curves (not self-conjugate in $I$) represented by the curves of a Halphen pencil, and yet falls outside category II because a line that is the image of an exceptional curve forms part of the branch curve. It is a double plane that \textsc{Enriques} had already encountered, with a branch curve $D_{10}$ of order 10, and it is found in L. \textsc{Campedelli}'s classification of these planes\Note{1}{s126R-1}{L. \textsc{Campedelli}, \textit{\Lang{italian}{Sui piani doppi con curva di diramazione del 10\textsuperscript{o} ordine}} and \textit{\Lang{italian}{Sopra alcuni piani doppi notevoli con curva di diramazione del 10\textsuperscript{o} ordine}}. R. Acc. Lincei, 1932.}: $D_{10}$ breaks up as $D_9+r$, where $D_9$ is an (irreducible) elliptic Halphen curve with 9 triple points, six of which, $AA_1,\ BB_1,\ EE_1$, are infinitely near in pairs, while the other three (distinct) points lie on the line $r$.

The surface $F$ represented on this double plane has no canonical curves, since a conic through the three triple points of $D_9$ on $r$ and through the three points $A,\ B,$ and $E$ would break up into the \textit{exceptional curve} corresponding to the line $r$\Note{2}{s126R-2}{It is easy to see that the curve corresponding to this branch line of genus 0 and degree $-2$ has genus 0 and degree $-1$ on $F$.} and a line through $A,\ B$ and $E$, which, however, are not collinear.

We therefore have
\[ p=0. \]

On the other hand, a double line through $A,\ B$ and $E$, if it existed, would have 4 branch points (three at those three points and one on $r$), so the absolute linear genus of $F$ (the genus of the canonical curves with the exceptional curve removed) is
\[ p^{(1)}=1. \]

Now on $F$ there is \textit{one} irreducible bicanonical curve\Note{3}{s126R-3}{That the double cubic $D_3$ is irreducible follows from \textsc{Comessatti}'s criterion once we take account of the construction of the Halphen pencil to which $D_9$ belongs.}, which is represented on the double plane by the cubic $D_3$ through the 9 triple points of $D_9$, together with the exceptional curve represented by the line $r$. Thus the bigenus of $F$ is
\[ P=1. \]

\leavevmode \Pg{230}In accordance with our theorem, the trigenus must be $P_3\ge1$ and the sextigenus $P_6\ge2$.

To check this, observe that (since $D_3$ has an adjoint curve of order 0) a tricanonical curve of $F$ is given by the branch curve $D_9$ together with the exceptional curve $r$. This tricanonical curve is isolated, that is, it cannot vary in a pencil, for otherwise, having no points in common with the bicanonical curve represented by $D_3$, it would have to contain it and we would have $p_g>0$. In other words, the double elliptic curves of the ninth order in the Halphen pencil defined by $D_9$ are images of irreducible curves (self-conjugate in the involution $I$ defined on $F$ by the double plane). This deduction can also be confirmed directly by Comessatti's criterion. Finally, we have \textit{one} tricanonical curve $D_9\Sic{142}$ and a pencil of irreducible sexticanonical curves represented by the curves of the Halphen pencil to which the tricanonical curve counted twice and the bicanonical curve counted three times belong. Thus we have:
\[ P_3=1,\qquad P_6=2. \]

\Sec{sec.VI.4}{4}{Conditions for a surface to be rational.}{Conditions for a surface to be rational}

A rational surface, that is, one that can be put into point-for-point correspondence with the plane, must have, like the plane, genus $p=p_a=p_g=0$, and all its plurigenera must vanish along with its genus. The examples we have given (in particular the surface of the sixth order that passes doubly through the edges of a tetrahedron) show that a regular surface of genus $p=0$ can have bigenus $P>0$, so the vanishing of the genus is not enough to give the conditions for a surface to be rational. Now it is extremely interesting to see that these conditions can be expressed by making the bigenus vanish as well as the genus, that is, by writing
\[ p_a=P=0 \]
(from which $p_g=0$ also follows necessarily). This theorem is due to G. \textsc{Castelnuovo}, who gave it in a memoir in 1896\Note{1}{s127L-1}{G. \textsc{Castelnuovo}, \textit{\Lang{italian}{Sulle superficie di genere zero}}. Soc. It. delle Scienze (known as the Society of the Forty), cf.~\textit{Memorie scelte}, p.~307.}.

The proof of our theorem can be reduced to the rationality criteria of Noether and Clebsch--Noether, for surfaces with a linear pencil of rational curves and for the types of double planes they identified. To do this we start from an irreducible linear system $\lvert C\rvert$ on the given surface and construct \Pg{231}in succession its adjoint system $\lvert C'\rvert$, its second adjoint $\lvert C''\rvert$, and so on. We will see that, since $p_a=P=0$, the series of successive adjoints comes to an end, and the last adjoint system that is at least $\infty^1$ turns out to be made up of rational or elliptic curves, leading to one of the cases of rationality covered by the criteria of Noether and Clebsch--Noether just discussed.

The discussion can be made quite simple by distinguishing two hypotheses: first, the given surface $F$ contains an irreducible linear system $\lvert C\rvert$ of genus $\pi$ and degree $n>2\pi-2$, which may be taken to be the system of plane or hyperplane sections of an $F$ entirely free of singularities; second, for every irreducible linear system given on the surface $F$, the inequality $n\le2\pi-2$ holds, with $n$ and $\pi$ denoting the degree and genus of the system.

\textit{Hypothesis I.} -- In constructing the successive adjoints $\lvert C'\rvert,\ \lvert C''\rvert$, etc., starting from the system $\lvert C\rvert$ given on $F$, we clearly get only a finite series of systems; in other words, the process of adjunction dies out. Indeed, the curves $C',\ C'',\ \ldots\ldotp$ will have decreasing orders
\[ 2\pi-2,\qquad 2\pi-2-d,\qquad 2\pi-2-2d,\qquad \ldots\ldotp, \]
where
\[ d=n-(2\pi-2). \]

So we want to consider the last adjoint system $\lvert C^{(i)}\rvert$ of dimension $r_i\ge1$.

Suppose first that the adjoint systems $\lvert C'\rvert,\ \lvert C''\rvert,\ \ldots\ldotp,\ \lvert C^{(i)}\rvert$ in this series are irreducible. The system $\lvert C^{(i)}\rvert$, the first in the series not to have an adjoint of dimension greater than zero, consists of curves of genus zero or one. If the system $\lvert C^{(i)}\rvert$ consists of curves of genus zero, Noether's theorem\Note{1}{s127R-1}{Cf., for example, \textsc{Enriques--Conforto}, op. cit.} on surfaces containing a linear pencil of rational curves lets us conclude at once that $F$ is rational.

If, on the other hand, the system $\lvert C^{(i)}\rvert$ is of genus 1, we should distinguish the case where its dimension is $r_i\ge2$ from that where $r_i=1$. If $r_i\ge2$, the complete system of elliptic curves $\lvert C^{(i)}\rvert$, which has a complete characteristic series by the regularity of the surface, will have degree $n_i=r_i$, and so will contain a net of degree 2 with which we can represent the surface $F$ on a double plane with a branch quartic. It follows\Note{2}{s127R-2}{Clebsch's theorem. Cf.~\textsc{Enriques--Conforto}, op. cit.} that our surface is rational.

If instead $r_i=1$, the system $\lvert C^{(i-1)}\rvert$ that precedes $\lvert C^{(i)}\rvert$ in the series of adjoints must be of genus two, and we can suppose \Pg{232}it has dimension $r_{i-1}\ge2$, since otherwise we could go back to a preceding system, still of genus two. Now we can see that the system $\lvert C^{(i-1)}\rvert$ is not simple: all the $C^{(i-1)}$ through a point $P$ of the surface $F$ consequently pass through a point $P'$ conjugate to $P$ in the $g_2^1$ on each of these curves. Indeed, the conjugate of $P$ on a variable $C^{(i-1)}$ through $P$ must be fixed; otherwise it would trace a curve $C^{(i)}$ or a component of $C^{(i)}$ of genus zero, contrary to our hypotheses.

This being so, since $F$ is a regular surface, the system $C^{(i-1)}$ adjoint to $C^{(i-2)}$ is a regular system of dimension $p_{i-2}-1$, where $p_{i-2}$ denotes the genus of $\lvert C^{(i-2)}\rvert$, and has a complete and non-special characteristic series. Thus this series, which we have seen is composed with the $g_2^1$, is exactly twice this $g_2^1$. Hence the system $\lvert C^{(i-1)}\rvert$ is a system $\infty^3$ of curves of genus 2 belonging to an involution of pairs of points, by means of which our surface $F$ is represented on a double quadric $Q$ with a branch curve $D_6$ of the sixth order. Since the generators of $Q$ cannot have an odd number of branch points, it follows that $Q$ is a cone whose vertex is a branch point to be added to $D_6$, which meets the generators in three points. The double cone so defined can be represented on Noether's double plane with a branch sextic having two infinitely near triple points, and from this it follows that the double plane is rational\Note{1}{s128L-1}{Noether's theorem. Cf.~\textsc{Enriques--Conforto}, op. cit.}.

We have assumed that the series of successive adjoint systems $\lvert C'\rvert,\ \lvert C''\rvert,\ \ldots\ldotp$ consists of irreducible systems. If in going through this series we come to a system $C^{(h)}$ with a fixed curve $\theta$ whose variable part is irreducible and belongs to a system of dimension $r_h\ge2$, we can in general go on constructing our series of adjoint systems by replacing $\lvert C^{(h)}\rvert$ with the irreducible system $\lvert C^{(h)}-\theta\rvert$, stripped of the fixed part $\theta$. And if this system has genus 0 or 1, and hence (by the completeness of the characteristic series) degree $n_h=r_h-1$ or $n_h=r_h$, we conclude (as before) that the surface $F$ is rational.

It remains to look more closely at the case where the system $\lvert C^h-\theta\rvert$, stripped of its fixed part $\theta$, is a pencil or is composed with the curves $L$ of a pencil which, by the regularity of the surface, will be \textit{linear}.

First, if the curves $L$ of the pencil are rational, Noether's well-known theorem lets us assert that the surface is rational.

\leavevmode \Pg{233}Suppose instead that the curves $L$ have genus $\varrho>0$. First notice that $\theta$, the fixed part of $\lvert C^h\rvert$, must be a fundamental curve for the irreducible system $\lvert C^{h-1}\rvert$, since $\lvert C^h\rvert$ cuts out on a $C^{h-1}$ the complete canonical series, which has no fixed points.

This being so, the curves $L$ will meet the $C^{h-1}$ in $\nu>1$ variable points (since the assumption $\nu=1$ would imply that the $L$ are rational), and the complete canonical series cut out by $\lvert C^h-\theta\rvert$ on a $C^{h-1}$ will be composed with the groups of the involution of order $\nu$ cut out by the pencil of the $L$. It follows that the $C^{h-1}$ are hyperelliptic curves, since $\nu=2$: the pencil of $L$ with which the curves of $\lvert C^h-\theta\rvert$ are composed is a linear pencil of bisecants.

Now recall that the complete system $\lvert C^{h-1}\rvert$ adjoint to the irreducible system $\lvert C^{h-2}\rvert$ (on the regular surface $F$ of genus $p=0$) is a regular system (of dimension $\pi_{h-2}-1$) and hence has a complete and non-special characteristic series. This series is composed with the $g_2^1$, for otherwise the conjugate of a point $P$ on a $C^{h-1}$ through $P$ would trace a rational curve forming the $L$ or a component of the $L$ through $P$. Consequently the system $\lvert C^{h-1}\rvert$ is not simple but composed with an involution of the second order, and the degree $n_{h-1}$ of this system of hyperelliptic curves will be twice the result of diminishing the dimension by one:
\[ n_{h-1}=2(r_{h-1}-1); \]
while its genus $\pi_{h-1}$ is
\[ \pi_{h-1}=r_{h-1}-1. \]

We can determine these characters more precisely as follows. If we split off from the system $\lvert C^{h-1}\rvert$ a curve $L$ (on which the $C^{h-1}$ cut out the pairs of a $g_2^1$), we get a linear system of dimension $r_{h-1}-2$ whose adjoint must be the adjoint system of $\lvert C^{h-1}\rvert$ less the $L$, and hence the system consisting of all groups of $\pi_{h-1}-2$ curves $L$. Thus splitting off the $L$ from $\lvert C^{h-1}\rvert$ lowers its genus by only one. But on the other hand the $C^{h-1}$ that break up into the $L$ and a residual curve must be connected, so the $L$ must meet the residual curves in $i\ge1$ points. Thus, since $\pi_{h-1}-1$ is the genus of these curves, we have
\[ \pi_{h-1}=(\pi_{h-1}-1)+\varrho+i-1, \]
from which (since $\varrho>0$) it follows that
\[ \varrho=1,\qquad i=1. \]

\leavevmode \Pg{234}So the residual curves of an $L$ with respect to $\lvert C^{h-1}\rvert$ meet the $L$ in a point that is necessarily fixed and common to the $L$ of our pencil, and this means that the residual curves break up into a number of curves $L$ of the same pencil.

Now, by means of the system $\lvert C^{h-1}\rvert$, we transform the surface $F$ into a double surface of order $m=r_{h-1}-1$ in a space of $m+1=r_{h-1}$ dimensions. This surface, on which the curves $L$ are represented by lines, will be a cone with a certain vertex $O$, and must have a branch curve $D$ of order
\[ 2+2\pi_{h-1}=2m+2. \]

If this $D$ is to meet the generators of the surface in at least 3 variable points (for the genus of the $L$ to be $\varrho>0$), then we must have $m=2$; for a hyperplane through $O$ meets our cone in $m$ generators, so we must have
\[ 3m\le2m+2. \]

We have thus arrived at the conclusion that the system $\lvert C^{h-1}\rvert$ gives a representation of our surface $F$ on a double quadric cone with a branch sextic; as we have already recalled, this double cone is rational (Noether).

\textit{Hypothesis II.} -- We still have to examine the second hypothesis: every irreducible linear system drawn on the surface $F$ has genus $\pi$ and degree $n$ satisfying the inequality
\[ n\le2\pi-2. \]

We take this hypothesis and will show that it leads to a contradiction. Under the assumption, we may suppose that the surface $F$ has been transformed so as to contain no exceptional curves and, if desired, to be free of singularities in a suitable space. Its hyperplane sections form a linear system $\lvert C\rvert$, whose degree we denote by $n$ and genus by $\pi$, with, as we have said,
\[ n\le2\pi-2. \]

We can then find the bigenus $P$ of $F$ by adding one to the dimension of the bicanonical system, which we get by splitting off a $C$ from the second adjoint system $\lvert C''\rvert$. As we have seen, we find that for a regular surface of surface genus $p=p_a=p_g=0$ and linear genus $p^{(1)}$, the bigenus satisfies
\[ P\ge p^{(1)}. \]

Consequently, if $P=0$, then
\[ p^{(1)}\le0. \]

\leavevmode \Pg{235}Consider then the series of successive adjoint systems $\lvert C\rvert,\ \lvert C'\rvert,\ \lvert C''\rvert,\ \ldots\ldotp$. The number of intersections $(2\pi-2-n)$ that $\lvert C\rvert$ has with the virtual canonical curves increases by $p^{(1)}-1$ on passing to the adjoint system; that is, in fact it decreases by at least one. At least one of the following two things must therefore happen:

First, the difference $n-(2\pi-2)$ formed from the characters of a system $\lvert C\rvert$ becomes positive for one of the successive adjoints, which directly contradicts our hypothesis;

or, second, the series of these adjoints is finite.

In that case, just as under Hypothesis I), we reach a last linear system composed with the rational curves of a linear pencil, or a pencil of elliptic curves that occurs as the adjoint to the hyperelliptic curves of genus 2 of a linear system that is at least $\infty^2$ and has degree 4. By the same argument as under Hypothesis I, we deduce that the surface $F$ is rational. But we do not even need to repeat that argument; we need only notice that, contrary to our Hypothesis II, we have managed to construct on $F$ a linear system of genus $\pi$ and degree $n>2\pi-2$, so that the hypothesis itself leads to a contradiction. Here we should point out that if there is on $F$ a system $\lvert L\rvert$, however reducible, containing no exceptional components, of genus $\pi$ and degree $n>2\pi-2$, then by adding a multiple of it to a regular system we can always get an irreducible linear system whose characters satisfy the same inequality. We conclude by stating the theorem: \textit{the necessary and sufficient conditions for a surface to be rational are that its arithmetic genus and bigenus vanish:}
\[ p_a=P=0, \]
where the condition $P=0$ implies a priori that $p_g=0$ as well. Thus, in other words, \textit{rational surfaces} can be characterized as ``\textit{regular surfaces of bigenus zero}''.

This theorem is due to G. \textsc{Castelnuovo}, who proved it by essentially the method we have followed here: we have only simplified some of the details.

\Opens{237}\Chapter{11}{VII}{Classification of the surfaces of linear genus $p^{(1)}=1$}{Classification of the surfaces of linear genus p⁽¹⁾=1}

\Sec{sec.VII.1}{1}{Surfaces of genus zero and bigenus 1, with a bicanonical curve of order zero.}{Surfaces of genus zero and bigenus 1, with a bicanonical curve of order zero}

We have seen (Chapter~VI, \S~2) that among regular surfaces of genus $p=0$ and bigenus $P=1$, those with a bicanonical curve of order zero are characterized, up to birational transformation, by the value of the trigenus, which for them is
\[ P_3=0, \]
or by that of the sextigenus, which is
\[ P_6=1 \]
(rather than $P_6>1$).

Now we want to look more closely at these surfaces $F$ by reducing them to a projectively defined type: the double plane with branch curve $D_8$, formed by a sextic with two tacnodes $M$ and $N$ and a double point at the intersection of their tacnodal tangents $p$ and $q$, with these two lines $p$ and $q$ added. We shall then see that this double plane can be transformed into a surface $F_6$ of the sixth order, double along the edges of a tetrahedron, which can therefore equally well be taken as the type of our family of surfaces ($p=0,\ P=1,\ P_3=0$). \NP{} Let us first recall the fundamental properties of our surfaces $F$, taking a model without exceptional curves:

1) every curve $C$ of genus $\pi$ on $F$ has degree
\[ n=2\pi-2; \]

2) the dimension of the complete linear system $\lvert C\rvert$ (virtually free of base points) is
\[ r\ge\pi-1; \]
\Pg{238}3) for every irreducible system $|C|$ of genus $\pi > 1$, we have exactly
\[ r = \pi - 1, \]
that is, the system is regular;

4) the linear system $|C|$ has as its adjoint a system $|C'|$ distinct from it and with the same characters; the relation between the two systems is reciprocal, since $|C|$ in turn is the adjoint of $|C'|$: the two systems are two different halves of the same doubled system
\[ |L| = |2C| = |2C'|; \]

5) the surface $F$ may contain \textit{elliptic curves}, that is, irreducible curves of virtual genus $\pi = 1$, and hence of degree $n = 0$. These curves may be \textit{isolated}, that is, form a regular system of dimension $r = 0$, or they may belong to a pencil (a superabundant system of dimension $r = 1$). If $|C|$ is a pencil of elliptic curves on $F$, the adjoint system $|C'|$ consists of two isolated elliptic curves $\dfrac{C}{2}$ and $\left(\dfrac{C}{2}\right)'$, adjoint to one another, whose doubles belong to the pencil. Indeed, the adjoint curve $C'$, having no variable intersections with the curves $C$ of the pencil and being distinct from a curve $C$, must consist of parts of curves $C$; on the other hand, $|2C'|$ must be equivalent to a pair of curves $C$.

Conversely, if the pencil $|C|$ contains a half-curve $\dfrac{C}{2}$, its adjoint $\left(\dfrac{C}{2}\right)'$ will also be a half-curve of the pencil, and the adjoints of $\dfrac{C}{2} + \left(\dfrac{C}{2}\right)'$ will be the curves $2\dfrac{C}{2} = C$. And so, by property~4), a pencil of elliptic curves $|C|$ can contain only one pair of double elliptic curves, formed from two halves of the pencil that are adjoint to one another;

6) a curve $\theta$ that is not a component of the elliptic curves of a pencil $|C|$ necessarily meets the curves $C$ in an even number of points. Indeed, this number is twice the number of intersections of $\theta$ with the curves $\dfrac{C}{2}$;

7) an irreducible curve $\theta$ of (virtual) genus zero, and hence of degree $-2$, on the surface $F$ cannot have an adjoint curve.

Indeed, if there were an adjoint $\theta'$, it would have to meet $\theta$ in $-2$ points and so would coincide with $\theta$; but from $\theta = \theta'$ it would follow that the genus is $p = 1$, contrary to the hypothesis.

In other words, the existence of $\theta'$ implies that $\theta$ has genus $> 0$;

\leavevmode \Pg{239}8) given a pencil of elliptic curves $|C|$ on the surface $F$, there can be no irreducible curve $\theta$ of genus zero that is bisecant to them.

Indeed, the system $C + \theta$, which would be a pencil of curves of virtual genus $\varrho = 2$, would have to admit an adjoint system $|L|$ of dimension 1 containing the composite curve $\theta + \dfrac{C}{2} + \left(\dfrac{C}{2}\right)'$; yet we can see that this curve cannot vary in a pencil. To see this, note that $\dfrac{C}{2}$ must meet a curve $L$ in just one point, since
\[ \frac{C}{2}L = \frac{C}{2}\theta + \frac{C}{2}\frac{C}{2} + \frac{C}{2}\left(\frac{C}{2}\right)' \]
and
\[ \frac{C}{2}\frac{C}{2} = 0; \]
so the curves $L$ meet $\dfrac{C}{2}$, and likewise $\left(\dfrac{C}{2}\right)'$, in a fixed point, and thus---if there are $\infty^1$ of them that do not reduce to $\theta$ itself with $C' = \dfrac{C}{2} + \left(\dfrac{C}{2}\right)'$ added---they have no intersections with the curves $C$ and so are made up of these curves $C$ and a curve $\theta'$ adjoint to $\theta$: but the existence of $\theta'$ would imply that the genus of $\theta$ is $> 0$, contrary to the hypothesis. \NP{} Let us keep propositions 1) through 8) in mind.

Let $|C|$ be an irreducible linear system of dimension $\pi - 1$, and consider the doubled system $|L|$, which has degree $4n = 8\pi - 8$, genus $4\pi - 3$, and dimension $4\pi - 4$. In the system $|L|$ there are two $\infty^{2\pi-2}$ systems, which we shall call $\Sigma$ and $\Sigma'$, the first made up of pairs of curves $C$ and the second of pairs of curves $C'$, each with index
\[ i = \frac{1}{2}\binom{2\pi - 2}{\pi - 1}. \]

Let $S_{4\pi-4}$ be the space whose points represent the elements (curves) of the system $|L|$. In it we shall have two varieties representing $\Sigma$ and $\Sigma'$, of dimension $2\pi - 2$ and order $i$, which will have $i^2$, or infinitely many, points in common. In this way we find curves $L$ that can be decomposed at once into two curves $C$ and into two curves $C'$; these curves $L$ are necessarily reducible and in general allow us to construct, within a system $|C|$ of genus $\pi > 1$, a system partially contained in it, of genus less than $\pi$.

More precisely, we shall find a curve made up of two curves $C$:
\[ C = C_1 + C_2,\qquad C = C_3 + C_4, \]
\Pg{240}split up in such a way that part of the first, together with part of the second, must give a curve $C'$, say
\[ C_1 + C_3 = C',\qquad C_2 + C_4 = C', \]
so that, since
\[ C_1 + C_3 = (C_1 + C_2)', \]
we deduce
\[ C_3 = C'_2 \]
and likewise
\[ C_4 = C'_1. \]

This implies that the curves $C_1$, $C_2$, and likewise $C_3$ and $C_4$, have genus at least one.

We distinguish two cases:

\textit{a}) of the two curves $C_1$ and $C_2$, one, say $C_1$, has genus $\pi_1 > 1$.

\textit{b}) the two curves $C_1$ and $C_2$ have genus 1.

In case \textit{a}) we can say that $C_1$ belongs to a complete linear system $|C_1|$ of dimension $\pi_1 - 1 \geq 1$. Since this system is partially contained in $|C|$, for its dimension we have $\pi_1 - 1 < \pi - 1$, and hence for its genus $\pi_1 < \pi$. \NP{} Moreover, the variable parts of the curves $C_1$ must be irreducible, and still of genus $\varrho > 1$ ($\varrho < \pi$). Indeed, suppose these parts are composed of $s$ curves $K$ of a linear pencil ($s > 1$). If the curves $K$ were of genus greater than 1, the complete $s$th multiple of $|K|$ would turn out to have dimension greater than $s$, and so would be irreducible.

Suppose instead that the genus of the curves $K$ is 1. On this assumption the groups of $sK$ are only parts of the curves $C_1$:
\[ |C_1| = \theta + |sK|. \]

And for the genus of $C_1$ to be $\pi_1 > 1$, either $\theta$ or a component $\theta_1$ of it must meet the curves $K$ at some point (a curve that does not meet the curves $K$ turns out to be part of a curve $K$ and hence to have genus at most 1). Since the number of these intersections is even, and hence at least two, adding $\theta_1$ to $|sK|$ certainly enlarges the system $|sK|$ if $\theta_1$ has genus 1, and even if $\theta_1$ has genus 0, since in that case the number of intersections with the curves $K$ must be greater than 2 (cf. proposition 8) and hence at least 4.

In conclusion, the system of curves $C_1$, or a complete system contained in it, is an irreducible linear system of genus greater than one.

Thus, repeated application of our reduction process, if we do not encounter case \textit{b}), leads us to find a linear system partially contained in $|C|$ and of genus two. \NP{}\leavevmode \Pg{241}Let us take case \textit{b}) instead, supposing, then, that among the curves of a system $|C|$ of genus $\pi$ we find a curve that breaks up into two curves of genus 1,
\[ C = C_1 + C_2. \]

Since $C_1$ and $C_2$ are curves of genus 1 and degree 0, their doubles $2C_1$ and $2C_2$ will give rise to two pencils of elliptic curves, whose variable parts we shall denote by $K_1$ and $K_2$; and, as before, it is easy to see that neither of these two pencils can have fixed parts that are not components of curves of the pencil itself. Thus the curves of the two pencils $|K_1|$ and $|K_2|$ must meet in a positive number of points if the degree of $|C_1 + C_2|$ is to be greater than zero. Now two half-curves of $K_1$ and $K_2$, say $\dfrac{K_1}{2}$ and $\dfrac{K_2}{2}$, are two isolated elliptic curves with a certain number $s$ of intersections, such that
\[ 1 \leq s \leq \pi - 1. \]

In conclusion, we may take it that, if our reduction procedure does not lead to a pencil of genus 2, we shall always end up finding two isolated elliptic curves, which we again call $C_1$ and $C_2$, with a certain number $s \leq \pi - 1$ of points in common ($s > 0$). Strictly speaking, we cannot say that these curves $C_1$ and $C_2$ have no common parts; it could happen, for example, that $C_1$ breaks up into two curves of genus zero with two points in common, $C_1 = \theta + \theta_1$, and likewise that $C_2 = \theta + \theta_2$; then $C_1$ and $C_2$ would have the component $\theta$ in common, but in deductions that rely on virtual characters it is ``as if'' the two curves $\theta + \theta_1$ and $\theta + \theta_2$ were irreducible with
\[ s = (\theta + \theta_1,\ \theta + \theta_2) \]
points in common.

The reduction procedure we have carried out, starting with an irreducible linear system on the surface $F$, leads us to construct on $F$ either a linear system $\infty^1$ $|C|$ of genus 2 or a pair of elliptic curves $C_1$ and $C_2$ with $s(\geq 1)$ points in common.

In the first case the curves $C$ must be taken to be irreducible, since their variable parts, which form a pencil, are a priori irreducible and of genus 2: if these parts were in fact curves $K$ of genus 1, $|C|$ would have a fixed part $\theta$ meeting the curves $K$ in only 2 points, which is impossible.

Thus in $|C|$ we shall find curves that break up into two isolated elliptic components $C_1$ and $C_2$ with \textit{one} point in common.

In the second case, if we have on $F$ two isolated elliptic curves $C_1$ and $C_2$ with $s > 1$ points in common, we can find on $F$ a pair of elliptic curves meeting in $s' < s$ ($s' \geq 1$) points, and hence also \Pg{242}a pair of elliptic curves with \textit{one} point in common. We prove that this further reduction is possible as follows. \NP{} If $s > 1$, the linear system $|C| = |C_1 + C_2|$ has genus $\pi = s + 1 > 2$. Thus among the pairs of curves $2C$ there will in general be $\dfrac{1}{4}\dbinom{2\pi - 2}{\pi - 1}^{2} \geq 9$ reducible curves. If these contain components of genus at least two, the procedure already described leads to a pair of elliptic curves with a number of intersections $s' < s$. If instead all the reducible curves in question consist of elliptic components, we have to argue as follows. \NP{} More precisely, we must grant that besides the pair of reducible curves that makes up
\[ C_1 + C_2 + C'_1 + C'_2, \]
there is another pair of curves broken up into elliptic components
\[ C_3 + C_4 + C'_3 + C'_4, \]
in which $C_3$ and $C_4$ are distinct from $C_1$, $C_2$, $C'_1$, and $C'_2$: the existence of $C_3 + C_4$ follows if we grant that the two varieties $\Sigma$ and $\Sigma'$ representing the pairs of curves $C$ and $C'$ have some other point in common, \textit{distinct} from the two points corresponding to the pairs
\[ C_1 + C_2 \qquad C'_1 + C'_2 \]
and
\[ C_1 + C'_2 \qquad C_2 + C'_1; \]
and indeed we shall see shortly that the pairs of isolated elliptic curves $C_1 + C_2$ and $C'_1 + C'_2$ in question cannot correspond to intersections of $\Sigma$ and $\Sigma'$ that lie infinitely near each other.

Now, since $C_3 + C_4$ is a reducible curve of the system $|C|$, different from $C_1 + C_2$ and from $C_1 + C'_2$, each of $C_3$ and $C_4$ must meet each of the two curves $C_1$ and $C_2$ at some point, for otherwise they would contain as a part either $C_1$ itself or one of the two curves $C_2$ or $C'_2$. It follows, for example, that $C_3$ must meet each of $C_1$ and $C_2$ in fewer than $s$ points; and so, as we wanted, we have found a pair of isolated elliptic curves $C_1$ and $C_3$ with $s' < s$ points in common.

We still have to justify that our system $|C|$ cannot contain two infinitely near pairs of isolated elliptic curves $C_1 + C_2$ and $C_3 + C_4$, with, say, $C_3$ infinitely near $C_1$ and $C_4$ infinitely near $C_2$. Indeed, the curves $2C_1$ and $2C_3$ would have to define a pencil of elliptic curves of which $C_1$ would turn out to be a fixed component, so that $C_1$ itself \Pg{243}would vary in a pencil of elliptic curves, whereas it was assumed to be isolated.

It follows from what precedes that our surface $F$ has a pair of isolated elliptic curves $C_1$ and $C_2$ with a point in common, so that their adjoints, $C'_1$ and $C'_2$, meet $C_2$ and $C_1$, respectively. The composite curve $C_1 + C_2 + C'_2$ therefore turns out to have genus 3 and defines a net $|K|$ of curves of that genus. The curves $K$ meet $C_2$ and $C'_2$ in just one point each, which must be fixed. Thus the curves $K$ have two simple base points, precisely at the points common to $C'_1$ and $C_2$, and to $C'_1$\Sic{144} and $C'_2$, since $C'_1$ is part of $\infty^1$ curves $K$, its residual system with respect to $|K|$ being the pencil of elliptic curves $|2C_2|$: this follows by observing that the curves $C'_1 + 2C_2$ are second adjoints of the curves $K = C_1 + C_2 + C'_2$, and hence are equivalent, belonging to the same system $|K|$.

The curves $K$ therefore turn out to be hyperelliptic, meeting in pairs in two variable points. On $C_1$ these curves $K$ then cut out the pairs of a $g^1_2$, since there is only one residual curve of $C_1$ with respect to $|K|$, namely $C_2 + C'_2$. We may add that on any curve $K$, the base points of the curves $K$ are two double points of the corresponding $g^1_2$.

With the net $|K|$ of hyperelliptic curves of genus 3, we can now represent the surface $F$ on a double plane, which will have a branch curve $D_8$ of order 8.

This $D_8$ will include two branch lines, $p$ and $q$, corresponding to the base points of $|K|$; and the point $O = pq$ will be the image of the elliptic curve $C'_1$, and hence quadruple on $D_8$, or double on the component $D_6$ left after removing the lines $p$ and $q$. The lines of the pencil with center $O$ will be, in the double plane, the images of the elliptic curves of the pencil $|2C_2| = |2C'_2|$; to $C_2$ and $C'_2$ will correspond two tacnodes of $D_6$ with tacnodal tangents $p$ and $q$, that is, two $[3,3]$ points of the branch curve $D_8$. These singularities of $D_8$ do in fact characterize it as the branch curve of a double plane of genus $p_a = p_g = 0$ and $P = 1$, with a (pure) bicanonical curve of order zero, as we can see from Chapter~V, \S~7.

We conclude, then, that \textit{regular surfaces of genus zero and bigenus $1$ with a bicanonical curve of order zero---as characterized by the value $P_3 = 0$ of the trigenus, or $P_6 = 1$ of the sextigenus---form a single family whose type is the double plane with branch curve}
\[ D_8 = D_6 + p + q, \]
\textit{made up of a sextic with two tacnodes and a double point at the intersection of their tacnodal tangents, together with those same tangents.}

\leavevmode \Pg{244}This \textit{family} of surfaces depends on 10 \textit{moduli}. Indeed, the construction of $D_6$ with 5 assigned double points\Sic{145}, and hence of $D_8$, depends on
\[ \frac{6 \cdot 9}{2} - 5 \cdot 3 = 12 \]
constants. Adding the 6 constants that come from the choice of the singular points of $D_6$, we thus have $\infty^{18}$ curves $D_8$. Of their 18 parameters we must subtract 8, corresponding to the $\infty^8$ projectively equivalent curves $D_8$, which naturally define the same surface $F$.

Consider the sextic surface $F_6$ in ordinary space that is double along the edges of a tetrahedron $T$. Since $F_6$ is a regular surface with $p = 0$, $P = 1$, $P_3 = 0$, it must admit a representation on a double plane with branch curve $D_8$ having the singularities just described. We do indeed get a representation of $F_6$ on a double plane by skew projection from a pair of opposite edges $a$ and $b$ of the tetrahedron $T$, since lines incident to $a$ and $b$ meet $F_6$ in two simple points. But in general this construction leads to a double plane with branch curve $D_{10}$, which can be brought back to our $D_8$ only by a further transformation of the plane. It helps, then, to specialize the construction by taking a plane of representation through an edge $c$ of the tetrahedron incident to $a$ and $b$. The lines of the double plane then appear as the images of the curves $K$ cut out on $F_6$ by the quadrics through $a$, $b$, $c$. These curves $K$ are hyperelliptic curves of genus 3, and among them there is a curve broken up into the neighborhoods of 3 double lines of the tetrahedron $T$: $c$, $d$, and $e$, where $d$ and $e$ are the edges of $T$ that are the further sections of $F_6$ by the planes $ca$ and $cb$. Note that the components of this reducible curve $K$, that is, the neighborhoods of the 3 double lines $c$, $d$, and $e$, are elliptic curves connected in the same way as the curves $C_1$, $C_2$, $C'_2$ we used earlier to construct the net of curves $K$ that led us to the double plane with $D_8$ as its branch curve. \NP{} This gives the simplest way to verify the conclusions that follow a priori for $F_6$ from its being a regular surface of genus $p = 0$ and bigenus $P = 1$ with a bicanonical curve of order zero.

Now note that in space there are $\infty^{13}$ sextics $F_6$ double along the edges of a given tetrahedron $T$ (we wrote down their equation in \S~11 of Chapter~III), and that there are $\infty^3$ projective transformations with fixed points at the vertices of $T$. It follows that the sextics $F_6$ depend on 10 parameters or projective invariants, just like the double planes with branch curve $D_8$ on which we have learned to represent them. That these projective invariants give just as many moduli of the surfaces $F_6$ up to birational transformation follows \Pg{245}from the fact that the system of plane sections is complete and, the surface being regular, cannot be contained in a continuous series of similar systems, although on $F$ there may indeed be a discrete series of such systems\Note{1}{s135R-1}{That such a series actually exists follows from the fact that $F_6$ has a discrete infinity of birational transformations into itself. These can be defined using the $\infty^1$ elliptic quartics $K$ cut out by the quadrics through 4 edges $a\,b\,d\,e$ of $T$ that form a skew quadrilateral. On each of these curves we get a birational transformation by adding to a point $P$ the virtual group of order zero given by the difference $G_d - G_e$ of the pairs cut out by two incident edges $d$ and $e$. Here we should note that these pairs $G_d$ and $G_e$ cannot be equivalent, nor can their multiples be equivalent, for it would follow that $d$ and $e$ themselves, or their multiples, were equivalent, which contradicts the fact that $d$ and $e$ have a point in common. Thus the transformation defined on each $K$ of our pencil, taking a point $P$ to the point $P' = P + G_d - G_e$, cannot be cyclic, and so gives an infinite series of powers that are again birational transformations of the surface into itself.}.

It follows that $F_6$ may be taken, just as well as and in place of the corresponding double plane with branch curve $D_8$, as the general type of regular surfaces of genus $p = 0$ and bigenus $P = 1$ with a bicanonical curve of order zero ($P_3 = 0$).

We can solve the problem of constructing the transformed surface $F_6$ from the double plane with branch curve $D_8$ by finding in this plane a cubic $K_3$ through the 5 double points of $D_6$ that is tangent to $D_6$ at 4 points and is the image of a reducible elliptic curve on the surface $F$ represented by our double plane. We can prove that among the cubics $K_3$ adjoint and quadritangent to $D_6$ there really are images of reducible curves by using Comessatti's criterion, which we have referred to several times already. We have to prove that there is a cubic $K_3$ quadritangent to $D_6$ whose points of contact lie on another cubic that is also adjoint to $D_6$. To do this we start with an arbitrary cubic $K_3$ and choose on it two points $P$ and $Q$ having the same tangential point $O$; then we choose a group of 4 points $A_1A_2A_3A_4$ cut out on $K_3$ by another cubic $K'_3$ passing through $O$ and tangent to our $K_3$ at $P$ and $Q$. We can then check that there are $\infty^5$ curves $D_6$ of the sixth order that pass doubly through $O$, have two tacnodes at $P$ and $Q$ with respective tacnodal tangents $p = PO$ and $q = QO$, and are tangent to $K_3$ at $A_1$, $A_2$, $A_3$, $A_4$. As we vary $K_3$ and the points we chose on it for the preceding construction, $D_6$ varies through the complete system of sextics with two tacnodes and a double point at the intersection of their tacnodal tangents $p = PO$ and $q = QO\Sic{146}$. It follows that, given such a $D_6$ in advance, there are adjoint cubics $K_3$ quadritangent to it \Pg{246}that are images of two distinct elliptic curves on the surface $F$.

This done, consider on $F$ the curves of genus 2 whose images are the lines through one of the two tacnodes of $D_6$, say through $P$, which we may suppose distinct from $O$. Adding to these curves of genus two a bisecant elliptic curve corresponding to our $K_3$ defines a linear system $\infty^3$ of genus 4 and degree 6, which leads to a representation of $F$ on the sextic $F_6$ double along the edges of a tetrahedron. The images of the plane sections of this $F_6$ will be, in the double plane, $\infty^3$ curves $K_6$ of the sixth order, sharing with $D_6$ the double points $O$, $P$, $Q$ and the double points $P'$, $Q'$ infinitely near the last two of these; they have in addition a variable double point and are tangent to $D_6$ at 8 points. \NP{} The meaning of the construction carried out in the double plane can also be expressed by saying that on the surface $F$, which we found to contain a simple quadrilateral of isolated elliptic curves, $C_1+C_2+C'_1+C'_2$, there are two more isolated elliptic curves, $C_3$ and $C'_3$ (corresponding to the $K_3$ named above), incident to the sides of the quadrilateral. Three elliptic curves meeting pairwise, like $C_1$, $C_2$, and $C_3$, form a curve of genus 4 belonging to a linear system $\infty^3$, which leads to a transformation of $F$ into an $F_6$ on which these curves have as their images three double lines, the sides of a trilateral, and their adjoints, $C'_1 C'_2 C'_3$, likewise give three double lines, edges of a tetrahedron that includes the trilateral, passing through the vertex opposite the face it bounds.

To sum up our result, we shall state the theorem\Note{1}{s136L-1}{F. \textsc{Enriques}, \textit{\Lang{italian}{Sopra le superficie algebriche di bigenere uno.}} Memorie Soc. It. delle Scienze, detta dei XL, 1906.}:

\textit{Regular surfaces of genus $p=0$ with $P=1$ and a bicanonical curve of order zero---as characterized by the value $P_3=0$ of the trigenus (or $P_6=1$ of the sextigenus)---can be transformed into sextics $F_6$ double along the edges of a tetrahedron.}

\textit{Remark.} -- It is useful to look at a few notable special cases of the sextic $F_6$. \NP{} First of all, the 4 planes of the tetrahedron whose edges are double lines of $F_6$ may happen to pass through one point. The tetrahedron then reduces to a polyhedral angle, whose vertex becomes a quadruple point of $F_6$. This case was noted by \textsc{Castelnuovo}. Projecting from the quadruple point represents $F_6$ on a double plane with branch curve $D_{10}$, which a quadratic transformation brings back to the $D_8$ whose type was defined above.

\leavevmode \Pg{247}Another possible degeneration of the tetrahedron can be pictured by letting two opposite edges become infinitely near skew lines, while at the same time the pairs of faces through these lines also come to coincide. We thus get an $F_6$ with a triple line and a double line infinitely near it and skew to it, as well as two other double lines skew to one another and incident to the triple line. This $F_6$ corresponds to a double plane with branch curve $D_8=p+q+D_6$, where one of the tacnodes of $D_6$ is infinitely near the double point $O$.

\Sec{sec.VII.2}{2}{The surfaces with all genera equal to 1.}{The surfaces with all genera equal to 1}

We have seen that regular surfaces of genus $p=1$ with a canonical curve of order zero are distinguished from others likewise having linear genus $p^{(1)}=1$ by having bigenus $P=1$ rather than $P>1$. All the further plurigenera of the surface also turn out to be $P_i=1$.

If we take as our model a surface $F$ without exceptional curves, every linear system $|C|$ of genus $\pi$ without base points on it has degree $n=2\pi-2$ and is its own adjoint, so that for an irreducible $|C|$ the characteristic series is the canonical series.

\textit{On the surface $F$ $(p=P=1)$, a curve of virtual genus $\pi\geq0$, whether irreducible or reducible so long as it is connected, belongs to a complete linear system of dimension $r=\pi$} (cf.~Chapter~IV, \S~17).

A disconnected curve, by contrast, belongs in general to a linear system of dimension greater than its genus $\pi$; in particular: \textit{groups of $s$ $(>1)$ elliptic curves of a pencil on $F$ belong to a (reducible) linear system of genus 1 and dimension $s$.} Linear systems with a curve $\theta$ of genus zero as a fixed part are also superabundant.

Note also that if we add to a linear system $|C|$ without fixed parts on $F$ a fixed curve $\theta$ meeting the variable components of the curves $C$ in more than one point, the linear system in general grows larger. The only case in which it does not grow larger is when we add to the groups of $s$ elliptic curves of a pencil a curve of genus zero unisecant to those curves.

To classify our surfaces of genus 1 $(p=P=1)$, we shall consider, on a given $F$, the irreducible linear systems of least genus $\pi>1$ that it contains. We may suppose first that the genus of this minimal system $|C|$ is $\pi=2$, and then that it is $\pi=3$, $\pi=4$, \ldots.

The hypothesis $\pi=2$ implies that the degree of the system is $n=2$ and its dimension $r=2$, so that $F$ will be represented on a \Pg{248}double plane with sextic branch curve $D_6$. And in fact the double plane with branch curve $D_6$ has genus
\[ p=p_a=p_g=1 \]
and bigenus $P=1$, since on it there is only one canonical curve of order zero.

For $\pi=3$ we are led to the general surface $F_4$ of the fourth order, which does indeed have genus $p=1$ and has a canonical curve of order zero.

For $\pi=4$ we shall be led to consider a surface $F_6$ in $S_4$ such as arises as the complete intersection of a quadric $Q_2$ and a cubic variety $V_3$. Indeed, the $\infty^{14}$ quadrics in $S_4$ cut out on $F_6$ the doubled system of hyperplane sections, which has genus
\[ 4+4+6-1=13 \]
and hence also dimension 13; thus there is a quadric $Q_2$ containing $F_6$. We prove similarly that there are $\infty^5$ irreducible cubic varieties $V_3$ through $F_6$, so that $F_6$ is defined as the complete intersection of a $Q_2$ and a $V_3$. On the other hand, it is clear that the intersection surface so defined has canonical curves as its hyperplane sections, whose linear system is therefore an $\infty^4$ system of genus 4, its own adjoint, from which it follows that
\[ p=p_a=p_g=1,\qquad P=1. \]

For $\pi=5$ we are led to a surface $F_8$ of order 8 in $S_5$, which is easily seen to be the base surface of a net of quadrics.

It is easy to carry further the series of surfaces of genus 1 that we have constructed for the first values of $\pi$, for example by considering intersections of quadrics with rational three-dimensional varieties with elliptic curve sections. But without lingering over these examples, let us answer the general question that arises here:

\textit{Regular surfaces of genus $p=1$ and bigenus $P=1$} (surfaces with a canonical curve of order zero) \textit{can be classified by the least value of the genus $\pi$ $(>1)$ of the irreducible curves they contain, and so fall into infinitely many families whose types are surfaces $F_n$ of order $n=2\pi-2$, with canonical sections of genus $\pi$, lying in the space $S_\pi$.}

\textit{There are families of surfaces $F_n$ for every value $\pi=2,\,3,\,4,\,5,\,\ldots\ldotp$, each family depending on exactly 19 projective invariants that express as many moduli up to birational transformation. Surfaces corresponding to different values of $n$ or of $\pi$ are in general not birationally equivalent.}

\leavevmode \Pg{249}To see that surfaces $F_n$ actually exist for every integer value of $\pi$, or every even value of $n=2\pi-2$, observe that there are at least $\infty^{18}$ special surfaces $F_n$ that are obtained by projecting an $F_{n+2}$ with a double point. To prove this, we need only observe that among the $\infty^{19}$ surfaces $F_n$ there are $\infty^{18}$ special surfaces $F_n$ containing a conic. For now let us justify this claim with a simple count of constants: a priori, the existence of a hyperplane quadritangent to $F_n$ will impose $x-\pi+4$ conditions, if the existence of one such hyperplane entails the existence of $\infty^x$ similar hyperplanes. But if the section by a hyperplane quadritangent to $F_n$ breaks up into a conic and a residual curve of order $n-2$ (which must have 4 points in common with the conic), the existence of this hyperplane will entail that of an $\infty^{\pi-3}$ system of similar hyperplanes, namely the hyperplanes through the plane of the conic, and so we shall have $x=\pi-3$. Thus, since $x-\pi+4=1$, in general there will be no hyperplanes quadritangent to $F_n$ that meet the surface in a reducible curve of which a conic is a part, and the surfaces for which such hyperplanes exist, that is, the surfaces $F_n$ containing a conic, will have to satisfy one condition.

Now, starting from an $F_n$ containing a conic $C$, consider on it the sum of $C$ and the system of hyperplane sections. This will be a system of genus $\pi+1$ and dimension $\pi+1$, for which $C$ is a fundamental curve; the system therefore gives an $F_{n+2}$ in $S_{\pi+1}$ with canonical curve sections and a double point $O$ corresponding to $C$. Projection from $O$ takes this surface to the $F_n$ we started with, or to a surface projectively equivalent to it\Note{1}{s137R-1}{As we can see, the preceding argument is suggested by the attempt to construct the surfaces $F_n$ with $n=2\pi-2$ inductively (passing from $\pi$ to $\pi+1$) by means of \textsc{Chisini}'s procedure for constructing multiple planes (cf.~V, 10). But the delicate question that arises along that route (in choosing a suitable conic sextitangent to the branch curve) is settled here by using the \textsc{Riemann--Roch} theorem for surfaces with genera equal to one.}.

But the family of surfaces $F_{n+2}$ with a double point, depending on only 18 absolute invariants, will be contained in a family of surfaces $F_{n+2}$ depending on 19 invariants, and hence in general without double points.

Indeed, the existence of this more general family of surfaces $F_n$, that is, the corresponding count of moduli, can be justified (as in \S~11 of Chapter~V) by representing the surface itself on an $n$-fold plane and calculating the dimension of the system of curves (with a given number of nodes and cusps) defined by the branch curve $C$. Here, since we are dealing with an $F_n$ with a double point, $C$ will have a double point to be \Pg{250}taken as virtually nonexistent, which we can see a priori must disappear for the most general curve of the system just described.

Still, our assertions raise some delicate doubts on closer examination. We need to prove that:

1) the surfaces $F_n$ that (according to \S~11 of Chapter~V) have at least 19 moduli have 19 moduli and no more; \NP{} 2) the surfaces $F_n$ (or the surfaces $F_{n+2}$) containing a conic in fact have 18 moduli and no more, that is, the condition for containing a conic is not identically satisfied by the most general $F_n$ in its family.

These two assertions can be justified by counting the projective invariants of a rational surface with canonical curve sections of genus $\pi$ and a triple point, lying in the space $S_\pi$. Such surfaces can be represented on the plane by a linear system $\infty^\pi$ of genus $\pi$ and degree $2\pi-2$, having a fundamental cubic on which 12 base points of the system must lie, forming a $G_{12}$\Note{1}{s138L-1}{The theorem to which we appeal here is found in P. \textsc{Du Val}, \textit{On rational surfaces whose prime sections are canonical curves.} (Proc. of the Math. Society of London, 1932). It is also virtually established in the account of \textsc{Enriques--Conforto}, \textit{Le superficie razionali}, Book~I, \S~41, p.~184 and \S~46, p.~220. In the latter place (cf. also \S~46, p.~223) it is proved that one can transform a linear system $|C|$ so that it has no fundamental curves splitting off from the adjoint system, or transform it into a linear system consisting of curves of some order $n$ with two base points of multiplicities $r$ and $s$, with $n=r+s$; or again into a linear system of curves of some order $n$, with an $(n-r)$-fold base point and other $r$-fold base points infinitely near it in distinct directions. In these last two cases the system $|C|$, assumed to have genus $\pi$, has degree $n>2\pi-2$; thus the systems $|C|$ with canonical characteristic series all come under the statement on p.~184.}. There are thus exactly 12 absolute invariants, corresponding to the 11 independent points of the $G_{12}$ and the absolute invariant of the cubic. Since imposing a triple point on a surface $F_n$ entails 7 conditions\Sic{149} (and no more), we deduce that the surfaces $F_n$ in $S_\pi$ cannot form a family depending on more than 19 moduli. The same consideration shows that the general surfaces $F_{n+2}$, depending on 19 invariants, cannot have a double point, since requiring this point to become triple subjects the surface to 6 conditions and no more. It follows also that the surfaces $F_n$ containing a conic, since they arise by projecting an $F_{n+2}$ with a double point, depend on 18, not 19, moduli. \NP{} It remains to justify the assertion that the surfaces $F_n$ $(n=2\pi-2)$ corresponding to different values of $\pi$ $(>1)$ are in general not birationally equivalent. This can be done inductively by a simple \Pg{251}count of constants, like the one we used above to show that an $F_n$ does not in general contain a conic. Indeed, a similar count shows that ``\textit{on a surface $F_n$ in $S_\pi$} (corresponding to the least value $\pi$ of the genus of the curves on it) \textit{there are in general no linear systems of curves other than the system of hyperplane sections and its multiples}''. \NP{} First we ask whether among the $\infty^\pi$ hyperplanes of $S_\pi$ there can be hyperplanes $m$-tangent to $F_n$ whose sections with $F_n$ break up into two curves of genera $\pi_1$ and $\pi_2$ with $m$ points in common: $\pi=\pi_1+\pi_2+m-1$. If there is one such hyperplane, there are $\infty^x$ of them, with $x=\pi_1+\pi_2$; so the number of parameters on which the hyperplanes we seek depend will be $\pi-m-x=-1$: that is, surfaces $F_n$ having such reducible curves are subject to one condition. Similarly, we see that the section of an $F_n$ by a hypersurface of any given order cannot in general break up except into two curves that are themselves complete intersections of two hypersurfaces. In this last case the count of constants again gives a condition to be satisfied by the surface $F_n$, but it is obvious that this condition here follows from the fact that $F_n$ contains the system of hyperplane sections, and so is identically satisfied.

Now we must point out that, as we said above (when dealing with the surfaces $F_n$ that contain a conic), the result of our count of constants leaves a doubt unresolved, the very doubt that already undermines Noether's proof that a surface of the fourth order in ordinary space in general contains only curves that are complete intersections.

Nevertheless, we can establish the result, rigorously and quite simply, by the principle of continuity, letting an $F_n$ degenerate to the limiting case of a rational surface with a triple point. We shall confine ourselves to a brief indication of how this proof can be carried out in the elementary case of Noether's theorem on surfaces of the fourth order: extending the argument to the surfaces $F_n$ of genus one presents no difficulty.

Here, then, we vary a quartic surface $F_4$ continuously until it becomes a general monoid $\Phi_4$ with a triple point $O$. The monoid, which contains 12 lines $a_1a_2a_3\ldots\ldotp a_{12}$ through $O$, can be represented on the plane by projection from $O$, using a linear system of curves $C_4$ of the fourth order through the 12 base points $A_1 A_2\ldots\ldotp A_{12}$, the traces of the lines $a_i$. These points lie on a fundamental cubic $C_3$ of genus one.

The proof we propose to give is meant to show that as $F_4$ tends continuously to the general monoid $\Phi_4$, a complete irreducible linear system of curves $C$ drawn on \Pg{252}$F_4$ reduces in the limit to a linear system of curves $\overline{C}$ that are complete intersections of $\Phi_4$ with surfaces of some order $d$ not containing its triple point $O$. Let $\pi$ then denote the genus of the curves $\overline{C}$, and hence also of the curves $C$, so that $2\pi-2$ is the degree and $\pi$ the dimension of $|C|$. It will follow that the curves $C$ on $F_4$ must have $2\pi-2$ points in common with the intersections with surfaces $F_d$ of order $d$, which likewise have genus $\pi$ and degree $2\pi-2$; since a curve $C$ cannot contain a series $g_{2\pi-2}$ of dimension $\pi$, we deduce that the system $|C|$ on $F_4$ coincides with the linear system of complete intersections with the surfaces $F_d$.

To carry out the proof just outlined, note that when $F_4$ reduces continuously to $\Phi_4$, a priori a system $|C|$ of genus $\pi$ and degree $2\pi-2$ belonging to $F_4$ will reduce to a system $\infty^\pi$ of \textit{connected} limit curves formed by intersecting $\Phi_4$ with surfaces passing through $O$ a certain number of times, with the lines $a_i$ added, counted $h_i$ times each $(h_i\geq0)$, and the neighborhood of $O$ counted $s$ $(\geq0)$ times. Thus the images of those curves in the plane representing $\Phi_4$ will be, a priori, curves of a certain order $n$ belonging to a complete linear system
\[ |C_n|=C_m(A_1^{r_1} A_2^{r_2}\ldots A_{12}^{r_{12}})+sC_3+\Sigma h_iA_i, \]
where the curves $C_m$ (of order $m\leq n$) belong to an irreducible linear system $\infty^\pi$. And since the curves $C_n\Sic{151}$ have genus $\pi$ and degree $2\pi-2$, we shall have
\[ \begin{aligned} n^2-\Sigma(r_i+s-h_i)^2&=2\pi-2\\ n(n-3)-\Sigma(r_i+s-h_i)(r_i+s-h_i-1)&=2\pi-2 \end{aligned} \]
and hence
\[ 3n=\Sigma(r_i+s-h_i): \]

This means that for the system $|C_n|$ the cubic $C_3$ is \textit{virtually fundamental}, that is, it has zero intersections with the curves $C_n$.

We should begin by discussing the hypothesis:

1) the cubic $C_3$ is actually fundamental for the complete system $|C_m|$ as well, that is,
\[ |C_n|=|C_m|,\qquad s=0,\qquad h_i=0. \]

On this hypothesis it is easy to prove that $|C_n|$ is a multiple of the system $C_4$ $(A_1A_2\ldots\ldotp A_{12})$ and hence that the corresponding system on $\Phi_4$ consists of the complete intersections of this monoid with surfaces $F_d$ of order $d=\dfrac{n}{4}$.

Indeed, if we denote by $G$ the group cut out on the elliptic cubic \Pg{253}$C_3$ by a line, we have on the cubic the following equivalences:
\[ \begin{aligned} \Sigma r_iA_i&\equiv nG\\ \Sigma A_i&\equiv4G; \end{aligned} \]
multiplying the second relation by $r_1$ and subtracting the first gives
\[ \mathop{\Sigma}\limits_{i=2}^{i=12}(r_i-r_1)A_i\equiv(n-4r_1)G\,; \]
but since the group of 11 points $A_2A_3\ldots\ldotp A_{12}$ is chosen arbitrarily, this last relation can hold only if $n=4r_1$ and
\[ r_1=r_2=\ldots\ldotp=r_{12}=r, \]
so that the curves $C_n$ are curves of order $4r$ belonging to the system $|rC_4|$. \Qed{Q.E.D.}

If instead hypothesis~1) is not satisfied, there are two possibilities to rule out.

2) First, that the curves $C_n$ include not $C_3$ but only the neighborhood of some point $A_i$:
\[ s=0,\qquad h_i>0. \]

Now if $C_3$ is fundamental for $|C_m|$, this irreducible linear system is a multiple of $C$ by some number $r=r_1=r_2=\ldots\ldotp=r_{12}$, and---if it is not to grow larger when we add to it the neighborhoods of the points $A_i$---there must be only one point added, for example $A_1$, and it must have multiplicity 1 on $C_m$, so $r=1$. But it is obvious that a curve $C$ through the 12 points $A$, with one of these points added, cannot occur as the limit of a curve drawn on $F_4$ when this surface reduces to the monoid $\Phi_4$. \NP{} If instead we suppose that $C_3$ is not fundamental for $|C_m|$, this linear system is regular (and not superabundant), and so it always grows larger if we add the neighborhood of any point $A_i$. This contradicts the hypothesis that $|C_n|$ is complete.

3) Finally, we should discuss the hypothesis that the cubic $C_3$ occurs a certain number $s>0$ of times as a fixed part of the curves $C_n$. In this case $|C_m|$, for which $C_3$ is not a fundamental curve, is regular, and so it grows larger if we add the neighborhood of a point $A_i$ that is not one of its base points. Thus among the points making up the sum $\Sigma h_iA_i$ there can occur only a certain number $t$ of points $A_i$, each counted $h_i\leq s$ times. Letting $l=C_mC_3$ be the number of variable intersections of a curve $C_m$ \Pg{254}with the cubic $C_3$, we now have
\[ l+ts-3s\geq0. \]

We are thus led to distinguish two a priori possible cases: either $l+t\geq4$, in which case the inequality implies that the linear system $C_m+C_3+\Sigma A_i$ grows larger; or $l+t<4$, which implies $s\leq1$. In the latter case the dimension of $|C_m|$ would be one less than the genus of $|C_n|$: so $|C_n|$ could not be the limit system of a linear system on $F_4$ whose dimension equals its genus.

With hypotheses~2) and 3) thus excluded, only hypothesis~1) remains. As we said, it follows from it that the curves on a general $F$ are only its complete intersections with other surfaces of order $d=1,\,2,\,\ldots$.

\textit{Remark.} -- As we said, the preceding argument extends to surfaces $F$ of genus 1. What we can then see, however, is not that all curves on a general $F$ with 19 moduli are its intersections with hypersurfaces, but that all these curves, and in particular the hyperplane sections of $F$, when they are not the irreducible curves of least genus on $F$, form systems that are multiples of one and the same system of curves of genus $\varrho$ and degree $\nu$; we therefore have
\[ n=s\nu=2\pi-2=s(2\varrho-2). \]

Conversely, going back from a rational surface with a triple point to a surface of genus one with canonical hyperplane sections, we can see (at least inductively) that when
\[ n=s\nu\qquad \text{and}\qquad 2\pi-2=s(2\varrho-2), \]
there are at least two families of surfaces $F_n$ of genus 1: an $s$-fold multiple surface and a simple surface, both depending on 19 moduli and not birationally equivalent to one another.

\Sec{sec.VII.3}{3}{Historical note.}{Historical note}

The first examples of surfaces $F_n$ of genus 1 with the same number of moduli as surfaces of the fourth order, and not birationally equivalent to them, were given by \textsc{Castelnuovo}\Note{1}{s140L-1}{Cf.~F. \textsc{Enriques}, \textit{Ricerche ecc.}, III, 6.} (1893). In 1896, \textsc{Enriques}\Note{2}{s140L-2}{F. \textsc{Enriques}, \textit{\Lang{italian}{Sui piani doppi di genere uno.}} Memorie della Soc. It. d. Scienze (detta dei XL), 1896.} characterized, from the point of view of birational transformations, the family of these regular surfaces of genus 1 with a \Pg{255}canonical curve of order zero by the value $P=1$ of the bigenus. Later \textsc{Enriques}\Note{1}{s140R-1}{F. \textsc{Enriques}, \textit{\Lang{italian}{Le superficie di genere uno}}, Rendic. Acc. di Bologna, 1908.} and \textsc{Severi}\Note{2}{s140R-2}{F. \textsc{Severi}, \textit{\Lang{italian}{Le superficie algebriche con curva canonica d'ordine zero.}} Atti Ist. Veneto (vol.~LXV, 2), 1909.}, independently of one another, succeeded in proving that there are families of surfaces $F_n$ in $S_\pi$, of even order $n=2\pi-2$, for every value of $\pi$. They both took as their starting point the count of moduli made by \textsc{Enriques} (1908, cf.~Chapter~V, \S~11). Since the surfaces $F_n$ depend on 19 moduli (at least), for \textsc{Enriques} the existence of a family of surfaces $F_n$ with that many moduli follows from the fact that there are special hyperelliptic surfaces $F_n$ with 3 moduli and 16 double points. From this it is also argued that the number of moduli of the surfaces $F_n$ must be 19 and no higher; this requires proving that having 16 double points characterizes the hyperelliptic surfaces $F_n$, as is known to be the case for $n=4$ (Kummer surfaces).

\textsc{Severi} establishes by algebraic-geometric means that the surfaces $F_n$ $(n=2\pi-2)$ exist for any value of $\pi$, by constructing special surfaces $F_n$ with 4 double points that arise as transforms of quartics $F_4$ having 4 curves of (effective and virtual) genus zero, with no points in common. Assuming that having such curves imposes 4 independent conditions on the surfaces $F_4$ (which implies Noether's theorem that ``the curves on a general $F_4$ are complete intersections'' and something more), he deduces that the general surfaces $F_n$ cannot have more than 19 moduli, and so depend on exactly 19 moduli.

Here we should point out that the surfaces $F_n$ can be constructed starting from quartics or other special surfaces with genera equal to one, in many different ways that nevertheless require some care, as indicated in the ``Lezioni'' of Enriques--Campedelli (p.~311). For example, to get surfaces $F_n$ with $n=2\pi-2$, where $\pi$ is of the form $\pi=2+3s$, we can start with a double plane whose sextic branch curve is the envelope of an $\infty^1$ series of cubics: we need only add to the curves $C$, the curves of genus two that are the images of the lines of the plane, $s$ elliptic curves $K$ that are the images of these cubics, thus constructing the system $C+sK$, which has precisely genus $\pi=2+3s$\Note{3}{s140R-3}{If $\pi$ has the form $\pi=3+3s$, we proceed similarly, starting from an $F_4$ containing a line; and if $\pi=4+3s$, we start instead from a special $F_6$ containing a plane cubic.}.

Since we start from special surfaces with exactly 18 moduli, and since all the surfaces $F_n$ containing a plane cubic, and hence subject to \textit{one} condition (and no more), correspond to them, we deduce that the surfaces $F_n$ depend on exactly 19 moduli, and no more.

\leavevmode \Pg{256}Meanwhile the questions under discussion have been cleared up by \textsc{A. Franchetta}\Note{1}{s141L-1}{\textsc{A. Franchetta}, ``\textit{\Lang{italian}{Sulle superficie regolari di genere uno con curva canonica d'ordine zero}}''. Istituto Lombardo, 1942.}, in the way we have set out in the text. In trying to connect the proof that the infinite series of surfaces $F_n$ exists with Chisini's existence theorem, the author is led to give the proof its simplest form, passing from the special surfaces $F_n$ containing a conic to the surfaces $F_{n+2}$. \textsc{Franchetta} then proves that the surfaces $F_n$ (for a given value of $n$) cannot depend on more than 19 moduli, by appealing to the rational surfaces $F_n$ with a triple point: just as we saw above.

That the surfaces $F_n$ corresponding to different values of $n$ are in general not birationally equivalent depends, as we said, on the theorem that ``on a general $F_n$ there are no curves other than complete intersections with hypersurfaces''. It is easy to see why the theorem should hold from Noether's theorem on the quartics $F_4$ and the count of constants on which it is based. But that does not yet give a rigorous proof. \textsc{Enriques} and \textsc{Severi} thought that such a proof could be given (for $n\geq 4$) by letting a general $F_n$ reduce continuously to a hyperelliptic $F_n$ with generic moduli, using the property, established by transcendental methods\Note{2}{s141L-2}{\textsc{Enriques} and \textsc{Severi}, \textit{\Lang{french}{Mémoire sur les surfaces hyperelliptiques.}} Acta Math., vol.~XXXII, no.~27.}, that on these surfaces there are no curves other than complete intersections with hypersurfaces and curves of contact with tangent hypersurfaces. And \textsc{Severi} carried out this plan elegantly (a small gap remains in his argument, and is easily filled). The algebraic-geometric proof given here, which reduces the problem to the limiting case of rational surfaces $F_n$ with a triple point, is due to \textsc{A. Franchetta}, in his note already cited.

Here we shall give some bibliographic references for the various proofs of Noether's theorem on surfaces of the fourth order and on general surfaces of higher order.

\textsc{M. Noether}, ``\Lang{ngerman}{Zur Grundlegung der algebraischen Raumcurven}''. Abhandlungen der Akademie der Wissenschaften, Berlin, 1883.

\textsc{K. Rohn}, ``\Lang{ngerman}{Die Raumcurven auf den Flaechen vierter Ordnung}''. Berichten der koenigl. Saechs. Gesellschaft der Wissenschaften, Leipzig, 1897. \NP{} \textsc{F. Severi}, ``\Lang{italian}{Le superficie algebriche con curva canonica d'ordine zero}''. Atti Ist. Veneto (LXV, 2), 1909.

\textsc{G. Fano}, ``\Lang{italian}{Sulle varietà algebriche che sono intersezioni complete di più forme}''. R. Acc. di Torino, vol.~XLIV, 1909.

\leavevmode \Pg{257}\textsc{S. Lefschetz}, ``On certain numerical Invariants of algebraic Varieties''. (Trans. of Am. Math. Society, vol.~22, 1921); ``Concerning Noether's theorem on curves traced on non singular surfaces''. Bull. Am. Math. Society, vol.~29, 1923. \NP{} \textsc{A. Franchetta}, ``\Lang{italian}{Sulle superficie regolari di genere uno con curva canonica d'ordine zero}''. Istituto lombardo, June 18, 1942.

\textsc{B. D'Orgeval}, ``\Lang{french}{Sur les surfaces algébriques dont tous les genres sont 1}''. Gauthier-Villars, Paris, 1945.

For anyone pursuing a complete classification of surfaces with all genera equal to 1, a new question now arises: do the surfaces $F_n$ with $n=2\pi-2$ and canonical curve sections in an $S_\pi$ form a single family in that space, or several different families, each depending on 19 absolute invariants or moduli? On this point, in keeping with the final remark of the preceding section, we can note that already in the space $S_5$ there are 2 types of $F_8$, namely the simple surface $F_8$ that is the intersection of three quadrics and the double Veronese surface $F_4$, with branch curve of order 12, which is the transform of a double plane with sextic branch curve. Similarly, in the space $S_9$ we find two types of $F_{16}$ that are not birationally equivalent, one of which is derived from a surface of the fourth order in $S_3$. This leads us to see in $S_6$ two types of special $F_{10}$ with a double point, which project from this point onto the $F_8$ and the double $F_4$ mentioned above, respectively. But \textsc{P. du Val}\Note{1}{s141R-1}{\textsc{P. du Val}, \textit{\Lang{italian}{Superficie di genere uno che non sono base per un sistema di quadriche}} and \textit{\Lang{italian}{Osservazioni sulle superficie di genere uno che non sono base per un sistema di quadriche.}} Rend. R. Acc. dei Lincei, February--March, 1932.} has shown that these two surfaces $F_{10}$ belong to the same family of general surfaces $F_{10}$ without double points; and this agrees with the general result established by \textsc{B. d'Orgeval} in the volume already cited, where he proved that the surfaces with canonical curve sections in $S_\pi$ form a single family.

\Sec{sec.VII.4}{4}{Surfaces of linear genus $p^{(1)}=1$ with $P>1$.}{Surfaces of linear genus p⁽¹⁾=1 with P>1}

Suppose we have a surface $F$ of (absolute) linear genus $p^{(1)}=1$ and surface genus $p>1$. Its $\infty^{p-1}$ canonical curves $K$ must form a linear system of elliptic curves of degree $p^{(1)}-1=0$, which will therefore be composed with the elliptic curves of a pencil (without base points). The same can be said of the bicanonical or $i$-canonical curves of $F$, which must form a linear system of genus
\[ \frac{i(i+1)}{2}(p^{(1)}-1)+1=1 \]
\Pg{258}and degree
\[ i^2(p^{(1)}-1)=0. \]

Thus: \textit{the canonical or pluricanonical curves of a surface of linear genus $p^{(1)}=1$ are in general reducible, being made up of elliptic curves of a pencil.}

The existence of a pencil of elliptic curves, and of a linear pencil for regular surfaces, thus follows from $p^{(1)}=1$ whenever the genus of the surface is $p>1$ or for one of its plurigenera $P_i$ we have
\[ P_i>1. \]

But this inequality will always hold for regular nonrational surfaces that have some canonical or bicanonical curve of order greater than zero, since under that hypothesis we saw (Chapter~VI, \S~2) that for $p\geq1\Sic{154}$ we have
\[ P\geq 2, \]
and for $p=0$ we have
\[ P\geq 1,\qquad P_6\geq 2. \]

Since, on the other hand, we also found that surfaces for which $p=0$ and $P=1$, with a bicanonical curve of order zero ($P_6=1$), always have linear pencils of elliptic curves, we can say that:

\textit{Regular (nonrational) surfaces of (absolute) linear genus $p^{(1)}=1$ have a linear pencil of elliptic curves, except for those with all genera equal to $1$} (surfaces $F_n$ with $n=2\pi-2$, with canonical sections in $S_\pi$, characterized by $p=P=1$). \NP{} To classify the surfaces $F$ of linear genus $p^{(1)}=1$, with $P>1$, containing a linear pencil of elliptic curves $C$, we should first note that they have \textit{two invariant characters} that can take \textit{arbitrary integer values}, namely:

1) the genus $p$ ($=p_a$), which is determined by the number $S$ of curves $C$ of the pencil with a double point, since the Zeuthen--Segre invariant is $I=S-4=12p+8\ (=12p_a-p^{(1)}+9)$,

2) and the \textit{determinant} $d$, defined as the least number of points that can be determined rationally on a curve $C$, as a function of the parameter on which $C$ itself depends.

To understand what this last character means, recall that in general on an elliptic curve $C$ of order $n$, in the plane or in any space $S_r$, one cannot construct \textit{rationally} (as a function of the coefficients of its equation) any series other than multiples of the $g_n$ cut out by the lines of the plane or the hyperplanes of $S_r$. And so it is in general impossible to lower the order \Pg{259}$n$ of a variable elliptic curve $C$ by operating rationally on the parameters on which its variation depends\Note{1}{s142R-1}{Cf.~\textsc{F. Enriques}, \textit{\Lang{italian}{Sulle superficie algebriche con un fascio di curve ellittiche.}} Rendic. Acc. Lincei, 1912. In this note the deduction in no.~3 is undermined by an error in calculation. Cf. also \textsc{Enriques--Chisini}, \textit{Lezioni}, vol.~III, p.~345.}.

Thus an $\infty^1$ series of elliptic curves $C$ of order $n$ taken in space will in general form a surface $F$ carrying a pencil of curves $C$, and the surface cannot be transformed so as to lower the order of the curves $C$.

We can now say this: surfaces $F$ with a pencil of elliptic curves $C$ of \textit{determinant} $d>1$ can be transformed so that the curves $C$ become \textit{curves of order} $d$, and hence---if the surfaces are regular---into surfaces $F_m$ of some order $m$ in ordinary space with an $(m-d)$-fold line (for $d=2$, into double planes); and there is no transformation of these that lowers the order of the curves $C$.

To justify this claim, note that---by the definition---$F$ will contain a curve $L$ that is $d$-secant to the curves $C$, and no other curves that meet the curves $C$ in fewer points. Now adding a curve $C$ to $L$ increases its degree by $2d$ and its genus by $d$, so the dimension of $|L+C|$ given by the Riemann--Roch theorem will exceed that of $|L|$ by $d>1$\Sic{155}, and so the curves $L+C$, $L+2C$, $\Dots\ L+sC$, will be contained in larger irreducible linear systems $d$-secant to the curves $C$. For $d=2$ we get a double plane with a certain branch curve $D_{2n}$, on which the curves $C$ are represented by the lines through a $(2n-4)$-fold point of $D_{2n}$. \NP{} To look more closely at our surfaces of linear genus $p^{(1)}=1$ (regular, nonrational surfaces with $P>p\geq 1$), we should study in particular those of \textit{determinant} $d=1$.

A surface $F$ of this family contains a linear pencil of elliptic curves $C$ and a \textit{curve $\theta$ unisecant} to the curves $C$. By means of a linear system $\infty^3$ contained in $|3\theta+sC|$, we can transform $F$ into a surface $F_m$ of some order $m$ on which the curves $C$ are cubics cut out by the planes through an $(m-3)$-fold line $a$. These curves $C$, varying in the pencil of plane sections just described, will have a flex singled out rationally, which we can suppose fixed at a point $A$ that is $(m-2)$-fold on $F_m$, on $a$; and we can also suppose that $a$ is the corresponding inflection tangent of the curves $C$. Hence we can represent $F_m$, by projection from $A$, on a double plane with branch curve $D_{2n}$ of some even order $2n$, having a $(2n-3)$-fold point $O$ (the trace of $a$). The curve $D_{2n}$ may have other singular points that lower the genus of the double plane: 4-fold points or $[3,3]$ points. But in general such singularities make it possible to lower the order of $D_{2n}$ by quadratic transformations \Pg{260}of the plane. If we want $D_{2n}$ to \textit{be of least order}, we must assume that it belongs to one of the following two types:

I) $D_{2n}$ with a $(2n-3)$-fold point $O$, and no other singularities affecting the genus; and

II) $D_{2n}$ with a $(2n-3)$-fold point $O$ and a 4-fold point $B$, formed by the line $OB$ and a $D_{2n-1}$ with a $(2n-4)$-fold point $O$ and a 3-fold point $B$.

Double planes of type I have genus
\[ p=n-2, \]
since they have $\infty^{p-1}$ canonical curves represented by groups of $p-1$ lines through $O$. The $i$-canonical curves are given by the groups of $i(p-1)$ lines through $O$, so
\[ P_i=i(p-1)+1. \]

On double planes of type II there are $\infty^{n-4}$ canonical curves represented by groups of $p-1=n-4$ lines through $O$, with the exceptional branch line added\Note{1}{s143L-1}{On the line $OB$ there are three singular points of $D_{2n}$, namely $B\Sic{156}$, $O$, and the point infinitely near $O$. The degree of the branch line on the plane is therefore $-2$, and the corresponding curve on the surface consists of two curves of degree $-1$ (and genus 0).}. Thus the genus is
\[ p=n-3. \]

Similarly the $i$-genus is
\[ P_i=i(p-1)+1. \]

For now, let us conclude:

\textit{Surfaces $F$ of absolute linear genus $p^{(1)}=1$ and determinant $d=1$, with $P\geq 1$, can be represented on double planes of type I,} with branch curve $D_{2n}$ having a $(2n-3)$-fold point $O$, \textit{or of type II,} that is, with branch curve $D_{2n}$ having a $(2n-3)$-fold point $O$ and a 4-fold point $B$ away from it. These double planes give separate families according to the values of the genus, which for type I is
\[ p=n-2 \]
and for type II
\[ p=n-3, \]
and for them we always have
\[ P_i=i(p-1)+1. \]

Each family of our surfaces $F^1$ contains infinitely many birationally distinct classes of surfaces, each characterized by \Pg{261}a certain number of parameters or moduli, which is easy to count. The curve $D_{2n}$ of type I with its $(2n-3)$-fold point $O$ fixed depends on
\[ \frac{2n(2n+3)}{2}-\frac{(2n-3)(2n-2)}{2}=8n-3 \]
parameters, and---since there are $\infty^6$ projective transformations that fix the point $O$---has
\[ 8n-9 \]
absolute invariants. Thus the surfaces $F^1$ \textit{of type I}, for each value of the genus $p=n-2$, depend on
\[ 8p+7 \]
moduli.

Moreover, the curves $D_{2n}$ with a $(2n-3)$-fold point $O$ and a 4-fold point $B$ depend on
\[ 8n-13 \]
parameters and have
\[ 8n-13-6=8n-19 \]
invariants under the $\infty^6$ quadratic transformations that take each of the two pencils of lines centered at $O$ and $B$ into itself. Thus, since $p=n-3$, there are
\[ 8p+5 \]
moduli.

At first sight, these results contradict what we established in \S~11 of Chapter~V, that in general a class of regular surfaces of genera $p$ and $p^{(1)}$ depends on at least
\[ 9p-2p^{(1)}+12 \]
moduli; for with $p^{(1)}=1$ we have
\[ 9p-2p^{(1)}+12=9p+10, \]
which exceeds $8p+7$ and $8p+5$.

But the paradox is explained by the fact that \textit{the surfaces $F^1$ of linear genus $p^{(1)}=1$ and determinant $1$, with $P>1$, of a given genus $p$, fall within families $F^2$ of determinant $2$ with the same genus $p$.}

Indeed, the double plane of type I is a special case of the double plane $\mathrm{I}'$ with branch curve $D_{2n}$ having a $(2n-4)$-fold point $O$, which likewise has genus
\[ p=n-2 \]
and depends on
\[ 10n-12 \]
invariants, that is, on
\[ 10p+8 \]
\Pg{262}moduli; and for
\[ n\geq 4,\qquad p>1 \]
this number is always
\[ \geq 9p+10\qquad (=9p-2p^{(1)}+12). \]

Similarly, the double plane of type II is a special case of the one of type $\mathrm{II}'$ with branch curve $D_{2n}$ having a $(2n-4)$-fold point $O$ and a 4-fold point $B$, which likewise has genus
\[ p=n-3 \]
and depends on
\[ 10n-22 \]
invariants under $\infty^6$ quadratic transformations, that is, on
\[ 10p+8 \]
moduli.

If now, after discussing the surfaces $F^1$ of linear genus $p^{(1)}=1$ and determinant $d=1$ ($P>1$), we turn to the surfaces $F^2$ of determinant $d=2$ (with a linear pencil of elliptic curves $C$), we come upon something unexpected: the classification of these surfaces depends not only on the genus $p$ but also on a new character, namely the number $s$ of curves of the pencil $|C|$ that reduce to double elliptic curves. This character, in turn, can be expressed in terms of the bigenus $P$ by the formula
\[ P=2(p-1)+s+1\Sic{157}. \]

To classify the surfaces $F^2$, we start with the observation that a surface with a linear pencil of elliptic curves $C$ on which there are curves bisecant to the curves $C$ contains an irreducible linear system of type $(\theta+hC)$ and therefore can be represented (on a double rational ruled surface and) on a double plane with branch curve $D_{2n}$, of some order $2n$, with a $(2n-4)$-fold point $O$. The curve $D_{2n}$ may have, in general, other elementary singularities lowering the genus $p$: 4-fold points and $[3,3]$ points. But if we require that the order of $D_{2n}$ cannot be lowered by quadratic transformations of the plane, we shall have the following \textit{irreducible types}:

$\mathrm{I}'$) $D_{2n}$ with a $(2n-4)$-fold point $O$ and no other singularities lowering the genus:
\[ p=n-2; \]

$\mathrm{II}'$) $D_{2n}$ with a $(2n-4)$-fold point and a 4-fold point:
\[ p=n-3; \]

III) $D_{2n}$ with a $(2n-4)$-fold point $O$ and $s$ $(\geq 1)$ points $[3,3]$: $A_1A_2\Dots A_s$. The curve $D_{2n}$ contains $s$ lines through $O$ and a remaining \Pg{263}part $D'_{2n-s}$ with $s$ tacnodes for which these lines are the tacnodal tangents:
\[ p=n-2-s. \]

\textit{The surfaces $F$ of linear genus $p^{(1)}=1$ and determinant $d=2$} ($P>p\geq 1$) give rise, for each value of the genus $p$, \textit{not only} to \textit{double planes of types} $\mathrm{I}'$ and $\mathrm{II}'$ \textit{for which}
\[ p=n-2,\qquad n-3 \]
and
\[ P=2(p-1)+1\Sic{158}, \]
\textit{but also to infinitely many families of double planes of type III, depending on another integer}
\[ \begin{aligned} s&=1,\,2,\,3\ \Dots: \\ p&=n-2-s, \end{aligned} \]
\textit{which can be distinguished by giving}, alongside the genus $p$, \textit{the bigenus}
\[ P=2(p-1)+s+1. \]

Indeed, on a double plane of type III the canonical curves will be represented by groups of $p-1=n-3-s\Sic{159}$ variable lines through $O$ (double lines that are images of irreducible elliptic curves $C$), to which we must add the $s$ lines $OA_1\Dots OA_s$ (images of fixed curves $\dfrac{C}{2}$), or rather the neighborhoods of the $[3,3]$ points $A_1\Dots A_s$ (cf.~Chapter~III, \S~8, 11, and Chapter~V, \S~7); and the bicanonical curves will be given by the groups of $2(p-1)+s$ variable lines through $O$. We may add that for a double plane of type III \textit{the successive plurigenera} are expressed by
\[ P_{2i}=2i(p-1)+si+1 \]
and
\[ P_{2i+1}=(2i+1)(p-1)+si+1. \]

We can also find the number $M$ of \textit{moduli} on which a class of double planes of type \textit{III} depends. Indeed, constructing a $D'_{2n-s}$ with an assigned $(2n-s-4)$-fold point $O$ and given tacnodes $A_1\Dots A_s$, with tacnodal lines $OA_1\Dots OA_s$, depends on $5(2n-s)-6-6s$ parameters, while specifying the group of $s+1$ points $O$, $A_1$, $\Dots$, $A_s$ brings out $2(s-3)\Sic{160}$ projective invariants. So our $D'_{2n-s}$ and $D_{2n}$ will depend on $5(2n-s)-6-6s+2(s-3)=10n-9s-12$ invariants or moduli. And since
\[ p=n-2-s, \]
we will have
\[ M=10p+s+8, \]
or, on introducing the bigenus $P$:
\[ M=8p+P+9. \]

\leavevmode \Pg{264}For $p=0$, $P=1$, with a bicanonical curve of order zero, we get back the 10 moduli of the typical double plane we have already met, with $D_8$ as its branch curve.

The results we have reached in classifying surfaces of linear genus $p^{(1)}=1$ and determinant 2 lead us, by induction, to state the following theorem in general for surfaces $F^d$ of arbitrary determinant $d$:

\textit{In classifying regular surfaces of linear genus $p^{(1)}=1$ ($P>1$) and determinant $d>1$ (with a linear pencil of elliptic curves $C$ that may be assumed to be of order $d$), we must take into account not only the genus $p$ but also other integer characters corresponding to the divisors $r$ of $d$ ($1<r\leq d$); each such character, $s_r$, gives the number of elliptic curves $\dfrac{C}{r}$ that belong, when counted $r$ times, to the pencil $|C|$.}

\textit{The various families of surfaces $F^d$} that correspond to these characters \textit{can also be distinguished by the values of the plurigenera}: for each of the $s_r$ curves $\dfrac{C}{r}$, the plurigenus of order $i$, $P_i$, increases (over $i(p-1)+1$) by $\left[\dfrac{i(r-1)}{r}\right]$, the greatest integer contained in $\dfrac{i(r-1)}{r}$, so that the $r$-genus $P_r$ increases by $r-1$, and, in general, $P_{ir}$ by $i(r-1)$, etc.

To justify the statement, notice that if the pencil of the $C$ on an $F^d$ contains an elliptic curve $\dfrac{C}{r}$ that, taken as an $r$-fold curve, makes up a $C$, this does not affect the number of $C$ with a double point for purposes of computing the Zeuthen--Segre invariant, and therefore affects neither the arithmetic genus $p_a$ of the surface $F^d$ nor its geometric genus $p_g=p_a$; the $\dfrac{C}{r}$, counted $r-1$ times, is added as a fixed component to the variable parts of the canonical curves $K$ of $F^d$ (which are composed with the $C$). Indeed, construct on $F^d$ a net of curves $|L+C|$ containing the pencil of reducible curves $L+|C|$; it is easy to see that the Jacobian of this net contains each $\dfrac{C}{r}$ $r-1$ times as a fixed part, and it follows that $\dfrac{(r-1)C}{r}$ will appear as a fixed component of the canonical curves $K$.

The preceding theorem can be taken as essentially settling the problem of classifying surfaces of linear genus $p^{(1)}=1$. But we should add to it an interesting relation that ties our surfaces $F^d$, of determinant $d>1$, to the $F^1$ of \Pg{265}determinant 1 and offers a way to study the $F^d$. Consider, on an $F^d$, the corresponding pencil of elliptic curves $C$, which may be assumed to be of order $d$. To a $C$ there generally corresponds a variety representing the $g_d^{d-1}$ on it; and if we take these $g_d^{d-1}$ as the elements, or ``points'', of a curve, we get an elliptic curve $c$ birationally identical to $C$, on which \textit{one} point is given rationally, corresponding to the series cut out on $C$ by the planes or hyperplanes of the space containing it. So with the surface $F^d$, the locus of the curves of the pencil $|C|$, we can associate an $F^1$, the locus of the curves $c$, which are birationally identical to the corresponding $C$. At first sight, this assertion might seem to contradict the fact that $F^1$ and $F^d$ are birationally distinct surfaces; but notice that between a $C$ and its corresponding $c$ we are given not \textit{one} birational transformation but a group of $d$ transformations, which cannot be distinguished rationally as functions of the parameter of $C$ itself, so that between $F^1$ and $F^d$ we will have an algebraic correspondence $[d,d]$. Indeed, by taking a point $P$ on $c$, we determine on $C$ a series $g_d^{d-1}$ in which we can choose rationally a group $G_d$ of $d$ points. Now if we associate with $P$ a point $P'$ from among the $d$ in $G_d$ ($G_d=P'+G_{d-1}$), this determines a one-to-one correspondence between $C$ and $c$, in which to a point $A$ of $C$ there corresponds a point $A'$ on $c$ such that the group $A+G_{d-1}$ belongs to the series $g_d^{d-1}$ corresponding to $A'\Sic{161}$.

We will therefore say:

\textit{With every surface $F^d$ of linear genus $p^{(1)}=1$ and determinant $d>1$ ($P>1$), containing a linear pencil of elliptic curves $C$, we can associate a surface $F^1$ of determinant $1$, with a pencil of curves birationally identical to the $C$, which is in correspondence $[d,d]$ with $F^d$.}

In particular, to the curves $C$ on $F^d$ that have a double point there will correspond curves $c$ on $F^1$ that have a double point; so \textit{the two surfaces} $F^1$ and $F^d$ will have the same Zeuthen--Segre invariant and the \textit{same genus} $p_a$.

\textit{Note.} -- In this section we have set out, clarified, and in a few places corrected and completed the results on the classification of surfaces of linear genus $p^{(1)}=1$ that \textsc{Enriques} reached, especially in his notes of 1898 and 1914: ``\textit{\Lang{italian}{Sui piani doppi di genere lineare $p^{(1)}=1$}}''. Rendic. Acc. Lincei, first half of 1898, ``\textit{\Lang{italian}{Sulla classificazione delle superficie algebriche e particolarmente sulle superficie di genere lineare $p^{(1)}=1$}}''. Rendic. Acc. Lincei, February 1914. \NP{} What we have said extends easily to irregular surfaces ($p_g>p_a$), as soon as their characteristic property~(concerning continuous nonlinear series of curves) has been established (Chapter~IX, \S~2 and 3).

More precisely, in a note ``\textit{Intorno alle superficie algebriche di \Pg{266}genere lineare $p^{(1)}=1$}''\Note{1}{s146L-1}{R. Acc. di Bologna, December 1906.}, \textsc{Enriques} established that: ``\textit{irregular surfaces of linear genus $p^{(1)}=1$ and arithmetic genus $p_a\geq0$ $(p_g>p_a)$ contain an irrational pencil, of genus $p_g-p_a$, of elliptic curves}''. Such surfaces can be classified in the same way as regular ones, with the addition of the character $p_g-p_a$.

Apart from these, there remain only irregular surfaces of linear genus $p^{(1)}=1$ that have arithmetic genus $p_a=-1$ and can be classified completely as ``elliptic and hyperelliptic surfaces with $\infty^1$ and $\infty^2$ birational transformations into themselves'' (Chapter~XI).

\Opens{267}\Chapter{12}{VIII}{Regular canonical and pluricanonical surfaces}{Regular canonical and pluricanonical surfaces}

\Sec{sec.VIII.1}{1}{Introduction.}{Introduction}

Surfaces of genus $p_g>3$ have a (pure) canonical system $|K|$ of dimension $p_g-1\geq3$, and by means of it they can as a rule be transformed into \textit{canonical surfaces} in the $p_g-1$-dimensional space $S_{p_g-1}$, with the curves $K$ as their hyperplane sections. In this chapter we will examine the construction of some canonical surfaces, restricting ourselves to the case of \textit{regular surfaces}: $p_g=p_a=p$. \NP{} The canonical surfaces of $S_{p-1}$ with (absolute) linear genus $p^{(1)}$ $(>1)$ will in general have order
\[ p^{(2)}=p^{(1)}-1, \]
and their projective properties will reflect the invariant properties of the whole class of surfaces transformed into them.

First among the exceptions to the construction of canonical surfaces, however, are surfaces of \textit{linear genus} $p^{(1)}=1$, on which the canonical curves break up into the elliptic curves of a pencil. This is the \textit{essential exception}, which takes us back to the family of surfaces characterized by having a pencil of elliptic curves, studied in the preceding chapter: here there is no canonical surface at all, nor are there the pluricanonical surfaces we speak of below, since all the pluricanonical curves are likewise composed with the elliptic curves of the pencil.

Other exceptions, or cases in which the general account needs at least some modification, are:

1) surfaces for which the genus $p\leq3$;

2) those on which the canonical system, though an irreducible $\infty^3$ or larger $(p>3)$, belongs to an involution $I_n$ of order $n>1$, so that the canonical surface reduces to a multiple ($n$-fold) surface;

\leavevmode \Pg{268}3) surfaces of linear genus $p^{(1)}>1$ whose (pure) \textit{canonical curves} $K$ are reducible in any way; as we saw in Chapter~IV, \S~18, there are actual examples in which the $K$ contain (non-exceptional) fixed parts of genus zero and $>0$; it remains doubtful whether there are surfaces on which the variable parts of the $K$ are composed with the irreducible curves $K$ of a pencil.

If on a surface $F$ the pure canonical system $|K|$ has a fixed component, exceptional or not, the genus is $p>3$, and the variable components are irreducible, the $\infty^{p-1}$ canonical curves will still lead to a canonical surface, but its order will equal the effective degree of the canonical system $\bar{p}^{(2)}<p^{(2)}=p^{(1)}-1$. If, on the other hand, the variable parts of the canonical curves are reducible, there will no longer be a canonical surface. In any event, in this case as in the preceding ones, for $p^{(1)}>1$ we can get a projective model of the class by turning to \textit{bicanonical or tricanonical surfaces}, etc., whose plane sections are bicanonical or tricanonical curves, respectively. But more of this later.

In the following sections we will first consider regular surfaces of genus $p>3$ with irreducible (pure) canonical curves (without base points), forming a simple linear system, at least $\infty^3$, of genus $p^{(1)}$ and degree $p^{(1)}-1$. The first question that comes up is this: are there, in one and the same space $S_{p-1}$, that is, for the same value of the genus $p$, canonical surfaces of different orders, and thus corresponding to different values of $p^{(1)}$? In other words, are the two characters $p$ and $p^{(1)}$ independent of one another? The answer, given by \textsc{Noether} as early as 1870, is yes.

The independence of $p^{(1)}$ and $p$ is readily proved by actual examples. It is enough to observe that imposing a triple point and a tacnode on surfaces $F$ of a given order and with given singularities lowers $p$ by one in either case, but lowers $p^{(1)}$ by 3 and by 2, respectively.

\Sec{sec.VIII.2}{2}{Canonical surfaces of genus $p=4$ and linear genus $p^{(1)}=6,5$.}{Canonical surfaces of genus p=4 and linear genus p⁽¹⁾=6,5}

In this section and the next few, we set out to classify the regular surfaces of surface genus $p=4$ and linear genus $p^{(1)}>1$ by constructing the corresponding canonical surfaces, which lie in ordinary space $S_3$. We will assume \textit{as a rule} that we are dealing with surfaces whose \textit{pure canonical curves $K$ form a simple irreducible system} (without base points on a model without exceptional curves), saving a few notes for cases of reducibility. So we will look first for the simple canonical surfaces, which correspond to the assumption that the system $|K|$ does not belong to an involution $I_n$ of order $n>1$.

\leavevmode \Pg{269}For $p=4$ and $p^{(1)}>1$, a canonical surface $F$, assumed to be simple, must have order
\[ p^{(2)}=p^{(1)}-1\geq5. \]

The simple type corresponding to the smallest value of $p^{(1)}$ is therefore \textit{the general surface of the fifth order, $F_5$, a canonical surface with}
\[ p=4,\qquad p^{(1)}=6. \]

It is clear that a surface with $p=4$ and $p^{(1)}=6$ whose canonical curves are irreducible can be reduced birationally to the projective model of $F_5$. As examples we cite the surfaces pointed out by Noether:

\textit{a}) The surface of the seventh order $F_7$, with a triple conic and a triple point off it. A quadratic transformation of the first kind reduces $F_7$ to a particular $F_5$ on which we are given a point $O$ and a conic; the point $O$ corresponds to the exceptional line in which the plane of the triple conic meets $F_7$.

\textit{b}) The $F_7$ with a double sextic $C_6$ of genus 3. In the usual plane representation of a cubic surface $F_3$ through $C_6$, the image of $C_6$ itself is seen to be a $C'_6$ $(1^3\,2^2\,3^2\,4^2\,5^2\,6)$, whose behavior at the fundamental points $1,2,3,4,5,6$ is indicated by this symbol; thus the variable residual intersections of two $F_3$ through $C_6$ are twisted cubics, represented by $C_3(2,3,4,5,6^2)$ and forming a homaloidal net. It follows that these same $F_3$ form the system defining a Cremona transformation of space that reduces our $F_7$ to $F_5$.

\textit{c}) The surface $F_7$ with a double quintic $C_5$ of genus 0. Here too the $F_3$ through $C_5$ form a homaloidal system, but its base curve is $C_5$ itself completed by a line that meets it in 4 points and is an exceptional line of $F_7$; by means of this defining system of $F_3$, $F_7$ is reduced to $F_5$ by a Cremona transformation.

Now we want to prove, with full rigor and generality, that: \textit{every surface $F$ with genera $p=4$ and $p^{(1)}=6$ for which the variable part of the canonical curves is irreducible can be transformed into a canonical quintic $F_5$.}

Let $|k|$ denote the variable part of the canonical system, which by hypothesis is not composed with the curves of a pencil. Taking the projective image of this system gives a surface $F_n$ whose order $n$ $(\leq5)$ equals the effective degree of $|k|$.

If $n=5$, $F_n$ is the quintic, and we find a posteriori that
\[ |k|=|K|. \]

If $n<5$, we can have neither a simple canonical surface (which would have genus $p\leq1$) nor a multiple plane (which \Pg{270}would give $p=3$); the only possibility left, at least a priori, is a double quadric $F_2$. We would in fact meet this case if the pure canonical curves had an exceptional fixed component, that is, if $|K|$ had a base point on a model of $F$ without exceptional curves. Since the curves $k$ have genus $\pi\leq p^{(1)}$ $(=6)$, the branch curve on $F_2$ will be a $C_{2\pi+2}$ of order $2\pi+2$, and we will prove first that we certainly cannot have
\[ \pi<5, \]
so that a priori the only possible cases are
\[ \pi=6,5. \]

Indeed, we cannot have $\pi<5$, that is, $\pi\leq4$, for the canonical curves $K$ would have to meet the $k$ of genus $\pi$ in groups residual to the characteristic series $g_n^2=g_4^2$, and hence in no more than 2 points, whereas we must have $kK>kk=4$. But if $\pi=5$, we have on the double $F_2$ a branch curve of order 12, and if $\pi=6$, one of order 14. The first hypothesis leads to a double plane with a branch curve $C_{12}$ having two 6-fold points; its canonical curves are the conics through the two singular points (completed by the exceptional line joining them), so the absolute linear genus is $p^{(1)}=5$ rather than $p^{(1)}=6$. The second hypothesis leads to a double plane with branch curve $C_{14}$ having an 8-fold point $O$ and a 6-fold point $O_1$, or two infinitely near 7-fold points $OO_1$. Its canonical curves are the $\infty^5$ cubics through $O^2$ and $O_1$ (completed by the exceptional line $OO_1$), and it therefore has genus $p=6\Sic{162}$ rather than $p=4$.

We said that $p^{(1)}=6$ is the smallest value the linear genus $p^{(1)}$ can take for a surface of genus $p=4$ that admits a simple canonical surface as a projective model. But this is no longer so if the canonical system $|K|$ belongs to an involution $I_2$ of order 2 and so has a base point.

We then have as the \textit{canonical surface} the \textit{double quadric} with a branch curve of order 12, which leads, as we said, to the \textit{double plane with a branch curve} $C_{12}$ of order 12 having two 6-fold points. This double plane with $p=4$ and $p^{(1)}=5$ corresponds to the \textit{smallest value of $p^{(1)}$ for $p=4$} (in agreement with the general inequality $p^{(1)}\geq2p-3$, which we will establish later). This follows from the preceding analysis, for a smaller value of $p^{(1)}$ would have to lead to a simple canonical surface of order 3 or 2, which would have genus $p=0$, or to a triple plane, which would have genus $p=3$.

The same analysis also rules out the possibility that a hypothetical reducibility of the pure canonical system (that is, the presence of fixed components, exceptional or not) might lead to other types of surfaces with $p=4$ and $p^{(1)}=5$.

\leavevmode \Pg{271}So we state that: \textit{Every surface with $p=4$ and minimum linear genus $p^{(1)}=5$ can be transformed into the double plane with branch curve $C_{12}$ having two sextuple points.}

As an example, consider the surface $F_6$ of the sixth order with two skew double lines $a$ and $b$: the adjoint quadrics cut out on such an $F_6$ the canonical curves, $K$, which belong to the involution cut out by the lines meeting $a$ and $b$.

\Sec{sec.VIII.3}{3}{Surfaces with $p=4$ and $p^{(1)}=7$.}{Surfaces with p=4 and p⁽¹⁾=7}

We turn to constructing the canonical model for surfaces with genera $p=4$ and $p^{(1)}=7$. Under the apparently most general hypotheses, we will have surfaces $F_6$ of order 6 in ordinary space, whose adjoint quadrics must break up into a variable plane and a fixed plane that meets $F_6$ in a double cubic.

Thus \textit{for $p=4$ and $p^{(1)}=7$ we have the canonical surface of the sixth order $F_6$ with a double plane cubic.}

Every surface whose genera are $p=4$ and $p^{(1)}=7$, with a simple canonical system, can be transformed birationally into $F_6$. Examples are the surfaces of the sixth order $F_6$ with 6 triple points, whose canonical curves (intersections with the quadrics through the 6 points) have precisely genus 7 and degree 6.

\textit{Note.} -- But if we want to study more closely the family of surfaces for which $p=4$ and $p^{(1)}=7$, we should examine those for which the canonical system $|K|$ (assumed irreducible apart from any fixed components) is not simple, so that the canonical surface reduces to a double cubic $F_3$, or to a double or triple quadric $F_2$. The main purpose of this examination is to answer the question ``whether all surfaces for which $p=4$ and $p^{(1)}=7$ belong to a single family represented by the canonical $F_6$, or whether there are several distinct families of surfaces with these characters''.

As for the double cubics $F_3$, it is easy to see that they fall as a special case within the family of the $F_6$.

First, $F_3$ cannot be ruled, for it would not be normal and we would get $p=5$; so it will have elliptic plane sections and a branch curve $C_{12}$ of order
\[ 2p^{(1)}-2=12. \]

This $C_{12}$ must be the complete intersection of $F_3$ with a surface of the fourth order. Otherwise we would find on $F_3$ a pencil of conics meeting $C_{12}$ in 6 points, which would be images of curves of genus 2 meeting the canonical curves $K$ in 2 points, so that the $K$ themselves would turn out to be hyperelliptic and the plane sections of $F_3$ \Pg{272}rational, which we have ruled out.

So the double $F_3$ can be represented on the \textit{double plane with a branch curve $C_{12}$ of order 12 having 6 quadruple points}. This double plane does in fact have genera $p=4$ and $p^{(1)}=7$, and on it the canonical curves have as their images the cubics through the 6 points, counted twice.

Let us prove that \textit{this double plane falls as a special case within the family of the $F_6$ with a double plane cubic} by considering the pencil of surfaces determined by $F_6$ and one of its adjoints $F_3$ counted twice:
\[ F_3^2+\lambda F_6=0. \]
For $\lambda=0$ we get in this pencil the double cubic surface $F_3^2$, with branch curve cut out by $F_6=0$.

To prove this, it is enough to see that a plane section $f_6$ of $F_6$, belonging to a pencil $f_3^2+\lambda f_6=0$, goes continuously (at $\lambda=0$) to the double cubic $f_3$ with branch points at the 12 simple base points of that pencil. Now, if we assume that $f_6$ is quite general (that is, without double points), it forms an envelope of class 30, which in the limit at $\lambda=0$ must reduce to the cubic envelope $f_3=0$ counted twice (which is of class $2\cdot6=12$), together with the 18 pencils centered at the branch points of that double cubic; and it is clear that the points of contact of the tangents to $f_6$ drawn from any point $P$ come to lie, at $\lambda=0$, at the 18 intersections of $f_6$ and $f_3$\Note{1}{s149L-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}, vol.~III.}. If instead $f_6$ has 3 collinear double points, taken as base points of the pencil $f_3^2+\lambda f_6=0$, the 3 pencils with those centers, counted twice, must be taken away from the 18 just mentioned, leaving a group $G_{12}$ of branch points of the double $f_3$.

While the canonical surfaces consisting of double cubics with branch curve $C_{12}$ fall as a special case within the more general type of $F_6$ with a double plane curve of the third order, the canonical surfaces consisting of double quadrics, on the other hand, form a distinct family.

Without going into a more detailed examination, let us say that there is a type of surface $F$, with $p=4$ and $p^{(1)}=7$, on which the canonical curves are hyperelliptic with two base points (taken from among the double points of the $g_2^1$), and lead to canonical double quadrics that can be represented on the \textit{double plane with a branch curve $C_{10}$ of order 10 having two $[3,3]$ points}.

And these double planes do indeed give \textit{a second family of surfaces with $p=4$ and $p^{(1)}=7$, which do not fall within the simple canonical $F_6$}, for they depend on 39 moduli ($39=65$ \Pg{273}${}-18-8$), whereas we have seen that the $F_6$ depend on 38 moduli.

It is harder to examine the canonical surfaces with $p=4$ and $p^{(1)}=7$ that reduce to triple quadrics. The surfaces of this family are characterized by the property that the pure canonical curves $K$ have no base points and contain a $g_3^1$, so that $|K|$ belongs to a rational involution of the third order $I_3$. \textit{The canonical triple quadric $Q_2^3$}, studied by \textsc{G. Pompilj}\Note{1}{s149R-1}{\textsc{G. Pompilj}, \textit{\Lang{italian}{Sulle superficie algebriche le cui curve canoniche posseggono una $g_3^1$.}} Rendiconti Istituto Lombardo, 1940.}, \textit{is a cone and has a branch curve $C_{18}$ of order 18.}

We can see that the \textit{canonical triple quadrics $Q_2^3$ do not fall as special cases within the family of simple $F_6$ with a double plane cubic, but form a third family of surfaces with $p=4$ and $p^{(1)}=7$, distinct from the preceding ones.}

To prove this, it is enough to see that a plane curve $C_6$ with 3 collinear double points, a section of $F_6$, cannot go continuously to a triple conic $C_2^3$, a section of $Q_2^3$, with 18 branch points. To this end, we first observe that the $\infty^{27}$ system of plane sextics $C_6$ does not contain the $\infty^{29}$ system of triple conics of the same genus with 24 branch points. We cannot rule out, however, that particular $C_2^3$ with 24 critical points occur among the $\infty^{27}$ $C_6$; but if we want to find within this family a $C_2^3$ with 18 distinct branch points that is a degenerate $C_6$ with 3 collinear double points, then 6 of those 24 critical points must coincide in pairs at 3 \textit{collinear} apparent critical points, and this is impossible for an \textit{irreducible $C_2^3$}.

\Sec{sec.VIII.4}{4}{Surfaces with $p=4$ and $p^{(1)}=8$.}{Surfaces with p=4 and p⁽¹⁾=8}

We turn to the next case: $p=4,\ p^{(1)}=8$. The (simple) canonical surface $F_7$ corresponding to these characters must in general have a double curve $C_7$ which, counted twice, is the complete intersection of $F_7$ with the adjoint quadric $\Phi_2$. By a formula we have already seen\Note{2}{s149R-2}{Cf.~Chapter~V, \S~3.}, $C_7$ has a triple point that is a double point of the adjoint $\Phi_2$, which is therefore a cone. This agrees with the fact that $C_7$ is the curve of contact of $\Phi_2$ with a surface of order 7, and therefore belongs to the system that is half the linear system $|C_{14}|$ of intersections of $\Phi_2$ with surfaces of the seventh order in space. But the plane representation of the quadric shows that the system $|C_{14}|$ cannot in general be bisected; for this to be possible, the quadric must be \Pg{274}a cone, whose representing system consists of conics through two infinitely near points $O,\ O_1$. The images of the $C_{14}$ are then curves of the same order $C'_{14}$ $(O^7O_1^7)$, and half of the system $|C'_{14}|$ is a priori a system $C'_7(O^4O_1^3)$ or a more special system contained in it. But the $C'_7(O^4O_1^3)$ that do not have multiplicity greater than 4 at $O$ are images of curves $C_7$ on $\Phi_2$ along which it touches surfaces $F_7$; these curves cannot be double on an irreducible $F_7$, because the generators of the cone $\Phi_2$ would meet such an $F_7$ eight times. So the double curve of one of our $F_7$ must belong to the linear system whose image in the representing plane of $\Phi_2$ is $C'_7\Sic{163}$ $(O^5O_1^2)$, and it therefore passes three times through the vertex of the cone and has genus $\varrho=4$. \NP{} We have proved that the canonical $F_7$ $(p=4,\ p^{(1)}=8)$, if it exists, has as its double curve a $C_7$ of genus $\varrho=4$ with a triple point $V$, belonging to the system that is half the one cut out on $\Phi_2$ by surfaces of the seventh order passing 3 times through $V$ (or behaving like those that have a triple point there). Now we must see that such $F_7$ actually exist. This can be inferred inductively by counting the moduli. If we assume the more expressive formula of \S~13, Chapter~V:
\[ M\geq10p-2p^{(1)}+12=36, \]
we are led to believe that every $C_7$ (defined as above on a quadric cone whose vertex $V$ is a triple point of the curve) is a double curve of $\infty^{26}$ canonical surfaces $F_7$. Indeed, the $C_7$ on the quadric cone form a family $\infty^{17}$, so under the $\infty^7$ projective transformations of the cone they give $\infty^{10}$ projectively distinct curves. On the other hand, the surfaces $F_7$ with the same double curve $C_7$ form a family $\infty^{26}$, since splitting off the cone leaves $\infty^{25}$ residual $F_5$ passing through $C_7$.

The preceding conclusion has been reached only by inductive reasoning, both because the formula for the moduli that we used depends on a hypothesis not rigorously established, and because it serves to establish the extent of a continuous family of surfaces with given $p$ and $p^{(1)}$ only when some surface of the family is assumed to exist. So we must at least show that there actually is a particular surface $F_7$ (with genera $p=4,\ p^{(1)}=8$) having a double $C_7$. We can, for example, construct such an $F_7$ starting from a sextic $F_6$ with 5 triple points and a tacnode, for which we have precisely $p=4,\ p^{(1)}=8$. But more directly we can prove that every $C_7$ (belonging to the series considered on a quadric cone) is a double curve of a (canonical) surface $F_7$, by the method indicated \Pg{275}by \textsc{A. Franchetta}\Note{1}{s150R-1}{\textsc{A. Franchetta}, \textit{\Lang{italian}{Su alcuni esempi di superficie canoniche}}, Seminario Mat. di Roma, 1939.}, and this thus confirms the count of moduli for these same $F_7$.

The method we use is this: we see that a $C_7$ is always a double curve of one (indeed of $\infty^6$) rational surface of the seventh order $F'_7$ that also has an assigned quadruple point; by combining this particular $F'_7$ linearly with a degenerate $F_7$ passing doubly through $C_7$, we get the canonical $F_7$ we want.

To carry out this program, first observe that there are rational surfaces of the seventh order $F'_7$ with a double curve of the seventh order and an isolated quadruple point: such a surface is represented in the plane by the system of curves of the eleventh order $C_{11}(A^5B_1^3\Dots B_9^3D_1\Dots D_8)$, where the 18 points $A$, $B$, and $D$ lie on a fundamental curve of the seventh order $K_7$ $(A^3B_1^2\Dots B_9^2D_1\Dots D_8)$. The $C_{11}$ are curves of genus 8 and the characteristic series of the $\infty^3$ system is self-residual, since the system $|C_{11}|$ is equivalent to the sum of the fundamental curve $K_7$ and its adjoint. This is precisely why the surface represented is an $F'_7$ with plane sections of genus 8 and thus with a double curve $C_7$; the surface also has a quadruple point corresponding to $K_7$. \NP{} Now the $F'_7$ constructed in this way depend on a certain number of absolute projective invariants, which is easy to find: the number is 19. We can also calculate the dimension of the system of $F'_7$ that have the same double curve $C_7$ and the same quadruple point $O$ off it; this dimension is one more than that of the characteristic system cut out on an $F'_7$ by the other $F'_7$ of the same system, and is therefore 6. Now, by varying the quadruple point, we will have (at most) $\infty^9$ $F'_7$ with the same double curve $C_7$, so that, since there are $\infty^{19}$ $F'_7$, there will be (at least) $\infty^{10}$ curves $C_7$ that are double on an $F'_7$. But the $C_7$ found in this way are precisely the curves we defined above, of the seventh order and genus 4, lying on a quadric cone and passing triply through its vertex. By combining an $F'_7$ linearly with the $\infty^{25}$ degenerate $F_7$ consisting of the quadric cone containing $C_7$ and an $F_5$ through $C_7$, we get $\infty^{26}$ canonical surfaces $F_7$ that pass doubly through the assigned $C_7$. This proves that: \textit{there are $\infty^{36}$ projectively distinct canonical surfaces of the seventh order $F_7$ whose double curves are the $\infty^{10}$ curves of the seventh order and genus 4 defined by bisecting the linear system cut out on a quadric cone by the surfaces of the seventh order that pass triply through its vertex.}

\textit{The curves $C_7$ can be characterized as space curves \Pg{276}that are hyperelliptic of genus $4$ and have a triple point}: indeed, the hyperelliptic space curves of the seventh order and genus 4 form an $\infty^{26}$ family, and having a triple point is \textit{one} condition on them, as we can see a priori from the fact that the $g_7^3$ with a neutral triple on a hyperelliptic curve of genus 4 are defined by containing twice the $g_2^1$ and therefore depend on three arbitrary constants. \NP{} We have explained the general construction of the canonical surfaces $F_7$ with a double curve $C_7$: a hyperelliptic curve of genus 4 with a triple point. But if, instead of asking for the construction of an $F_7$ with a double $C_7$, we ask for a canonical $F_7$ with a multiple curve of multiplicity greater than 2, the very simple example that comes to mind is the $F_7$ with a triple line $a$ and two double conics in planes through it. When the triple line and the two double conics are assigned, there are $\infty^{33} F_7$: splitting off the planes of the two conics reduces the number of parameters by 2, leaving the dimension of the system of $F_5$ passing simply through a line and through two conics in planes through it, which is 31.

Now notice that the curve made up of a line and two conics in planes through it has one absolute invariant, the cross ratio of the 4 points on the line. There will therefore be $\infty^{34}$ projectively distinct canonical surfaces $F_7$ with a triple line and two double conics. The question arises: do these $F_7$ fall as special surfaces within the family of canonical $F_7$ with a double $C_7$, or do they form a distinct continuous series of surfaces that depends on only 34 moduli, rather than 36? If the formula giving the moduli had been established without exception in the more expressive form quoted above, the question would be settled at once, a priori, in favor of the first alternative. In any event, we can see directly how the $F_7$ with a triple line and two double conics are specializations of the $F_7$ with a double $C_7$.

What we have to show is that the curves $C_2 + C'_2 + 3a$ of ordinary space, made up of two generic conics and the line of intersection of their planes, fall as a special case within the family of our $C_7$. And since the curves $C_2 + C'_2 + 3a$ just mentioned satisfy the three conditions of having a triple point and being hyperelliptic (that is, containing a $g_2^1$), it is enough to show that these composite curves fall within the family of $C_7$ of genus 4. Now the $C_7$ of genus 4 in ordinary space can be obtained as projections of curves $C_8$ in the space $S_4$ from a simple point $O$; and among these $C_8$ are curves that break up into two quartics $C_4$, $C'_4$ of the first kind passing doubly through $O$ and having the same tangent plane $\alpha$ there. From $O$ they project to a curve made up of the triple line $a$, the trace of the plane $\alpha$, and the two conics $C_2$, $C'_2$ \Pg{277}that are the projections of $C_4$, $C'_4$. So we see that the curve $C_2 + C'_2 + 3a$ can be taken as a specialization of our hyperelliptic $C_7$ with a triple point. We can see directly that the conditions required for this degeneration of $C_7$ number 9, so that all the composite curves $C_2 + C'_2 + 3a$ fall within the family of our $C_7$; as we have already seen, this means that the $F_7$ with a triple line and two double conics occur within the family of general canonical surfaces with $p = 4$ and $p^{(1)} = 8$, satisfying 2 special conditions.

The canonical surfaces $F_7$ we have learned to construct correspond to the values $p = 4$ and $p^{(1)} = 8$ of the genera ($p^{(1)}$ is the \textit{absolute} linear genus) when the canonical curves $K$ on a transformed surface $F$ without exceptional curves form a simple irreducible system without base points. If instead we assume that the system $|K|$ has a \textit{base point} (a simple one) on $F$, this system will have effective degree $p^{(2)} - 1 = p^{(1)} - 2 = 6$, and so the corresponding canonical surface will reduce to a sextic $F_6$, on which the image of the base point of the canonical system will have to be an exceptional line counted twice: this line contributes once to the impure canonical system and then appears as a fixed component of the pure canonical system as well. \NP{} Now it is easy actually to construct a surface of the sixth order $F_6$ with an assigned double conic $C$ and a tacnode $O$ in its plane $\gamma$, whose tacnodal plane $\alpha$, different from $\gamma$, is assigned as well. All the $F_6$ satisfying these conditions are obtained by linear combination of two particular $F_6$: the $F_6$ consisting of a quadric through $C$ counted twice and the plane $\alpha$ also counted twice, and an $F_6$ made up of the plane $\gamma$ and an $F_5$ passing simply through $C$ and having at $O$ a biplanar point with one sheet touching the assigned tacnodal plane $\alpha$.

The $F_6$ constructed in this way does in fact have a fixed component of the canonical curves, namely the line $a$ along which the plane $\gamma\Sic{167}$ touches $F_6$, and which therefore occurs twice in the intersections of $F_6$ with the $\infty^3$ adjoint quadrics, which consist of a variable plane and the fixed plane $\gamma\Sic{168}$. Writing $\varrho = 0$ and $-\nu$ for the genus and degree of this line $a$, the genus and degree of $2a$ will be, respectively:
\[ 2 \cdot 0 - \nu - 1 = -(\nu + 1) \qquad \text{and} \qquad -4\nu. \]
We can therefore find the degree $\bar{p}^{(2)}$ and the (virtual) genus $\bar{p}^{(1)}$ of the impure canonical system on $F_6$ (the latter is its relative genus):
\[ \begin{aligned} \bar{p}^{(2)} &= 6 - 4\nu + 4 = 10 - 4\nu\\ \bar{p}^{(1)} &= 8 - (\nu + 1) + 2 - 1 = 8 - \nu \qquad (p^{(1)} = 8). \end{aligned} \]
\Pg{278}And from the relation
\[ \bar{p}^{(2)} = \bar{p}^{(1)} - 1 \]
we thus get
\[ \begin{aligned} 10 - 4\nu &= 7 - \nu,\\ \nu &= 1. \end{aligned} \]

This proves a posteriori that the line $a$ is indeed an exceptional line of $F_6$ ($-\nu = -1$), so its presence gives relative linear genus
\[ \bar{p}^{(1)} = 7 = p^{(1)} - 1 \]
and absolute linear genus $p^{(1)} = 8$; moreover, once this line is removed from the impure canonical curves it still remains a fixed component of the pure canonical curves, and so corresponds to a simple base point of $|K|$ on a transformed surface $F$\Note{1}{s152L-1}{There is another way to check that $F_6$ is a surface of absolute linear genus $p^{(1)} = 8$ whose pure canonical curves have the exceptional line as a fixed component. It is enough to transform $F_6$ quadratically by means of the quadrics that pass through the conic $C$ and through a point $A$ of $F_6$. This gives a surface of the seventh order with a triple conic, which also has a double point $O$ (of \textsc{Noether}'s kind) with a tacnode infinitely near it; this singular point (the image of a fundamental elliptic curve of degree $-1$) gives rise to a simple base point of the canonical curves cut out by the quadrics that are the variable parts of the adjoint cubic surfaces.}.

Let us now count the parameters on which our $F_6$ depend. The $F_5$ passing through the conic $C$ with a biplanar point $O$ having one sheet tangent to the plane $\alpha$ depend on 37 parameters; hence there will be $\infty^{38}$ $F_6$ with assigned double conic, tacnode, and tacnodal plane.

Since the assigned singularities of the $F_6$ can be transformed projectively into any other such singularities given in space (having no absolute invariant), and indeed are transformed into themselves by $\infty^3$ homologies, we see that: \textit{our $F_6$, canonical surfaces with $p = 4$ and $p^{(1)} = 8$ corresponding to a canonical system with a base point, depend on $35$ absolute invariants or moduli.}

Here too the number of moduli is less than the number (36) for the canonical surfaces $F_7$, so we are led to ask whether these $F_6$ form a specialization of the $F_7$, corresponding to the degeneration of the latter into an $F_6$ and a plane.

We will only indicate how this can be done. If we add the plane $\gamma$ to our $F_6$, we get a surface $F_7$ with the triple conic $C$ and also two infinitely near double lines coinciding with $a$. We can take this same $F_7$ to have \Pg{279}only the triple conic $C$ and the double line $a$, treating the double line infinitely near $a$ as virtually absent, since we want to count it as the connecting curve between $F_6$ and the plane $\gamma$. Thus the composite $F_7$ will have the (arithmetic) genus of $F_6$, which would have to be increased by zero (the genus of the plane) and by zero (the genus of the connecting curve). What we have to see is that the degenerate $F_7$ defined in this way, taking into account the point singularity our construction assigns it at $O$, can be taken as a special case of a canonical $F_7$ with a double curve $C_7$ of order 7 and genus 4 (hyperelliptic and with a triple point). For this purpose it helps to consider $C_7$ as the projection from a point $P$ of a $C_8$ of order 8 and genus 4 in the space $S_4$, and then to let $C_8$ degenerate into a curve $C_6$ of genus 3 lying on a quadric cone with vertex $P$ and having a double point at $P$, and two intersecting lines $a$ and $o$, the first a chord of $C_6$ and the other passing through $P$. The projection of this degenerate $C_8$ from $P$ into ordinary space can be taken as the limiting curve of a variable $C_7$ that degenerates into a triple conic $C$ and a line $a$ lying in the plane of $C$. This degenerate curve must be completed by adding to it an infinitesimal curve consisting of the neighborhood, in a plane through $a$, of the point $O$ that is the trace of the line $o$. This shows how \textit{having the tacnode on $F_6$ can also arise as a limit of having the double curve $C_7$ that defines the family of $F_7$.}

\textit{Note.} -- To study the surfaces with $p = 4$ and $p^{(1)} = 8$ more closely, we need to examine the cases in which the canonical system $|K|$, irreducible in its variable components, belongs to an involution, giving rise to a multiple canonical surface. We are led to examine canonical surfaces consisting of double cubics $F_3$, or of double or triple quadrics $F_2$. Without lingering over this examination, we will only point out some notable families we get in this way.

First we find a double $F_3$ corresponding to the case in which the $K$, belonging to a rational involution $I_2$ (considered on a transform without exceptional curves), have a base point. As in the preceding section, $F_3$ is seen to have elliptic plane sections (that is, not to be ruled), and its branch curve now turns out to be of order $2p^{(1)} - 2 = 14$. Representing this $F_3$ in the plane gives a \textit{double plane with a branch curve $C_{12}$ of order $12$ having $5$ quadruple points and one $[3,3]$ point}. In fact, this double plane has as the (double) images of its canonical curves the cubics through the 6 singular points of $C_{12}$, and so
\[ p = 4,\qquad p^{(1)} = 8. \]

\leavevmode \Pg{280}Now we can see that \textit{the family of surfaces with genera $p = 4$ and $p^{(1)} = 8$ defined by these double planes falls within the family of simple canonical $F_6$}, which correspond to the case of a canonical system with a base point. Indeed, consider the cubic adjoints to one of these $F_6$, that is, the cubics passing through its double conic $C_2$ and its tacnode $O$ (in the plane of $C_2$). From among these surfaces take an $F_3$ that touches the tacnodal plane of $F_6$ at $O$ and construct the pencil
\[ F_3^2 + \lambda F_6 = 0. \]

In this pencil, at $\lambda = 0$, we see $F_6$ degenerate continuously to $F_3^2$, with a branch curve of order 14 cut out by the $F_6$ away from $C_2$. The branch curve includes the line which, counted twice, makes up the remaining section of $F_6$ by the plane of $C_2$.

A second family of multiple canonical surfaces is that of the \textit{double quadrics} birationally equivalent to the type of \textit{double plane with branch curve $C_{12} = r + C_{11}$ comprising an exceptional line $r$ and a $C_{11}$ of order $11$ with two infinitely near quadruple points $AA_1$ on $r$ and two $[3,3]$ points $B$ and $D$, one of which, $B$, also lies on the line $r$} (the infinitely near triple point $B_1$ being off $r$). Here the double images of the canonical curves $K$ are the conics through $A$ and $D$, completed by the exceptional line $AA_1B\Sic{170}$; therefore
\[ p = 4 \qquad \text{and} \qquad p^{(1)} = 8, \]
and on a model of the surface without exceptional curves the canonical curves will have 3 base points. The question whether these double planes fall within the family defined by the canonical surfaces $F_7$ or within that of the $F_6$ (simple pure canonical system with a base point or an exceptional fixed component) seems to call for a negative answer, although the number of moduli on which these double planes depend is 33, less than that of the $F_7$ just mentioned (which have 36) and of the $F_6$ (which have 35). Indeed, it is not clear how a surface made up of a double quadric and two planes could have the singularities characteristic of $F_6$.

We will not linger over the multiple canonical surfaces with genera $p = 4$ and $p^{(1)} = 8$, leaving aside the problem of canonical triple quadrics with these genera. We will say only that an investigation by \textsc{G. Pompilj} (which we will have occasion to cite later) succeeds in ruling out the existence of this type.

Finally, we will just point out that a complete classification of surfaces with $p = 4$ and $p^{(1)} = 8$ would also call for examining the multiple canonical surfaces that might arise under the hypothesis of reducible canonical curves with a fixed part, whose variable components have genus $< p^{(1)}$.

\Opens{281}%
\Sec{sec.VIII.5}{5}{Surfaces with $p = 4$ and $p^{(1)} = 9$.}{Surfaces with p = 4 and p⁽¹⁾ = 9}

The canonical surfaces $F_8$ of genus $p = 4$ and (absolute) linear genus $p^{(1)} = 9$, with a simple irreducible canonical system without base points, can be constructed by the same method used above for $p^{(1)} = 7,8$. By our formulas, $F_8$ must have
\[ t = 4 \]
triple points and an adjoint surface $\Phi_3$ with 4 double points at those points. We have to consider the $F_8\Sic{171}$ that pass triply through the 4 double points of $\Phi_3$ and bisect the linear system of curves they cut out on $\Phi_3$.

Using the usual representation of $\Phi_3$ in a plane, where the plane sections have as their images curves $C_3$ through three pairs of infinitely near points, $PP_1$, $QQ_1$, and $RR_1$, on a conic, we find that the half-system we want is given by the curves of the ninth order,
\[ C_9(P^4P_1Q^4Q_1R^4R_1). \]

On $\Phi_3$ these curves form a family of $\infty^{21}$ curves of the twelfth order $C_{12}$ of genus 10 and are a priori possible double curves of canonical surfaces $F_8$. Now notice that a $C_{12}$ that is a double curve of one irreducible $F_8$ will also be double on $\infty^{13} F_8$, since splitting off the adjoint $\Phi_3$ leaves $\infty^{12}$ surfaces of the fifth order $F_5$ passing through the same $C_{12}$. Since the cubic surfaces with 4 double points form a family $\infty^{15}$ and are all projectively identical, our $C_{12}$ belong to a family that depends on 21 absolute invariants. If we assume that each $C_{12}$ is a double curve of one (and therefore of $\infty^{13}$) irreducible $F_8$, there will be $\infty^{34} F_8$ projectively distinct, that is, the number of moduli of our canonical surfaces will be given exactly by the formula
\[ M = 10p - 2p^{(1)} + 12 = 40 - 18 + 12 = 34. \]

The reasons set out in Chapter~V, \S~13, which tend to establish that expression for $M$ at least as a lower bound for the number of moduli of surfaces of genus $p > 3$ (with a simple canonical system), lead us to believe that in fact all the $C_{12}$ defined above are double curves of actual irreducible $F_8$ (each of $\infty^{13}$ of them). The result thus reached inductively can be confirmed by \textsc{Franchetta}'s method, and so the count of moduli for this class of surfaces, according to the formula written above, is also confirmed, at least plausibly. First, we see that \textit{there actually are irreducible canonical surfaces $F_8$ with \Pg{282}a double $C_{12}$}, at least when this $C_{12}$ is a double curve of a rational surface $F'_8$ that also has an isolated quadruple point. The $F_8$ thus associated with a rational $F'_8$ are obtained by combining $F'_8$ linearly with the surfaces made up of the subadjoint $\Phi_3$ and an $F_5$ through the same $C_{12}$. As for the actual existence of the rational $F'_8$, we prove it by using their representing system in the plane, a linear system $\infty^3$ of curves of genus $p^{(1)} = 9$ with a self-residual characteristic series. Such a system can be defined, for example, by the curves of the eleventh order $C_{11}\,(A_1^3\Dots A_{12}^3\ B_1\Dots B_5)$, where the 17 points $A$ and $B$ lie on a fundamental curve of the seventh order $K_7\,(A_1^2\Dots A_{12}^2\ B_1\Dots B_5)$. \NP{} Having thus proved that irreducible canonical surfaces $F_8$ exist, we are also led to grant that the \textit{number of moduli} on which they depend is exactly
\[ M = 10p - 2p^{(1)} + 12 = 34, \]
and hence that all the $C_{12}$ found by solving the bisection problem explained above are in fact double curves of canonical surfaces $F_8$. This assertion is justified at least if we grant that imposing a quadruple point on our $F_8$ entails 17 conditions and no fewer, for in this way we recover the number $(34 - 17 = 17)$ of absolute invariants of the rational $F'_8$, as it can be found from the plane representation.

\textit{Note.} -- For $p = 4$ and $p^{(1)} = 9$ too, we meet multiple canonical surfaces, which can give rise to several cases. We will point out just two cases. The first is the double $F_4$ with plane sections of genus 2 (that is, with a double line) and a branch curve of order 12, which can be represented on the \textit{double plane with a branch curve $C_{14}$ of order $14$ having a 6-fold point $O$ and $8$ quadruple points, $A_1A_2\Dots A_8$}. Here the canonical curves have as their (double) images the quartics through $O^2A_1A_2\Dots A_8$, so we have precisely
\[ p = 4 \qquad \text{and} \qquad p^{(1)} = 9. \]

It is easy to see that this double plane, or the corresponding $F_4^2$, falls as a \textit{special case within the family of surfaces with $p = 4$ and $p^{(1)} = 9$} defined by the simple $F_8$. This follows with complete certainty from counting the moduli, for the number of projective invariants of the branch curve $C_{14}$ of this double plane is
\[ 119 - 19 - 64 - 8 = 28, \]
and this falls short of the number of moduli of the family to which the $F_4^2$ belong, for we certainly have
\[ M \geq 9p - 2p^{(1)} + 12 = 30. \]

\leavevmode \Pg{283}A second notable case in which, for $p = 4$ and $p^{(1)} = 9$, we encounter a multiple canonical surface is that of the double cubic $F_3$, with a branch curve of order 16, which can be represented on the \textit{double plane with branch curve $C_{12}$ having $4$ quadruple points, $A_1A_2A_3A_4$, and $2$ $[3,3]$ points: $B_1$ and $B_2$}. Here the images of the canonical curves $K$ are given by the cubics through $A_1A_2A_3A_4B_1B_2$, and there are two base points of $|K|$ corresponding to $B_1$ and $B_2$. Our double planes depend on 32 invariants or moduli. We will not stop to investigate whether or not they fall within the family defined by the simple $F_8$, which have $10p - 2p^{(1)} + 12 = 34$ moduli.

\Sec{sec.VIII.6}{6}{Surfaces with $p = 4$ and $p^{(1)} > 9$.}{Surfaces with p = 4 and p⁽¹⁾ > 9}

The difficulties that already appear in constructing the canonical surfaces $F_8$, with $p = 4$ and $p^{(1)} = 9$, grow as we pass to higher values of $p^{(1)}$. The method we have followed leads first to the bisection of a linear system on a surface $\Phi_{n-5}$ ($n = p^{(1)} - 1$), a problem that can no longer be solved so simply when the surfaces are not rational. And this case already arises for the $F_9$ with $p^{(1)} = 10$, for here we encounter an adjoint surface $\Phi_4$ of order 4 with
\[ t = 10 \]
double points, and we have to bisect the linear system cut out on $\Phi_4$ by surfaces $F_9$ of order 9 that pass triply through these 10 double points.

The problem that thus arises for $p^{(1)} = 10, 11,\Dots$ leads to the following observations: \NP{} 1) We cannot in general say that the system cut out on a $\Phi_{n-5}$ with $t$ double points by the $F_n$ passing triply through them can be bisected, or even that the bisection gives a uniquely determined system.

2) In any case, we would still have to decide whether the hypothetical curves $C$ of that half-system, all or some of them, are actually double curves of irreducible surfaces $F_n$.

3) From observations 1) and 2) it follows that the (simple) canonical surfaces in ordinary space ($p = 4$, $p^{(1)} = n + 1$), instead of forming a single continuous system, may give rise, for $n > 8$, to more than one distinct family (perhaps with the same number of moduli $M = 10p - 2p^{(1)} + 12 = 50 - 2n$). This circumstance \Pg{284}can come as no surprise to anyone who has already seen that, for the smaller values of $n$, there are several distinct families of surfaces with genera $p$ and $p^{(1)}=n+1$, corresponding to multiple canonical surfaces.

In any case, if the formula $M=50-2n$ just given is correct for the larger values of $n$, we would find the upper limit for $n$ to be $n=25$, and hence $p^{(1)}=26\Sic{172}$.

But we cannot assert that these limits are actually reached, or even that they cannot be exceeded. Franchetta's method, which makes the construction of the surfaces $F_n$ depend on that of the rational surfaces $F'_n$ with an isolated quadruple point, guarantees the actual existence of the canonical surfaces $F_n$ only up to order $n=10$.

4) Although the outcome of this analysis is somewhat negative, leaving the most vital problems unsolved, the analysis itself does succeed in confirming Noether's intuition that surfaces cannot in general have independent numerical characters other than $p_a$ and $p^{(1)}$; indeed, the simple canonical surfaces $F_n$ (considered here for the value $p=4$) do not seem to give rise to any other numerical characters that do not depend on $p_a$ and $p^{(1)}$, since all the characters of the double curve (defined by a bisection on the adjoint $\Phi_{n-5}$) will turn out to be completely determined. We should, however, add a qualification for the multiple canonical surfaces $F_n$ if they can give rise (even for higher values of $p^{(1)}$) to families distinct from those of the simple surfaces: here a new character would enter, the order of multiplicity $m$ of $F_n$ or, alternatively, the number $s$ of base points of the pure canonical system, since
\[ nm+s=p^{(1)}-1. \]

\Sec{sec.VIII.7}{7}{Canonical surfaces with $p=5$ and $p^{(1)}=9$.}{Canonical surfaces with p=5 and p⁽¹⁾=9}

The method we sketched earlier for constructing canonical surfaces of genus $p=4$ in ordinary space $S_3$ can also be used to construct surfaces of genus $p>4$: without leaving ordinary $S_3$, we will be able to construct non-normal canonical surfaces there, projections, from external points, of normal canonical surfaces in a hyperspace.

The simplest example occurs for $p=5$ and $p^{(1)}=9$. Here we are dealing with a canonical surface $F'_8$, of order $p^{(1)}-1=8$, which must have a twelfth-order double curve $C_{12}$ lying on the adjoint cubic surface $\Phi_3$. When $p=4$, $\Phi_3$ must have \Pg{285}4 double points, and $C_{12}$ comes from bisecting the linear system of curves $C_{24}$ cut out on $\Phi_3$ by the eighth-order surfaces that pass triply through these 4 points; for $p=5$, on the other hand, we find $t=0$; thus we have an entirely general cubic surface $\Phi_3$, and on it we must halve the system of curves $C_{24}$ that are complete intersections with surfaces of order 8. This leads to curves $C_{12}$ that are complete intersections of $\Phi_3$ with fourth-order surfaces $F_4$; and each curve $C_{12}$ is in fact a double curve for $\infty^{14}\Sic{173}$ surfaces $F'_8$. Each of these surfaces $F'_8$, having $\infty^4$ adjoint surfaces $\Phi_4$ (through $C_{12}$), appears as the projection, from an external point, of a normal canonical surface $F_8$ in the space $S_4$. We see at once that the normal canonical surface $F_8$ in $S_4$ is the complete intersection of a three-dimensional quadric $V_3^2$ and a fourth-order variety $V_3^4$. Indeed, the system of surfaces $\Phi_4$ adjoint to $F'_8$ in the space $S_3$ represents a fourth-order monoid $V_3$, which projects birationally from its triple point $O$ (corresponding to $\Phi_3$ through $C_{12}$) onto the space $S_3$. The eighth-order surfaces $F'_8\Sic{174}$ passing doubly through $C_{12}$ are thus seen to be images of the complete intersections of this monoid with the quadrics $V_3^2$. Let us add that an $F_8$ in $S_4$ lies on $\infty^{15}$ fourth-order varieties $V_3^4$, one of which has a triple point at an assigned point of that same space.

We conclude, then: \textit{surfaces of genus $p=5$ and of absolute linear genus} $p^{(1)}=9$ (with an irreducible, simple canonical system without base points) \textit{can in general be represented on canonical surfaces $F_8$ in the space $S_4$, complete intersections of a quadric and a fourth-order variety.}

Let us add that these canonical surfaces $F_8$ in $S_4$ have 44 absolute invariants, and so we find once again that the number of \textit{moduli} on which the surfaces with $p=5$ and $p^{(1)}=9$ depend is given by the formula
\[ M=10p-2p^{(1)}+12=44. \]

Any other surface, distinct from the canonical one, with the characters $p=5$, $p^{(1)}=9$ (and with a pure canonical system that is irreducible and simple) can readily be transformed into the canonical surface $F_8$. For example, consider the sixth-order surface $F_6$ with a double conic $C$ in ordinary space $S_3$. This $F_6$ is the projection onto $S_3$ of a surface $F_8$ that has a double point $O$ and is the complete intersection of a quadric $V_3^2$ (represented on $S_3$ by the second-order surfaces through $C$) and a fourth-order variety $V_3^4$; indeed, taken together with the plane of $C$ counted twice, $F_6$ forms a particular $F'_8$ passing four times through the conic $C$.

\Opens{286}%
\Sec{sec.VIII.8}{8}{Surfaces with $p = 5$ and $p^{(1)} = 10$.}{Surfaces with p = 5 and p⁽¹⁾ = 10}

Turning now to surfaces $F$ with $p = 5$ and $p^{(1)} = 10$ (with an irreducible, simple canonical system), we will first give an example in which it is easy to construct the corresponding canonical surface $F_9$, of order 9 ($= p^{(2)} = p^{(1)} - 1$), in the space $S_4$. Indeed, consider in $S_3$ the $F = F_6$ of the sixth order with 5 triple points $A_1A_2\Dots A_5$, for which we have precisely $p = 5$ and $p^{(1)} = 10$. The quadrics in $S_3$ passing simply through those 5 points are the surfaces $\Phi_2$ ($= \Phi_{n-4}$) adjoint to $F_6$ ($= F_n$), and cut out the canonical curves on $F_6$. Now the system of these $\Phi_2$ represents a cubic variety $V_3^3$ in the space $S_4$, a special $V_3^3$ (studied by \textsc{Segre} and \textsc{Castelnuovo}) with 10 double points corresponding to the 10 edges of the pentahedron $A_1A_2\Dots A_5$. On this $V_3^3$, the cubic varieties of $S_4$ (which in general pass through none of the double points) cut out surfaces $F_9$ of the ninth order, whose images in $S_3$ are the $F_6$ passing triply through $A_1A_2\Dots A_5$. Thus $F_6$ in $S_3$ can be transformed into a canonical surface $F_9$ in $S_4$, the complete intersection of two cubic varieties of this space, one of which is a $V_3^3$ with 10 double points.

But the $F_6$ with 5 triple points from which we started form only a particular family of surfaces with $p = 5$ and $p^{(1)} = 10$, and it is clear that any other surface with these characters will in general give rise to a canonical $F_9$ in $S_4$ that is the complete intersection of two cubic varieties. For on such an $F_9$ we can easily see that the $\infty^{34}$ cubic varieties of $S_4$ cut out a complete linear system (adjoint to the system cut out by the quadrics) of dimension 32. \NP{} On the other hand, all the $F_9$ in $S_4$ that are complete intersections of two cubic varieties form a continuous system with the same characters $p = 5$ and $p^{(1)} = 10$, so we can say that the \textit{general type of simple surface corresponding to the genera $p = 5$ and $p^{(1)} = 10$ is the surface $F_9$ in $S_4$ that is the complete intersection of two cubic varieties}. This surface depends on
\[ 2 \cdot 34 - 2 - 24 = 42 \]
absolute invariants and therefore has $M$ moduli:
\[ M = 10p - 2p^{(1)} + 12 = 42. \]

It is interesting to see how this canonical surface can be constructed by the method explained in the preceding sections, starting from a projection of it of the same order, which is a non-normal canonical surface $F'_9$ in the space $S_3$ with a double curve $C_{18}$ of order 18 lying on a surface of the fourth order $\Phi_4$. For this purpose, notice that the projection $F'_9$ of an $F_9$ from an external point $O$ must have $t = 6$ triple points, $B_1B_2\Dots B_6$, \Pg{287}which correspond to the 6 lines through $O$ on the cubic variety that passes through $F_9$ and $O$ itself\Note{1}{s155R-1}{It is well known and obvious that on a $V_3^3$ in $S_4$ there are 6 lines through a point $O$ on it. They lie on the surface cut out on $V_3^3$ by the tangent space $S_3$ at $O$, and therefore lie on the quadric cone osculating this surface at $O$.}, and therefore lie on a conic $C_2$\Note{2}{s155R-2}{One might think a priori that the surfaces of the fourth order with 6 double points on a conic form a system contained in a larger system of $\Phi_4$ with 6 double points that no longer lie on a conic. In fact, the surfaces of the fourth order with 6 double points fall into several continuous systems $\infty^{28}$, one of which cannot be enlarged and consists precisely of the $\Phi_4$ with their 6 double points on a conic. To see at once that there are $\Phi_4$ with 6 double points not lying on a conic, fix 5 double points in general position, $A_1$, $A_2,\ldots,$ $A_5$, and then impose a double point (in an unassigned position) on the $\Phi_4$ of the linear system of dimension $34 - 20 = 14$ thus defined. This gives $\infty^{28}\Phi_4$ with 6 double points not lying in a plane. But, on the other hand, if a $\Phi_4$ is required to have a tangent plane along a conic $C$, the $\infty^4$ sextics cut out on $\Phi_4$ by the quadrics through $C$ (including $\infty^3\Sic{176}$ quadrics that break up into the plane of $C$ and another, variable plane) will meet $C$ in 6 fixed points, which turn out to be double points of $\Phi_4$. Now it is easy to see that requiring a tangent plane along a conic imposes precisely 6 conditions on $\Phi_4$ (which can be expressed by requiring that $\Phi_4$ contain a conic self-residual with respect to the system of plane sections). It follows that the $\Phi_4$ with 6 double points on a conic also form a continuous system $\infty^{28}$ of surfaces of the fourth order with 6 double points. \NP{} We believe that on a $\Phi_4$ with 6 double points not lying on a conic, it is not generally possible to bisect the system cut out by the surfaces of the ninth order passing triply through the 6 points. The problem would have to be examined by representing $\Phi_4$ on a double plane, by projection from one of its double points.}.

Now we see that the double $C_{18}$ of $F'_9$ must belong to a system that is half the one cut out on the adjoint $\Phi_4$ by the surfaces of the ninth order passing triply through the 6 points $B_1B_2\Dots B_6$, which are double points of $\Phi_4$. The bisection of this system $|C_{36}|$ follows easily once we notice that the $C_{18}$ of the required half-system can be defined as the curves belonging to the sum of the system $|C_{16}|$, cut out on $\Phi_4$ by the general surfaces of the fourth order passing through $B_1B_2\Dots B_6$, and the conic $C_2$ along which the plane of $C_2$ touches $\Phi_4$. \NP{} The $\Phi_4$ is a regular surface of genus 1 with a canonical curve of order zero, and so every linear system without base points (at simple points) on it has dimension equal to the genus $\pi$. Thus the system $|C_{16}|$, of degree $64 - 2 \cdot 6 = 52$, has both genus and dimension equal to $26 + 1 = 27$. Adding to $|C_{16}|$ the conic $C_2$ of genus 0, which meets $C_{16}$ (away from $B_1B_2\Dots B_6$) in 2 points, gives $C_{18}$ of genus
\[ \pi = 27 + 0 + 2 - 1 = 28. \]

\leavevmode \Pg{288}So the dimension of the system $|C_{18}|$ is also 28, and is one more than that of the system $|C_{16}|$ with the fixed conic $C_2$ added to it: this means that the system $|C_{18}|$ is irreducible. So on $\Phi_4$ with 6 double points $B_1B_2\Dots B_6$ on a conic, we have found $\infty^{28}$ curves $C_{18}$, generally irreducible, with 6 triple points at $B_1B_2\Dots B_6$, which are a priori ``possible'' double curves of non-normal canonical surfaces $F'_9\Sic{178}$. Assume that among these $C_{18}$ there are $\infty^x$ $(x\leq 28)$ through which actual irreducible surfaces $F'_9$ pass doubly. Each of these $C_{18}$ is then a double curve of $\infty^5 F'_9$ that are irreducible, since there is already one, and hence $\infty^4 F'_9$ that break up into $\Phi_4$ and an $F_5$ through the curve. So there will be $\infty^{x+5} F'_9$ with a double curve $C_{18}$ lying on a given $\Phi_4$ (with 6 double points on a conic). But there are $\infty^{14}\Phi_4$ with the same 6 double points, and by varying these we get $\infty^{28}\Phi_4$, so in the space $S_3$ there will be $\infty^{28+x+5}F'_9\Sic{179}$. Among them, $\infty^{15}$ are projectively identical to a given one, and $\infty^{19}$ are birationally identical, corresponding to projections of the $F_9$ of $S_4$ from $\infty^4$ different centers. Thus the number of birationally distinct $F'_9$ and $F_9$, that is, the number of moduli of these canonical surfaces, is
\[ M=28+x+5-19=x+14, \]
and since on the other hand we know that
\[ M=42, \]
it follows that
\[ x=28. \]

This means that ``\textit{all the curves $C_{18}$ found by the bisection indicated above are double curves of non-normal canonical surfaces $F'_9$ that actually exist and are generally irreducible}''.

We end by putting to the reader a few

\textit{Questions.} -- Whether among the surfaces with a simple canonical system, for $p=5$ and $p^{(1)}=10$, there are or are not surfaces on which this system has a base point, leading therefore to canonical surfaces $F_8$ in $S_4$, or $F'_8$ in $S_3$, with a double curve $C_{11}$ of order 11. And whether such surfaces fall as special cases within the family of the $F_9$, or the $F'_9$, with 42 moduli, which we have described. Whether, on the other hand, the family of the $F_9$, or the $F'_9$, includes as special cases surfaces on which the canonical system (with a base point) is composed with a rational involution $I_2$, that is, $F_8$ that reduce to double $F_4$, representable on a double plane with a branch curve $C_{12}$, of order 12, having 4 quadruple points and one $[3,3]$ point: notice that this double plane has exactly the characters $p=5$ and $p^{(1)}=10$, and depends on only 41 moduli.

\leavevmode \Pg{289}\textit{Note.} -- Turning to the case $p=5$ and $p^{(1)}=11$, consider now the \textit{double plane with branch curve $C_{12}$ having 3 quadruple points and 2 $[3,3]$ points, which has genera $p=5$ and $p^{(1)}=11$ and a (non-simple) canonical system with 2 base points}: this double plane, which leads to a canonical double quartic with branch curve $C_{18}$, depends on 40 moduli. If the simple canonical surfaces $F_{10}$ in $S_4$ (with $p=5$ and $p^{(1)}=11$) likewise depend on $M=10p-2p^{(1)}+12=40$ moduli, this means that, as seems likely, we will have for $p=5$ and $p^{(1)}=11$ \textit{two distinct families} of surfaces: the $F_{10}$ and the double $F_4$ just described. Here we should point out that simple canonical $F_{10}$ in the space $S_4$ certainly exist. Particular $F_{10}$ (with a double line) can be found starting from an $F_6$ in ordinary space with 4 triple points and 1 tacnode.

\Sec{sec.VIII.9}{9}{The surfaces on a variety of 3 or more dimensions.}{The surfaces on a variety of 3 or more dimensions}

Rather than continue the analysis of the preceding sections, we prefer to show how notable examples of canonical surfaces in hyperspace can be found by direct construction, in connection with the geometry of varieties of more than 2 dimensions.

When we pass from surfaces to varieties of 3 or more dimensions, we encounter three kinds of properties:

1) properties of a general kind, which present themselves as a natural extension of those of curves and surfaces and may therefore be taken as known; some of these are already pointed out by \textsc{M. Noether} in his fundamental memoir in Math. Ann., vol.~8;

2) properties more or less foreseen or foreseeable as extensions of those of surfaces, but which may call for less obvious and sometimes even difficult proofs;

3) altogether new and unexpected properties that have no counterpart in the theory of surfaces\Note{1}{s156R-1}{As an example we recall the results of \textsc{Fano} and \textsc{Enriques} on questions of rationality; non-rational involutions of space; various types of varieties containing a congruence of rational curves, etc. \NP{} Among the works on the geometry of varieties we cite: \textsc{F. Severi}, \textit{\Lang{italian}{Fondamenti per la geometria sulle varietà algebriche}} (Rend. del Circ. Mat. di Palermo, vol.~XXVIII, 1909). \textsc{A. Rosenblatt}, \textit{\Lang{italian}{Varietà algebriche a tre e più dimensioni}} (Atti del Congresso Internazionale dei Matematici, 1928), which is a full survey of the results reached in this field. It also contains extensive bibliographical references. \textsc{B. Segre}, \textit{\Lang{french}{Quelques résultats nouveaux dans la géométrie sur une $V_3$ algébrique}} (Mémoires de l'Académie R. de Belgique 2\textsuperscript{nd} ser., vol.~XIV, 1936).}.

\leavevmode \Pg{290}We will consider only the first kind of problems, concerning the general theory of linear systems of surfaces on a three-dimensional variety, the adjoint systems, the canonical system, and the invariants to which it gives rise.

For simplicity, we take a three-dimensional variety $V$, free of singularities in a suitable hyperspace, and consider linear systems of surfaces on it with no base points or base curves. A surface $F$ on $V$ belongs in general to a complete linear system $|F|$, and we can operate on such systems---as on linear systems of curves on a surface---by \textit{addition and subtraction}.

If the system $|F|$ has dimension at least three, every triply infinite system contained in $|F|\Sic{180}$ will have a \textit{Jacobian surface} $F_j$, the locus of the double points of its surfaces; the $F_j$ for the various systems wholly contained in $|F|$ are \textit{equivalent} to one another and determine a complete linear system: the \textit{Jacobian system} of $|F|$, which we will denote by $|F_j|$. \NP{} As with systems of curves on a surface, we have the \textit{fundamental theorem} expressed by the relation:
\[ |(F+\Phi)_j|=|F_j+4\Phi|=|4F+\Phi_j|. \]
And the difference
\[ |F_j-4F| \]
defines the \textit{canonical system} of $V$\Note{1}{s157L-1}{It hardly needs saying that the canonical surfaces, defined in this way with respect to birational transformations on the variety $V$, must not be confused with \textit{projectively canonical} surfaces, which are defined, in a space $S_{p-1}$, by the property that their hyperplane sections are canonical curves (of the surface itself).}, effective or virtual, while the \textit{adjoint system} to $F$ is given by
\[ |F'|=|F_j-3F|. \]

If the variety $V_n$ of order $n$ belongs to the four-dimensional space $S_4$, it will in general have a double surface $\Gamma$, whose points correspond to the \textit{neutral pairs} of the system of hyperplane sections on a transformed variety. Unless there are more complicated singularities, the canonical system is cut out by the \textit{adjoint varieties} $\Phi_{n-5}$ of order $n-5$, defined simply by passing through the double surface $\Gamma$. The adjoints $\Phi_{n-4}$, on the other hand, will cut out on $V_n$ the surfaces adjoint to the hyperplane sections.

When the variety $V_n$ in $S_4$ has higher singularities, that is, a multiple surface of order $i>2$ or an $i$-fold curve $(i>2)$ or an isolated $i$-fold point $(i>3)$, the varieties $\Phi$ \textit{adjoint} to \Pg{291}$V_n$ will in general be defined by the conditions that they pass $i-1$ times through every $i$-fold surface, $i-2$ times through an $i$-fold curve, and $i-3$ times through an isolated $i$-fold point.

On a three-dimensional variety $V$ (whether or not it lies in a space $S_4$), the surfaces $F'$ of the system adjoint to a system $|F|$ cut out canonical curves on a generic $F$; conversely, this property characterizes the adjoint surfaces $F'$ when the system $|F|$ has no fundamental surfaces.

The characters of the canonical system give a corresponding set of \textit{invariant characters} of $V$ itself, which \textsc{Noether} had already encountered. They are:

1) the dimension of the canonical system plus one, that is, the number of linearly independent canonical surfaces, which is the \textit{principal geometric} genus $P$ (or $P_g$) of $V$;

2) the geometric genus $p_g$ and the linear genus $p^{(1)}$ of the canonical surfaces, which are defined as the \textit{surface genus $p_g$ and linear genus $p^{(1)}$}, respectively, of the variety $V$.

The genus $x$ of the curve $K$ in which two canonical surfaces intersect, and the degree $y$ of the canonical system (the number of points common to 3 canonical surfaces), give no new characters of $V$, since they can be expressed in terms of the preceding ones by the formulas
\[ \begin{aligned} 2x+y-1&=p^{(1)}\\ 4y&=p^{(1)}-1=p^{(2)}, \end{aligned} \]
which express the fact that $|2K|$ is the canonical system of the canonical surface. Thus there are only three independent characters, as \textsc{Noether} already noted.

Alongside the geometric characters we can define the numerical characters of $V$: the \textit{principal arithmetic genus} $P_a$ and the \textit{surface arithmetic genus} $p_a$\Note{1}{s157R-1}{Cf.~\textsc{Severi}, loc. cit.}.

It follows from what we have said that if a surface $F$ in $S_4$ is the complete intersection of two varieties $V^m$ and $V^n$ of orders $m$ and $n$, with no singularities on $F$, its canonical system is cut out by the varieties of order $m+n-5$\Note{2}{s157R-2}{Cf.~\textsc{Severi}, \textit{\Lang{italian}{Su alcune questioni di postulazione.}} Rend. Circ. Mat. di Palermo, vol.~XVII, 1903.}; this extends Noether's well-known theorem for space curves\Note{3}{s157R-3}{Cf.~\textsc{Enriques--Chisini}, op. cit., Book~V, Chapter~V, \S~41 (vol.~III, p.~528).}.

If $F$ is not the complete intersection of $V^m$ and $V^n$, but the two also meet in another surface $F^x$, then the canonical system on $F$ is cut out by the varieties of order $m+n-5$ that pass through $F^x$. \NP{}\leavevmode \Pg{292}Similarly, if in space of $r$ dimensions we have $r-2$ hypersurfaces (varieties of $r-1$ dimensions), of orders $n_1,n_2,\Dots,n_{r-2}$, with no singularities, whose intersection is a composite surface $F+F^x$, the canonical curves on $F$ are cut out by the hypersurfaces of order $n_1+n_2+\Dots+n_{r-2}-r-1$ passing through $F^x$.

\Sec{sec.VIII.10}{10}{Examples of canonical surfaces in hyperspace.}{Examples of canonical surfaces in hyperspace}

The preceding notions lead to simple examples of projectively canonical surfaces in hyperspace. First consider, in the space $S_4$, the complete intersection of two varieties $V^m$ and $V^n$ with no singular points. This will be a canonical surface if
\[ m+n-5=1, \]
since, as we have said, the hyperplanes will cut out the canonical curves on it. Here we recover the two types already indicated above: the surface $F_8$, the intersection of a quadric and a variety $V_3^4$, for which $p=5$ and $p^{(1)}=9$; and the surface $F_9$, the intersection of two cubic varieties, for which $p=5$ and $p^{(1)}=10$.

More generally, the complete intersections of $r-2$ hypersurfaces, of orders $n_1,n_2,\Dots,n_{r-2}$, will be canonical surfaces in the space $S_r$ when these orders $(\geq 2)$ are such that
\[ n_1+n_2+\Dots+n_{r-2}-r-1=1, \]
that is,
\[ n_1+n_2+\Dots+n_{r-2}=r+2. \]

Taking into account that we must have $n_i\geq 2$, this relation gives some notable canonical surfaces, such as the following.

In the space $S_5$ we have the surface $F_{12}$ with $p=6$ and $p^{(1)}=13$, the complete intersection of two quadrics and a cubic variety. And in the space $S_6$ we have $F_{16}$ with $p=7$ and $p^{(1)}=17$, the complete intersection of 4 quadrics.

These examples fall into more general families of canonical surfaces. They can be defined by intersecting a normal three-dimensional variety in hyperspace with a hypersurface of order 3 if its curve sections are elliptic, or of order 2 if they are projectively canonical.

Take the varieties $V_3^n$ in the space $S_r$, with $n=2r-4$, having projectively canonical curve sections\Note{1}{s158L-1}{Varieties of this type are the cones that project a surface with all its genera equal to 1 from a point outside the space containing it. For the first values of the order, these cones lie in larger families of varieties with no singular points. In any case, the argument in the text seems to extend to the cones as well, with slight modifications.}, and suppose that the varieties have no singular points. \Pg{293}Note that their hyperplane sections $F$ are surfaces of genus 1 with a canonical curve of order zero, so the system $|F'|$ adjoint to $F$ consists of just the surface of order zero. Consequently the system adjoint to $|2F|$ is
\[ |(2F)'|=|F|; \]
thus the surfaces $F$, that is, the hyperplanes of the space $S_r$, cut out canonical curves on the surfaces of $|2F|$, that is, on the intersections with quadrics.

As for the varieties $V_3^n$ in the space $S_{n+1}$ $(n>3)$ with elliptic curve sections\Note{1}{s158R-1}{Three-dimensional varieties with elliptic curve sections are classified in the note by \textsc{F. Enriques}, \textit{\Lang{italian}{Sui sistemi lineari di superficie algebriche le cui intersezioni variabili sono curve ellittiche.}} Rendic. Acc. Lincei, May--June 1894. Cf.~Math. Annalen, vol.~46.}, they are rational since their sections are normal. It is enough to note that their intersections with quadrics, and hence the surfaces of the system $|2F|$, twice the system $|F|$ of hyperplane sections, are surfaces with genera equal to 1 and with a canonical curve of order zero: indeed, the surfaces of $|2F|$ have as hyperplane sections curves of order $2n$, of genus $n+1$, lying in spaces of $n$ dimensions, and hence canonical curves. It follows that the system $|2F|$ has the surface of order zero as its only adjoint surface, and therefore the system adjoint to $|3F|$ is
\[ |(3F)'|=|F|\Sic{182}, \]
so that the surfaces $F$, that is, the hyperplanes of the space $S_{n+1}$, cut out the canonical curves on the intersection of $V_3^n$ with a cubic variety.

In conclusion, we have obtained \textit{two series of canonical surfaces of genus $p$ in the space $S_{p-1}$}:

1) \textit{the surfaces $F_{3p-6}$, of order $3p-6$ $(r=p-1,n=p-2\Sic{183})$, with $p^{(1)}=3p-5$, complete intersections of a cubic hypersurface with a normal rational variety with elliptic curve sections, $V_3^{p-2}$}; \NP{} 2) \textit{and the surfaces $F_{4p-12}$, of order $4p-12$, with $p^{(1)}=4p-11$ $(r=p-1,n=2p-6)$, complete intersections of a quadric with a variety $V_3^{2p-6}$ with projectively canonical curve sections}.

Later we shall see other classes of canonical surfaces defined on three-dimensional varieties with rational curve sections. Here we shall spend no more time on constructing canonical surfaces in hyperspace, and shall simply point to recent works that bear in one way or another on the subject and carry the investigation further by constructing other interesting examples: \textsc{G. Fano}, ``\Lang{italian}{Superficie algebriche e varietà a 3 dimensioni a curve sezioni canoniche}'', Atti Acc. Lincei, 1936; ``Su alcune varietà \Pg{294}algebriche a 3 dimensioni aventi curve sezioni canoniche'' in ``\Lang{italian}{Scritti matematici offerti a L. Berzolari}'', p.~329 (1936); ``\Lang{italian}{Sulle varietà algebriche a tre dimensioni a curve sezioni canoniche}'', Mem. Acc. d'Italia, 1937.

\textsc{L. Godeaux}, ``\Lang{french}{Sur la construction d'une surface canonique}'', Bull. de la Soc. Math. de Liège 5, (1936); ``\Lang{french}{Sur une surface canonique appartenant à la variété de Segre représentant les couples de points de deux plans}'', Bull. de l'Académie Belgique, 22, (1936); ``\Lang{french}{Sur les surfaces algébriques dont les sections hyperplanes sont des courbes canoniques}'', I, II, III, Bull. de la Soc. Math. de Liège, 6, (1937), ``\Lang{french}{Construction d'une surface canonique du septième ordre}'', Bull. de la Soc. des Sciences de Liège, 1944; ``\Lang{french}{Construction d'une surface canonique du huitième ordre}'', Bull. des Sciences math., 1944; ``\Lang{french}{Construction d'une surface canonique du neuvième ordre}'', Bull. de l'Acad. de Belgique, 1944.

\textsc{P. Bourniat}, ``\Lang{french}{Note sur quelques surfaces canoniques et sur des surfaces de genre un}'', Bull. de l'Acad. de Belgique 5, 22, (1936); ``\Lang{french}{Note sur quelques surfaces canoniques}'', Acad. de Belgique 3, 22, (1936); ``\Lang{french}{Sur des hypersurfaces et variétés canoniques}'', Acad. de Belgique (5), 23, (1937).

\textsc{E. A. Maxwell}, ``Regular canonical surfaces of genus three and four'', Proc. Cambridge phil. Soc., 33, (1937.)

\Sec{sec.VIII.11}{11}{The least value of the linear genus in relation to the surface genus.}{The least value of the linear genus in relation to the surface genus}

Already from the construction of canonical surfaces it is clear that the (absolute) linear genus $p^{(1)}$ of a surface cannot fall below a certain minimum for a given surface genus $p$ (or $p_g$), at least if the canonical curves are irreducible, which rules out surfaces with $p^{(1)}=1$ when $p>2$. We now propose to prove, without exception, that \textit{for surfaces with $p^{(1)}>1$ the minimum value of $p^{(1)}$ in relation to $p$ or $p_g$ $(>2)$ is given by}
\[ p^{(1)}=2p-3. \]

In other words, we have
\[ p^{(1)}\geq 2p-3, \]
or, what amounts to the same thing,
\[ p\leq \frac{p^{(1)}+3}{2}: \]
\textit{the maximum of $p$ for a given $p^{(1)}$ $(>1)$ is $\dfrac{p^{(1)}+3}{2}$}.

This inequality was established by \textsc{Noether}, in the case of irreducible (pure) canonical curves, in his memoir in Math. \Pg{295}Ann., vol.~8 (1875). If the canonical curves $K$ are assumed to be irreducible, it follows from Clifford's theorem, which says that the order of a special series $g_n^r$ on any curve satisfies $n\geq 2r$\Note{1}{s159R-1}{Cf.~\textsc{Enriques--Chisini}, op. cit., Book~V, Chapter~I, \S~11 (vol.~III, p.~87).-}. Indeed, for the characteristic series of the system $|K|$ the degree is $n=p^{(1)}-1$ and the dimension is $r=p-2$, so that
\[ p^{(1)}-1\geq 2p\Sic{184}-4. \]

But the same inequality holds however reducible we allow the canonical curves $K$ to be, provided the variable part breaks up into curves of genus $\pi\geq 3$. First, if their variable components $k$ are irreducible, their degree satisfies $n\leq p^{(1)}-1$ (Chapter~IV, \S~18), while the dimension of $|k|$ is the same as that of $|K|$, namely $p-1$; so we have
\[ n\geq 2p-4 \]
and a fortiori
\[ \begin{aligned} p^{(1)}-1&\geq 2p-4\\ p^{(1)}&\geq 2p-3. \end{aligned} \]
If, on the other hand, the variable curves $k$ are assumed to be composed with $p-1$ curves of a pencil, of genus $\pi\geq 3$, the genus of $|k|$ $(\leq p^{(1)})$ will be
\[ \geq (p-1)(\pi-1)+1; \]
it follows that
\[ p^{(1)}\geq 2p-1. \]
Now \textit{if for a surface the genus $p$ $(>2)$ attains the maximum $p=\dfrac{p^{(1)}+3}{2}$ $(p^{(1)}>2)$, the canonical curves are irreducible and hyperelliptic.}

Indeed, if the $K$ are irreducible, the characteristic series $g_n^r$ on a $K$ $(n=p^{(1)}-1,r=p-2)$ must satisfy $n=2r$, which implies precisely that $K$ is hyperelliptic\Note{2}{s159R-2}{Cf.~\textsc{Enriques--Chisini}, op. cit., Book~V, Chapter~I, \S~12, vol.~III, p.~97.}. If the $K$ were reducible, we would repeat the argument for their variable components, which are certainly irreducible (otherwise $p^{(1)}\geq 2p-1\Sic{185}$): the $K$ thus turn out to be hyperelliptic and lead to a double canonical surface, birationally equivalent to the double plane described below, from which it follows a posteriori that $|K|$ has no fixed components. \NP{} It is notable that for our surfaces with maximum $p$ this also rules out the possibility that the pure canonical curves $K$ contain fixed exceptional components, that is, that $|K|$ has any base point (on a model with no exceptional curves): indeed, if there are $r$ base points, we have
\[ p^{(1)}\geq 2p-3+r\Sic{186}. \]

\Goon{} \Pg{296}The canonical surface corresponding to a maximum $p$ $(p^{(1)}=2p-3)$ is a normal surface in $S_{p-1}\Sic{187}$, of order $p-2$, with rational hyperplane sections, and so it can be represented in the plane by a linear system of curves of one of the following types\Note{1}{s160L-1}{Cf.~\textsc{Enriques--Chisini}, Book~V, Chapter~II, \S~22, vol.~III, p.~194.}: \NP{} I) the net of lines,

II) the $\infty^5$ system of conics,

III) the system of curves of order $n$ with a base point $O$ of multiplicity $n-1$, and possibly also one other simple base point distinct from $O$, or several simple base points infinitely near $O$. \NP{} The double planes whose canonical systems have these systems of rational curves as their images are, in order:

I) the double plane with a branch curve $C_8$ of the eighth order: $p=3$, $p^{(1)}=3$;

II) the double plane with a branch curve $C_{10}$ of the tenth order; $p=6\Sic{188}$, $p^{(1)}=9$; \NP{} III) the double plane with a branch curve $C_{2n+6}$ of order $2n+6$ having a $2n$-fold point $O$: $p=2n+1$, $p^{(1)}=4n-1\Sic{189}$; and \NP{} III$'$) special cases of type III) in which the branch curve (whose order, we can assume, cannot be lowered by quadratic transformations) has, in addition to $O$, a 6-fold or 4-fold point, with $p=2n-2$, $p^{(1)}=4n-7\Sic{190}$ in the former case, or $p=2n$, $p^{(1)}=4n-3\Sic{191}$ in the latter. \NP{} Indeed, as we have said, we must rule out those types of double plane for which the characteristic series of the pure canonical system $|K|$ has a fixed point (a base point of $|K|$): as happens, for example, with a point $[5,5]$ or a point $[3,3]$.

For now let us state the result: \textit{surfaces of surface genus $p>2$ with $p^{(1)}>1$ for which the absolute linear genus $p^{(1)}$ attains its minimum, $p^{(1)}=2p-3$, can be represented on a double plane of one of the types} I), II), III) and III$'$)\Note{2}{s160L-2}{Cf.~\textsc{F. Enriques}, \textit{\Lang{italian}{Sopra le superficie algebriche di cui le curve canoniche sono iperellittiche.}} Rendic. Acc. Lincei, series V, vol.~V, p.~191 (1896).}.

Noether's inequality
\[ p\leq \frac{p^{(1)}+3}{2} \]
can be replaced by another, more telling inequality, which holds for surfaces with a simple canonical system $(p>3)$ and was \Pg{297}brought to light by \textsc{Castelnuovo}\Note{1}{s160R-1}{\textsc{G. Castelnuovo}, \textit{\Lang{italian}{Osservazioni intorno alla geometria sopra una superficie.}} Note II. (Rendic. Ist. Lomb., series II, vol.~XXIV, 1891). ``Memorie Scelte'', no.~XVIII.}. \textit{When the canonical system is irreducible and simple, the surface genus ($p$ or $p_g>2$) cannot exceed $\dfrac{p^{(1)}+6}{3}$}; thus we have
\[ p\leq \frac{p^{(1)}+6}{3},\qquad p^{(1)}\geq 3p-6. \]

\Goon{}To prove this inequality it is convenient to start from a lemma of Bertini on the self-residual series $g_n^r$ that a curve of genus $\pi$ can carry. On a curve with such a $g_n^r$, take two groups $G$ and $G'$ of the series having in common a group $\Gamma$ of $r-1$ generic points; if the series is simple (that is, not composed with an involution), $G$ and $G'$ will have no points in common apart from the $r-1$ points of $\Gamma$, and the group $\Gamma$ cannot belong to a linear series $g_{r-1}^s$ of dimension $s>0$. Now the Riemann--Roch theorem says that the group $G$ of the $g_n^r$ imposes $n-r$ conditions on canonical groups required to contain it\Note{2}{s160R-2}{Cf., for example, \textsc{Enriques--Chisini}, loc. cit., Book~V, Chapter~I, vol.~III, p.~85.}. Moreover, the group $G'$ will impose $n-r-(r-1)=n-2r+1$ conditions (not a priori independent) on the canonical groups already containing $r-1$ of its points, and hence on those already required to contain $G$. Thus the number of conditions for a canonical group to contain $G+G'-\Gamma$ is at most
\[ n-r+(n-2r+1)=2n-3r+1. \]

Now there can be no more than one canonical group satisfying these conditions: it is $G+G'$, in which the points of $\Gamma$ are double. Otherwise $\Gamma$ (which consists of $r-1$ generic points of the curve, with $r<\pi$) would have to belong to a series $g_{r-1}^s$ with $s>0$. We deduce that
\[ 2n-3r+1\geq \pi-1, \]
since $\pi-1$ is the number of conditions it takes to determine $G+G'$ within the canonical series.

But since the $g_n^r$ is self-residual,
\[ n=\pi-1, \]
and hence
\[ \pi-3r\geq 0. \]

\leavevmode \Pg{298}Apply this formula to the simple characteristic series of the canonical system on a surface of genera $p$ and $p^{(1)}$, and we shall have
\[ n=\pi-1=p^{(1)}-1;\qquad r=p-2, \]
and therefore
\[ p^{(1)}-3p+6\geq 0. \] \Qed{Q.E.D.}

\textsc{Castelnuovo}, after writing down this inequality, which he deduces from Bertini's very formula, gives actual examples of surfaces with an irreducible simple canonical system for which the genus $p$ attains its maximum for a given $p^{(1)}$, and even succeeds in determining the \textit{whole family of surfaces for which this maximum is attained}. The first examples are:

1) the surface of the fifth order in $S_3$ for which $p=4$ and $p^{(1)}=6$;

2) the canonical surface $F_8$ in four-dimensional space, the intersection of a quadric with a variety of the fourth order, for which, as we have seen, $p=5$ and $p^{(1)}=9$; \NP{} 3) the surface obtained in $S_6$ on the three-dimensional cone of the fourth order that projects a Veronese surface from a point $O$, by intersecting it with a hypersurface of the fourth order that passes through a two-dimensional quadric cone with vertex $O$ lying on the three-dimensional cone:
\[ p=7,\qquad p^{(1)}=15. \]

We leave it to the reader to verify that the $F_{14}$ constructed in this way really is a canonical surface.

\textit{For $p>7$ the simple canonical surfaces of order $p^{(1)}-1$ whose linear genus has the minimum value $p^{(1)}=3p-6$ are obtained by intersecting a simply infinite variety of planes $V_3^{p-3}$ of order $p-3$ in $S_{p-1}$ with a hypersurface of the fourth order, $V_{p-2}^4$, passing through $p-5$ planes of $V_3^{p-3}$.}

We shall just indicate why a surface $F$ of order $3p-7$ obtained in this way really is a canonical surface in $S_{p-1}$. To that end, recall how the variety $V_3^{p-3}$ with rational hyperplane sections\Note{1}{s161L-1}{The three-dimensional varieties with rational curve sections are simply infinite rational series of planes, or cones of the fourth order projecting Veronese surfaces from a point; these cones are represented in ordinary space by quadrics tangent at a point. Cf.~\textsc{F. Enriques}, \textit{\Lang{italian}{Sui sistemi lineari di superficie algebriche ad intersezioni variabili iperellittiche}}. Acc. Lincei, 1893. Cf.~Math. Ann., vol.~46.} is represented in space by projection from $p-4$ of its points: the system representing it consists of $\infty^{p-1}$ surfaces of order $p-3$ passing $p-4$ times through a line $r$ and once through $p-4$ other lines $t$ meeting it, which are the traces of the planes through the centers of projection.

\leavevmode \Pg{299}We may assume that the surface $F$ contains the $p-4$ centers of projection just mentioned, and hence that its image in the representing $S_3$ is a surface $F_{2p-3}$ having $r$ as a $(2p-7)$-fold line\Sic{194} and the $p-4$ lines $t$ meeting it as triple lines. It is then evident that the surfaces $\Phi_{2p-7}$ adjoint to $F_{2p-3}$ break up into the $p-4$ planes $rt$ and a residual surface $\Phi_{p-3}$ of order $p-3$ that passes once through the $p-4$ lines $t$. We see in this way that the hyperplane sections of the normal surface $F$ in $S_{p-1}\Sic{195}$ are the canonical curves, Q.E.D.

\Sec{sec.VIII.12}{12}{Upper bound for the linear genus $p^{(1)}$ in relation to the surface genus.}{Upper bound for the linear genus p⁽¹⁾ in relation to the surface genus}

Both the construction of canonical surfaces and the count of moduli suggest that the linear genus $p^{(1)}$ cannot exceed a certain maximum for a given $p$ ($p_a$ or $p_g$). Although we have not yet managed to establish the maximum that $p^{(1)}$ actually attains, it should be said that a first \textit{inequality} in this direction was written down by \textsc{A. Rosenblatt}\Note{1}{s161R-1}{\textsc{A. Rosenblatt}, \textit{\Lang{french}{Sur quelques inégalités etc.}} Comptes rendus Ac. des Sciences, Paris, vol.~154 (1912).}:
\[ p^{(1)}\leq 16p_a+27. \]

More recently, \textsc{F. Severi}\Note{2}{s161R-2}{Rendic. Circolo Mat. di Palermo, vol.~LVI, p.~79 (1932).}, drawing on a transcendental result of \textsc{Hodge}, arrived at the \textit{inequality}:
\[ p^{(1)}\leq 2p_g+8p_a+11-\varrho, \]
where $\varrho$ denotes the base number: the number of independent continuous systems of curves on the surface with no exceptional curves.

From the geometric point of view the question is still open, even for regular surfaces: returning to the count of moduli that (for $p_a=p_g=p>3$ and for simple canonical surfaces) led us to the formula
\[ M=10p-2p^{(1)}+12+\omega, \]
we have to find the upper bound, and if possible the maximum actually attained, of the superabundance $\omega$. What we have to determine, in fact, is the minimum number of conditions that the group of cuspidal points of a surface of order $n$ imposes on the intersections of the adjoint surfaces of the same order required to contain them.

\Opens{300}%
\Sec{sec.VIII.13}{13}{Canonical systems that belong to an involution.}{Canonical systems that belong to an involution}

The constructions of the preceding sections bring out the fact that the canonical system of a surface of genus $p>3$, even when assumed irreducible, can belong to an involution $I_n$ of order $n\geq 2$, so that the corresponding canonical surface turns out to be multiple. This possibility calls for a few words here.

The simplest case, which we have met in the preceding examples, is when the surface has a rational involution of the second order $I_2$, that is, when it can be represented on the double plane with any branch curve $C_{2n}$ of even order $2n$: in that case---as \textsc{Noether} already observed---the canonical curves (whose images are curves of order $n-3$ taken as double and forming half the system of second adjoints to $C_{2n}$) always belong to the involution $I_2$; the canonical surface is therefore a double rational surface (which may itself reduce to a multiple surface).

It is particularly notable that the surface must have an involution if the linear genus $p^{(1)}$ is assumed to be small enough in relation to $p$: $p^{(1)}<3p-6$. For we found that if the canonical system is irreducible and simple,
\[ p^{(1)}\geq 3p-6. \]

But the converse does not hold, for there are, for example, double planes with $p^{(1)}>3p-6$; for sufficiently large $n$ this is true of the double plane whose branch curve $C_{2n}$ is entirely free of singularities, for which
\[ p=\frac{n(n-3)}{2}+1,\qquad p^{(1)}=2(n-3)^2+1, \]
where the ratio $\frac{p^{(1)}}{p}$ tends to 4 in the limit $n=\infty$.

Double canonical surfaces always correspond to surfaces with an involution of the second order $I_2$, but this \textit{involution is not necessarily rational}. Some examples of surfaces whose canonical curves belong to a nonrational involution $I_2$ have already been given by others, though we cannot recall the reference. Along the lines we have been following, we can construct an interesting example of a double canonical surface not birationally equivalent to a double plane, starting from the canonical surface $F_{10}$ with $p=4$ and $p^{(1)}=11$, whose double curve has $t=20$ triple points. This $F_{10}$ will have an adjoint surface of the fifth order $\Phi_5$, with 20 conical points. In the pencil
\[ \lambda F_{10}+\Phi_5^2=0 \]
\Pg{301}we shall see $F_{10}$ degenerate continuously to $\Phi_5^2$, on which there will be no proper branch curve, but rather $t=20$ conical points constituting as many infinitesimal branch curves. The quintic $\Phi_5$, of genera $p=4$ and $p^{(1)}=6$, thus constitutes a \textit{double canonical surface} with genera $p=4$ and $p^{(1)}=11$. It is enough for us to have touched on this case, which we offer as a topic of study for any reader so inclined.

The first examples of surfaces whose canonical system belongs to an involution $I_n$ of order $n>2$ were pointed out by \textsc{B. Segre}\Note{1}{s162R-1}{\textsc{B. Segre}, \textit{\Lang{italian}{Sulle superficie algebriche aventi il sistema canonico composto con un'involuzione}}. Rendic. Acc. Lincei, ser.~VI, vol.~XVI, p.~316 (1932).}. The simplest is the surface of the sixth order $F_6$ with two oscnodes $A$ and $B$: $p=4$, $p^{(1)}=9$. The $\infty^3$ quadrics adjoint to $F_6$ touch the oscnodal planes at $A$ and $B$, and therefore meet pairwise in conics tangent to those same planes and lying in planes through $A$ and $B$: these conics form a congruence of the first order in space and cut out on the sextic $F_6$ an involution $I_4$, with which the canonical system is thus composed. The corresponding \textit{canonical surface} is a \textit{quadruple quadric}.

We are also led to a quadric, or more precisely to a quadruple canonical quadric cone, with the same characters $p=4$ and $p^{(1)}=9\Sic{196}$, by the \textit{double plane with branch curve} $C_{18}$, of order 18, with 8 points of multiplicity 6, for here the canonical curves have as double images the sextics of genus two passing twice through the 8 points, which, as is well known, belong to an involution $I_2$ (Bertini's third type).

We leave it to the reader to compare the two examples and see whether they correspond to distinct types of surfaces and whether or not they fall into one and the same larger family of surfaces.

\textsc{B. Segre}'s second example is the \textit{sextic $F_6$ with an oscnode $A$ and a triple point $B$ with an infinitesimal double line near it}: $p=4$, $p^{(1)}=7$. Here too it is clear that the adjoint quadrics meet pairwise in the conics of a congruence of the first order, which meet the sextic in triples of points of an involution $I_3$, with which the canonical system is composed. Thus the sextic $F_6$ leads to a triple canonical quadric, which, as we have said, has
\[ p=4\qquad \text{and}\qquad p^{(1)}=7. \]

This example of \textsc{B. Segre} gives concrete form to an observation of \textsc{Castelnuovo}, who pointed out as early as 1892 that if the canonical curves of a surface contain a series $g_3^1$, the characteristic series of the system must be composed with it, and therefore the canonical system will belong to a rational involution of the third order $I_3$.

\leavevmode \Pg{302}The problem of ``\textit{determining all surfaces $(p>2)$ whose canonical curves} (irreducible and without base points) \textit{contain a $g_3^1$ and which therefore are transformed into triple canonical surfaces with rational sections}'' was solved recently by \textsc{G. Pompilj} in the note\Note{1}{s163L-1}{Rendic. Ist. Lombardo, March 27, 1941.} ``\Lang{italian}{Sulle superficie algebriche le cui curve canoniche posseggono una $g_3^1$}''. There are \textit{three types of canonical surfaces} that meet these conditions:

1) a triple plane with branch curve $C_{12}$ of order 12 (already pointed out in the ``Lezioni'' of Enriques--Campedelli)\Note{2}{s163L-2}{There it is noted that such a triple plane with $p=3$ and $p^{(1)}=4$ (which the count of moduli shows to be a special case of the family) arises from the surface of the fifth order $F_5$ with a tacnode, by projection from that singular point. We can similarly start from a canonical surface $F_6$ in $S_3$ that acquires a triple point. \NP{} This consideration extends easily: in this way, from the canonical surfaces $F_7$, $F_8\ldots$ of $S_3$ that acquire a triple point, we get a construction of particular multiple canonical planes, quadruple or quintuple planes or, in general, $(p^{(1)}-1)$-fold planes, with genus $p=3$ and with $p^{(1)}=5,6\ldots$ \NP{} If instead we let those canonical surfaces acquire two triple points, we get surfaces with $p=2$ of linear genus $p^{(1)}=2,3,\ldots$, where the pencil of canonical curves has $p^{(1)}-1$ base points.}, which has
\[ p=3\qquad \text{and}\qquad p^{(1)}=4; \]

2) a triple quadric cone with branch curve $C_{18}$ of order 18 for which
\[ p=4\qquad \text{and}\qquad p^{(1)}=7, \]
a type that includes (as a special case?) the example of \textsc{B. Segre};

3) a triple cubic cone, rational and normal in $S_4$, with a branch curve $C_{24}$ of order 24, for which
\[ p=5\qquad \text{and}\qquad p^{(1)}=10. \]

These three types are represented analytically by the following equations:

1) triple plane
\[ z^3+3p_4z+q_6=0, \]
where $p_4(xy)$ and $q_6(xy)$, when set equal to zero, give general curves, the first of order 4 and the second of order 6: branch curve
\[ 4p_4^3+q_6^2=0; \]

2) triple plane
\[ z^3+3p_6z+q_9=0, \]
\Pg{303}with $p_6$ and $q_9$ curves of orders 6 and 9, $p_6$ passing through two infinitely near triple points $O^3$ and $O_1^3$, and $q_9$ through $O^5$ and $O_1^4$; branch curve
\[ 4p_6^3+q_9^2=0; \]

3) triple plane
\[ z^3+3p_8z\Sic{197}+q_{12}=0 \]
$p_8$ and $q_{12}$ are curves of orders 8 and 12, passing through a point $O$ and through two points $O_1$ and $O_2$ proximate to it, as indicated by the symbols $p_8(O^5O_1^2O_2^2)$ and $q_{12}(O^8O_1^4O_2^4)$; branch curve
\[ 4p_8^3+q_{12}^2=0. \]

We shall not dwell on \textsc{Pompilj}'s analysis, which is based on the theory of triple planes he himself established\Note{1}{s163R-1}{\textsc{G. Pompilj}, \textit{\Lang{italian}{Sulla rappresentazione algebrica dei piani tripli}}. Rendic. Seminario mat. Università di Roma, ser.~4, vol.~III. \textit{\Lang{italian}{Osservazioni sui piani tripli}}. Rendic. Istituto Lombardo, February 27, 1941.} and can also be carried out in another way\Note{2}{s163R-2}{Cf.~\textsc{A. Franchetta}, ``\textit{\Lang{italian}{Sulle superficie le cui curve canoniche posseggono una $g_3^1$}}''. Boll. dell'U. M. I., 1942.}. But we do want to show why \textsc{Castelnuovo}'s observation holds: ``if the canonical curves of a surface contain a $g_3^1$, the characteristic series is necessarily composed with it''.

To prove the assertion it is enough to consider a curve of genus $\pi>3$ that contains a $g_3^1$ and a self-residual series of dimension $r\geq 1$, from which we may take a $g_n^1$ with $n=\pi-1$: we shall derive a contradiction from the assumption that the $g_n^1$ is not composed with the $g_3^1$ (apart from fixed points). Indeed, if the $g_n^1$ is not composed with the $g_3^1$, we can transform the curve into a $C_m$ of order $m=n+3$ on which the $g_3^1$ and the $g_n^1$ are cut out by the lines through two points $A$ and $B$, respectively: $A$ an $n$-fold point and $B$ a 3-fold point. Now a pair of lines through $B$ would have to be part of a curve of order $m-3$ adjoint to $C_m$, and so there would have to be a curve of order $m-5$ passing $n-1=m-4$ times through $A$: which is absurd.

\Sec{sec.VIII.14}{14}{Surfaces of linear genus $p^{(1)}=2$: first case, $p=2$.}{Surfaces of linear genus p⁽¹⁾=2: first case, p=2}

When the canonical system of a surface $F$ has dimension less than 3, that is, when the genus satisfies $p<4$, or when that (pure) system is reducible, provided the linear genus is $p^{(1)}>1$, or even when the system belongs to an involution, in all these cases in which we no longer have a simple canonical surface of order $p^{(1)}-1$, we can usefully take as a projective model of the class of $F$ the \textit{bicanonical surface} of $S_{P-1}$ ($P=p+p^{(1)}$), whose hyperplane sections are the bicanonical curves, or the \textit{tricanonical surface}, etc. Let us show \Pg{304}what use can be made of this idea by determining in this way the regular surfaces of lowest linear genus: $p^{(1)}=2,3$.

Suppose that the (absolute) linear genus of $F$ is $p^{(1)}=2$ and its surface genus is $p_a=p_g=p$. In agreement with the relation giving the maximum of $p$ for a given $p^{(1)}$, we shall have
\[ p\leq 2; \]
indeed, the canonical curves cannot form a net of irreducible curves, which would have degree $p^{(2)}=p^{(1)}-1=1$, nor can they be reducible with the curves of a pencil as components, for these would have to be of genus $<2$ and hence elliptic, which would imply $p^{(1)}=1$. So we have three cases to examine:
\[ p=2,\qquad p=1,\qquad p=0. \]
Corresponding to the three indicated values of $p$, the bigenus will be
\[ P=p+p^{(1)}=4,3,2, \]
and the trigenus
\[ P_3=p+3p^{(1)}-2=6,5,4. \]

\textit{First case}: $p^{(1)}=2$, $p=2$, $P=4$. Here we have a (linear) pencil of canonical curves $K$ of genus 2, and an $\infty^3$ linear system of bicanonical curves of genus $3p^{(1)}-2=4$, cutting out the $g_2^1$ on the $K$ and thus belonging to a rational involution $I_2$. So as a projective model of the class of the given surfaces $F$ we shall have a bicanonical surface of order $4(p^{(1)}-1)=4$; but this will reduce to a double quadric with a branch curve $C_{10}$ of order 10, meeting the plane conic sections in 10 points. Since the generators must have an even number of branch points, the quadric will be a cone, on which the vertex $V$ is added to $C_{10}$ as a branch point. This, incidentally, corresponds to the base point of the pencil $|K|$ on $F$, which (being self-residual) must lie, for each $K$, at a double point of the $g_2^1$.

Summing up:

\textit{Surfaces of genera $p=2$, $p^{(1)}=2$ admit as a model the bicanonical surface consisting of the double quadric cone, with a branch curve of order 10 cut out as a complete intersection by a surface of the fifth order not passing through the vertex, and with the vertex itself added as a branch point.} This cone can also be represented on the \textit{double plane with a branch curve of order 10 having two infinitely near 5-fold points}.

\textit{Remark.} -- One might object to the preceding analysis that it assumes the canonical curves $K$ are irreducible. A priori the $K$ might be composed with the curves $k$ moving in a (linear) pencil and with \Pg{305}other fixed curves $\theta$: $K=nk+\Sigma\theta$. But in any case the $k$ could not have genus $\pi=0$ or $\pi=1$, since it would follow that the surface is rational ($p=0$) or that it has $p^{(1)}=1$. The $k$, whose genus cannot exceed $p^{(1)}$ (cf.~Chapter~IV, \S~18), will therefore have genus 2.

Now the $\infty^3$ system $|k'|$ adjoint to $|k|$---it is contained in $|2K|$---will have degree 4 and will belong to a rational involution $I_2$, leading to a model of the surface consisting of a double quadric cone with a branch curve $C_{10}$ of order 10: this is the general model of the bicanonical surfaces ($p=2\Sic{198}$, $p^{(1)}=2$) defined above, and it follows a posteriori that neither the canonical pencil $|K|$ nor the bicanonical system has any fixed parts.

\Sec{sec.VIII.15}{15}{Surfaces with $p^{(1)}=2$ and $p=1$ ($P=3$, $P_3=5$).}{Surfaces with p⁽¹⁾=2 and p=1 (P=3, P₃=5)}

Here there is a canonical curve $K$ of genus $p^{(1)}=2$ and there are $\infty^2$ bicanonical curves of genus $3p^{(1)}-2=4$ meeting pairwise in $4(p^{(1)}-1)=4$ points. If we assume $K$ to be irreducible, the bicanonical curves of $|2K|$ will also be irreducible, and cannot be hyperelliptic: otherwise the characteristic series of the net, made up of the pairs of a $g_2^1$, would not be complete, as the regularity of the given surface $F$ requires. This being so, on $F$ we shall have an $\infty^4$ tricanonical linear system $|3K|$, also consisting of irreducible curves, which---since it cuts out the canonical series on a bicanonical curve and since $p>0$---will necessarily be simple. It leads to a tricanonical surface $F_9$ of order $9(p^{(1)}-1)=9$ in the space $S_4$, with hyperplane sections of genus $6p^{(1)}-5=7$.

The direct construction of $F_9$ in $S_4$ seems to offer some difficulty. It is easy, on the other hand, to characterize a projection $F_6$ of it in ordinary space. To this end, observe that $F_9$ has a triple line corresponding to the canonical curve $K$, on which the tricanonical curves cut out a $g_3^1$. From a point of this triple line, $F_9$ is projected onto a surface $F_6$ of the sixth order in $S_3$, which a priori must contain 3 exceptional lines. The $F_6$ will have a singular double point, $O$, the trace of the triple line of $F_9$, whose neighborhood corresponds to the curve $K$ of genus 2. Now the plane sections of $F_6$ will have genus 7, that is, they will be sextics with 3 double points, and the plane sections through $O$ will have genus 4. The singularity of the double point $O$, corresponding to a fundamental curve of genus 2, will lower the genus of the plane sections by 3, so these will have no double points away from $O$. It follows that $F_6$ has 3 double lines through $O$ (which cannot coalesce into a triple line, as that would give a pencil of elliptic plane sections and hence $p^{(1)}=1$); and these lines $a$, $b$, and $c$ \Pg{306}lie in the plane\Note{1}{s165L-1}{Otherwise the point $O$ would turn out to be triple.} tangent to $F_6$ at $O$ (the plane that, taken twice, constitutes its osculating cone): the singularity on each plane section of $F_6$ through $O$ consists of two branches in contact of the fifth order (six-point contact).

A surface $F_6$ with the indicated singularities has an adjoint quadric that breaks up into the plane of the three double lines taken twice; if there are to be three exceptional lines, these double lines must be cuspidal.

The $F_6$ we have constructed has geometric genus $p_g=1$, since it has an adjoint quadric consisting of the plane $a\,b\,c$ taken twice; it also has arithmetic genus $p_a=1$, that is, it is regular. Indeed, for this surface, whose plane sections have genus 7, there are $\infty^7$ ($7=p_a+\pi-1$) adjoint surfaces of the third order, defined by the conditions of passing through the lines $a$, $b$, $c$ and having fourth-order contact with the sheets of $F_6$ at $O$. Finally, it has absolute linear genus $p^{(1)}=2$ because its bigenus is $P=p+p^{(1)}=3$, as there are $\infty^2$ bicanonical curves cut out by the planes through $O$, to which we must add the plane $a\,b\,c$ taken three times. The value of $p^{(1)}$ also follows from the order of $F_6$, whose plane sections are tricanonical, taking into account the 3 exceptional lines:\NoteText{2}{s165L-2}{The classification of surfaces with $p^{(1)}=2$, $p=1,2$, is given in the note by \textsc{F. Enriques}, \textit{\Lang{italian}{Le superficie algebriche di genere lineare $p^{(1)}=2$}}. Rendic. Acc. Lincei, February 1897.}
\[ 6=9(p^{(1)}-1)-3=9-3\ \NoteMark{2}{s165L-2}. \]
 We can construct an $F_6$ with the singularities indicated above starting from a cubic surface $F_3$ containing three lines $a$, $b$, $c$ lying in a plane and passing through a point $O$. There are $\infty^4$ cubic surfaces $F'_3$ that touch $F_3$ at $O$, giving six-point contact on each plane section. Consequently these $F'_3$ touch $F_3$ along the three lines $a$, $b$, $c$, as can be seen from the plane representation, and meet $F_3$ further in a plane cubic; these properties characterize them. Now a composite surface $F_3+F'_3$ gives a particular sextic that has $a$, $b$, $c$ as tacnodal lines and has at $O$ the singularity indicated above (on each plane section through $O$, two branches with six-point contact). Let us combine $F_3+F'_3$ linearly with the degenerate sextic consisting of the plane $a\,b\,c$ taken three times and a cubic cone with vertex $O$; we then get an $F_6$ with the required singularity at $O$, on which the lines $a$, $b$, $c$ turn out to be cuspidal. \NP{} We verify at once that the $F_6$ so constructed has an $\infty^7$ system of adjoint cubic surfaces $\Phi_3$ defined by the conditions that they pass \Pg{307}through the three lines $a$, $b$, $c$ and are simply tangent to $F_3$ at $O$, so that the section of $\Phi_3$ by a plane through $O$ contains 5 of the 6 successive double points of the section of $F_6$. It follows that the surface $F_6$, whose plane sections have genus 7, is regular, for these $\Phi_3$ cut out on a plane section of $F_6$ the complete system of its adjoint curves.

For now let us sum up the result as follows: \textit{Regular surfaces with genera $p=1$ and $p^{(1)}=2$ can be transformed into sextics $F_6$ with three cuspidal lines lying in a plane and passing through a singular double point $O$, such that on each plane section through it there are two branches with fifth-order contact.}

\textit{Remark.} -- In the preceding analysis we assumed that the canonical curve $K$ is irreducible, and hence that the net of bicanonical curves $|2K|$ has no fixed parts. Let us indicate briefly how to dispense with this restrictive assumption, and so examine whether for $p=1$, $p^{(1)}=2$ a bicanonical system
\[ |2K|=|k_2|+\Sigma\theta \]
is possible with a fixed component $\theta$ and with irreducible variable parts $k_2$ (cf.~Chapter~IV, \S~19). Let $\pi$ and $n$ denote the genus and degree of a $k_2$, and $\varrho$ and $\nu$ the genus and degree of a $\theta$. Then the additive character expressing the virtual number of intersections of the bicanonical curves with the canonical curves is given by
\[ 2p^{(1)}-2=2=2\pi-2-n+\Sigma(2\varrho-2-\nu). \]
And, assuming that the exceptional curves of the surface have been eliminated (and hence for $\varrho=0$, $\nu\leq -2$), we shall have for all the components $\theta$:
\[ 2\varrho-2-\nu\geq 0, \]
and therefore
\[ 2\pi-2-n\leq 2. \]
Now if there is any $\theta$, since $K$, and therefore also the curves of $|2K|$, are connected with order of connectedness $\geq 2$, the number of intersections of a $k_2$ with $\Sigma\theta$ (the residual curve with respect to the bicanonical system) will be
\[ k_2\cdot\Sigma\theta=4\pi-4-3n\geq 2. \]

It follows that
\[ \begin{aligned} 4\pi-4-2n&=(4\pi-4-3n)+n\leq 4,\\ n&\leq 2\qquad \text{and hence}\qquad n=2(n>1),\\ 2\pi-2&\leq n+2=4, \end{aligned} \]
that is, the net $|k_2|$ consists of curves of genus $\pi\leq 3$ and degree $n=2$. But this conclusion is absurd because (on the most \Pg{308}favorable assumption: $\pi = 3$) it implies that the given surface $F$ can be represented on a double plane with a branch curve $C_8$ of order 8, which---since $p = 1$---must have two elementary singularities, quadruple points or points $[3, 3]$, from which it follows that
\[ p^{(1)} = 1. \]

\Goon{}Thus the bicanonical system of an $F$ of genus $p = 1$ with $p^{(1)} = 2$ has no fixed parts, and the classification of these surfaces is complete.

\Sec{sec.VIII.16}{16}{Surfaces with $p^{(1)} = 2$ and $p = 0$ ($P = 2,\ P_3 = 4$).}{Surfaces with p⁽¹⁾ = 2 and p = 0 (P = 2,\ P₃ = 4)}

We are led to a \textit{tricanonical surface} in ordinary space $S_3$: a surface $F_9$ of order 9 with plane sections of genus 7, and hence \textit{with a double curve $C_{21}$ of order $21$}, which lies on no surface $\Phi_5$ but is also double on $\infty^5\Sic{200}$ biadjoint surfaces $\Phi_{10}$ of order 10. These cut out on the tricanonical surface the space sextics of genus 4 of a pencil, the bicanonical curves.

It is not easy to construct $F_9$ directly and specify its singularities precisely, but we can at least prove its \textit{existence}, starting from particular surfaces in the family for which it gives the projective model. For this purpose we can start from \textsc{Campedelli}'s double plane, with a branch curve $C_{10}$ of order 10 having a 4-fold point $A$ and 5 points $[3, 3]$, for which
\[ p = 0 \qquad \text{and} \qquad p^{(1)} = 2. \]
There is a pencil of bicanonical curves of genus $3p^{(1)} - 2 = 4$, represented by the quartics (taken as double) that pass twice through $A$ and once through the 5 pairs of infinitely near triple points of $C_{10}$ forming the singularities $[3, 3]$. The double plane thus defined represents a surface $F$ on which the bicanonical curves are not hyperelliptic, and so the tricanonical curves form a simple system (see the Remark below). By means of this system, $F$ can be transformed into the tricanonical $F_9$ indicated above, or rather, into a particular case of it.

Indeed, our double planes depend on 4 moduli, since there are 4 projective invariants of the branch curve $C_{10}$:
\[ 4 = 65 - 8 - 5 \cdot 9 - 8; \]
the number of moduli belonging to the family of the surface $F_9\Sic{201}$, with $p = 0$ and $p^{(1)} = 2$, on the other hand, certainly satisfies
\[ M \geq 9p - 2p^{(1)} + 12 = 8. \]

\leavevmode \Pg{309}\textit{Remark.} -- We will add that the tricanonical surface corresponding to a regular surface $F$ with $p = 0$ and $p^{(1)} = 2$ is certainly simple, at least if the bicanonical curves of $F$ are irreducible.

Let us indicate briefly how the assertion can be justified.

First we should establish that the irreducibility of the bicanonical curves $K_2$ implies that the tricanonical curves $K_3$ of the adjoint system $|K'_2| = |K_3|$ are irreducible and without base points. Since the $K'_2$ cut out the complete canonical series on a $K_2$, if they are reducible they must contain a fixed (irreducible) part $\theta$, fundamental for the pencil $|K_2|$. The tricanonical system with $\theta$ removed will then be the adjoint to the curve $K_2 - \theta$, so $|(K_2 - \theta)'|\Sic{202}$ would have the same dimension as $|K'_2|$, namely dimension 3: what we have to see, then, is that this is impossible because $K_2 - \theta$ is a connected curve of genus $< 4$ (cf.~Chapter~IV, \S~17). To that end we represent the $K_2$ as canonical sextics in ordinary space, projected onto the plane as sextics with two triple points, and study their possible degenerations: in this way we see that splitting off an irreducible $\theta$ from $|K_2|$ necessarily leads to a connected curve of genus $\leq 2$. \NP{} A similar analysis works to rule out any base point of the irreducible $|K_3|$ on the given surface $F$: first of all, there cannot be a base point that is simple on the curve $K_3$ passing through it, etc. This being settled, since $|K_3|$ is an irreducible linear system without base points, of degree 9, if it belongs to an involution $I_n$ of order $n$, then $n$ must be a divisor of 9, and so $n = 3$. On that assumption we are led to examine a triple rational cubic surface $F_3$ with elliptic sections, with a branch curve $C_{12}$ of order 12, which would have to constitute the tricanonical surface of the $F$ of genus $p_a = p_g = 0$ and linear genus $p^{(1)} = 2$. But it is easy to see that such a triple cubic $F_3$, of genera $p = 0$ and $p^{(1)} = 2$, \textit{does not exist}. Let us say first that our $F_3$, which, taken 3 times, would constitute the tricanonical surface of a surface $F$ with $p = 0$ and $p^{(1)} = 2$, must have at least one (singular) double point. Indeed, if $F_3$ is assumed to have no double points, it will have two homaloidal nets of twisted cubics complementary with respect to the system of sextics cut out by quadrics: $|C_3|$ and $|L_3|$; and we see at once that these must represent two nets of curves, $|C|$ and $|L|$, of degree 3 and genus 4. If this were not so, then since the $C_3 + L_3$ meet the branch curve $C_{12}$ of the triple $F_3$ in 24 points, one of the two nets, say $|C|$, would have genus $\pi < 4$; but if $\pi < 3$, all the plurigenera of $F$ turn out to be zero; if, on the other hand, $\pi = 3$, the bicanonical curves of $F$, which---by assumption---form a pencil, would cut out on a $C$ the pairs of a $g_2^1$, which is incompatible with the fact that the $C$ contain a $g_3^1$ without fixed points.

\leavevmode \Pg{310}This being settled, since the $C$ and the $L$ are curves of genus 4, we see that on them the characteristic $g_3^1$ is self-residual (with respect to the canonical series). If this were not so, for instance for $C$, one can prove that the genus of the virtual canonical curves $K$, which have 3 points in common with the $C$, must be $p^{(1)} = 1$ instead of $p^{(1)} = 2$. Indeed, take as a model of an $F$ a simple $F_n$ of some sufficiently high order $n$, on which the $C$ are cut out by planes through an $(n - 3)$-fold point $O$: the curves of the adjoint system $|C'| = |C + K|$ belonging to $F$ will be projected from $O$ as plane curves of the sixth order and, in particular, the $C'$ through a group of the characteristic $g_3^1$ of $C$ (these curves number $\infty^1$) as sextics with a triple point: this means that the genus of the $C'\Sic{203}$ is
\[ 7 = 4 + p^{(1)} + 3 - 1, \]
and hence
\[ p^{(1)} = 1. \]

It is now settled that each of the two nets of curves $|C|$ and $|L|$ on $F$ has a self-residual characteristic series. Consequently, the bicanonical curves $K_2$ (of $|2K|$) cut out on a $C$ groups of the double of that $g_3^1$, and hence are contained as parts in the double system $|2C|$, and likewise in $|2L|$.

Since the complete $|2C|$ has dimension 6 and the minimal $|2C|$ dimension 5, there is \textit{one} curve of the pencil $|K_2|$ belonging to the minimal $|2C|$, and it is characterized by belonging to the involution $I_3$ whose triples correspond to the points of $F_3$, so it must also belong to the minimal system $|2L|$.

Now represent the cubic $F_3$ point for point on a plane $\alpha$: the plane sections of $F_3$ will have as images the cubics through 6 points $A_1A_2\Dots A_6$, not on a conic; the curves of the minimal system $|2C|$ can be assumed to be represented by the conics of $\alpha$, and those of the minimal system $|2L|$ by curves $C_{10}$ of order 10 passing 4 times through the 6 points $A_i$. So there would have to be in the plane $\alpha$ a conic passing through some point $A_i$ that is also part of a $C_{10}$ and meets the $C_{10}$ themselves in 2 variable points: but there is no such conic. This rules out the assumption of an $F_3$ (the triple image of a tricanonical $F$ with $p = 0$ and $p^{(1)} = 2$) without double points.

Suppose, on the other hand, that there is an $F_3$ with a double point $O$ (however singular) and with plane sections that are images of the tricanonical curves $K_3$ of $F$.

The plane sections $C_3$ of $F_3$ through $O$ (as we said before of any twisted cubics that might lie on this surface) will be images of curves $C$ of genus 4, and the bicanonical curves $K_2$ of $F$ will have as images on $F_3$ simple sextics meeting those $C_3$ in 6 variable points, and therefore not passing through $O$. As a \Pg{311}consequence, the quadricanonical system adjoint to $|K_3|$, that is,
\[ |2K_2| = |K'_3| = |4K|, \]
will in general consist of curves not passing through $O$; and to $O$ there will correspond on $F$ a curve $\theta$ fundamental for that $|K_3|$. But it follows that when we remove $\theta$ from this system we get the adjoint to $|C|$:
\[ \begin{aligned} |C'| &= |K'_3 - \theta|\\ (|K_3 - \theta| &= |C|), \end{aligned} \]
and so the genus of the $C$ must be that of the $K_3$ diminished by one:
\[ 7 - 1 = 6; \]
an absurd consequence, because the genus of the $C$ is, as we have said,
\[ \pi = 4! \]

This completes the discussion: \textit{triple tricanonical\Sic{204} surfaces $F_3$ of genera $p = 0$ and $p^{(1)} = 2$ do not exist.} \Qed{Q.E.D.}

\Sec{sec.VIII.17}{17}{Surfaces of linear genus $p^{(1)} = 3$: first case, $p = 3$\Note{1}{s167R-1}{The classification of the surfaces of linear genus $p^{(1)} = 3$ for $p = 1, 2, 3$, which is carried further here in several directions and extended to the case $p = 0$, was given by \textsc{F. Enriques} in the note \textit{\Lang{italian}{Sulle superficie algebriche di genere lineare $p^{(1)} = 3$}}. Rendic. Lincei, May 1897. Only the simple type for $p^{(1)} = 3$ and $p = 2$, of \S~18, is missing there.}.}{Surfaces of linear genus p⁽¹⁾ = 3: first case, p = 3}

Let us examine the (regular) surfaces of linear genus $p^{(1)} = 3$. Their surface genus
\[ p \leq \frac{p^{(1)} + 3}{2} \]
cannot exceed 3 (cf.~\S~11). Thus a priori we shall have 4 cases:
\[ p = 3,\, 2,\, 1,\, 0. \]

\textit{First case:} $p^{(1)} = 3,\ p = 3$. The canonical system $|K|$, assumed irreducible, is a net of degree $p^{(2)} = p^{(1)} - 1 = 2$, which leads us to represent the surface on the \textit{double plane with a branch curve $C_8$ of order $8$}.

The assumption that $|K|$ is reducible into a fixed component $\Sigma\theta$ and a variable part $|k|$ leads to no new case. Let $\pi$ and $n$ denote the characters of the $k$, and $\varrho$ and $\nu$ those of a $\theta$. Calculating the additive character that gives the number of intersections of the canonical curves with one another, we shall have:
\[ 2\pi - 2 - n + \Sigma(2\varrho - 2 - \nu) = 2. \]

\leavevmode \Pg{312}Now the number of intersections of a curve $k$ (irreducible) with the remaining part of the canonical curves, $\Sigma\theta$, is
\[ 2\pi - 2 - 2n \geq 0, \]
and the degree of the system $|k|$ is $n \geq 2$, hence
\[ 2\pi - 2 - n \geq 2. \]

On the other hand, if we suppose that all exceptional curves have been eliminated from the surface, for each $\theta$ we shall have:
\[ 2\varrho - 2 - \nu \geq 0; \]
consequently
\[ \begin{aligned} 2\pi - 2 - n = 2,\qquad &2\varrho - 2 - \nu = 0,\\ n = 2 \qquad \text{and}\qquad &\pi = 3. \end{aligned} \]

Thus the $k$ form a net that transforms the given surface into a double plane with branch curve $C_8$, and it turns out a posteriori that the $\theta$ do not exist.

\Sec{sec.VIII.18}{18}{Surfaces with $p^{(1)} = 3$ and $p = 2$ ($P = 5$).}{Surfaces with p⁽¹⁾ = 3 and p = 2 (P = 5)}

Suppose that the canonical pencil $|K|$ is irreducible apart from the fixed exceptional components corresponding to its base points. The $\infty^4$ bicanonical curves, which cut out the complete canonical series $g_4^2$ on each $K$, will also form an irreducible system of genus $3p^{(1)} - 2 = 7$ and degree $4(p^{(1)} - 1) = 8$, with no base points. And this system will have to be simple if the canonical curves of the pencil $|K|$ are not hyperelliptic, as we should first assume. We are thus led to a simple bicanonical $F_8$ in $S_4$, with hyperplane sections of genus $3p^{(1)} - 2 = 7$, on which the $K$ are plane quartics having two points in common and therefore lying in planes through a line $a$, which does not lie on $F_8$. The hyperplanes through $a$ meet $F_8$ in pairs of quartics $K$; it follows that the planes of the $K$ form a quadric cone of the second kind $Q$, with axis $a$. Now project $F_8$ onto the space $S_3$ from a generic point $P$ of $Q$: in $S_3$ we get a surface $F'_8$ with two infinitely near quadruple lines $o$ and $o'$ issuing from a point $O$. This means that $F_8$ is the complete intersection of the quadric cone $Q$ and a hypersurface of the fourth order. But (as we have already seen) the intersection of a quadric and a quartic in $S_4$ is in general a canonical surface of genera $p = 5$ and $p^{(1)} = 9$: to get a bicanonical $F_8$ ($p = 2,\ p^{(1)} = 3$) we must impose suitable singularities on that intersection to lower its genus, and specifically---since the genus 9 of the hyperplane sections must be lowered \Pg{313}by 2---we should impose on $F_8$ a double curve $C_2$ of the second order. Now consider $F'_8$, the projection of $F_8$ into $S_3$ from a point of the quadric cone containing it. We see that $C'_2$, the projection of $C_2$, cannot consist of two lines, incident or not, that do not lie in a plane through $o$, and so it must be a conic lying in a plane through $o$. In conclusion, the \textit{type of the simple bicanonical surface, for $p = 2$ and $p^{(1)} = 3$, is an $F_8$ of order $8$ in the space $S_4$ lying on a quadric cone $Q$, whose projection from a point of $Q$ into ordinary space is an $F_8$ with two infinitely near, intersecting quadruple lines $o$ and $o'$, and with a double conic lying in another plane through $o$.}

We construct $F'_8$ by combining linearly a quartic, counted twice, with two double lines $o$ and $o'$ and passing through the conic $C'_2$, and a degenerate $F'_8$ made up of the plane $\omega = o\,o'$ taken 4 times and the plane $\gamma$ of the conic $C'_2\Sic{206}$ taken twice, together with a generic quadric. And we verify at once that the $F'_8$ with the resulting singularities is exactly our bicanonical surface, which is not normal. Indeed, its adjoint surfaces will reduce: 1) because of the presence of the 2 lines $o$ and $o'$ of multiplicity 4, to cones tangent along $o$ (with the plane $\omega = oo'$ taken twice added to them); and 2) because of the double conic $C'_2$ (whose plane $\gamma$ splits off from those cones), to planes through $o$ that cut out on $F'_8$ the quartics $K$; from which it follows that $p = 2,\ p^{(1)} = 3$. Moreover, there is a biadjoint $\Phi_7$, $\Phi_7 = \omega^5\gamma^2$, that meets $F'_8$ only along the singular curves, so the plane sections of $F'_8$ are bicanonical curves.

\textit{Every surface with $p = 2$ and $p^{(1)} = 3$ and with canonical curves} (irreducible) \textit{that are not hyperelliptic can be transformed into the simple bicanonical $F_8$ of $S_4$.}

A particular example is given by the \textit{double plane with a branch curve $C_{12}$ of order $12$ having $8$ points of multiplicity $4$, $A_1A_2\Dots A_8$}. Here the canonical curves are represented by the cubics $C_3$ through $A_1A_2\Dots A_8$, which---taken as double, with branch points at the intersections with $C_{12}$---are in general nonhyperelliptic curves of genus 3. Indeed, there are $\infty^4$ bicanonical curves whose plane images are curves of order 12 passing 4 times through $A_1A_2\Dots A_8$ and tangent to the branch curve $C_{12}$ at 8 points; and these represent a complete simple linear system $\infty^4$. Within that complete system there are $\infty^3$ bicanonical curves whose images are the sextics $C_6$ passing twice through the 4-fold points of $C_{12}$, and which form a linear system, not complete, belonging to an involution of the fourth order.

In the preceding example we see a particular bicanonical $F_8$ that---from a certain external point---is projected onto a quadruple cone of the second order. Another notable example is an $F_8$ that can be projected from an external point $O$ onto a \textit{quartic $F_4$ \Pg{314}of genus $1$, taken as double, with a plane branch curve of the fourth order, $F_4$ also having a plane tangent along a conic on which there are $6$ conical branch points.}

Indeed, if $F_8$ is transformed into itself by an involution $I_2$ induced by a harmonic homology with center $O$, its projection from $O$ will be an $F_4$, on which the canonical curves $K$ have as their images the plane sections of genus 3 of a pencil, and which must therefore have no double curve. Now since $I_2$ pairs off the canonical curves of the pencil $|K|$ on $F_8$, there must be two invariant curves $K$ in this pencil. One projects onto the branch curve $C_4$ of $F_4^2$, the other (hyperelliptic) onto the conic $C$ cut out by a tangent plane $\alpha$; on this conic there are (in addition to the two intersections with $C_4$) 6 branch points, which are the conical points of $F_4$ on $\alpha$. Conversely, take an $F_4$ with a plane $\alpha$ tangent along a conic $C$ and construct $F = F_4^2$ by taking $\sqrt{\alpha\beta}$ on $F_4$, so as to have a branch quartic $C_4$ given by $\beta = 0$, to which the apparent critical conic $C$ is added. It is easy to see that the $\infty^1$ sections by planes through the line common to the planes $\alpha$ and $\beta$ are double quartics, images of curves that are reducible like the section by the plane $\beta$; so, taken singly, they represent $\infty^1$ canonical curves of $F$, and this $F$ thus has $p_g = 2$. We can also verify that $p_a = 2$, either by showing a priori that the surface is regular or by calculating $p_a$ with the formulas established for the correspondence $[1, 2]$ between $F_4$ and $F$. Here we must take into account that the 6 double points of $F_4$ on the conic $C$ constitute 6 infinitesimal branch curves (to be added to the quartic section by the plane $\beta$), to which exceptional curves or simple points of the surface $F$ correspond.

\textit{But a second, quite distinct type}, which does not fall under that of the simple bicanonical $F_8$ ($p = 2,\ p^{(1)} = 3$), is given by the \textit{bicanonical surface consisting of a Segre surface $F_4$}\Note{1}{s169L-1}{Cf.~\textsc{F. Enriques-F. Conforto}: ``\textit{Le superficie razionali}'', p.~144.} (with two double points) \textit{taken as double}, or by the \textit{double plane with a branch curve $C_{10}$ of order $10$ having $2$ points of multiplicity $4$ and $2$ points $[3, 3]$}\Note{2}{s169L-2}{Or, if preferred, with a $C_{10}$ made up of a line $r$ and a $C_9$ with three triple points on $r$ and, off it, two infinitely near triple points.}.

Here the canonical curves are represented by the $\infty^1$ conics of a pencil (each taken as double with $6 + 2 = 8$ branch points), and the bicanonical curves by the $\infty^4$ quartics with two double base points and two contacts:
\[ p = 2,\qquad p^{(1)} = 3. \]

It is easy to prove that \textit{every surface $F$ with $p = 2$ and $p^{(1)} = 3$ that leads in $S_4$ to a double bicanonical surface has canonical curves that are \Pg{315}hyperelliptic, and can be represented on the $F_4^2$ of $S_4$ or on the double plane just described.}

First of all, if the bicanonical system $|2K|$ of $F$ is not simple, this means that its curves through a point $A$ must consequently pass through (at least) one other point $A'$; but this point cannot lie off the $K$ passing through $A$, and if it lies on the $K$ (assumed irreducible), this means that the canonical series $g_4^2$ cut out by $|2K|$ on $K$ is composite and the $K$ is hyperelliptic.

Now if the $K$ are hyperelliptic, the bicanonical surface into which $F$ is transformed will reduce to a double $F_4$, and for $F_4$ to be normal in $S_4$, its hyperplane sections must be elliptic. In other words, it is a Segre surface, the complete intersection of two quadrics in $S_4$. On $F_4^2$, whose double hyperplane sections have genus $3p^{(1)} - 2 = 7$, there will be a branch curve $C_{12}$ of order 12. Let us add that our $F_4$ in $S_4$ is not the most general intersection of two quadrics, but has two double points, which lie at the base points of the pencil of canonical conics (images of two double points of the $g_2^1$ on the $K$). The point-for-point representation of $F_4$ on the plane leads to a system representing the hyperplane sections, made up of curves of the fourth order with two double points and two simple base points of contact: these are the images of the bicanonical curves of a double plane with $p = 2$ and $p^{(1)} = 3$, whose branch curve $C_{10}$ has two 4-fold points and two points $[3, 3]$.

We have asserted that the double Segre surfaces $F_4$ constitute a \textit{second type} of surface with $p = 2$ and $p^{(1)} = 3$, not falling as a special case within the family whose type is the simple bicanonical $F_8$. To prove this we can count moduli: both the simple bicanonical $F_8$ and the $F_4^2$ depend on $24 = 9p - 2p^{(1)} + 12$ moduli, and so form two distinct families. But this can also be seen directly: if we try to reduce by continuity the $F'_8$, the projection of $F_8$ into $S_3$, to the $F'_4$, the projection of the Segre $F_4$, taken twice, we arrive not at a quartic with an irreducible double conic (as usually happens for our second type), but at a quartic with two infinitely near double lines. Thus there really are \textit{two distinct families of surfaces with $p = 2$ and $p^{(1)} = 3$}, with a particular subfamily in common.

\textit{Remark.} -- Here too we can complete the analysis by examining the possibility that the \textit{canonical system $|K|$ is reducible.}

First of all, we may assert that the curves $k$ that are variable components of the $K$ must in any case be irreducible, because otherwise, since they would be composed with the curves of a linear pencil (by the regularity of the surface), there would be at least $\infty^2$ curves $K$ and $p > 2$.

\leavevmode \Pg{316}Now we may suppose that the $K$ have, besides the $k$, fixed components $\theta$ that are not exceptional:
\[ |K| = \Sigma\theta + |k|. \]

Let $\pi$ and $n$ denote the characters of $|k|$, and $\varrho$ and $\nu$ those of a $\theta$. We shall have
\[ 2\pi - 2 - n + \Sigma(2\varrho - 2 - \nu) = p^{(1)} - 1 = 2, \]
while $\pi \geq 2$.

Moreover, working on a surface with no exceptional curves, we shall have for every $\theta$
\[ 2\varrho - 2 - \nu \geq 0. \]

And since a $k$ has $2\pi - 2 - 2n$ intersections with the residual curve $\Sigma\theta$, we have
\[ 2\pi - 2 - 2n \geq 0. \]

These inequalities give three possibilities for the values of $\pi$ and $n$:
\[ \pi = 2,\ n = 0; \tag*{1)} \]
\[ \pi = 2,\ n = 1; \tag*{2)} \]
\[ \pi = 3,\ n = 2. \tag*{3)} \]

But assumption 1) is ruled out at once. The system $|k'|$ adjoint to $|k|$ would be an $\infty^3$ system of curves of degree
\[ 0 + 2 \cdot 2 + 2 = 6, \]
made up of hyperelliptic curves (meeting the $k$ in two points), and would therefore lead to a double cubic ruled surface, which is not normal. So $|k'|$ (which has dimension $p + 2 - 1 = 3$) would have to lie in a complete system of dimension $> 3$: which is impossible.

Assumption 2) ($\pi = 2,\ n = 1$) is also easily ruled out.

For the adjoint system $|k'|$, which is a system of hyperelliptic curves of genus 4 and degree 7 with a simple base point, would again lead to a double cubic ruled surface that is not normal, so its dimension would be $> 3$, which is impossible.

There remains assumption 3) ($\pi = 3,\ n = 2$). But on this assumption the system $|2k|$ leads us to precisely the same double surface $F_4$ to which $|K'| = |2K|$ led us on the assumption that the $K$ were irreducible. We thus come back to the same double plane and see a posteriori that the $K$ are irreducible: $|K| = |k|$.

\Sec{sec.VIII.19}{19}{Surfaces with $p^{(1)} = 3$ and $p = 1$ ($P = 4$).}{Surfaces with p⁽¹⁾ = 3 and p = 1 (P = 4)}

Suppose the canonical curve $K$ is irreducible. The bicanonical system $|2K|$, which is $\infty^3$, will also be irreducible and have no base points on \Pg{317}$K$. If it is simple, it transforms the given surface into an $F_8$ of order 8 in the space $S_3$, with plane sections of genus $3p^{(1)} - 2 = 7$, and hence with a double curve $C_{14}$ of order 14. This $C_{14}$ lies on \textit{one} biadjoint surface $\Phi_7$, of order $2 \cdot 8 - 9 = 7$, which, together with a plane, forms a $\Phi_8$ cutting out a bicanonical curve on $F_8$; in fact, $C_{14}$ is the complete intersection of $F_8$ and $\Phi_7\left(\dfrac{7 \cdot 8}{4} = 14\right)$. On the other hand, there must be \textit{one} adjoint quartic $\Phi_4$, which cuts out on $F_8$, away from $C_{14}$, the canonical $K$ of order 4 ($4 \cdot 8 - 2 \cdot 14 = 4$). This being so, it is easy to characterize the curve $C_{14}$: it is, in general, the double curve of the surface $\Phi_7$ with elliptic sections, a surface with an adjoint quartic $\Phi_4$, and therefore rational.

Thus \textit{the simple bicanonical surface $F_8$ of genera $p = 1$ and $p^{(1)} = 3$ is defined, in general, by having a double curve $C_{14}$, of order $14$, which is the double curve of a rational surface $\Phi_7$ of the seventh order with elliptic sections}\Note{1}{s170R-1}{For surfaces with elliptic sections cf., for example, \textsc{Enriques - Conforto}. \textit{Le superficie razionali}. Book~II, Chapter~III.}. To construct $F_8$ it is enough to combine linearly the quartic $\Phi_4$ adjoint to $\Phi_7$, taken twice, and $\Phi_7$ itself, taken together with a generic plane.

We can count the moduli on which $F_8$ depends: we find that $C_{14}$ (or $\Phi_7$) has 12 projective invariants and is double on $\infty^4 F_8$, so there are $\infty^{16} F_8$ that are projectively distinct. The number of moduli of $F_8$ is:
\[ M = 16 = 10p - 2p^{(1)} + 12. \]

Now within the family of simple bicanonical surfaces $F_8$ with $p = 1$ and $p^{(1)} = 3$ we shall see the multiple bicanonical surfaces appear as special cases. These---at least on the assumption of an irreducible canonical curve---are only double quartics $F_4^2$, and give rise to two types of such quartics.

If on a surface $F$ with $p = 1$ and $p^{(1)} = 3$ there is an irreducible canonical curve $K$ and the bicanonical system $|2K|$, which cuts out on $K$ the complete $g_4^2$, is not simple, it must belong to an involution of the second order $I_2$ for which $K$ is: 1) a double curve, or 2) a hyperelliptic curve transformed into itself. And since $|2K|$ cannot have any base points in either case, we deduce that ``the only multiple bicanonical surfaces for $p = 1$ and $p^{(1)} = 3$ are double quartics $F_4^2$''.

Let us study in turn the two cases that follow from the two assumptions 1) and 2) above about how $|2K|$ belongs to an involution $I_2$.

\leavevmode \Pg{318}First: if we make assumption 1), the bicanonical surface into which the given $F$ is transformed will be a double quartic $F_4$ with a plane branch quartic $K$. For $K$ to have genus $p^{(1)} = 3$, and also for $F_4^2$ to turn out to have genus $p = 1$, the plane sections of $F_4$ must have no double points and $F_4$ itself must have genus 1. We can construct a double $F_4$ of genus 1 representing an $F$ with $p = 1$ and $p^{(1)} = 3$ by forming a pencil from a bicanonical $F_8$ (with the stated genera) and its adjoint $F_4$ taken twice. In this pencil
\[ \lambda F_8 + F_4^2 = 0 \]
we see the generic surface (which is an $F_8$) degenerate continuously (at $\lambda = 0$) to the double $F_4$. The $F_4$ has the triple points of $F_8$ as double points, and these are added as branch points (infinitesimal curves) to the proper branch curve, which is the quartic $K$ that $F_8$ cuts out with multiplicity one. The remaining part, which is $C_{14}$, the curve of contact between $F_4$ and a $\Phi_7$, constitutes an apparent critical curve. \NP{} Now the number of triple points of $C_{14}$, the double curve of $F_8$ (and also of $\Phi_7$), can be evaluated by the familiar formula, which gives
\[ t = 10. \]

We also recover this number in another way from the correspondence formula relating the arithmetic genera of the two surfaces of genus 1, $F_4$ and $F$, in correspondence $[1, 2]$.

It follows from what precedes that there is, as a special case of the bicanonical $F_8$ with $p = 1$ and $p^{(1)} = 3$, a double $F_4$ of genus 1\Sic{208} whose branch elements are a plane quartic section and 10 conical points. Still, one might think that the double $F_4$ constructed above form only a subfamily of a more general type of double bicanonical surfaces with $p = 1$ and $p^{(1)} = 3$ that do not belong to the family of the $F_8$. To settle this doubt, we must look more closely at our $F_4^2$. They can be defined by taking, on $F_4$, the square root of a polynomial of the eighth order, which can be reduced to $\alpha\Phi_7$, where $\alpha = 0$ is the plane of the branch curve $K$ and $\Phi_7$ is the surface of the seventh order whose double curve is $C_{14}$ (the apparent critical curve). We can replace this polynomial $\alpha\Phi_7$ by another polynomial $\alpha F_7$, letting the surface vary freely in the system of $F_7$ of order 7 that have triple points at the 10 double points of $F_4$ and touch it along a curve of the complete system $\lvert C_{14}\rvert$. Indeed, we can enlarge this system by adding twice the neighborhoods of the 10 conical points, thus taking in its place\Sic{209} a surface $F_7$ that passes simply through these 10 points and touches $F_4$ along the apparent critical curve of the fourteenth \Pg{319}order (which we again call $C_{14}$). We may then add to or subtract from such an $F_7$ a surface of even order $2n$ that touches $F_4$ along a curve $C_{4n}$, thus replacing $C_{14}$ by an apparent critical curve $C_{14} \pm C_{4n}$. More precisely, we want to prove that from the system $\lvert C_{14}\rvert$, cut out on $F_4$ by the tangent $F_7$ passing through its 10 conical points, we can subtract two plane quartic sections (each counted twice), so as to define $F_4^2$ by taking $\sqrt{\alpha F_3}$, where $F_3$ set equal to zero represents a cubic that touches $F_4$ along a sextic $C_6$ of genus 3; this last curve can thus be taken as the apparent critical curve of $F_4^2$.

To do this, we note that the linear system of $C_{28}$ cut out on $F_4$ by the $F_7$ through the 10 conical points has degree
\[ 4 \cdot 7^2 - 2 \cdot 10, \]
so the half-system of $C_{14}$ cut out by the tangent $F_7$ has degree
\[ 7^2 - 5 = 44, \]
and its genus and dimension are therefore both $\dfrac{44 + 2}{2} = 23$. Now the system $\lvert C_{14}\rvert$ cuts out on a plane quartic $C_4$ a series $g_{14}^{11}$, so subtracting $C_4$ from $\lvert C_{14}\rvert$ gives a system $\lvert C_{10}\rvert$ of dimension and genus $23 - 12 = 11$. And since this $\lvert C_{10}\rvert$ cuts out a $g_{10}^7$ on another plane quartic section, subtracting this curve as well gives an $\infty^3$ linear system of sextics $C_6$ of genus 3, the curves of contact of cubics passing through 10 conical points of $F_4$. \NP{} In conclusion: \textit{the bicanonical surface with $p = 1$ and $p^{(1)} = 3$, represented on a double surface $F_4$ of the fourth order and genus 1, is defined in terms of an $F_4$ which is touched along a sextic $C_6$ of genus 3 by a surface $F_3$ of the third order and so has 10 conical points on this $C_6$; the $F_4^2$ is obtained by taking $\sqrt{\alpha F_3}$ on $F_4$}, where $\alpha$ denotes the plane of the branch quartic.

It remains to verify that the \textit{$F_4^2$ just described belongs, as a special case, to the family of simple bicanonical surfaces $F_8$ ($p = 1,\ p^{(1)} = 3$).}

For this it is enough to count the invariants or moduli on which our $F_4^2$ depend. First, note that ``the existence of a sextic of genus 3, $C_6$, self-residual with respect to the system cut out by cubic surfaces, imposes 10 conditions on $F_4$ and entails that it has 10 double points (conical in general) on $C_6$''. Indeed, the existence of a $C_6$ of genus 3 on $F_4$ imposes, to begin with, \textit{one} condition on $F_4$; once this condition is met, there will be $\infty^6$ cubics $F_3$ cutting out on $F_4$ two sextics $C_6$ of the same genus 3, residual to one another; and two such sextics---forming together a curve $C_{12}$ of genus 19---will have 14 points in common. But for the residual $C_6$ to be \Pg{320}equivalent, 4 of these 14 points must vary and 10 must be base points, which will necessarily lie at 10 double points of $F_4$; and the existence of a base point, a fixed point of the series $g_{14}^{3}\Sic{210}$ cut out by the $C_6$ of one system on a residual $C_6$, imposes \textit{one} condition, but the existence of 10 base points whose residual series is the canonical $g_4^2$ imposes only 9 conditions. In all, then, $F_4$ must satisfy 10 conditions to have a self-residual $C_6$ of genus 3, and these conditions imply that $F_4$ has 10 double points on $C_6$.

This being so, the $F_4$ with a self-residual $C_6$ depend on $34 - 10 = 24$ parameters; to these we must add the 3 parameters on which the choice of a plane section $K$ depends, and subtract the 15 parameters of a projective transformation of space. This leaves our $F_4^2$ depending on
\[ M = 24 + 3 - 15 = 12 \]
projective invariants or moduli. And since
\[ M < 9p - 2p^{(1)} + 12 = 15, \]
we deduce that the family of these $F_4^2$ is contained in a larger family of simple bicanonical surfaces $F_8$, namely the one we defined above.

There is another type of bicanonical surface $F_4^2$, corresponding to an $F$ with genera $p = 1$ and $p^{(1)} = 3$ and an (irreducible) hyperelliptic canonical curve. We get it by taking a quartic $F_4$ with sections of genus 2 (that is, with a double line) as a double surface with a branch curve $C_{8}$ of order 8\Sic{211}; this $F_4^2$ too belongs, as a special case, to the family of simple bicanonical surfaces $F_8$.

By representing $F_4$ on a plane, we get a \textit{double plane whose branch curve $C_{10}$ of order 10 has a 4-fold point $O$ and 4 points of type $[3, 3]$: $A_1A_2A_3A_4$}. In fact, on this double plane there is \textit{one} canonical curve $K$ of genus $p^{(1)} = 3$, whose image is the conic through $OA_1A_2A_3A_4$, and a system of bicanonical curves represented doubly by $\infty^3$ quartics $C_4$ with a double point at $O$ and prescribed tangents at $A_1A_2A_3A_4$, which form the system representing the plane sections of $F_4$.

We can see that \textit{this double plane belongs, as a special case, to the family of simple bicanonical surfaces $F_8$} (with $p = 1$ and $p^{(1)} = 3$), because its branch curve $C_{10}$ depends on
\[ 65 - 8 - 36 - 8 = 13 \]
projective invariants or moduli, and
\[ 13 < 9p - 2p^{(1)} + 12 = 15. \]

We can sum up the results of the discussion by saying that \textit{all surfaces with $p = 1$ and $p^{(1)} = 3$}, at least if the \Pg{321}canonical curve is irreducible, \textit{belong to the more general family of simple bicanonical surfaces $F_8$ in ordinary space.} It seems, too, that the possible reducibility of the canonical curve gives rise to no new case. But we will not stop to examine the question in detail.

\Sec{sec.VIII.20}{20}{Surfaces with $p = 0$ and $p^{(1)} = 3$.}{Surfaces with p = 0 and p⁽¹⁾ = 3}

Here the bicanonical curves, forming a net of degree $4(p^{(1)} - 1) = 8$, lead in general to a multiple plane of order 8. It is therefore better to look for the type of the given surfaces by turning to the \textit{tricanonical surface, which is an $F_{18}$ of order 18 in a space of $3p^{(1)} - 2 = 7$ dimensions.}

The high characters of this surface make it difficult to construct it directly in $S_7$ or to define precisely a projection $F'_{18}$ in $S_3$: such a projection must have plane sections of genus $6p^{(1)} - 2 = 16$, and will therefore have, in general, a double curve $C_{120}$ of order 120. But we can at least prove the \textit{existence of the $F_{18}$}, because we know a special case of the family: a Campedelli double plane, defined by a branch curve $C_{10}$ of order 10 with 6 points of type $[3, 3]$ not lying on a conic.

It is easy to see that this double plane leads to a simple tricanonical surface $F_{18}$. But this is not the most general $F_{18}$, because the branch curve $C_{10}$ just mentioned depends on 3 projective invariants or moduli, and we have
\[ 3 < 9p - 2p^{(1)} + 12 = 6. \]

\Goon{}Moreover, at least if the net of bicanonical curves of $F$ (a regular surface) is irreducible, the \textit{corresponding tricanonical surface ($p = 0$ and $p^{(1)} = 3$) is certainly simple.} Indeed, a multiple tricanonical surface (of order $\dfrac{18}{2} = 9$) could arise only if the bicanonical curves $K_2$ of $F$ were hyperelliptic, for then the (complete) canonical series cut out by the tricanonical curves on a $K_2$ would be composite. On this assumption, the characteristic series of the bicanonical net on a generic curve $K_2$ will be a $g_8^1\Sic{212}$ composed with the $g_2^1$ that belongs to $K_2$ itself, and so contained in a complete $g_8^4$; but (if the surface is to be regular) this implies $P = 6$ instead of $P = 3$.

\Sec{sec.VIII.21}{21}{Simple and multiple pluricanonical surfaces.}{Simple and multiple pluricanonical surfaces}

In the preceding sections we have met several types of surfaces that give rise to double bicanonical surfaces, in particular the following three general types:

\leavevmode \Pg{322}I) For $p = 3$ and $p^{(1)} = 3$, the double plane with a branch curve $C_8$ of order 8;

II) For $p = 2$ and $p^{(1)} = 2$, the double plane with a branch curve $C_{10}$ of order 10 having two infinitely near quintuple points;

III) For $p = 2$ and $p^{(1)} = 3$, the double plane with a branch curve $C_{10}$ of order 10\Sic{214} having two quadruple points and two points of type $[3, 3]$.

For types I) and II), not only the bicanonical but also the tricanonical surface turns out to be double, since the bicanonical curves (whose adjoints are the tricanonical curves) are hyperelliptic. \NP{} We now propose to prove that these types I) and II) are the only types of surfaces with $p > 0$ and $p^{(1)} > 1$ whose tricanonical surfaces are multiple.

To this end, note that since the bicanonical curves, or their variable parts, are irreducible curves (cf.~\S~19, Chapter~IV), the adjoints and hence the tricanonical curves, or their variable parts, will certainly form a simple system if these bicanonical curves are not hyperelliptic (and so do not belong to a rational involution $I_2$). If, then, a regular tricanonical surface (for $p > 0$ and $p^{(1)} > 1$) is not simple, it must be representable on a double plane in such a way that the (hyperelliptic) bicanonical curves have as their images the rational curves of a linear system of at least $\infty^2$ curves, to which some fixed component may have to be added.

We should consider in turn the three cases in which the images of these bicanonical curves reduce to:

1) the $\infty^2$ lines of the plane;

2) the $\infty^5$ conics of the plane;

3) or, finally, the curves $C_n$ of some order $n$ ($> 1$), forming a linear system of dimension $2n - s$ with an $(n - 1)$-fold base point $O$ and no other base points ($s = 0$); or with one other simple base point $O_1$ ($s = 1$), or with $s$ ($> 1$) simple base points $O_1O_2\ldots O_s$ infinitely near $O$ (in distinct directions).

Hypothesis 1)---which gives $P = p + p^{(1)} = 3$, $p = 1$, and $p^{(1)} = 2$---is impossible, as we can see from our examination of the surfaces with these characters in \S~15.

Hypothesis 2) leads to the double plane with $C_8$ as its branch curve, that is, to type I) with $p = 3$ and $p^{(1)} = 3$, which we met in \S~17.

Hypothesis 3) occurs for $n = 2$ if we take as the branch curve of the double plane a $C_8$ of order 8 with two infinitely near triple points $O$ and $O_1$: the images of the bicanonical curves are the conics through $O$ and $O_1$.

\leavevmode \Pg{323}But the double plane so defined belongs to the more general type in which we take as branch curve a $C_{10}$ of order 10 with two infinitely near 5-fold points, namely type II) for $p = 2$ and $p^{(1)} = 2$: when $C_{10}$ also has a double point, it can be reduced by a quadratic transformation to a $C_8$ with a point of type $[3, 3]$.

To discuss in general the possibilities allowed by hypothesis~3), suppose that the bicanonical curves of our double plane contain a fixed part of order $d$, to be added to the $C_n$. If adding this part is not to enlarge the system $\lvert C_n\rvert$, it must consist of fundamental lines for $C_n$, counted $h_1h_2\ldots h_s$ times, respectively, that is, of lines $OO_i$; so it must pass through $O$ with multiplicity $d$ and through $O_i$ with multiplicity $h_i$. Thus the branch curve of the double plane will be a $C_{2m}$ of order $2m$ whose second adjoints are the curves $C_n + \Sigma h_i \cdot OO_i$, of order $n + d = n + \Sigma h_i$; and we will have
\[ 2m = n + d + 6. \]

We need only keep in mind, besides this, that $C_{2m}$ must have multiplicity $n - 1 + d + 2 = n + d + 1 = 2m - 5$ at $O$. Now on a double plane whose branch curve $C_{2m}$ has a $(2m - 5)$-fold point $O$, the images of the bicanonical curves are in general curves of order $2m - 6 = n + d$ passing through $O$ with multiplicity
\[ 2m - 8 = n + d - 2; \]
for this multiplicity to increase by 1, to $n + d - 1$ (as it does for the $C_n + \Sigma h_i \cdot OO_i$), there must be another $(2m - 5)$-fold point of $C_{2m}$ near $O$. But the sum satisfies
\[ 2m - 5 + 2m - 5 \leq 2m, \]
and so
\[ m = 5,\qquad 2m = 10 \]
or (in particular)
\[ m = 4,\qquad 2m = 8; \]
thus we recover type II).

In conclusion, we will state the theorem:

\textit{The tricanonical surface of a regular surface of genera $p > 0$ and $p^{(1)} > 1$ is always a simple surface of order $\leq 9(p^{(1)} - 1)$, with the exception of the two types I) and II) of surfaces birationally equivalent to a double plane, corresponding to the values $p = 3$ and $p^{(1)} = 3$, and $p = 2$ and $p^{(1)} = 2$.}

For these two types I) and II), both the bicanonical and the tricanonical surface turn out to be double: for I) the bicanonical surface is a double Veronese surface (an $F_4$ in $S_5$), and for II) a double quadric cone in $S_3$; the tricanonical surface is, in the first case, a double surface $F_9$ of order 9 with elliptic sections in $S_9$, and in the second case a double surface $F_6$ of order 6 with elliptic sections in $S_6$.

\leavevmode \Pg{324}Since, then, the tricanonical curves of our surfaces are never hyperelliptic, it follows (for $p > 0$) that their adjoints do not belong to an involution; that is, \textit{on a regular surface with $p > 0$ and $p^{(1)} > 1$, the quadricanonical curves} (or their variable components), \textit{and hence also the $i$-canonical curves for $i > 4$, always form a simple system.}

This proposition, which asserts that pluricanonical surfaces ($p^{(1)} > 1$) are simple for $i > 3$, will probably extend to the case $p = 0$; but that calls for a more difficult analysis, which we will not go into (cf., for $p^{(1)} = 2$, the discussion in \S~16).

\Opens{325}\Chapter{13}{IX}{Irregular surfaces and continuous systems of inequivalent curves}{Irregular surfaces and continuous systems of inequivalent curves}

\Sec{sec.IX.1}{1}{Introduction.}{Introduction}

Let us recall some observations we made in Chapter~IV, \S~12.

First, let us say that when we speak of curves and of linear or continuous systems of curves $C$ on a surface $F$, we will as a rule mean \textit{irreducible curves with no multiple points}\Note{1}{s174R-1}{If we also want to consider curves $C$ with multiple points, we should take these points to be assigned base points for the linear and continuous systems in question.}.

We have seen that, on a regular surface, a complete linear system of curves $\lvert C\rvert$ has a complete characteristic series. And a surface with a continuous system of curves $C$ made up of $\infty^d$ distinct linear systems, that is, a system $\{C\}$ containing $\infty^d$ inequivalent curves with $d > 0$, is irregular, with irregularity
\[ p_g - p_a \geq d. \]

The assertion follows at once for continuous systems $\{C\}$ of $\infty^{r+d}$ irreducible curves made up of $\infty^d$ linear systems of a certain (generic) dimension $r$: for the characteristic series cut out on a generic $C$ by the infinitely near curves of $\{C\}$ will have dimension
\[ r + d - 1, \]
so the characteristic series of the linear system $\lvert C\rvert$ will have deficiency (at least) $d$; we need only invoke Castelnuovo's theorem (Chapter~IV, \S~12), which gives
\[ d \leq p_g - p_a. \]

Moreover, this inequality also holds for continuous systems $\{C\}$ made up of reducible curves. First, \Pg{326}we can set aside any fixed components that may be part of the $C$, and second, if the variable $C$ are reducible, subtracting them from a sufficiently large linear system $\lvert L\rvert$ will give a continuous system $\{L - C\}$ that---apart from fixed components---consists of irreducible curves and contains, like $\{C\}$, at least $\infty^d$ inequivalent curves.

The main purpose of this chapter is to set out the arguments that lead to the converse of the preceding theorem, in the following sense: on an irregular surface of genera $p_a$ and $p_g > p_a$, and thus of irregularity $q = p_g - p_a$, there always exist continuous systems of curves made up of $\infty^q$ distinct linear systems.

Having continuous systems of inequivalent curves will thus be the \textit{characteristic property of irregular surfaces.} And the theorem that states it and makes it precise as above, in terms of the value of $p_g - p_a$, may be called the \textit{fundamental theorem} of the theory of irregular surfaces.

But before tackling the proof of the fundamental theorem, given the delicate nature of the difficulties it presents, we should work under the more general hypotheses that leave it aside, and see what can be said of surfaces containing continuous systems of $\infty^q$ inequivalent curves when all we know is that
\[ 0 \leq q \leq p_g - p_a, \]
as we saw above. To this end we will distinguish two irregularities of the surface, not necessarily equal a priori: \textit{the numerical irregularity}
\[ p_g - p_a \]
and \textit{the geometric irregularity} $q$, that is, the largest dimension of a continuous series of inequivalent curves to be found on the surface:
\[ q \leq p_g - p_a. \]

\Goon{}In any case, this number $q$ designates an invariant character of the surface itself: all the known examples of irregular surfaces (surfaces with an irrational pencil of curves, surfaces of pairs of points on a curve, etc.) give $q > 0$ and, indeed, $q = p_g - p_a$.

\Sec{sec.IX.2}{2}{The arithmetic condition for a curve on a surface of geometric irregularity $q$ to belong to a continuous series $\infty^q$ of inequivalent curves.}{The arithmetic condition for a curve on a surface of geometric irregularity q to belong to a continuous series ∞^q of inequivalent curves}

Let $q > 0$ be the geometric irregularity of a surface $F$. This means that $F$ has a continuous series $\{D\}$ of $\infty^q$ inequivalent curves, and no larger series of this kind.

\leavevmode \Pg{327}The question is: can we give an arithmetic criterion for a curve $C$ on $F$ likewise to belong to a series of $\infty^q$ inequivalent curves, that is, to a series made up of $\infty^q$ distinct complete linear systems?

The answer comes from calculating the virtual dimension of the system determined by the curve $C$ (of genus $\pi$, degree $n$, and index of speciality $i$):
\[ r = p_a + n - \pi + 1 - i. \]

Indeed, let $\lvert C\rvert$ be an \textit{arithmetically effective} linear system of curves, irreducible or reducible, of degree $n$, genus $\pi$, and index of speciality $i$, meaning that its virtual dimension satisfies
\[ p_a + n - \pi + 1 - i \geq 0; \]
we will associate with it another regular linear system $\lvert D\rvert$ (irreducible, etc.), large enough that $\lvert C + D\rvert$ is also regular. We may suppose that $\lvert D\rvert$ is contained in a continuous system $\{D\}$ made up of $\infty^q$ inequivalent linear systems, one of which---different from $\lvert D\rvert$---we will denote by $\lvert\overline{D}\rvert$.

Now we can construct the system $\lvert C\rvert$ by splitting off a curve $D$ from $\lvert C + D\rvert$, and its dimension turns out to be $\geq p_a + n - \pi + 1 - i$, since $\lvert C + D\rvert$ cuts out on this $D$ a series (complete or not) whose index of speciality is precisely $i$ (cf.~Chapter~IV, \S~11).

Consider the series cut out by the same system $\lvert C + D\rvert$ on a $\overline{D}$. For a generic choice of $\overline{D}$ in $\{D\}$, this series cannot have an index of speciality greater than $i$, because by varying $\overline{D}$ continuously we can make it tend to $D$, and in passing to the limit the index of speciality of the series cannot decrease. The dimension of the linear system $\lvert\overline{C}\rvert = \lvert C + D - \overline{D}\rvert$ will therefore turn out (by the familiar calculation given by the Riemann--Roch theorem) to be $\geq p_a + n - \pi + 1 - i$: so, as $\overline{D}$ varies, we will get $\infty^q$ distinct complete linear systems forming an irreducible series $\{C\}$.

Let us state the theorem we have reached:

\textit{On a surface of geometric irregularity $q > 0$, an arithmetically effective linear system, that is, one of degree $n$, genus $\pi$, and index of speciality $i$ such that}
\[ p_a + n - \pi + 1 - i \geq 0, \]
\textit{always belongs to a series of $\infty^q$ inequivalent linear systems.}

Here we see the simplest definition of geometric irregularity (and then of the difference $p_g - p_a$ in light of the fundamental theorem that gives the characteristic property of irregular surfaces).

\Opens{328}%
\Sec{sec.IX.3}{3}{The Picard variety of an irregular surface.}{The Picard variety of an irregular surface}

In the preceding section we saw how, on a surface of geometric irregularity $q\ (>0)$, the $\infty^q$ linear systems forming a certain continuous system $\{|C|\}$ or $\{C\}$ are linked to those of another, analogous continuous system $\{D\}$: there is a one-to-one correspondence between the elements (linear systems) of $\{C\}$ and those of $\{D\}$, corresponding linear systems being residual to one another with respect to a $|C+D|$. This observation (which is due to \textsc{Castelnuovo}) can be made precise as follows: \textit{The elements (linear systems) of the continuous series of $\infty^q$ systems belonging to a surface of geometric irregularity $q\ (>0)$ can be thought of as the points of one and the same abelian variety $V$}, which \textsc{Castelnuovo} chose to name after the French geometer, as the \textit{Picard variety} corresponding to the surface.

Indeed, the operation $+D-\overline{D}$ by which we pass from a linear system $|C|$ to another linear system $|\overline{C}|$ contained in $\{C\}$ can be interpreted as a point transformation of the variety $V$ into itself. It is obvious that all analogous transformations commute and form a group of $\infty^q$ transformations acting simply transitively, without exceptions, on this variety $V=V_q$ (of $q$ dimensions): this is precisely what characterizes it as a nondegenerate \textit{abelian variety}.

The following considerations clarify the meaning of the theorem we have reached.

Let us pose the problem of finding all curves of a given order $n$ on an algebraic surface $F$.

A priori, these curves---being subject to algebraic conditions in order to lie on $F$---will fall into a certain number of families and will therefore form, in general, continuous algebraic systems.

These systems will be linear systems if $F$ is regular. But if $F$ has geometric irregularity $q$ $(p_g>p_a)$, these systems---viewed as varieties whose elements are distinct linear systems---will not be algebraic varieties of just any kind, but abelian varieties $V_q$, or at least they will form abelian varieties together with their multiples.

To see better what this means, it will help to recall a few things about abelian varieties themselves (cf.~\S~9).

\Sec{sec.IX.4}{4}{The characteristic property of irregular algebraic surfaces: the fundamental theorem for $p_g=0$.}{The characteristic property of irregular algebraic surfaces: the fundamental theorem for p\textunderscore{}g=0}

The proof of the fundamental theorem on irregular surfaces, which we stated in \S~1\Sic{215}, is \Pg{329}simplest for surfaces of genus $p_g=0$; for $p_g>0$ it calls for more delicate considerations. It is therefore better to distinguish the two cases.

Suppose first that $p_g=0$, and therefore $p_a=-p<0$.

Consider on our surface $F$ a complete linear system $|C|$ that is regular and non-special, of genus $\pi$ and degree $n$, and hence of dimension
\[ r=-p+n-\pi+1. \]

And with it let us associate another linear system $|D|$, also regular, of genus $\varrho$ and degree $\nu$, and therefore of dimension
\[ r'=-p+\nu-\varrho+1, \]
such that the sum $|C+D|$ is also a regular system (cf.~Chapter~IV, \S~8).

Letting $m$ denote the number of intersections of $C$ and $D$, we can write the genus and degree of $|C+D|=|E|$ as
\[ \begin{aligned} \Pi &= \pi+\varrho+m-1\\ N &= n+\nu+2m, \end{aligned} \]
and hence its dimension as
\[ R=-p+N-\Pi+1=-p+(n-\pi)+(\nu-\varrho)+m+2, \]
that is,
\[ R=r+r'+p+m. \]

Recall that, by the \textit{principle of degeneration or breaking up}\Note{1}{s176R-1}{Cf.~\textsc{Enriques--Chisini}, Book~V, Chapter~III, 35 (vol.~III, p.~405).}, an irreducible curve with a certain number $m$ of double points cannot become reducible in a continuous limit unless its components, if free of multiple points, have at least $m+1$ points in common (that is, one extra double point, through which the two components of the reducible curve are connected). From this principle we deduce that, by requiring the curves $E$ to have $m$ double points, we will not get a continuous system $\overline{E}$ of dimension $r+r'+p>r+r'$ made up of irreducible curves and containing the system of the curves of $|E|=|C+D|$ that break up into a curve of $|C|$ and a curve of $|D|$. We will instead define a system of which at least one part (of the same dimension) contains a continuous system of curves that break up into a curve of the order of $C$ and a curve of the order of $D$, these two components thus describing complementary nonlinear continuous systems, say $\{C\}$ and $\{D\}$.

\leavevmode \Pg{330}To each curve $C$ of the larger continuous system $\{C\}$ there corresponds, as residual with respect to $|E|$, a linear system of curves $|D|$, and conversely. So it is easy to calculate the dimension of the continuous system $\{C\}$, which must be (at least) $r+p$, and likewise that of $\{D\}$, which must be $r'+p$. In fact, we can say that $\{C\}$ consists of a series of (at least) $\infty^p$ inequivalent linear systems of dimension $r$, because the dimension of the complete linear systems making up $\{C\}$, which is a priori $\ge r$, cannot be $>r$: these linear systems tend continuously to the $|C|$ we started from, which has dimension exactly $r$.

But when the geometric genus of $F$ is $p_g=0$, we know that $F$ cannot contain a continuous system of curves made up of $\infty^d$ distinct linear systems with $d>p_g-p_a=p$; we conclude, therefore, that on irregular surfaces of geometric genus $p_g=0$ there are continuous systems of $\infty^p$ inequivalent curves, and no systems made up of a larger series of such curves.

We will sum up our results by stating the \textit{Restricted fundamental theorem: A surface of negative arithmetic genus $p_a=-p$ certainly contains continuous systems made up of $\infty^p$ inequivalent curves, and, if the geometric genus is $p_g=0$, it has no larger systems of inequivalent curves; in other words, its geometric irregularity satisfies}
\[ q\ge p\Sic{216} \]
and for $p_g=0$ \textit{equals the numerical irregularity}
\[ p_g-p_a=p. \]

\Sec{sec.IX.5}{5}{The fundamental theorem for $p_g>0$.}{The fundamental theorem for p\textunderscore{}g>0}

Let us try to extend the fundamental theorem to surfaces of geometric genus $p_g>0$ and arbitrary arithmetic genus $p_a<p_g$. To do so, let us again consider, on the surface $F$ (assumed to have genera $p_a$ and $p_g$), two non-special regular linear systems $|C|$ and $|D|$ with characters $n,\pi$ and $\nu,\varrho$, such that the sum $|E|=|C+D|$ is also regular and cuts out on a $D$ a complete non-special series $g_{m+\nu}$.

Writing $N$ and $\Pi$ for the characters of $|E|$, we see (as above in the case $p_g=0$) that the linear system $|E|$ will have dimension
\[ \begin{aligned} & R=p_a+N-\Pi+1=p_a+(n-\pi)+(\nu-\varrho)+m+2\\ & \qquad\qquad\qquad\qquad(m=CD), \end{aligned} \]
or
\[ R=r+r'+m-p_a, \]
\Pg{331}where $r$ and $r'$ are the dimensions of $|C|$ and $|D|$. Now if the linear system $|C|$ is to lie in a continuous system $\{C\}$ of dimension $r+q=r+p_g-p_a$ (made up of $\infty^q$ distinct linear systems), then requiring the $E$ on $F$ to have \textit{$m$ double points}, which makes \textit{these curves break up} into a $C$ of $\{C\}$ and a $D$ of the residual system $\{D\}$, must impose---not $m$ independent conditions (or $m-p_a$, as the existence of $|C|$ and $|D|$ might suggest)---but \textit{only $m-p_g$ conditions}. If this happens, the continuous system $\{C\}$, of dimension $p_g+n-\pi+1$, will have the complete characteristic series on a $C=C_0$ and so cannot be enlarged.

Thus, to show that ``requiring the $E$ on $F$ to have $m$ double points, which makes these curves break up into curves of $\{C\}$ and $\{D\}$, cannot impose more than $m-p_g$ conditions'', and hence that the geometric irregularity $q$ of $F$ equals the numerical irregularity $(q=p_g-p_a)$, we are led to examine the characteristic series of the continuous system $\{C\}$; it seems that we will have the proof we are after if we can see that this series is complete.

And to do this we need only consider the curves $E$ of $|E|=|C+D|$ through the group $G$ of the $m$ points common to the two components $C_0$ and $D_0$ of a reducible $E$, $E_0=C_0+D_0$. These $E$ cut out the complete characteristic series on $C_0$, and one of them, together with $E_0$, determines a linear pencil of curves that touch at the points of $G$. It follows that the curve of the pencil infinitely near $E_0$ also has $m$ double points near those of $G$\Note{1}{s177R-1}{Cf., for example, \textsc{Enriques--Chisini}, \textit{Lezioni}, Book~II, \S~5, vol.~I, p.~183 and Book~III, Chapter~II, \S~20, vol.~II, p.~167.}. And so, if the principle of degeneration applies to these infinitely near curves as well, this curve must break up into two curves $C_1$ and $D_1$, the first of which---near $C_0$---cuts out on $C_0$ a group (which can be assigned arbitrarily) of the characteristic series.

Have we now proved the fundamental theorem (for arbitrary $p_g$)?

No, we must not be misled by the appearance of a proof: the theorem in question concerns an \textit{integral property}, and we have established only a \textit{differential property} which follows from it but does not necessarily imply it in turn. Indeed, at most we have proved that ``the characteristic series of $C_0$ is cut out in full by curves $C_1$ infinitely near it'', but not that the $C_1$ really belong, as curves tending to the limit, to a continuous system of proper curves $\{C\}$.

Here we come to a critical point in the proof, whose historical significance we will bring out later (\S~6): the condition that ``$m-p_g$ double points imposed on the $E$ must bring with them a further \Pg{332}$p_g$ double points'' has been verified not ``in the large'' but ``in the small'', up to infinitesimals of higher order, for the curves infinitely near $E_0$.

The differential property ``in the small'' follows, as we said, from the integral property or property ``in the large'' that we want to establish; but the latter does not in turn follow from the former.

To make the point clearer, consider a variety $V_r$ of dimension $r$, defined in a space $S_R$ $(R>r)$ as the intersection of a certain number of hypersurfaces (or of differentially distinct linear sheets of the same algebraic hypersurface). To find the dimension $r$, we are led to look for the number $s$ of linearly independent points in the neighborhood of the first order of a generic point $P$ of $V_r$; but it is clear that the varieties whose intersection defines $V_r$ may have a certain degree of contact at every point of this intersection, and in that case the number of points near $P$ just mentioned will be $s>r$.

For example, for $r=1$, $V_1$ can be the curve of contact of two or more surfaces in $S_3$, a curve to be counted twice; then the number of independent points on it near a point $P$ is no longer $r=1$, but $s=2$.

This clarification also shows what we must do to fill the gap that remains in our proof of the general fundamental theorem for $p_g>0$, passing from the property we have recognized in the small to the property in the large discussed above.

Consider $V_r$ in $S_R$, defined as the intersection of $m$ hypersurface sheets corresponding to the curves of $|E|=|C+D|$ with $m$ double points (which constitute the largest continuous system containing the $E$ that break up into a curve $C$ of the order of $C_0$ and a curve $D$ of the order of $D_0$): the $m$ sheets must not all touch one another along $V_r$ or at a generic point $P$ of it. This means that there can be no linear branch of a curve issuing from $P$ that has contact of finite order $s$ $(\ge 1)$ with these sheets but not with $V_r$; in other words, if such a branch has $h<s+1$ $(>0)$ successive points in common with $V_r$, the next point, the $(h+1)$th, will also lie on this variety. \NP{} Or, returning from $V_r$ to our surface $F$, we must show that for every curve $C_1$ infinitely near $C_0$ in the neighborhood of the first order, there is a series of infinitely near curves $C_1C_2\Dots$ in the neighborhoods of successive orders $1,\ 2,\ 3\,\Dots$, a \textit{regular} series (that is, one that can be treated as a linear branch). The $C_1$ is part of a reducible curve $E_1=C_1+D_1$ near $C_0+D_0$; $C_2$ will be part of a subsequent curve $C_2+D_2$, and so on. \NP{} To meet this requirement and thus complete the \Pg{333}general proof of the fundamental theorem, an idea\Note{1}{s178R-1}{The author left the following part incomplete, and so the arguments it contains have numerous gaps; nevertheless, we thought it best to include it because it contains ideas that, if suitably completed, might provide a starting point for putting the theory in order. (Editors' note).} suggests itself quite naturally: since we are given on $F$ two inequivalent infinitely near curves, $C_0$ and $C_1$, applying the operation $C_1-C_0$ successively to a curve, say $C_1$, will define the series of successive curves $C_2C_3\,\Dots$, or the series of linear systems they determine. Here, to be sure, a bold intuition comes into play: we assume that ``we can operate on the surface $F$ by adding and subtracting curves, even when the curves are infinitely near''. We want to justify this intuition. \NP{} Let us start from a somewhat analogous question about curves. If, on a curve $L$ of genus $p>0$, we consider two inequivalent groups of $p$ points, $G$ and $G'$, the operation $+G'-G$ applied successively starting from $G$ leads to a (generally) unlimited series of groups
\[ G,\quad G',\quad G'',\quad G''',\quad \Dots \]
that correspond to the images of $G$ under the powers of a transformation of the first kind $T$ of the Jacobian variety $V$ of $L$. Hence the series of successive groups, $G'',\,G'''\Dots$, does not cease to be defined\Note{2}{s178R-2}{In the precise sense of the differential conditions that define infinitely near points. Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}, Book~IV, vol.~II.} when $G'$ becomes infinitely near $G$: in this case the transformation $T$ becomes a generating infinitesimal transformation of the continuous group of $V$, in the sense of \textsc{S. Lie}, and defines an analytic series $t$, a trajectory of the Jacobian group of $L$.

To pass from here to infinitely near curves on a surface, we must first justify the principle of breaking up for a curve infinitely near a $C_0+D_0$ and having (as in the construction described above) $m=C_0D_0$ double points near the points common to $C_0$ and $D_0$; we must therefore show that this curve is a $C_1+D_1$, made up of two parts, one near $C_0$ and the other near $D_0$.

For this we can suppose that $C_0$ and $D_0$ are non-special normal curves in spaces of very high dimension relative to their genera: indeed, a transformation of the given surface $F$ reduces us to this case. It is then easy to verify that, in the space of $F$, the irreducible curves $E$ of order $N$ and genus $\Pi$ that make up the family defined by the reducible $C+D$ form a variety of a certain dimension $R$. Within it there is a variety \Pg{334}of dimension $R-m$ consisting of the (reducible) $E=\overline{E}$ with $m$ double points and containing the family of the $C+D$, so that the breaking up of the $E$ \textit{in the space} of $F$ (we are not saying on the surface) depends on exactly $m$ independent conditions, and no fewer.

To prove this, project the reducible curve $C_0+D_0$ with $m$ double points (common to $C_0$ and $D_0$) from a suitable linear space onto a (reducible) $N$-fold line with $2N+2\Pi-2$ critical points. \NP{} We may think of this $N$-fold line as a Riemann surface with $N$ sheets, which---for a certain choice of loops, taken in a given order, and a suitable labeling of the branches---can be defined by a system of transpositions of the branches, like the one in the Lüroth-Clebsch theorem\Note{1}{s179L-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}, Book~V, Chapter~I, \S~3, vol.~III, p.~26; Chapter~III, \S~33, vol.~III, pp.~359--376.}. Thus (with $n,\pi$ and $\nu,\varrho$ the characters of $C_0$ and $D_0$, respectively) we will have:

1) first, $2n+2\pi-2$ loops, each corresponding to an even number of like transpositions $(12)\ (12)\,\Dots\,((n-1)n),\ ((n-1)n)$;

2) then $m$ loops (going to the $m$ apparent critical points that are the images of the points common to $C_0$ and $D_0$), each corresponding to the product of two transpositions
\[ (n(n+1))\cdot(n(n+1))=1; \]

3) and finally $2\nu+2\varrho-2$ loops, each corresponding to an even number of like transpositions
\[ \begin{aligned} ((n+1)(n+2)),&\quad ((n+1)(n+2))\,\Dots\\ ((n+\nu-1)(n+\nu)),&\quad ((n+\nu-1)(n+\nu)). \end{aligned} \]

Now, by the existence theorem\Note{2}{s179L-2}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}, Book~V, Chapter~III, \S~33, loc. cit.}, we can vary the multiple line so defined continuously, separating the two branch points that come together in one of the apparent critical points. We see, then, that the reducible curve $\overline{E}=C_0+D_0$, in the space of $F$, can vary in a certain variety $\infty^R\ V$ of irreducible curves $E$, and that within it is a variety $\infty^{R-m}\ \overline{V}$ of reducible curves with $m$ double points, so that the curves infinitely near $C_0+D_0$ with $m$ double points constitute precisely the linear neighborhood of this curve element on $\overline{V}$. \NP{} Thus we have finally proved the \textit{fundamental lemma}: ``every curve $E$ with $m$ double points, infinitely near $C_0+D_0$ (in the space of $F$), belongs to a (regular) $\infty^1$ series of reducible curves containing $C_0+D_0$, and so must be taken to have actually \Pg{335}broken up into two improper curves $C_1$ and $D_1$, of the orders of $C_0$ and $D_0$, respectively, and near these curves''.

The fundamental lemma just established means that ``the curve infinitely near $C_0$ that is part of a curve near $C_0+D_0$ with $m$ double points, of the kind we have learned to construct on the surface $F$, \textit{depends} only on $C_0$ and \textit{not} on the choice \textit{of a $D_0$}, which can be associated with it in infinitely many different ways within a regular system $|D|$''.

On this basis we want to see that after this curve $C_1$ there is another curve $C_2$ in the neighborhood of the second order of $C_0$, and then a curve $C_3$, and so on.

Let us take the liberty here of speaking of \textit{infinitely near curves}, which we presume are defined by differential conditions just as points on a curve are, as \textit{proper curves}; we will justify this use of the language later.

On the surface $F$, which contains the linear systems $|C|$ and $|D|$ considered above, construct a normally large linear system $|L|$ of a certain genus $P$, such that $|C|$ and $|D|$ cut out, on a generic $L$ as well as on every (irreducible) $L$ with a double point, \textit{complete series} of order less than $P$\Note{1}{s179R-1}{Cf.~Chapter~IV, \S~10.}. Consider a generic pencil of curves $L$ in $|L|$, with a certain group $\Gamma$ of base points: we say, to begin with, that ``the inequivalent infinitely near curves $C_0$ and $C_1$ cut out inequivalent groups on the $L$ of the pencil''.

This assertion follows from the fact that $|C_0|$ cuts out a complete series on every $L$: thus---since $M=CL>C_0^2$---there are as many equivalent curves infinitely near $C_0$ as there are groups on $L$ equivalent to $C_0L$ and near it; and if $C_1$ cut out on an $L$ a group equivalent to $C_0L$, then $C_1$ would also have to be equivalent to $C_0$.

Now we can modify our assumptions slightly and make them more precise: let $C_0$ belong, within $\{C\}$, to a regular system of dimension $r=p_a\Sic{221}+n-\pi+1$, so that the curve itself is determined by $r$ simple base points forming a subgroup $A$ of $\Gamma$ (and similarly, if necessary, let $|D_0|$ also have dimension $r'=p_a+\nu-\varrho+1$, so that the curve $D_0$ is determined by imposing $r'$ simple base points forming a subgroup $B$ of the same $\Gamma$). Then, from the base group $\Gamma$ of the pencil of the $L$, we will choose, outside $A$ and $B$, a further $P-M$ points (which can be reduced to a single point counted $P-M$ times), forming a certain group $S$. Added to the group of $M$ points in which $C_0$ meets $L$, they give a non-special group $G$ of $P$ points on it; added to the group cut out by $C_1$, they likewise give a group $G_1$ of $P$ points, infinitely near \Pg{336}and inequivalent to $G$. The correspondence between $G$ and $G_1$ (an infinitesimal transformation of the group of the Jacobian variety of $L$) generates on the $L$ of the pencil an analytic series $t$ of groups of $P$ points, to which there belongs a group $G_2$ infinitely near $G$, in the neighborhood of the second order of $G$, that is, following $G_1$. As $L$ varies in its pencil, the group $G_2$, which turns out to be determined algebraically and rationally\Note{1}{s180L-1}{The differential expression defining $G_1$, from which we can derive this expression for $G_2$, was calculated by \textsc{Chisini}. Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}, Book~VI, Chapter~II, \S~28, vol.~IV, p.~143.}, will describe on the surface $F$ a curve $C_2$ infinitely near $C_0$, in its neighborhood of the second order, and following $C_1$. To this we must add the infinitesimal curves, not connected with these curves, that surround the points of the group $A$.

To justify the assertion that, as $L$ varies in the pencil, $G_2$ generates a curve $C_2$ near $C_1$ and of the same order, we must see that the locus of $G_2$, defined up to irreducible curves $L$ of the pencil, does not contain any of the points of its base group $\Gamma$ outside $A$, and hence that on an \textit{arbitrary} $L$ of our pencil (chosen generically in $|L|$) the group of points $G_2$ (near $G$ in the neighborhood of the second order) cannot be special.

To this end, observe that:

1) on a curve $L$ of genus $P$, the group $G_2$ cannot be special unless the groups $G$ and $G_1$ are special as well, since a group infinitely near a non-special group is certainly non-special;

2) since the group of $M$ points $LC_0$ (with $A$ removed) does not belong to a linear series of dimension $>0$, adding a generic group of $P-M$ points (the group $S$) gives a non-special group\Note{2}{s180L-2}{This is a simple consequence of the Riemann--Roch theorem. Cf., for example, \textsc{Enriques--Chisini}, \textit{Lezioni}, Book~V, Chapter~I, vol.~III.}. To get a special group of $P$ points, we must impose \textit{one} condition on $S$, and at least \textit{one more condition} must be imposed on the choice of $S$ on $L$ if the group $G_1=S+LC_1$\Sic{222} is to be special as well. Thus choosing a group $S$ of $P-M$ points of $L$ that, when added to $LC_0$ and $LC_1$, gives two special groups $G$ and $G_1$, requires $S$ to satisfy at least \textit{two} conditions.

With that in place, let us take up again the construction outlined above of a pencil of curves $L$ in $|L|$. We first choose a particular curve $\overline{L}$ of $|L|$ (irreducible of genus $P$), and on it a group of $r$ points imposed as base points on $|C|$, then a group $S$ of $P-M$ points to be added to the points of the group $LC_0$ (from which $A$ has been removed), and finally, on the same $\overline{L}$, a group $\Gamma$ of the \Pg{337}characteristic series $g_N^{R-r}$ of $\overline{L}$, containing $A$. If the group $G=S+LC_0$ of $P$ points is to be special on $\overline{L}$ and is to have, on that same curve, a near group $G_1=S+LC_1$ that is also special, then the choice of $S$ must satisfy, as we said, at least two conditions. If, on the other hand, the analogous conditions are to hold on a curve $L$ of the pencil whose base group is $\Gamma$, then, since we have one parameter at our disposal here, the choice of $S$ and therefore of $\Gamma$ on $\overline{L}$ will still have to satisfy at least one condition, and so we will have a pencil of the $L$ that is not chosen generically in $|L|$. \NP{} In this way the assertion is proved: the group $G_2$ constructed as above on the $L$ of a generic pencil of $|L|$ describes a curve near $C_1$ and of the same order (not passing through any of the base points of $\Gamma$). And we should point out that our argument does not fail because a pencil of the $L$ will in general contain (irreducible) curves of effective genus $P-1$ with a double point $X$: we may take these curves to be of virtual genus $P$ (treating the double point $X$ as virtually nonexistent). This means that a group $S$ of $(P-1)+1$ points on such an $L$ is to be considered non-special if it does not belong to an $\infty^1$ linear series with a neutral pair $X_1X_2$ corresponding to $X$. Thus, in this case too, the speciality of $G$ and $G_1$ imposes at least two conditions that the choice of the group $S$ must satisfy.

In the preceding discussion we speak of the curves $C_1\ C_2\,\Dots$ infinitely near $C_0$ as though they were proper curves. To justify this language, we must show that these curves really can be defined by \textit{passing to the limit} from proper curves. This happens first for the curve $C_1$ infinitely near $C_0$ in the neighborhood of the first order: for we have seen that $C_1$ is part of the reducible curve near $C_0$ in a pencil, the curve that is the limit at $\lambda=0$ of $C_0+D_0+\lambda E$ $(|E|=|C+D|)$, where the $m$ points of the group $C_0D_0$ are base points of the pencil. It is quite true that the curve of this pencil is irreducible for $\lambda\ne 0$ and tends to $C_0+D_0$; but by the fundamental lemma established above, for infinitesimal $\lambda$ this curve acquires $m$ double points\Sic{223} and breaks up into $C_1+D_1$. This means that the analytic series $t\ \infty^1$ of the groups of points determined by $G$ and $G_1$ on the $L$ of that pencil does not depend at all on the choice of $D_0$ or of the system $|D|$ that we associated with $|C|$.

Now we can construct a proper curve whose variation defines $C_2$ by considering, on a generic $L$ of this pencil:

1) the group $G$ cut out by $C_0$, to which we add the points of $A$;

2) the group $G'$ made up (in addition to $A$) of the points of $C_0+D_0+\lambda E$ near those of $G$;

3) the group $G''$ of $P$ points that corresponds to $G'$ under the transformation $(GG')$ of the Jacobian variety of $L$.

\leavevmode \Pg{338}The locus described by $G''$ as $L$ varies in the pencil serves precisely to define the curve $C_2$ that follows $C_0\Sic{224}$ and $C_1$.

To be sure, as long as $\lambda\ne 0$, this locus is an irreducible curve tending to a larger curve than $C_0$, namely to $C_0+D_0$. Indeed, as $L$ varies in the pencil, a point of $C_0+D_0+\lambda E$ near $C_0$ can be interchanged with a point near $D_0$, so the curve defined by the varying $G''$ will be generated by the sum of $G''$ and an analogous $\bar{G}''$ defined with respect to $D_0$ and near this $D_0$; and the sum $G''+\bar{G}''$ will describe a curve $E_2$ that cuts out on the $L$ groups of the linear series cut out by $|E|=|C+D|$, or (a priori) of a multiple of this series, and whose limit---for $\lambda=0$---is $C_0+D_0$\Note{1}{s181L-1}{The justification of the assertion comes down to this: given on a curve $L$ of genus $P$ two groups of $P$ points $G$ and $\bar{G}$, and two other groups $G'$ and $\bar{G}'$ such that $G+\bar{G}=G'+\bar{G}'$, if we construct the groups $G''=G'+|G'-G|$ and $\bar{G}''=\bar{G}'+|\bar{G}'-\bar{G}|$, then $G''+\bar{G}''=G'+\bar{G}'=G+\bar{G}$.}.

But on $L$ the groups $G\,G'\,G''$ belong to an $\infty^1$ analytic series of groups of $P$ points which---as $\lambda\to 0$, when they become infinitely near---depends only on $C_0$ and $C_1$ and \textit{not on} $D_0$ or on $|D|$. So it really serves to define, in the neighborhood of the second order of $C_0$, the curve $C_2$, the irreducible part of $E_2$ as $\lambda\to 0$, whose existence we wanted to establish.

We have constructed on $F$ a curve $C_2$ near $C_1$ and following it, in the neighborhood of the second order of $C_0$, which is part of a reducible $E_2=C_2+D_2$ in the linear system $|E|=|C+D|$. Likewise, starting from $C_2$, we will construct a subsequent curve $C_3$, near $C_0$ in the neighborhood of the third order, and so on. This meets the requirement for the proof stated above: we have established that near the reducible $E_0=C_0+D_0$, successively in neighborhoods of every finite order, there are reducible curves of the system $|E|=|C+D|$ forming a regular series (which can be treated as a linear branch of a curve); and so the fundamental theorem is proved in general.

On a surface of geometric genus $p_g\geq 0$ and arithmetic genus $p_a<p_g$, every regular non-special linear system of irreducible curves $|C|$ is contained in a continuous system $\{C\}$ that cuts out the complete characteristic series on a $C$ and so consists of $\infty^q$ ($q=p_g-p_a$) distinct linear systems. Hence: \textit{the geometric irregularity of a surface always equals its numerical irregularity:}
\[ q=p_g-p_a. \]

And (\S~2) \textit{on a surface of irregularity $q$, every curve $C$ with characters $n$, $\pi$, and $i$ that is arithmetically effective, that is, such that}
\[ p_a+n-\pi+1-i\geq 0, \]
\textit{belongs to a continuous series of $\infty^q$ inequivalent curves.}

\Opens{339}%
\Sec{sec.IX.6}{6}{History of the theory of continuous systems.}{History of the theory of continuous systems}

The theory of continuous systems of curves on irregular surfaces is of fundamental significance, not only for the algebraic-geometric study of surfaces but also for the (transcendental) theory of the simple integrals (of total differentials) belonging to them, since it links these two different aspects of the science of surfaces. So, taking the general point of view that accords with its origins, we want to deepen our understanding of the general theory of these continuous systems by offering a historical perspective that also shows the significance of the errors the theory had to pass through. This is all the more essential if we take the view that the development of the theory has not yet reached a definitive form.

The 1900 memoir by \textsc{Castelnuovo--Enriques}, ``\Lang{italian}{Sopra alcune questioni fondamentali nella teoria delle superficie algebriche}''\Note{1}{s181R-1}{\textit{\Lang{italian}{Annali di Matematica}}, vol.~VI, ser.~II, p.~165.}, while bringing a series of efforts to a fruitful conclusion, posed new problems, such as that of determining the surfaces whose plurigenera vanish (and hence the surfaces of genus $p_g=0$ and negative arithmetic genus). To pursue these problems, and more generally to advance our knowledge of surfaces, in connection also with the transcendental theory of the French school, one tool suggested itself: the study of continuous systems of inequivalent curves.

The general study of such systems goes back to a note of 1893 by \textsc{G. Humbert}\Note{2}{s181R-2}{\textit{\Lang{french}{Sur une propriété d'une classe de surfaces algébriques.}} (Comptes rendus, 1893).}: the author proves that having such a system of curves implies the existence of simple integrals of the first kind (Picard integrals of total differentials) attached to the surface. \textsc{C. Segre} called his colleagues' attention to this note, and before long the subject was taken up by the Italian school of geometry. As early as 1896 \textsc{Enriques} made an indirect contribution\Note{3}{s181R-3}{\textit{\Lang{italian}{Un'osservazione relativa alla rappresentazione parametrica delle curve algebriche.}} Rendic. Circolo mat. di Palermo, 1896\Sic{225}.} by showing that ``on a surface a rational series of curves is always contained in a linear system''.

In 1899 \textsc{Enriques} began the geometric study of surfaces containing continuous systems $\{C\}$ of inequivalent curves\Note{4}{s181R-4}{\textit{\Lang{italian}{Una proprietà delle serie continue di curve appartenenti ad una superficie algebrica regolare.}} Rendic. Circolo mat. di Palermo, 1899.}, establishing that they are irregular. The author shows that the adjoint system \Pg{340}of a linear system $|C|$ contained in $\{C\}$ cannot cut out the complete canonical series on a $C$. He had communicated the result, before publication, to \textsc{Castelnuovo}, who replied by offering a second proof of the theorem, showing that the characteristic series of $|C|$ is necessarily deficient. And in the note he published, \textsc{Enriques} gives his colleague's proof after his own.

Later (in 1901) \textsc{Enriques} himself---seeking to understand the link between irregular surfaces as defined geometrically ($p_g-p_a>0$) and those with simple integrals of the first kind---proved that ``surfaces with $q$ simple integrals of the first kind with $2q$ periods contain continuous systems of inequivalent curves\Note{1}{s182L-1}{\textit{\Lang{french}{Sur les surfaces algébriques admettant des intégrales de différentielles totales de première espèce.}} Annales de Toulouse (2), 3, p.~77.}''.

For his part, \textsc{Castelnuovo} succeeded in proving that ``a surface of genus $p_g=0$ and $p_a<0$ that contains a continuous system of inequivalent curves consequently also has an irrational pencil of curves'' (\S~11). This was a property whose significance depended on possible further advances in the theory, and \textsc{Castelnuovo} went no further than communicating it to \textsc{Enriques}, who would make it public later (1904), when he could deduce that ``every surface with $p_g=0$ and $p_a<0$ always has such an irrational pencil''. \NP{} In the meantime, in 1902, \textsc{F. Severi}, who had recently graduated from the University of Turin, came on the advice of his teacher \textsc{C. Segre} to the University of Bologna as assistant to the chair of geometry, then held by \textsc{Enriques}, in order to come into closer contact with those studying the theory of surfaces. \textsc{Enriques} at once drew the young geometer's attention to continuous systems, and in particular suggested that he study a particular family of surfaces containing such systems, the surfaces that represent pairs of points of a curve; \textsc{Severi} did indeed devote a paper to them, published in 1903\Note{2}{s182L-2}{\textit{\Lang{italian}{Sulle superficie che rappresentano le coppie di punti di una curva algebrica.}} Atti della R. Accademia di Torino, January 1903. \NP{} We should say that, independently of \textsc{Severi}, \textsc{M. De Franchis} also published in the meantime a study \textit{\Lang{italian}{Sulla varietà $\infty^2$ delle coppie di punti di due curve o di una curva algebrica.}} Rendic. Circolo mat. di Palermo, 1903.}. \NP{} The study of surfaces representing pairs of points of a curve offered examples well suited to clarifying general questions: there, in particular, \textsc{Severi} encountered the problem of the basis, which would later become the subject of some of his most \Pg{341}important studies. In the meantime it offered an occasion to introduce the broader concept of the characteristic series.

The idea was already present in germ in the proof that, as we said, \textsc{Castelnuovo} had communicated to \textsc{Enriques}, concerning the deficiency of the characteristic series of a $|C|$ contained in a $\{C\}$ of inequivalent curves. For in it we see the deficient series of $|C|$ grow by taking in the limit of the characteristic series of an infinitely near linear system. More precisely, though, \textsc{Castelnuovo} brought out this concept explicitly in connection with the (hyperelliptic) surfaces that represent pairs of points of a curve $L$ of genus $2$. On such surfaces there is a continuous system of curves $C$ of genus two, of degree two and containing the images of the series of pairs of points of $L$ with one point fixed. Now a curve $C$ of this system is isolated, so the linear system that would cut out on it the characteristic series is missing; that series (since $p_g=1$ and the canonical curve is of order zero) would be the canonical $g_2^1$. But on this $C$ the $g_2^1$ itself is cut out by the infinitely near curves of $\{C\}$.

When \textsc{Castelnuovo} communicated this observation to \textsc{Severi}, the latter was led to develop it in general. He first noted that the characteristic series of a $C$ can be defined, independently of the existence of a larger linear system containing $C$, as the difference
\[ (C+D)\,C-DC, \]
where $|D|$ is any auxiliary linear system (such that $|C+D|$ cuts out a complete series on $C$). In fact, this difference series is independent of the choice of the auxiliary system $|D|$\Note{1}{s182R-1}{\textsc{Severi}, \textit{\Lang{italian}{Osservazioni sui sistemi continui di curve appartenenti ad una superficie algebrica.}} Atti della R. Accademia di Torino, February 1904.}. As we see, this is the geometric or functional interpretation of the procedure by which \textsc{Enriques} had already defined the virtual degree of the curve $C$, by treating $|C|$ as the difference of two linear systems of curves.

Once the characteristic series of a curve $C$ has been defined in this way, independently of the existence of a larger linear system $|C|$, there is no difficulty in seeing that ``if $C$ belongs to any continuous system $\{C\}$, the curves of this system infinitely near $C$ cut out on it groups of the characteristic series''. And so the proof of the theorems of Enriques recalled above was reduced to its simplest form.

As soon as it had been recognized that having a continuous system of inequivalent curves implies that the \Pg{342}surface is irregular ($p_a<p_g$), one naturally wanted to prove the converse, establishing that having such continuous systems is the characteristic property of irregular surfaces. Indeed, the question took a more precise form: geometers whom only the force of examples had led to abandon the hypothesis tacitly accepted by \textsc{Noether} about the completeness of the characteristic series of complete linear systems were bound to ask whether the characteristic series of a larger continuous system might instead be complete. But the point was to find a way to discuss the question; what was needed was a criterion that would somehow let one count the conditions for a curve in a linear system to break up. \textsc{Enriques} (1904) found such a criterion in the \textit{principle of degeneration or breaking up}: if an irreducible curve $C$, varying continuously, breaks up into two components, they must have in common at least one point of connection that is not the limit of a variable double point of $C$.

From a topological point of view there is an evident truth here: by continuity, the Riemann surface of $C$, which is connected, must remain connected in any passage to a limit that leads to a reducible $C$\Note{1}{s183L-1}{Only recently has an observation by \textsc{Noether} anticipating this principle been pointed out. In the memoir \textit{\Lang{ngerman}{Ueber die reductiblen algebraischen Curven}} (Acta Mathematica, 1896), after developing the theory of series of groups of points (cut out by linear systems of curves or surfaces) on a reducible curve, whether a plane curve or a space curve, he notes that for space curves (!) the theory does not come under that for irreducible curves unless the components have at least one point in common. \NP{} The principle of breaking up can also be established by algebraic-geometric means rather than from a topological point of view. Cf., for example, \textsc{Enriques--Chisini}, Book~V, Chapter~III, \S~36, vol.~III, p.~405.}.

With the help of the principle of breaking up, \textsc{Enriques} thought he could prove that ``complete continuous systems have a complete characteristic series''\Note{2}{s183L-2}{\textit{\Lang{italian}{Sulla proprietà caratteristica delle superficie algebriche irregolari.}} Rendic. Acc. di Bologna, December 1904.} and hence that a regular non-special linear system (of characters $n$ and $\pi$), on a surface of irregularity $q=p_g-p_a$, belongs to a continuous system of dimension $p_g+n-\pi+1$, made up, therefore, of $\infty^q$ inequivalent linear systems. To this end he used the representation of the surface on a multiple plane, which---for the purposes of the proof itself---is not at all essential, so much so that the argument can be repeated in substantially the same way on the surface itself, as \textsc{Severi} observed\Note{3}{s183L-3}{\textit{\Lang{italian}{Intorno alla costruzione dei sistemi completi non lineari.}} Rendic. Circolo mat. di Palermo, 1905.}.

\leavevmode \Pg{343}We should say at once that \textsc{Enriques}'s argument contained an error, as explained in the discussion of \S~5: the author had not noticed the critical point we meet here; without realizing it, he passes from a differential property to an integral property. The difficulty, that is, the insufficiency of the principle of breaking up for $p_g>0$, was also illustrated in \S~5 by pointing out that the true meaning of the principle is that ``the breaking up of a curve of a linear system $|C+D|$ into two curves of the orders of $C$ and $D$ with $m$ points in common imposes (at most) $m$ conditions''; but for $p_g>0$, we need to see that these conditions number, in general, only $m-p_g$. Proving that this happens for the curves infinitely near a reducible curve $C+D$ of our linear system establishes precisely a differential property, which we have no right to take in an integral sense. The deduction holds only for $p_g=0$ (and $p_a<0$), where indeed there is no need at all to consider the characteristic series.

But geometers did not notice the error or gap in \textsc{Enriques}'s argument for fifteen years, so that we have to go as far as 1921 to find \textsc{Severi}'s criticism. By then the fundamental theorem, concerning the existence of series of $\infty^q$ inequivalent curves, had been proved by another route, by the transcendental method of \textsc{Poincaré} (1910)\Note{1}{s183R-1}{\textsc{H. Poincaré}, \textit{\Lang{french}{Sur les courbes tracées sur les surfaces algébriques.}} Annales de l'Ecole Normale Sup., (3) 27\Sic{227}.}. In 1904 \textsc{Enriques}'s argument had seemed to be confirmed by \textsc{Severi}'s own exposition, which preserved---as we mentioned---its essential outline\Note{2}{s183R-2}{Cf. the memoir cited above: \textit{\Lang{italian}{Intorno alla costruzione dei sistemi completi non lineari che appartengono ad una superficie irregolare.}} Rendic. del Circolo mat. di Palermo, 1905. \NP{} Later, in no.~1 of the note \textit{\Lang{italian}{Nuovi contributi alla teoria dei sistemi continui di curve appartenenti ad una superficie algebrica}} (Rendic. Lincei, April 2 and 16, 1916), \textsc{Severi} set out \textsc{Enriques}'s proof again, this time returning to the original form (representation of the surface on the multiple plane).}.

And so the theorem, accepted by geometers in this way, became the starting point for important developments.

These proceed chiefly in two directions:

1) \textsc{Enriques} first takes up the classification of surfaces of genus $p_g=0$, and later the more general problems of classifying surfaces that will be the subject of the next two chapters, X and XI. Fortunately, for the most part, these developments \Pg{344}are based, or can be based, on the restricted fundamental theorem.

This is clear a priori for Chapter~X, which concerns surfaces of genus $p_g=0$, but it also holds for the results on surfaces of arithmetic genus $p_a<0$ that we set out in Chapter~XI, though the proofs there need to be modified in a few places. The exceptions are the theorems concerning surfaces with $p_a=0$ and $p_g=1$: that these surfaces cannot have a canonical curve of order zero, and that they always have a pencil of elliptic curves. \NP{} 2) \textsc{Castelnuovo} and \textsc{Severi}, on the other hand, turned to developing the consequences of the fundamental theorem for the transcendental theory: the task there was to make precise, from a quantitative point of view, the link the theorem brought to light between irregular surfaces and surfaces having simple integrals of the first kind. In this connection we have already mentioned our first attempt to prove the converse of \textsc{Humbert}'s observation, namely the theorem that surfaces with $q$ simple integrals of the first kind with $2q$ periods contain continuous systems of inequivalent curves and so are irregular. This theorem would take on its fullest significance if Picard's transcendental theory let us know a priori that the number of these integrals of the first kind attached to an arbitrary surface is always half the number of periods.

In the absence of this, even before \textsc{Enriques}'s note ``\Lang{italian}{Sulla proprietà caratteristica\Dots}'', \textsc{Severi} had investigated the question of surfaces with simple integrals of the first kind in another way, proving that ``having integrals of the second kind (and hence of the first) implies that the characteristic series of a complete linear system is deficient and that the surface is therefore irregular as well''\Note{1}{s184L-1}{\textit{\Lang{italian}{Sulle superficie algebriche che posseggono integrali di Picard della 2\textsuperscript{a} specie.}} Rendic. Lincei, 1904. Cf.~Math. Annalen, 1905.}. Although this proof establishes a fundamental fact and contains an interesting analysis of the singularities on the polar curve of the integral, it does not seem possible to carry it far enough to find the number of integrals of the first kind as a function of the irregularity without adding some essential ingredient\Note{2}{s184L-2}{In pursuing the question, \textsc{Severi} arrives at a result \textit{\Lang{italian}{Sulla differenza fra i numeri degli integrali di Picard della prima e della seconda specie appartenenti ad una superficie irregolare.}} Atti R. Accad. Torino, 1905. \textsc{Picard} reached the same result by his own method (Comptes rendus, 1905): cf. the \textit{Traité} by \textsc{Picard} and \textsc{Simart}, II, p.~417.}. \NP{} By considering continuous systems of $\infty^q$ \Pg{345}inequivalent curves, on the other hand, \textsc{Castelnuovo}\Note{1}{s184R-1}{\textit{\Lang{italian}{Sugli integrali semplici appartenenti ad una superficie irregolare.}} Rendic. Lincei, May--June, 1905.} and \textsc{Severi}\Note{2}{s184R-2}{\textit{\Lang{italian}{Il teorema d'Abel sulle superficie algebriche.}} Annali di Mat., August, 1905.}, independently of each other, were able to give \textsc{Humbert}'s observation a precise quantitative form, proving that ``irregular surfaces of irregularity $q=p_g-p_a$ have exactly $q$ simple integrals of the first kind, with $2q$ periods''. We shall see how this central theorem, whose proof cannot be reached by considering the linear Fuchsian equation used by \textsc{Picard}, was proved by a different route by \textsc{Poincaré} in the memoir cited, where, as we have said, he also rediscovers the existence of continuous systems with $\infty^q$ inequivalent curves.

To prove the theorem on integrals just discussed, \textsc{Castelnuovo} introduces the important concept of what he called the \textit{Picard variety} associated with an irregular surface (cf.~\S~3). In general, this notion makes it possible to construct the continuous system defined by a curve $C$, starting from any other continuous system $\{D\}$ on the surface. \textsc{Enriques} observed that the construction can be made more precise by using the Riemann--Roch theorem, from which it follows that ``a linear system of curves with characters $n$, $\pi$, and $i$ that is \textit{arithmetically effective}, that is, one for which $p_a+n-\pi+1-i\geq 0$, always belongs to a series of $\infty^q$ inequivalent linear systems'' (cf.~\S~2). The author communicated this observation to \textsc{Severi}, and since the latter had just succeeded in considerably simplifying the proof of the Riemann--Roch theorem, \textsc{Enriques} left it to him to publish the observation\Note{3}{s184R-3}{\textsc{Severi}, \textit{\Lang{italian}{Sul teorema di Riemann--Roch e sulle serie continue di curve appartenenti ad una superficie algebrica.}} R. Accad. Torino, 1905.}.

We come now to the criticism that exposed the weak point in the proof of Enriques's theorem on continuous systems. As we have said, \textsc{Severi} raised it in 1921. It appears in a series of notes, ``\Lang{italian}{Sulla teoria degli integrali semplici di prima specie appartenenti ad una superficie algebrica}''\Note{4}{s184R-4}{Rendic. Lincei, 1921.}, which set out, with some simplifications, \textsc{Poincaré}'s 1910 proof establishing both the existence of continuous systems and that of integrals of the first kind\Note{5}{s184R-5}{\textsc{Poincaré}'s proof, further simplified by \textsc{Lefschetz}, is set out in \textsc{O. Zariski}, \textit{Algebraic Surfaces} (Berlin, Springer, 1935). Cf.~VII, 4, 5 (pp.~128, 133).}. The author observes that (thanks to \textsc{Poincaré}) at least the essential part of the theorem (the fundamental theorem as stated here in \S~5) is safe. Later, attempts to extend this theorem were taken up again, with the aim of proving \Pg{346}that the characteristic series of any complete continuous system is always complete; but more on this later (\S~7).

In several notes of 1936--1937, on ``\Lang{italian}{Curve infinitamente vicine sopra una superficie algebrica}''\Note{1}{s185L-1}{Rendic. Lincei, April 1936 and Rendic. Seminario Matematico della R. Università di Roma, 1936.} and on ``\Lang{italian}{La proprietà caratteristica delle superficie algebriche irregolari e le curve infinitamente vicine}''\Note{2}{s185L-2}{Rendic. Lincei, October 1937.}, \textsc{Enriques} tried to fill the gap that had been pointed out in the proof of the fundamental theorem. He sought to prove that infinitely near a curve $C$ (when the characteristic series of $C$ has deficiency $q=p_g-p_a$) there are not only $\infty^q$ inequivalent curves in the neighborhood of the first order, but also curves succeeding them in the neighborhood of the second order, and so on. The basic idea of this proof (which already appears in the ``Lezioni'' of \textsc{Enriques} and \textsc{Campedelli}) is that ``on an abelian variety one can define, with \textsc{Lie}, an infinitesimal transformation generating an $\infty^1$ group, starting from two infinitely near points''.

Thus, in particular, in the Jacobian variety made up of the groups of $p$ points of a curve of genus $p$, one can define an analytic series of $\infty^1$ elements (groups of points), starting from two infinitely near groups. This construction extends to continuous systems of inequivalent curves on a surface if one assumes the existence of a system whose elements form the (abelian) Picard variety. \textsc{Enriques}'s argument aims to justify this construction by passing from infinitely near curves in the neighborhood of the first order to curves in the neighborhood of the second order, and so on, without making that assumption; indeed, the point is to justify the assumption in this way. The starting point, then, is that near a reducible curve $C+D$ there are, in the neighborhood of the first order, curves $\bar{C}+\bar{D}$ that break up into two components, one of the same order as $C$ and the other of the same order as $D$, with the same number $m$ of points in common. Here, the author cautions, we must first justify the implicit use of the principle of breaking up at the infinitesimal level; but this presents no difficulty, since we can see that by leaving the surface we can construct in space a series of reducible curves containing $C+D$ and $\bar{C}+\bar{D}$. \NP{} Once the \textit{reality} of the breaking up for infinitely near curves has thus been justified, and hence the actual existence of an inequivalent $\bar{C}$ infinitely near $C$, \textsc{Enriques}'s construction gives a series of operations on $C+D$ and $\bar{C}+\bar{D}$ that depends only on $C$ and $\bar{C}$ and serves precisely to extend, into the successive neighborhoods of $C$, the series of curves defined by $\bar{C}$.

\leavevmode \Pg{347}When the 1937 note appeared, \textsc{B. Segre} challenged this proof.

Nevertheless, \textsc{Enriques} (while answering \textsc{Segre}'s objections) was quite willing to give preference to another proof, based simply on the principle of continuity, proposed by \textsc{Segre} himself, leaving its soundness open to discussion. We discuss this interesting attempt and how other geometers have developed it in \S~7 below.

Only after that attempt failed did we naturally return to the proof that had been criticized, which we set out---with a few details made more precise and a few points clarified---in \S~5 above.

\Sec{sec.IX.7}{7}{On various attempts to prove the fundamental theorem and to extend it.}{On various attempts to prove the fundamental theorem and to extend it}

The fundamental theorem, which expresses the characteristic property of irregular surfaces, has been proved in general (for $p_g\geq 0$) by an argument with infinitesimals that takes the place of a differential calculation not carried out. Arguments of this kind, even within algebraic analysis, are delicate and arouse the distrust of mathematicians who are not sufficiently familiar with them, or at the very least leave the impression that some element of intuition has been introduced at odds with the demands of logical rigor.

That impression was all the more understandable given a few rather hurried or less fully justified steps in the notes cited. We have taken up the exposition\Note{1}{s185R-1}{In particular, by following the route indicated in the notes of 1936.} again here, trying to make the most delicate points more precise and clear. For these reasons it seemed, and may still seem, desirable to give other proofs of the same theorem that command everyone's assent, without doubt or hesitation.

We have already said that such a proof, using the integrals on the surface, was given by \textsc{Poincaré} (1910), and today one can see it, for example, in \textsc{Lefschetz}'s simplified exposition as presented by \textsc{Zariski}. But within algebraic geometry the attempt by \textsc{B. Segre}\Note{2}{s185R-2}{\textit{\Lang{italian}{Un teorema fondamentale della geometria sulle superficie algebriche e il principio di spezzamento.}} Annali di Mat., 1938.} that we referred to deserves special mention. \NP{} His guiding idea can be put as follows. Consider the linear system $|E|=|C+D|$ containing the reducible curve $E_0=C_0+D_0$, with $m$ double points forming the group $C_0D_0$; and require the curves $E$ near $E_0$ to have $m-p_g$ \Pg{348}double points (near $m-p_g$ points of that group). We wish to prove that the curves $\bar{E}$ thus defined necessarily break up into a curve of the same order as $C_0$ and a curve of the same order as $D_0$: to do so, it is best to show that assuming these $\bar{E}$ to be irreducible leads to a contradiction. To that end, on a curve $\bar{E}$ with $m-p_g$ assigned double points, construct the characteristic series $g$ of the continuous system $\{\bar{E}\}$, make it complete, and pass to the limit as $\bar{E}\to E_0$; the series $g$ has dimension
\[ 2p_g+(n-\pi)+(\nu-\varrho)+1, \]
but in the limit it seems to reduce to the series $g_c+g_d$ made up of the groups of the characteristic series of $C_0$ and $D_0$ (made complete), together with $p_g$ fixed points of the group $C_0D_0$ (the new double points acquired by the reducible $E_0$). Now the dimension of the limit series $g_c+g_d$ is
\[ 2p_g+(n-\pi)+(\nu-\varrho), \]
one less than that of $g$!

The author maintained that this drop in the dimension of a series was absurd, since it contradicted the principle of continuity. But \textsc{Enriques}, who had made a similar attempt of his own (in the simpler case $p_g=1$), had come up against an embarrassing paradox, and so he set out the difficulty he had encountered\Note{1}{s186L-1}{\textsc{Enriques}, \textit{\Lang{italian}{Sulla proprietà caratteristica delle superficie algebriche irregolari.}} Rendic. Lincei, June, 1938.}. Consider, in the plane, the system of curves $C_8$ of order 8 with 15 double points; among these $C_8$ are curves that break up into two quartics $C_4+\bar{C}_4$, which have in common 15 points $A_1\Dots A_{15}$, the limits of the double points of $C_8$, and one more point, the sixteenth, $O$. Now on a varying $C_8$, the canonical series $g=g_{10}^5$ is cut out by the quintics $C_5$ through the 15 double points. In the limit as $C_8\to C_4+\bar{C}_4$, this canonical series reduces to the series made up of the groups of the two canonical series $g_4^2$ on $C_4$ and on $\bar{C}_4$, cut out by the $C_5$ through $A_1\Dots A_{15}$, which consequently have the common fixed point $O$; so it seems that in the limit the series $g$ reduces to a series of lower dimension. This raises the suspicion that conservation of dimension, which seemed to follow from the principle of continuity, might fail!

It is to \textsc{Segre}'s credit that he cleared up the difficulty by explaining the paradox. The principle of conservation of the dimension of a linear series really does follow from a requirement of continuity which, once made explicit, is irrefutable. But when one seeks the limit of the series $g$ as $C_8\to C_4+\bar{C}_4$, one must consider not only what becomes of $g$ as a $C_5$ adjoint to $C_8$ tends to a generic $C_5$ through $A_1\Dots A_{15}$, but also its limit \Pg{349}along a variation in which $C_8$ and $C_5$ tend together to two degenerate curves containing $C_4$ (or $\bar{C}_4$) as a component, where the intersection groups of $C_8$ and $C_5$ become indeterminate. In other words, the paradoxical example brings to light the need to take the \textit{entire limit} into account when passing to the limit of the series $g$!

B. \textsc{Segre} brings out the force of this requirement with the example of a hyperbola that varies and reduces, in the limit, to the pair of its asymptotes: the $g_2^1$ cut out on the hyperbola by lines through its center reduces to the fixed point that is the center, but also to the two symmetries about that center on the asymptotes. Similarly, in \textsc{Enriques}'s example, once we allow for the fact that curves $C_8$ passing through $A_1\ldots A_{15}$ on $C_4$ need not also pass through $O$, the limit of the $g=g_{10}^5$ is given by two series of dimension 5, formed by pairing groups on $C_4$ and on $\bar{C}_4$. To describe just one of these series, we form it by pairing the canonical groups on $\bar{C}_4$ with the groups of a $g_6^3$\Sic{228} on $C_4$ that no longer has the fixed point $O$, but is defined by setting $g_6^3=g_4^2+2O$. \NP{} Once he had explained this embarrassing paradox, B. \textsc{Segre} acknowledged a gap in his own proof of the fundamental theorem and set about filling it by looking for a criterion to determine the limit of the intersection of two curves that, as they vary on a surface, come to have a common component. He outlined this infinitesimal criterion in a note, ``\Lang{french}{Sur un théorème fondamental de géométrie sur les surfaces algébriques}'', of January 9, 1939\Note{1}{s186R-1}{\textit{Comptes-rendus}, January 9, 1939.}, accompanied by another note by \textsc{Enriques}\Note{2}{s186R-2}{\textit{\Lang{french}{Sur la propriété caractéristique des surfaces algébriques irrégulières.}} Comptes-rendus, January 3, 1939.}, in which he was pleased to salute his colleague's success.

Meanwhile B. \textsc{Segre} left Italy, and as far as we know he has not yet published a fuller account of the subject.

Later, in a memoir of the Academy of Italy\Note{3}{s186R-3}{\textit{\Lang{italian}{La teoria generale dei sistemi continui di curve sopra una superficie algebrica.}} Memorie dell'Accademia d'Italia, vol.~XIX, 1941.}, \textsc{Severi} offers a critical review of the whole theory of continuous systems of curves on algebraic surfaces. Unfortunately, this exposition contains some errors, some of them pointed out by \textsc{Enriques} in a note, ``\Lang{italian}{Sui sistemi continui di curve appartenenti ad una superficie algebrica}'', and we must look at them again here. \NP{} To meet the need for a proof at the point in \textsc{Segre}'s argument explained above, \textsc{Severi} takes over from him---in a somewhat modified form---a \Pg{350}lemma in differential geometry. It is supposed to show that when the characteristic series $g$ of the continuous system $\{\bar{E}\}$ on $\bar{E}$ (made complete) passes to the limit as $\bar{E}\to E_0=C_0+D_0$, it must have as fixed points the $p_g$ points $P$ of the group $C_0D_0$ that are not limits of the $m-p_g$ double points of $\bar{E}$. And this however the limit is approached, even when the curves cutting out $g$ on $\bar{E}$ tend to contain $C_0$ as a component, so that $\mathit{lim}\,g$ is indeterminate. The Segre--Severi lemma that would let us draw this conclusion expresses a property of differential geometry, according to which the points $P$ would be limits of points belonging to groups of the series $g$\Sic{229}. This differential property would in turn follow from the one recognized by \textsc{Enriques} in the original proof of the fundamental theorem, that ``the curves infinitely near $C_0$ cut out on it the complete characteristic series''; the gap in the proof of that theorem would thus be filled.

Now \textsc{Enriques}, who had already found it somewhat difficult to reconstruct \textsc{Segre}'s infinitesimal criterion from the indications the author had given him, could not follow this step and therefore declared the lemma ``obscure and unconvincing''\Note{1}{s187L-1}{Commentarii Mathematici Helvetici: received by the editors on March 20, 1942.}. But he thought he might still achieve the desired result by having the series $\bar{g}$ on the varying $\bar{E}$ cut out by curves that remain irreducible in the passage to the limit in question.

He was mistaken in this, and \textsc{Severi} rightly pointed out his error\Note{2}{s187L-2}{\textit{\Lang{italian}{Intorno ai sistemi continui di curve sopra una superficie algebrica.}} Commentarii Mathematici Helvetici (November 30, 1942). The editors of the Commentarii did not allow \textsc{Enriques} to reply to this article, so at the time he could neither acknowledge his own error nor point out the errors his critic, for his part, had made.}. But recognizing it casts doubt on the whole proof proposed by \textsc{Segre} and \textsc{Severi}. It is not merely a matter of correcting the disputed lemma in \textsc{Severi}'s memoir, as the author himself has done\Note{3}{s187L-3}{Note presented to the Royal Academy of Italy, January 16, 1942.} following an example of \textsc{Bompiani}'s; it is rather a matter of asking whether a differential property such as the one expressed in that lemma really suffices to rule out the possibility that the limit of $g$ gives rise on $C_0$ to a series without fixed points. Anyone who looks more deeply into the question will readily see that this doubt cannot be dispelled, and indeed that the lemma is fundamentally inadequate here: ``this Segre--Severi lemma does not serve the purpose for which it is introduced''. We shall not press the point, since we have reason to believe that \textsc{Severi} himself has by now recognized the inadequacy of his \Pg{351}argument. In any event, it was worth mentioning here an idea that may find a fruitful application---if not today, then tomorrow.

We have mentioned that \textsc{Severi} (and before him B. \textsc{Segre}) tried to extend the fundamental theorem on irregular surfaces by establishing that, on any surface, ``the characteristic series of a continuous system of irreducible curves without multiple points (however special or superabundant the system) is always complete''.

At any rate, the author has now found from examples that the more general result he had in mind admits some exceptions\Note{1}{s187R-1}{And there are also exceptions to the \textit{uniqueness} of the continuous system to which an irreducible curve belongs, which the author had thought he had proved by the arguments at the end of p.~378 and the beginning of p.~379 in the 1941 memoir \textit{La teoria generale ecc.}.}.

But let us restrict our choice of continuous systems $\{C\}$ of irreducible curves as much as necessary for the property to hold \textit{by hypothesis}: let $\{C\}$, then, be a continuous system of $\infty^{d+1}$ curves whose characteristic series on a $C$ is complete and of dimension $d$; we must distinguish several situations that may arise.

The system $\{C\}$ will contain infinitely many linear systems of inequivalent curves if $d+1$ exceeds the dimension of the complete linear system $|C|$, that is, if this system of dimension
\[ r=p_a+n-\pi+1-i+\omega \qquad (\text{with }\omega\geq0) \]
has a deficient characteristic series, with deficiency
\[ q-\varepsilon \qquad (q=p_g-p_a). \]

It is useful now to distinguish the abnormal \textit{elementary cases}, which, in combination, give rise to all the possible cases. A priori, the following can occur:

1) The system $|C|$ is regular and special, with index of speciality
\[ 0<i<p_g \]
and, in the preceding notation,
\[ \omega=\varepsilon=0. \]

2) $|C|$ is non-special and superabundant, with superabundance $\omega>0$, while its characteristic series has the maximum deficiency $q=p_g-p_a$: $i=0$, $\varepsilon=0$.

3) $|C|$ is non-special and superabundant, with superabundance $\omega=\varepsilon$, since its characteristic series has deficiency $q-\varepsilon$: $i=0$, $\varepsilon>0$.

\leavevmode \Pg{352}In \textit{case} 1) (assuming it is possible), the dimension of $|C|$ is
\[ r=p_a+n-\pi+1-i \]
and that of $\{C\}$ is $r+q$, so \textit{the continuous system is made up of $\infty^q$ linear systems} (in general) \textit{with the same index of speciality $i$.}

In \textit{case} 2), since the dimension of $|C|$ is $r=p_a+n-\pi+1+\omega$, that of $\{C\}$ is again $r+q$, so $\{C\}$ \textit{is made up of $\infty^q$ linear systems with the same superabundance.} \NP{} But in \textit{case} 3), since the dimension of $|C|$ is $r=p_a+n-\pi+1+\varepsilon$, that of $\{C\}$ is $r+q-\varepsilon$, and we cannot say a priori whether, for example, $\{C\}$ \textit{is made up of $\infty^q$ regular linear systems, generally of dimension $r-\varepsilon$, among which lies the superabundant $|C|$ of dimension $r$, or of a series of $\infty^{q-\varepsilon}$ linear systems all with the same superabundance $\omega=\varepsilon$.} \NP{} We have thus named only the two extreme cases among those that appear a priori possible under hypothesis~3). That these different situations can actually occur, and in particular the first of them (which a deeply buried error had led one to rule out), was recognized in \textsc{Enriques}'s critical note cited above\Note{1}{s188L-1}{Commentarii Mathematici Helvetici, March 20, 1942.}, where the example touched on briefly here is studied in depth.

Consider the ruled surface $F_5$ of the fifth order, which has a triple line and a double line: $F_5$ has geometric genus $p_g=0$, arithmetic genus $p_a=-p=-2$, and irregularity $q=2$.

On $F_5$ the system $|C|$ of plane sections is superabundant, with superabundance $\varepsilon=1$, since it has degree $n=5$, genus $\pi=2$, and dimension $r=p_a+n-\pi+1+\varepsilon=3$, while the deficiency of the characteristic series is $q-\varepsilon=1$.

The linear system $|C|$ is contained in a continuous system $\{C\}$ of dimension 4, and one can see that this is made up not of $\infty^1$ linear systems $\infty^3$, but of $\infty^2$ regular linear systems $\infty^2$, among which lies the system $|C|$ of dimension 3 just described. To verify this, we shall add to the system $|C|$ a pair of generators $a\ b$ and use the resulting linear system (which is $\infty^6$) to construct a surface $F_9$ of order 9, a linearly normal ruled surface in the space $S_6$, of which $F_5$ appears as the projection from a pair of intersecting generators $a'\ b'$. The surface $F_9$ has a double point $O$ where $a'$ and $b'$ cross, but it has no double curve. There are therefore not infinitely many pairs of intersecting generators on it, and so the $\infty^2$ linear systems making up $\{C\}$, that is, the systems cut out on $F_9$ by hyperplanes through a pair of generators, are in general of dimension 2. \Qed{Q.E.D.}

\leavevmode \Pg{353}On the other hand, one can point to a continuous system $\{L\}$ on $F_9$ made up of $\infty^1$ superabundant linear systems, all of dimension $3\ (=2+1)$: this is the continuous system cut out by the hyperplanes through the double point $O$ and a generator of the ruled surface. We should note that this example belongs to case~3), not case~2), because the characteristic series of $\{L\}$ is a non-special series $g_5^3$.

\textit{Remark.} -- The $\infty^1$ linear systems $|L|$ making up $\{L\}$ are---on the ruled surface $F_5$---the systems residual to the generators with respect to the linear system $\infty^5$
\[ |C+a+b-A-B|, \]
which has two base points, $A$ on $a$ and $B$ on $b$, forming a neutral pair for the system
\[ |C+a+b|. \]

Now if one replaces $a$ and $b$ by two other generators $\bar{a}$ and $\bar{b}$, the pair $A\ B$ will no longer be neutral for $|C+\bar{a}+\bar{b}|$, and so subtracting a generator from these linear systems will lead to $\infty^2$ linear systems $|\bar{L}|=|C+\bar{a}+\bar{b}-A-B|$.

The two systems, $\{L\}$ made up of $\infty^1$ linear systems and $\{\bar{L}\}$ made up of $\infty^2$ linear systems, are distinct. That is, $\{L\}+\{\bar{L}\}$ breaks up into two $\infty^4$ varieties as a system of curves, but must be regarded as irreducible as an $\infty^2$ variety of linear systems $|\bar{L}|$ that contains the $\infty^1$ variety of the $|L|$. We express this by saying that the system $\{L\}$ is \textit{exorbitant}. The phenomenon of exorbitance (of a linear system or of a continuous series of linear systems) was observed by \textsc{Rosenblatt} and \textsc{Albanese}, and later by \textsc{Severi}\Note{1}{s188R-1}{\textit{Nuovi contributi ecc.} Lincei, 1916.}.

Other examples of exorbitant systems are provided by the system of plane sections of an entirely general cone of order $n\geq3$.

For $n=3$ the linear system $\infty^3$ of plane sections is contained in the series of $\infty^1$ linear systems ($\infty^2$) formed by triples of generators of the cone, to which the neighborhood of the vertex must be added.

For $n=4$ the linear system $\infty^3$ of plane sections of the cone is contained in the series of $\infty^3$ linear systems ($\infty^1$) formed by quadruples of generators of the cone, to which the neighborhood of the vertex must be added.

For $n\geq5$ the linear system $\infty^3$ of plane sections of the cone is contained in the series of $\infty^n$ linear systems ($\infty^0$) formed by groups of $n$ generators of the cone, to which the neighborhood of the vertex is always to be added.

\Opens{354}%
\Sec{sec.IX.8}{8}{The paracanonical system.}{The paracanonical system}

By the fundamental theorem (\S~5\Sic{230}) and the numerical condition of \S~2, the canonical system $|K|$ of a surface $f$ of arithmetic genus $p_a\geq0$ and geometric genus $p_g>p_a$ will always be contained in a continuous system of $\infty^q$ ($q=p_g-p_a$) distinct linear systems of dimension
\[ r\geq p_a+p^{(1)}-1-p^{(1)}+1=p_a. \]

It was thought that one could determine the precise dimension of this \textit{paracanonical system} $\{K\}$ by finding the deficiency of the characteristic series of the canonical system $|K|$, at least under the hypothesis that \textit{the pure canonical curves are irreducible}, have no multiple points, and are of genus $p^{(1)}>1$\Note{1}{s189L-1}{\textsc{Enriques}, \textit{\Lang{french}{Des courbes paracanoniques appartenant à une surface algébrique irrégulière.}} Soc. Royale des Sciences de Liège (October 19, 1939).}.

That deficiency would be $q=p_g-p_a$, and so the paracanonical system (assuming it has the complete characteristic series on a $K$) would have dimension $2p_g-p_a-1$. But the \textit{deduction} is \textit{wrong}\Note{2}{s189L-2}{It appears that the proof of the same theorem given by \textsc{Severi} in the cited 1941 memoir \textit{\Lang{italian}{La teoria generale dei sistemi continui ecc}} falls into essentially the same error.}, as one sees by retracing the author's argument and bringing out a delicate objection that invalidates it.

To that end, take on the surface $F$ a regular, non-special linear system $|C|$ of degree $n$ and genus $\pi$, whose adjoint $|C'| = |C+K|$ will have dimension
\[ p_a+\pi-1 \]
and will cut out on a $C$ a deficient canonical series of dimension
\[ \pi-1-q. \]

Write $G=CK$ for the group of $2\pi-2-n$ points common to a $C$ and a $K$. We want to count the conditions that $G$ imposes on the curves of $|C'|$ required to contain it. To do so, we assume that the $C'$ containing $G$ cut out on $C$ the characteristic series of $|C|$ made complete, that is, the characteristic series $g$ of $\{C\}$, cut out on that $C$ by the $\bar{C}$ (in general inequivalent) infinitely near it. One would try to justify the assumption by saying that among the curves residual to a $\bar{C}$ with respect to $|C'|$ there would be at least one curve $\bar{K}$ near $K$, so that $C+K$ and $\bar{C}+\bar{K}$ would determine a \Pg{355}pencil of curves $C'$ through $G$, passing through an arbitrarily given group of $g$.

But that is precisely where the error lies! If the paracanonical linear systems have dimension less than the dimension $p_g-1$ of the canonical system $|K|$, a paracanonical system $|\bar{K}|$ near $K$ will not have a curve $\bar{K}$ near an arbitrary $K$: the limit of a $|\bar{K}|$ is a smaller linear system contained in the canonical system.

We have explained the error that invalidates the preceding argument, which would imply that the deficiency of the characteristic series\Sic{231} of $|K|$ is $q=p_g-p_a$. Now one can see from actual examples that the conclusion itself is far from holding. Indeed, it seems \textit{likely} that ``on a surface of irregularity $q=p_g-p_a>1$ ($p_a\geq0$), with irreducible canonical curves $K$ without multiple points, \textit{the $\infty^q$ paracanonical linear systems are in general regular}, and hence the continuous system $\{K\}$ is $\infty^{p_g}$: the characteristic \textit{series} of $|K|$ (at least if this system is not exorbitant) would therefore have \textit{deficiency} 1''.

Let us see how this works out for the surface representing pairs of points of a quartic $L$ of genus $q=3$.

This surface $F$ has geometric genus $p_g=3$ and arithmetic genus $p_a=0$\Note{1}{s189R-1}{Cf.~F. \textsc{Severi}, \textit{\Lang{italian}{Sulle superficie che rappresentano le coppie di punti di una curva algebrica.}} Atti R. Acc. di Torino, January 25, 1903.}: the canonical curves of $F$ are given by the series of pairs of points of $L$ taken from the quadruples of the special $g_4^1$, and therefore there are $\infty^2$ of them; the paracanonical curves, by contrast, are given by the series of pairs of points taken from the quadruples of the non-special $g_4^1$, and thus form a continuous system $\infty^3$, consisting of $\infty^3$ inequivalent curves and containing the superabundant system $|K|$.

It is easy to check that the paracanonical systems $|K|$ are in general of dimension $p_a=0$ and not $>0$; otherwise the characteristic series $g_6^x$ of $\{K\}$ on a $K$ (of genus $p^{(1)}=7$) would have dimension
\[ x\geq3, \]
whereas a non-hyperelliptic curve of genus greater than 4, such as $K$, cannot contain a $g_6^3$.

What we have proved for the surface representing pairs of points of a quartic $L$ of genus $q=3$ seems to extend to the surfaces $F$ representing pairs of points of a curve $L$ of genus $q=4,\,5\ldots$.

For $q=4$, with $L$ realized as a sextic in $S_3$, the canonical curves $K$ of $F$ will be given by the ruled surfaces formed by intersecting the congruence of chords of $L$ with the linear complexes of $S_3$, and so we will have
\[ p_g=6; \]
\Pg{356}by contrast, there will be paracanonical curves $\bar{K}$ of $F$ corresponding to the series of pairs of points of $L$ taken from its non-special $g_6^1$. If, as we believe, it turns out that the $g_6^1$ in a non-special $g_6^2$ correspond to the curves $\bar{K}$ of a complete linear system $|\bar{K}|$, the continuous paracanonical system $\{\bar{K}\}$ of $F$ will have dimension
\[ p_g=p_g-p_a+p_a=4+2=6 \]
and will contain $\infty^4$ regular linear systems of dimension
\[ p_a=2. \]

The canonical system $\infty^5$, however, will not be contained in this total paracanonical system $\{\bar{K}\}$, but will have to be \textit{exorbitant}, because the ruled surface swept out by the chords of $L$ belonging to a non-special\Sic{232} linear complex cannot be the limit of a ruled surface whose generators join pairs from a (non-special) $g_6^1$ of $L$ itself.

For $q=5$ too, with $L$ realized in $S_4$ as a curve of order 8 (the base of a net of quadrics), the surface $F$ representing pairs of points of $L$ appears to have a paracanonical system $\{K\}$ made up of $\infty^q=\infty^5$ regular linear systems of dimension
\[ p_a=5 \qquad (p_g=10), \]
if it turns out that the $g_8^1$ taken from non-special $g_8^3$ form a (nonlinear) system contained in a complete linear system $\infty^5$.

The examples cited, which need to be studied in more depth, suggest several problems about irregular surfaces, in particular ``whether the paracanonical system $\{K\}$ of a surface with $p_a\geq0$ and $p_g>p_a$ has dimension $p_g$ and consists in general of $\infty^{p_g-p_a}$ regular linear systems $\infty^{p_a}$''.

But at least the case in which the absolute linear genus $p^{(1)}=1$, so that for $p_g>2$ the canonical curves are reducible, being composed of the elliptic curves of a pencil, gives an exception.

Here we are dealing with surfaces $F$ of irregularity $q=p_g-p_a$ that have a pencil of genus $q$ whose members are elliptic curves. In fact, one can prove that the continuous system $\{C\}$ to which any curve $C$ belongs cuts out on the $k$ (components of the canonical curves $K$) a series of equivalent groups. If this were not so, one would find, besides the pencil $|k|$, a second elliptic pencil of curves, and would deduce that the $k$ are curves of constant modulus and that $p_a=-1$ (cf.~Chapter~X). \NP{} This being established, if $p_a>0$ the canonical curves of $F$ will consist of $p_g-1>q-1$ curves $k$, forming a non-special series in the pencil; the paracanonical systems will therefore likewise be of dimension $p_g-1$, giving rise to a superabundant continuous system of dimension
\[ 2p_g-p_a-1. \]

\leavevmode \Pg{357}For $p_a=0$, on the other hand, the canonical system $|K|$ will be the linear system $\infty^{p_g-1}$ made up of the $2q-2=2p_g-2$ curves of the canonical groups in the pencil $|k|$, and the paracanonical linear systems will have dimension $p_g-2$, giving rise to a continuous system $\{K\}$ of dimension
\[ 2p_g-p_a-2. \]

\textit{Remark.} -- It should be added here that for $p^{(1)}=1$ and $p_a=0$ there is no case of irregular surfaces (of genus $p_g=1$) with a pure canonical curve of order zero. Indeed, \textit{for a surface $F$ of genus $p_g=1$ with a canonical curve of order zero, one cannot have $p_a=0$}\Note{1}{s190R-1}{Cf.~\textsc{Enriques}, \textit{\Lang{italian}{Intorno alle superficie algebriche di genere lineare $p^{(1)}=1$.}} Rendic. Accademia Bologna, December 9, 1906 (no.~1).}. For a linear system $|C|=|C'|$ of genus $\pi$ and degree $n=2\pi-2$ on $F$ would give rise to a continuous series of $\infty^1$ linear systems of dimension $\pi-1$, and one of these, distinct from $|C|$ and not containing $|C|$, would have to cut out on a $C$ a non-special series of degree $2\pi-2$ and dimension $\pi-1$.

\Sec{sec.IX.9}{9}{Digression on abelian varieties.}{Digression on abelian varieties}

An abelian variety (of rank 1) of dimension $q$, $V_q$, is an (algebraic) variety that admits a parametric representation by $2q$-fold periodic (that is, abelian) functions of $q$ independent variables. The representation is one-valued within the period parallelepiped: if these functions, as we assume, are nondegenerate, $V_q$ admits a simply transitive group of $\infty^q$ commuting transformations, without exception. That is, given \textit{any} two (simple) points of $V_q$, there is \textit{one} birational transformation of $V_q$ that takes the first point to the second. The simplest example of an abelian variety is the variety of groups of $p(=q)$ points, $G_p$, of a curve $C$ of genus $p$, that is, the \textit{Jacobian variety} corresponding to the curve\Note{2}{s190R-2}{Cf., for example, \textsc{Enriques--Chisini}, \textit{Lezioni}, Book~VI, Chapter~III, \S~36, vol.~IV, p.~223.}. \NP{} This $V_p$ admits a simply transitive mixed group of birational transformations into itself, generated by the $\infty^p$ involutory transformations of the second kind defined by the $g_{2p}^p$ on the curve, and by the $\infty^p$ commuting transformations of the first kind, forming a continuous group $\Gamma_p$, defined as products of an even number of transformations of the second kind. This Jacobian variety, $V_p$, contains an \textit{exceptional variety}, $V_{p-1}$, corresponding to the series of special groups $G_p$ on the curve; this $V_{p-1}$ is transformed into a $V_{p-2}$ of dimension $p-2$ by \Pg{358}transformations of the first or second kind, for example by the involution between groups $G_p$ defined on $C$ by a $g^p_{2p}$\Note{1}{s191L-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}, Book~VI, Chapter~II, \S~27 (vol.~IV, p.~143).}.

When among the $p$ independent integrals of the first kind of the curve $C$ of genus $p$ there are $q<p$ (linearly independent) integrals reducible to $2q$ periods, the Jacobian $V_p$ corresponding to the curve contains a family of $\infty^{p-q}$ abelian varieties $V_q$ forming a system of imprimitivity for $\Gamma_p$, each admitting a simply transitive algebraic group of $\infty^q$ birational transformations into itself. By the Picard--Poincaré theorem it also contains a similar family of $\infty^q$ abelian varieties $V_{p-q}$\Note{2}{s191L-2}{Cf., for example, \textsc{Enriques--Chisini}, \textit{Lezioni}, Book~VI. Castelnuovo's geometric interpretation. Chapter~III, 4, 38 (vol.~IV, p.~234).}.

\textit{Abelian varieties} $V_q$ of this kind, contained imprimitively in a Jacobian $V_p$, are the \textit{Picard varieties} associated with irregular algebraic surfaces\Note{3}{s191L-3}{Cf.~\textsc{R. Torelli}, \textit{\Lang{italian}{Sulle serie algebriche semplicemente infinite di gruppi di punti appartenenti a una curva algebrica}}, Rend. Circ. Mat. di Palermo, vol.~XXXVII, 1914 (\S~II, no.~11).}: indeed, on an irregular surface $F$ of irregularity $q$, the inequivalent curves of a continuous system $\infty^q$ cut out, on a curve of genus $p$ ($>q$), a series made up of $\infty^q$ inequivalent groups of points or of $\infty^q$ linear series, which is precisely an abelian variety $V_q$ inside the Jacobian $V_p$ corresponding to the curve.

The preceding observation is general in scope, because one can prove\Note{4}{s191L-4}{Cf.~\textsc{G. Castelnuovo - F. Enriques}, \textit{\Lang{french}{Sur les intégrales simples\Dots}}, Ann. de l'école normale sup., ser.~3, vol.~XXIII, 1906.}, though by transcendental methods, that every abelian variety (of rank $1$) is the Picard variety associated with some irregular algebraic surface. Thus we can state \textsc{Torelli}'s theorem at once: \textit{There are always Jacobian varieties containing a given abelian variety imprimitively.} \NP{} If, however, we do not want to invoke the result of \textsc{Castelnuovo--Enriques}, reached by transcendental means, we can develop the following argument, which leads to a less precise theorem than \textsc{Torelli}'s, but one sufficient to carry our account further.

Taking the more general geometric point of view, we shall \textit{define} an \textit{abelian variety} of dimension $q$, $V_q$, as a $V_q$ that has a \textit{group of $\infty^q$ birational transformations into itself, $\Gamma$, simply transitive without exception}, so that there is \textit{one} nondegenerate transformation of $\Gamma$ taking the first of \textit{any two} (simple) \textit{points of $V_q$} to the second.

\leavevmode \Pg{359}The fact that the group $\Gamma$ is simply transitive on $V_q$ without exception implies that \textit{there is no linear system of dimension $>0$ of varieties $V_{q-1}$ on $V_q$ that is transformed transitively into itself by $\infty^r$ ($r>0$) transformations of $\Gamma$.} In other words, a variety $V_{q-1}$ on $V_q$ that is not transformed into itself by a continuous subgroup of $\Gamma$ cannot be transformed by $\Gamma$ into the varieties of a linear system $\lvert V_{q-1}\rvert$.

Suppose that on the abelian variety $V_q$ we have a linear system $\lvert V_{q-1}\rvert$ of (irreducible) varieties, of dimension $r>0$, that is transformed transitively into itself by an (algebraic) subgroup $\infty^r$ of $\Gamma$. We can represent $\lvert V_{q-1}\rvert$ by a linear space $S_r$ on which we are given a continuous transitive group of $\infty^r$ projectivities. Now in this group we shall find a continuous subgroup $\Gamma'$, of dimension $h\geq1$, that leaves a line $a$ of $S_r$ invariant, permuting its points in $\infty^1$ ways. Thus in the $\Gamma$ of $V_q$ we will have a subgroup $\Gamma_h$ of dimension $h$, which permutes in $\infty^1$ ways the varieties $\overline{V}_{q-1}$ of a linear pencil in $\lvert V_{q-1}\rvert$ and takes a generic point of one $\overline{V}_{q-1}$ to the points of a $\overline{V}_h$ made up of $\infty^1$ varieties $\overline{V}_{h-1}$ lying in the $\overline{V}_{q-1}$ of that pencil. But in this pencil there is (at least) one $\overline{V}_{q-1}$ invariant under $\Gamma_h$ (corresponding to a fixed point on the invariant line $a$ of $S_r$), and so $\overline{V}_h$ must contain a $\overline{V}_{h-1}$ invariant under $\Gamma_h$: pairing two points of this $\overline{V}_{h-1}$ gives not one but $\infty^1$ transformations of $\Gamma_h$, which contradicts the assumption that the $\Gamma$ of $V_q$ is simply transitive without exception.

Thus on $V_q$ there are no linear systems $\lvert V_{q-1}\rvert$ invariant under a continuous subgroup of transformations of $\Gamma$, but there may be $\lvert V_{q-1}\rvert$ invariant under a finite subgroup of $\Gamma$ itself.

Now on $V_q$ we can choose a variety $V_{q-1}$ of dimension $q-1$ that is not transformed into itself by any (nonidentity) transformation of the group $\Gamma$. Indeed, if $V_q$ is realized projectively in a suitable space $S_r$, a generic hyperplane section of it will certainly not be transformed into itself by any transformation of $\Gamma$.

The series of $\infty^q$ transforms of this $V_{q-1}$, which we shall call $\{V_{q-1}\}$, will therefore be an algebraic object identical to the group $\Gamma$ and hence also to the variety $V_q$. In general, this series may contain a finite number $s$ of $V_{q-1}$ equivalent to the one we started from. Thus, by intersecting the $V_{q-1}$ of this series with a generic algebraic curve drawn on $V_q$, we get a series comprising $\infty^q$ inequivalent groups of points, which can be represented by an abelian variety $W_q$ (contained in the Picard variety of the given $V_q$). For $s=1$ it turns out to be identical to the family $\{V_{q-1}\}$ and to $V_q$ itself. If instead $s>1$, this family and $V_q$ are \Pg{360}represented on $W_q$ with multiplicity $s$, since to $sV_{q-1}$ that are equivalent there corresponds a single point of $W_q$. In this second case, $s>1$, there is thus a correspondence $(1,s)$ between $W_q$ and $V_q$. It defines on $V_q$ an involution of order $s$, $I'$, invariant under the transformations of $\Gamma$ and therefore free of double points, since their locus would give rise to an exception to the simple transitivity of $\Gamma$.

In conclusion: \textit{an abelian variety $V_q$ can always be represented on another abelian variety, $W_q$, simple or multiple without branch points, that is contained imprimitively in the Jacobian variety corresponding to a curve of genus $p(\geq q)$.}

Conversely: \textit{every irreducible variety $V_q$ that can be represented on an abelian variety $W_q$, simple or multiple without branch points, contained imprimitively in a Jacobian variety, is itself an abelian variety.}

To prove this theorem, consider the correspondence $(s,s)$ in which a group $(A,B\,\Dots)$ of the involution $I'$ corresponds to another group of conjugate points $(A',B'\,\Dots)$. This correspondence is defined by the transformation of the abelian group of $W_q$ that takes one of the corresponding points on it to the other: $\overline{A}$ and $\overline{A}'$. We must prove that this correspondence $(s,s)$ splits into $s$ birational transformations, so that, for example, the point $A'$ depends on $A$ not only algebraically but also in a one-valued way, and hence rationally. To this end, we shall vary the point $A$ continuously on $V_q$ so that it traces a closed cycle $\gamma$, and we shall see that $A'$ likewise moves continuously along a closed cycle and so cannot exchange places with, say, $B'$, but must come back to $A'$ without fail. \NP{} If the cycle traced by $A$ is a null cycle $\gamma$, our assertion is obvious, since it cannot enclose any branch point of the correspondence $(s,s)$, the involution $I_s$ having no double points. But this can be proved for a non-null cycle $\gamma$ on the Riemann space corresponding to the variety $V_q$ as well. The proof follows from a requirement of continuity: the correspondence $(A\,A')$ between the cycle $\gamma$ and the path $\gamma'$ traced unambiguously by the corresponding point $A'$ can be varied continuously until it reduces to the identity, by varying $A'$ until it coincides with $A$. In the limit the path $\gamma'$, assumed to be open, cannot reduce to a closed path, since the conjugate points in the involution $I_s$ always remain distinct.

It follows that the variety $V_q$ has a simply transitive group of birational transformations into itself, since there is indeed \textit{one} transformation taking a point $A$ to another point $A'$. In particular, there will be a birational transformation taking a point $A$ to a point $B$ conjugate to it in the involution $I_s$, \Pg{361}and so this involution will be generated by a finite group of $s$ transformations: $G_s$. \NP{} Now one cannot say a priori that the birational transformations $(A\,A')$ we have found on $V_q$ (which correspond to the commuting transformations of the $s$-fold variety $W_q$) commute. Since they take the involution generated by the group $G_s$ into itself, and its groups of points correspond to the points of $W_q$, all one can say is that the transform of one of them, $\Pi$, by another, $T$,
\[ T\Pi T^{-1}=\Pi' \]
differs from $\Pi$ by a cyclic transformation $\Omega$ of $G_s$:
\[ \Pi'=\Pi\Omega. \]

But $\Omega$ must remain unchanged as $T$ varies in the continuous group $\Gamma$ containing the identity, and so
\[ \Omega=1. \]

Thus $V_q$ has a simply transitive group of $\infty^q$ commuting transformations into itself, that is, it is an abelian variety.

\textit{Note.} -- The transcendental theory of abelian varieties $V_q$ stems from the classic work of \textsc{Jacobi} and \textsc{Riemann}, and later of \textsc{Poincaré} and \textsc{Picard}; for (hyperelliptic) surfaces---the case $q=2$---the study was carried further by \textsc{G. Humbert} and then by the Italian school as well.

\Sec{sec.IX.10}{10}{Continued: the genus of abelian varieties.}{Continued: the genus of abelian varieties}

We want to round out what we have said about abelian varieties by determining their genus (geometric, principal).

We shall begin with Jacobian varieties, proving that: \textit{The Jacobian variety, $V_p=J_p$, corresponding to a curve of genus $p$, has genus one.}

We shall prove that on the $J_q$ of $q$-tuples of points of a curve $C$ of genus $p$ ($q\leq p$), the variety $K$ of $q$-tuples taken from the individual groups of a $g^{q-1}_{2p-2}$ contained in the canonical series of $C$ is a canonical variety. First take $q=2$ ($p\geq2$). On the surface $J_2$ of (unordered) pairs of points of the curve $C$, there will be $\infty^1$ irreducible curves $M$ birationally equivalent to $C$, each corresponding to the series of pairs with one fixed point, so that the $M$ form a system of index two on the surface. \NP{} Take a $g^1_{2p-2}$ contained in the canonical series of $C$ and let $K$ be the image curve of the pairs taken from this series $\infty^1$; \Pg{362}let us find the intersections of $K$ with a curve $M$. To do so, consider the $M$ corresponding to the series of pairs with a fixed point $A$ (a generic point of $C$), and let
\[ A,\quad A_1,\quad A_2\quad \Dots\quad A_{2p-3} \]
be the group of the $g^1_{2p-2}$ containing $A$. The points corresponding to the pairs
\[ (A\,A)\,(A\,A_1)\,\Dots\,(A\,A_{2p-3}) \]
lie on $M$ and form a canonical group on it, and on the other hand all these points except the first, $(A\,A)$, also lie on $K$. Now the group of these points common to $K$ and $M$ is residual to the characteristic series of $M$ with respect to its canonical series. Indeed, along with $M$ consider the curve $M'$ representing the pairs of $C$ with another point $B$ in common. The $M$ and $M'$ meet at the point corresponding to the pair $(A\,B)$, and this tends to the point $(A\,A)$ as $B$ comes infinitely near $A$, so $(A\,A)$ constitutes a group of the characteristic series on the curve $M$. Now, since $K$ cuts out on every curve of the system $M$ a group residual to the characteristic series, by the \textit{third criterion of equivalence} (cf.~Chapter~III, \S~13) $K$ itself is a canonical curve of $J_2\Sic{233}$. \Qed{Q.E.D.}

Having thus proved our theorem for $q=2$, we shall prove it for $q=3$ and then successively by mathematical induction. Indeed, assuming the theorem for the variety of groups of $q-1$ points of $C$ ($q\leq p$), we see that it is also true for the $J_q$ of $q$-tuples.

To this end, consider on $J_q$ the series of $\infty^1$ irreducible and birationally equivalent varieties $M_{q-1}$, each representing the $q$-tuples with one fixed point: this series is of index $q$. Let $K_{q-1}$ be the variety of $q$-tuples taken from the individual groups of a $g^{q-1}_{2p-2}$ contained in the canonical series of $C$, and let us find the intersection of $K_{q-1}$ with $M_{q-1}$. Let $g^{q-2}_{2p-3}$ be the series residual to the point $A$ with respect to the series under consideration. By adding the fixed point $A$ to the groups of $q-1$ points taken from the groups of the $g^{q-2}_{2p-3}$, we get a variety $K_{q-2}$ common to the $M_{q-1}$ corresponding to the point $A$ and to the $K_{q-1}\Sic{234}$ that is the image of the $g^{q-1}_{2p-2}$. Now if, on $M_{q-1}$, we add to $K_{q-2}$ the variety $M_{q-2}$ of $(q-1)$-tuples with fixed point $A$ (that is, the variety of groups of $q$ points in which the point $A$ occurs twice), we get a \textit{canonical} (impure) variety of $M_{q-1}$. This follows from the theorem assumed as our induction hypothesis, because the variety in question corresponds to the series of groups of $q-1$ points taken from the individual groups of the series
\[ g^{q-2}_{2p-3}+A, \]
a series with fixed point $A$ contained in the canonical series of $C$.

\leavevmode \Pg{363}Thus $K_{q-1}$ cuts out on $M_{q-1}\Sic{235}$ a variety residual to $M_{q-2}$ with respect to a canonical variety. Hence by the third criterion of equivalence (which extends easily from curves to varieties of any dimension), it will suffice to prove that $M_{q-2}$ is a variety of the characteristic system of $M_{q-1}$. Indeed, the $M_{q-1}$ for the fixed point $A$ and the $M'_{q-1}$ for the fixed point $B$ have in common the variety $\overline{M}_{q-2}$ of $q$-tuples with two fixed points $A$ and $B$, and as $B$ tends to $A$, $M'_{q-1}$ comes infinitely near $M_{q-1}$ and $\overline{M}_{q-2}$ tends precisely to $M_{q-2}$. \NP{} Now that the stated theorem has been established, take $p=q$; we have: \textit{on the Jacobian variety $J_p$, representing the groups of $p$ points of a curve of genus $p$, the variety $K_{p-1}$ of special $p$-tuples is a canonical variety} (a priori impure). But it is precisely an \textit{exceptional variety}, which can be transformed into a variety of dimension $p-2$ on the variety birationally equivalent to $J_p$ that represents the inequivalent groups of $p$ points of the curve $C$ of genus $p$. This transformation, moreover, is obtained by using the involutory correspondence on $C$ between groups of $p$ points residual to one another in a $g^p_{2p}$.

It follows, then, that the \textit{Jacobian variety $J_p$ has genus one.}

The theorem established for the Jacobian varieties $J_p=V_p$ now extends easily to the more general abelian varieties, and it will suffice to sketch the proof. First, if we take a simple $V_q$ contained imprimitively in a $V_p$ ($q<p$), this $V_q$ belongs to a family of varieties of the same dimension, a family of index one; and so the (impure) canonical variety of $V_p$ cuts out on each of these $V_q$ \textit{one} canonical variety. Second, the theorem also extends to the case of a $V_q$ represented on a multiple variety $W_q$, contained in $V_p$, without a branch variety (cf.~\S~9). Indeed, the transformation $(1,s)$ that takes us from $W_q$ to $V_q$ takes the canonical variety of $W_q$ to a canonical variety of $V_q$\Note{1}{s193R-1}{The Painlevé--Castelnuovo theorem, established for $q=1$ in \textsc{Enriques--Chisini}, \textit{Lezioni}, Book~V, Chapter~I, \S~9 (vol.~III, p.~72). For $q=2$, cf.~Chapter~V, \S~7 of this treatise. The theorem extends without difficulty to all values of $q$.}.

In conclusion, we can state: \textit{Abelian varieties $V_q$ ($q\geq1$) always have genus one, with a pure canonical variety of order zero.}

\textit{Historical note.} -- From the transcendental point of view, the genus of the Jacobian varieties $V_p$, and of abelian varieties in general, is immediate, since one can at once construct a $p$-fold integral of the first kind associated with $V_p$. The geometric proof of the \Pg{364}theorem that we have set out above was given by \textsc{Severi} in a note of 1911\Note{1}{s194L-1}{\textit{\Lang{italian}{Sulle superficie e varietà algebriche irregolari di genere geometrico nullo.}} R. Acc. Lincei, 1911.}.

Another geometric proof of the same theorem was indicated by \textsc{B. Segre}\Note{2}{s194L-2}{\textit{\Lang{italian}{Determinazione di certi gruppi covarianti di due o più serie lineari.}} Rendic. Circolo Mat. Palermo, 1932.}. It consists in showing that the linear series $g^{p-1}_{2p}$ contained in a series $g^p_{2p}$ on a curve $C$ of genus $p$ have as images on the corresponding Jacobian variety the varieties $V_{p-1}$ of a linear system whose characteristic system, when added to the intersection with the image of the variety of special groups, forms the canonical system on a $V_{p-1}$. We shall confine ourselves to explaining this in the simplest case $p=2$, noting that extending the argument to $p>2$ really is less simple than one might wish. \NP{} So consider a curve $C$ of genus $p=2$, and on it a generic linear series $g^2_4$: the $g^1_4$ contained in this series give rise, on the Jacobian surface $V_2$, to the curves $L$ of a net with no fundamental curves. These curves will have a variable intersection $A$ with the exceptional curve $V_1$ that is the image of the canonical $g^1_2$ of $C$, or a base point $B=V_0$ at the point into which this curve is transformed by the involution defined by the $g^2_4$. The canonical curves $K$ of $V_2$ are defined a priori on the surface by the property of cutting out on a generic $L$ groups residual to the characteristic series of $\lvert L\rvert$, augmented by the intersection $A$ of $L$ with the exceptional curve $V_1$ or by the base point $B$ (the transform of $V_1$).

The point, then, is to prove that the series $A+B+g^2_6$ on an $L$ is (wholly) contained in the canonical series $g^4_8$. The claim follows in essence from the geometric interpretation of Zeuthen's formula relating the two canonical series of the curves $C$ and $L$ in $(2,3)$ correspondence\Note{3}{s194L-3}{This step is quite simple (for $p=2$) if one introduces the auxiliary curve $M$ representing the complementary pairs of points of $L$ with respect to a $g^1_4$ contained in the $g^2_4$.}.

Thus the net of curves $L$ on $V_2$, or rather on a transform of it without exceptional curves, turns out to have genus $\pi=5$, effective degree 6, and virtual degree $n=8$ ($=2\pi-2$), with two simple base points and a canonical characteristic series. The existence of such a net $\lvert L\rvert$, with no proper fundamental curves, implies precisely that $V_2$ is a surface of genus $p_g=1$ with a canonical curve of order zero. \Qed{Q.E.D.}

\Opens{365}%
\Sec{sec.IX.11}{11}{The irrational pencil on surfaces of geometric genus zero.}{The irrational pencil on surfaces of geometric genus zero}

From the fact that an abelian variety $V_q$ of dimension $q\geq2$ has geometric genus one, it follows that ``\textit{every nonexceptional surface $F$ belonging to an abelian variety $V_q$ has geometric genus $p_g>0$}''.

For $q=2$ this is obvious, since $F$ coincides with $V_2$. To prove the theorem in general, we must observe that for $q>2$ ``the $F$ on $V_q$ belongs to a continuous system of analogous surfaces, the system having dimension at least $q-2$''.

Indeed, applying to $F$ the $\infty^q$ transformations of the group $\Gamma$ of $V_q$ gives, in general, $\infty^q$ surfaces analogous to $F$. The exception is when $F$ admits a continuous series of transformations into itself; but in any case~(by the simple transitivity of the group $\Gamma$) there will be at most $\infty^2$ transformations of $F$ into itself, and hence at least $\infty^{q-2}$ transforms of $F$.

Once this is established, the property we stated, that $F$ has nonzero geometric genus, follows from a general property: On a variety $V_q$ of dimension $q$ with geometric genus $P>0$, every surface $F$ that belongs to a continuous family of dimension at least $q-2$ has genus $p_g>0$.

Let us prove this proposition first for $q=3$, then for $q=4$, and so on.

Suppose $q=3$. The canonical surface that exists by hypothesis on $V_q$ (even if it consists of just one surface, of order zero) meets $F$ along a curve that belongs to the system residual to the characteristic system of $F$ with respect to the canonical system of $F$\Note{1}{s194R-1}{Cf.~VIII, \S~9.}; this is enough to prove the existence of the latter, that is, that the genus of $F$ satisfies $p_g>0$.

If $q=4$, the surfaces $F$, of which there are at least $\infty^2$, can be arranged in at least $\infty^1$ singly infinite continuous systems, which therefore give rise to a series of at least $\infty^1$ varieties $V_3$. Now since the genus of $V_4$ is greater than zero, a canonical variety of $V_4$ will cut out on each of these $V_3$ special surfaces, residual to the characteristic system of $V_3$ with respect to the canonical system, and hence these $V_3$ will have genus $P>0$. It follows that the $\infty^1$ surfaces making them up also have genus $p_g>0$. \NP{} By a similar procedure, passing from $q$ to $q+1$, one proves the claim for a variety $V_q$ of any dimension.

The theorem we have established, that surfaces belonging to an abelian variety have genus $p_g>0$, now lets us make precise, for \Pg{366}surfaces of genus $p_g=0$, the characteristic property of irregular surfaces. We shall prove the following: \textit{Irregular surfaces of genus $p_g=0$ have an irrational pencil of curves, the pencil having genus $-p_a=p$. Conversely, every irregular surface of genus $p_g\Sic{236}=0$ with an irrational pencil of genus $p$ ($>0$) is an irregular surface of arithmetic genus $-p$.} \NP{} Let $F$ be an irregular surface and---without making any assumption for the moment about the values of its characters---consider on it a singly infinite continuous system of curves $\{C\}$, \textit{of index} $i>2$, which we may suppose to be \textit{simple}, that is, such that the $i$ curves $C$ through a generic point of the surface do not necessarily have any other points in common.

Write
\[ C_i=\Sigma C \]
for the curve that is the sum of the $i$ curves of $\{C\}$ through a point of the surface $F$.

There are three possible cases:

\textit{a}) the $\infty^2$ curves $C_i$ are all equivalent on the surface $F$;

\textit{b}) these $C_i$ fall into $\infty^1$ singly infinite systems of equivalent curves;

\textit{c}) the $C_i$ are all inequivalent to one another, or else each of them is equivalent to a finite number, $s\geq1$, of curves.

We shall now prove that \textit{in case a) all the curves $C$ are equivalent to one another, that is, the series $\{C\}$ is contained in a linear system.}

For this it suffices to prove that the $\infty^1$ curves $C$ cut out a series of equivalent groups on any curve $M$ drawn on $F$, and to invoke, for example, the first criterion of equivalence. Indeed, the stated property of the series cut out on $M$ follows from a well-known Severi--Castelnuovo criterion of equivalence concerning a series $\infty^1$ of groups of points on a curve\Note{1}{s195L-1}{Cf.~III, 13. See also \textsc{Enriques--Chisini}, \textit{Lezioni}, Book~V, Chapter~IV, \S~42 (vol.~III, p.~483).}. \NP{} Second, we shall prove that \textit{in case b) an irrational pencil of curves can be constructed on the surface $F$.}

Indeed, let a point $A$ move on $F$ in such a way that the curves $C_i$ through it remain equivalent. Since this condition is algebraic, the point $A$ will trace an algebraic curve $K$, and it is clear that the curves $K$ so defined on $F$, since no two can meet, must form a pencil (with no base points at simple points of the surface). Assuming for simplicity that the $K$ are irreducible (otherwise it would suffice to consider, \Pg{367}in place of the $K$, their irreducible components), we shall now prove that the pencil $(K)$ is irrational.

Indeed, the same consideration as before shows that the curves $C$ of $\{C\}$ must cut out, on any $K$, $\infty^1$ equivalent groups of points. Thus, by the \textit{second criterion of equivalence}\Note{1}{s195R-1}{Cf.~III, 13.}, the $C$ are equivalent up to curves of the pencil $(K)$, that is, if we denote by $C$ and $C_0$ any two curves of $\{C\}$, we have
\[ C+\Sigma K=C_0+\Sigma'K, \]
where the two sums $\Sigma$ and $\Sigma'$ have the same number of terms. Consequently, if the curves $C$ are not all equivalent, the pencil $(K)$ cannot be linear, for otherwise adding and subtracting the same number of curves $K$ would take us from a $C$ to an equivalent $C_0$.

One might raise an objection to this argument, based on the second criterion of equivalence, if the pencil $(K)$ contains reducible curves, such as
\[ K=K_1+K_2\qquad \text{and}\qquad \overline{K}=\overline{K}_1+\overline{K}_2, \]
since one could then have, for example,
\[ C_0=C+K_1-\overline{K}_1+\Dots. \]
\NP{} But the doubt raised here is dispelled by observing that the curves $C_0$ and $C$ belong to the same continuous system $\{C\}$, and as $C_0$ varies in $\{C\}$ the components of the reducible $K$, being finite in number, remain fixed. Hence, as we let $C_0$ tend continuously to $C$, we must have
\[ C_0\to C,\qquad K_1=\overline{K}_1. \]
\NP{} Finally, in \textit{case c)}, one proves at once that the \textit{genus of the surface satisfies $p_g\geq1$.} Indeed, if we represent the curves of $\{C\}$ by the points of a curve $L$, the $\infty^2$ curves $C_i$ define on $L$ itself a series $\gamma_i$ that can be considered as a doubly infinite variety, simple or multiple, contained in the Jacobian variety corresponding to the curve $L$ and representing the inequivalent linear series on $L$ itself. \NP{} The preceding discussion shows that, for an irregular surface $F$ of genus $p_g=0$, any series $\{C\}$ of index $i$ made up of inequivalent curves that one chooses on it leads to case \textit{b)}, so that an irrational pencil of curves $K$ is found on the surface.

\leavevmode \Pg{368}It follows that the genus of $(K)$ equals the arithmetic genus with its sign reversed: $p=-p_a$. For if $p<-p_a$, the second criterion of equivalence would let us construct on $F$ a series $\{C\}$ of inequivalent curves cutting out on each $K$ inequivalent groups of points, and hence (since case $b$ would occur) a second irrational pencil of curves. But if $F$ had two irrational pencils, $(K)$ and $(M)$, its geometric genus would have to satisfy $p_g>0$: this is obvious if the two pencils are made up of curves meeting in a single point\Note{1}{s196L-1}{Indeed, a canonical curve of $F$ is obtained by adding to the curves of $(M)$ through the points of a canonical group of a $K$ the curves of $(K)$ through the points of a canonical group of an $M$.}; while if the curves of the two pencils meet in some number $s>1$ of points, we are led to represent $F$ on a multiple ($s$-fold) surface with two pencils of curves meeting in a single point, from which it follows a fortiori\Note{2}{s196L-2}{Cf.~V, 7.} that for its genus we have $p_g>0$. \NP{} In conclusion, the characteristic property of irregular surfaces of genus $p_g=0$, which implies that they have an irrational pencil of genus $p=-p_a$, is proved as stated above. \NP{} \textit{Historical note.} -- The theorem on the existence of an irrational pencil on irregular surfaces of genus $p_g=0$ was stated by \textsc{Enriques}, as a consequence of the characteristic property of irregular surfaces, in his cited note in the Rendic. dell'Accademia di Bologna in 1904. In fact, as early as 1900 \textsc{Castelnuovo} had had occasion to observe and tell his colleague that ``from the existence of a continuous system of inequivalent curves on a surface of genus $p_g=0$, one can deduce the existence of an irrational pencil''. This property, which \textsc{Enriques} recalls in his note, naming its author, was justified by transcendental means, as follows.

Let $\{C\}$ be a continuous system $\infty^1$ of inequivalent curves on the surface $F$ of genus $p_g=0$. Then, as G. \textsc{Humbert}\Sic{237}\Note{3}{s196L-3}{Comptes rendus, 1893; Journal de Math., ser.~4, vol.~X, 1894.} first pointed out, one constructs simple integrals (of total differentials) of the first kind on $F$ by adding the values that the abelian integrals of the first kind belonging to the series $\{C\}$ take for the $i\ (>1)$ curves $C$ through one and the same point $A$ of $F$. And these simple integrals $I_1\,I_2\,\ldots.$ must be functions of one another; otherwise---as \Pg{369}\textsc{Noether}\Note{1}{s196R-1}{\textit{\Lang{ngerman}{Ueber die totalen algebraischen differentialausdrücke.}} Math. Annalen, vol.~29, 1887. Cf.~\textsc{Picard} and \textsc{Simart}, op. cit., vol.~I, Chapter~V, \S~15.} pointed out---one could deduce the existence of a double integral of the first kind, and hence $p_g>0$.

With this in place, \textsc{Castelnuovo} observes that the curves $I=\mathrm{const.}$ will be composed with the algebraic curves of an irrational pencil defined by letting $A$ move on the surface so that the $i$ curves $C$ through a point trace out equivalent groups of curves. This argument, especially in the form it takes in the discussion in \textsc{Castelnuovo}'s note ``\Lang{italian}{Sugli integrali semplici appartenenti ad una superficie irregolare}''\Note{2}{s196R-2}{R. Acc. Lincei, May 21, June 4 and 18, 1905. Cf.~Memorie scelte, p.~473 ff. (see especially no.~10, p.~490).}, was recast as the geometric argument given above by F. \textsc{Severi}\Note{3}{s196R-3}{\textit{\Lang{italian}{Sulle superficie e varietà algebriche irregolari di genere geometrico nullo.}} Rendic. Lincei, ser.~V, vol.~XX, 1911.}.

\Sec{sec.IX.12}{12}{Note on surfaces of irregularity one.}{Note on surfaces of irregularity one}

With possible applications in mind, we should point out that the considerations of the preceding section also lead to a characterization of surfaces of irregularity $q=p_g-p_a=1$, for which the following theorem holds: \textit{Surfaces $F$ of irregularity $q=1$ have an elliptic pencil of curves} (of genus $\pi\geq0$). \textit{On these surfaces every continuous system of curves is obtained from a linear system by adding to it the difference of two curves of that pencil.}

Note that the Picard variety of $F$ is an elliptic curve. Now take on $F$ any $\infty^1$ system of inequivalent curves, $\{C\}$, of index $\nu>1$: through each point $P$ of $F$ there will pass $\nu$ curves $C$, and as $P$ varies we shall get $\infty^2$ groups of $\nu$ curves. Thus, starting from one particular point of this kind, $P=\overline{P}$, there will be $\infty^1$ points $P$ through which passes a group of $\nu$ curves $C$ equivalent to the group of curves through $\overline{P}$. The locus of these points $P$ will be a curve $K$ through $\overline{P}$, and all the $K$ defined in the same way will form an elliptic pencil of curves $(K)$ on $F$. Having thus established the first part of the theorem, to prove the second we need only note that the curves $C$ of the continuous system $\{C\}$ cut out equivalent groups on each $K$, and consequently (by the second criterion of equivalence) two inequivalent $C$ will differ only by the difference of two $K$.

\Opens{371}\Chapter{14}{X}{Surfaces of geometric genus zero}{Surfaces of geometric genus zero}

\Sec{sec.X.1}{1}{Introduction.}{Introduction}

The characteristic property of irregular surfaces of genus $p_g=0$, which we established in \S\S~4 and 11 of the preceding chapter, enables us, as we shall see, to characterize surfaces of genus $p_g=0$ completely and, in particular, to give in terms of the vanishing of the plurigenera the necessary and sufficient conditions that define the family of ruled surfaces.

We shall develop our deductions in the following order.

First we shall deal with surfaces containing systems of curves of genus $\pi$ and degree $n>2\pi-2$, and prove that they can be transformed into ruled surfaces, rational or irrational. The rational case corresponds, as we know, to regularity of the surface.

Next we shall give a lemma on the reducible curves of an irrational pencil. This will allow us to state the second criterion for equivalence more precisely, in the simpler form in which we shall need it in what follows.

From this we shall conclude at once that surfaces of genus $p_g=0$ and $p_a<-1$ are birationally equivalent to ruled surfaces of genus $p_a=-p$. It remains, then, to study the surfaces with genera $p_g=0$ and $p_a=-1$, which fall into:

1) surfaces that can be transformed into elliptic ruled surfaces, and

2) surfaces containing an elliptic pencil of curves of genus $\pi\geq1$.

We shall treat separately the two cases that arise, for $\pi>1$ and $\pi=1$, proving that in both cases the surface contains a second, linear pencil of birationally identical elliptic curves.

Finally we shall look more closely at the family of (\textit{elliptic}) surfaces defined by these properties. We shall give their \Pg{372}construction, compute their plurigenera, and see that they admit a simply infinite elliptic group of birational transformations into themselves, etc. We shall end the chapter by characterizing surfaces with vanishing plurigenera and those with plurigenera equal to zero or one.

\Sec{sec.X.2}{2}{The surfaces that contain a system of curves of genus $\pi$ and degree $n>2\pi-2$.}{The surfaces that contain a system of curves of genus π and degree n>2π-2}

Let $F$ be a surface containing an irreducible linear system of curves $|C|$, at least $\infty^2$, for which $n>2\pi-2$. The successive adjoints $C'$, $C''$, etc., to $|C|$ will meet the $C$ in a decreasing number of points:
\[ 2\pi-2,\qquad 4\pi-4-n,\qquad 6\pi-6-2n\,\ldots \]
and will therefore form a finite sequence. In other words, the operation of adjunction, starting from the linear system $|C|$, must die out after finitely many steps, leading to a last adjoint system, $|C^i|$, of dimension $\geq0$, which has no further adjoint curve of order $>0$. \NP{} We already know one case in which adjunction dies out in this way: that of regular surfaces of genus $p_g=p_a=0$, with bigenus $P=0$, where $F$ is known to be rational\Note{1}{s199L-1}{Castelnuovo's theorem; cf.~Chapter~V, \S~4.}. Leaving that case aside, let us consider the possibility that the surface on which our system $|C|$ lies is irregular, of genus $p_g=0$ and $p_a=-p\leq-1$, and therefore contains an irrational pencil of genus $p$ of curves $K$. If the $K$ have genus $\varrho=0$, $F$ can at once be transformed into a ruled surface of genus $p$\Note{2}{s199L-2}{Enriques's theorem; cf., for example, \textsc{Enriques--Conforto}, \textit{Le superficie razionali}, Book~II, Chapter~I, \S~4--6 (p.~253).}. We must consider and reduce to a contradiction the hypothesis that the genus of the $K$ is instead $\varrho\geq1$. It will help to distinguish the two cases:
\[ p>1 \tag*{1)} \]
\[ p=1. \tag*{2)} \]

\textit{First case:} $p>1$.

Let $s$ be the number of intersections of the $C$ with the $K$, and note that the $C+pK-p\overline{K}$ give rise to an $\infty^p$ family of distinct linear systems that cut out equivalent series on the $K$; it follows that
\[ s>1. \]

Now, since the (virtual) canonical curves of $F$ meet the $K$, of genus $\varrho$, in $2\varrho-2$ points, the $C'$ will meet the same $K$ in $s+2\varrho$ \Pg{373}${}-2$ points, the $C''$ will meet them in $s+2\,(2\varrho-2)$ points, and so on. Finally, the curves of the last adjoint system $|C^i|$ will meet the $K$ in a number of points that will be, a fortiori, $m\geq2$. But this conclusion is plainly absurd if the $C^i$ are irreducible: since they have an irrational involution $\gamma_m^1$ of genus $p$ cut out by the $K$, their genus (effective and virtual) must be greater than or equal to $m(p-1)+1>p$, and so they must have an adjoint system of dimension $>0$.

The conclusion (which reduces our starting hypothesis to a contradiction) extends to the case in which the $C^i$ are reducible curves, since in any case a component of $C^i$ must meet the $K$ in at least $2$ points. This follows on noting that the $C^i$ belong to a continuous series of inequivalent curves, obtained by adding to them the difference of two curves of the pencil $(K)$: $K-\overline{K}$.

\textit{Second case:} $p=1$.

Proceed as in the preceding case: starting from the system $|C|$ with characters $\pi$ and $n>2\pi-2$, we shall reach a last adjoint system $|C^i|$ made up of curves meeting the $K$ in $m\geq2$ points. But here it looks as though the adjoint system to $C^i$ may indeed be absent if the genus (effective and virtual) of $C^i$ is equal to $1$, like that of the pencil of the $K$. Yet our hypothesis implies that the curves $C^i$, assumed irreducible (or their components), belong to an elliptic $\infty^1$ family of inequivalent elliptic curves. And since the curves of this family cannot form a second irrational pencil (distinct from $(K)$\Sic{239}), we must accept that the curves $C^i+K-\overline{K}$ give rise to a continuous system $\{C^i\}$ of degree $\nu\geq1$.

But from this it follows that the surface $F$ must have $\infty^1$ rational curves and hence must be birationally equivalent to an elliptic ruled surface, contrary to our hypotheses. Indeed, if $\nu=1$, the elliptic $\infty^1$ family of curves $C^i$ meeting one another once will contain $\infty^1$ pairs of equivalent curves, and (by Lüroth's theorem)\Note{1}{s199R-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni.} Book~II, Chapter~I, \S~3 (vol.~I, p.~169) and Book~V, Chapter~I, \S~7 (vol.~III, p.~48).} their points of intersection will trace out $\infty^1$ rational curves on $F$. If instead $\nu>1$, the (irreducible) curves of $C^i$ with $\nu-1$ fixed points will give an $\infty^1$ family of elliptic curves meeting one another once, and we are back in the preceding case.

This establishes the fundamental theorem:

\textit{Surfaces containing an irreducible linear system, at least $\infty^2$, of genus $\pi$ and degree $n>2\pi-2$, can be transformed into ruled surfaces, rational or irrational.}

\leavevmode \Pg{374}And from this, as we announced in \S~9 of Chapter~IV, it follows that:

\textit{Surfaces belonging to the family of ruled surfaces are the only surfaces containing infinitely many exceptional curves; and all surfaces outside this family can be transformed into surfaces without exceptional curves.}

As for the \textit{fundamental theorem}, we should add that it \textit{holds} under broader conditions, \textit{whatever the dimension of the system $|C|$ whose characters satisfy the inequality $n>2\pi-2$, provided the $C$ themselves do not contain exceptional curves as components.}

To prove this, note that the character $a(C)=n-(2\pi-2)$ is an additive character of the linear systems to which it applies, and so it cannot be positive for the sum of two systems without being positive for at least one of the summands. It will therefore be enough to prove that:

\textit{Any surface $F$ on which there is an irreducible, nonexceptional curve $C$ of genus $\pi$ and degree $n>2\pi-2$ certainly belongs to the family of ruled surfaces.}

Indeed, the multiple of this curve $C$ by a sufficiently large number $s$ will have genus and degree
\[ \pi_s=s\pi+\frac{s(s-1)}{2}n-s+1,\qquad n_s=s^2n \]
and so will have dimension
\[ r\geq p_a+n_s-\pi_s+1>0, \]
forming an irreducible system (for $n>0$) for which
\[ n_s>2\pi_s-2. \]

And let us say explicitly that this also holds for $\pi=0$, because, since $C$ is not an exceptional curve and thus cannot have $n=-1$, we have
\[ n\geq0. \]
Indeed, in the case $n=0$, the only one that needs to be examined, the multiple $|sC|$, for sufficiently large $s$, will always turn out to be composed with the rational curves of a pencil, so $F$ can be transformed into a ruled surface.

\textit{Historical note.} -- The theorem that surfaces on which adjunction dies out, and hence those containing linear systems with characters $n$ and $\pi$ for which $n>2\pi-2$, belong to the family of ruled surfaces is the fundamental result of the memoir by \textsc{Castelnuovo--Enriques}, ``\Lang{italian}{Sopra alcune questioni fondamentali nella teoria delle superficie algebriche}'', published in the Annali di Matematica, 1901. \NP{}\leavevmode \Pg{375}The original proof of this theorem did not use the property that irregular surfaces of genus $p_g=0$ contain an irrational pencil of curves (a property discovered, as we have said, in 1904). In its place was an inequality that comes from comparing Noether's expression for the Zeuthen--Segre invariant with the Riemann--Roch theorem. Let us briefly sketch the idea of this proof.

If (on a surface $F$ that must have genus $p_g=0$) adjunction starting from a linear system $|C|$ dies out, reaching a last adjoint system $|C^i|$, the genus of that system must be $\pi\leq-p_a=p$.

For simplicity, suppose that $|C^i|$ is irreducible, at least $\infty^1$. Denoting its degree by $n$, we find that the Zeuthen--Segre invariant of the surface is\NoteText{1}{s200R-1}{Here $p^{(1)}$ denotes the relative linear genus of the surface.}
\[ \delta-n-4\pi=-12p-p^{(1)}+9,\qquad (p=-p_a)\NoteMark{1}{s200R-1}, \] while the Riemann--Roch theorem gives its dimension
\[ r\geq n-\pi+1-p. \]
It follows that
\[ 5\pi+r\geq11p+p^{(1)}-8+\delta\geq11p+p^{(1)}-8. \]

A suitable discussion, in which we must distinguish the case $p^{(1)}\leq1$ from the case $p^{(1)}>1$, then leads us to find on the surface:

1) either a linear system of curves of genus $\pi$ and dimension
\[ r\geq3\pi-5, \]
so that the surface is rational or birationally equivalent to a ruled surface of genus $\pi$\Note{2}{s200R-2}{This follows from the argument used by \textsc{Enriques} in the note \textit{\Lang{italian}{Sulla massima dimensione dei sistemi lineari di curve di dato genere appartenenti ad una superficie algebrica.}} Atti Acc. di Torino, 1894.};

2) or a linear system of curves that break up into rational curves, so that here too the surface is birationally equivalent to a ruled surface.

This sketch gives barely an idea of the route taken: a very detailed analysis is then needed to deal with various complications, as well as a separate examination of the cases in which $p<3$.

The considerably simpler proof of our fundamental theorem, based on the irrational pencil belonging to an \Pg{376}irregular surface of genus $p_g=0$, was sketched in the ``Lezioni'' of \textsc{Enriques--Campedelli}\Note{1}{s201L-1}{Cf.~Chapter~III.}, published in the Rendiconti del Seminario Matematico di Roma (1934). We have developed that proof here in a simpler form, without appealing, as was done there, to the Castelnuovo--Enriques theorem on double planes with vanishing plurigenera. What takes its place is the elementary observation used above: an $\infty^1$ series of equivalent pairs of elements on an $\infty^1$ elliptic entity is a $g_2^1$ and is therefore certainly rational. \NP{} Finally, let us say that the \textit{extension of the fundamental theorem} to the case of \textit{a single curve}, not exceptional, of genus $\pi\ (\geq 0)$ and degree $n>2\pi-2$, was pointed out by L. \textsc{Campedelli} in the note ``\Lang{italian}{Intorno alle superficie algebriche su cui esistono curve di genere $\pi$ e di grado $n>2\pi-2$}'' (Rendic. Lincei, $1933_2$), and the author himself noted how using this property explicitly simplifies our theory at several points. \NP{} \textit{Note.} -- The proposition we used to prove the fundamental theorem of this section also deserves special mention. \textit{Surfaces on which adjunction dies out belong to the family of ruled surfaces.}

And so, recalling the developments at the end of \S~1 of Chapter~VI, we can assert that: \textit{Surfaces not belonging to the family of ruled surfaces, and hence reducible to a model without exceptional curves, have absolute linear genus}
\[ p^{(1)}\geq 1. \]

In Chapter~VI, \S~1, we had only established that for $p^{(1)}\leq 0$, since adjunction dies out, all the plurigenera would have to be $P_i=0$. Here we see something more: the surface would have to be birationally equivalent to a ruled surface (contrary to the assumption that the exceptional curves can be eliminated).

\Sec{sec.X.3}{3}{Lemma on the reducible curves of a pencil.}{Lemma on the reducible curves of a pencil}

For what follows we need to specify the \textit{valence} of a curve that breaks up in any way and belongs to a rational or irrational pencil, when counting curves with a double point, whose number appears in the expression for the Zeuthen--Segre invariant (Chapter~V, \S~2, 3). For simplicity we shall consider surfaces without exceptional curves, which therefore do not belong to the family of ruled surfaces, and we shall prove that: \textit{In computing the Zeuthen--Segre invariant \Pg{377}for a surface that has a rational or irrational pencil $|C|$ of irreducible curves of genus $\pi>0$, with no base points, every reducible curve of the pencil has valence $\geq 0$.}

Consequently the number, $\delta$ or $\Delta$, of curves of the pencil with a double point must always be $\geq 0$. \textit{If $\delta=0$ or $\Delta=0$, the pencil cannot contain any reducible curve except for multiple elliptic curves (of degree zero) when the curves of the pencil are elliptic $(\pi=1)$.}

To justify these assertions, let us recall \textit{Godeaux's formula}, which (Chapter~V, \S~2) we said gives the valence of a particular curve $\bar{C}$ of the pencil that breaks up in any way into multiple parts. Let $\bar{\delta}$ be the valence of a particular $C=\bar{C}$, which we shall suppose breaks up into multiple components of genera $\varrho_1,\ \varrho_2\,\ldots.$:
\[ \bar{C}=t_1\theta_1+t_2\theta_2+\ldots \]
meeting one another in
\[ s_{hk}=\theta_h\theta_k \]
points. Then we have:
\[ \bar{\delta}\geq \Sigma(t_i-1)(2\varrho_i-2)+\Sigma s_{hk}(t_h+t_k-1) \]
where the sign $>$ allows for possible complications, for example if one of the components $\theta_i$ has a double point, or if some of the points of attachment common to two of the components, $\theta_h$ and $\theta_k$, coincide at a point common to $r>2$ components\Note{1}{s201R-1}{The inequality $\bar{\delta}\geq 0$ was recognized by \textsc{Castelnuovo--Enriques} (Annali di Mat., 1901) in the simpler case in which $\bar{C}$ breaks up into a multiple irreducible curve $\theta_1$ of genus $\varrho_1$ and another, simple component $\theta_2$ that meets it in $s_{12}=\theta_1\theta_2\ (>0)$ points. The general formula written above is given, by extending the argument used in that case, by L. \textsc{Godeaux}, \textit{\Lang{french}{Sur le calcul de l'invariant de Zeuthen--Segre.}} (Mém. de la Soc. des Sciences de Hainaut, 1920), and later also by L. \textsc{Campedelli}, \textit{\Lang{italian}{Sul computo dell'invariante di Zeuthen--Segre; Ancora sul computo ecc.}} Lincei, 1934. The latter author used it to prove that $\bar{\delta}\geq 0$ and, more precisely, that $\bar{\delta}=0$ can occur only when the pencil $(C)$ is of genus $\pi=1$ and the $C$ is a multiple elliptic curve of genus $\varrho=1$:
\[ \bar{\delta}=(t-1\Sic{241})(2\varrho-2)=0. \]
\NP{} This is the property stated in our lemma, which also appears in the \textit{Lezioni} of \textsc{Enriques--Campedelli} (Sem. Mat. di Roma, 1934) and now receives a considerably simpler proof due to A. \textsc{Franchetta}.}.

Note that, since the surface has no exceptional curves, we have, for every $i$,
\[ s_{ii}=\theta_i\theta_i\leq 2\varrho_i-2. \]
\Pg{378}Hence
\[ \bar{\delta}\geq \Sigma s_{ii}(t_i-1)+\Sigma s_{hk}(t_h+t_k-1); \]
moreover, since for $h\neq k$ we have $s_{hk}\geq 0$,
\[ \begin{aligned} \Sigma s_{hk}(t_h+t_k-1)&=\Sigma s_{hk}(t_h-1)+\Sigma s_{hk}(t_k-1)+\Sigma s_{hk}\geq\\ &\geq\Sigma s_{hk}(t_h-1)+\Sigma s_{hk}(t_k-1). \end{aligned} \]

We therefore have
\[ \bar{\delta}\geq\Sigma s_{ii}(t_i-1)+\Sigma s_{hk}(t_h-1)+\Sigma s_{hk}(t_k-1). \]

Let us introduce the curve
\[ C^*=\theta_1+\theta_2+\ldots \]
and denote its virtual characters by $\varrho$ and $\nu$. The expression on the right-hand side of the preceding inequality equals the number of virtual intersections $C^*(\bar{C}-C^*)$. The theorem will therefore be proved if we show that $C^*(\bar{C}-C^*)\geq 0$, that is, if we reduce the hypothesis
\[ C^*(\bar{C}-C^*)=-i\qquad(i>0) \]
to a contradiction.

Since $C^*\bar{C}=C^*C=0$, the hypothesis we have made would give
\[ \nu=C^*C^*=i>0. \]
Thus the curve $rC^*$ would determine a linear system $|rC^*|$ of dimension $d_r$ which, for sufficiently large $r$, would satisfy
\[ d_r\geq p_a+r^2i-r\varrho-\frac{r(r-1)}{2}i+r=p_a+\frac{r^2i}{2}-\frac{r}{2}(2\varrho-2-i)\Sic{242}; \]
that is, it would be infinite of the second order as $r$ tends to infinity.

On the other hand, the curve $r\bar{C}$ determines a linear system $|r\bar{C}|$, composed with the curves of the pencil. Its dimension $D_r$ is given, for sufficiently large $r$, by $D_r=r-p$, where $p$ is the genus of the pencil; that is, it is infinite of the first order as $r$ tends to infinity. But it is clear that the system $|rC^*|$ is contained as part of the system $|r\bar{C}\Sic{243}|$, and so $d_r\leq D_r$. Our starting hypothesis is therefore absurd. \NP{} It also follows that $\bar{\delta}=0$ can hold only if $\Sigma s_{hk}=0$, and this is possible only if $C^*$ consists of a single component $\theta$, and if $\theta\cdot\theta=2\varrho-2=0$, that is, if $\varrho=1$.

\Sec{sec.X.4}{4}{Surfaces of genus $p_g=0$ with $p_a<-1$.}{Surfaces of genus p\textunderscore{}g=0 with p\textunderscore{}a<-1}

Let $F$ be a surface of geometric genus $p_g=0$ and negative arithmetic genus $p_a=-p<-1$. We know (Chapter~IX, \S~11) that it \Pg{379}must contain a pencil of genus $p$ of curves $K$, which have genus $\pi\geq 0$. Let us prove that $\pi=0$ and hence that $F$ is birationally equivalent to a ruled surface of genus $p$, by reducing the hypothesis $\pi>0$ to a contradiction.

Assume, then, that $\pi>0$, so that $F$ (not being birationally equivalent to a ruled surface) can be reduced to a surface without exceptional curves. Its absolute linear genus will be (\S~2, Note)
\[ p^{(1)}\geq 1. \]
Now let us write down the formula for the Zeuthen--Segre invariant of $F$ in terms of the irrational pencil $K$. We have (Chapter~V, \S~2)
\[ \Delta-4+4(p-1)(\pi-1)=12p_a-p^{(1)}+9 \]
and hence, for $\pi>0$,
\[ \Delta\leq 13-12p-p^{(1)}. \]
But for $p>1$ it follows that $\Delta<0$, which contradicts the lemma in our \S~3.

We conclude, then, that $\pi=0$. Thus: \textit{Surfaces of genus $p_g=0$ and $p_a=-p<-1$ are birationally equivalent to ruled surfaces of genus $p$.}

\Sec{sec.X.5}{5}{Surfaces $F$ with $p_g=0$ and $p_a=-1$ that have an elliptic pencil of curves $K$ of genus $\pi>1$: Lemma~I.}{Surfaces F with p\textunderscore{}g=0 and p\textunderscore{}a=-1 that have an elliptic pencil of curves K of genus π>1: Lemma~I}

The analysis of surfaces of genera $p_g=0$ and $p_a=-p=-1$ leads us to consider surfaces $F$ that have an elliptic pencil of curves $K$ of genus $\pi\geq 1$. We should distinguish the two cases that can arise when $F$ does not belong to the family of ruled surfaces, namely:
\[ \pi>1\qquad\text{and}\qquad\pi=1. \]

Here we discuss the case $\pi>1$.

First note that our surface $F$, which we may assume has no exceptional curves, has absolute linear genus $p^{(1)}=1$. Indeed, in computing the Zeuthen--Segre invariant for the elliptic pencil $(K)$\Note{1}{s202R-1}{Cf.~V, 2 and 3.} we find
\[ I=\Delta-4+4(p-1)(\pi-1)=\Delta-4=-12-p^{(1)}+9; \]
so, since $\Delta\geq 0$, we deduce that $p^{(1)}\leq 1$, and hence (\S~2, Note)
\[ p^{(1)}=1. \]

We should also note that, as a consequence, for our pencil $(K)$ we have
\[ \Delta=0; \]
\Pg{380}and therefore (\S~3) the pencil itself (made up of curves of genus greater than one) contains no curve $K$ that has a double point or breaks up in any way.

With this in place, we shall establish a series of lemmas that will then lead us to a definitive theorem.

\textsc{Lemma~I.} -- \textit{The surface $F$ has at least one parabicanonical elliptic curve that cuts out on the curves $K$ of the pencil groups of the bicanonical series $g_{4\pi-4}^{3\pi-4}$}; and likewise \textit{a para-$i$-canonical elliptic curve}, for $i>2$.

Indeed, consider the linear system $|K''|$, the second adjoint to a curve $K$ of our pencil. Since $p^{(1)}=1$ and the virtual canonical curves cut out groups of $2\pi-2$ points on the $K$, the genus of the $K'$ is
\[ \pi'=\pi+1+2\pi-2-1=3\pi-2 \]
and so the dimension of $|K''|$ is
\[ r\geq-p+\pi'-1=3\pi-4, \]
that is, at least as large as that of the bicanonical series on $K$. Now, if the series cut out on $K$ by $|K''|$ is not complete, at least a pencil of $K''$ passes through a group of that series, and we deduce the existence of a curve $K''$ that breaks up into the $K$ and a bicanonical curve, whose genus is
\[ 3p^{(1)}-2=1. \]
This is an irreducible elliptic curve or a curve made up of elliptic curves with no points in common.

If $|K''|$ cuts out the complete bicanonical series on $K$, consider the continuous system $\{K''\}$ (the second para-adjoint), made up of $\infty^1$ linear systems obtained from a particular $|K''|$ by adding the difference of two curves $K_1-K_2$ of the pencil $K$.

Note that all the linear systems making up $\{K''\}$ will cut out the same bicanonical series on a $K$, and likewise the groups cut out by any two inequivalent curves of a para-adjoint system (of order $1,\ 2,\ 3,\ \ldots.$) will always be equivalent.

It follows that there will be (at least) $\infty^1$ curves of $\{K''\}$ through one and the same bicanonical group of $K$, and hence that there will be a curve of this system that breaks up into a $K$ and a residual parabicanonical curve. The latter, like the virtual bicanonical curve, will have genus
\[ 3p^{(1)}-2=1 \]
and will therefore consist of one or more irreducible elliptic curves with no points in common.

\leavevmode \Pg{381}In exactly the same way we prove that the para-adjoint system of order $i=3,\ 4\ldots.$, $\{K^i\}$, of dimension $(2i-1)\pi-2i+1\Sic{245}$, contains (at least) $\infty^1$ curves through a group of the $i$-canonical series chosen on a $K$, and hence also a curve that breaks up into the $K$ and an elliptic \textit{para-$i$-canonical curve} or one made up of irreducible elliptic curves with no points in common.

But we cannot assert that all these elliptic curves, for example the parabicanonical and the paratricanonical curves, are made up of \textit{distinct} irreducible components: they might all come down to a multiple paracanonical curve, that is, to an elliptic curve whose \textit{order} (number of intersections with the $K$) is $2\pi-2$.

\Sec{sec.X.6}{6}{Lemma~II: outline of the proof.}{Lemma~II: outline of the proof}

\textit{On the surface $F$} (of genera $p_g=0$ and $p_a=-1$, with a pencil of curves of genus $\pi>1$) \textit{there are at least two elliptic curves, not made up of the same components, whose multiples form two parapluricanonical curves cutting out equivalent groups of points on the $K$.}

We have already constructed a parabicanonical curve (or even a parapluricanonical curve of higher order), say $C$, a curve of genus one made up of irreducible components, simple or multiple, with no points in common. Let us now see how to construct a second curve, $D$, of the same order $4\pi-4$, that is not parabicanonical but cuts out on each $K$ a series that is not bicanonical and whose multiple by $s$ is the $2s$-canonical series cut out by the curve $sC$.

More precisely, when the genus $\pi$ of the $K$ is even, so that it has the divisor $s=2$, we propose to construct an elliptic curve $D$ which, though it has the same order $4\pi-4$ as $C$, cuts out on each $K$ a group that is not bicanonical but belongs to a semiquadricanonical series of that curve. We shall succeed in the simplest case, when the following two simplifying hypotheses, which we shall discuss in the subsequent sections, are satisfied: I) on each curve $K$ a semibicanonical (but not canonical) series $\bar{g}$ can be determined rationally; II) in that $\bar{g}$ a group can be determined rationally.

Under these hypotheses we can first determine rationally on a $K$ a semibicanonical series $\bar{g}=g_{2\pi-2}^{\pi-2}$ (different from the canonical series $g=g_{2\pi-2}^{\pi-1}$), and then determine a group $G_{2\pi-2}$ in it, and so construct a sufficiently large linear system of curves $|L|$ that cuts out the corresponding series $\bar{g}$ on each $K$. The linear system $|L'|$, adjoint to $|L|$, will then cut out the semiquadricanonical series $\bar{g}+g$ on each $K$. Now, by comparing $|2L'|$ and $|2K''|$ ($|K''|$ being the second adjoint to a $K$) by the second criterion for equivalence (as made more precise here by the lemma of \S~3), we shall see that \Pg{382}they differ only by a certain number $r$ of curves $K_1\,\ldots.\,K_r$ of the pencil $(K)$, counted twice:
\[ |2L'|=|2K''+2(K_1+\ldots.+K_r)|. \]
We shall deduce that the system $|L'-(K_1+\ldots.+K_r)|$ has the same characters (degree, genus, and hence virtual dimension $3\pi-4$) as $|K''|$. It therefore gives rise to a continuous system of dimension $3\pi-3$ (one more than that of the series cut out on a $K$), from which a $K$ can be split off. The residual curve is the semiparaquadricanonical $D$ we set out to construct: $C$ and $D$ are certainly inequivalent, and are not even para-equivalent, whereas $2C$ and $2D$ are para-equivalent.

If hypotheses~II and I\Sic{247} above do not hold, the argument is repeated \textit{mutatis mutandis} as follows: \NP{} 1) When hypothesis~II fails (but I holds), instead of a $\bar{g}$, a semibicanonical (not canonical) series, we shall construct on $K$ a series $\bar{\bar{g}}$ that is a multiple of $\bar{g}$ by an odd number $i$ for which that hypothesis is satisfied. Then in place of the system $|L|$, or rather its adjoint $|L'|$, discussed above, we shall succeed in constructing a linear system $|M|$ that cuts out the series $\bar{\bar{g}}$ on each $K$. We shall then see, by comparing $|2M|$ and $|2K^i|$ (where $|K^i|$ denotes the $i$th adjoint to a $K$), that the first system, less a certain number of curves $K_1\,\ldots.\,K_r$ of the pencil $(K)$ counted twice, is para-equivalent to the second. It follows that the system $|M-(K_1+\ldots.+K_r)|$ has the same characters as $|K^i|$, and hence (\S~5) belongs to a continuous system in which there is a curve that breaks up into a $K$ and a residual elliptic curve $D$.

The $D$ has the same order as the $C=|K^i-\bar{K}|$, but the two curves are neither equivalent nor para-equivalent; rather, their doubles are para-equivalent and cut out equivalent groups on the $K$.

2) If hypothesis~I fails, we shall pass from the surface $F$ to an $F^*$ with the same characters, represented $m$-fold $(m>1)$ on $F$ without a branch curve, so that the simplifying hypothesis~(which does not hold for $F$) holds for $F^*$. We shall then construct on $F^*$ a semiparapluricanonical elliptic curve $D^*$\Sic{248} (of order $4\pi-4$ or $i(2\pi-2)$), to which there will correspond on $F$ a curve $D$ that is also elliptic (of order $m(4\pi-4)$ or $im(2\pi-2)$). This curve $D$ is not para-equivalent to the parapluricanonical curve $C$ of the same order (that is, to the parabicanonical $C=|K''-\bar{K}|$ constructed on $F$ as in \S~5); but the doubles $2D$ and $2C$ are para-equivalent, cutting out equivalent groups on the $K$.

When $\pi$ is odd, let $s$ be an (odd) prime divisor of it. We propose to construct on $F$ an \Pg{383}elliptic curve $D$ of order $4\pi-4$ that cuts out on each $K$ a group that is not bicanonical but belongs to a series that is an $s$th part of the $s$-bicanonical series. We shall succeed in the simplest case when two hypotheses~I and II are satisfied, analogous to those in the first case of even $\pi$ and $s=2$. \NP{} Indeed, if under these hypotheses there is given on each $K$ a non-special series $\bar{g}=g_{2\pi-2}^{\pi-2}$, an $s$th part of the $s$-canonical series, and a group of points in it given rationally, we shall construct a sufficiently large linear system of curves $|L|$ that cuts out this series $\bar{g}$ on each $K$. The adjoint system $|L'|$ (of order $4\pi-4$) will then cut out on the $K$ the $s$th part $\bar{g}+g$ of the $s$-bicanonical series. And we shall see that $|sL'|$ differs from $|sK''|$ ($|K''|$ being the second adjoint to a $K$) by a certain number $r$ of curves $K_1\,\ldots.\,K_r$ of the pencil $(K)$, counted $s$ times:
\[ |sL'|=|sK''+s(K_1+\ldots.+K_r)|. \]

As a consequence of this relation, the system $|L'-(K_1+\ldots.+K_r)|$ will have the characters (degree, genus, and dimension $3\pi-4$) of $|K''|$ and will be contained in an $\infty^{3\pi-3}$ continuous system to which there belongs a curve that breaks up into $K$ and a $D$. The latter is a curve of genus 1 and degree 0 whose $s$-fold multiple is para-equivalent to the $s$-fold multiple of the parabicanonical $C$.

But, as in the first case~($\pi$ even and $s=2$), we should examine how the argument changes if hypotheses~I and II mentioned above are not satisfied.

1) When hypothesis~II does not hold, instead of a $\bar{g}$ of order $2\pi-2$, different from the canonical series $g$ but an $s$th part of the $s$-canonical series, we shall consider on $K$ a series $\bar{\bar{g}}=(2\pi-2)\bar{g}-(\pi-2)g$, of order $\pi(2\pi-2)$, which is not pluricanonical and depends rationally on $\bar{g}$, assumed given under hypothesis~I. We shall succeed in determining \textit{one} group of this $\bar{\bar{g}}$. In this way, in place of $|L|$ or rather $|L'|$, we shall construct a linear system $|M|$ that cuts out the corresponding series $\bar{\bar{g}}$ on each $K$. We shall then prove that
\[ |sM|=|sK^\pi\Sic{250}+s(K_1+\ldots.+K_r)| \]
and hence that
\[ |M-(K_1+\ldots.+K_r)| \]
has the same characters as $|K^\pi|$ and contains a curve that breaks up into a $K$ and a residual elliptic curve $D$. The $D$ has the same order $\pi(2\pi-2)$ as the para-$\pi$-canonical curve $C=|K^\pi-\bar{K}|$, but the two curves are neither equivalent nor para-equivalent; only their multiples, $sC$ and $sD$, form para-$s\pi$-canonical\Sic{251} curves, cutting out equivalent groups on the $K$. \NP{}\leavevmode \Pg{384}2) If, on the other hand, hypothesis~I does not hold, we shall still succeed in constructing rationally on $K$ not one but a group of $m>1$ series $\bar{g}$ (or $\bar{\bar{g}}$), and so we shall get a surface $F^*$ with the same characters as $F$, represented $m$-fold on $F$ without a branch curve. On this $F^*$ the curves\Sic{252} $K^*$ corresponding to the $K$ each contain a definite series $\bar{g}$ (or $\bar{\bar{g}}$). Then (since hypothesis~I holds for $F^*$) we shall succeed in constructing on $F^*$ an elliptic curve $D^*$ that is an aliquot part of a parapluricanonical curve, to which there will correspond on $F$ the required elliptic curve $D$.

We have thus explained the general plan of the proof of our lemma II. Let us now work out the proof in detail, distinguishing the two cases that arise: $\pi$ even and $s=2$, and $\pi$ odd and $s$ one of its prime divisors (other than 2).

\Sec{sec.X.7}{7}{First case: the genus $\pi$ of the curves $K$ is even.}{First case: the genus π of the curves K is even}

Let us first recall that bisecting a linear series $g_{2n}^{2n-\pi}$ with $n>\pi$, on a curve of genus $\pi$, gives $2^{2\pi}$ series that are always distinct\Note{1}{s205L-1}{Cf., for example, \textsc{Enriques--Chisini}, \textit{Lezioni}, Book~V, Chapter~III, \S~35 (vol.~III, p.~394). Cf. also Book~VI, Chapter~III, \S~34 (vol.~IV, p.~199).}.

In particular, the double of the canonical series on a $K$, that is, the bicanonical series $g_{4\pi-4}^{3\pi-4}$, will give $2^{2\pi}$ halves. One is the canonical series $g=g_{2\pi-2}^{\pi-1}$, and the others are the $2^{2\pi}-1$ semibicanonical series $\bar{g}=g_{2\pi-2}^{\pi-2}$, distinct from $g$ and from one another, which we shall consider here. Since $K$, as it varies in its pencil, remains irreducible and never acquires a double point, these series $\bar{g}$ never coincide. They may, however, be interchanged as the curve $K$ goes around a loop in its (irrational) pencil, and in general we should suppose that what can be defined rationally on a $K$ is not \textit{one} series but a group of $m(\geq 1)$ distinct series $\bar{g}=g_{2\pi-2}^{\pi-2}$.

Here, as we announced, we shall introduce two simplifying hypotheses, which we shall later justify as far as the consequences we draw from them are concerned.

\emph{Hypothesis I.} -- That $m=1$, that is, that on each $K$ we can determine uniquely, and therefore \textit{rationally, a series} $\bar{g}$ that is semibicanonical (and not canonical).

\emph{Hypothesis II.} -- That in a series $\bar{g}$ assumed given rationally we can determine uniquely, and therefore \textit{rationally, a group} which, as $K$ varies on $F$, will give rise to a \Pg{385}curve $L$ cutting out on the $K$ semibicanonical groups of $\bar{g}$. This second hypothesis might seem obvious, since knowing the series $\bar{g}$ on $K$ generally lets us transform $K$ into a projectively defined $K_{2\pi-2}$ in the space $S_{\pi-2}$, on which the hyperplanes cut out the series $\bar{g}$. The series is thus given \textit{linearly}, so that a hyperplane of $S_{\pi-2}$ suffices to split off \textit{one} group. But it is not clear a priori that a series $\bar{g}=g^{\pi-2}$ given rationally on $K$ can be defined linearly in a unique way. For among the infinitely many curves $K_{2\pi-2}$ that are images of the series $\bar{g}$ and are projectively equivalent to one another, the choice of a particular $K_{2\pi-2}$, such as we can determine uniquely when we start from a group of $\bar{g}$ itself, will generally depend on some numerical irrationality that must be added to the field of rationality given by $K$ and $\bar{g}$, and these irrationalities will then, as $K$ varies, give rise to algebraic irrationalities\Note{1}{s205R-1}{To clarify the difficulty, consider a plane quartic $K_4$ defined as the envelope of an $\infty^1$ series of index 2 of quadritangent conics $K_2$. This gives a rational definition on $K_4$ of the $g_4^1$ of quadruples of points of contact, which, however, is not defined linearly by a definite $\infty^1$ linear system of conics with 4 base points. Abstractly, the $g_4^1$ can be regarded as a rational curve that can be represented on a line. But to determine the representation we must give a point of that rational curve, which requires adjoining a quadratic irrationality. (Noether's theorem, cf.~\textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~III, \S~32 (vol.~III, p.~341)).}. \NP{} On the basis of hypotheses~I and II, let us now construct on $F$ a curve $L$ that cuts out on each $K$ of our elliptic pencil a group of $2\pi-2$ points of the semibicanonical series $\bar{g}$ (assumed given). The adjoint curves $L'$ to $L$ will cut out on the $K$ groups of a semiquadricanonical series, $\bar{g}+g$, different from the bicanonical series, and will form a linear system $|L'|$ that can be taken as large as we like by adding, if necessary, a certain number of curves $K$. Now compare the linear system $|2L'|$ with $|2K''|$ (the double of the second adjoint to a $K$). Since the two systems cut out equivalent groups on each $K$, by the second criterion for equivalence, as made more precise by the lemma of \S~3, they must differ only by curves of the pencil $(K)$. But on this elliptic pencil the difference of two groups of elements (the first of them quite large) will be equivalent to a group of elements to be taken positively, so that we can write
\[ |2L'|=|2K''+K_1+K_2+\ldots.|. \]

Let us distinguish two cases that are possible a priori: the number of the $K_1\ K_2\,\ldots.$ is even, $2r$, or odd, $2r+1$.

\leavevmode \Pg{386}In the first case, by varying the group of curves $K_1\,K_2\,\Dots$ within the linear series $g_{2r}^{2r-1}$ that it determines in the elliptic pencil, we can make the group reduce to a group counted twice:
\[ \begin{aligned} &2K_1+2K_2+\Dots+2K_r\\ &(K_1=K_{r+1},\quad K_2=K_{r+2}\,\Dots). \end{aligned} \]

In the second case we can reduce the group to another of $r+1$ curves, $r$ of which are counted twice:
\[ 2K_1+2K_2+\Dots+2K_r+K_0. \]

We must therefore have
\[ |2L'-2K''-2(K_1\Sic{253}+\Dots+K_r)|=|K_0| \]
and so the characters ($\pi$ and $n=0$) of $K_0$ can be expressed in terms of those (genus $\varrho$ and degree $\nu$) of the virtual curve
\[ L'-K''-(K_1+\Dots+K_r) \]
whose double is equivalent to $K_0$.

We thus have
\[ \begin{aligned} n&=4\nu=0\\ \pi&=2\varrho+\nu-1=2\varrho-1 \end{aligned} \]
and consequently $\pi$ must be odd. Since we assumed $\pi$ even, the second case considered as possible cannot occur, and we have
\[ |2L'-2(K_1+\Dots+K_r)|=|2K''|. \]

Now the linear system $|2L'-2(K_1+\Dots+K_r)|$ admits two inequivalent halves:
\[ |L'-(K_1+\Dots+K_r)| \]
and
\[ |K''|. \]

The first system will therefore have the same characters, genus and degree, as the second, which are:
\[ 4\pi-4+\pi+1-1=5\pi-4 \]
and
\[ 2\cdot(4\pi-4)=8\pi-8. \]

Its dimension will thus be
\[ 3\pi-4, \]
which is the dimension of the complete series it cuts out on a $K$. Consequently, a group of $3\pi-4$ points of this series will belong to $\infty^1$ curves of the continuous system $\{L'-(K_1+\Dots+K_r)\}$ \Pg{387}made up of $\infty^1$ inequivalent linear systems, and at least one curve of this continuous system will break up into a $K$ and a residual curve $D$. The genus of $D$ turns out to be equal to that of $C=|K''-\bar K|$, that is, \textit{one}. And, as required, the elliptic curve $D$, of the same order as the parabicanonical $C$, is not equivalent to it (but semi-equivalent) and is therefore \textit{essentially distinct} from it: that is, it certainly contains some distinct (elliptic) component. \NP{} But we should discuss hypotheses~I and II on which the preceding deduction rests. Let us begin with

\Keepline{\textit{Discussion of hypothesis~II.}}

Hypothesis II, which holds for $\pi=2$\Note{1}{s206R-1}{In this case the series $\bar g$ reduces to a single pair, which is therefore given with $\bar g$.}, is no longer strictly true for higher values of the even number $\pi$ $(\pi=4,\,6\,\Dots)$. But if, in general, we cannot split off on $K$ \textit{one} group $G$ of $\bar g$ or of the semiquadricanonical\Sic{254} series $\bar g+g$ (obtained from $\bar g$, assumed given rationally), we shall nevertheless prove that we can determine a group made up of $i=\pi-1$ groups $G$ ($i$ odd). It belongs to a series, say $\bar{\bar g}=i\bar g$, which is not pluricanonical but is half the $2i$-canonical series. We shall then be able to construct on $F$ a curve $M$ that cuts out a group of the corresponding $\bar{\bar g}\Sic{255}$ on each $K$, and by doing with $|M|$ what we did with $|L|$, or rather $|L'|$, that is, by splitting off a certain number of curves $K$, we shall get an elliptic semipara-$2i$-canonical curve $D$ (essentially distinct from $iC$) whose double is para-equivalent to the bicanonical curve $C$ counted $i$ times.

So our argument based on hypothesis~II goes through with slight changes (with $\bar{\bar g}$ in place of $\bar g$ or $\bar g+g$) once we prove the assertion made above: that we can determine \textit{one} group made up of $i=\pi-1$ (an odd number) groups $G$ of $\bar g$ (and hence define $\bar{\bar g}$ linearly). To this end, consider in the space $S_{\pi-2}$ the family of all the mutually projectively equivalent curves $K_{2\pi-2}$ that are images of the semibicanonical series $\bar g=g_{2\pi-2}^{\pi-2}$ given on $K$. And let us try to construct in that space two quadrics $Q$ and $Q'$, or a pencil of quadrics, covariant (projectively) with $K_{2\pi-2}$. Then the common self-conjugate $i$-gon, with $i=\pi-1$, of $Q$ and $Q'$ will be determined as a covariant of the pencil, and its faces will cut out $\pi-1$ groups of $\bar g$ on $K_{2\pi-2}$.

The pencil of $Q$ and $Q'$ just mentioned is constructed uniquely, and hence rationally, starting from the $K$ on which $\bar g$ is given. This is clear at once when $K_{2\pi-2}$ does not lie on any quadric of $S_{\pi-2}$, because the minimal double series of $\bar g$, which is a bicanonical series \Pg{388}(complete or not) cut out on $K_{2\pi-2}$ by the quadrics of its space, is defined linearly on the corresponding bicanonical curve $K_{4\pi-4}$ in $S_{3\pi-4}$ (itself given linearly) by the hyperplanes of a linear system $\alpha$ determined by the curve $K_{4\pi-4}$. Thus a pencil of quadrics in $S_{\pi-2}$ is determined rationally as a function of $\bar g$ by a pencil of hyperplanes in $S_{3\pi-4}$ chosen from $\alpha$ by requiring it to pass through a suitable group of points in $S_{3\pi-4}$ fixed independently of $K_{4\pi-4}$: that is, by a series $g_{4\pi-4}^1$ contained in the bicanonical series $g_{4\pi-4}^{3\pi-4}$ (more precisely, in the minimal double series of $\bar g$). \NP{} But if $K_{2\pi-2}$ lies on $\infty^r$ quadrics of $S_{\pi-2}$ ($r\geq1$), the preceding argument breaks down, because to a group of the minimal double series of $\bar g$, defined as the section of $K_{4\pi-4}$ by a hyperplane of $\alpha$, there no longer corresponds one quadric of $S_{\pi-2}$ but an $\infty^{r+1}$ linear system of quadrics. Likewise, to an $\infty^t$ linear system of hyperplanes of $S_{3\pi-4}$ chosen from $\alpha$ there corresponds an $\infty^{r+t+1}$ linear system of quadrics of $S_{\pi-2}$ cutting out on $K_{2\pi-2}\Sic{256}$ a series of smaller dimension $g_{4\pi-4}^t$. Nevertheless, by setting
\[ t=3\pi-4-2=3\pi-6 \]
we shall have in $S_{\pi-2}$ a linear system $|Q|$ of quadrics of dimension two less than that of the full system. Now there is a harmonic family of envelope quadrics associated\Note{1}{s207L-1}{Given in a linear space of any dimension a point quadric $a_x^2=0$ and an envelope quadric $\alpha_u^2\Sic{257}=0$, there is (according to \textsc{Battaglini} and \textsc{Rosanes}) a simultaneous linear invariant of the two, the \textit{harmonizant} $a_\alpha^2$, whose vanishing defines the relation of harmony between a point quadric and the associated linear system of envelope quadrics. Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}. Book~III, Chapter~I, \S~9 (vol.~I, p.~61).} with $|Q|$, which defines a conjugate $i$-gon ($i=\pi-1$) and hence a group of $i$ groups of $\bar g$. \Qed{Q.E.D.}

\Keepline{\textit{Discussion of hypothesis~I.}}

Having justified hypothesis~II (at least in the sense that if it does not hold for the series $\bar g$, it will hold for $\bar{\bar g}$), let us now see how hypothesis~I, too, can be justified in a qualified sense: if it does not hold for our surface $F$, it will hold for an $F^*$ with the same characters, represented on $F$ taken $m$ $(>1)$ times, without a branch curve. We can then construct on $F^*$ an elliptic curve $D^*$ to which there corresponds on $F$ a semiparapluricanonical $D$.

Suppose that on each $K$ of $F$ we can cut out uniquely not \textit{one} semibicanonical series $\bar g$ but a group of $m$ $(>1)$ such series $\bar g$, which may be interchanged as $K$ goes around a loop in the \Pg{389}pencil $(K)$. And for simplicity suppose $\pi>2$ and therefore $\pi\geq4$, and accept hypothesis~II for each of these $\bar g$: that a linear image of it can be constructed as a rational function of it, that is, that we can define \textit{one} curve $K_{2\pi-2}\Sic{258}$ in $S_{\pi-2}$, chosen from the infinitely many corresponding projectively equivalent curves. \NP{} The $\infty^1$ algebraic variety whose elements are our series $\bar g\Sic{259}$ on the $K$ (associated with the $K$ themselves) may be regarded abstractly as a series $\infty^1\Sigma$ of spaces $S_{\pi-2}$, contained in a space $S_R$ of higher dimension. Since no two of the $m$ series $\bar g$ on a $K$ ever coincide, this series, $\Sigma$, contains an elliptic involution $\gamma_m^1$ of spaces with no double elements, and so is itself elliptic. \NP{} Now in each space $S_{\pi-2}$ of $\Sigma$ we can (by hypothesis) construct \textit{one} curve $K^*=K_{2\pi-2}$, the image of the corresponding $\bar g$ chosen on the relevant $K$. The locus of the curves $K^*$ (birationally identical to the $K$) will be a surface $F^*$, represented $m$-fold on $F$ (without a branch curve), in such a way that to each $K$ of $F$ there corresponds on $F^*$ a group of $m$ curves $K^*$, always distinct from one another. On $F^*$ the curves $K^*$, birationally identical to the $K$, form \textit{an elliptic pencil} $(K^*)$.

It is easy to see that the surface $F^*$, like $F$, has arithmetic genus $p_a=-1$ and linear genus $p^{(1)}=1$, in agreement with the formula for the Zeuthen--Segre invariant of $F^*$ in terms of the elliptic pencil of the $K$, which have no double points.

With this in place, we can say of $F^*$ what we said of $F$ under hypothesis~I, since on $F^*$, for each curve $K^*$ (of genus $\pi$), \textit{one} semibicanonical series $\bar g$ is given, defined rationally and linearly by the hyperplanes of $S_R$. It follows that $F^*$ contains an elliptic semiparabicanonical curve $D^*$, to which there corresponds on $F$ a curve $D$ that is likewise elliptic and semipara-$2m$-canonical.

\textit{Remark.} -- In the preceding argument we excluded the hypothesis $\pi=2$, though the argument could be repeated in that case with some changes. But for this case it is enough to point out that, if the $K$ have genus $\pi=2$, on each of them there is a determined group of the 6 double points of the $g_2^1$, always distinct from one another, which, as $K$ varies, will trace out a semiparasexticanonical elliptic curve.

\Sec{sec.X.8}{8}{Second case: the genus $\pi$ of the curves $K$ is odd.}{Second case: the genus π of the curves K is odd}

We shall denote by $s$ an (odd) prime divisor of $\pi$, and consider on any $K$ one of the non-special series $\bar g = g_{2\pi-2}^{\pi-2}$ obtained by dividing the $s$-canonical series by $s$. Let us introduce, for the time being, two simplifying hypotheses analogous to I and II of the preceding section.

\leavevmode \Pg{390}\textit{Hypothesis I}: That on the variable $K$ of the pencil $(K)$ we can determine a series $\bar g$ uniquely, that is, rationally.

\textit{Hypothesis II}: That, given a $\bar g$ rationally on each $K$, we can determine rationally \textit{one} group, which will thus be defined uniquely as $K$ varies in $(K)$. In other words, $\bar g$, given rationally, can be defined linearly (giving rise to \textit{one} $K_{2\pi-2}$ in $S_{\pi-2}\Sic{260}$). \NP{} Under these hypotheses we can construct on $F$ a curve $L$ that cuts out a group of $\bar g$ on each $K$; and $|L|$, which is defined up to summands equal to $K$, will be a linear system as large as we like. \NP{} Let $|L'|$ denote the linear system of order $4\pi-4$ adjoint to $|L|$, and $|K''|$ the second adjoint to a $K$, which is of the same order.

Let us compare the two systems $|sL'|$ and $|sK''|$ by the usual criterion for equivalence. They will differ by a certain number of curves of the pencil $(K)$ to be added to the smaller system $|sK''|$. Indeed, we may assume that the curve to be added to this smaller system is made up of a certain number of curves counted $s$ times
\[ sK_1,\quad sK_2,\quad \Dots\quad sK_r \]
and possibly also a curve $tK_0$, counted $t$ times, of that pencil, where $t<s$:
\[ |sL'|=|sK''+s(K_1+\Dots+K_r)+tK_0|. \]

But we can prove that
\[ t=0, \]
because the virtual curve
\[ \left(\frac{t}{s}K_0\right)=|L'-K''-(K_1+\Dots+K_r)| \]
would have to have integer genus $\varrho$, whereas the genus of $tK_0$ (of degree 0) is given by
\[ t\pi-t+1=s\varrho-s+1, \]
so that
\[ t(\pi-1)=s(\varrho-1). \]
This relation cannot hold with $\varrho$ an integer, since $s$ (a prime divisor of $\pi$) is relatively prime to $\pi-1$ and to $t$.

We therefore have
\[ |sL'|=|sK''+s(K_1+\Dots+K_r)| \] and
\[ |sL'-s(K_1+\Dots+K_r)|=|sK''|. \]

\leavevmode \Pg{391}Thus
\[ |L'-(K_1+\Dots+K_r)|\quad \text{and}\quad |K''| \]
will have the same characters (degree $8\pi-8$ and genus $5\pi-4$) and hence the same virtual dimension $3\pi-4$, which is the dimension of the series they cut out on a $K$. It follows that in the continuous system $\infty^{3\pi-3}\{L'-(K_1+\Dots+K_r)\}$ there is a curve that breaks up into a $K$ and a residual curve $D$, which (like the parabicanonical $C = |K''-\bar K|$) will be elliptic, of order $4\pi-4$. And the $sD$, like the $sC$, will be a para-$2s$-canonical curve, the two curves cutting out equivalent ($2s$-canonical) groups on the $K$. \NP{} If hypotheses~II and I do not hold, the preceding argument can still be repeated with some changes.

\textit{If hypothesis~II does not hold}, that is, if we cannot determine uniquely a group of the non-special series $\bar g=g_{2\pi-2}^{\pi-2}$, an $s$th part of the $s$-canonical series, which under hypothesis~I is assumed given rationally, then in place of the non-special series $\bar g$, an $s$th part of the $s$-canonical series, we should consider on $K$ the series
\[ \bar{\bar g}=(2\pi-2)\bar g-(\pi-2)g. \]
We define a group of it rationally by taking the sum of the groups $\bar G_{2\pi-2}$ of $\bar g$ that have a point of a (canonical) group $G_{2\pi-2}$ of $g$ as a $(\pi-2)$-fold point, and then splitting off the $G_{2\pi-2}$ counted $\pi-2$ times. It is essential to note that $\bar{\bar g}$, whose $s$-fold multiple is an $s\pi$-canonical series, is not a $\pi$-canonical series, because otherwise, from the relations
\[ (2\pi-2)\bar g-(\pi-2)g=\pi g, \]
that is,
\[ (2\pi-2)\bar g=(2\pi-2)g, \]
and
\[ s\bar g=sg, \]
since $2\pi-2$ and $s$ are relatively prime, we would get\NoteText{1}{s208R-1}{It suffices to solve the indeterminate equation $(2\pi-2)x-sy=1$; we shall then deduce
\[ [(2\pi-2)x-sy]\bar g=[(2\pi-2)x-sy]g. \]}
\[ \bar g=g\NoteMark{1}{s208R-1}. \]

Now, in place of $|L|$ or rather $|L'|$, we shall construct a sufficiently large linear system $|M|$ that cuts out the series $\bar{\bar g}$ on each $K$ (constructed as a function of $\bar g$, which is assumed given rationally). Let us compare $|sM|$ with the linear system $|sK^\pi|$, a multiple of $|K^\pi|$, \Pg{392}the $\pi$th adjoint to a $K$. Denoting particular curves of the pencil $(K)$ by $K_0,\,K_1\,\Dots\,K_r$, we shall have
\[ |sM|=|sK^\pi+s(K_1+\Dots+K_r)+tK_0|, \]
where $t=0$, and therefore
\[ |sM|=|sK^\pi+s(K_1+\Dots+K_r)|. \]

It follows that the linear system
\[ |M-(K_1+\Dots+K_r)| \]
has the same characters---degree, genus, and virtual dimension---as $|K^\pi|$ and hence belongs to a continuous system whose dimension exceeds that of the series $\bar{\bar g}$ by 1. So in this continuous system there will be a curve that breaks up into a $K$ and a residual elliptic curve $D$, of order $\pi(2\pi-2)$, whose multiple by $s$ will form a para-$s\pi$-canonical curve.

Finally, let us discuss what can be done if, for the surface, \textit{\Lang{italian}{hypothesis~I does not hold}}. This means that on a variable curve $K$ we cannot determine rationally \textit{\Lang{italian}{one non-special series}} $\bar g$ among those whose $s$-fold multiple is the $s$-canonical series, but only a group of $m$ $(>1)$ series $\bar g$ that can be interchanged as $K$ goes around a loop in the pencil $(K)$. As we saw in the first case~($\pi$ even and $s=2$), we should then pass from the surface $F$ to an $F^*$ with the same characters, represented $m$-fold on $F$ without a branch curve, for which hypothesis~I\Sic{263} holds. We shall then construct on $F^*$ an elliptic curve $D^*$ of a certain order $(2\pi-2)$, or more generally $\pi(2\pi-2)$, to which there will correspond on $F$ a $D$, of order $m\pi(2\pi-2)$, likewise elliptic. And the $D$, an $s$th part of a para-$sm\pi$-canonical curve, will certainly contain some component distinct from those of a para-$m\pi$-canonical $C$ constructed on $F$ as in \S~5.

\Sec{sec.X.9}{9}{Lemma~III.}{Lemma~III}

\textit{On a surface $F$, of genera $p_g=0$ and $p_a=-1$, with an elliptic pencil of curves of genus $\pi>1$, let there be a curve $E$ that cuts out on the $K$ groups of points equivalent to those cut out by a para-$i$-canonical curve $C$. If, apart from any components it may have in common with $C$, $E$ has no points in common with $C$, then like $C$ it is an elliptic para-$i$-canonical curve.}

Let us compare $E$ and $C$ by the second criterion for equivalence (as made more precise here by the lemma of \S~3): they will be \Pg{393}equivalent curves up to the difference $K_1-K_2$ of two curves of the pencil $(K)$:
\[ |E|=|C+K_1-K_2|. \]

So $E$ will have the same genus \textit{one} and the same degree \textit{zero} as $C$ and, like it, will be a para-$i$-canonical curve.

\Sec{sec.X.10}{10}{Conclusion: the surfaces $F$ also have a linear pencil of elliptic curves.}{Conclusion: the surfaces F also have a linear pencil of elliptic curves}

Lemmas~I, II, and III, established in the preceding sections, now lead us to a theorem that concludes the analysis of our surfaces $F$.

\textit{Surfaces $F$, of genus $p_g=0$ and $p_a=-1$, that have an elliptic pencil of curves $K$ of genus $\pi>1$ also have a linear pencil of elliptic curves with no base points.}

Indeed, construct on $F$ (lemma II) two para-$i$-canonical elliptic curves $C$ and $D$, cutting out on the $K$ equivalent groups of $n=i(2\pi-2)$ points. On each $K$, these curves determine a linear series $g_n^1$, which will have a certain number
\[ m\leq2n+2\pi-2 \]
of groups $G_n$ with a double point, apart from those that may be absorbed by the groups cut out by $C$ and $D$. The locus of these groups $G_n$ is a curve $E$ that has (with respect to the $K$) the same order $mn$ as $mC$ and $mD$, and cuts out on the $K$ groups equivalent to the sections of those curves. Moreover, as $K$ varies in the pencil $(K)$, a group $G_n$ can never coincide with the group cut out by $C$, since this would imply the existence of double points in the elliptic involution cut out by the $K$ on an elliptic component of $C$. So the curve $E$ has zero intersections with $mC$, and consequently it too is a para-$mi$-canonical curve, like $mC$ and $mD$.

With this in place, let us represent $F$ on an $n$-fold elliptic ruled surface, $\Phi$, so that the $K$ correspond to its generators, each of which represents the $g_n^1$ defined, as above, by the sections of $C$ and $D$. We can realize $\Phi$ as a ruled surface in some space $S_r$ with two minimal directrices corresponding to $C$ and $D$, lying in complementary spaces $\gamma_1$ and $\gamma_2$ of $s$ and $r-s-1$ dimensions. For example, we can represent $\Phi$ on a cone whose vertex corresponds to $C$ and of which $D$ is a hyperplane section. And on $\Phi$ we shall have an elliptic curve $E$ with no points in common with $\gamma_1$ and $\gamma_2$. Now the $\infty^1$ homographies of $S_r$ whose spaces of fixed points are $\gamma_1$ and $\gamma_2$ will transform the image of $E$ into a rational $\infty^1$ system of elliptic curves of degree 0, and hence into a linear pencil of elliptic curves with no base points. \Pg{394}To this pencil of the $n$-fold $\Phi$ there will likewise correspond on $F$ a linear pencil of elliptic curves $C$ with no base points, whose existence is thus proved. \Qed{Q.E.D.}

The $C$ may be reducible. In any case their \textit{irreducible} variable components will form \textit{a linear pencil, which we again denote by} $|C|$.

Let us add that computing the Zeuthen--Segre invariant for this irreducible linear pencil $|C|$ gives
\[ \delta-4=12p_a-p^{(1)}+9=-4, \]
and hence $\delta=0$. This means that the elliptic curves $C$, which never acquire a double point as they vary in $|C|$, all have the same modulus, that is, they are birationally identical.

\Sec{sec.X.11}{11}{Surfaces of genera $p_g=0$ and $p_a=-1$ with an elliptic pencil of curves of genus $\pi=1$.}{Surfaces of genera p\textunderscore{}g=0 and p\textunderscore{}a=-1 with an elliptic pencil of curves of genus π=1}

The theorem asserting the existence of a linear pencil of elliptic curves on surfaces with $p_g=0$ and $p_a=-1$ that have an elliptic pencil of curves $K$ of genus $\pi>1$ now extends to surfaces $F$ with the same characters ($p_g=0,\ p_a=-1$ and $p^{(1)}=1$) that have an elliptic pencil of curves $K$ of genus $\pi=1$.

It helps to start by noting that since the Zeuthen--Segre invariant is
\[ \Delta-4=12p_a-p^{(1)}+9=-4 \]
we must have
\[ \Delta=0, \]
and therefore the elliptic $K$, which never acquire a double point as they vary in $(K)$, are birationally identical to one another.

Let us transform $F$, on which the $K$ are realized projectively as curves of order $m$, into a surface in a suitable hyperspace, which we shall again call $F$, so that the $K$ become elliptic normal curves $K_m$ of the same order $m$, each lying in a space $S_{m-1}$. Each $K$ of the original $F$ will in general be a projection of the corresponding $K_m$. Now two $K_m$, elliptic normal curves of the same modulus, will be projectively equivalent in a certain number $n$ of different ways. In fact, $n=2m^2$ if the curves have general modulus, and $n=4m^2$ if they are harmonic or $n=6m^2$ if they are equianharmonic. Thus the set $\Gamma_n$ of $n$ homographies in hyperspace between the two $K_m$ is defined rationally. If we keep one of the two $K_m$ fixed, together with a point $P$ on it, we thus define a curve $C$ that passes through $P$ and meets the other $K_m$, \Pg{395}which varies, in the $n$ points corresponding to $P$ under the $n$ homographies of $\Gamma_n$.

At first sight it seems that, since the $K_m$ are identical to one another, the homographies in question always remain distinct and make $n$ points, likewise distinct, correspond to a point $P$ fixed as above. Thus the curve $C$, containing an elliptic involution $\gamma_n^1$ with no double points, would at once turn out to be elliptic, and as $P$ varies it would give us a linear pencil $|C|$ of elliptic curves, directrices of the elliptic pencil.

These curves may be reducible. In that case we shall again denote by $C$ their irreducible components, which are still elliptic curves with no points in common, and again denote by $n$ the number of their intersections with the $K=K_m$. Thus on the surface of irregularity $p_g-p_a=1$, with the elliptic pencil of elliptic curves $(K)$, we shall have another pencil $|C|$ of elliptic curves that are directrices of the $K$, a pencil that is necessarily rational\Note{1}{s210R-1}{Cf.~Chapter~IX, \S~11.}.

But an objection can be raised to the argument that the $C$ have genus one, and the objection can be met only by a closer examination that takes into account that we are dealing with surfaces of genus $p_a=-1$. Indeed, we cannot rule out a priori that the homographies between two variable $K_m$ may degenerate. So, for example, if we suppose $m\Sic{264}=6$, we may have a pencil of normal sextics $K_6$ in $S_5$ that includes sextics degenerating into doubled plane cubics $K_3^2$. Then between a generic $K_6$ and the $K_3$ there will no longer be 36, but 18 degenerate homographies, giving just as many $[1,\,2]$ correspondences between the two curves. \NP{} Nor can we rule out a priori that among the $K_m$ of an elliptic pencil, which in general are projectively equivalent to one another, there are curves with a cusp or curves that break up into several simple or multiple parts. But this cannot occur on our surface of genus $p_a=-1$ (and $p^{(1)}=1$), where we saw that the number of the $K_m$ with a double point must be
\[ \Delta=13+12p_a-p^{(1)}=0. \]

Since $p_a=-1$, all that remains is to rule out the exceptional case in which the pencil $(K_m)$ contains multiple elliptic curves, which have valence zero in the count of $\Delta$ for the Zeuthen--Segre invariant (cf.~\S~3).

For this purpose, note that in terms of the two pencils $(K)$ and $|C|$ we can represent our surface $F$ on an $n$-fold cubic cylinder, $\Phi$, where the $C$ correspond to plane sections $c$ normal to $\Phi$ and the $K$ to its generating lines. There will be on $\Phi$ a branch curve made up of a certain number of plane sections \Pg{396}$c$ corresponding to multiple curves $C=sC_s$ and (possibly) also of a certain number of generators $k$, corresponding to $K$ that degenerate into multiple elliptic curves $K=rK_r$. If $p_a=-1$, so that (for the $K$) $\Delta=0$, the multiple cylinder $\Phi$ gives a representation of an $F$, which we may assume has no singularities, on which a $C_s$ and a $K_r$ meet in $\frac{n}{rs}$ points (simple points of the surface) corresponding to the point $A=ck$ of $\Phi$. Indeed, if any one, $A'$, of those points of intersection of $C_s$ and $K_r$ were double or multiple on $F$, the degenerate limit of a $K$ would not be (as we assumed) $rK_r$, but $rK_r$ with the neighborhood of $A'$ added, so (\S~3) we would have $\Delta>0$. But now we prove, on the contrary, that if a point of the surface $F$ corresponds to the point $A$ of the $n$-fold cylinder $\Phi$, it must be a singular (double or multiple) point of $F$, so the hypothesis of a $K$ degenerating into $rK_r$ is reduced to a contradiction. Indeed, consider a plane $\bar{\alpha}$ oblique to the generators of $\Phi$ and passing through $A$, and a variable plane $\alpha$ that does not pass through $A$ but tends to $\bar{\alpha}$. The section of $\Phi$ by the plane $\alpha$ is a multiple curve $l$, $n$-fold, on which there are two branch points $A_1$ and $A_2$, the intersections with $c$ and $k$. On the Riemann surface of the multiple $l$, trace a closed path $\gamma\Sic{265}$ that goes around $A_1$ and $A_2$ and can be taken as the sum of two elementary loops around $A_1$ and $A_2$. To the first loop there corresponds a permutation of the branches equivalent to a product of
\[ (s-1)\frac{n}{s} \]
transpositions, and to the second a permutation equivalent to
\[ (r-1)\frac{n}{r} \]
transpositions. Thus to the closed path $\gamma$, which in the limit---as $\alpha\to\bar{\alpha}$---becomes a loop around $A$, there corresponds a permutation made up of at least $n$ transpositions: this means that the curve $L$ corresponding to $l$ cannot have simple points corresponding to $A$, since in the most unfavorable case this curve would give rise to a branch of order $n$, to which would correspond, on the $n$-sheeted Riemann surface of $l$, a permutation of the branches made up of $n-1$ transpositions!

We therefore conclude:

\textit{Surfaces $F$ of genera $p_g=0$ and $p_a=-1$ that have an elliptic pencil of elliptic curves $K$ also have a linear pencil of elliptic curves $C$ that are directrices of the $K$.}

\textit{Note.} -- In the preceding argument we used the fruitful conception of curve singularities set out by \textsc{O. Chisini} \Pg{397}in the memoir ``\Lang{italian}{Le singolarità di un ramo superlineare di curva piana definite mediante un prodotto di sostituzioni}''\Note{1}{s211R-1}{Atti del R. Istituto Veneto di Scienze, Lettere ed Arti, vol.~LXXX\Sic{266}, second part, 1921. This memoir, published after the second volume of the \textit{Lezioni} of \textsc{Enriques--Chisini}, makes a further important contribution to the theory developed there.}.

We should point out explicitly that if we drop the hypothesis $p_a=-1$, there do in fact exist surfaces having an elliptic pencil of elliptic curves $K$ to which reducible curves belong: we mean surfaces $F$ for which $p_a\geq0$ and $p_g=p_a+1$, containing a linear pencil of curves $C$ that are directrices of $(K)$ and have genus $\pi>1$. If we give the name \textit{elliptic} (for a reason to be explained later) to the surfaces with $p_g=0$ and $p_a=-1$ studied in the preceding sections, these new $F$, which have some striking analogies with them, may be called \textit{paraelliptic}. The chief analogy is that on paraelliptic surfaces, as on elliptic surfaces with $p_a=-1$, there are \textit{two pencils of birationally identical curves}: \textit{an elliptic pencil} of elliptic curves $(K)$ and \textit{a linear pencil} of curves, which here are not elliptic but have genus $\pi>1$. But while elliptic surfaces admit---as we shall see---an $\infty^1$ group of birational transformations into themselves, this property does not hold for paraelliptic surfaces.

We shall content ourselves here with giving two examples of paraelliptic surfaces constructed from a multiple cubic cylinder $f(xy)=0$:
\[ \begin{aligned} &u^2=(z-a)(z-b)(z-c)(z-d)\,\psi(xy)\\ &\qquad f(xy)=0\quad(p_a=2,\quad p_g=3\Sic{267}) \end{aligned}. \tag*{1)} \]
Here $\psi=0$ represents a quadric cylinder parallel to $f$, which meets $f=0$ in 6 branch generators, to be added to the 4 branch cubics
\[ z=a,\quad z=b,\quad z=c,\quad z=d; \]
\[ \begin{aligned} &u^3=(z-a)(z-b)(z-c)\,\psi(xy)\\ &f(xy)=0\quad(p_a=0,\quad p_g=1) \end{aligned}. \tag*{2)} \]
Here $\psi=0$ denotes a cubic cylinder that has three-point contact with $f$ along three generators, touches it along another generator $k$, and also meets it in a generator $k'$. The branch curve of the triple cylinder $f$ therefore consists of the three cubics
\[ z=a,\quad z=b,\quad z=c \]
and the two generators
\[ k\qquad\text{and}\qquad k'. \]
Finally, we point out to young researchers this interesting subject \Pg{398}of study: \textit{to determine and classify all paraelliptic surfaces}. We refer them to the Notes on pp.~123 and 134 of the ``Lezioni'' of \textsc{Enriques--Campedelli} in the Rendiconti del Seminario Matematico della R. Università di Roma (1934), from which the reader may pick up some useful observations and suggestions.

\Sec{sec.X.12}{12}{Elliptic surfaces.}{Elliptic surfaces}

Let us summarize the results obtained in the preceding sections: \textit{Every irregular surface $F$ of genus $p_g=0$ that does not belong to the family of ruled surfaces} (rational or otherwise) \textit{has arithmetic genus $p_a=-1$ and contains an elliptic pencil $(K)$ of curves of genus $\pi\geq1$, and a linear pencil of elliptic curves $|C|$}. It can therefore be represented on a \textit{cubic cylinder $\Phi$ taken $n=CK$ times}, with a branch curve made up of plane sections normal to $\Phi$.

Conversely, an \textit{$n$-fold cubic cylinder $\Phi$}, with branch curve made up of normal plane sections (chosen so as to meet the conditions for the existence of an irreducible surface $F$), does \textit{not} represent \textit{a surface of genus $p_g=0$ in every case}, because the images of the plane sections of $\Phi$ may be reducible elliptic curves whose components form a non-linear pencil $(C)$ \textit{of genus $\varrho\geq1$}.

Here we see that our surfaces with $p_g=0$ and $p_a=-1$ that are not birationally equivalent to ruled surfaces belong to a \textit{more general family of surfaces $F$}, with $p_a=-1$, that have an \textit{elliptic pencil of curves $K$} of genus $\pi\geq1$ and a \textit{pencil of genus $\varrho\geq0$ of elliptic curves $C$}. For these $F$, \textit{the geometric genus will be $p_g=\varrho$}.

Indeed, since $p_a=-1$, the existence of the two pencils $(C)$ and $(K)$ characterizing these more general $F$ implies that the irregularity of $F$ is
\[ q\geq\varrho+1 \]
and hence
\[ p_g\geq\varrho. \]
On the other hand, the canonical curves of $F$, made up of curves $C$, must cut out on each $K$ groups of the $g_{2\pi-2}^{\pi-1}$ composed with the involution of genus $\varrho$, which is cut out by $(C)$ and has no double points\Note{1}{s212L-1}{Painlevé--Castelnuovo theorem. Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}. Book~V, Chapter~I, \S~9 (vol.~III, p.~72).}. They must therefore belong to the canonical series $g_{2\varrho-2}^{\varrho-1}$ within the pencil $(C)$. It follows, then, that
\[ p_g\leq\varrho \]
and therefore
\[ p_g=\varrho. \] \Qed{Q.E.D.}

\leavevmode \Pg{399}The more general surfaces $F$, characterized---as we said above---by having arithmetic genus $p_a=-1$ and by having two pencils $(K)$ and $(C)$ of irreducible curves, namely

1) an elliptic pencil of curves $K$ of a certain genus $\pi\geq0$ (so that $p_a=-1$ implies $\Delta=0$);

2) and a pencil of genus $p_g$ of elliptic curves $C$, the two pencils meeting in $n=CK\geq1$ points, will be called \textit{elliptic surfaces}: more precisely, those with $\pi\geq1$, which are not birationally equivalent to ruled surfaces, will be called \textit{proper}, and those with $\pi=0$, which reduce to ruled surfaces of genus 1, \textit{improper}.

The name ``elliptic'' comes from a parametric representation of these surfaces, related to the group $\infty^1$ of their transformations into themselves that we discuss below, and indicated by \textsc{P. Painlevé}\Note{1}{s212R-1}{\textsc{P. Painlevé}, \textit{\Lang{french}{Leçons sur la théorie analytique des équations différentielles}}. (Paris, Hermann, 1897).}.

It is in connection with this parametric representation that the number $n=CK$ is called the \textit{determinant} of the surface.

The parametric representation just mentioned translates into the following geometric property: \textit{Every elliptic surface $F$ admits an elliptic group $\infty^1$ of birational transformations into itself, whose trajectories are the curves of the pencil $(C)$.}

We prove the theorem by showing that there is a birational transformation of $F$---leaving every curve $C$ invariant---under which two arbitrarily chosen points $P_o$ and $P'_o$ on one of these curves, $C_o$, correspond. \NP{} Indeed, take another curve $C$ of the same pencil $(C)$ and choose a point $P$ on it. If the $C$, all birationally identical, are elliptic curves of general modulus, there are---as is well known---\textit{two} transformations from $C_o$ to $C$ that send $P_o$ to $P$\Note{2}{s212R-2}{Cf., for example, \textsc{Enriques--Chisini}, \textit{Lezioni}. Book~V, Chapter~III, \S~27 (vol.~III, p.~262).}; and only one\Note{3}{s212R-3}{Cf.~\textsc{Enriques--Chisini}, loc. cit., Chapter~IV, \S~39 (vol.~III, p.~446).} of these transformations (rationally determined) matches up the groups cut out by the curves $K$, which on each curve form an elliptic involution $\gamma_n^1$. Thus, given the transformation of the first kind $(P_oP'_o)$ on $C_o$, we also determine rationally from it \textit{one} transformation of the first kind of $C$, under which a point $P$ corresponds to a point $P'$, so that $(PP')$ reduces to $(P_oP'_o)$ when $C$ reduces to $C_o$. \NP{} The proof extends without difficulty to the cases in which the $C$ are harmonic or equianharmonic elliptic curves.

\leavevmode \Pg{400}It is also useful to observe that the property established for elliptic surfaces is characteristic:

\textit{Every surface $F$ that admits an $\infty^1$ elliptic group $\Gamma$ of birational transformations into itself is an elliptic surface, of arithmetic genus $p_a=-1$, proper or improper, with an elliptic pencil of curves $K$ of genus $\pi(\geq0)$ and a pencil of genus $p_g$ of elliptic curves $C$.}

Indeed, $F$ must first of all have a pencil $(C)$, of a certain genus $\varrho\geq0$, formed by the trajectories of the group $\Gamma$, which will be elliptic curves identical to the group $\Gamma$ itself. But secondly, we will construct an elliptic pencil $(K)$ on $F$ as follows: take an (irreducible) curve $L$ on $F$ and the elliptic series $\infty^1$ $\{L\}$ formed by its transforms under the transformations of the group $\Gamma$; the curves $L$ in this series will certainly be inequivalent, since on a $C$\Sic{270} they must cut out inequivalent groups of points that correspond under a transformation of the first kind. Yet among the groups of curves $L$ passing through a variable point $P$ on $F$, there will be $\infty^1$ that are equivalent to one another: this means that on $F$ there is an elliptic pencil of curves on which the $L$ of the series $\{L\}$ cut out equivalent groups. (Cf.~Chapter~IX, \S~11.)

Once we have constructed the two pencils $(C)$ and $(K)$ on $F$ in this way, we can easily find the characters of the surface. First, the calculation of the Zeuthen--Segre invariant for $(K)$ gives us
\[ \Delta=13+12p_a\Sic{271}-p^{(1)}\geq0, \]
and hence
\[ p_a\geq-1\qquad\qquad(p^{(1)}\geq1). \]

On the other hand, the presence of an elliptic pencil $(K)$ and a pencil $(C)$ of genus $\varrho$ implies (that on $F$ there is a series of $\infty^{\varrho+1}$ inequivalent curves, and therefore) that
\[ \begin{aligned} &p_g-p_a\geq\varrho+1\\ &p_g\geq\varrho. \end{aligned} \]

Finally, an argument already used above shows that the canonical curves of $F$---which for $\varrho>0$ are made up of $2\varrho-2$ curves $C$---must give, in the pencil $(C)$, a series contained in the canonical series $g_{2\varrho-2}^{\varrho-1}$; comparing the two gives
\[ p_g=\varrho,\qquad p_a=-1. \] \Qed{Q.E.D.}

\textit{Remark.} -- From what we have said it follows that on an elliptic surface $F$ of determinant $n>1$ there is an \textit{involution, $I_n$, formed by the groups of $n$ points common to the $C$ and $K$, which is \Pg{401}generated by an abelian group $\Gamma_n$ of birational transformations} (commuting), namely the transformations of the group $\Gamma$ of the surface that leave the $C$ and the $K$ fixed. If we take the groups of points of $I_n$ as elements (points) of a new surface $f$, we get an elliptic surface of determinant 1, on which $F$ has an $n$-fold representation; when $p_g=0$, this improper elliptic surface reduces to an elliptic ruled surface, and, if we like, to a cubic cylinder $f(xy)=0$.

Here it is useful to point out that \textit{elliptic surfaces $f$ of determinant 1} are defined in general as representing the \textit{variety $\infty^2$ of pairs of points, one on an elliptic curve $C$ and the other on a curve $K$ of genus $\pi$ $(\geq0)$.}

Starting from these surfaces, we will be able to construct the elliptic surfaces of determinant $n>1$ by introducing algebraic irrationalities suited to resolving the abelian group $\Gamma_n$. For this purpose we can say in advance that we will need \textit{only one radical} or \textit{two unnested radicals}, according as the group $\Gamma_n$ is \textit{cyclic or abelian with a basis of two}. For $\Gamma_n$, which is a finite group of transformations of an elliptic curve $C$ into itself, cannot have a basis of size $>2$\Note{1}{s213R-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}. Book~V, Chapter~III, \S~28 (vol.~III, p.~271) and Chapter~IV, \S~39 (vol.~III, pp.~446--451).}. In the next section, restricting ourselves to the particular hypothesis $p_g=0$, and then more specifically still in \S~16, we explain what this construction means; it serves to establish the \textit{existence} of elliptic surfaces and the conditions for their existence.

\Sec{sec.X.13}{13}{Construction of the elliptic surfaces of genus $p_g=0$.}{Construction of the elliptic surfaces of genus p\textunderscore{}g=0}

To construct the (proper) elliptic surfaces $F$ of genus $p_g=0$ with any determinant $n>1$, we start from the cubic cylinder $f(xy)=0$, which---as we have said---realizes the (improper) elliptic surface of genus $p_g=0$ and determinant 1.

By means of the two pencils of irreducible curves $|C|$ and $(K)$ that characterize it, the surface $F$ can be represented on an $n$-fold cylinder $f$, with branch curve made up of a certain number of normal plane sections $c$, so that the $K$ have as their images the generators $k$ of the cylinder, and the $C$ (trajectories of the group $\infty^1$ of transformations of $F$) correspond to the normal plane sections $c$ of the same cylinder. The branch curve of the $n$-fold cylinder will consist of a certain number of curves $c$, to which multiple curves of the form $C=sC_s$ correspond.

\leavevmode \Pg{402}Thus the representation of the elliptic surface $F$ on the $n$-fold cylinder $f$ must satisfy the following conditions:

1) the curve $K$ defined by an $n$-fold $k$ must be irreducible and contain an involution $g_n$ of the cyclic type or of the (properly) abelian type with a basis of 2;

2) the curves $C$ corresponding to the normal plane sections $c$ of $f$---$n$-fold curves without branch points---must in general be irreducible.

Indeed, observe that if this condition 2) is not satisfied, the surface $F$ represented by the $n$-fold cylinder will no longer be an (elliptic) surface of determinant $n$, but will have determinant $<n$, and will in general turn out to have genus $p_g>0$. This happens, for example, for the surface
\[ \left\{ \begin{aligned} u^2&=(z-a)(z-b)(z-e)(z-d)\,\psi^2(xy)\\ f(xy)&=0, \end{aligned} \right. \]
which is an irreducible surface $F$ represented on the double cylinder, with branch curve made up of the plane sections $z=a$, $z=b$, $z=d$, $z=e$.

In fact, to a generic normal section $c$:
\[ z=c\qquad(c=\text{const.}), \]
there corresponds on that $F$ a pair of distinct elliptic curves
\[ u=\pm\sqrt{(c-a)(c-b)(c-d)(c-e)}\,\psi, \]
so the irreducible curves $C$ that make up the images of the $c$ now form a pencil (no longer linear, but elliptic) of curves meeting each of the $K$ once; hence the geometric genus of $F$ is
\[ p_g=1. \]

Here we should recall the criteria for an unbranched $n$-fold elliptic curve to be irreducible\Note{1}{s214L-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}, Book~V, Chapter~IV, \S~39 (vol.~III, p.~446).}. There are two possible cases: the \textit{cyclic} case and the \textit{abelian} case~(basis of 2). In the first case we construct the $n$-fold curve by starting, for example, from a cubic $f(xy)=0$ and extracting on it the $n$th root of a polynomial $\varphi(xy)=0$,
\[ \left\{ \begin{aligned} u^n&=\varphi(xy)\\ f(xy)&=0; \end{aligned} \right. \]
for the multiple curve to have no branch points, the \textit{critical points}
\[ f=0,\qquad\varphi=0 \]
\Pg{403}must be \textit{apparent}, and so $\varphi$, taken to be of order $n$, for example, must have three $n$-point contacts with $f$. Thus the \textit{irreducibility} of this multiple curve depends on ``the series $g_3^2$ to which the triple of apparent critical points belongs being different from the series cut out on $f$ by the lines of the plane''.

In the abelian case~(in which $n=pq$), constructing the $n$-fold curve requires extracting two unnested radicals, the first of index $p$ applied to the polynomial $\varphi(xy)$, the second of index $q$ applied to the polynomial $\psi(xy)$; we may take the polynomials to be of orders $p$ and $q$. For the multiple curve to have no branch points, the curves $\varphi$ and $\psi$ must each have three points of contact with $f$, of orders $p-1$ and $q-1$, respectively, so forming two triples of apparent critical points. The irreducibility of this multiple curve requires that these triples not belong to the $g_3^2$ cut out on $f$ by the lines of the plane, and that, in addition, they satisfy a certain condition of dissimilarity.

Let us carry out the construction indicated in the \textit{cyclic case}, which occurs in particular when the determinant $n$ is prime. On the surface $F$, then, the involution $I_n$ formed by the groups $CK$ is generated by a cyclic group of transformations $\Gamma_n$ of order $n$.

Starting from the $n$-fold cubic cylinder
\[ f(xy)=0, \]
let us fix the normal plane sections at which branching occurs:
\[ z=a_1,\quad z=a_2,\quad \Dots\quad z=a_t; \]
the $n$ points of the group $G_n$ corresponding to a generic point of $f$ can be given by the values of a radical
\[ u=\sqrt[n]{(z-a_1)^{r_1}(z-a_2)^{r_2}\,\Dots\,(z-a_t)^{r_t}\cdot\varphi(xy)}, \]
subject to the following conditions:

1) The exponents $r_i<n$ will satisfy
\[ r_1+r_2+\Dots+r_t\equiv0\qquad(\mathrm{mod.}\ n); \]
otherwise a branch point at infinity would arise on the generators of the cylinder $f$.

2) If $h_i$ is the greatest common divisor of $n$ and $r_i$, so that
\[ n=h_i s_i,\qquad r_i=h_i\varrho_i, \]
then the expression for $u$ contains the factor
\[ \sqrt[n]{(z-a_i)^{r_i}}=\sqrt[s_i]{\varepsilon_i(z-a_i)^{\varrho_i}}, \]
where $\varepsilon_i$ is an $h_i$th root of unity.

\leavevmode \Pg{404}Thus on the $n$-fold generator of the cylinder $f$, the point
\[ z=a_i \]
is a branch point, and over it on the corresponding $K$ lies a group $G_n$ (of the $g_n$ cut out by the $C$) made up of $h_i$ groups of $s_i$ coincident points. In other words, \textit{the point $z=a_i$} is a \textit{branch point of order $s_i$} for the multiple $k$, with
\[ s_i=\frac{n}{h_i}, \]
and so we have
\[ \sum\frac{n}{s}(s-1)=2n+2\pi-2 \]
(the sum is over the values of $s=s_1,\ s_2\,\Dots\,s_t$), where $\pi$ $(\geq1)$ denotes the genus of the $K$.

3) Each of the numbers $s_i(i=1,2,\ \Dots\ t)$ is a divisor of the least common multiple of the others.

This property follows in general from the abelian character of $\Gamma_n$. Indeed, on the multiple line $k$, since there is no branching at infinity, the product of the cyclic permutations of the branches of the algebraic function $u(xyz)$ corresponding to the branch points $a_i$ is the identity:
\[ S_t\,\Dots\,S_2S_1=1, \]
so that, for example,
\[ S_1^{-1}=S_t\,\Dots\,S_3S_2, \]
or
\[ S_1^{s_1-1}=S_t\,\Dots\,S_3S_2. \]
But the permutation $S_1^{s_1-1}$ is cyclic of period $s_1$, while the product $S_t\,\Dots\,S_3S_2$ is cyclic with period dividing the least common multiple of $s_2,s_3,\Dots,s_t$\Note{1}{s215L-1}{Cf., for example, \textsc{L. Bianchi}, \textit{\Lang{italian}{Lezioni sulla teoria dei gruppi di sostituzioni e delle equazioni algebriche secondo Galois}} (Pisa, 1900), Chapter~III, \S~30.}, since
\[ S_t^{s_t}\,\Dots\,S_3^{s_3}S_2^{s_2} =(S_t\,\Dots\,S_3S_2)^{s_2s_3\,\Dots\,s_t}=1. \]

4) Since the $n$-fold cylinder $f$ has no branch generators, the polynomial $\varphi(xy)$ that appears under the radical in the expression for $u$ must represent a cylinder having $n$-point contact with $f$ along every common generator. And for the curves $C$ represented by $z=\text{const.}$ to be irreducible, the group of apparent critical generators must not be equivalent to a multiple of the triples of generators cut out by the planes
\[ \alpha x+\beta y+\gamma=0. \]

\leavevmode \Pg{405}We may even take $\varphi$ of order $n$, so that $\varphi=0$ touches $f=0$ along three generators (not lying in one plane) with $n$-point contact. Indeed, it is easy to see that as we vary $\varphi$ continuously, the surface $F$ remains birationally identical to itself, with the curves $C$ still represented by the plane sections $z=\text{const.}$ and the curves $K$ by the generators of $f$. So if instead of the cylinder $\varphi$ we take a cylinder $\psi$ of order $nh$, with $h>1$, we can replace $\psi(xy)$ by a polynomial that breaks up into a simple factor $\varphi$ of order $n$ and an $n$-fold factor $\varphi_1^n$ with $\varphi_1$ of order $h-1$:
\[ \psi=\varphi_1^n\varphi; \]
this gives
\[ u=\varphi_1\sqrt[n]{\varphi(xy)\cdot(z-a_1)^{r_1}\,\Dots\,(z-a_t)^{r_t}}, \]
from which---by replacing $u$ with $u\varphi_1$---we get just the expression we wanted to establish.

In conclusion: \textit{as a type for elliptic surfaces of determinant $n$ belonging to the cyclic case, we have the surface}
\[ \left\{ \begin{aligned} u&=\sqrt[n]{(z-a_1\Sic{272})^{r_1}\,\Dots\,(z-a_t)^{r_t}\cdot\varphi(xy)}\\ f(xy)&=0, \end{aligned} \right. \]
\textit{where the exponents $r_i$ satisfy the conditions given above and $\varphi(xy)=0$ is a cylinder of order $n$ that touches $f$, with $n$-point contact, along three generators not lying in one plane.}

The construction of the surfaces $F$ starting from an $n$-fold cubic cylinder $f(xy)=0$ is repeated with few changes when the group is \textit{abelian} (with a basis of 2). The difference is that instead of only one radical the \textit{expression for $u$ will now contain two unnested radicals}. We will not linger over this construction here; we develop it further on (\S~16) for the family of surfaces $F$ for which the $K$, like the $C$, are elliptic curves. Here it is enough to point out that, again as in the cyclic case, we will have the equality
\[ \sum\frac{n(s-1)}{s}=2n+2\pi\Sic{273}-2, \]
and in all cases \textit{each of the numbers $s_i$ must divide the least common multiple of the others.}

\Sec{sec.X.14}{14}{Surfaces whose plurigenera are zero: characterization of the ruled surfaces.}{Surfaces whose plurigenera are zero: characterization of the ruled surfaces}

We have proved that ``irregular surfaces of geometric genus $p_g=0$ that do not belong to the family of ruled surfaces are elliptic surfaces of arithmetic genus $p_a=-1$''. We now want to determine the plurigenera of these elliptic surfaces and verify that these \Pg{406}characters cannot all vanish, as they do for ruled surfaces (rational or not). Thus, recalling Castelnuovo's rationality conditions, given by the vanishing of the arithmetic genus and the bigenus (Chapter~VI, \S~4): $p_a=P_2=0$, we will characterize the family of ruled surfaces by the vanishing of the plurigenera, or more precisely by the following theorem: \textit{A necessary and sufficient condition for a surface to be birationally equivalent to a ruled surface is that its quadrigenus and its sextigenus vanish:}
\[ P_4=P_6=0. \]

Consider a (proper) elliptic surface $F$, of genus $p_g=0$ and determinant $n\geq2$, represented on the $n$-fold cubic cylinder $f(xy)=0$ in the way defined above, in terms of its two characteristic pencils $(K)$ and $|C|$. We can find the virtual canonical curve of $F$ by adding to the transform of the canonical curve of the cylinder $f$ the curve corresponding to the branch curve given on this multiple cylinder (cf.~Chapter~V, \S~7).

Now the virtual canonical curve of $f$ is found by subtracting the linear system $2c$, made up of two normal plane sections of the cylinder, from its adjoint system, which consists of the three lines cut out by the plane at infinity. And since these lines are images of exceptional curves on $F$, all we need to do is add to the transform of the branch curve the virtual curve $-2C$ corresponding to $-2c$. So if $z=a_i$ denotes the components of the branch curve, with a multiple curve $C=s_iC_i$ corresponding to each, the pure canonical curve of $F$ will be given by
\[ D-2C=\Sigma(s-1)C_s-2C. \]

Since the curves $C$ corresponding to the $c$ are irreducible, we see at once that the subtraction indicated by the preceding formula is not possible, and this confirms that the irreducibility just mentioned implies that the genus of $F$ is $p_g=0$.

Indeed, the linear system $|D|$ defined by $D=\Sigma(s-1)C_s$ has dimension $x=0$ and so cannot contain the system $|C|$, much less $|2C|$. To justify this assertion, note that, since the curve $D$ is made up of elliptic components of degree $0$, it must a priori define a linear system composed with the curves of the pencil $|C|$ and with components that are aliquot parts of such curves:
\[ |D|=|\Sigma(s-1)C_s|=|xC+\Sigma h_sC_s|. \]

From this we get
\[ |xC|=|\Sigma k_sC_s|, \]
with
\[ 0\leq k_s\leq s\Sic{274}-1, \]
\Pg{407}and it is clear that such a relation cannot hold for $x>0$ (since the generic $C$ are irreducible), because it would contradict the \textit{principle of splitting}: a variable curve of $(C)$ (irreducible and hence connected) would degenerate into parts $C_s$ that are not connected to one another.

We now pass from the formula we wrote above to the expression for the pluricanonical curves and hence to the calculation of the plurigenera of $F$.

In general the $m$-canonical curves will be given by
\[ |m\Sigma(s-1)C_s-2mC|=|m(t-2)C-m\Sigma C_s|, \]
where the sum runs over the various values of $s$ corresponding to the $t$ multiple curves of the pencil $|C|$:
\[ s=s_1,\ s_2,\ \Dots,\ s_t. \]

If we write $x=P_m-1$ for the dimension of the complete $m$-canonical system, this system will be made up of $x$ variable (irreducible) curves $C$ and fixed components $C_s$, each to be counted a certain number of times
\[ h<s. \]

We will therefore have
\[ |m(t-2)C-m\Sigma C_s|=|xC+\Sigma hC_s|, \]
with $0\leq h<s$, the sum running over the values
\[ s=s_1,\ s_2,\ \Dots,\ s_t \]
and the corresponding values
\[ h=h_1,\ h_2,\ \Dots,\ h_t. \]

Now from the preceding relation, since $sC_s=C$, we get
\[ |(m(t-2)-x)C|=\left|\Sigma\frac{m+h}{s}C\right|; \]
this means that the fractions $\dfrac{m+h}{s}$ are integers:
\[ \frac{m+h}{s}=\varrho, \]
each of these integers ($\varrho=\varrho_1,\ \varrho_2,\ \Dots,\ \varrho_t$) giving the value of the fraction $\dfrac{m}{s}$ rounded up, or the greatest integer
\[ \left[\frac{m+s-1}{s}\right] \]
not exceeding $\dfrac{m+s-1}{s}$.

\leavevmode \Pg{408}In conclusion we will have
\[ x=m(t-2)-\Sigma\left[\frac{m+s-1}{s}\right], \]
and hence \textit{the plurigenus of order $m(\geq2)$ is given by the formula}
\[ P_m=1+m(t-2)-\Sigma\left[\frac{m+s-1}{s}\right], \]
where we are to take $P_m=0$ when the expression for it is negative.

Let us put $m=2$ here. Taking into account that---for $s=s_1,s_2,\Dots,s_t$---we always have
\[ s\geq2, \]
we get
\[ \left[\frac{s+1}{s}\right]=1,\qquad \Sigma\left[\frac{s+1}{s}\right]=t, \]
and hence \textit{the bigenus is}
\[ P_2=t-3. \]

Now, for $t>3$, we certainly have $P_2>0$ and therefore also $P_4>0$, $P_6>0$, etc. If instead $P_2=0$, the hypothesis $t=2$ is excluded since it leads to an $F$ birationally equivalent to a ruled surface, and so we have
\[ t=3. \]

But if $n$ denotes the determinant of $F$, we have the equality
\[ \Sigma\frac{n}{s}\Sic{275}(s-1)=2n+2\pi-2, \]
from which (since $s_i\geq2$, $\pi\geq1$) we get
\[ \Sigma\left(1-\frac{1}{s}\right)\geq2\Sic{276}, \]
or
\[ \begin{aligned} &t-\Sigma\frac{1}{s}\geq2\Sic{277}\\ &\Sigma\frac{1}{s}\leq t-2\Sic{278}. \end{aligned} \]

For $t=3$ we will therefore have
\[ \Sigma\frac{1}{s}=\frac{1}{s_1}+\frac{1}{s_2}+\frac{1}{s_3}\leq1. \]

Suppose the numbers (positive integers) $s_1$, $s_2$, $s_3$ are in nondecreasing order:
\[ s_3\geq s_2\geq s_1; \]
\Pg{409}the preceding inequality gives us
\[ s_1=2,\qquad s_2=3,\qquad s_3\geq6, \]
or
\[ s_1=2\qquad s_3\geq s_2\geq4, \]
or
\[ s_1=3\Sic{279},\qquad s_3\geq s_2\geq3, \]
or finally
\[ s_3\geq s_2\geq s_1\geq4. \]

In the first and second cases we have
\[ \left[\frac{s_1+2}{s_1}\right]=2,\qquad \left[\frac{s_2+2}{s_2}\right]=\left[\frac{s_3+2}{s_3}\right]=1, \]
and hence
\[ P_3=0, \]
while in the third and fourth cases we have
\[ \left[\frac{s_1+2}{s_1}\right]=\left[\frac{s_2+2}{s_2}\right]=\left[\frac{s_3+2}{s_3}\right]=1, \]
and hence
\[ P_3=1. \]

If instead we calculate the quadrigenus
\[ P_4=5-\Sigma\left[\frac{s+3}{s}\right], \]
we will have:

in the first and third cases
\[ P_4=0; \]
in the second case
\[ P_4=1 \]
and in the fourth
\[ P_4=2. \]

And for the sextigenus
\[ P_6=7-\Sigma\left[\frac{s+5}{s}\right] \]
we will find:

in the first and third cases
\[ P_6=1; \]
in the second case
\[ P_6=0 \]
and in the fourth
\[ P_6=2. \]

\leavevmode \Pg{410}For our purpose it is enough to point out that when $P_2=P_4=0$ (the first and third cases of the preceding discussion), we have
\[ P_6\geq1. \]

In conclusion, for an elliptic surface not birationally equivalent to a ruled surface, at least one of the two plurigenera $P_4$ and $P_6$ will be nonzero:
\[ P_4+P_6\geq1. \] \Qed{Q.E.D.}

\textit{Remark. -- The conditions for a surface to be birationally equivalent to a ruled surface can also be expressed by the vanishing of the genus of order $12$:}
\[ P_{12}=0. \]

Indeed, for elliptic surfaces with $P_4\geq1$ or $P_6\geq1$, we certainly have
\[ P_{12}\geq1. \]

It is also useful to point out that we will have
\[ P_{12}=1 \]
for \textit{elliptic surfaces} (with a virtual canonical curve of order zero) having an \textit{elliptic pencil of elliptic curves $K$}, whereas we will have
\[ P_{12}>1 \]
for \textit{elliptic surfaces} having an \textit{elliptic pencil of curves $K$ of genus $\pi>1$}, whose virtual canonical curves meet the $K$ in $2\pi-2$ points.

Indeed, the difference between the two kinds of surfaces $F$ is this:

when the $K$ have genus $\pi=1$ we have the \textit{equality}
\[ 2n=\Sigma\frac{s-1}{s}n, \]
that is,
\[ t-2=\Sigma\frac{1}{s}, \tag*{1)} \]
whereas when the $K$ have genus $\pi>1$ we have
\[ 2n+2\pi-2=\Sigma\frac{s-1}{s}n, \]
which implies the \textit{inequality}
\[ t-2>\Sigma\frac{1}{s}. \tag*{2)} \]

That in case~1) we have
\[ P_{12}=1 \]
and not $P_{12}>1$ follows at once, not only from the formula for $P_{12}$, \Pg{411}but also from observing that on a surface $F$ with two pencils of elliptic curves there cannot be (pure) pluricanonical curves of order $>0$.

Let us now prove that if inequality 2) holds, we necessarily have
\[ P_{12}>1 \]
and not $P_{12}=1$. This proof does not follow simply from the formula for $P_{12}$; we must also take into account a condition for the existence of elliptic surfaces (related to the abelian character of the group $\Gamma_n$) that we already pointed out in \S~13, namely that ``each of the integers $s_i$ must divide the least common multiple of the others''\Note{1}{s218R-1}{This is precisely how the inequality $P_{12}>1$ is established in \S~15 of the lectures of \textsc{Enriques--Campedelli} (Rome Mathematical Seminar, 1934). But in the original note by \textsc{Enriques}, \textit{\Lang{italian}{Sulla classificazione delle superficie algebriche ecc.}} (Rendic. Lincei, February 1914), the point is not made clear, so it is natural to suppose that this is a simple deduction from the general formula for $P_{12}$. Now that deduction would be wrong, as \textsc{H. Geppert} pointed out in his Bericht \textit{\Lang{ngerman}{Die Klassification der algebraischen Flaechen}} (Jahresbericht der Mathematische Vereinigung, 1931); indeed, if we put, for example, $s_1\Sic{280}=2$, $s_2=s_3=5$, we find $P_{12}=1$. \NP{} \textsc{Geppert} therefore proposes considering $P_{24}$ in place of $P_{12}$. But in fact, for elliptic surfaces with pluricanonical curves of order $>0$, we already have $P_{12}>1$. The exception he pointed out does not correspond to an actual elliptic surface, since $2$ is not a divisor of $5$!}.

Let us write the formula
\[ P_{12}=12t-23-\Sigma\left[\frac{s+11}{s}\right]\Sic{281} \]
and discuss the cases that can arise for $t>4$, for $t=4$, and for $t=3$.

For $t>4$, that is, $t\geq5$, we have
\[ \left[\frac{s_i+11}{s_i}\right]\leq6, \]
and therefore certainly
\[ \begin{aligned} &\Sigma\left[\frac{s_i+11}{s_i}\right]\leq6t\Sic{282},\\ &P_{12}\geq6t-23\geq6(t-4)+1\Sic{283}>1. \end{aligned} \]

For $t=4$ the least value of $P_{12}$,
\[ P_{12}=12(t-4)+1=1, \]
\Pg{412}is attained only when all four numbers $s_i$ are equal to $2$:
\[ s_1=s_2=s_3=s_4=2, \]
so that equality 1) holds, because only in this case will we have for each of them
\[ \left[\frac{s_i+11}{s_i}\right]=6. \]
If instead one of these numbers exceeds $2$, as inequality 2) requires, if for example
\[ s_4\geq3, \]
we have
\[ \left[\frac{s_4+11}{s_4}\right]\leq4 \]
and hence
\[ P_{12}\geq3. \]

Finally, let $t=3$, and let us write down all the integer solutions of the inequality
\[ \begin{aligned} &\frac{1}{s_1}+\frac{1}{s_2}+\frac{1}{s_3}<1\\ &(s_1\leq s_2\leq s_3) \end{aligned} \]
that satisfy the condition that each $s_i$ divides the common multiple of the others. We will have
\[ \left\{ \begin{aligned} s_1&=2,&\qquad s_2&=4,&\qquad s_3&=8,\\ s_1&=2,& s_2&=5,& s_3&=10,\\ s_1&=2,& s_2&\geq6,& s_3&\geq s_2,\\ s_1&=3,& s_2&\geq3,& s_3&>3,\\ s_1&\geq4\Sic{284},& s_2&\geq s_1,& s_3&\geq s_2. \end{aligned} \right. \]

In all these cases we have
\[ \begin{aligned} &\Sigma\left[\frac{s+11}{s}\right]<12\\ &P_{12}>1. \end{aligned} \] \Qed{Q.E.D.}

\Sec{sec.X.15}{15}{Historical note.}{Historical note}

The classification of irregular surfaces of genus $p_g=0$ ($p_a<0$); the proof that those not birationally equivalent to ruled surfaces are elliptic surfaces, admitting\Sic{285} an $\infty^1$ group of transformations into themselves and containing an elliptic pencil of curves \Pg{413}$K$ of genus $\pi\geq1$ and a second, linear pencil of elliptic curves $C$; and, finally, the characterization of ruled surfaces by the vanishing of the quadrigenus and the sextigenus are the subjects of the memoir by \textsc{F. Enriques}, ``\Lang{italian}{Sulle superficie algebriche di genere geometrico zero}'', published in the 1905 Rendiconti del Circolo matematico di Palermo. Nevertheless (apart from some minor inaccuracies), the proof of these results left a gap as far as Lemma~II of \S\S~6, 7, 8 is concerned. For the existence of a second elliptic curve essentially distinct from the parabicanonical curve $C$ was inferred simply from the fact that the curves of the system $\{K''\}$, the second para-adjoint to a $K$, which pass through a bicanonical group of that curve, must form an $\infty^1$ system of index $>1$; yet it is not ruled out that the reducible curves of this system that contain that $K$ as a part might reduce to a single curve to be counted several times. \NP{} To fill this gap the same author devised the argument based on constructing curves that meet the $K$ in groups of the semiquadricanonical series or, in general, of a series that is an aliquot part of a multiple of the canonical series. He set out this procedure in a note of the Accademia dei Lincei in 1930\Note{1}{s219R-1}{\textsc{Enriques}, \textit{\Lang{italian}{Sopra le superficie algebriche trasformabili in rigate.}} (July 1930).}, and it was then presented by \textsc{Enriques--Campedelli} in the ``\Lang{italian}{Lezioni sulla classificazione delle superficie algebriche particolarmente di genere zero}''. (Rome Mathematical Seminar, 1934).

But even in the new proof there remains a rather delicate weak point, because we are not entitled to assume a priori, as we do provisionally under hypothesis~II of \S\S~6, 7 and 8, that if a linear series is given over or adjoined to the field of rationality of a curve $K$, we can rationally determine \textit{one} group in it. Fortunately, we were able to overcome the difficulty by recognizing that hypothesis~II holds for some multiple of the series in question, and so to justify the construction of essentially distinct parapluricanonical curves.

We must add one more point about the case in which our surfaces have an elliptic pencil of (birationally identical) elliptic curves $K$: to make the construction of the trajectories $C$ rigorous, or rather the proof that they too are elliptic, we must rule out the possibility that some of these $K$ degenerate into multiple curves (the proof that, for $p_a=-1$, there can be no paraelliptic surfaces). This \Pg{414}clarification---which rests on the analysis of the singularity that arises where two branch curves cross (\textsc{Chisini})---is found in the ``Lezioni'' of \textsc{Enriques--Campedelli} of 1934 (\S~12).

Finally, as for the actual construction of elliptic surfaces, \textsc{Enriques}'s original memoir of 1905 considered only the cyclic case. The first examples of the abelian case~(with a basis of two) were brought to light by \textsc{G. Bagnera} and \textsc{M. De Franchis} in their study ``\Lang{italian}{Sopra le superficie algebriche che hanno le coordinate del punto generico esprimibili con funzioni meromorfe quadruplamente periodiche di due parametri}''\Note{1}{s220L-1}{R. Accademia dei Lincei, $1907_1$.}.

Finally, the general construction of all elliptic surfaces (which reduces to solving abelian equations whose group has a basis of two) was developed by \textsc{O. Chisini} in his notes on ``\Lang{italian}{Le superficie ellittiche il cui determinante è un numero composto}'' of 1921\Note{2}{s220L-2}{R. Accademia dei Lincei, $1921_2$.}.

\Sec{sec.X.16}{16}{Surfaces with pluricanonical curves of order zero: types with elliptic curves $K$ of general modulus.}{Surfaces with pluricanonical curves of order zero: types with elliptic curves K of general modulus}

In \S~14, and in particular in the remark that closes it, we proved that:

\textit{Proper elliptic surfaces of genera $p_g=0$ and $p_a=-1$ are distinguished from ruled surfaces by having for their 12th plurigenus}
\[ P_{12}>0, \]
\textit{rather than}
\[ P_{12}=0. \]

\textit{More precisely, the elliptic surfaces with $p_g=0$ and $p_a=-1$ fall into two families:}

1) \textit{surfaces with a virtual canonical curve of order zero, characterized by having an elliptic pencil of curves $K$ of genus $\pi=1$;}

2) \textit{surfaces with a virtual canonical curve of order $2\pi-2$, which contain an elliptic pencil of curves $K$ of genus $\pi>1$.}

\textit{The former} (on which every pure linear system of genus $p$ has degree $n=2p-2$) \textit{have}
\[ P_{12}=1, \]
\Pg{415}\textit{whereas the latter} (for which $n<2p-2$) \textit{have linear systems of dimension $r>0$ consisting of pluricanonical curves} (of genus $p^{(1)}=1$) \textit{and have}
\[ P_{12}\geq2. \]

We now want to narrow down the classification of the surfaces in 1) for which $P_{12}=1$, by showing that they give rise to a few well-defined types whose equations we can write down.

Let us turn to the elliptic surfaces $F$ of family 1); we should distinguish the cases in which:

\textit{The elliptic curves $K$} (birationally identical to one another) \textit{have general modulus}, or \textit{the $K$ are harmonic}, or \textit{are equianharmonic}.

Let us begin here with the \textit{general case}: we will prove that the surface $F$ has \textit{determinant} $n=2$ (cyclic case) or $n=4$ (abelian case).

For this we need to consider the involution $g_n^1$ cut out on an elliptic curve $K$ by the trajectories $C$. This involution is generated by an abelian group $\Gamma_n$ and, if it is to be rational (rather than of genus $1$), must contain some involutory transformation $I$ of the second kind ($g_2^1$). Now if the group $\Gamma_n$ does not reduce to the $\Gamma_2$ made up of an $I$ and the identity (since the products of two $I$ are transformations $\pi$ of the first kind), $\Gamma_n$ must contain as many transformations $\pi$ as $I$, say $m$ of each: $n=2m$. More precisely, the $\pi$ that commute with an $I$ will be involutory, and hence the abelian group $\Gamma_n$ generated by these $\pi$ and $I$ will be the dihedral $\Gamma_4$, made up of two involutions $I$, one involution $\pi$, and the identity.

Thus our surface $F$ with a pencil of \textit{elliptic curves $K$ of general modulus will have determinant $n=2$ or $n=4$, and the corresponding $g_n^1$ defined on a $K$ will belong to one of the following two types:}

\textit{a)} $n=2,\quad g_n^1=g_2^1,$

\textit{b)} $n=4,\quad g_n^1=g_4^1$ \textit{abelian and dihedral, generated by two commuting transformations of the second kind whose product is a $\gamma_2^1$ of the first kind\Sic{288}.} \NP{} In the first case we can take as the \textit{type of the surface $F$ of determinant $n=2$ the surface defined by the equations:}
\[ \left\{ \begin{aligned} u&=\sqrt{(z-a_1)(z-a_2)(z-a_3)(z-a_4)\varphi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{I}_a$} \]
where $f$ is a cubic cylinder and $\varphi$ a quadric cylinder that has two-point contact with it along three generators not lying in one plane.

In the second case we must construct, in the plane $(u\,z)$, the \Pg{416}elliptic curve $K$ with a dihedral $g_4^1$, starting from the corresponding representation on the quadruple line $k$ ($u=0$).

This construction can be explained in terms of the general theory of abelian equations\Note{1}{s221L-1}{Cf., for example, L. \textsc{Bianchi}, op. cit., Chapter~IV, \S~76.}, or by drawing more particularly on what we know about elliptic curves\Note{2}{s221L-2}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~IV, \S~39 (vol.~III).}, as we will do here.

Notice that our dihedral $g_4^1$ (on $K$) has 8 double points, distributed in two sets of four: one set of double points of the first $g_2^1$, made up of two pairs of conjugate points of the second
\[ A_1\,A_2 \qquad \text{and} \qquad B_1\,B_2, \]
and one set of double points of the second $g_2^1$, made up of two pairs of the first
\[ D_1\,D_2 \qquad \text{and} \qquad E_1\,E_2. \]

So the quadruple line $k$ will have 4 (double) branch points:
\[ a\,b\,d\,e, \]
and we can define the field of rationality of $K$ by setting
\[ u=\sqrt{\varphi\cdot(z-a)(z\Sic{289}-b)}\pm\sqrt{\psi\cdot(z-d)(z-e)} \]
(with $\varphi$ and $\psi$ constant with respect to $z$ and $u$), so that the two branch points $a$ and $b$ correspond to the pairs of double points $A_1\,A_2$ and $B_1\,B_2$, and the points $d$ and $e$ to the pairs of double points $D_1\,D_2$ and $E_1\,E_2$.

The equation just written does indeed represent the elliptic $K$ corresponding to our quadruple $k$: the curve it represents has a $g_4^1$ with 8 double points, and on the other hand, when we eliminate the radicals from the equation, we get an equation of the fourth degree in $z$ and $u$, which is of the second degree in $z$ and defines a quartic with a double point at the point at infinity of the $z$-axis and another, infinitely near double point. In addition, the two transformations of the second kind, that is, the $g_2^1$ with 4 double points each that make up the dihedral $g_4^1$, can be represented by the equations
\[ \begin{aligned} u'&=\frac{\varphi\cdot(z-a)(z-b)-\psi\cdot(z-e)(z-d)}{u}\\ u''&=\frac{\psi\cdot(z-d)(z-e)-\varphi\cdot(z-a)(z-b)}{u}, \end{aligned} \]
\Pg{417}as follows from the identity
\[ \begin{aligned} &\frac{\varphi\cdot(z-a)(z-b)-\psi\cdot(z-d)(z-e)} {\sqrt{\varphi\cdot(z-a)(z-b)}+\sqrt{\psi\cdot(z-d)(z-e)}}\\ &=\sqrt{\varphi\cdot(z-a)(z-b)}-\sqrt{\psi\cdot(z-d)(z-e)}. \end{aligned} \]

Thus the equations of the \textit{elliptic surface $F$ of determinant $n=4$, with $K$ of general modulus, can be reduced to the type:}
\[ \left\{ \begin{aligned} u&=\sqrt{(z-a)(z-b)\cdot\varphi(xy)}+\sqrt{(z-d)(z-e)\cdot\psi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{I}_b$} \]
where $f$ is a cubic cylinder and $\varphi$ and $\psi$ are two quadric cylinders touching $f$ along two inequivalent triples of generators, neither lying in a plane.

\Sec{sec.X.17}{17}{Continued: the harmonic case.}{Continued: the harmonic case}

In the harmonic case, besides the $g_2^1$ and the $g_4^1$ of the general case, the elliptic curve $K$ may have a cyclic or abelian $g_n^1$ whose groups of $n$ points are carried into themselves by a singular transformation of the fourth order. Indeed, harmonic elliptic curves have, besides the ordinary transformations of the first and second kinds, $\pi$ and $I$, two continuous series $\infty^1$ of singular transformations of the fourth order, $\omega$ and $\tau$, the four kinds of transformations being related as follows\Note{1}{s221R-1}{Cf., for example, \textsc{Enriques--Chisini}, \textit{Lezioni}, Book~V, Chapter~III, \S~27 (vol.~III, p.~260).}:
\[ \begin{aligned} \pi\omega&=\omega_1 & \omega_1\omega&=I & I\omega&=\tau & \tau\omega&=\pi\\ \pi I&=I_1 & I_1I&=\pi & \omega I&=\tau & \tau I&=\omega\\ \pi\tau&=\tau_1 & \tau_1\tau&=I & I\tau&=\omega & \omega\tau&=\pi\\ \pi_1\pi&=\pi_2 & I\pi&=I_1 & \omega\pi&=\omega_1 & \tau\pi&=\tau_1. \end{aligned} \]

We can classify the various types of cyclic or abelian $g_n^1$ on a harmonic elliptic curve $K$, starting from the observation that if its group $\Gamma_n$ is not generated by ordinary transformations alone (corresponding to $K$ of general modulus), it must contain an invariant subgroup $\Gamma_4$ generated by a singular transformation $\omega$ or $\tau$. Now this $\Gamma_4$ gives rise to a $g_4^1$ with two quadruple points $A$ and $B$ and a pair of double points $D_1$ and $D_2$ (forming a group of the $g_4^1$), which leads us to represent $K$ on a quadruple line $k$ ($u=0$) with two quadruple branch points, $z=a$ and $z=b$, and one double branch point, $z=d$.

\Goon{} \Pg{418}If the $g_n^1$ is not exhausted by that $g_4^1$ (that is, if $n>4$), the group $\Gamma_n$ must contain the transformations corresponding to the projectivities of the quadruple line that fix the point $d$ and interchange the two points $a$ and $b$\Sic{290}; and these transformations generate an abelian $\Gamma_8$, made up of 4 singular transformations of the fourth order, two $\omega$ and two $\tau$, 2 involutions of the second kind $I$, and 2 transformations $\pi$ of the first kind: an involution $\gamma_2^1$ and the identity. \NP{} In conclusion, the $g_n^1$ not generated by ordinary transformations alone, on the \textit{harmonic elliptic curve $K$}, will belong to one of the following two types:

\textit{a}) $n=4$, cyclic $g_4^1$ generated by a singular transformation of the fourth order: $\omega$ or $\tau$; and

\textit{b}) $n=8$, $g_8^1$ generated by an abelian group $\Gamma_8$ containing 4 singular cyclic transformations of the fourth order (two $\omega$ and two $\tau$) and 4 ordinary transformations: two $I$ and two $\pi$ (that is, a $\gamma_2^1$ and the identity).

In the \textit{first case}, the elliptic $K$ represented on the quadruple $k$, with branch points $a$, $b$ and $d$, is realized in the plane ($z\,u$) by writing, for example,
\[ u=\sqrt[4]{\varphi\cdot(z-a)(z-b)(z-d)^2,} \]
with $\varphi$ constant (with respect to $z$ and $u$).

This equation corresponds to a certain choice of the permutations of the branches of the algebraic function $u(z)$ at the branch curves $z=a,\ b,\ d$; if instead we take the inverse permutations, we will have a \textit{similar type}, but birationally distinct:
\[ u=\sqrt[4]{\varphi\cdot(z-a)^3(z-b)^3(z-d)^2}. \]

Thus \textit{the harmonic elliptic surfaces of determinant $n=4$, in the cyclic case, can be reduced to the type represented by the equations:}
\[ \left\{ \begin{aligned} u&=\sqrt[4]{(z-a)(z-b)(z-d)^2\cdot\varphi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{II}_a$} \]
or to a \textit{similar type}: here $f$ is a cubic cylinder and $\varphi$ is a cylinder of the fourth order touching $f$ with four-point contact along three generators not lying in one plane. The similar types that differ, as we said, in the choice of the permutations of the branches of $u$ are birationally distinct but have the same characters.

In the properly abelian case we can again realize, in the plane ($uz$), a type of elliptic curve $K$ that contains a $g_8^1$ with two groups each made up of two quadruple points and one group made up of four double points. For this we must construct an \Pg{419}8-fold line with three branch points
\[ z=a,\qquad z=b,\qquad z=d, \]
so that the first two each give a cyclic permutation of the fourth order on the branches, while the third gives a simple permutation of period 2.

We carry out this construction according to the general principles of the theory of abelian equations\Note{1}{s222R-1}{Cf., for example, \textsc{L. Bianchi}, \textit{\Lang{italian}{Lezioni sulla teoria dei gruppi di sostituzioni e delle equazioni algebriche secondo Galois.}} (Pisa, 1900), Chapter~III, \S~30.}; and the formula this gives can also be justified a posteriori\Note{2}{s222R-2}{Cf.~O. \textsc{Chisini}, \textit{\Lang{italian}{Le superficie ellittiche il cui determinante è un numero composto.}} Rendic. Lincei, ser.~V, vol.~XXX, $1921_2$.} by identifying the permutations of the branches corresponding to the branch points mentioned above.

We say that the curve $K$ can be reduced to the type represented by the equations
\[ u=\sqrt{(z-b)(z-d)\cdot\varphi}+\sqrt[4]{(z-a)(z-b)^3\cdot\psi,} \]
or to a \textit{similar type} (which differs from it in the choice of the permutations just mentioned): here $\varphi$ and $\psi$ denote constants (with respect to $u$ and $z$).

To justify the assertion, let us distinguish the 8 branches of $u$ by two indices:
\[ \begin{aligned} &u_{11}\qquad u_{12}\qquad u_{13}\qquad u_{14}\\ &u_{21}\qquad u_{22}\qquad u_{23}\qquad u_{24}, \end{aligned} \]
with the first index corresponding to the two values $+\sqrt{}$ and $-\sqrt{}$ of the square root that appears in the expression for $u$, and the second to the four values $+\sqrt[4]{},\ i\sqrt[4]{},\ -\sqrt[4]{},\ -i\sqrt[4]{}$ of the fourth root.

At the branch point $z=a$ the permutation of the branches is
\[ S_a=(u_{11}\,u_{12}\,u_{13}\,u_{14})(u_{21}\,u_{22}\,u_{23}\,u_{24}). \]

And at the point $z=b$ there is likewise a cyclic permutation of the fourth order, namely
\[ S_b=(u_{11}\,u_{24}\,u_{13}\,u_{22})(u_{12}\,u_{21}\,u_{14}\,u_{23}). \]

At the point $z=d$, by contrast, the permutation has period 2:
\[ S_d=(u_{11}\,u_{21})(u_{12}\,u_{22})(u_{13}\,u_{23})(u_{14}\,u_{24}). \]

We thus get three permutations that generate, under multiplication, an abelian group of order 8 with the structure of our $\Gamma_8$ described above.

\leavevmode \Pg{420}We should add that these permutations satisfy the existence condition\Note{1}{s223L-1}{Cf., for example, \textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~IV, \S~38 (vol.~III, p.~429).} for the algebraic function $u(z)$ (unbranched at the point $z=\infty$), namely that
\[ S_d\,S_b\,S_a=1; \]
it was precisely to meet this condition that we had to give the exponent 3 (rather than 1) to the term $z-b$ that appears under the fourth root.

Thus the function $u(z)$ realizes the required elliptic curve $K$ with an abelian $g_8^1$, and indeed gives us the \textit{type}, although there can also be another \textit{similar type}, not reducible to it by birational transformations, given by\NoteText{2}{s223L-2}{From the projective point of view, the curve $K$ representing the function $u(z)$ will have, at the branch point $z=a$, a tangent (parallel to the $u$-axis) with two four-point contacts; at $z=b$, a tacnode where two linear branches touch with four-point contact (which thus implies \textit{two} quadruple points of the $g_8^1$); and finally, at $z=d$, a quadruple tangent with four simple contacts.}
\[ u=\sqrt[4]{(z-a)(z-b)^3\cdot\varphi}+\sqrt{(z-a)(z-d)\cdot\psi}\Sic{291}\,\NoteMark{2}{s223L-2}; \] other types that seem to arise reduce to those given here by simply interchanging the names of the branch curves.

We should add that the two permutations of the branches of $u$ around the branch points $z=a$ and $z=b$ extend to birational transformations, of the same order 4, between the points of the curve $K$ whose equation
\[ \theta(zu)=0 \]
comes from eliminating the radicals in the expression for $u$; and the same goes for the permutation of period 2 at the point $z=d$.

Indeed, we can prove, for example, that $u_{12}$ is a rational function of $u_{11}$ and $z$; this follows by considering the two equations satisfied for the same value of $z$:
\[ \theta(uz)=0,\qquad\theta(u'z)=0, \]
and their resultant
\[ R(uu')=0; \]
this, together with $\theta(uz)=0$, defines $u'(uz)$ as a rational function.

\leavevmode \Pg{421}We can now write the \textit{equations of an elliptic surface of harmonic type and determinant $n=8$:}
\[ \left\{ \begin{aligned} u&=\sqrt[2]{(z-b)(z-d)\cdot\varphi(xy)}+\sqrt[4]{(z-a)(z-b)^3\cdot\psi(xy)}\Sic{292},\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{II}_b$} \]
where $f$ represents a cubic cylinder, and $\varphi$ and $\psi$ may be taken to be two cylinders, the one of the second order and the other of the fourth order, the first tangent to $f$ along 3 generators and the second tangent to it with four-point contact along 3 other generators. For the surface $F$ to turn out to have precisely determinant $n=8$ (the irreducibility of the curves $C$ that correspond to $z=\text{const.}$ on it), we should assume that neither of the two triples of generators of contact of $f$ with $\varphi$ and of $f$ with $\psi$ lies in a plane, so that for $z=\text{const.}$ the two curves
\[ u=\sqrt[2]{(z-b)(z-d)\cdot\varphi(xy)}\Sic{293},\qquad f(xy)=0 \]
and
\[ u=\sqrt[4]{(z-a)(z-b)^3\cdot\psi(xy)}\Sic{294},\qquad f(xy)=0 \]
are irreducible. We should also assume that the two curves
\[ u=\sqrt[2]{(z-b)(z-d)\cdot\varphi(xy)} \qquad\text{and}\qquad u=\sqrt[4]{(z-a)(z-b)^3\cdot\psi(xy)}\Sic{295} \]
are birationally distinct\Note{1}{s223R-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~IV, \S~33 (vol.~III, p.~452).}: this means that the triple $g_1\,g_2\,g_3$ of generators along which $\psi$ has four-point contact with $f$ is \textit{dissimilar} to the triple $g'_1\,g'_2\,g'_3$ of generators of contact of $\varphi$ and $f$; that is, counted twice, it forms a sextuple not equivalent to the one we get by adding to $g'_1\,g'_2\,g'_3$ three generators of $f$ lying in one plane.

\Sec{sec.X.18}{18}{The equianharmonic case.}{The equianharmonic case}

In the equianharmonic case, if the elliptic curve $K$ contains a $g_n^1$ that is not generated by ordinary transformations alone ($n=2,\ 4$), it must be generated by a group $\Gamma_n$ of transformations, cyclic or abelian (with a basis of two), that contains some singular transformation of the third or sixth order. Indeed, equianharmonic elliptic curves have, besides the ordinary transformations of the first and second kinds, $\pi$ and $I$, two continuous series $\infty^1$ of singular cyclic transformations of the third order, $\omega$ and $\tau$, and another two series of singular cyclic transformations of the sixth order, $\sigma$ and $\varrho$\Note{2}{s223R-2}{\textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~III, \S~27 (vol.~III, pp.~260--63).}. And the \Pg{422}transformations of the different types are related as follows:
\[ \left\{ \begin{aligned} \pi\sigma&=\sigma_1 & \sigma_1\sigma&=\tau & \tau\sigma&=I & I\sigma&=\omega & \omega\sigma&=\varrho & \varrho\sigma&=\pi\\ \pi\tau&=\tau_1 & \tau_1\tau&=\omega & \omega\tau&=\pi & \sigma\tau&=I & I\tau&=\varrho & \varrho\tau&=\sigma\\ \pi I&=I_1 & I_1I&=\pi & \sigma I&=\omega & \omega I&=\sigma & \tau I&=\varrho & \varrho I&=\tau\\ \pi\omega&=\omega_1 & \omega_1\omega&=\tau & \tau\Sic{297}\omega&=\pi & \sigma\omega&=\varrho & \varrho\omega&=I & I\omega&=\sigma\\ \pi\varrho&=\varrho_1 & \varrho_1\varrho&=\omega & \omega\varrho&=I & I\varrho&=\tau & \tau\varrho&=\sigma & \sigma\varrho&=\pi. \end{aligned} \right. \]

Now for the abelian $g_n$ not generated by ordinary transformations alone on the \textit{equianharmonic curve $K$}, \textit{three cases} are possible:

\textit{a}) $n=3$, cyclic $g_3^1$ generated by a singular transformation of the third order, $\omega$ or $\tau$;

\textit{b}) $n=6$, cyclic $g_6^1$, generated by a singular transformation of the sixth order, $\sigma$ or $\varrho$;

\textit{c}) $n=9$, abelian $g_9^1$ (with a basis of two), whose group contains three commuting singular cyclic transformations of the third order, say $\omega\,\omega_1\,\omega_2$, three more cyclic transformations of the same kind $\tau=\omega^2,\ \tau_1=\omega_1^2,\ \tau_2=\omega_2^2$, and finally three ordinary transformations of the first kind $\pi,\ \pi^2,\ \pi^3=1$.

This classification is easily justified, starting from the observation that the group $\Gamma_n$ must contain an invariant cyclic subgroup $\Gamma_3$, generated by a singular transformation $\omega$ or $\tau$. Since $\Gamma_3$ generates a cyclic $g_3^1$ with three triple points, we are led to examine the transformations of $K$ corresponding to the projectivities that carry a triple line of the type
\[ u^3=(z-a)(z-b)(z-d) \]
into itself. These are:

1) the involutions, for example $(ab)(dd)$, that have one point of the triple $(abd)$ as a double point and interchange the other two; and

2) the cyclic projectivities $(abd)$ or $(adb)$.

Now adding to $\Gamma_3$ a transformation of type 1) enlarges $\Gamma_3$ itself to a cyclic $\Gamma_6$ (with one sextuple point, two triple points, and three double points) that is not contained in any larger abelian group; whereas adding a transformation $(abd)$ of type 2) leads to an abelian $\Gamma_9$, containing three singular transformations of the third order, which is itself not contained in any larger abelian group.

We can easily construct the equianharmonic curves $K$ corresponding to these abelian $g_n^1$, for
\[ n=3,\qquad 6,\qquad 9, \]
and hence the corresponding elliptic surfaces.

\leavevmode \Pg{423}As the \textit{type of equianharmonic elliptic surfaces of determinant $n=3$} (cyclic case) we will have \textit{the surfaces}:
\[ \left\{ \begin{aligned} u&=\sqrt[3]{(z-a)(z-b)(z-d)\cdot\varphi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{III}_a$} \]
where $f$ is a cubic cylinder and $\varphi$ another cylinder of the same order, touching $f$ with three-point contact along three generators not lying in one plane.

And as the \textit{type of equianharmonic elliptic surfaces of determinant $n=6$} (cyclic case) we will have \textit{the surfaces}:
\[ \left\{ \begin{aligned} u&=\sqrt[6]{(z-a)(z-b)^2(z-d)^3\cdot\varphi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{III}_b$} \]
where $f$ denotes a cubic cylinder and $\varphi$ another cylinder of the sixth order touching $f$ with six-point contact along three generators not lying in one plane.

In the properly abelian case, in which we are dealing with the equianharmonic elliptic surfaces $F$ of determinant $n=9$, we can construct a type of $F$ in much the same way as in the harmonic case~($n=8$).

For this we need to construct the equianharmonic elliptic curve $K$ in the plane ($uz$), represented on a multiple line of order 9 ($u=0$), the image of our abelian $g_9^1$, generated by two commuting singular transformations of the third order. As a type we can take the curve
\[ u=\sqrt[3]{(z-a)^2(z-d)\cdot\varphi}+\sqrt[3]{(z-b)(z-d)^2\cdot\psi,} \]
with $\varphi$ and $\psi$ constant.

To prove that $u(z)$ as defined in this way does indeed correspond to an equianharmonic elliptic curve containing the abelian $g_9^1$ described above, we should calculate the permutations of the branches of $u$ at the branch points
\[ z=a,\qquad z=b,\qquad z=d. \]

For this purpose we label the branches by two indices, the first of which takes the values 1, 2, 3 corresponding to the values of the first cube root
\[ \sqrt[3]{},\qquad \varepsilon\sqrt[3]{},\qquad \varepsilon^2\sqrt[3]{} \qquad \left(\varepsilon=e^{\frac{2\pi i}{3}}\right) \]
that appears in the expression for $u(z)$, while the second similarly takes three values corresponding to those of the second cube root. \Pg{424}At the three branch points we will have the following permutations:

for $z=a$
\[ S_a=(u_{11}\,u_{31}\,u_{21})(u_{12}\,u_{32}\,u_{22})(u_{13}\,u_{33}\,u_{23}); \]
for $z=b$
\[ S_b=(u_{11}\,u_{12}\,u_{13})(u_{31}\,u_{32}\,u_{33})(u_{21}\,u_{22}\,u_{23}) \]
and for $z=d$
\[ S_d=(u_{11}\,u_{23}\,u_{32})(u_{12}\,u_{21}\,u_{33})(u_{13}\,u_{22}\,u_{31}). \]

The third permutation is the inverse of the product of the other two, so that the existence condition for the multiple line $u=0$, unbranched at the point at infinity $z=\infty$\Note{1}{s225L-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~IV, \S~38 (vol.~III, p.~429).}, is satisfied: $S_dS_bS_a=1$.

We thus see that these permutations generate an abelian group $\Gamma_9$, which gives rise to a $g_9^1$, likewise abelian, on an equianharmonic elliptic curve.

This leads us to prove that \textit{equianharmonic elliptic surfaces of determinant $n=9$} (abelian case) \textit{give rise to the type}
\[ \left\{ \begin{aligned} u&=\sqrt[3]{(z-a)^2(z-d)\cdot\varphi(xy)}+\sqrt[3]{(z-b)(z-d)^2\psi(xy)}\\ f(xy)&=0, \end{aligned} \right. \tag*{$\mathrm{III}_c$} \]
where $f$ is a cubic cylinder and $\varphi$ and $\psi$ may likewise be taken to be cubic cylinders osculating $f$ along two inequivalent triples of generators, neither lying in one plane.

\Sec{sec.X.19}{19}{Summary.}{Summary}

We can sum up the analysis of the elliptic surfaces of genus $p_g=0$ with a virtual canonical curve of order zero in the following theorem:

\textit{The elliptic surfaces of genera $p_g=0$ and $p_a=-1$ with a virtual canonical curve of order zero, characterized by the value $P_{12}=1$,} that is, the surfaces with $p_a=-1$ having an elliptic pencil of elliptic curves $K$ and a second, linear pencil of elliptic curves $C$, \textit{fall into seven families of determinant $n=2,\ 4;\ 4,\ 8;\ 3,\ 6,\ 9$, represented by one of the equation types $I_a I_b II_a II_b III_a III_b III_c$, or by a similar type.}

The types $I_a$ and $I_b$ (the \textit{cyclic} and \textit{abelian} types, respectively) correspond to elliptic curves $K\Sic{298}$ of \textit{general modulus}; $II_a$ and $II_b$ (the \textit{cyclic} and \textit{abelian} types) \Pg{425}to \textit{harmonic} curves $K$; and finally $III_a$ and $III_b$ to a \textit{cyclic} type with \textit{equianharmonic} $K\Sic{299}$, and $III_c$ \textit{to an abelian equianharmonic type.}

The elliptic surfaces just described can also be distinguished, up to a point, by the values of the plurigenera below $P_{12}$, which we can calculate by the formula of \S~14. The surfaces $I_a$ and $I_b$ (determinants 2 and 4) have the characters
\[ P_2=1,\qquad P_4=1,\qquad P_{12}=1; \]
the surfaces of harmonic type $II_a$ and $II_b$ (determinants 4 and 8) have
\[ (P_2=0),\qquad P_4=1,\qquad P_6=0,\qquad P_{12}=1; \]
and finally the surfaces of equianharmonic type $III_a$ (determinant 3) have
\[ P_2=0,\qquad P_3=1,\qquad P_4=0\Sic{300},\qquad P_{12}=1, \]
while $III_b$ and $III_c$ (determinants 6 and 9) have
\[ P_2=0,\qquad P_3=0,\qquad P_4=0\Sic{301},\qquad P_{12}=1. \]

\textit{Historical note.} -- Elliptic surfaces with a virtual canonical curve of order zero, already observed by \textsc{Enriques} in his study of surfaces of genus zero (1905), appear as particular hyperelliptic surfaces (more precisely, as involutions on the Jacobian surface corresponding to a degenerate curve of genus two), and it is in this sense that they were encountered by G. \textsc{Bagnera} and M. \textsc{De Franchis} in the memoir of 1907 ``\Lang{italian}{Sopra le superficie algebriche che hanno le coordinate del punto generico esprimibili con funzioni meromorfe quadruplamente periodiche di due parametri}''\Note{1}{s225R-1}{Rendic. Lincei, ser.~V, vol.~XVI, $1907_1$.}.

These authors discover that such surfaces give rise to a finite number of types and succeed in classifying them by specifying their hyperelliptic parametric representations, which correspond to our 7 equations for the types.

Independently of \textsc{Bagnera} and \textsc{De Franchis}, but after them, \textsc{Enriques} and \textsc{Severi} also recovered this result in another way, still starting from the parametric representation of our surfaces by hyperelliptic functions\Note{2}{s225R-2}{F. \textsc{Enriques} and F. \textsc{Severi}, \textit{\Lang{italian}{Intorno alle superficie iperellittiche irregolari.}} Rendic. Lincei, ser.~V, vol.~XVII, $1908_1$ (cf. the same authors, ibid., vol.~XVI, $1907_1$). \textit{\Lang{french}{Mémoire sur les surfaces hyperelliptiques.}} Acta Mathem., vols.~32 and 33 (1909). See especially \S\S~56 and 57.}.

In that treatment, what strikes us as particularly noteworthy is the idea of constructing the proper hyperelliptic or abelian surface as a multiple elliptic surface without branch curves, and calculating the characters that serve to define it ($p_a=-1,\ p_g=1,$ \Pg{426}$P_4=1$ by a theorem of Picard--Enriques). For example, taking the simplest elliptic surface, of type $I_a$, we will have an $F_m$ of some order $m$ in $S_3$ with a biadjoint surface $\varphi_{2m-8}\Sic{303}$, and we will get a proper hyperelliptic surface ($p_a=-1$, $p_g=1$) by extracting $\sqrt[2]{\varphi_{2m-8}}$ on $F_m$. \NP{} The present treatment of the problem, that is, the algebraic classification of our elliptic surfaces (which, in its constructive part, uses the work of O. \textsc{Chisini} cited above), was the subject of a note by \textsc{Enriques}, ``\Lang{italian}{Sulle superficie ellittiche di genere zero}''\Note{3}{s226L-1}{Rendic. Lincei, ser.~VI, vol.~XIX, February 18, 1934.}, in 1934, and was later set out in the ``Lezioni'' of \textsc{Enriques--Campedelli} of the Rome Mathematical Seminar (1934).

\Opens{427}\Chapter{15}{XI}{General classification of surfaces}{General classification of surfaces}

\Sec{sec.XI.1}{1}{Introduction.}{Introduction}

The reader who has followed the development of this treatise may, if their first love is for general truths---as often happens among mathematicians---have come away with the impression that the author gave too much space to examples and special cases, letting himself be guided to some extent by the curiosity of a naturalist who collects the most varied kinds of animals or plants or minerals in a museum.

But just as a museum manages to convey some idea of the wealth of forms of life and so leads to general problems in biology, a collection of examples in this field of mathematics takes on an essential significance for the heuristic or historical and constructive side of science. We can illustrate its value by repeating the words in which G. \textsc{Castelnuovo} described our joint efforts to clear up the obscurities we encountered in the early days of the theory of surfaces\Note{1}{s226R-1}{\textit{\Lang{italian}{La geometria algebrica e la scuola italiana.}} Lecture given at the International Congress of Mathematicians, Bologna, September 1928.}.

``We had built, in an abstract sense of course, a great many models of surfaces in our space or in spaces of higher dimension; and we had arranged these models, so to speak, in two display cases. One contained the regular surfaces, for which everything went as in the best of all possible worlds; analogy let us carry over to them the most striking properties of plane curves. But when we tried to verify these properties on the surfaces in the other case, the irregular ones, the trouble began, and exceptions of every kind turned up. In the end, persistent study of our models had led us to guess at certain properties that, with suitable modifications, had to hold for the surfaces in both \Pg{428}cases; we then put those properties to the test by building new models. If they stood up to the test, we looked, as a final step, for a logical justification''.

But now we can say more: in identifying the particular families or classes of surfaces over which we have lingered, we have done more than give examples whose significance the inductive process of science can leave behind. These results come together in a synthesis that achieves what we may call the chief aim of this algebraic-geometric theory: the general classification of algebraic surfaces.

In this connection we should note that algebraic geometry is, in essence, a higher arithmetic, in which the very criterion of generality has only a relative meaning. There is a very deep observation here, going back to \textsc{Poncelet} and \textsc{Noether}: from a purely logical point of view one cannot say, for example, that the family of surfaces not birationally equivalent to ruled surfaces is larger than that of the ruled surfaces. If we classify surfaces (in ordinary space or in a hyperspace) by their order $n$, the case that appears more general is that of surfaces not birationally equivalent to ruled surfaces whose hyperplane sections have genus $\pi$ with
\[ n\leq 2\pi-2; \]
but if instead we classify surfaces by the genus $\pi$ of their hyperplane sections, the more general case will appear to be the one in which the order satisfies
\[ n>2\pi-2, \]
that is, the case of surfaces birationally equivalent to ruled surfaces.

We do not wish to draw paradoxical conclusions from what we have said. But if we continue to think that the study of surfaces outside the family of ruled surfaces is \textit{more general} than that of ruled surfaces, this judgment will be less a statement of fact than a \textit{judgment of value}, in which we weigh, so to speak, the problems that arise for each type, the wealth of cases they give rise to, and the possibility of subordinating one family to the other from more significant points of view. The lesson to draw is this: every family or class of surfaces with characters of its own that distinguish it from the others is an object of study just as worthy of pursuit, and defining such a family by invariant integer characters is often of general interest. For example, defining the family of ruled surfaces by the vanishing of the quadrigenus and the sextigenus is not so much a special result about that family as a significant theorem of the \Pg{429}general theory: it tells us that canonical or pluricanonical curves (of order $\geq 0$) exist on any surface not birationally equivalent to a ruled surface.

By bringing together the results of the preceding analyses, our classification distinguishes 4 families of surfaces with essentially different properties, defined by the value of $P_{12}$ and, secondarily, by that of $p^{(1)}$. They are:

\textit{A}) ruled surfaces (the existence of linear systems of genus $\pi$ and degree $n>2\pi-2$, infinitely many exceptional curves that cannot be eliminated, and also---as we shall see---continuous series of birational transformations that do not form a finite-dimensional group);

\textit{B}) surfaces (free of exceptional curves) with pluricanonical curves of order zero (pure linear systems of degree $n=2\pi-2$);

\textit{C}) surfaces ($n<2\pi-2$ for $\pi>1$) with canonical or pluricanonical curves composed with the elliptic curves of a pencil ($p^{(1)}=1$);

\textit{D}) surfaces ($n<2\pi-2$) with $p^{(1)}>1$, which give rise to canonical or pluricanonical surfaces that provide a model whose projective properties reflect the invariant properties of the class of surfaces.

Each of these families is an interesting object of study in its own right, but bringing out the characteristic properties that distinguish it from the others has, as we have said, a value for the general theory.

Now, for the classification to take on its proper meaning, we should extend to surfaces of genus $p_g>0$ some observations made for the case $p_g=0$. For this it helps first to look more closely at surfaces that admit a continuous series of birational transformations into themselves.

\Sec{sec.XI.2}{2}{Surfaces that admit a continuous series of birational transformations into themselves: the cases that lead to ruled surfaces.}{Surfaces that admit a continuous series of birational transformations into themselves: the cases that lead to ruled surfaces}

We know that surfaces birationally equivalent to ruled surfaces have continuous series of birational transformations into themselves. In particular, on a rational surface, or on the plane, the types of continuous groups of Cremona transformations are known\Note{1}{s227R-1}{\textsc{Enriques}, 1893. Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~II, \S~28 (vol.~III, p.~200).}; but there are also continuous series of transformations, such as the quadratic transformations, whose products do not generate finite-dimensional continuous groups. Similar series can also be found on a ruled surface of genus $p>0$, though for $p>1$ the series \Pg{430}of transformations act intransitively on the surface.

With some further restrictions these observations can be reversed: having a continuous infinity of birational transformations characterizes the family of ruled surfaces. This can be done in four ways:

1) Every surface that has a \textit{rational} $\infty^1$ \textit{group of transformations into itself} belongs to the \textit{family of ruled surfaces}.

2) Every surface that has a \textit{continuous group} (algebraic or transcendental) \textit{of transformations into itself} that leaves a \textit{linear system}, $|L|$, of curves, at least $\infty^1$, transitively\Note{1}{s228L-1}{By this we mean that it permutes the elements (curves) of $|L|$ in infinitely many ways.} invariant belongs to the \textit{family of ruled surfaces}.

3) Every surface $F$ that has a \textit{continuous group} of transformations into itself \textit{of dimension} $r\geq 2$ acting \textit{intransitively} on the points of $F$, or \textit{of dimension} $r\geq 3$ acting \textit{transitively} on it, belongs to the \textit{family of ruled surfaces}.

4) Every surface that has a \textit{continuous series} of transformations into itself that \textit{does not generate a group} of finite dimension belongs to the \textit{family of ruled surfaces}.

Theorem~1) follows directly from the Noether--Enriques theorem (1898)\Note{2}{s228L-2}{Cf., for example, \textsc{Conforto}, \textit{Le superficie razionali.} Book~II, Chapter~I, \S\S~4, 5, 6 (p.~245, 260, 262).} on surfaces with a pencil of genus $p\geq 0$ of rational curves, since the trajectories of the rational $\infty^1$ group form just such a pencil of rational curves. But we should say that P. \textsc{Painlevé} proved the result in question before \textsc{Enriques} extended to the case $p>0$ the theorem that \textsc{Noether} had given for $p=0$. In fact, when the rational curves $C$ of a pencil are trajectories of an $\infty^1$ group, one can readily construct a directrix that meets each of the $C$ once and use it to transform the $C$ themselves rationally into lines.

Theorem~2) says, in essence, that ``a surface transformed into itself by a continuous group of projectivities is rational or birationally equivalent to a ruled surface''. In this projective form it was stated, with some restrictions, by \textsc{Enriques} (1893), and the most complete proof was given by \textsc{Fano} (1895, 96, 97)\Note{3}{s228L-3}{Cf.~\textsc{Conforto}, \textit{Le superficie razionali.} Op. cit. Book~II, Chapter~II, \S~37 (p.~496).}.

It will be useful, however, to give a new proof of the same theorem, covering both the case of a group $\Gamma$ that leaves invariant a linear system $|L|$ (at least $\infty^2$) belonging to an \Pg{431}involution and the case of a $\Gamma$ that leaves a linear pencil $|L|$ invariant. Indeed, the proof we propose will reduce the general theorem to this last case.

We start from the observation (due to \textsc{Picard}) that ``a continuous group of birational transformations of an algebraic surface into itself is always contained in a \textit{continuous algebraic group}''\Note{1}{s228R-1}{Indeed, the conditions for a surface $F$ to be transformed into itself by birational transformations of a given order are algebraic, and so they serve to define an algebraic group, continuous or mixed. In the latter case the mixed group contains a continuous group.}.

If the surface $F$ admits a continuous algebraic group of transformations into itself that leaves a linear pencil of curves $|L|$ transitively invariant, we can suppose that the curves $L$ are permuted by $\Gamma$ according to an $\infty^1$ group. Otherwise it would suffice to replace $\Gamma$ by the subgroup of its transformations that leave one or two particular curves $L$ fixed.

This done, we should distinguish the following cases:

\textit{a}) The group $\Gamma$ is $\infty^1$. Since its trajectories admit $\infty^1$ transformations into themselves, they are curves $K$ (a priori rational or elliptic)\Note{2}{s228R-2}{\textsc{Schwarz}'s theorem. Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~III, \S~31 (vol.~III, p.~309).} on which the $L$ cut out an invariant rational involution, and for that reason the trajectories are rational\Note{3}{s228R-3}{Curves that admit infinitely many transformations into themselves leaving a $g^1$ invariant can be reduced, by taking a multiple of this series, to curves (in a certain space) with infinitely many projective transformations, and are therefore rational. Cf., for example, \textsc{Enriques--Chisini}, op. cit. Book~V, Chapter~III.}. It follows that $F$ is birationally equivalent to a ruled surface. \NP{} \textit{b}) The group $\Gamma$ is at least $\infty^2\Sic{306}$ and acts transitively on the points of the surface. Then the curves of the pencil $|L|$, which are transformed into themselves by $\infty^1$ transformations of $\Gamma$, are rational or elliptic.

If they are rational, $F$ can be transformed into a ruled surface. If instead the $L$ are elliptic, consider the elliptic $\infty^1$ series $\{D\}$ made up of the transforms of a curve $D$ chosen on $F$ in an entirely general way. Through each point $P$ of $F\Sic{307}$ there are a certain number $i$ of curves $D$ of $\{D\}$, and $P$ can vary along a curve $K$ in such a way that the groups of $i\,D$ passing through it are equivalent. The $K$ defined in this way must therefore form an elliptic pencil $(K)$ without base points\Note{4}{s228R-4}{Cf.~Chapter~IX, 12.}. \NP{} So among the transformations of our $\Gamma$ that permute the elements (curves) of $(K)$ there will be $\infty^1$ transformations, forming a subgroup $\Gamma'$, whose trajectories are the $K$. A priori, by \textsc{Schwarz}'s theorem, these $K$ would be rational or elliptic; but the \Pg{432}second case is ruled out once we observe that the transformations of $\Gamma'$ must leave invariant the linear series $g_n^1$ cut out on a $K$ by the $L$ of $|L|$. We conclude that $F$ is birationally equivalent to a ruled surface. \Qed{Q.E.D.}

Having thus established theorem 2) when the linear system $|L|$ invariant under the group $\Gamma$ is a pencil, we can easily extend the proof to the case where $|L|$ is an $\infty^r$ linear system with $r>1$. Indeed, the transformations of $\Gamma$ (which we may suppose to be a continuous algebraic group) act on the elements (curves) of $|L|$ as projectivities of an $S_r$, forming an algebraic group $\Gamma'$ in turn. The subgroups of dimension $\geq 1$ made up of all the transformations of $\Gamma'$ that commute with a given $\omega$ will also be algebraic. Now such a subgroup, say $\overline{\Gamma}'$, fixes the very points fixed by $\omega$ and hence also preserves an invariant line that is not made up entirely of fixed points. To this line corresponds a linear pencil of curves $L$ that is transitively invariant under $\overline{\Gamma}'$. So we are back in the case treated above.

Theorem~3)\Note{1}{s229L-1}{Cf.~\textsc{Castelnuovo--Enriques}, \textit{\Lang{french}{Sur les surfaces algébriques admettant un groupe continu de transformations birationnelles en elles-mêmes.}} (Comptes rendus, Paris, July 29, 1895).} is proved as follows. \NP{} First suppose that the $\infty^r$ group $\Gamma$ of transformations of $F$ acts intransitively on the surface, that is, it transforms the curves $C$ of a pencil on it into themselves. If $\Gamma$ is (as we may suppose) an $\infty^r$ algebraic group with $r\geq 2$, we get an $\infty^1$ algebraic subgroup $\Gamma'$ by requiring the transformations of $\Gamma$ to fix $r-1$ generic points of $F$, say $O, O'\ldots$.

Now the group $\Gamma'$---an $\infty^1$ algebraic series of elements with infinitely many transformations into itself---will be, a priori, rational or elliptic. But it cannot be elliptic, since it contains an invariant series $g_n^1$, of some order $n>1$, corresponding to the series of points of $F$ infinitely near $O$. It is therefore rational and (by theorem 1) $F$ is birationally equivalent to a ruled surface.

To be sure, the preceding argument would admit an exception if the transformations of $\Gamma'$ fixed all the points of $F$ infinitely near $O$. But then we repeat the same argument for the next neighborhood of a point $O_1$ near $O$ in the neighborhood of the first order, and likewise, if necessary, for the neighborhood of the first order of a point $O_s$ near $O$ in the neighborhood of order $s$, taking a first neighborhood not made up entirely of fixed points of $\Gamma'$.

The second case of the theorem is proved in the same way: here we have an algebraic group $\Gamma$, at least $\infty^3$, acting transitively on the points of $F$. In the simplest case, where $\Gamma$ has dimension 3, we get an $\infty^1$ algebraic subgroup $\Gamma'$ by requiring the transformations of $\Gamma$ to fix a point $O$, and \Pg{433}as in the preceding case we see that $\Gamma'$ is a \textit{rational} group.

If instead $\Gamma$ has dimension $r>3$, we similarly get a rational $\infty^1$ subgroup $\Gamma'$ of it by requiring the transformations of $\Gamma$ to fix a point $O$ of $F$, then also a point $O_1$ infinitely near $O$, and so on.

Finally, we prove theorem 4), which answers a less obvious question raised by E. \textsc{Picard}\Note{1}{s229R-1}{\textsc{Castelnuovo--Enriques}, \textit{\Lang{italian}{Sopra alcune questioni fondamentali nella teoria delle superficie algebriche.}} Annali di Mat., 1901 (no.~19).}.

If the surface $F$ admits a continuous series $\Gamma$---say $\infty^1$---of transformations into itself that does not generate a group (of finite dimension), this means that when we multiply transformations of $\Gamma$ in strings of $r$, for each $r$ the products will in general make up the transformations of an $\infty^r$ series, $\Gamma_r$, with $r$ as large as we please. The transformations of $\Gamma_r$ will thus take a curve $C$, chosen in the most general way on $F$, into the curves $C_r$ of a continuous system $\{C_r\}$ of dimension $r$. If the curve $C$ belongs to a linear system free of base points, of genus $\pi$ and degree $n$, then $\{C_r\}$ will be made up of linear systems $|C_r|$ of the same genus and degree, with a certain number of base points of multiplicity $h_i$\Sic{309} ($i=1,\,2\,\ldots.$); a $|C_r|$ will have virtual degree
\[ N_r=n+\Sigma h_i^2 \]
and virtual genus
\[ \Pi_r=\pi+\Sigma\frac{h_i(h_i-1)}{2}. \]

We therefore have
\[ N_r-2\Pi_r=n-2\pi+\Sigma h_i. \]

But since the degree $N_r$ of $\{C_r\}$ (which a priori is $\geq r-1$) grows as large as we please with $r$, we can choose $r$ so that
\[ \Sigma h_i^2>(2\pi-n)^2, \]
and hence
\[ \Sigma h_i\geq\sqrt{\Sigma h_i^2}>2\pi-n. \]

We see, then, that the surface $F$ has curves of genus $\Pi_r$ and degree $N_r>2\Pi_r-2$ and is therefore\Note{2}{s229R-2}{Cf.~Chapter~X, \S~2.} birationally equivalent to a ruled surface. \Qed{Q.E.D.}

\Sec{sec.XI.3}{3}{Elliptic and hyperelliptic surfaces.}{Elliptic and hyperelliptic surfaces}

The analysis of the preceding section now lets us ``determine all surfaces $F$, not birationally equivalent to ruled surfaces, that admit a continuous group of transformations into themselves''.

\leavevmode \Pg{434}First, we may suppose that this group $\Gamma$ (not contained in a larger group) is \textit{algebraic}; it then gives rise to one of the following cases:

1) $\Gamma$ acts intransitively on the points of the surface $F$, and is then (\S~2) an elliptic $\infty^1$ group taking into themselves the elliptic curves $C$ of a pencil of some genus $\varrho\geq 0$;

2) or $\Gamma$ is an $\infty^2$ group of transformations acting transitively on the points of $F$.

\textit{First case.} -- In the first case, \textit{the surface $F$ admitting an $\infty^1$ algebraic group of birational transformations is an elliptic surface and has arithmetic genus $p_a=-1$, geometric genus $p_g=\varrho$, and linear genus $p^{(1)}=1$.}

Indeed, the $\infty^1$ transformations of $\Gamma$ take a curve $L$, chosen in a general way on $F$, into the $\infty^1$ curves of an elliptic series $\{L\}$. Through each point $P$ there will be a certain number $i$ of curves $L$, and $P$ can move on $F$ along a curve $K$ in such a way that the group of those $i\,L$ remains equivalent to itself. Thus the curves $K$ form an elliptic pencil $(K)$ on $F$, on whose curves the $L$ cut out equivalent groups. For this reason the curves $K$ are essentially distinct from the $C$, the trajectories of $\Gamma$.

Now the surface $F$, which contains a pencil of genus $\varrho$ of elliptic curves $C$ and an elliptic pencil of curves $K$ (of genus $>0$), is elliptic (Chapter~X, \S~12) and has the characters just given, which are easy to compute. \NP{} To do this, let us compute the number $\Delta$ of curves in $(K)$ that have a double point and express it in terms of the Zeuthen--Segre invariant. Since $(K)$ is an elliptic pencil, we find
\[ \Delta-4=12p_a-p^{(1)}+9. \]

And since the curves of $(K)$ are taken into one another by the transformations of $\Gamma$, which leave none of them fixed, we have
\[ \Delta=0, \]
and hence
\[ \begin{aligned} &12\,p_a-p^{(1)}+13=0,\\ &\quad p_a=-1,\qquad p^{(1)}=1. \end{aligned} \]

Finally, if $\varrho=0$, it follows that $p_g=0$, and if $\varrho>0$, the groups of the $g_{2\varrho-2}^{\varrho-1}$ within the pencil $(C)$ make up the canonical curves of $F$ (Chapter~X, \S~12). So in either case
\[ p_g=\varrho. \]

\textit{Note.} -- The simplest example of elliptic surfaces of genus $p_g>0$ is that of the surfaces $F$ of determinant 1, representing pairs of points of an elliptic curve and a curve of genus \Pg{435}$p_g$. These surfaces can also be represented on a multiple cubic cylinder $\Phi$ (cf.~Chapter~X, \S~13). Elliptic surfaces of genus $p_g>0$ and determinant $n>1$ can be constructed starting from the $F$ of determinant 1 taken as a multiple surface, or also from a multiple cubic cylinder. In essence, we repeat, with a few changes, the considerations developed for the case $p_g=0$.

We see, then, that \textit{the elliptic surfaces with $p_g>0$ give rise to infinitely many families corresponding to the following integer characters}, which are independent up to a point:

\textit{a}) the \textit{geometric genus} $p_g$, the genus of the pencil $(K)$ of elliptic curves;

\textit{b}) the \textit{determinant} $n$, the number of intersections of a curve $K$ with a curve of the elliptic pencil $(C)$ (made up of the directrices of the $K$);

\textit{c}) the number of \textit{multiple elliptic curves} ($K=sK_s$) in the \textit{pencil} $(K)$ and their respective multiplicities $(s_i)$: as for $p_g=0$, these numbers can be related to the plurigenera of the surface\Note{1}{s230R-1}{Some interesting classification problems arise here: for example, ``determine the elliptic surfaces corresponding to the first values of $\pi$''. For $\pi=2$, $p_g=0$, we cite the memoir by L. \textsc{Campedelli}, \textit{\Lang{italian}{Intorno alle superficie ellittiche con un fascio di curve di genere due.}} Rendic. Seminario Mat. di Padova, 1935.}.

\textit{d}) the genus $\pi$ of the curves of the elliptic pencil $(C)$: \NoteMark{1}{s230R-1}
\[ \pi=1+n(p_g-1)+\Sigma\frac{(s_i-1)n}{2s_i}; \]

\textit{Second case.} -- Having finished the discussion of case~1), let us now examine case~2), which concerns surfaces that admit a continuous $\infty^2$ group $\Gamma$ of transformations into themselves.

First we note that if the transformations of $\Gamma$ do not all commute with one another, those that commute with a given one form an $\infty^1$ algebraic subgroup of $\Gamma$, so we are brought back to special instances of case~1).

We may therefore suppose that $\Gamma$ is an $\infty^2$ group, transitive on $F$ and made up of commuting transformations. We may further take it to be transitive \textit{without exception} on the surface $F$ free of exceptional curves. Otherwise $F$ would have at least one fixed point $O$ or one invariant curve $\chi$, and by fixing a point near $O$ or a point of the curve $\chi$, we would get within $\Gamma$ an $\infty^1$ algebraic subgroup with a fixed point, so that $F$ could be transformed into a ruled surface (\S~2). \NP{} Finally, it is easy to see that our $\Gamma$ acts \textit{simply} transitively on the points of $F$: that is, there cannot be a finite \Pg{436}number $n>1$ of transformations of $\Gamma$ that send a point $A$ to one and the same point $A'$ of the surface. Indeed, we can reduce this supposition to a contradiction as follows.

Suppose this is so. Alongside $F$ consider the surface $F'$ (which gives the \textit{parametric} representation of the group $\Gamma$ in S. \textsc{Lie}'s sense), whose points correspond without exception to the elements (transformations) of $\Gamma$. Since the transformations of $\Gamma$ act on one another by multiplication, $\Gamma$ acts simply transitively on $F'$: thus $F'$ is a hyperelliptic surface, that is, an abelian surface (Chapter~IX, \S~9). On the other hand, there is a $(1,n)$ correspondence between $F$ and $F'$ in which the points of $F$ correspond to the groups of an involution $I_n$ on $F'$; thus $F'$ is represented on $F$ taken $n$-fold, without branch points. It follows that the involution $I_n$ on $F'$ is generated by a finite abelian group $G_n$ of transformations of $\Gamma$, invariant under the $\infty^2$ transformations of $\Gamma$ itself. So to the $n$ transformations of $\Gamma$ that take one group of the involution $I_n$ to another there corresponds a single transformation of $F$ taking the corresponding point $A$ to $A'$, contrary to our starting assumption that there were $n$ transformations of $\Gamma$ taking $A$ to $A'$.

In conclusion we can say that \textit{the surfaces $F$, not birationally equivalent to ruled surfaces, that admit an $\infty^2$ group of birational transformations} (case~2) are \textit{hyperelliptic surfaces}, that is, two-dimensional \textit{abelian} varieties according to the definition in Chapter~IX, \S~9.

We have already computed the genus of these surfaces (Chapter~IX, \S~10): it is
\[ p_g=1, \]
and the other characters are easy to find.

To begin with, the \textit{hyperelliptic surface $F$} (free of exceptional curves) \textit{cannot have canonical curves $K$ of order $>0$.}

Indeed, the $\infty^2$ group of transformations of $F$, in leaving $K$ fixed, would not take its points to other points of the surface, and this would be an exception to the transitivity of $\Gamma$. It is also useful to observe here that, a priori, $F$\Sic{312} cannot have a canonical system of dimension $p_g-1>0$: since this linear system would be transformed into itself by the transformations of $\Gamma$, $F$ itself would turn out to be birationally equivalent to a ruled surface (\S~2).

Now, since the surface $F$ has a canonical curve of order zero, its (absolute) linear genus is
\[ p^{(1)}=1. \]

It remains to compute its arithmetic genus $p_a$. To do this, we shall prove that the irregularity of $F$ is
\[ q=p_g-p_a=2, \]
so that
\[ p_a=-1. \]

\leavevmode \Pg{437}Let us begin by proving that ``the Jacobian variety $V_p$ corresponding to a curve $C$ of genus $p$, which is at once seen to have \textit{irregularity} $\geq p$\Sic{313}, has irregularity \textit{exactly $p$ and no higher}, that is, $V_p$ cannot contain an $\infty^r$ series of inequivalent varieties $V_{p-1}$ with $r>p$''.

This proposition follows from the third criterion for equivalence (Chapter~III, \S~13), which readily extends from surfaces to varieties of higher dimension. By this criterion we can say that two inequivalent varieties $V_{p-1}$ belonging to $V_p$ must cut out inequivalent $V_{p-2}$ on the $V_{p-1}$ that corresponds to the series of groups of $p$ points of $C$ with one fixed point $A_1$. They must then also cut out inequivalent $V_{p-3}$ on the $V_{p-2}$ corresponding to groups of $p$ points of $C$ with two fixed points $A_1$ and $A_2$, and so on.

We can therefore prove the proposition by showing that the $V_2$ corresponding to the series of groups of $p$ points of $C$ with $p-2$ fixed points $A_1 A_2 \Dots A_{p-2}$, that is, the surface representing pairs of points of the curve $C$ of genus $p$, has irregularity exactly $p$ and not $>p$.

For this it suffices to observe that an $\infty^r$ series of inequivalent curves on this surface gives rise on $C$ to an $\infty^r$ series of inequivalent groups of points, so that certainly
\[ r\leq p. \] \Qed{Q.E.D.}

Once the proposition on the irregularity of a Jacobian variety $V_p$ has been established, it follows that ``a $q$-dimensional abelian variety $V_q$ contained imprimitively in the Jacobian variety $V_p$ $(q<p)$, that is, transformed into itself by an $\infty^q$ subgroup of the $\infty^p\Sic{314}$ group of $V_p$, likewise has irregularity $q$''. \NP{} Since a $V_{q-1}$ of $V_q$ is transformed by the corresponding abelian group $\Gamma_q$ into the $V_{q-1}$ of an $\infty^q$ family, the irregularity of $V_q$ is certainly $\geq q$, and it will suffice to prove that it cannot be $>q$.

Indeed, if a $V_p$ contains such a $V_q$, so that the group $\Gamma_p$ of the $\infty^p$ commuting transformations of $V_p$ contains an $\infty^q$ algebraic subgroup $\Gamma_q$ transforming into themselves the varieties $V_q$ of an $\infty^{p-q}$ family of imprimitivity, then $\Gamma_p$ will also contain an $\infty^{p-q}$ algebraic subgroup $\Gamma_{p-q}$ that leaves invariant the $V_{p-q}$ of an $\infty^q$ family\Note{1}{s231R-1}{This theorem (already stated in Chapter~IX, \S~9) follows, as we have said, from \textsc{Castelnuovo}'s geometric interpretation of a theorem of \textsc{Picard--Poincaré} on reducible abelian integrals on a curve. Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}. Book~VI, Chapter~III, \S~38 (vol.~IV, pp.~237--241).}.

Now, if one of these $V_q$ in $V_p$ has an $\infty^r$ continuous system of inequivalent $V_{q-1}$, then under the $\infty^{p-q}$ \Pg{438}transformations of $\Gamma_{p-q}$ these generate a continuous system of dimension $r+p-q$ of inequivalent $V_{p-1}$, so that
\[ \begin{aligned} r+p-q&\leq p,\\ r&\leq q. \end{aligned} \]

Thus the $V_q$ contained in $V_p$ has irregularity $q$ and not $>q$.

In particular, for $q=2$, an abelian $V_2$, that is, a hyperelliptic surface $F$ belonging imprimitively to a Jacobian $V_p$ $(p\geq 2)$, is transformed transitively into itself by $\infty^2$ transformations of the corresponding $\Gamma_p$, and so has irregularity
\[ p_g-p_a=2, \]
and hence
\[ p_a=-1. \]

But (Chapter~IX, \S~9\Sic{315}) any hyperelliptic surface $F'$ can always be reduced to such an $F$, simple or multiple, contained imprimitively in $V_p$. If we have an $F$ taken as multiple of some order $n>1$, it has, in any case, no branch curve. We can therefore compute the arithmetic genus of $F'$ using Severi's formula relating the arithmetic genera $p_a=-1$ and $p'_a$ of the two surfaces $F$ and $F'$ in $(1,n)$ correspondence (Chapter~V, \S~8\Sic{316}). Since the multiple $F$ has no branch curve, the formula reads
\[ 24(p'_a+1)=24n(p_a+1), \]
and thus gives
\[ p'_a=p_a=-1. \]

In conclusion, \textit{a hyperelliptic surface has the characters}
\[ p_g=1,\qquad p^{(1)}=1,\qquad p_a=-1. \]

Moreover, since its only canonical curve is of order zero, its \textit{plurigenera are all equal to one.}

\Sec{sec.XI.4}{4}{Characterization of the elliptic and hyperelliptic surfaces by the values of the genera.}{Characterization of the elliptic and hyperelliptic surfaces by the values of the genera}

The values of the genera $(p_a,p_g,p^{(1)},P_4)$ we have found for elliptic and hyperelliptic surfaces in turn let us define these surfaces (not birationally equivalent to ruled surfaces), and hence the whole family of surfaces with a continuous group of birational transformations into themselves.

Let us first prove that \textit{a surface $F$ with the genera}
\[ p_a=-1,\qquad p_g>1,\qquad p^{(1)}=1 \]
\textit{is an elliptic surface.}

\leavevmode \Pg{439}Indeed, the $\infty^{p_g-1}$ canonical curves of $F$ will be composed with the elliptic curves $K$ of a pencil $(K)$ of some genus $\varrho$. A priori the $\infty^q$ $(q=p_g-p_a)$ inequivalent curves $L$ of a complete $\infty^q$ system constructed on $F$ will cut out on the $K$ either $\infty^q$ equivalent groups or groups belonging to a series made up of $\infty^1$ linear series. In the first case the $L$ of $\{L\}$ are obtained from one another by adding and subtracting curves $K$ of $(K)$, and we find
\[ \varrho=q=p_g+1. \]
In the second case the system $\{L\}$ is made up of $\infty^1$ continuous $\infty^{q-1}$ systems, each of which can be obtained from one of its curves by adding and subtracting curves $K$ of $(K)$, so that
\[ \varrho=p_g, \]
and besides $(K)$---as we have done several times already---we construct on $F$ a second irrational pencil, an elliptic pencil of directrices of the $K$. Consequently the surface $F$ turns out to be elliptic (Chapter~X, \S~12).

Now let us see that it is indeed the second case that occurs, not the first.

To this end we compute the Zeuthen--Segre invariant of $F$ for the pencil of elliptic curves $K$: we have
\[ \Delta-4=12p_a-p^{(1)}+9=-4, \]
and hence
\[ \Delta=0. \]
From this we conclude that the $K$ of $(K)$, since they never acquire double points, are birationally identical to one another. In $(K)$ there will be a certain number of multiple elliptic curves with the same modulus,
\[ s_1K_1,\quad s_2K_2,\quad \Dots, \]
where
\[ s_i>1. \]

This done, the procedure explained in \S~11 of Chapter~X (for the case of a pencil of genus $\varrho=1$) lets us construct a pencil (a priori rational or elliptic) of directrices $C$ of genus $\pi>\varrho$, without base points. On a $C$ the canonical curves of $F$ cut out the canonical series $g_{2\pi-2}$ (in general not complete). Since the $K$ cut out on a $C$ an involution of genus $\varrho$ whose $s_i$-fold points are the intersections with the $K_i$, the canonical curves of $F$ will be made up of the groups of the $g^{\varrho-1}_{2\varrho-2}$ within the pencil $(K)$ of genus $\varrho$, with the curves $(s_i-1)K_i$ added. This gives the genus of $F$:
\[ p_g=\varrho. \] \Qed{Q.E.D.}

\leavevmode \Pg{440}For $p_g=0$ and $p_a=-1$, $p^{(1)}=1$, just as for $p_g>1$ and $p^{(1)}=1$, the surface $F$ again turns out to be elliptic (Chapter~X, \S~12), except that it may be an improper elliptic surface, reducing to an elliptic ruled surface $(P_{12} = 0)$\Note{1}{s233L-1}{Cf.~X, 14.}. \NP{} But the case $p_g=1$ is an exception: the surfaces whose genera are
\[ p_a=-1,\qquad p_g=1,\qquad p^{(1)}=1 \]
fall into two families:

1) surfaces with an elliptic canonical curve of order greater than zero;

2) surfaces with a pure canonical curve of order zero.

The surfaces of the first family are elliptic, that is, they admit an elliptic $\infty^1$ group of transformations into themselves, while those of the second family are hyperelliptic and are not in general elliptic. This means that they admit an abelian $\infty^2$ group $\Gamma$ of transformations into themselves, but only for particular moduli is there in $\Gamma$ an algebraic (elliptic) $\infty^1$ subgroup.

To justify what we have said about cases~1) and 2), we should establish a

\textit{Lemma on surfaces of irregularity $q=2$:} ``a surface $F$ of irregularity $q=p_g-p_a=2$ that does not contain a pencil of genus two of curves can be represented on a hyperelliptic surface $\Phi$, simple or multiple''.

To prove this lemma, consider on $F$ a (simple) continuous system $\{C\}$ made up of $\infty^2$ inequivalent curves, and regard the elements (curves) of $\{C\}$ as ``points'' of a surface $\Phi$, which (as the Picard variety of $F$) will be a hyperelliptic surface. There will be a correspondence between the surfaces $F$ and $\Phi$ in which to the points of $F$ (that is, to the systems of $\infty^1$ curves $C$ passing through them) correspond the curves $L$ of an $\infty^2$ system $\{L\}$ on $\Phi\Sic{317}$. We claim that the $\infty^2$ curves $L$ on $\Phi$ cannot all be equivalent. Otherwise the $\infty^1$ curves $C$ of $\{C\}$ through a point $O$ of $F$ would cut out equivalent groups on another curve $C=\bar{C}$ and, by the third criterion for equivalence (Chapter~III, \S~13), would be equivalent to one another. \NP{} To justify this, consider on the surface $F$ the series of groups of points $G$ cut out on a particular $C=\bar{C}$ not passing through $O$ by the $\infty^1$ curves $C$ through $O$. If we denote the index of this series by $i$, there will be $i$ groups $G$ having a point $P$ of $\bar{C}$ in common and $i$ groups $G$ having another point $P'$ of the same curve in common. By a criterion of \textsc{Severi--Castelnuovo}\Note{2}{s233L-2}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}. Book~V, Chapter~IV, \S~42 (vol.~III, p.~483).}, it is necessary \Pg{441}and sufficient to prove that the two sets of groups $G$, $P(G)$ and $P'(G)$, defined in this way on $\bar{C}$ are equivalent. To this end, consider on $\Phi$ the curve $\bar{L}$ corresponding to the point $O$ (or rather to the series $C(O)$ of the $C$ through $O$) and the point $A$ corresponding to the curve $\bar{C}$. If, as we suppose, the $\infty^1$ curves $L$ through $A$ are equivalent on $\Phi$, they will cut out equivalent groups of points on $\bar{L}$. In particular, the groups cut out on that curve by the two $L$---call them $L_P$ and $L_{P'}$---corresponding to the points $P$ and $P'$ of $F$ will be equivalent. But---to return to the surface $F$---this means that the two groups of curves $C$ through $O$ and $P$ and through $O$ and $P'$, cutting out the groups of points $P(G)$ and $P'(G)$ on $\bar{C}$, are equivalent \textit{within the series of the $C$ through $O$} and thus are part of a rational $\infty^1$ series of groups of curves $C$. Recalling that a rational series of groups of points on a curve is always made up of equivalent groups\Note{1}{s233R-1}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni}. Book~V, Chapter~I, \S~10, Note (vol.~III, p.~78).}, we conclude that $P(G)$ and $P'(G)$, cut out on $\bar{C}$ by these groups of $C$, are equivalent \textit{on $\bar{C}$ itself.} \NP{} Now that we have proved that the $\infty^2$ curves $L$ of $\Phi$ (corresponding to the points of $F$) cannot all be equivalent, we still have to examine the supposition that each curve $L$ of $\{L\}$ belongs to an $\infty^1$ series of equivalent curves $L$, and to see that in this case the surface $F$ contains a pencil of genus two. Indeed, in this case there will be on $F$ a pencil of curves $K$ whose points correspond to equivalent curves $L$, and we can show that the $C$ of a series $C(O)$ through any point $O$ of the surface, and hence all the $C$, cut out equivalent groups on a $K$. For this it suffices to repeat the preceding argument, showing that the groups of curves common to the pairs $C(O)\ C(P)$ and $C(O)\ C(P')$ are equivalent (within the series $C(O)$), and hence that on the curve $K$ the groups of points $P(G)$ and $P'(G)$ cut out on $K$ by the $C$ of $C(O)$ are also equivalent.

In this way we see that the $\infty^2$ inequivalent curves $C$ of $F$ cut out equivalent groups on each $K$. The continuous $\infty^2$ system $\{C\}$ is therefore constructed starting from a linear system $|C|$, or from a curve $C$, by adding and subtracting curves $K$ of the pencil $(K)$. The genus of that pencil, being $\varrho\geq 2$, is therefore $p_g-p_a=2$.

This proves the \textit{Lemma} stated above.

Now we can add that \textit{surfaces of irregularity $q=2$, with $p_g>0$, which contain a pencil of genus two of curves} (of genus $\pi>0$), \textit{have $p_a\geq 0$.}

Indeed, given a surface $F$ of arithmetic genus $p_a=-1$ containing a pencil of genus two of curves $K$, let us prove that for this surface $p_g>1$.

\leavevmode \Pg{442}Computing the Zeuthen--Segre invariant for the pencil $(K)$, we find
\[ \Delta-4+4\Sic{318}(\pi-1)=12p_a-p^{(1)}+9=-3-p^{(1)}, \]
and hence
\[ p^{(1)}=1,\qquad \Delta=0,\qquad \pi=1. \]
Thus the elliptic curves of the pencil $(K)$ turn out to be birationally identical to one another. Then (as in Chapter~X, \S~11) we can construct a pencil (which a priori would be rational or elliptic and will turn out to be elliptic) of curves $C$, without base points, that are directrices of the $K$. So\Note{1}{s234L-1}{Cf. the remark in \S~8 of Chapter~IX.} the canonical curves of $F$ will be composed with the canonical groups of the $K$ of $(K)$ and possibly also with fixed parts (more precisely, with $(s-1)K_s$, where $sK_s=K$ is an $s$-fold multiple curve of the pencil $(K\Sic{319})$). We conclude that
\[ p_g\geq 2. \] \Qed{Q.E.D.}

On the strength of the lemma on surfaces of irregularity $q=2$, and of the observation that the surfaces with $q=2$ that contain a pencil of genus two have $p_g\geq 2$, and hence $p_a\geq 0$, we can say that a surface $F$ with $p_a=-1$ and $p_g=1$ can be represented on a hyperelliptic surface $\Phi$, simple or multiple, with a certain branch curve $D$. To $D$ corresponds the canonical curve on $F$. Thus, if the linear genus of $F$ is $p^{(1)}=1$, one of the following two cases occurs, bringing us back to cases~1) and 2) mentioned above:

1) $D$ is an elliptic curve of order greater than zero, or

2) $D$ is a curve of order zero.

1) In the first case the $\infty^2$ transformations of the hyperelliptic surface $\Phi$ into itself, belonging to the continuous group $\Gamma$, take $D$ into the curves of a pencil, and each $D$ of this pencil (or each irreducible component of $D$) is invariant under an elliptic $\infty^1$ subgroup of $\Gamma$. It follows that the multiple surface $\Phi$ admits an elliptic $\infty^1$ group of transformations, that is, it is an elliptic surface. Q.E.D.

2) If instead there is no branch curve on the multiple surface $\Phi$ (after its exceptional curves have been eliminated), then $F$, like $\Phi$, is an abelian surface, that is, hyperelliptic (Chapter~IX, \S~9). Thus case~2) occurs.

We can distinguish the two cases~1) and 2) by observing that, in case~1) (since $p_g=1$ and not $p_g>1$), to the elliptic curves of the pencil $(D)$ of $\Phi$, or rather to their irreducible components, there correspond on \Pg{443}$F$ the curves $K$ of an elliptic pencil of elliptic curves, in which the number of curves with a double point is $\Delta=0$.

Thus in this pencil $(K)$, made up of birationally identical curves, there will at most be a certain number of multiple curves $D_i$, each to be counted $s_i$ $(>1)$ times, and the particular curve $D$ that is the branch curve of the multiple $\Phi$ will be made up of a certain number $r$ of these curves:
\[ D=\Sigma(s_i-1)D_i. \]

It follows that in the pencil $(K)$ on $F$ the canonical curve, corresponding to $D$, is
\[ \Sigma\frac{s_i-1}{s_i}K. \]

Therefore, if $r>1$, there will be on $F$ a bicanonical system of dimension $\geq r-1$:
\[ |rK+\Sigma\frac{s_i-2}{s_i}K|, \]
whose fixed components are the curves corresponding to the $D_i$ of multiplicity $s_i>2$, counted $s_i-2$ times. And in any case, even when $r=1$, there will be on $F$ a quadricanonical system at least $\infty^1$, whose variable components are pairs of curves $K$ forming a $g^1_2$ within the elliptic $(K)$. \NP{} In conclusion, in case~1) the elliptic surface $F$ $(p_a=-1,\ p_g=1,\ p^{(1)}=1)$ has quadrigenus
\[ P_4>1, \]
while the hyperelliptic surface (with the same $p_a=-1$, $p_g=1$ and $p^{(1)}=1$, but with a canonical curve of order zero) will have all its plurigenera equal to one, in particular the \textit{quadrigenus}:
\[ P_4=1. \]

Let us summarize the results obtained:

\textit{The surfaces not birationally equivalent to ruled surfaces} ($P_4+P_6>0$ or $P_{12}>0$) \textit{that admit a continuous group of birational transformations into themselves are characterized as a whole by the values of the genera:}
\[ p_a=-1,\qquad p^{(1)}=1. \]
\textit{They are always either elliptic surfaces (with an $\infty^1$ group) and $p_g>1$ or $p_g=1$ and $P_4>1$, or hyperelliptic surfaces (with an $\infty^2$ group) if}
\[ p_g=P_4=1. \]

\leavevmode \Pg{444}To see that hyperelliptic surfaces are not in general also elliptic, that is, that their $\infty^2$ group does not generally contain any algebraic (elliptic) $\infty^1$ subgroup, we can look at the Jacobian surface corresponding to a curve $C$ of genus two (the surface $F$ representing pairs of points of $C$), or likewise at the abelian involutions on $F$ or at the multiple surfaces $F$ without a branch curve.

The hyperelliptic $F$ constructed in this way contains no elliptic curves unless $C$ contains an elliptic involution $\gamma_n^1$ of some order $n>1$ or degenerates into a pair of elliptic curves. In the particular case where this $F$ contains an elliptic curve $C$, the transformations of the group $\Gamma$ of $F$ take it into the curves of an elliptic pencil $(C)$, and (in agreement with the Picard--Poincaré theorem on reducible integrals, interpreted geometrically by \textsc{Castelnuovo}) there will be on $F$ a second elliptic pencil $(K)$ likewise made up of elliptic curves. These are constructed as directrices of the pencil $(C)$ in the way indicated in \S~11 of Chapter~X. Thus $F$ can be considered an elliptic surface in two different ways: it admits two elliptic $\infty^1$ groups of transformations, subgroups of the $\infty^2$ group $\Gamma$, whose trajectories are the $C$ and the $K$. Finally, we add that this twice elliptic $F$, of determinant $n>1$ (when the $C$ and the $K$ meet in $n$ points), can be represented on the particular hyperelliptic surface (also twice elliptic, of determinant \textit{one}) that is the Jacobian surface corresponding to the curve of genus two degenerate into two elliptic curves, this surface being taken $n$-fold. \NP{} \textit{Remark.} -- The conditions by which we have defined the family of elliptic and hyperelliptic surfaces ($p_a=-1\quad p^{(1)}=1$) contain something redundant:

\Keepline{\textit{the condition $p^{(1)}=1$ is a consequence of $p_a=-1$.}}

We shall prove this in \S~8 for elliptic surfaces with any $p_g$. Here we shall justify the assertion for surfaces with $p_g=1$, that is, essentially for the hyperelliptic case.

We start from the conclusion established above that ``surfaces $F$ with genera $p_a=-1$ and $p_g=1$ can be represented on a hyperelliptic surface $\Phi$, simple or multiple''. If we have a multiple $\Phi$, it will have a branch curve $D$ of genus $p^{(1)}$ equal to the linear genus of $F$, and we have to establish that from the hypothesis $p^{(1)}>1$ it follows that
\[ p_a\geq 0. \]

Let us prove this in the simplest case, where the branch curve $D$ of $\Phi$ is a simple curve of genus $\varrho=p^{(1)}$, with a certain number $\delta$ of nodes and a certain number $\tau$ of \Pg{445}cusps. This is the case covered by Severi's formula\Note{1}{s235R-1}{To complete the proof, then, we need to extend this formula to the case where the branch curve is made up in any way of multiple parts. \NP{} We can be sure \textit{a priori} that this will lead to the stated result, from an argument (which rests in part on the theory of simple integrals of the first kind belonging to a surface) kindly communicated to us by G. \textsc{Castelnuovo}. It is this: for irregular surfaces not birationally equivalent to ruled surfaces, if we denote the Zeuthen--Segre invariant by $I$, we have
\[ I+4=13+12p_a-p^{(1)}\geq 0. \]
\NP{} Indeed, for $p_a<0$ (that is, $p_a=-1$), it follows that
\[ p^{(1)}=1. \]} relating the arithmetic genera $p'_a$ and $p_a$ of the two surfaces $\Phi$ and $F$ in $(1,n)$ correspondence (cf.~Chapter~V, \S~8). The formula gives us\NoteText{2}{s235R-2}{The case where the inequality holds corresponds to the supposition that there are fundamental points on $D$ for the $(1,n)$ correspondence.}
\[ 24(p_a+1)\geq 24n(p'_a+1)+6(\varrho-1)-2\tau\NoteMark{2}{s235R-2}, \]
 where
\[ p'_a=-1,\qquad \varrho>1, \]
that is,
\[ 24(p_a+1)\geq 6(\varrho-1)-2\tau. \]

But on the hyperelliptic surface $\Phi$, the curve $D$ belongs to a system at least $\infty^2$ and has a characteristic series (cut out by the infinitely near curves) of degree
\[ 2\delta+3\tau\leq 2(\varrho+\delta+\tau-1). \]

Therefore we have
\[ \tau\leq 2(\varrho-1) \]
and
\[ 24(p_a+1)>0, \]
that is,
\[ p_a\geq 0. \] \Qed{Q.E.D.}

To sum up: \textit{Surfaces with the genera}
\[ p_a=-1\qquad \text{and}\qquad p_g=1 \]
\textit{have linear genus}
\[ p^{(1)}=1 \]
\textit{and, when they have a canonical curve of order zero (as happens for $P_4=1$), they are hyperelliptic surfaces.}

\textit{Historical note.} -- The analysis of surfaces not birationally equivalent to ruled surfaces that admit a continuous group of transformations into themselves \Pg{446}begins with \textsc{Picard}'s study of hyperelliptic surfaces from the transcendental point of view\Note{1}{s236L-1}{E. \textsc{Picard}, \textit{\Lang{french}{Mémoire sur la théorie des fonctions algébriques de deux variables indépendantes.}} Journal de Mathématiques, 1889. (Chapter~III). Cf. vol.~II of the Traité by \textsc{Picard} and \textsc{Simart}, Paris 1906.}.

A brilliant application of the simple integrals of total differentials that he himself had introduced leads the author to characterize the surfaces of the indicated kind that have an $\infty^2$ group of commuting transformations by:

1) the existence of two simple integrals of the first kind;

2) the existence of a double integral of the first kind (which, according to \textsc{Clebsch} and \textsc{Noether}, means $p_g=1$);

3) and the absence of a (pure) canonical curve of order greater than zero.

Condition 3) (which \textsc{Picard} noticed but, misled by an error of \textsc{Noether}'s, thought superfluous) implies that the two simple integrals can be inverted, and hence that the surface can be represented parametrically by quadruply periodic (hyperelliptic) functions of two independent variables. \NP{} From this result \textsc{Enriques}\Note{2}{s236L-2}{\textit{\Lang{italian}{Sulle superficie algebriche che ammettono un gruppo continuo di trasformazioni birazionali in se stesse.}} Rendic. Circolo Mat. di Palermo, 1905.} derived the characterization of hyperelliptic surfaces by the values of the genera $p_a=-1$, $p_g=P_4=1$.

Later \textsc{Severi}\Note{3}{s236L-3}{\textit{\Lang{italian}{Sulle superficie algebriche che ammettono un gruppo continuo permutabile a due parametri di trasformazioni birazionali.}} Atti Istituto Veneto, 1908.} put the proof of Picard's theorem into geometric form, deducing the existence of the $\infty^2$ group of transformations directly from the conditions $p_a=-1$, $p_g=1$ and a canonical curve of order zero, as we have also done here.

The case of surfaces with an elliptic $\infty^1$ group, already encountered by \textsc{Picard}, is fully treated from the transcendental point of view in the analysis of \textsc{Painlevé}\Note{4}{s236L-4}{P. \textsc{Painlevé}, \textit{\Lang{french}{Leçons sur la théorie analytique des équations différentielles.}} Stockholm, 1895 (p.~270).}, who defines elliptic surfaces by a parametric representation using elliptic functions of one parameter and algebraic functions of another. He thus succeeds in classifying all the surfaces not birationally equivalent to ruled surfaces that have a continuous group of transformations into themselves. The geometric translation of this result, and the classification of the whole family of surfaces by the values of the genera, were achieved by \textsc{Enriques} in the cited memoir of 1905\Note{5}{s236L-5}{\textit{\Lang{italian}{Sulle superficie algebriche che ammettono un gruppo continuo ecc.}} loc. cit. In part already in the preceding memoir, likewise published in the Rendiconti del Circolo Mat. di Palermo: \textit{\Lang{italian}{Sulle superficie di genere zero}} (1905).}.

\Opens{447}%
\Sec{sec.XI.5}{5}{Surfaces with the genera $p_g=1$ and $p^{(1)}=1$.}{Surfaces with the genera p\textunderscore{}g=1 and p⁽¹⁾=1}

The results established in the preceding sections now let us classify the surfaces of geometric genus $p_g=1$ with linear genus $p^{(1)}=1$. These surfaces can be divided into three families:

1) Regular surfaces of genus $p_a=p_g=1$ with a canonical curve of order zero (characterized by the value $P_2=1$ of the bigenus), giving rise to infinitely many classes of surfaces (with 19 moduli) having canonical hyperplane sections of genus $\pi$ and order $n=2\pi-2$, in the space $S_\pi(\pi=2,\ 3\Dots)$ (cf.~Chapter~VII, \S~2).

2) Hyperelliptic surfaces with genera $p_a=-1$ and $p_g=1$, likewise having a canonical curve of order zero (characterized by the value $P_4=1$ of the quadrigenus), again giving rise to infinitely many classes of normal surfaces with canonical sections of genus $\pi$ and order $n=2\pi-2$ in the space $S_{\pi-2}$ (these classes depending, as we shall see, on three moduli).

3) Surfaces having a (rational or elliptic) pencil of elliptic curves: this property belongs to surfaces 1) and 2) only for particular values of their moduli.

To prove that ``\textit{the three families of surfaces} 1), 2), 3) \textit{exhaust the surfaces with genera $p_g=1$ and $p^{(1)}=1$}'' we need partly to recall observations made earlier in this treatise and partly to establish some facts not yet noticed. These are the following propositions:

\textit{a}) Surfaces of geometric genus $p_g=1$ have arithmetic genus
\[ p_a\ge -1, \]
that is,
\[ p_a=1 \qquad \text{or} \qquad p_a=0 \qquad \text{or} \qquad p_a=-1; \]

\textit{b}) The (regular) surfaces for which $p_g=p_a=1$ with a canonical curve of order zero are defined by the value $P_2=1$ of the bigenus (Chapter~VII, \S~2). On the other hand, the surfaces of this family that have linear genus $p^{(1)}=1$ and have a (pure) canonical curve of order greater than zero, since they have $P_2>1$, will also contain a (linear) pencil of elliptic curves, either bicanonical or components of bicanonical curves;

\textit{c}) The surfaces for which $p_g=1$ with a canonical curve of order zero have arithmetic genus $p_a=1$ or $p_a=-1$ (Chapter~IX, \S~8). If $p_a=-1$ they also have linear genus $p^{(1)}=1$, and are \Pg{448}hyperelliptic surfaces, or elliptic surfaces with a pencil of elliptic curves, according as $P_4=1$ or $P_4>1$ (\S~4);

\textit{d}) The surfaces for which $p_g=1$, $p_a=0$ and $p^{(1)}=1$ (which by \textit{c})\Sic{322} must contain a canonical curve of order greater than zero) have an elliptic pencil of paracanonical curves, and hence have bigenus $P_2>1$.

Of these propositions, \textit{b}) and \textit{c}) recall what we already know, so it will suffice to prove \textit{a}) and \textit{d}), which bring in something new.

Since proposition \textit{a}) has already been established for elliptic and hyperelliptic surfaces, it is enough to prove it on the supposition that the surface $F$ (of genus $p_g=1$) has no continuous group of transformations into itself. (Further on, in \S~8\Sic{323}, this proposition will appear as a special case of a more general theorem according to which the arithmetic genus of surfaces not birationally equivalent to ruled surfaces always satisfies $p_a\ge-1$.)

Let $F$ be a surface of genus $p_g=1$ that admits no continuous group of transformations, and let $q=p_g-p_a$ be its irregularity. We want to reduce to a contradiction the supposition that
\[ q>2, \]
that is,
\[ p_a<-1. \]

To this end, assuming $q>2$, consider the Picard variety $V_q$ corresponding to an $\infty^q$ continuous system of inequivalent curves $C$ taken on our $F$. As we have seen (Chapter~IX, \S~11), if $F$ contains no irrational pencil of curves $K$, an $\infty^1$ series of curves $C$ of $\{C\}$ leads to the construction, within that $V_q$, of a simple or multiple surface identical to $F$. In fact, to show that $p_g\ge q$, we may suppose there is in $V_q$ a simple surface identical to $F$. For in the case of a multiple surface, recalling the \textit{remark} in \S~4, we see that if this surface admits a continuous group of transformations into itself while $F$ has no such group, then the arithmetic genus of $F$ satisfies $p_a\ge0$, and consequently $p_g\ge q$ for $F$ itself.

Let there be, then, in $V_q$ a surface identical to $F$ (which we again denote by $F$) that admits no continuous group of transformations into itself. The $\infty^q$ transformations of $V_q$ take our $F$ into an $\infty^q$ series of analogous surfaces, say $\{F\}$. For simplicity, first suppose $q=3$. Since $V_q=V_3$ has geometric genus one, the characteristic $\infty^2$ linear system of $F$, cut out on an $F$ by the infinitely near surfaces, will consist of special curves (residual to the intersection with the canonical variety of $V_3$ and hence canonical), so for $F$ we have
\[ p_g\ge3. \]

\leavevmode \Pg{449}The argument extends to the case $q>3$. In this case we take within the series $\{F\}$ an $\infty^{q-3}$ series of surfaces $F$ that makes up a variety $V_{q-1}$, and suppose, in general, that this variety is contained in a linear system $|V_{q-1}|$ of dimension $r$ (as large as we please). We then construct the $\infty^{r+q}$ continuous system $\{V_{q-1}\}$ generated by $|V_{q-1}|$ under the $\infty^q$ transformations of $V_q$. This continuous system has a characteristic $\infty^{r+q-1}$ linear system of special or canonical varieties, cut out on a $V_{q-1}$ by the infinitely near varieties. Thus these $V_{q-1}$ have genus
\[ P\ge r+q. \]

Now let us find the dimension of the family of $V_{q-1}$ of $\{V_{q-1}\}$ that contain an $F$. There are $\infty^q F$, and $\infty^{r+q}V_{q-1}$ each containing $\infty^{q-3}F$, so that the dimension of the system $\{F\}$ is given (in the least favorable case) by
\[ r+2q-3-x=q, \]
where $x$ denotes the dimension of the system of $V_{q-1}$ containing an $F$: $x=r+q-3$. It follows that the characteristic system of $\{V_{q-1}\}$ in a $V_{q-1}$\Sic{324} cuts out on an $F$ contained in it a (special or canonical) linear system of dimension at least
\[ r+q-1-(x-1)=3. \]

We therefore conclude that the genus of $F$ satisfies
\[ p_g\ge4. \]

In conclusion, we have proved that a surface $F$ of genus $p_g<3$ that does not contain an irrational pencil of curves cannot have irregularity
\[ q>2. \]
In particular an $F$ of genus $p_g=1$ will have arithmetic genus
\[ p_a\ge-1. \]

The conclusion extends to the case where $F$ contains an irrational pencil of curves $(C)$: computing the Zeuthen--Segre invariant for this pencil gives
\[ \begin{aligned} \Delta-4&\le12p_a\Sic{325}-p^{(1)}+9,\\ 12(p_a+1)-p^{(1)}+1&\ge0\Sic{326},\\ p_a&\ge-1, \end{aligned} \]
and for $p_a=-1\Sic{327}$, $p^{(1)}=1$. \NP{} We prove theorem \textit{d}) as follows.

Consider on $F$ an (irreducible) linear system $|C|$ of some genus $\pi$.

Its adjoint system $|C'|$ will have dimension
\[ p_a+\pi-1=\pi-1 \]
\Pg{450}and will cut out on a $C$ a series $g^{\pi-2}_{2\pi-2}$, of deficiency one, contained in the canonical series. Moreover, $|C'|$ will be contained in an $\infty^1$ series of para-adjoint linear systems $|\overline{C}'|$, likewise cutting out on $C$ a series $g^{\pi-2}_{2\pi-2}$. Thus there will be an elliptic paracanonical curve defined as the difference
\[ \overline{C}'-C, \]
and the analogous paracanonical curves $K$ will form an elliptic pencil on $F$. We may add that every curve $2K$ will therefore belong to a linear system at least $\infty^1$, and so $P_2>1$. \Qed{Q.E.D.}

\textit{Remark.} -- An example of a surface with genera $p_a=0$, $p_g=1$, $p^{(1)}=1$ and with an elliptic pencil of elliptic curves is given by the simplest paraelliptic surfaces, which we encountered in \S~11 of Chapter~X.

It may be interesting to study and classify the surfaces with $p_a=0$ and $p_g=1$ having linear genus $p^{(1)}=1$, or even $p^{(1)}=2\Dots$

The results can be summed up by saying: \textit{The surfaces not birationally equivalent to ruled surfaces $(P_{12}>0)$ that have a canonical or pluricanonical curve of order zero} (and hence linear systems without base points of genus $\pi$ and degree $n=2\pi-2$) \textit{are defined by the condition}
\[ P_{12}=1, \]
\textit{which implies}
\[ p^{(1)}=1 \]
\textit{and gives rise to the following families:}

1) \textit{$p_g=0$ and $p_a=0$, regular surfaces with a bicanonical curve of order zero $(P_2=1)$, represented by the surface of the sixth order that passes doubly through the edges of a tetrahedron} (Chapter~VII, \S~1);

2) \textit{$p_g=0$ and $p_a=-1$, elliptic surface of the types} $\mathrm{I}_a\ \mathrm{I}_b\ \mathrm{II}_a\ \mathrm{II}_b\ \mathrm{III}_a\ \mathrm{III}_b\ \mathrm{III}_c$ (Chapter~X, \S\S~16--19); \NP{} 3) \textit{$p_g=1$ and $p_a=1$ $(P_2=1)$, regular surfaces with genera equal to one} (Chapter~VII, \S~2);

4) \textit{$p_g=1$ and $p_a=-1$ $(P_4=1)$, hyperelliptic surfaces} (\S\S~4 and 6 of this chapter).

\Sec{sec.XI.6}{6}{Note on the geometric theory of hyperelliptic surfaces.}{Note on the geometric theory of hyperelliptic surfaces}

Among the families of surfaces with $P_{12}=1$, numbered 1) 2) 3) 4) at the end of the preceding section, we should distinguish the surfaces of genus $p_g=1$ on the one hand, namely 3) and 4) ($p_g=1$, \Pg{451}$p_a=1$ and $p_a=-1$), and the surfaces of genus $p_g=0$ on the other (regular with $P_2=1$, or elliptic), namely 1) and 2). The latter make up a finite number of families, each with a certain number of moduli: to be precise, 10 moduli for 1), 2 moduli or 1 modulus for 2). The surfaces 3) and 4), on the other hand, give rise to \textit{infinitely many families}, distinguished by the values of (at least) one arithmetic character, each with a certain number of moduli.

This was proved for the surfaces with all genera equal to one (those in 3)) in Chapter~VII, \S~2\Sic{328}, but it also holds for the hyperelliptic surfaces 4), as we must explain here. \NP{} The \textit{classification of hyperelliptic surfaces} follows first of all, from the transcendental point of view, from their parametric representation by 4-fold periodic functions of two independent variables\Note{1}{s239R-1}{Cf., for example, \textsc{Enriques--Chisini}, \textit{Lezioni.} Book~VI, Chapter~III, \S~39 (vol.~IV, p.~242).}. Their primitive normal periods can be reduced to the table
\[ \begin{tabular}{cccc} $1$ & $0$ & $g$ & $h$ \\ $0$ & $\dfrac{1}{\delta}$ & $h$ & $g',$, \end{tabular} \]
where $\delta$ is an integer character (the so-called \textit{divisor} of the corresponding surfaces). Now for $\delta=1$ we have the \textit{type surface}, the Jacobian surface $F_j$, which represents the variety of \textit{pairs of points of the curve of genus two}. For $\delta>1$, on the other hand, we have an $F_j$ taken $\delta$-fold without a branch curve, or an involution of order $\delta$ on the same surface $F_j$.

The classification of hyperelliptic surfaces thus arrived at has an algebraic-geometric meaning, and so the problem arises of justifying it from that point of view. Let us say briefly what lines of thought this leads us to. \NP{} First we can determine the characters of the Jacobian surface $F_j$:
\[ p_g=1,\qquad p_a=-1 \]
and a canonical curve of order zero (hence $P_4=1$). We do this by representing $F_j$ on the double Kummer surface, of the fourth order with 16 double points, as we saw in \S~8 of Chapter~V\Note{2}{s239R-2}{Cf. also \textsc{Enriques--Chisini}, \textit{Lezioni.} Book~VI\Sic{330}, Chapter~III, \S~40 (vol.~IV, p.~246\Sic{331}).}. This representation rests on knowing the (involutory) transformations of the second kind of the variety of pairs of points of the curve $C$ of genus two. We get these transformations by associating \Pg{452}pairs residual to one another with respect to a $g^2_4$ taken on $C$. An involution defined in this way is birationally identical to a Kummer surface of the fourth order with 16 double points corresponding to the 16 pairs of points of $C$ that come from bisecting the $g^2_4$.

Now on the Jacobian surface $F_j$ the products of these involutions $I$ give rise to the transformations of a continuous abelian group $\Gamma$, and there are cyclic transformations of $\Gamma$ that generate finite groups $G_\delta$ contained in it. Such a $G_\delta$ (say, for example, a cyclic $G_\delta$) gives rise on $F_j$ to an involution $I_\delta$ of order $\delta$ without double points, to which in general corresponds a hyperelliptic surface $F_\delta$ different from $F_j$. In this way we get the hyperelliptic surfaces of divisor $\delta>1$. And we can see that they can also be produced starting from $F_j$ taken $\delta$-fold without a branch curve. For this we need to see that the groups of an involution $I_\delta$ can be used to construct an involution of higher order, say $r\delta$, that turns out to be birationally identical to $F_j$.

What we have said outlines a \textit{geometric theory of hyperelliptic surfaces} based on the study of the cyclic transformations belonging to the group $\Gamma$ of the Jacobian surface $F_j$. Such a study is an extension of the study of cyclic involutions on elliptic curves developed in the ``Lezioni'' of \textsc{Enriques--Chisini}\Note{1}{s240L-1}{Book~V, Chapter~III, \S\S~27--28 (vol.~III, pp.~251--298).}.

But looking at hyperelliptic surfaces from the geometric point of view also puts us in front of some other interesting problems.

Indeed, we have proved (Chapter~IX, \S~9) that an abelian variety $V_q$ can be taken to be identical to a simple or multiple variety contained imprimitively in the Jacobian variety $V_p$ corresponding to a curve of genus $p\ge q$. But in general we cannot always take $p=q$, because the number of moduli on which $V_q$ depends is greater than the number, $3q-3$, for curves of genus $q$\Note{2}{s240L-2}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~III, \S~33 (vol.~III, p.~355) and Book~VI, Chapter~III, \S~35 (vol.~IV, p.~216).}. Now the transcendental theory shows us that hyperelliptic surfaces (with a given divisor) depend on \textit{three moduli}, and so they all reduce to the type of the Jacobian surface $F_j$, simple or multiple, and in the latter case also to involutions (without double points) on $F_j$.

We can see this from the geometric point of view in the way we shall briefly indicate. On a hyperelliptic surface $F$ (for which $p_a=-1$), a curve of genus $\pi$ belongs in general to a linear system of dimension $\pi-2$, which will contain \Pg{453}a finite number of curves $C$ with $\pi-2$ double points, and thus of genus two.

By means of the transformations of the first kind of $F$ belonging to the group $\Gamma$, we thus get on $F$ an $\infty^2$ continuous system $\{C\}$ of curves of genus two, birationally identical to one another, whose \textit{three moduli} give the moduli of $F$. Now a $C$ of this system is invariant under \textit{one} (involutory) transformation of the second kind\Note{1}{s240R-1}{In the parametric representation of the group $\Gamma$, a transformation of the second kind can be made to correspond to the one taking a $\pi$ of $\Gamma$ to its inverse $\pi^{-1}$. It is easy to see that, even if the curve $C$ of genus two has singular transformations into itself, there cannot be more than one transformation of the second kind of $F$ that leaves it invariant.} of $F$, which induces its $g^1_2$ on $C$. So the group $\Gamma$ is birationally identical both to the surface $F$ (conceived as a locus of points) and to the system $\{C\}$ regarded as an $\infty^2$ variety of elements (curves $C$). It follows that $F$ is birationally identical to the $\infty^2$ series of groups of points cut out by the curves of $\{C\}$ on a particular $C$. If the groups of this series are all inequivalent, $F$ turns out to be identical to the Jacobian surface corresponding to this $C$. If instead for each group of the series there are a certain number $\delta$ of equivalent groups, the hyperelliptic \textit{surface} $F$ turns out to be birationally \textit{identical to an involution $I_\delta$ of order $\delta$ on the Jacobian surface.} \NP{} This theorem takes on an interesting geometric meaning in connection with various ways of constructing hyperelliptic surfaces. Indeed, a hyperelliptic surface can be constructed starting from the Jacobian variety corresponding to a curve $C_p$ of genus $p$. When two abelian integrals reducible to 4 periods are found on this $C_p$ (according to \textsc{Castelnuovo}'s geometric interpretation of the Picard--Poincaré theorem)\Note{2}{s240R-2}{Cf.~\textsc{Enriques--Chisini}, \textit{Lezioni.} Book~VI, Chapter~III, \S~38 (vol.~IV, p.~234).}, the corresponding Jacobian variety $V_p$ will contain an $\infty^2$ algebraic subgroup of the group $\Gamma$ of transformations of the first kind, and we thus have an abelian variety (that is, a hyperelliptic surface) contained imprimitively in $V_p$. The preceding theorem tells us that the hyperelliptic surfaces constructed in this way can also be found as simple or multiple Jacobian surfaces, or as involutions on Jacobian surfaces, corresponding to the curve of genus $p=2$.

It helps to illustrate this property in the simplest case, that of the hyperelliptic surfaces contained imprimitively in the Jacobian variety $V_3$ corresponding to a curve $C_3$ of genus three. Here the group $\Gamma$ of transformations of the \Pg{454}first kind of $V_3$ contains two complementary algebraic subgroups: a $\Gamma_2\ \infty^2$ giving rise to a family of imprimitivity made up of $\infty^1$ hyperelliptic surfaces $F_2$, and a $\Gamma_1\ \infty^1$ giving rise to a family of imprimitivity made up of $\infty^2$ elliptic curves $C_1$, with the $F_2$ and the $C_1$ meeting in a certain number of points. And it is easy to prove that each $C_1$ is a one-valued rational image of $C_3$, that is, it corresponds to an elliptic involution $\gamma_n^1$ (of some order $n$) belonging to $C_3$.

We can therefore construct a hyperelliptic surface $F_2$, contained imprimitively in a Jacobian variety $V_3$, starting from a curve $C_3$ of genus three having an elliptic involution $\gamma_n^1$. For this it suffices to construct the $C_3$ corresponding to a cubic $K$ taken $n$-fold, on which we choose at will 4 branch points with the corresponding permutations of the branches\Note{1}{s241L-1}{Cf. the existence theorem for multiple curves in \textsc{Enriques--Chisini}, \textit{Lezioni.} Book~V, Chapter~IV, \S~38 (vol.~III, p.~427).}. Note that the $C_3$ containing an elliptic $\gamma_n^1$ will depend on 4 moduli: the absolute invariant of $K$ and the \textit{distances} of 3 branch points from the remaining one, on the same elliptic curve $K$.

Once we set aside the absolute invariant of $K$, which corresponds to that of the $C_1$ on $V_3$, there remain 3 moduli belonging to the complementary surfaces $F_2$.

We may add that the Jacobian $V_3$ constructed above will in general contain an involution made up of the groups of points in which the $F_2$ and the $C_1$ meet. The variety $\overline{V}_3$ representing these groups, which is a one-valued rational image of $V_3$, will be the Jacobian variety of a curve of genus 3 degenerate into an elliptic curve and a curve of genus two. Thus (in agreement with the theorem stated above) the hyperelliptic surfaces $F_2$ that form a system of imprimitivity for the group of transformations of the first kind of $V_3$ turn out to be birationally identical to an involution on one of the analogous $\overline{F}_2$, which is the Jacobian surface corresponding to the curve of genus two just mentioned.

These few indications should suffice to point out the interest, beauty, and wealth of the properties that belong to hyperelliptic surfaces.

We shall add only that the study of irregular hyperelliptic involutions on a hyperelliptic surface $F$ (and especially on the Jacobian surface $F_j$) extends naturally to other involutions, either irregular elliptic ones or regular ones with genera equal to one, which can belong to $F$ and lead to surfaces that still have a \Pg{455}parametric representation by hyperelliptic functions \textit{of rank} $r>1$\Note{1}{s241R-1}{Here each point of the surface corresponds to $r$ points within the period prismatoid.}.

The irregular elliptic involutions (which belong to an $F$ with particular moduli) give rise to the elliptic surfaces with $p_a=-1$, $p_g=0$ and $P_{12}=1$, having a virtual canonical curve of order zero, as already mentioned in \S\S~16--19 of Chapter~X.

The regular involutions of order 2 belonging to a hyperelliptic surface of divisor $\delta\geq1$ lead in general to surfaces (hyperelliptic in the extended sense) of rank $r=2$, namely: for $\delta=1$, to Kummer surfaces of the fourth order with 16 double points (Chapter~V, \S~8); and for $\delta>1$, to a series of analogous surfaces of order $n=2\pi-2$, with canonical hyperplane sections of genus $\pi$ in the space $S_\pi$ $(\pi=4,5,6,\Dots)$, and with 16 double points. But for particular moduli there are also \textit{singular regular involutions} on an $F$, which are generated by a finite group of birational transformations of that $F$. On the basis of this mode of generation (proved by \textsc{Enriques--Severi}), they have been classified in full in the memoirs already cited, which complement one another, by \textsc{Enriques} and \textsc{Severi}\Note{2}{s241R-2}{\textit{\Lang{french}{Mémoire sur les surfaces hyperelliptiques.}} Acta Mathemat., vols.~32 and 33 (1908).} and by \textsc{Bagnera} and \textsc{De Franchis}\Note{3}{s241R-3}{\textit{\Lang{italian}{Le superficie algebriche le quali ammettono una rappresentazione parametrica mediante funzioni iperellittiche di due argomenti.}} Memorie della Soc. It. d. Scienze (detta dei XL), 1908.}. \NP{} Finally, we recall that this line of thought extends from hyperelliptic surfaces to regular surfaces with all genera equal to one, on which we can also find regular involutions of the same genus $p_g=1$ (or with $p_g=0$ and bigenus $P_2=1$), generated by a finite group of birational transformations. In this connection it will suffice to mention the interesting work of the Belgian school, and especially of \textsc{Godeaux}.

\Sec{sec.XI.7}{7}{General classification of the algebraic surfaces\Note{4}{s241R-4}{Cf.~\textsc{Enriques}, \textit{\Lang{italian}{Sulla classificazione delle superficie algebriche in particolare di genere lineare $p^{(1)}=1$.}} Rendic. Acc. Lincei, February 1914.}.}{General classification of the algebraic surfaces}

We are now in a position to bring together the main results of the theory of surfaces in a general classification of algebraic surfaces according to the value of the twelfth genus $P_{12}$. We can refine this classification further as we go on, as we shall see in \S\S~8 and 9.

\leavevmode \Pg{456}We distinguish algebraic surfaces by the values of $P_{12}$ and, secondarily, by the (absolute) linear genus $p^{(1)}$.

We shall have \textit{four large families of surfaces}:

$A)$ \textit{for $P_{12}=0$, surfaces birationally equivalent to ruled surfaces} (rational or not);

$B)$ \textit{for $P_{12}=1$, surfaces with a canonical curve}, effective or virtual, \textit{of order zero};

$C)$ \textit{for $P_{12}>1$ and $p^{(1)}=1$, surfaces containing infinite linear systems of canonical or pluricanonical curves composed with the elliptic curves of a pencil};

$D)$ \textit{for $P_{12}>1$ and $p^{(1)}>1$, surfaces admitting canonical or pluricanonical surfaces as projective models.}

Let us recall and explain the \textit{fundamental and characteristic properties} that distinguish these four families of surfaces:

$A)$ $P_{12}=0$. Surfaces birationally equivalent to ruled surfaces (rational or not). They have linear systems of curves of genus $\pi$ and degree $n>2\pi-2$, infinitely many exceptional curves that cannot be eliminated, rational $\infty^1$ groups of transformations, and continuous series of birational transformations into themselves not forming a group. They are divided into

$A')$ rational (regular) surfaces characterized by the conditions
\[ p_a=P_2=0, \]
and

$A'')$ irrational ruled surfaces, for which
\[ p_a<0. \]
The ruled surfaces of genus $p=-p_a>1$ are characterized (as we shall see in \S~8) by the single condition
\[ p_a<-1, \]
while the ruled surfaces of genus $p=1$ are distinguished from the properly elliptic surfaces with $p_a=-1$ by having $P_4=P_6=P_{12}=0$. \NP{} $B)$ $P_{12}=1,\ p^{(1)}=1$ ($p_a\geq-1$). Surfaces having a canonical or pluricanonical curve of order zero. For every system without base points of genus $\pi$ and degree $n$, on the surface after its exceptional curves have been eliminated, we have
\[ n=2\pi-2. \]
Thus in general we get, as projective images of this type, surfaces $F_n$ with plane or hyperplane sections of genus $\pi$ and order $n=2\pi-2$, in a space of $r=\pi,\ \pi-1$ or $\pi-2$ dimensions (the three values of $r$ corresponding in order to the three cases $p_a=p_g=1$, $p_a=p_g=0$, and $p_a=-1$).

The surfaces $F_n$ of family $B)$ fall into two categories:

$B')$ surfaces with canonical (plane or hyperplane) sections, of geometric genus $p_g=1$ and arithmetic genus $p_a=1$ or \Pg{457}$p_a=-1$, that is, regular surfaces with all genera equal to one (Chapter~VII, \S~2) and hyperelliptic surfaces;

$B'')$ surfaces whose sections are not canonical curves but represent linear series that come from dividing by $s$ the $s$-canonical series ($s=2,3,4,6$).

These are the regular surfaces of genus $p_a=p_g=0$ and $P_2=1$ ($P_3=0$) that reduce to the sextic $F_6$ passing doubly through the edges of a tetrahedron (Chapter~VII, \S~1), and the elliptic surfaces with $p_a=-1$ and $p_g=0$ containing a linear pencil of elliptic curves, which we divided into seven types $I_a\,I_b\,II_a\,II_b\,III_a\,III_b\,III_c$ in \S\S~16--19 of Chapter~X. \NP{} The difference between the surfaces $B'$ and $B''$ is this: while the $B''$ give rise to a finite number of types, the $B'$ give rise to infinitely many families of surfaces, depending on (at least) one integer character that can take infinitely many values.

This was proved for the regular surfaces with all genera equal to one in \S~2 of Chapter~VII (where we also saw that each family has 19 moduli). But it is true also for hyperelliptic surfaces: alongside the Jacobian surface $F_j$ corresponding to the curve of genus two, there are infinitely many others corresponding to involutions of order $\delta$ on $F_j$, or to $F_j$ taken $\delta$-fold without a branch curve, each class being defined within its family by 3 moduli (cf.~\S~6).

The surfaces $B''\Sic{336})$, on the other hand, give rise, as we said, to a finite number, exactly 8 families, clearly characterized and having the following moduli: the first (regular surfaces) has 10 moduli (Chapter~VII, \S~1), and the others (elliptic surfaces) have 2 moduli (the $I_a\,I_b$) or 1 modulus (the remaining families of harmonic or equianharmonic type). \NP{} We may add that the surfaces $B'')$ always contain pencils of elliptic curves and so are closer to the surfaces $C)$ than the $B'\Sic{337})$ are, since in general the latter do not contain such pencils. \NP{} $C)$ $P_{12}>1$ and $p^{(1)}=1$. Surfaces having a (rational or irrational) pencil of elliptic curves $K$, components of canonical or pluricanonical curves. Together with the $B'')$ these surfaces form the broad family of \textit{surfaces that contain a pencil of elliptic curves.}

As we saw in the regular case~(Chapter~VII, \S~4), these surfaces can be classified by certain integer characters, namely:

1) the arithmetic genus $p_a$;

2) the determinant $n$, that is, the order of the smallest group of points that can be determined rationally on a $K$;

\leavevmode \Pg{458}3) the number of curves of the pencil that reduce to a multiple curve; to which, in the irregular case, we add

4) the genus $\varrho$ of the pencil, which is in general (\textit{Remark}, Chapter~IX, \S~8)
\[ \begin{aligned} &\varrho=p_g-p_a\\ &\quad(p_a\geq0), \end{aligned} \]
but is
\[ \varrho=p_g-p_a-1 \]
when the surface contains, besides $(K)$, a second pencil of curves, an elliptic one. This case implies $p_a=-1$ and leads to elliptic surfaces.

For the regular surfaces $C)$ we saw that their infinitely many families, depending on the characters listed above, can be distinguished by the values of the plurigenera (Chapter~VII, \S~4).

These results seem to extend in large part to the \textit{irregular surfaces}: $p_a<p_g$. In any event, here is a \textit{subject for study} that we bring to the attention of young geometers.

$D)$ $P_{12}>1,\ p^{(1)}>1$. These surfaces, which we should take as the \textit{most general case}, differ from the preceding $A)\ B)$ and $C)$ in that, for given values of the characters $p_a,\ p_g,\ p^{(1)}$, they give rise to a \textit{finite number of families}, each containing a continuous system of classes depending on a \textit{certain number} of \textit{parameters} or \textit{moduli}. Indeed, to the surfaces $D)$ corresponds a type of canonical or pluricanonical surface, whose order is $p^{(1)}-1$ in the first case and a multiple of $p^{(1)}-1$ in the second. It gives a projective model of the surfaces themselves as viewed under birational transformations: classifying surfaces of a given order with certain given characters can lead only to a finite number of arithmetically distinct types.

We have already had occasion to study the \textit{general problem of classifying surfaces with $p^{(1)}>1$ in the regular case} (Chapter~VIII). The considerations we developed extend in large part to the case where we drop the hypothesis $p_a=p_g$; in any event, there is here a \textit{subject for research} for those who wish to pursue it. It is noteworthy that when we set out to construct the canonical or pluricanonical surfaces with given $p_g$ and $p^{(1)}$, we usually meet regular surfaces, and only by way of exception does the possibility of irregular surfaces arise. Thus the canonical surfaces for $p_a\geq4$ constructed in the first cases $p^{(1)}=5,6,7\Dots$ (Chapter~VIII) turn out to be regular. And likewise, the tricanonical surfaces for $p^{(1)}=2$ and the bicanonical surfaces for $p^{(1)}=3$ that are constructed for a $p_a>0$ by the procedure of \S\S~14--20 of Chapter \Pg{459}VIII seem to be necessarily regular too\Note{1}{s243R-1}{These considerations, supplemented by the theorems on simple integrals belonging to a surface, lead in general to the assertion that surfaces whose canonical system is not composed with the curves of a pencil, of irregularity $q\geq3$ with $p_a\geq0$, have linear genus $p^{(1)}\geq6p_a+4$; if instead $q=2$ and $p_a\geq0$, then $p^{(1)}\geq3p_a+4$. \NP{} Thus there would remain to be examined only the surfaces of irregularity $q=1$ having an elliptic pencil of curves (kindly communicated to us by G. \textsc{Castelnuovo}, November 1942).}. \NP{} We should add here that, by virtue of an inequality we discuss in the next section, the surfaces $D)$ (with $p^{(1)}>1$) all have arithmetic genus $p_a\geq0$.

\Sec{sec.XI.8}{8}{Surfaces of negative arithmetic genus.}{Surfaces of negative arithmetic genus}

We can refine the classification given in the preceding section on the strength of an inequality between the irregularity and the geometric genus. To this day no one has succeeded in proving it by algebraic-geometric means, so we must draw it from the transcendental theory (cf.~Historical note, p.~461\Sic{338}). The theorem is this: \textit{For every surface of genus $p_g$ and irregularity $q=p_g-p_a$ that does not contain an irrational pencil of curves, we have}
\[ p_g>2(q-2), \]
or equivalently
\[ p_g<2p_a+4. \]
Thus \textit{if $p_g\geq2p_a+4$, the surface contains an irrational pencil of curves $(C)$}.

The preceding inequality certainly holds if the arithmetic genus satisfies
\[ p_a<-1\quad(p_g\geq0). \]

We can therefore say that surfaces $F$ of arithmetic genus $p_a<-1$ contain an irrational pencil $(C)$, a pencil of genus $p>0$ made up of curves $C$ of some genus $\pi$. But it is easy to see that $\pi=0$, and so $F$ can be transformed into a ruled surface (of genus $p=-p_a$).

For this, let us argue by contradiction. If $\pi>0$, $F$ can be reduced to a surface free of exceptional curves, of absolute linear genus $p^{(1)}\geq1$. Then, computing its Zeuthen--Segre invariant for $(C)$, we find (as in Chapter~X, \S~4)
\[ \begin{aligned} &\Delta-4=12p_a-p^{(1)}+9,\\ &\Delta\geq0\\ &p_a\geq-1\ !. \end{aligned} \]

\leavevmode \Pg{460}We conclude, then, that \textit{surfaces of arithmetic genus $p_a<-1$ are all birationally equivalent to ruled surfaces} (of genus $p=-p_a$). In the theorem (Chapter~X, \S~4) giving the conditions $p_a=-p$ and $p_g=0$ for this, the condition $p_g=0$ is superfluous, since it follows from the other.

Set $p_a=-1$. If the surface $F$ has geometric genus
\[ p_g>1, \]
the inequality
\[ p_g\geq2p_a+4 \]
still holds, so $F$ has an irrational pencil of curves $C$ (of genus $\pi>0$). But for this pencil we find for the Zeuthen--Segre invariant
\[ \begin{aligned} &\Delta-4=12p_a-p^{(1)}+9\\ &\quad p_a=-1,\quad\Delta\geq0, \end{aligned} \]
and hence
\[ p^{(1)}=1. \]

Thus the condition $p^{(1)}=1$, which, in addition to $p_a=-1$ and $p_g>1$, characterizes elliptic surfaces (Chapter~XI, \S~4), is a consequence of the other two conditions. And since for $p_g=0$ and $p_a=-1$ we again have $p^{(1)}=1$ and $F$ turns out to be an elliptic surface (proper or improper), we can state that \textit{surfaces of arithmetic genus $p_a=-1$ and geometric genus $p_g\ne1$ are elliptic} (proper elliptic surfaces or ruled surfaces of genus one).

Finally, let us examine the case
\[ p_a=-1,\quad p_g=1. \]

In this case we saw (Chapter~XI, \S~4\Sic{339}) that $F$ is hyperelliptic (with $P_4=1$), or can be reduced to a hyperelliptic surface $\Phi$ taken as a multiple surface with an elliptic branch curve, in which case it is itself an elliptic surface (with $P_4>1$).

So we can complete the theorems established in \S~4 of Chapter~X, along the lines already announced there, by saying that:

\textit{Elliptic and hyperelliptic surfaces are characterized as a whole by the condition}
\[ p_a=-1 \]
(together with the conditions that exclude the improper elliptic surfaces birationally equivalent to ruled surfaces: $P_4+P_6=0$, or $P_{12}=0$).

\textit{The hyperelliptic surfaces} (which for particular moduli only are also elliptic---in two ways) \textit{are distinguished from the elliptic surfaces by the conditions}
\[ p_g=P_4=1 \]
(rather than
\[ p_g=1,\quad P_4>1). \]

\leavevmode \Pg{461}We can sum up our results in the theorem:

\textit{Surfaces of negative arithmetic genus} ($p_a<0$) \textit{are}:

1) \textit{birationally equivalent to ruled surfaces} (irrational).

2) \textit{or else elliptic or hyperelliptic surfaces} (in the latter case: $p_g=1$). \NP{} Or, in another form:

\textit{Negative arithmetic genus serves to define the whole family of nonrational surfaces that admit a continuous group of birational transformations.}

\textit{Historical note.} -- The fundamental inequality $p_g<2p_a+4$ for surfaces that do not contain an irrational pencil of curves follows, as we said, from transcendental considerations. Let us first point out that the genus $p_g$ of a surface $F$ is the number of linearly independent double integrals of the first kind belonging to $F$, and that the irregularity $q$, on the other hand, is the number of simple integrals of the first kind of the same $F$. Recall also that \textsc{Noether} pointed out how one can ``construct a double integral of the first kind from two simple integrals that are not functions of one another''.

Now if the surface $F$ has two simple integrals, $I_1$ and $I_2$, that are functions of one another, this means that $F$ contains an irrational pencil of algebraic curves $C$ on which $I_1$ and $I_2$ remain constant.

This observation first occurred to \textsc{Castelnuovo} in connection with surfaces of genus $p_g=0$ (cf.~Chapter~IX, \S~6). It occurred later (1905), for surfaces of any genus $p_g$, to \textsc{De Franchis}\Note{1}{s244R-1}{\textit{\Lang{italian}{Sulle superficie algebriche le quali contengono un fascio irrazionale di curve,}} Rendic. Circolo Mat. di Palermo (April 25, 1905).}, \textsc{Castelnuovo}\Note{2}{s244R-2}{\textit{\Lang{italian}{Sulle superficie aventi il genere aritmetico negativo.}} Ibid., May 14, 1905 (Memorie scelte, XXVII, p.~501).}, and \textsc{Enriques}\Note{3}{s244R-3}{\textit{\Lang{italian}{Sulle superficie algebriche che ammettono un gruppo continuo di trasformazioni ecc.}} (Ibid., May 14, 1905).}, who saw in it the right means of studying the classification of surfaces of genus $p_a<0$.

The relation between the genus $p_g$ and the irregularity $q$, or between $p_g$ and $p_a$, was made precise and proved in the simplest way by \textsc{Castelnuovo} in the inequality already given,
\[ p_g<2p_a+4, \]
valid for surfaces $F$ that do not contain an irrational pencil of curves. Meanwhile, on the strength of this relation, \textsc{De Franchis} \Pg{462}stated that the surfaces $F$ of genus $p_a<-1$ have an irrational pencil of curves\Note{1}{s245L-1}{Let us add that \textsc{De Franchis} (making an earlier result, from 1904, more precise) showed that ``\textit{every irregular double plane has an elliptic or hyperelliptic pencil of curves}''.}, while \textsc{Castelnuovo} and \textsc{Enriques}, using an argument already employed under the hypothesis $p_g=0$ (Chapter~X, \S~4), saw that these \textit{surfaces are birationally equivalent to ruled surfaces of genus $p=-p_a$ $(>1)$}.

Finally, \textsc{Enriques} carried the analysis of the surfaces for which $p_a=-1$ further and succeeded in showing that they are elliptic or hyperelliptic surfaces.

The developments we have discussed were followed by the important work of A. \textsc{Rosenblatt}\Note{2}{s245L-2}{\textit{\Lang{french}{Sur les surfaces irrégulières ecc.}} Rendic. Circolo Mat. di Palermo, 1913.} and A. \textsc{Comessatti}\Note{3}{s245L-3}{Rendic. Acc. Lincei, 1919, and \textit{\Lang{italian}{Intorno alle superficie algebriche irregolari ecc.}} Rendic. Circolo Mat. di Palermo, vol.~XLVI, 1922.}, who give the classification of surfaces for which
\[ p_g\geq2p_a+4. \]

As early as 1913, \textsc{Rosenblatt} saw that they can be reduced to a few types. \textsc{Comessatti} (1919 and 1922) takes up \textsc{Castelnuovo}'s analysis again, treating the more general problem of ``determining the relations in finite terms among several functions of two variables when their pairwise Jacobians satisfy a sufficient number of homogeneous linear equations with constant coefficients''.

From this he derives, in particular, the classification of algebraic surfaces for which
\[ p_g\geq2p_a+4, \]
proving that they belong to the following types:

1) ruled surfaces of genus $p>1$;

2) elliptic surfaces with $p_g>1$ and $p_a=-1$;

3) surfaces representing pairs of points of two curves of genera 2 and $\pi$: $p_g=2\pi,\ p_a=\pi-2$;

4) certain surfaces of linear genus $p^{(1)}=1$ with $p_a\geq0$.

It would be good to find an algebraic-geometric proof of these brilliant results too, as of \textsc{Castelnuovo}'s inequality.

\Opens{463}%
\Sec{sec.XI.9}{9}{Summary of the refined classification.}{Summary of the refined classification}

The theorems we have given on surfaces of negative arithmetic genus let us refine the general classification of surfaces. In particular, they imply that for $p^{(1)}>1$ we must have $p_a\geq0$.

This deduction has a general significance: for the surfaces $D$ ($P_{12}>1,\ p^{(1)}>1$), since $p_a\geq0$, we get a bicanonical system of dimension $P_2-1=p_a+p^{(1)}-1$, and so for $p^{(1)}>3$ we have $P_2-1\geq3$. Thus, apart from a doubt that needs to be examined critically\Note{1}{s245R-1}{As we did for regular surfaces in \S\S~18--20 of Chapter~VIII\Sic{340}.} about the reducibility of the bicanonical curves, the surfaces for which $p^{(1)}>3$ admit a bicanonical surface as a projective model (which in particular cases may be multiple).

We see, then, the particular interest of having a complete classification of surfaces for which $p^{(1)}=2$ and $p^{(1)}=3$, to which the studies we presented in \S\S~14--20 of Chapter~VIII refer. This is all the more so if it turns out that for these surfaces (apart perhaps from a few exceptions) the hypothesis of regularity that we assumed a priori in our studies holds a posteriori\Note{2}{s245R-2}{Cf. the footnote at the end of \S~7 of this chapter.}.

Let us sum up the more precise results reached in the general classification of algebraic surfaces, using also a few formulas whose meaning was explained above, in \S~7.
\[ \begin{aligned} &\begin{tabular}{@{}l@{}l@{}} \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.365\linewidth}@{}} $P_{12}=0$: ruled surfaces $n>2\pi-2$, exceptional curves that cannot be eliminated, continuous family of transformations not forming a group. \end{tabular} & $\left\{ \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.58\linewidth}@{}} $p_a=0$ rational surfaces $(p_a=P_2=0)$\\ $p_a=-1$ elliptic ruled surfaces $(p_a=-1,$\newline $\qquad P_4=P_6=0)$\\ $p_a<-1$ ruled surfaces of genus $p=-p_a>1$. \end{tabular} \right.$ \end{tabular} \end{aligned} \]

\[ \begin{aligned} &\begin{tabular}{@{}l@{}l@{}} \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\linewidth}@{}} $P_{12}=1$: virtual canonical curve of order 0,\\ $\qquad n=2\pi-2$\\ $(p^{(1)}=1)$ \end{tabular} & $\left\{ \begin{tabular}{@{}l@{}l@{}} $p_g=1$ & $\left\{ \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.62\linewidth}@{}} $p_a=1,$ infinitely many families of surfaces $(p_a=P_2=1)$\\ $p_a=-1,$ infinitely many families of hyperelliptic surfaces of divisor $\delta=1,\ 2,\ \Dots$\newline $\qquad(p_a=-1,\ p_g=P_4=1).$ \end{tabular} \right.$ \\ $p_g=0$ & $\left\{ \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.62\linewidth}@{}} $p_a=0,$ surfaces of the sixth order passing doubly through the edges of a tetrahedron $(p_a=P_3=0,\ P_2=1).$\\ $p_a=-1,$ elliptic surfaces $I_a\,I_b\,II_a\,II_b$\newline $\qquad III_a\,III_b\,III_c$ $(P_2=0,1,\ P_4=0,1,$\newline $\qquad P_3=0,1,\ P_6\Sic{341}=0,1).$ \end{tabular} \right.$ \end{tabular} \right.$ \end{tabular} \end{aligned} \]

\Pg{464}\[ \begin{aligned} \begin{gathered} P_{12}>1\\ (n<2\pi-2) \end{gathered} \; \left\{ \begin{aligned} p^{(1)}=1\ &\left\{ \begin{aligned} &p_a=-1,\ \text{elliptic surfaces with a pencil}\\ &\quad\text{of genus }p_g\ \text{of elliptic curves}\\ &\quad(p_a=-1,\ P_4\ne1).\\[1ex] &p_a\ge0,\ \text{surfaces whose canonical and}\\ &\quad\text{pluricanonical curves are composed of the}\\ &\quad\text{elliptic curves of a pencil of genus}\\ &\quad p_g-p_a:\ \text{they depend on several arbitrary}\\ &\quad\text{integer characters.} \end{aligned} \right.\\[1ex] p^{(1)}>1\ &\left\{ \begin{aligned} &p_a\ge0,\ \text{surfaces that admit a projective}\\ &\quad\text{model, canonical }(p_g>3)\ \text{or}\\ &\quad\text{bicanonical }(p^{(1)}>3)\ \text{etc.: a finite}\\ &\quad\text{number of types for a given value of}\\ &\quad p^{(1)}. \end{aligned} \right. \end{aligned} \right. \end{aligned} \]

At this point let us pause a moment, as on an Alpine climb one likes to rest on the peak one has reached and contemplate from there the spectacle that Nature sets before one's eyes.

Fifty years ago the study of these theories began in Italy, with little more than the outlines sketched by the genius of a forerunner (\textsc{Max Noether}). In those days, joking about the difficulties and exceptions they met at every turn, people used to say that, while algebraic curves (already brought together in a harmonious theory) are created by God, surfaces are the work of the Devil.

Now we see instead that it pleased God to create for surfaces an order of more hidden harmonies in which a wonderful beauty shines out, and that in them He wished---to say it with the Poet---\begin{verse} to leave a wider imprint\\ of His creative spirit. \end{verse}

The wealth of properties and the beauty, long hidden, that come to light here should give the Italian school of geometry or the mathematicians from other countries who helped discover them no cause for vain pride. Rather, they should awaken a feeling of reverence for that wonderful order of mathematical entities that thought finds before it and, as it were, gathers, like living species, from Mother Nature; and so nourish the faith of young researchers that behind the difficulties, the exceptions, the apparent inconsistencies, there really is in this world of entities a divine harmony, which the combined efforts of scholars will bring ever more clearly to light.

%% file: enriques_commentary_1.tex
\Banner{PART III}{Commentary}
\AtKey{comm-entry-1}\AtKey{comm-entry-2}%
\noindent This commentary follows the book section by section. It says, in modern terms, what Enriques proves and what he takes from earlier work, adds worked examples, and tells what is known today. Where a statement or a step in the book needs a correction, the commentary gives the complete reason: a calculation, an example, or a reference. Several of these points were seen by Enriques himself, who speaks about them openly in the text. It covers the Introduzione and all eleven chapters. It was written by AI models: ChatGPT (Pro mode; OpenAI) read the book page by page and wrote the text, and Claude Opus 5.5 and Claude Opus 5.6 (both at effort max; Anthropic) revised its wording. In Chapter VIII, Sections 7 and 18 and most of Sections 2, 3, 6, and 8, and in Chapter X the end of Section 17, are by Claude Opus 5.6.

The headings are those of the book. Below each heading stand the English title of the section and links to the page where it begins. Page numbers without a further reference are pages of the print of 1949. The misprints of the book have a list of their own in the appendix; the commentary mentions them where they matter for an argument.

\Entry{comm}{4}\chapter*{Introduzione}\markboth{Introduction}{}\addcontentsline{toc}{chapter}{Introduzione}\setcounter{section}{0}\setcounter{subsection}{0}\ChapterEnglish{Introduction}
\markboth{Introduction}{}
\label{enriques-introduzione}

\section*{Editorial setting and conventions}

The purpose of this commentary is to follow Enriques's mathematical development, section by section, while making explicit which arguments he completes, which he sketches, which he states without proof, and which he assumes from earlier work. These descriptions concern the argument at the cited place: a theorem can be true although the argument given for it at that place is incomplete, and a later proof is credited to a person only where a reference establishes this. All page references are to the book's original pagination.

Unless a singular local model is explicitly being discussed, \(X\) denotes a smooth, connected, projective surface over \(\mathbb C\), and \(Y\) a possibly singular projective image. Purely algebraic arguments often work over any algebraically closed field of characteristic zero; this does not authorize a positive-characteristic extension of separability, generic smoothness, Picard smoothness, vanishing, or classification results. Normalization separates branches and is finite; resolution may further require a birational modification. For the ordinary projection models of the Introduzione the normalization is already smooth. Enriques's instruction to separate the sheets over the double curve (p.~8) governs subsequent intrinsic statements.

We use \(D\sim E\) for linear equivalence and \(D\equiv E\) only for numerical equivalence. Enriques often writes \(\equiv\) for the former. The canonical divisor is always \(K_X\); the letter \(K\) in Chapter I's sums and auxiliary constructions remains an arbitrary divisor. Set \[
q(X)=h^1(X,\mathcal O_X),\qquad
p_g(X)=h^0(X,\mathcal O_X(K_X)),
\] \[
\chi(\mathcal O_X)=1-q(X)+p_g(X),
\] \[
p_a(X)=\chi(\mathcal O_X)-1=p_g(X)-q(X),\qquad
P_m(X)=h^0(X,\mathcal O_X(mK_X)).
\] For a divisor class, the same letter \(p_a\) has the different, explicitly indicated argument \[
p_a(D)=1+\frac{D^2+K_X\cdot D}{2}.
\] For an effective Cartier divisor this is \(1-\chi(\mathcal O_D)\), including reducible and nonreduced divisors. It is not generally the genus of the normalization. On a specified smooth model the relative linear genus is \(p^{(1)}=K_X^2+1\); the invariant version uses the smooth minimal model and is distinguished as \(\bar p^{(1)}\) when both occur, as in Chapter II, Section 6. In every formula with this number one has to say which model is meant. A ``pure'' canonical system means the canonical system on the minimal model, pulled back when appropriate, and does not mean that every fixed canonical component has been discarded.

A linear system is \(\mathbb P(V)\), for a nonzero subspace \(V\subset H^0(X,L)\); the complete system is \(|L|=\mathbb P H^0(X,L)\), with projective dimension \(-1\) if it is empty. Completeness is independent of generation at every point. With an assigned base cluster resolved by \(\pi:X'\to X\), its moving class is \[
M=\pi^*D-\sum_i m_iE_i^*,
\] where \(E_i^*\) are total exceptional transforms; fixed divisorial parts are removed separately. The effective degree is \(M^2\); the virtual degree is the square of the specified divisor class on its specified model. Neither is the projective order \(H\cdot D\) of a curve. Effective genus refers to the normalized general integral member; virtual genus refers to \(p_a(D)\), with the same assigned-point convention.

Enriques's \(S_r\) means \(\mathbb P^r\), and \(\infty^r\) means parameter dimension \(r\). An ``involution'' usually means the finite generic equivalence relation defined by a map and need not be a group action. ``Simple'' means generically birational. A ``fundamental curve'' is contracted by the specified system. ``Normal singularities'' are ordinary projection singularities, not normal local rings. His ``normal surface'' on pp.~25--26 refers to completeness of hyperplane sections on the chosen smooth or normalized model. The qualifications to these translations are developed in their respective sections.

Four distinctions will recur: the rational map versus the polynomials representing it; strict versus total transform; a complete intrinsic series versus the subseries actually cut by an auxiliary system; and a parameter count versus a proved genericity or transversality statement. ``General'' means in a suitable nonempty Zariski-open set of the indicated parameter space.

\subsection*{The prefaces and the irregularity problem}

Castelnuovo's preface stands on pp.~V--VIII. His principal mathematical assertion is that an irregular surface has continuous algebraic families of curves not contained in one linear system, and that this is characteristic of irregularity. He explicitly distinguishes the truth of the result from the inadequacy of Enriques's 1904 algebraic proof. He mentions Poincaré's transcendental work and points the reader to Chapter IX, while saying that he does not see how the route proposed there can yet be made rigorous. So the book itself says that a complete algebraic proof was still missing when it appeared.

Castelnuovo also reports that the manuscript was complete but the final proof corrections were unfinished when Enriques died; Pompilj and Franchetta undertook the editorial work, whose difficult parts could have required years rather than months (pp.~V--VI). The prefaces trace the exposition to the Enriques--Campedelli lecture volumes of 1932 and 1934 and to revision during racial persecution and war. Enriques explicitly records uncertainty about the publication of some Madrid submissions and incomplete access to the recent literature (p.~X). Castelnuovo recommends the algebraic and transcendental literature of Picard--Simart, Lefschetz, Zariski, Hodge, Poincaré, and Severi (p.~VII), without supplying a complete bibliography there.

The additional caution about Chapters VII, VIII, and X concerns detailed classifications and existence questions; no particular theorem is named. Castelnuovo's remarks about intuition, formalism, and the future of mathematics (pp.~VII--VIII) are historiographical judgments, not mathematical claims with proofs. His preface is dated January 1949. Enriques's own preface (pp.~IX--X) says the text attained its definitive form by April 1942 and was retained with limited bibliographic additions; it is dated September 1945. So the book does not take into account every result that was known in 1949 (Enriques, 1949, pp.~V--X).

Enriques identifies the four volumes of Enriques--Chisini and Conforto's \emph{Le superficie razionali} as prerequisites. The opening chapters cite them repeatedly for curve theory, infinitely near points, Lüroth's theorem, degeneration, and rational-surface examples. Their citations are preserved at the relevant places below. The opening chapters do not prove all of those results.

The contents, pp.~XI--XV, are also informative about scope. Canonical systems begin in Chapter II, numerical genus and surface Riemann--Roch in Chapter IV, and the principal irregularity discussion in Chapter IX. Consequently the cohomological apparatus used here is \textbf{modern explanatory context} for Chapter I and its forward references; it is not ascribed to these opening pages. The first-order Picard calculation is also concrete: transition functions of the form \(1+\varepsilon a_{ij}\) identify its tangent space with \(H^1(\mathcal O_X)\). In positive characteristic its tangent dimension need not equal the dimension of its reduced variety (Liedtke, 2008, Introduction and Section 2). The contents' expression \(p^{(1)}=6,5\) lists the two integral cases 6 and 5; it is not a fractional genus 6.5.

\subsection*{A precise form of the preface's assertion}

For a smooth projective complex surface, \(q(X)>0\) if and only if there exists a flat family of effective Cartier divisors over a connected reduced algebraic parameter scheme whose members are not all linearly equivalent. A stronger useful form is this: for a sufficiently positive divisor \(D\), the algebraically equivalent divisors near \(\lvert D\rvert\) form a smooth family of dimension
\[
\dim\lvert D\rvert+q(X).
\]

The proof uses the Picard variety, which is a smooth projective group of dimension \(q(X)\) in characteristic zero. Choose a Poincaré bundle \(\mathcal P\) on \(X\times\operatorname{Pic}^0(X)\). After tensoring with a sufficiently high power \(A\) of an ample bundle on \(X\), relative Serre vanishing gives vanishing of higher cohomology for all twists \(A\otimes\alpha\), uniformly in \(\alpha\in\operatorname{Pic}^0(X)\). Global generation, and then very ampleness, can be achieved uniformly as well. The pushforward of the twisted Poincaré bundle is therefore a vector bundle of constant rank. Its projective bundle of nonzero sections parametrizes effective divisors, with fiber \(\lvert A\otimes\alpha\rvert\). Distinct \(\alpha\)'s give distinct linear-equivalence classes. If \(q=0\), any map from a connected reduced parameter space to the discrete Picard scheme is constant, so a connected family stays inside one complete linear system. This proves both directions, including the existence assertion omitted by a mere tangent-space count.

The distinction between tangent directions and actual families matters. For a smooth divisor \(C\), the sequence
\[
0\longrightarrow\mathcal O_X\longrightarrow\mathcal O_X(C)
\longrightarrow N_{C/X}\longrightarrow0
\]
gives
\[
0\longrightarrow H^0(\mathcal O_X(C))/\mathbb C
\longrightarrow H^0(N_{C/X})
\longrightarrow H^1(\mathcal O_X)
\longrightarrow H^1(\mathcal O_X(C)).
\]

Thus the deficiency of the characteristic series of the \textbf{complete linear system} is
\[
\delta(C)=\dim\ker\{H^1(\mathcal O_X)\longrightarrow H^1(\mathcal O_X(C))\}\le q.
\]

For \(H^1(\mathcal O_X(C))=0\), it equals \(q\). But \(H^0(N_{C/X})\) is the tangent space to the divisor scheme: without a smoothness or unobstructedness argument, its elements need not integrate into actual nearby curves. That is the precise modern reason one cannot infer the full completeness theorem simply from infinitesimal intersections.

For attribution, Grothendieck's 1962 Picard-scheme exposés provide the algebraic framework; In Exposé 236, Proposition 2.10(iii) identifies the tangent dimension and establishes smoothness in characteristic zero. The earlier completeness discussion is in \textbf{Exposé 221, §§5.4--5.6}, as identified by Kleiman (2005, Remark 5.18). Mumford's \emph{Lectures on curves on an algebraic surface} (1966, pp.~157--159) treats the semiregular obstruction argument, and Kleiman's ``Completeness of the characteristic system'' (1973, pp.~304--310) gives a further algebraic treatment. Kleiman's 2005 exposition, Theorem 5.11, Corollary 5.14, and Remark 5.18, verifies the precise formulation and these attributions. These are replacements for identified logical steps, not a claim that each author corrected this particular sentence of the 1949 book. In positive characteristic the Picard scheme can be nonreduced, so its dimension and its tangent dimension \(h^1(\mathcal O_X)\) must be separated. The arguments here remain in characteristic zero.

The two prefaces are therefore candid about the work's scope. Over \(\mathbb C\) the irregularity assertion is true; the historical problem is the adequacy of the proposed proof. It is not a presently open theorem. The positive family just constructed also separates actual divisors from arbitrary first-order normal sections, an issue that returns in Chapter I, Section 13.

\section{Richiamo di nozioni elementari}
\label{enriques-intro-1}
\BookPages{sec.intro.1}{1}{Review of elementary notions}

\subsection{Equations, smoothness, and multiplicity}

An integral surface in affine three-space is a hypersurface \(f(x,y,z)=0\); its projective closure is defined by a homogeneous equation \(F(x_0,x_1,x_2,x_3)=0\). Irreducibility is assumed. Enriques also assumes the projective notions of degree, class, and polar surfaces, citing Enriques--Chisini, Book III, volume II (1918). In modern terms, degree is the intersection number with a general line. The class, in the nondefective situation, is the degree of the dual surface. A first polar has equation \(\sum a_i F_{x_i}=0\). Dual-defective cases require separate conventions for ``class''; no such classification is attempted here.

The line-intersection definition of a simple point must use a \textbf{general} line through the point, with intersection multiplicities counted. Tangent lines and lines contained in the surface are excluded. If the local expansion is
\[
f=f_m+f_{m+1}+\cdots,\qquad f_m\ne0,
\]
where \(f_i\) is homogeneous of degree \(i\) in local coordinates, then \(m=\operatorname{mult}_pX\). On a general line through \(p\), the local intersection multiplicity is \(m\); a degree-\(n\) hypersurface therefore has \(n-m\) residual intersections. Smoothness is equivalent to \(m=1\), or equivalently \(df(p)\ne0\). These are elementary facts; the book uses Bézout's theorem and the Jacobian criterion without proving them.

At a smooth point, choose coordinates so that \(f_z(p)\ne0\). The implicit function theorem gives \(z=g(x,y)\). Its Taylor polynomial through any prescribed order represents the corresponding jet of the surface. After placing the tangent plane at \(z=0\), the quadratic approximation is \(z=g_2(x,y)\), Enriques's osculating paraboloid. Algebraically the completed local ring is \(\widehat{\mathcal O}_{X,p}\simeq\mathbb C[[u,v]]\). This is a statement about local analytic or formal coordinates, not a claim that every smooth surface is rational or has a Zariski-open subset isomorphic to a plane. Enriques's formulation, to finite order, says exactly this.

Consequently, a curve germ on a smooth surface is a plane-curve germ in suitable local coordinates. Its embedded singularity can be described by a succession of blowups at proper and infinitely near points. Enriques explicitly refers to Enriques--Chisini, Book IV, volume II, for the omitted theory. An infinitely near point is a point on an exceptional divisor of an iterated blowup; an ``infinitesimal curve'' is not an extra reduced curve lying in the original surface.

\subsection{Ordinary and special multiple points}

At an ordinary point of an \(r\)-fold curve, the surface has \(r\) smooth local branches with distinct tangent planes. This describes an ordinary local configuration, rather than every multiplicity-\(r\) curve. Enriques immediately records the exceptions: branches may be tangent or merge into a higher-order branch, as along a cuspidal double curve. At an isolated multiplicity-\(r\) point, the projectivized tangent cone is \(V(f_r)\subset\mathbb P^2\). A line direction lies on that cone precisely when its intersection multiplicity is at least \(r+1\). Irreducibility or smoothness of the cone is an additional ordinary-case hypothesis. Reducible cones and cones supported on a repeated plane are explicitly allowed in the source.

One sentence requires a more substantial qualification. Page 2 says that a uniplanar double point has three distinct infinitely near double points. A doubled tangent plane alone does not imply this. Write, after a change of coordinates,
\[
f=z^2+g_3(x,y)+\text{terms involving }z\text{ or of higher order}.
\]

In the blowup chart \(x=t,\ y=tv,\ z=tw\), the strict transform begins
\[
w^2+t\,g_3(1,v)+\cdots=0.
\]

On the exceptional line, singular points occur at the zeros of the binary cubic \(g_3\). If that cubic has three distinct zeros, each yields an ordinary double point: locally the leading equation is \(w^2+c\,t(v-v_0)=0\), with \(c\ne0\). This proves the three-point assertion for the ordinary uniplanar case. The condition is needed. For example, \(z^2+x^3+y^4=0\) has a doubled tangent plane, but its first blowup has only one singular point over the origin: in the \(y\)-chart its equation is \(w^2+t u^3+t^2=0\), singular on the exceptional line only at \(u=0\). The test germ \(z^2+xy(x-y)=0\) gives the three simple roots explicitly. Chapter III, pp.~83--84, supplies the ordinary qualification that p.~2 leaves implicit.

The tacnode description is likewise a statement about general plane sections. A useful local test case is \(z^2+x^4+y^4=0\). A general plane section through the origin has a double point followed by a double infinitely near point. After blowing up, the strict transform is singular along the exceptional line: \(w^2+t^2(1+v^4)=0\) in one chart. This explains Enriques's ``infinitesimal double line.'' Special plane sections can degenerate further and should not be included in the generic formulation.

\section{Trasformazioni razionali}
\label{enriques-intro-2}
\BookPages{sec.intro.2}{2}{Rational transformations}

\subsection{The rational-map formulas and generic degree}

The displayed formulas
\[
(X,Y,Z)=\left(\frac{\varphi_1}{\varphi_0},
\frac{\varphi_2}{\varphi_0},\frac{\varphi_3}{\varphi_0}\right)
\]
describe a rational map. Projectively, the \(\varphi_i\) are homogeneous forms of a common degree, after homogenization and cancellation of common divisorial factors. ``Nondegenerate'' must mean dominant when Enriques counts a finite number of inverse images of a general point of the target three-space. The induced extension of function fields is then finite; in characteristic zero its degree is the number of distinct points of a general fiber. His ``involution of order \(n\)'' means the partition by these general fibers, not necessarily the orbit partition of a group of order \(n\). No group action is assumed or proved.

A surface chosen generally relative to this finite correspondence is not preserved by a nontrivial subcorrespondence. Its map to the image is therefore generically one-to-one. A clean formulation is that the off-diagonal relation in the fiber product meets \(f\times f\) in dimension at most one; hence it cannot identify the generic point of \(f\) with another point of \(f\). If the surface is instead saturated by all or part of the correspondence, the restriction can have degree \(m>1\). The image as a reduced variety remains a surface; the pushforward cycle has multiplicity \(m\). That is the modern meaning of ``a multiple surface.'' The page-3 phrase ``la trasformata di \(F\)'' should read ``di \(f\)'' in this sentence. The capital \(F\) is a slip of the print.

Enriques correctly distinguishes a birational map between surfaces from a Cremona transformation of their ambient three-spaces. A birational surface map need not extend to a birational map of the ambient spaces.

\subsection{Base loci, blowups, and branch separation}

The common zero set of the homogeneous coordinate sections is the base locus of the chosen presentation. One must first remove common factors; a common zero of a nonminimal presentation can be removable. At a genuine base point the map is resolved by a modification of the source. Over a smooth surface point, a point blowup introduces \(\mathbb P^1\); a succession of blowups introduces a configuration of rational curves. Its image on another birational model may be one curve, several curves, or a contracted configuration. Thus the introductory singular ``exceptional curve'' is preliminary terminology, refined later in Chapter I.

For an ordinary multiple curve with distinct branches, normalization separates the generic branches. Over a general multiplicity-\(r\) point, there are \(r\) distinct points of the normalization. Blowing up an isolated ordinary hypersurface point exposes its projectivized tangent cone as the exceptional curve; if this cone is smooth, the first blowup resolves the singularity along it. These assertions explain the source's ``generally,'' but are not true for an arbitrary collection of forms merely because they vanish at the center. The forms must generate an appropriate ideal and separate the directions or branches in question.

The phrase on p.~4 about reducing ``from \(r\) to \(r-1\) the neighborhood'' does not define a decreasing invariant. A blowup makes first-neighbor points proper points of the new surface; it need not lower the multiplicity. The preceding \(z^2+x^3+y^4\) example still has a double point after its first blowup. What the step shows is that one level of the infinitely near structure has been exposed; that the process ends needs a further argument. A second test germ, \(z^2+x^5+y^5=0\), likewise remains double after its first blowup: in the \(x\)-chart its strict transform is \(w^2+t^3(1+v^5)=0\).

\subsection{The five equations and what their count establishes}

For two points \(p=(x,y,z)\), \(q=(x',y',z')\) in the chart \(\varphi_0\ne0\), equality of their images is expressed by
\[
\varphi_i(p)\varphi_0(q)-\varphi_i(q)\varphi_0(p)=0
\quad(i=1,2,3),\qquad f(p)=f(q)=0.
\]

 They are five equations in six affine variables. The diagonal \(p=q\) is a two-dimensional component, and the expected dimension of the residual off-diagonal locus is one. Enriques also gives the ambient version in a footnote: the off-diagonal finite-correspondence relation is three-dimensional before intersecting the two copies of the surface.

This is an expected-dimension argument, not a theorem that every rational map creates a double curve. It requires proper intersection, exclusion of the diagonal and base-locus components, and generic finiteness. For an ambient birational map there may be no off-diagonal relation at all on its isomorphism locus. In scheme language, one works with the fiber product on the domain of definition, removes the diagonal there, and then takes closure; cross-multiplication without this restriction can add spurious components. General projection theorems justify the expected count in the setting subsequently used by Enriques.

The last observations are possibilities: special maps may create higher multiple curves or contract curves to isolated singularities. Contracting a curve does not invariably produce a singular point; the exceptional curve of a point blowup contracts to a smooth point, as Chapter I will emphasize.

\section[Superficie negli iperspazi]{Superficie negli iperspazi: scioglimento delle singolarità}
\label{enriques-intro-3}
\BookPages{sec.intro.3}{5}{Surfaces in hyperspace: resolving the singularities}

\subsection{Higher-dimensional embeddings}

With \(r+1\) sections one obtains a rational map to \(\mathbb P^r\). The image is the closure of its graph-theoretic image, equivalently an irreducible component of a suitable algebraic intersection after elimination. Enriques's count predicts that a surface projected generally to \(\mathbb P^4\) has only finitely many identifications, whereas projection to \(\mathbb P^5\) has none. Point separation alone, however, does not establish smoothness: tangent directions must also be separated.

Here is the exact embedding argument. Embed a smooth projective surface \(X\) in \(\mathbb P^N\). The closure of the union of its secant lines, including limiting tangent lines, has dimension at most five: pairs of points give at most four parameters and the point on the line gives one more. A general center \(\Lambda\simeq\mathbb P^{N-6}\) avoids this set because
\[
\dim\Lambda+\dim\operatorname{Sec}(X)\le N-1.
\]

Projection from \(\Lambda\) separates every pair of points and every nonzero tangent direction. Equivalently, it separates length-two subschemes. The resulting proper morphism is a closed immersion into \(\mathbb P^5\). This proves the five-dimensional embedding assertion once a smooth projective model exists. It also explains why the tangent variety, not just the set of distinct-point secants, must be included.

\subsection{A qualification to Levi's remark on graphs}

Page 6 says that the surface of pairs \((x,y,z,X,Y,Z)\) can have only singularities corresponding to singularities common to the two surfaces. Used to separate branches identified by one projection while the other projection is a local isomorphism, this is correct. For the closure of an arbitrary birational graph it needs a qualification.

An explicit counterexample is the birational map between two affine planes
\[
X=\frac{x^2}{y},\qquad Y=\frac{x^3}{y^2},
\qquad
x=\frac{X^2}{Y},\qquad y=\frac{X^3}{Y^2}.
\]

Its graph closure has equations
\[
yX=x^2,\qquad yY=xX,\qquad xY=X^2.
\]

This is the affine cone over the twisted cubic, parametrized by\[ (y,x,X,Y)=(s^3,s^2t,st^2,t^3). \] It is a two-dimensional irreducible variety whose three defining equations have no linear parts at the origin. The Zariski tangent space there has dimension four, so the origin is singular. Both endpoint planes are smooth. If desired, insert \(z=Z=0\) to place the example in exactly the six-coordinate ambient space used by Enriques. Normalizing the graph does not remove this singularity: the twisted-cubic cone is already normal.

The repair is precise: a graph is smooth at points where one of its projections is a local isomorphism to a smooth surface. Over simultaneous indeterminacy, one must resolve the graph, or principalize the base ideal on a smooth model. We do not claim that this example is new. The source's resolution theorem does not depend on accepting the graph assertion in this unqualified form, because the theorem is explicitly imported from independent references.

A complementary graph example has a different, equally valid normal singularity. Put \[
(x,y)\dashrightarrow(u,v)=\left(\frac{x^2}{y},\frac{x^3}{y}\right),
\qquad (u,v)\dashrightarrow(x,y)=\left(\frac vu,\frac{v^2}{u^3}\right).
\] Its graph closure is \(v=xu,\ uy=x^2\), a normal quadratic cone with a singular vertex. Both affine endpoint planes remain smooth. Both examples show the difference between the graph closure, its normalization, and a common smooth resolution.

\subsection{Resolution: what is cited and what a modern proof uses}

Enriques expressly declines to prove resolution. His references on p.~6 are B. Levi (1897), O. Chisini (1921), G. Albanese (1924), R. J. Walker (1935), and O. Zariski (1939), with an additional pointer to \emph{Annals of Mathematics} (1941). He credits Levi with the first rigorous treatment. We have not checked the question of priority, or the completeness of every early proof. Walker's and Zariski's papers are already part of Enriques's reference list; they should not be presented as later repairs newly unknown to him.

The modern input is the surface-resolution theorem: an integral projective surface over \(\mathbb C\) has a projective birational modification \(\pi:X\to Y\) with \(X\) smooth. Lipman's theorem applies more generally to excellent surfaces. A precise, checked modern statement and proof is The Stacks Project, Theorem 54.14.5, Tag 0BGP; its local construction and termination are developed in §§54.7--54.14. Normalize first, reduce to finitely many normal surface singularities, resolve those by normalized blowups, and glue the local modifications. Excellence ensures the finiteness and formal-normality hypotheses. This supplies a genuine termination theorem rather than an assumed decrease of multiplicity. Composing a projective resolution with the preceding secant-avoidance embedding proves the exact theorem on p.~6 (Lipman, 1978; The Stacks Project Authors, 2026). The printed theorem reads: ``Una superficie \(f\) dotata di singolarità qualsiansi si può sempre trasformare birazionalmente in un'altra priva di singolarità, appartenente ad uno spazio a cinque dimensioni.''

This is a proof of Enriques's formulation \textbf{using} a stated modern resolution theorem. It is not a purported new derivation of Lipman's entire 57-page argument. The nontrivial vanishing, boundedness, and local termination results remain explicitly cited dependencies.

\section{Superficie dotate di singolarità normali}
\label{enriques-intro-4}
\BookPages{sec.intro.4}{6}{Surfaces with normal singularities}

\subsection{Modern statement and terminology}

For a smooth nondegenerate projective surface in characteristic zero, a general linear projection to \(\mathbb P^3\) is finite and birational onto an image with only ordinary singularities. The local analytic models at singular points are
\[
xy=0,\qquad xyz=0,\qquad x^2-y^2z=0.
\]

They are respectively an ordinary point of the double curve, an ordinary triple point, and a pinch point. The reduced double curve is smooth at a pinch point; ``cuspidal point'' on p.~8 describes the surface's folding behavior, not a cusp of that reduced curve. Its only singular points in the strict ordinary model are ordinary triple points. The normalization is smooth. These statements and the stronger formulation for a surface in \(\mathbb P^4\) with only ordinary improper double points are recorded in Ciliberto and Flamini (2011, Definition 2.1, Remark 2.2, Theorem 2.5).

``Normal singularities'' in Enriques's terminology have nothing to do with normality of a variety. A hypersurface with a double curve is not normal. An ``improper double point'' in \(\mathbb P^4\) is two smooth surface branches with independent tangent planes, rather than an intrinsic normal surface node such as \(xy-z^2=0\).

\subsection{What the dimension counts prove}

For a nondegenerate surface in \(\mathbb P^5\), the secant-line family has dimension four. Its point-line incidence has dimension five. Hence a general point lies on finitely many secants if the secant variety fills \(\mathbb P^5\), and on none if it does not. ``Finite'' must allow zero: the Veronese surface is the important exceptional example. Avoiding the tangent variety makes the projection to \(\mathbb P^4\) an immersion, with only finitely many pairs identified in general. The two tangent planes at each such pair must also meet transversely; that assertion uses genericity beyond a bare count.

For projection to \(\mathbb P^3\) from a line \(L\subset\mathbb P^5\), secant lines meeting \(L\) form a one-dimensional family: meeting a fixed line has codimension three in \(G(1,5)\). Trisecant planes containing \(L\) are expected to be finite: planes spanned by three surface points form a six-dimensional family, and containment of \(L\) imposes six conditions in \(G(2,5)\). These counts explain the double curve and isolated triple points.

Enriques invokes the trisecant lemma for space curves, citing Enriques--Chisini, Book III, chapter IV, §43, p.~289. His reduction is useful: if every general secant of the surface were trisecant, a suitable nonplanar hyperplane-section curve would have the same impossible property. Likewise, if all planes through three general surface points contained a fourth, inner projection of an appropriate hyperplane-section curve would produce a nonplanar curve whose general chord was trisecant. The bad family of quadrisecant planes is consequently proper in the six-dimensional trisecant-plane family; adjoining a line in such a plane gives dimension at most seven, smaller than \(\dim G(1,5)=8\), so a general center line avoids it.

These arguments control numbers of distinct points in fibers. They do not, on their own, classify nonreduced fibers, prove transverse intersections of all branches, or show that ramification points are simple crosscaps. Those are the missing local and incidence statements behind the sentence ``rigorously demonstrated'' on p.~8. This is a precise limitation of the displayed proof, not a counterexample to the ordinary-projection theorem.

\subsection{A complete existence proof after a sufficiently ample re-embedding}

The existential theorem on p.~8 can be justified without assuming arbitrary embeddings have all the required jet properties. The following is a modern reconstruction. Its hypotheses are deliberately sufficient rather than optimal.

Start with a smooth projective resolution \(X\). Choose a sufficiently high power \(L\) of a very ample line bundle so that sections separate all the finite jets used below, simultaneously at up to four distinct points. Such an \(L\) exists: the relevant zero-dimensional schemes have bounded length, their Hilbert schemes are projective, and relative Serre vanishing gives uniform surjectivity of the evaluation maps. A general quadruple of sections defines a morphism \(f:X\to\mathbb P^3\). Four simultaneous zeros impose four independent conditions on a two-dimensional source, so the general quadruple has no base point.

Surjectivity of the jet evaluations means that the corresponding universal evaluation maps are smooth. Thus ordinary codimension calculations in jet space apply to a general choice of sections, by generic smoothness and the fiber-dimension theorem. There are only finitely many kinds of bad strata needed here:

\begin{enumerate}
\item
  For \(k\) distinct source points to have a common image imposes \(3(k-1)\) conditions on a configuration space of dimension \(2k\). The expected dimension is \(3-k\). Double fibers therefore form a curve, triple fibers are isolated, and fibers with four distinct points do not occur.
\item
  At one point, the derivative is a \(3\times2\) matrix. Rank at most one has codimension two, so ramification points are isolated. Rank zero has codimension six and does not occur.
\item
  At a double fiber of immersion points, equality of the two tangent planes is an additional codimension-two condition. It therefore does not occur in the one-dimensional double-fiber locus. At an isolated triple fiber, dependence of the three normal directions is an additional condition and is absent generally.
\item
  A rank-one point sharing its image with a second point imposes three coincidence conditions and two rank conditions on a pair space of dimension four. It is absent. The failure of the crosscap condition on the two-jet at a rank-one point is one additional condition and is absent as well.
\end{enumerate}

To identify the remaining ramification germ, choose coordinates with
\[
f(u,v)=(u,g(u,v),h(u,v)),\qquad dg(0)=dh(0)=0.
\]

The generic two-jet condition is that \((g_{vv},h_{vv})\) and \((g_{uv},h_{uv})\) are independent. A target linear change makes \(g_{vv}\ne0\). The analytic Morse lemma with parameter \(u\) changes \(g\) to \(v^2\), after removing a function of \(u\). Write the remaining analytic function uniquely as \(A(u,v^2)+vB(u,v^2)\). Remove \(A\) by a target coordinate change. Independence gives \(B_u(0)\ne0\), so \(x=B(u,v^2)\) is a permissible new coordinate. The map becomes
\[
(x,v)\longmapsto(x,v^2,xv),
\]
whose image has equation \(z^2=x^2y\), the pinch-point model. Two or three mutually transverse immersion branches give \(xy=0\) or \(xyz=0\) by the analytic implicit function theorem.

Finally, the map is finite: a contracted curve would have degree zero against \(f^*\mathcal O_{\mathbb P^3}(1)=L\), contradicting ampleness. A proper morphism with finite fibers is finite. The one-dimensional coincidence locus also shows that the map is generically one-to-one, hence birational in characteristic zero. This proves the existence of the required ordinary model. The stronger theorem for every fixed smooth embedding is a genuine additional generic-projection theorem, not a consequence of assuming that every very ample bundle separates arbitrary higher jets.

\subsection{The apparent nodes and the polar calculation}

Page 8 permits ``incroci,'' or nodes, of the double curve. Pages 10--11 then seek to rule out precisely the associated tacnodal configurations for a general center. The final modern ordinary model does not include these extra nodes. It is more accurate to describe p.~8 as an overbroad interim list, subsequently narrowed, than to claim that Enriques's final theorem predicts such nodes.

The pinch-point assertion about polars can be checked directly. For
\[
F=x^2-y^2z,
\quad
\nu(u,v)=(uv,u,v^2),
\]
the polar \(aF_x+bF_y+cF_z\) pulls back to
\[
u(2av-2bv^2-cu).
\]

The factor \(u\) is the fixed conductor/double-curve component. The residual polar curves have equations \(2av-2bv^2-cu=0\): they all pass through \((0,0)\), and a general member has nonzero linear term. The pinch point is therefore a simple base point of the residual polar system, exactly as claimed. At a general double point, normalization instead gives two distinct smooth points, one for each branch. This justifies the bookkeeping convention used in the rest of the book.

\section{Nota: irreducibility of the double curve}
\label{enriques-intro-5}
\BookPages{sec.intro.5}{8}{Note}

\subsection{The theorem and its dependencies}

The final statement is: if \(X\subset\mathbb P^5\) is smooth, irreducible, and nondegenerate, then the reduced double curve of its general projection to \(\mathbb P^3\) is irreducible, except when \(X=v_2(\mathbb P^2)\) is the Veronese surface. That exceptional image is the Steiner quartic, with three concurrent double lines. The intermediate statement for a surface in \(\mathbb P^4\) with at most ordinary improper double points is also a classical Franchetta theorem. Enriques cites Franchetta (1941), with a 1947 addendum. Ciliberto and Flamini (2011, Theorem 2.6) state the modern theorem, while Lopez and Ran (2003; checked preprint pp.~2 and 7) explain the simpler incidence argument in the \(\mathbb P^5\) case and credit it to Mumford.

The existential refinement at the start of §5 remains true even for a rational surface: one may change its embedding. The exception is a particular embedding by plane conics, not an obstruction attached to the birational class of \(\mathbb P^2\). A sufficiently ample re-embedding avoids that exceptional situation.

\subsection{A rigorous replacement for the tangent-plane lemma}

The lemma on p.~9 says that a three-dimensional family of pairs \((p,q)\) with tangent planes meeting in a line cannot have its joining secants fill \(\mathbb P^4\). Its conclusion has a short differential proof that avoids the compressed infinitesimal integration in the text.

Let \(T\) be an irreducible family of such pairs, with distinct smooth points general on it. On local affine cones choose lifts \(\widehat p,\widehat q\). The secant evaluation is
\[
\Psi:T\times\mathbb P^1\dashrightarrow\mathbb P^4,
\qquad(p,q,[a:b])\mapsto[a\widehat p+b\widehat q].
\]

Every derivative of \(\Psi\) lies in the projective span \(\langle T_pX,T_qX\rangle\). If the tangent planes meet in a line, this span is a \(\mathbb P^3\). Thus the generic differential rank is at most three. A dominant map to \(\mathbb P^4\) in characteristic zero has generic differential rank four. The alleged filling is impossible. This proves exactly the needed lemma, including the case where the global surface has isolated singularities but the selected points are smooth. It does not rely on classifying all developable plane families.

Enriques's proof fixes \(p\), considers a curve of possible \(q\)'s, and argues that the tangent planes along that curve lie in a fixed hyperplane. It then obtains planar contact curves, a ruling or a developable family of planes, and non-filling. The potentially delicate step is treating an infinitesimal containment as a fixed hyperplane along the entire curve. The differential-rank proof supplies the missing justification for the desired conclusion without claiming that every subsidiary classification sentence has been proved by the brief printed argument.

On the ordinary locus, however, the fixed-hyperplane step itself has a valid short justification. With \(\pi=\mathbb P(\Pi)=T_pX\), the map \[
q\longmapsto\langle\pi,q\rangle\in\mathbb P(V/\Pi)\simeq\mathbb P^1
\] has zero derivative along a contact component outside \(\pi\) when \(\langle\pi,T_qX\rangle\) is a hyperplane. Characteristic zero makes the map constant.\footnote{The preceding paragraph calls this step potentially delicate; the differential explanation just given supports it. Inspection of the printed neighboring-tangent-plane argument on p. 9 supports the qualified reconciliation: the step is justified off the fixed tangent plane, while components lying in that plane and the subsequent developable classification still require treatment. The direct secant-rank proof above establishes the needed lemma without those subsidiary cases.}

\subsection{Connectedness and linearity (pp. 9–10)}

The apparent double divisors \(C_O=\sum K\) on the normalization vary with the center \(O\). A rationally parametrized family of divisor classes is constant in the Picard variety: a rational map from projective space to an abelian variety is constant. One proof restricts to general lines; a morphism \(\mathbb P^1\to A\) is constant because invariant one-forms span the cotangent bundle of \(A\), while \(H^0(\mathbb P^1,\Omega^1)=0\). Resolving the rational map gives the same conclusion (Milne, 2008, I, Propositions 3.9--3.10). Thus the divisors lie in one complete linear system. Enriques attributes this principle to earlier work and cites Enriques--Chisini, Book V, chapter I, §9, pp.~78 and 485.

If the general member of the relevant linear system is integral, every member has connected support. One can restrict to a pencil through the proposed member and a general integral member, then use the proper universal family and Stein factorization: its generic fiber is geometrically connected, and the finite birational factor over the normal base \(\mathbb P^1\) is trivial. Enriques calls this the degeneration principle, citing Book V, chapter III, §36, p.~405. If the moving general member is instead reducible, Bertini's second theorem says that it is composed with a pencil, after removing fixed components. Distinct fibers have no moving intersections. The curves obtained by fixing one point \(A\) and varying its two secant partners provide the variable intersections that exclude this case. The distinction between moving intersections and fixed base points is essential to this argument.

This discussion is on a smooth normalization or resolution. Working directly with Cartier divisors on the singular \(\mathbb P^4\) image would also require control of their pullbacks. The source's convention that ordinary improper double points stand for two distinct smooth points supplies the intended interpretation.

\subsection{The local case analysis and where its proof is compressed}

Distinct irreducible components of the reduced double curve can meet at an ordinary triple point, or, in the interim singularity list, at a node of that curve. Enriques treats the second possibility first.

For a node arising from two distinct source points, the corresponding image branches have a common tangent plane. Their two source tangent planes then lie in a common \(\mathbb P^3\), meeting in a line. If this occurred for a general center, the associated bad secants would fill \(\mathbb P^4\), contradicting the preceding lemma. The statement on dimension and dominance has to be formulated on an incidence variety.

For an infinitesimal pair, Enriques interprets the image as tacnodal and the corresponding hyperplane section as having two successive double points. He separately lists the multiplicity distributions \((2,2)\), \((3,1)\), and \((4,0)\), so that the degenerations are treated as well. The first two are related to a degenerate Gauss map or developability. The argument does not explicitly establish the necessary dominance of the family of higher-contact hyperplanes. The modern ordinary-projection theorem, or the sufficiently ample jet argument above for the existential result, excludes these bad strata directly.

There is also a small numerical point on p.~11. The text says that a developable surface in \(\mathbb P^4\) has only \(\infty^1\), rather than \(\infty^3\), tangent hyperplanes of this kind. For a nonplanar developable surface, its tangent planes form a one-dimensional family and each tangent plane lies in a one-dimensional family of hyperplanes; the generic total is two-dimensional. A cone over a nonplanar curve makes this explicit. Thus \(\infty^2\) is the appropriate count, and it still contradicts the required \(\infty^3\). The slip has no effect on the argument.

The last subcase uses the assertion that a space curve whose osculating plane has contact at least four at every general point is planar. In characteristic zero this follows from a Wronskian: for a homogeneous local lift \(v(t)\),
\[
\det(v,v',v'',v''')\equiv0
\]
forces the four coordinate functions to be linearly dependent over the constants. The surface conclusion then uses that a general hyperplane section of a nondegenerate integral surface in \(\mathbb P^4\) spans its hyperplane \(\mathbb P^3\). The link from the postulated family of quadruple hyperplane contacts to this pointwise condition is stated very tersely in the text and still requires the incidence and jet argument. The Wronskian observation by itself is not the missing global proof.

At a triple point, the partitions of the three double-curve branches among irreducible components are \(1+1+1\) and \(1+2\). For three preimages \(p_1,p_2,p_3\), the corresponding apparent double curves have the pair incidences \((p_2,p_3)\), \((p_1,p_3)\), and \((p_1,p_2)\). In the \(1+2\) case one component passes once through \(p_2,p_3\), while the other passes once through those two points and twice through \(p_1\). These multiplicities agree with the normalization of the local model \(xyz=0\): on each branch the conductor has two crossing branches.

The center is then varied along the trisecant line. If an apparent component stays fixed, the book deduces that it is a plane conic. The geometric reasoning can be made explicit: for a general point \(p\) of that component, its partners obtained as the center varies lie in the plane spanned by \(p\) and the center line. If the component is irreducible and the partners vary, it must lie in that plane. Projection from a general point of the line is generically two-to-one on this plane curve, so its degree is two. The next inference, from a two-dimensional conic family to the Veronese surface, invokes a classification result and retains the smooth nondegenerate \(\mathbb P^5\) lifting hypothesis. This hypothesis is needed, because not every surface with \(\infty^2\) conics is a Veronese surface: a cubic scroll in \(\mathbb P^4\) also has a two-dimensional family of conics. That scroll does not satisfy the retained lifting setup and does not contradict Franchetta's theorem.

If the component moves, Enriques asserts that some member passes through the third preimage, producing tangent branches and a forbidden filling family of secants. Properness makes an incidence specialization plausible, but the text does not show that the required specialization occurs at an admissible center, rather than only at one of the points where projection is undefined. Nor does it explicitly establish the dominance needed after specialization. These steps are missing from the printed argument; the theorem itself is true.

\subsection[Modern proof in projective five-space]{Modern proof for the smooth \(\mathbb P^5\) case}

Here is a proof with its deep input made explicit. Let \(X\subset\mathbb P^5\) be smooth and nondegenerate, and first suppose \(\operatorname{Sec}(X)=\mathbb P^5\). Blow up the diagonal in \(X\times X\). The resulting smooth fourfold parametrizes ordered distinct pairs together with limiting tangent directions. Over it take the projective-line bundle of their secant lines. Its total space \(I\) is smooth and irreducible of dimension five, and evaluation gives a proper dominant generically finite map
\[
e:I\longrightarrow\mathbb P^5.
\]

For a general line \(L\), the curve \(e^{-1}(L)\) is irreducible by successive applications of Bertini's irreducibility theorem to the pullback hyperplane system. At each step before the final curve the image has dimension at least two, so the system is not composed with a pencil. Its image in the first factor \(X\) is the apparent double divisor; away from the finite exceptional configurations, each first point has a unique partner. The image of an irreducible curve is irreducible, and its further image in \(\mathbb P^3\) is the double curve. This is the Mumford--Bertini proof described by Lopez and Ran and located by them in Moishezon (1977, p.~115).

The remaining input is Severi's classification of smooth defective surfaces in \(\mathbb P^5\): the only smooth nondegenerate surface with \(\dim\operatorname{Sec}(X)<5\) is the Veronese surface of conics. This is the exact extra theorem needed to identify the exception; it is not proved by the preceding Bertini argument. Ciliberto and Flamini give its statement as Theorem 2.4 and refer to Severi and to Mezzetti--Portelli, Theorem 3. We take the theorem number of Mezzetti--Portelli from Ciliberto and Flamini.

The exception itself is completely concrete. Represent the Veronese surface by rank-one symmetric \(3\times3\) matrices. Its secant variety is the cubic hypersurface of matrices of rank at most two. A general center line meets that cubic in three rank-two points. Each has a conic as entry locus on the Veronese surface, and each entry conic maps two-to-one to a line in the image. The image has degree four and the three double lines are concurrent at an ordinary triple point. In suitable coordinates a representative Steiner quartic is
\[
x^2y^2+y^2z^2+z^2x^2-xyzw=0.
\]

The explicit projection \[
[u:v:w]\longmapsto[uv:uw:vw:u^2+v^2+w^2]
\] verifies this equation by substitution. Its three coordinate lines through \([0:0:0:1]\) are double lines. At the common point the lowest-degree term is \(-xyz\), giving the ordinary triple point. This verifies the asserted geometry without mistaking the three conics upstairs for the three lines downstairs.

For the existential statement, the defective-surface classification can even be avoided: a sufficiently positive embedding separates first jets at two points, so two general affine tangent spaces are independent and the secant variety has dimension five. A general projection to \(\mathbb P^5\) preserves the embedding and makes that secant variety fill \(\mathbb P^5\). The preceding incidence proof then gives an irreducible double curve. This also clarifies why changing the embedding removes the Veronese exception at the level of birational models.

\subsection{Scope of the reconstruction}

The local examples, the two singular graph closures, and the contrast between the conic embedding of \(\mathbb P^2\) and a higher Veronese embedding provide concrete checks on the distinctions used throughout the Introduction. Two questions about the exposition remain: how the specialization on pp.~12--13 is carried out with a proper incidence variety when the centre of projection reaches the boundary, and which hypotheses Franchetta's own proofs use in \(\mathbb P^4\); we have not read his papers in full. In positive characteristic nothing is claimed here: the arguments with the rank of the differential and with the Wronskian need separability.

\Entry{comm}{5}\chapter{Sistemi lineari di curve}\label{enriques-I}\ChapterEnglish{Linear systems of curves}

The chapter develops linear systems before canonical systems have been defined. We continue to distinguish a fixed divisor, an assigned proper or infinitely near base cluster, and the remaining moving system; the surface image may be nonnormal even though the intrinsic calculations take place on \(X\). The arbitrary auxiliary curve \(K\) is not \(K_X\).

\section{Fasci lineari}
\label{enriques-I-1}
\BookPages{sec.I.1}{15}{Linear pencils}

\textbf{Definitions and formulas.} A nonconstant \(t\in\mathbb C(X)\), written \(\varphi/\psi\), gives the rational map \(t:X\dashrightarrow\mathbb P^1\). Its level divisors are the members of the pencil generated by \(\varphi\) and \(\psi\), after both are regarded as sections of one line bundle. The fibers at \(0\) and \(\infty\) are the zero and pole divisors. Enriques states without proof that every parameter value gives a nonempty projective level divisor. Resolve \(t:X\dashrightarrow\mathbb P^1\); the resulting nonconstant proper morphism is surjective. This does not imply that a nonconstant function takes every value on a specified affine open. If a chosen representation has a common effective component \(K\), it can either be retained as a fixed component of every member or removed. A common component in that representation is not an actual simultaneous positive and negative component of \(\operatorname{div}(t)\): principal divisors have already undergone this cancellation.

For \[
\tau=\frac{\alpha t+\beta}{\gamma t+\delta},
\qquad \alpha\delta-\beta\gamma\ne0,
\] the pencil is unchanged and its parameter is changed by an automorphism of \(\mathbb P^1\). Enriques leaves the nonzero determinant implicit in the word ``substitution''; a singular matrix would give a constant and must be excluded. Three distinct chosen members, labelled \(0,\infty,1\), determine the parameter uniquely. Equal zero and pole divisors imply \(t/\tau\in\mathbb C^\times\): on a normal projective model this ratio has no zero or pole and is therefore a global unit. Projectivity and normality are the modern hypotheses behind this familiar argument. Equality only of supports, without multiplicities, would not suffice.

For an irreducible affine equation \(F=0\), equality of two rational expressions means equality in the function field, hence \[
\frac{\varphi}{\psi}=\frac{\varphi_1}{\psi_1}
\iff \varphi\psi_1-\psi\varphi_1\in(F)
\iff \varphi\psi_1-\psi\varphi_1=AF.
\] The equality is asserted where the fractions are defined, then extended as a function-field identity. It is not pointwise evaluation at their indeterminacy points. The displayed denominator on p.~16 is \(\psi_1\).

All members have the same projective degree because they are linearly equivalent. The apparent drop of affine degree for a special value of the parameter means that a component has moved into the hyperplane at infinity. For instance, if \(\deg\varphi<a=\deg\psi\), homogenizing \(\varphi\) to degree \(a\) introduces the factor \(x_4^{a-\deg\varphi}\). This is an actual component with that multiplicity in the homogeneous zero divisor. Enriques both states this phenomenon and explains its repair by homogenization.

The ambient equations \(\varphi-t\psi=0\) give a pencil of surfaces cutting the given pencil on \(F\); replacing the ambient equations modulo \(F\) need not change the induced pencil. Their ambient common curve \(\Gamma\) usually meets \(F\) in finitely many points. After removing fixed divisorial parts, these intersections form the base scheme. A base point has multiplicity \(i\) when a general member has order \(i\) there. Enriques's argument that a genuine moving base point is an essential indeterminacy point is sound: distinct level curves approach it with distinct constant \(t\)-values. Algebraically, after cancelling a common local divisorial factor on the smooth model, the ideal \((\varphi,\psi)\) is not generated by one invertible local section at a genuine base point. A removable \(0/0\) introduced merely by multiplying numerator and denominator by the same factor is different and was already excluded by the cancellation convention.

\textbf{Proof status.} This section consists chiefly of definitions and short proofs by rational-function algebra. It does not purport to prove finite resolution of base ideals. The projective reformulation and the possibility of different ambient pencils are proved directly. A modern reference for the correspondence between generating sections and maps to projective space is the Stacks Project, Lemma 27.13.1, Tag 01ND; the elementary divisor calculations here are supplied explicitly.

\section{Fasci irrazionali}
\label{enriques-I-2}
\BookPages{sec.I.2}{17}{Irrational pencils}

An algebraic one-parameter family of moving curves has index one if exactly one member contains a general point of the surface. On normalizing its parameter curve \(B\), the incidence correspondence defines \(f:X\dashrightarrow B\). When \(B\simeq\mathbb P^1\), the coordinate on \(B\) pulls back to a rational function on \(X\), so the family is linear. Enriques's ``single-valued, hence rational'' is justified by the algebraicity of this incidence construction: a generically one-to-one correspondence between integral varieties in characteristic zero induces a birational map. It would not be a valid inference for an arbitrary single-valued analytic function.

An irrational pencil means \(g(B)>0\). This genus is the genus of the parameter curve, not the genus of its fibers. The generators of a ruled surface over \(B\) are an example: the fibers are rational lines although the pencil has genus \(g(B)\). For an ordinary spatial ruled model, a general plane section meets each generator once and is birational to \(B\).

The cone construction on p.~17 projects a curve \(B\) of genus \(p\) from a vertex line in \(\mathbb P^4\); intersecting the resulting threefold scroll/cone with a hypersurface gives a surface fibered over \(B\). The phrase ``fascio irrazionale di curve di genere \(p\)'' is potentially misleading. The construction determines the \textbf{base genus} \(p\). A smooth plane fiber cut by a degree-\(d\) hypersurface has genus \((d-1)(d-2)/2\), independently of \(p\). The construction is an example sketch, with generality and irreducibility of the chosen intersection implicit.

\textbf{Base-point rationality theorem.} An index-one pencil of moving integral curves with a genuine base point at a smooth point of \(X\) has rational parameter curve. The word ``moving'' is essential: adding a fixed curve to every fiber of an irrational fibration would otherwise manufacture ``base points'' without making its base rational.

Enriques first considers distinct moving tangent directions. At a simple base point the pencil is parametrized by those directions; at multiplicity \(i\), it parametrizes degree-\(i\) groups on the exceptional \(\mathbb P^1\), and Lüroth's theorem gives rationality. He notes that this first argument does not cover the case in which all tangents are fixed, and then passes to the first moving infinitely near point. The preliminary result cited is Enriques--Chisini, Book II, chapter I, §3, volume I, p.~167.

A precise completion is short. Resolve the rational map to \(B\) by finitely many point blowups. Every component of the exceptional fiber over the smooth base point is a rational curve. Since the strict transform of every general member meets that exceptional fiber, at least one of its finitely many components dominates \(B\). Thus there is a nonconstant \(\mathbb P^1\to B\). Lüroth, or the Riemann--Hurwitz formula, implies \(g(B)=0\). This supplies exactly the finiteness and the first moving direction used implicitly on p.~18. It also proves that an irrational pencil on a smooth projective surface has no genuine base points. It does not make such a statement at an arbitrary singular point of a singular model.

\section{Sistemi lineari}
\label{enriques-I-3}
\BookPages{sec.I.3}{18}{Linear systems}

Restricting an ambient vector space \(W=\langle\varphi_0,\ldots,\varphi_R\rangle\) of sections gives a quotient \(V\). If the projectivized kernel, consisting of hypersurfaces containing \(F\), has dimension \(h\), then \[
r=\dim\mathbb P(V)=R-h-1.
\] This is elementary rank-nullity; if the kernel is zero, its projective dimension is conventionally \(-1\). Fixed components are common divisorial factors, and the base scheme is the common zero scheme after accounting for them.

An intrinsic description is \[
V=\langle1,t_1,\ldots,t_r\rangle\subset
L(D):=\{f\in\mathbb C(X):\operatorname{div}(f)+D\ge0\}\cup\{0\},
\] where \(D\) bounds the poles. The functions \(1,t_1,\ldots,t_r\), not merely the \(t_i\), must be linearly independent. Enriques's displayed relation in the homogeneous \(\varphi_i\) says precisely this. ``Same pole curve'' must mean that the poles are bounded by a common divisor: cancellation can reduce the actual pole divisor of a sum. The equation \(t_0=\sum_i\lambda_it_i\), with the level value allowed to vary, produces \(\sum_{i=0}^r\lambda_i\varphi_i=0\). Choosing a different denominator corresponds to a change of basis in \(V\); no member of the system is intrinsically the polar member.

Exactly one member passes through \(r\) general points. Indeed the evaluation functionals at suitably chosen points span \(V^\vee\), since the rational map defined by \(V\) has nondegenerate image. A general \(r\)-tuple gives \(r\) independent linear equations in \(r+1\) coefficients and hence a one-dimensional solution space. This property holds for reducible linear systems too; its converse needs the extra hypothesis discussed in Section 4.

The system is irreducible if its general member is integral. Its effective genus is the genus of the normalization of that member, equivalently the genus of the smooth general strict transform after resolving the fixed singularities. Its effective degree is the number \(n\) of intersections of two general members outside the common base cluster, counted with intersection multiplicity. On the resolved model \(n=M^2\). For a pencil all pairwise intersections are base intersections, so \(n=0\).

For an irreducible system, restricting its sections to a general strict transform \(C\) gives the characteristic series \[
\operatorname{im}\!\left(V\longrightarrow H^0(C,\mathcal O_C(M))\right),
\qquad \deg\mathcal O_C(M)=n.
\] The kernel is the line generated by the section defining \(C\). Therefore its projective dimension is \(r-1\), yielding a \(g_n^{r-1}\). The curve inequality \(h^0(C,A)\le \deg A+1\) for an effective line bundle gives \[
r-1\le n,\qquad r\le n+1.
\] One proof of the curve inequality is to impose vanishing at \(n+1\) distinct points: a nonzero section of degree \(n\) cannot vanish at all of them. Enriques gives this restriction argument, invoking the familiar curve-theoretic inequality rather than proving it. The hypothesis of an integral general member is indispensable: a higher-dimensional system of sums of fibers can have \(n=0\). The text itself discusses that case immediately afterwards, so its inequality should not be exported to all reducible systems.

The characteristic series need not be complete. Even for a complete \(|D|\), the exact sequence \[
0\longrightarrow\mathcal O_X
\longrightarrow\mathcal O_X(D)
\longrightarrow\mathcal O_C(D)
\longrightarrow0
\] shows that the cokernel of restriction injects into \(H^1(X,\mathcal O_X)\), with the subsequent map to \(H^1(X,\mathcal O_X(D))\). Thus its defect is at most \(q=h^1(\mathcal O_X)\), and equals \(q\) when \(H^1(\mathcal O_X(D))=0\). This is modern context for the characteristic series, not a result that Enriques has already established on p.~19. It links this chapter to the irregularity problem mentioned in the front matter and to the virtual characteristic series on p.~40.

For a system without fixed components, \(n=0\) means that its resolved morphism has one-dimensional image. To see this, a surface image would give \(M^2=(\deg f)\deg f(X)>0\), whereas a curve image gives a pullback from a curve and square zero. Stein factorization gives \(X\to B\to f(X)\), and the members are sums of fibers. This is the precise modern proof of Enriques's final argument on p.~19. It does not force \(B\) to be rational when the members are reducible.

Enriques attributes the characteristic series to Segre and Castelnuovo around 1890, specifically citing Castelnuovo's 1891 ``Ricerche generali sopra i sistemi lineari di curve piane,'' reprinted in the 1937 selected papers, pp.~137 ff.~This historical citation is recorded as his citation; its entire 1891 text has not been rechecked here.

\section{Proprietà caratteristica dei sistemi lineari}
\label{enriques-I-4}
\BookPages{sec.I.4}{19}{The characteristic property of linear systems}

\textbf{The theorem.} Let \(T\) be a complete irreducible \(r\)-dimensional algebraic family of effective divisors on a smooth projective complex surface, with integral general member and \(r>1\). Suppose exactly one member contains \(r\) general points of the surface. Then the family is a projective linear subsystem of a complete linear system. For a family initially defined only on an open parameter set, its closure is the linear system; deleting arbitrary members obviously need not leave the entire projective space.

The statement at the end of p.~19 does not include irreducibility, and p.~20 calls it a simplifying supposition. It is an essential restriction. If \(f:X\to B\) is an irrational fibration, the family \[
\left\{f^*(b_1+\cdots+b_r):(b_1+\cdots+b_r)\in\operatorname{Sym}^rB\right\}
\] has dimension \(r\), and exactly one member contains \(r\) general points of \(X\). It is not a linear system: the degree-\(r\) divisors on \(B\) vary in \(\operatorname{Pic}^r(B)\), rather than in one linear-equivalence class. For example, on \(X=B\times\mathbb P^1\), restriction to a section of \(f\) would identify these varying classes if the family were linear.

Enriques knew this. The paper of 1893 gives the same counterexample, the sums of fibers, and then states the theorem for irreducible curves (Enriques, 1893, pp.~4--5), so it is enough to restore the hypothesis that he made there.\footnote{In the book, p.~19 states the theorem without this hypothesis; p.~20 says ``Pongasi per semplicità di discorso che le curve del sistema \(|C|\) siano irriducibili.''}

\textbf{What p.~20 proves.} For \(r=2\), Enriques forms a quotient surface from the groups of \(n\) common intersections, reducing to an incidence family of degree one. Pencils through two chosen points on that quotient are rational by Section 2. He identifies them with plane pencils and infers that the quotient curves are lines. He then sketches the induction, representing nets through fixed points as stars of planes. This is a substantial geometric proof sketch. It suppresses the construction of the algebraic quotient, the handling of exceptional/boundary incidence, and compatibility of the projective identifications. Those details should not be replaced by the bare assertion that an arbitrary set-theoretic incidence plane is an algebraic projective plane.

\textbf{A modern completion, supplied here.} First remove common fixed base conditions on a smooth model, and work on the dense open where the family and its incidence have their expected dimensions.

For a two-dimensional family, the members through a general point \(x\) form an index-one pencil: through \(x\) and a second general point there is exactly one member. There is only one positive-dimensional component of this pencil, since two such components, each containing moving integral curves through \(x\), would both sweep the surface and violate uniqueness. By Section 2 the pencil is linear. Two general members of the original family meet away from fixed base points. Otherwise all distinct members on the resolved model would be disjoint, incompatible with the positive-dimensional family of members through a general point. An intersection point may be chosen in the good open locus: requiring that an intersection lie on a prescribed proper curve has incidence dimension at most \(2r-1\), rather than \(2r\). The two members therefore lie in one of the linear pencils and are linearly equivalent.

For \(r>2\), impose \(r-2\) general points. The resulting two-dimensional families satisfy the preceding case. Pairs of members belonging to these nets dominate \(T\times T\): their parameter count is \(2(r-2)+4=2r\), and the fiber over a pair of distinct integral curves is finite, consisting of choices among their finitely many moving intersections. Hence two general original members are linearly equivalent. The family lies in some \(|D|\).

Finally, the condition of containing a point \(x\) is a hyperplane in \(|D|\). Intersecting the closure of \(T\) with \(r\) general point-incidence hyperplanes gives one reduced point, because the corresponding incidence map is generically one-to-one and separable. Boundary families of smaller dimension cannot contain \(r\) general surface points. Thus the projective degree of \(T\) is one; an integral projective variety of degree one is a linear subspace. This proves the asserted linearity. The argument uses only the base-point rationality theorem, standard incidence dimensions, and the elementary degree-one criterion.

The complementary Picard-map completion reaches the same conclusion. At a general member impose \(r\) general points at which the incidence projection is unramified, and free each point condition in turn. Each resulting one-parameter family has genuine smooth base points and hence rational parameter; its divisor-class map to \(\operatorname{Pic}(X)\) is constant. The resulting \(r\) tangent directions span the parameter tangent space, so the differential of the class map vanishes. In characteristic zero the class map is constant. The preceding degree-one argument then gives the linear subsystem. In the sums-of-fibers counterexample, the fixed points belong to a retained fixed sum of fibers and are not genuine base points of the moving integral pencil, so this reasoning does not apply.

\section{Estensione dei teoremi di Bertini}
\label{enriques-I-5}
\BookPages{sec.I.5}{20}{Extension of Bertini’s theorems}

\textbf{Smoothness theorem.} On a smooth variety in characteristic zero, a general member of a linear system has no singularities away from its base locus and fixed components. On a singular variety, the singular locus of the ambient variety must also be excluded. On the ordinary spatial model \(F\), apparent double points caused by identifying two distinct points of the normalization are not singularities of the intrinsic curve on \(X\). This distinction is required to reconcile the initial convention of p.~15 with the statement on p.~21.

Enriques's infinitesimal argument can be made rigorous directly. Locally write a pencil as \(u+t v=0\), and suppose a singular point \(x(t)\) of its general member moves algebraically with \(t\). Differentiating \[
u(x(t))+t\,v(x(t))=0
\] gives \(v(x(t))=0\), because the differential in the surface direction vanishes at a singular point. Therefore also \(u(x(t))=0\). Varying the pencil direction through a general member puts the point in every member. A fixed divisorial locus is treated as a fixed component, and after its removal the remaining locus is the base locus. To justify differentiating, one works at the generic point of a component of the singular incidence and uses separability in characteristic zero.

There is also a clean sheaf-theoretic proof. Over the complement \(U\) of the base locus, evaluation \(V\otimes\mathcal O_U\to L|_U\) is surjective. Its kernel is a vector bundle, and the universal incidence \[
\mathcal I=\{(x,[s]):s(x)=0\}\subset U\times\mathbb P(V)
\] is a projective bundle over the smooth \(U\). It is smooth. The generic fiber over \(\mathbb P(V)\) is regular, hence geometrically regular in characteristic zero; spreading out smoothness gives a dense open set of smooth members. This proves the theorem in its proper scope. Zariski's 1944 paper gives the intrinsic development; modern embedded and incidence forms are treated in the Stacks Project, Tags 0FD4 and 0G4C. Characteristic zero is substantive: a linear span of \(p\)th powers in characteristic \(p\) has nonreduced general members even without base points.

\textbf{Reducibility theorem.} If a linear system on a smooth projective surface has no fixed components and its general member is reducible, it is composed with a pencil, whose parameter curve need not be rational. After resolving the base ideal and taking Stein factorization, the system has the form \[
f:X\longrightarrow B,\qquad
C=f^*(b_1+\cdots+b_d),
\] with the degree-\(d\) point divisors varying in a linear series on \(B\). The letter \(r\) used on p.~21 for the number of components is not necessarily the earlier projective dimension \(r\); modern notation \(d\) avoids that collision.

A proof on the resolved surface makes the logical step precise. If the associated map has surface image, its line bundle \(M\) is nef and \(M^2>0\). The general divisor is smooth by the first theorem. It must be connected. Indeed, if a smooth member decomposed as disjoint effective divisors \(A+B\), then \[
A\cdot B=0,\qquad A^2=M\cdot A\ge0,\qquad
B^2=M\cdot B\ge0.
\] At least one square is positive; the Hodge index theorem would make the other square strictly negative unless that divisor were numerically zero. A nonzero effective divisor cannot be numerically zero because it meets an ample divisor positively. This is a contradiction. Smoothness and connectedness imply irreducibility. Consequently a reducible general member forces a curve image. Stein factorization gives connected fibers over a normal projective curve \(B\); generic smoothness makes the general connected fiber integral. Pulling back the hyperplane divisor on \(B\) gives the asserted sums. This is a complete modern reduction to Bertini, Stein factorization, and the Hodge index theorem, not a claim that Enriques proves those later tools here.

Adding back fixed components gives exactly the three alternatives on p.~21: a fixed part plus an irreducible moving part; a sum of several moving fibers; or that latter sum plus a fixed part. Systems of dimension greater than one and effective degree zero fall in the fiber-composed alternatives. The first theorem concerns a \textbf{general} member; special singular or reducible members are allowed and ubiquitous.

\textbf{Historical note.} Enriques explicitly refers to Enriques--Chisini, Book II, chapter I, §5, volume I, p.~180, and cites his 1893 and 1896 papers. His component-motion argument does leave the algebraicity of the families of components implicit. Van der Waerden (1937, especially p.~709) supplied this step using Chow coordinates; Zariski (1941) gives another rigorous proof. Kleiman (1998, §5, Theorem 5.3) points to this step in the Enriques--Campedelli treatment and reconstructs the argument. The derivative proof of the first theorem is essentially sound.

The citation ``Bertini \ldots{} 1880'' on p.~20 is a manuscript date: the paper appeared in 1882. The p.~21 reference to Noether, volume VIII, ``1874'' is bibliographically inaccurate for the cited volume-8 paper, which appeared in 1875, pp.~495--533. Moreover, the historical assertion that Noether had already observed the reducibility theorem is stronger than what Kleiman's examination supports: he reports that Noether did not clearly formulate or prove a particular case. The attribution is Enriques's; we have not checked the priority.

\section{Superficie immagini di sistemi lineari}
\label{enriques-I-6}
\BookPages{sec.I.6}{22}{Surfaces as images of linear systems}

For \(V=\langle\varphi_0,\ldots,\varphi_r\rangle\), the map is \[
\phi_V:X\dashrightarrow\mathbb P(V^\vee),\qquad
x\longmapsto[\varphi_0(x):\cdots:\varphi_r(x)].
\] The members through \(x\) form a hyperplane of \(V\), equivalently the star of hyperplanes through \(\phi_V(x)\). This proves the intrinsic construction described on p.~22 and its coordinate formula on p.~23.

When the general member is integral and \(r\ge2\), the image is a surface, apart from the pencil case already separated. On a resolution let \(M=\phi_V^*\mathcal O(1)\), and let \(m=[\mathbb C(X):\mathbb C(Y)]\) be the generic degree onto the reduced image \(Y\). Then \[
n=M^2=m\deg Y,\qquad \deg Y=\frac n m.
\] This follows by pulling back two general hyperplanes: they meet \(Y\) in \(\deg Y\) general points, each with \(m\) preimages. Thus the opening assertion ``image of order \(n\)'' on p.~22 is valid in the birational case, and the later paragraph explicitly corrects it to \(n/m\) for a composite system. It should not be extracted without that qualification.

Enriques calls the general fibers of such a degree-\(m\) map an ``involution.'' This does not mean an automorphism of order two, or even a quotient by a group: a finite function-field extension need not be Galois. A ``simple'' system is one for which \(m=1\), hence one giving a birational map onto its image. His dimension count for simplicity when \(r\ge3\) is a genericity heuristic, not a proof that every such system is simple; the text itself immediately gives counterexamples. A pullback of a very ample system along a fixed finite cover gives nonsimple systems of arbitrarily large dimension. A general projection of an embedding to \(\mathbb P^3\) is birational, but a specified subsystem can factor through a multiple cover.

For a net, \(r=2\), the nondegenerate surface image is \(\mathbb P^2\), so the degree of the map is \(n\). This is the ``multiple plane.'' The pencil of members through a general point has all \(n\) points of that point's map fiber as base points: on the resolved moving surface, two independent section equations cut precisely that generic fiber. The branch locus is more precisely the discriminant locus of the finite map obtained after resolution and Stein factorization. At a general simple branch point two points of the fiber coalesce. Arbitrary nets can have higher ramification, so ``a double point in the group'' is not a blanket theorem of simple branching.

\textbf{The degree at the bottom of p.~22.} At the bottom of p.~22, let \(F\subset\mathbb P^3\) have degree \(m\), and take degree-\(a\) cones with a fixed vertex outside \(F\). Projection from the vertex has degree \(m\); the cone system is its composition with the degree-\(a\) Veronese map of \(\mathbb P^2\). Therefore \[
M=aH,\qquad M^2=ma^2,\qquad
\deg(\text{image})=a^2.
\] Enriques uses \(n\) for the cone order and the text has \(mn\), without a square; the effective degree is \(mn^2\). The calculation also confirms that the map belongs to an involution of degree \(m\), as claimed.

The asserted relation between birational geometry with a chosen simple system and projective geometry of its image is exact in the following sense. A birational map identifying two systems identifies their spaces of sections up to scalars and hence gives a projective equivalence of the image models; conversely a projective equivalence of birational image models lifts to the birational identification. A subspace \(W\subset V\) gives the linear projection \[
\mathbb P(V^\vee)\dashrightarrow\mathbb P(W^\vee)
\] with center \(\mathbb P(\ker(V^\vee\to W^\vee))\). The intersection of this center with the image records the base scheme of \(W\); a fixed component records a divisorial part of that intersection. Enriques sketches these correspondences correctly. On a singular or nonnormal image the full scheme structure, not just the set of intersection points, is needed.

\textbf{One ordinary base point.} Blow up a smooth point \(O\) of multiplicity \(i\). If there is no fixed tangent, the leading homogeneous forms give a base-point-free subsystem of \[
H^0(E,\mathcal O_E(i)),\qquad E\simeq\mathbb P^1.
\] Consequently \(M\cdot E=i\). What always follows is \[
\deg(E\longrightarrow\phi(E))\cdot\deg\phi(E)=i.
\] The stronger claim on p.~23 that the image curve itself has degree \(i\) requires degree one on \(E\). It is valid for the standard sufficiently separating model, but does not follow just from global birationality and the absence of fixed tangents.

\textbf{Explicit counterexample.} On \(\mathbb P^2\), use \[
[x:y:z]\longmapsto[x^2z:y^2z:x^3:y^3].
\] The only base point is \(O=[0:0:1]\), of multiplicity two, with no common tangent factor. On a dense open the inverse affine coordinates are \(x/z=X_2/X_0\) and \(y/z=X_3/X_1\), so the map is birational. On the exceptional curve of the blowup it becomes \[
[u:v]\longmapsto[u^2:v^2:0:0],
\] a degree-two map onto a line. The image degree is one, not \(i=2\). The moving class is \(3H-2E\), whose square is five; its image has equation \(X_0^3X_3^2-X_1^3X_2^2=0\) and is nonnormal along the image line. This example shows exactly which exceptional separation condition is missing. The base ideal, inverse coordinates, restriction to \(E\), image equation, and intersection number are all explicit.

\textbf{One additional simple infinitely near point.} If the base cluster is \(O\) of multiplicity \(i\) followed by one simple point \(O_1\), and no further base points, use total exceptional classes \(E_0^*,E_1\): \[
M=\pi^*D-iE_0^*-E_1,\qquad
E_0'=E_0^*-E_1,\qquad
M\cdot E_0'=i-1,\quad M\cdot E_1=1.
\] This proves the degree splitting \(i-1+1=i\) asserted in the standard birational model. As above, intersection degrees must be divided by mapping degrees when a component is mapped multiply. If \(i=1\), \(E_0'\) is a \((-2)\)-curve with zero \(M\)-degree. In the normal model contracting just that curve, its image is the ordinary \(A_1\) double point, analytically \(ab=c^2\), and the image of \(E_1\) is a line through it. This is the quadric-cone model invoked by Enriques. Normality and the exclusion of additional contracted components are needed for this exact singularity type.

\textbf{The note on p.~24.} The asserted correspondence between exceptional components and ``branches'' is too loose to serve as a modern counting theorem. Exceptional divisors on a smooth resolution are indexed by blowup centers, with their incidence and multiplicities determined by proximity; they are not in general counted by the analytic branches of one plane-curve germ. An ordinary multiple point has several analytic branches but one exceptional component after its first blowup; a unibranch singularity such as \(y^2=x^5\) needs repeated blowups even just to make its strict transform smooth. Further contractions can alter the number of components visible on a singular image. The correct invariant data are the cluster of infinitely near points, its proximity relations, and the total versus strict exceptional divisors. Enriques explicitly cites that theory and returns to it in §§11--12, so the comment is best treated as an imprecise preview rather than substituted for his later formulas.

The cited paper is Barber and Zariski (1935), ``Reducible exceptional curves of the first kind,'' pp.~119--141. The book prints ``E. Barber'' and ``Mathematik''; the author is S. F. Barber, and the journal is the American Journal of Mathematics. The abbreviated Du Val reference has been identified against the journal issue as Du Val (1936), ``Reducible exceptional curves,'' pp.~285--289. It is a different work from the 1934 papers of Du Val on isolated surface singularities.

\section{Curve equivalenti e sistemi lineari completi}
\label{enriques-I-7}
\BookPages{sec.I.7}{24}{Equivalent curves and complete linear systems}

Two effective divisors \(C,K\) are linearly equivalent if \(C-K=\operatorname{div}(t)\) for some nonzero rational function. Equivalently they are members of one linear system; distinct members span a pencil and a single member gives dimension zero. Equal degree in a chosen embedding is a consequence, not a sufficient condition. The identification with zero and pole curves is literal when the effective divisors have no common components; otherwise their common part is cancelled, or retained as a fixed part of the pencil.

Reflexivity uses \(t=1\), symmetry uses \(1/t\), and transitivity uses products or quotients. With Enriques's choices \[
\operatorname{div}(t)=K-C,\qquad
\operatorname{div}(\tau)=K-L,
\] one gets \(\operatorname{div}(\tau/t)=C-L\). Thus the quotient on pp.~24--25 has the right sign.

\textbf{Completeness theorem.} The totality of effective divisors linearly equivalent to \(C\) is \[
|C|=\mathbb P H^0(X,\mathcal O_X(C)).
\] A section represented by \(f\) corresponds to the effective divisor \(C+\operatorname{div}(f)\). Two nonzero sections give the same divisor exactly when their ratio is a nonzero constant. Conversely every linearly equivalent effective divisor has this form. The finiteness of \(H^0\) on a projective variety makes this a finite-dimensional projective linear system. This proves both existence and uniqueness of the complete system and shows that it can be recovered from any one member. Enriques gives the rational-function construction and uniqueness argument; modern sheaf cohomology supplies a uniform finiteness statement even outside the irreducible moving situation.

The enlargement procedure on p.~25 is valid after fixing the divisor class and the prescribed base conditions: any strictly increasing chain of subspaces of \(H^0\) must terminate, and their unique maximal member is \(H^0\) itself. The earlier bound \(r\le n+1\) justifies termination only in its irreducible moving setting. It should not be applied to a reducible degree-zero system. This concerns the suggested proof only; the completeness theorem holds.

\textbf{Completeness does not imply base-point-freeness.} Enriques actually says ``in general,'' then introduces the convention ``virtually'' without base points. This is not a theorem for every complete system. For example, blow up eight general points of \(\mathbb P^2\). Cubics through them form a complete pencil on the blowup and still have a ninth base point, by Bézout. Its general member is an integral cubic. Completeness means that all sections of the given line bundle have been used; it does not say that they generate the line bundle at every point.

A complete system with prescribed base cluster \((p_j,m_j)\) is \[
\mathbb P H^0\!\left(Y,\pi^*\mathcal O_X(C)
                 \otimes\mathcal O_Y(-\sum m_jE_j^*)\right)
\] on the blown-up surface. Equivalently it is a complete space of sections satisfying the corresponding ideal conditions on \(X\). The exceptional divisors appearing in the total pullback must be subtracted to obtain the strict/moving transform. After further blowing up any remaining base points, the moving series is base-point-free. Enriques correctly stresses this subtraction. His maximality statement applies to an irreducible complete relative system containing a subsystem of dimension at least two. ``Same degree'' concerns the moving degree with those base conditions retained; removing imposed conditions can increase that degree.

\textbf{What ``normal surface'' means here.} Fix a smooth or normalized model and its hyperplane line bundle \(L\). Enriques calls an image normal when its hyperplane sections give the complete intrinsic system \(H^0(L)\), so that it cannot be lifted to a larger projective space by adjoining missing sections while preserving the degree. If the embedded surface is already smooth, this is modern linear normality. If the image is nonnormal, it refers to sections on the normalization and is stronger than ambient restriction onto \(H^0(F,\mathcal O_F(1))\). In fact every hypersurface in \(\mathbb P^3\) has surjective restriction of linear forms, whereas Enriques's quintic example still lifts from \(\mathbb P^3\) to \(\mathbb P^5\). Calling both notions simply ``linear normality'' without naming the model would conceal that difference. Neither intrinsic completeness nor linear normality is the same as projective normality, which also concerns higher multiplication maps and the homogeneous coordinate ring.\footnote{Enriques's usage should not be abbreviated as ``linearly normal'': it concerns completeness on the normalization, which must be distinguished from ambient linear normality of the nonnormal spatial image. The printed lifting example on p. 26 settles the intended meaning: all spatial hypersurfaces have complete ambient linear sections, yet Enriques's quintic lifts to its complete six-section system on the smooth model.}

The uniqueness of the final complete image in pp.~25--26 is consequently a uniqueness for the fixed polarized birational model: any two bases of \(H^0(L)\) differ by an invertible linear transformation. All chains of adjoining sections end in the same projective model up to projective equivalence. It is not a general uniqueness theorem for all projective embeddings of the underlying surface.

\textbf{The quintic example, reconstructed.} Let \[
S=\operatorname{Bl}_{A_1,\ldots,A_4}\mathbb P^2,
\quad D=3H-E_1-\cdots-E_4=-K_S,
\] with the four points in general position. Cubics form a vector space of dimension ten; the four independent point conditions leave \(h^0(D)=6\). Also \[
D^2=9-4=5,\qquad
p_a(D)=1+\frac{D(D+K_S)}2=1.
\] The complete system embeds the degree-five del Pezzo surface in \(\mathbb P^5\). A four-dimensional vector subspace \(V\subset H^0(D)\) gives a general quintic image in \(\mathbb P^3\). Intermediate five-dimensional subspaces \(W\) containing \(V\) are parametrized by \(\mathbb P(H^0(D)/V)\simeq\mathbb P^1\), explaining Enriques's \(\infty^1\) family of lifts to \(\mathbb P^4\). The final six-dimensional system is unique.

The intermediate models are generally projectively inequivalent. One must read ``birationally distinct'' here as ``not carried to one another with their specified linear systems''; all the surfaces themselves are rational and hence birational. The polarized automorphism group of the smooth degree-five del Pezzo surface is finite, namely \(\mathfrak S_5\), so it cannot identify a one-parameter family into a single projective orbit. Special coincidences need not be ruled out by this argument. The anticanonical model and this automorphism group are verified in Bauer and Catanese (2021, §2).

Enriques additionally specifies a degree-five double curve lying on a quadric cone and one triple point at its vertex. These details are stated without a calculation. Here is a modern reconstruction for a general projection with ordinary singularities. The conductor divisor on \(S\) is \[
\Delta=(5-4)D-K_S=2D,
\] so \(D\Delta=10\); since it maps two-to-one onto the double curve \(B\), \(\deg B=5\). Adjunction gives \(p_a(\Delta)=6\). The conductor exact sequence gives \[
\chi(\mathcal O_F)=\chi(\mathcal O_S)+\chi(\mathcal O_B)
                 -\chi(\mathcal O_\Delta).
\] Here the quintic hypersurface has \(\chi(\mathcal O_F)=5\), the rational smooth model has \(\chi(\mathcal O_S)=1\), and \(\chi(\mathcal O_\Delta)=-5\). Hence \(p_a(B)=2\).

Let \(t\) be the number of ordinary triple points and \(b\) the number of pinch points. The rank-one degeneracy locus of \(df:T_S\to f^*T_{\mathbb P^3}\) has, by the Thom--Porteous formula, \[
b=c_2(f^*T_{\mathbb P^3}-T_S)
 =6D^2+4D K_S+K_S^2-c_2(S)
 =30-20+5-7=8.
\] An ordinary triple point contributes three nodes to \(\Delta\), but contributes delta invariant two to the spatial curve \(B\), whose three tangents are not coplanar. Normalizing and applying Riemann--Hurwitz to the two-to-one conductor cover yields \[
-5+3t=2(-1+2t)-\frac b2.
\] Thus \(t=1\). These equations also work componentwise, using Euler characteristics if a conductor curve is disconnected. Here Franchetta's theorem gives irreducible \(B\); its normalization has genus \(2-2t=0\), and the conductor normalization has genus \(6-3t=3\). Its double cover is connected, since a disconnected degree-two cover of a connected smooth curve would split into degree-one covers and have no branch points. The ordinary-projection input is also recorded by Friedman, Lehman, Leyenson, and Teicher (2012, Section 2). The unique quadric adjoint is explained by \[
H^0(\mathbb P^3,\mathcal I_B(2))
\simeq H^0(S,\mathcal O_S(2D-\Delta))
\simeq\mathbb C.
\] At the triple point its gradient must vanish because the three tangent directions of \(B\) span the ambient tangent space. The quadric cannot split into two planes: its pullback is the reduced divisor \(\Delta\), so no component of \(B\) can lie in both planes. Each plane pullback would then map two-to-one onto the double-curve components it supports, forcing its hyperplane degree \(D^2=5\) to be even. A double plane would likewise give a nonreduced pullback. Thus the unique quadric is irreducible and singular, hence a quadric cone, and the triple point is its vertex. This reconstruction uses the ordinary-projection hypotheses, the conductor computation in Section 8, and the standard degeneracy-locus theorem (Fulton, 1998, §14.4). Page 26 does not give this argument.

\section[Somma e differenza di sistemi lineari]{Somma e differenza di sistemi lineari: teorema del resto}
\label{enriques-I-8}
\BookPages{sec.I.8}{26}{Sum and difference of linear systems: the residue theorem}

\textbf{Addition and the distinction between two sums.} If \(C_1\sim C_2\) and \(K_1\sim K_2\), multiplication of their rational functions gives \[
C_1+K_1\sim C_2+K_2.
\] If positive and negative components overlap, the principal divisor cancels them; the displayed equivalence still holds. The complete sum is \(|C+K|\). The smallest linear system containing every sum of a member of \((L,V)\) and a member of \((N,W)\) is instead \[
\mathbb P\,\operatorname{im}
\left(V\otimes W\longrightarrow H^0(X,L\otimes N)\right).
\] This is Enriques's minimal sum. The multiplication map need not be onto, even if the two starting systems are complete relative to their assigned conditions.

If the two positive-dimensional systems have integral general members and are not the same pencil, their minimal sum already has a surface image. Indeed its map is the Segre composite of their two maps; a curve image would force both systems to come from the same one-dimensional fibration. Bertini then makes its general member irreducible. The complete sum, which contains it, is also generically irreducible. In particular multiples of a non-pencil irreducible moving system are irreducible in this sense. The pencil exception means that the argument gives no such guarantee. It does not say that every unrestricted multiple of every pencil remains reducible: base-point conditions may disappear when the complete divisor class is enlarged.

The sentence that assigned base points remain base points in the sum is correct only with its adjective ``assigned'': prescribed vanishing conditions are retained in taking the relative complete sum. It does not hold for the unrestricted complete divisor class. For example, pencils of lines through two different points of \(\mathbb P^2\) both have class \(H\), but \(|2H|\) is the base-point-free complete system of conics. In the relative interpretation the imposed conditions persist, and their multiplicities add at any common base point.

\textbf{The quadric example and its degree restriction.} Put \(O=[0:0:0:1]\) on a smooth degree-\(d\) surface \(F\subset\mathbb P^3\). Hyperplanes through \(O\) give a three-dimensional vector space. Their pairwise products span the six-dimensional space of quadratic forms in \(x_0,x_1,x_2\), namely cones with vertex \(O\). A quadric section has multiplicity at least two at \(O\) on \(F\) precisely when its value and its two tangent derivatives vanish: three independent linear conditions in the ten-dimensional space of quadrics leave dimension seven. For \(d\ge3\), restriction of quadrics to \(F\) is injective, so Enriques's projective dimensions are \[
\mathbb P^5\subsetneq\mathbb P^6.
\] This proves the claimed failure of the minimal double to be complete relative to the double base point.

The printed example says merely ``degree \(n\)'' and needs \(n\ge3\). If \(F\) is a smooth quadric, its own equation lies in the seven-dimensional tangency space and vanishes on \(F\), leaving only six independent restrictions. The six cone quadrics restrict injectively and already fill the system; both projective dimensions are five. For a plane, the starting hyperplane-section system itself drops dimension.

\textbf{Residual systems and the exact algebra.} If an effective member of \(|C|\) is \(K+L\), the residual system to \(K\) is \[
|C-K|=\mathbb P H^0(X,\mathcal O_X(C-K)).
\] Multiplication by the canonical section of \(\mathcal O_X(K)\) identifies it with the subspace of \(|C|\) consisting of divisors containing \(K\). If \(K'\sim K\), then \(\mathcal O_X(C-K')\simeq\mathcal O_X(C-K)\), so the \textbf{complete residual system} is the same. Equivalently, every effective \(L\sim C-K\) satisfies \(L+K'\sim C\). This proves the residual theorem on pp.~27--28 and the identities \(|C-K|=|L|\), \(|L+K|=|C|\).

Completeness is essential. For an arbitrary incomplete subsystem \(V\subset H^0(C)\), the residual vector space is the inverse image of \(V\) under multiplication by the particular section \(s_K\); replacing \(K\) by a linearly equivalent divisor can change it. The italic formulation on p.~28 uses ``a system \(|C|\),'' but its immediately preceding construction explicitly assumes the complete system. The modern statement must retain that assumption.

\textbf{The projective complement, asserted for later proof on p.~28.} This is distinct from the intrinsic residual theorem. For a smooth hypersurface \(F\) of degree \(d\), \[
0\longrightarrow\mathcal O_{\mathbb P^3}(e-d)
\longrightarrow\mathcal O_{\mathbb P^3}(e)
\longrightarrow\mathcal O_F(e)\longrightarrow0.
\] Since \(H^1(\mathbb P^3,\mathcal O(k))=0\) for every integer \(k\), all sections of \(\mathcal O_F(e)\) are cut by degree-\(e\) ambient surfaces. This is completeness of the ambient cut, not merely an asymptotic assertion.

For an ordinary singular hypersurface, let \(\nu:X\to F\) be its smooth normalization, \(B\) its reduced double curve, and \(\Delta\) the conductor divisor on \(X\). The conductor ideal on \(F\) is \[
\mathfrak c=
\mathcal{H}om_{\mathcal O_F}(\nu_*\mathcal O_X,\mathcal O_F)
=\mathcal I_{B/F}=\nu_*\mathcal O_X(-\Delta).
\] The equality with the reduced double-curve ideal can be checked in the ordinary local models \(xy=0\), \(xyz=0\), and \(x^2=y^2z\). At the pinch point, normalize by \(y=u,\ x=uv,\ z=v^2\); the conductor is \((x,y)\) downstairs and \((u)\) upstairs. At a triple point it is the ideal \((xy,xz,yz)\); on each normalization branch it cuts the two intersecting conductor curves.

Writing \(H=\nu^*\mathcal O_F(1)\), restriction gives \[
0\longrightarrow\mathcal O_{\mathbb P^3}(e-d)
\longrightarrow\mathcal I_B(e)
\longrightarrow\nu_*\mathcal O_X(eH-\Delta)
\longrightarrow0.
\] The same vanishing therefore proves that adjoint surfaces of degree \(e\), passing through \(B\), cut the complete residual system \(|eH-\Delta|\). Finite duality and hypersurface adjunction identify \[
K_X\sim(d-4)H-\Delta,\qquad
eH-\Delta\sim K_X+(e-d+4)H.
\] Thus this is also the modern canonical meaning of ``adjoint.'' With the convention on ordinary singularities, the completeness assertion of p.~28 holds. For arbitrary singularities one must use the conductor or adjoint ideal; passage through only the reduced singular locus is not sufficient. The required standard facts are the Stacks Project, Lemma 30.8.1, Tag 01XS, and finite duality in Remark 48.20.12, Tag 0AU5. The local conductor checks and exact-sequence argument have been given here.

Noether's Restsatz consequently has the two parts Enriques explicitly distinguishes: intrinsic independence of the complete residual system from the representative of \(K\), and completeness of the projectively cut adjoint system. Once both are available, every \(C'\sim C\) is residual to every \(K'\sim K\) in the appropriate complete adjoint class. The book cites Noether, Mathematische Annalen VIII, and, for the curve analogue, Brill--Noether VII and Enriques--Chisini, Book V; p.~28 postpones the projective proof rather than pretending it has just proved it.

\textbf{Subtraction can destroy irreducibility and introduce base loci.} If \(f:X\to\mathbb P^1\) has connected fibers \(L\) and no base points, then \[
H^0(X,\mathcal O_X(2L))\simeq H^0(\mathbb P^1,\mathcal O(2)).
\] A general member of \(|2L|\) is the sum of two fibers. Choose a moving system \(K\) such that \(|K+2L|\) is irreducible; subtracting \(K\) leaves this reducible system. On \(\mathbb P^1\times\mathbb P^1\), \(|(1,2)|-|(1,0)|=|(0,2)|\) makes the example explicit. On \(\operatorname{Bl}_p\mathbb P^2\), \(|H|-|(H-E)|=|E|\) gives an irreducible starting system whose residual has a fixed exceptional component. On the blowup of eight general plane points, taking \(C=nA\), with \(A\) ample and \(n\) large, and choosing an effective \(K\sim nA+K_X\), gives residual \(|-K_X|\), the cubic pencil with a ninth base point described above. Blowing up a newly created base point turns its contribution in the total pullback into a fixed exceptional component, exactly as on p.~29.

\textbf{Virtual divisors.} If \(H^0(X,\mathcal O_X(C-K))=0\), the effective residual system is empty, but the divisor class \(C-K\) remains meaningful in \(\operatorname{Pic}(X)\). Formal differences of effective classes obey \[
C-K\sim L-M
\iff C+M\sim K+L.
\] Addition is associative in the divisor class group: \[
D+(C-K)=D+C-K.
\] If \(A\) is ample, \(\mathcal O_X(mA+C-K)\) has sections, and is indeed globally generated, for \(m\gg0\). This supplies the precise meaning of ``sufficiently ample'' in p.~29; it follows from the ample-twist theorem and Serre vanishing, not from a numerical assertion about an arbitrary large self-intersection. Conversely every line bundle on a projective variety is a difference of effective divisors after such a twist. The analogy with negative numbers is the group completion of the monoid of effective divisor classes.

Enriques also proposes the narrower notion of a noneffective class having an effective positive multiple. That is a separate condition, not the definition of all virtual classes. For example, \(-H\) on \(\mathbb P^2\) has no effective positive multiple. By contrast, on \(E\times\mathbb P^1\) let \(M\ne\mathcal O_E\) be an order-\(a\) torsion line bundle and put \[
L=p_E^*M\otimes p_{\mathbb P^1}^*\mathcal O(1).
\] Then \(H^0(L)=0\) because a nontrivial degree-zero line bundle on an elliptic curve has no section, but \[
L^{\otimes a}\simeq p_{\mathbb P^1}^*\mathcal O(a),
\qquad h^0(L^{\otimes a})=a+1.
\] A simpler torsion example keeps the zero effective divisor: any nontrivial torsion line bundle on a projective integral variety has no section (an effective nonzero divisor cannot have a trivial positive multiple), whereas its torsion power is trivial. The canonical class of a complex Enriques surface is a later example. The displayed product construction has the additional advantage of giving effective nonzero multiples. This is an explicit noneffective virtual class with effective nonzero multiples. It is an example supplied here, not attributed to Enriques.

The historical paragraph continuing onto p.~30 credits the idea to Enriques's canonical-class work of 1893--1896, the terminology ``virtual curve'' to Severi (1905), and the topological interpretation to Lefschetz. Its mathematically precise topological map is \[
\operatorname{Pic}(X)\longrightarrow H^2(X,\mathbb Z),
\qquad L\longmapsto c_1(L),
\] or the Poincaré-dual two-cycle class on the underlying compact oriented four-manifold. This does not identify virtual divisors with all two-cycles and does not recover linear equivalence: classes in \(\operatorname{Pic}^0(X)\) have zero first Chern class, and rational cohomology also forgets torsion. The statements on priority are those of the book; we have not read the paper of Severi of 1905 or the passage of Lefschetz.

\section{Superficie immagine del sistema somma}
\label{enriques-I-9}
\BookPages{sec.I.9}{30}{The image surface of a sum of systems}

Throughout this section, work on a smooth projective complex surface \(X\), after resolving the assigned base points of the systems. The symbol \(K\) in Enriques's \(|C+K|\) denotes an auxiliary system; it is \textbf{not} the canonical divisor, which will be written \(K_X\). If \(V\subset H^0(X,L)\) and \(W\subset H^0(X,M)\) have dimensions \(r+1\) and \(s+1\), the minimum sum is the projectivization of
\[
U=\operatorname{im}\bigl(V\otimes W\longrightarrow H^0(X,L\otimes M)\bigr).
\]

Its map is the product of the two rational maps followed by the Segre embedding, with any linear dependencies among the products removed. The complete sum uses all of \(H^0(X,L\otimes M)\). The cokernel of the multiplication map measures the difference; asking which positivity conditions make it vanish leads to projective-normality and syzygy questions, rather than following from completeness alone. Enriques's assertion that the image is generally a surface and \(R=\dim U-1>r+s\) has a general-position qualification in the printed text. It does not hold in general: two copies of one pencil give a conic image and \(R=2=r+s\). The construction in the ensuing paragraphs concerns two systems whose joint map has two-dimensional image. A common finite correspondence can still make that map generically many-to-one (Enriques, 1949, p.~30).

The strict dimension inequality can be justified in the intended case, with both systems positive-dimensional and with integral general members, as in the preceding discussion. The family of sums of one integral member from each system has dimension \(r+s\): the decomposition of a general divisor into its two integral components is unique, up to the finite interchange when appropriate. These sums are reducible. The minimum sum has an irreducible general member when its joint map has two-dimensional image, by the Bertini argument of §8. Thus the \(r+s\)-dimensional family of decomposable members is a proper closed subset of \(\mathbb P(U)\), forcing \(R>r+s\). This proves the bound rather than assuming injectivity of the entire multiplication map.

Here is the linear algebra behind the construction, including the step that Enriques leaves implicit. Choose \(c_0\in V\), \(k_0\in W\) with divisors \(C_0,K_0\) having no common component. The subspaces \(k_0V,c_0W\subset U\) meet precisely in the line spanned by \(c_0k_0\): a section divisible by both divisors is divisible by their sum, and the quotient is a global regular function on the connected projective surface. The subsystem
\[
U_0=k_0V+c_0W,\qquad \dim U_0=r+s+1,
\]
therefore gives a map to \(\mathbb P^{r+s}\). The two centers lie in the common hyperplane represented by the product section \(c_0k_0\). It is the projection from the common \(\mathbb P^{R-r-s-1}\) of the two centers in \(\mathbb P^R\). The fixed \(K_0\) lies in the center \(\mathbb P^{R-r-1}\), and fixed \(C_0\) in \(\mathbb P^{R-s-1}\). After projection they lie in \(\mathbb P^{s-1}\) and \(\mathbb P^{r-1}\), respectively. On the open set \(c_0k_0\ne0\), the coordinates recover all ratios \(c_i/c_0\) and \(k_j/k_0\). Thus the projected map generates exactly the joint function field of the two original maps. It is birational precisely when that field is \(\mathbb C(X)\). This proves the assertion about systems not belonging to a common involution, with ``involution'' read as their common generic finite equivalence relation, not as an automorphism of order two.

Two small misprints occur in this argument. The ambient space in the second paragraph is printed \(S_r\) for \(S_R\). The following paragraph interchanges \(C\) and \(K\) when naming the curves in the two centers. The dimensions following the projection and the specialization \(r=2,s=1\) confirm the intended assignment.

For the net--pencil case, choose coordinates
\[
[c_0k_0:c_1k_0:c_2k_0:c_0k_1]\in\mathbb P^3.
\]

The curve \(K_0\) goes to \(O=[0:0:0:1]\), while \(C_0\) maps to the line \(a=\{x_0=x_3=0\}\), which does not contain \(O\). Planes through \(O\) cut the net and planes through \(a\) cut the pencil. Write \(C^2=n\), \(C\cdot K=i\), and \(K^2=0\) on the model where the pencil is a morphism. Assuming the chosen \(C_0,K_0\) meet transversely in \(i\) points, blow those points up, with exceptional divisors \(E_1,\ldots,E_i\). The moving divisor of the four-dimensional vector space above is
\[
D=\pi^*(C+K)-\sum_{j=1}^{i}E_j,\qquad
D^2=n+i.
\]

Consequently a birational image has degree \(n+i\). Each \(E_j\) has \(D\cdot E_j=1\), so maps to a line. These are the \(i\) lines in the plane \(Oa=\{x_0=0\}\) left after removing the multiple line \(a\). The net contributes multiplicity \(i\) at \(O\); a general plane through \(a\) has residual pencil member of degree \(i\), so \(a\) has multiplicity \(n\). These are generic statements about the prescribed model. Nontransverse intersections must be replaced by their scheme lengths and infinitely near contributions; if the joint map has degree \(d>1\), the basic identity is \(D^2=d\deg\Phi\), rather than \(\deg\Phi=D^2\). Enriques explicitly imposes birationality before his degree computation (pp.~30--31).

Finally, products of a plane through \(O\) with one through \(a\) span the quadrics through \(O\cup a\). Their ambient vector space has dimension \(10-3-1=6\), hence projective dimension five. Restricting them to the surface and removing fixed parts recovers the minimum sum. This does not assert that the restricted system always has dimension five: when the image surface itself is a quadric, its equation gives a relation.

\textbf{Summary.} Enriques gives a geometric construction, with the birationality condition and its numerical consequences. The calculation above adds the kernels, the dimensions, and the base schemes; the theorem is as he states it. The two misprinted letters do not affect the construction.

\section{Caratteri virtuali}
\label{enriques-I-10}
\BookPages{sec.I.10}{31}{Virtual characters}

\subsection{Addition and the intrinsic definitions}

For Cartier divisors \(A,B\) on \(X\), the modern statements are
\[
(A+B)^2=A^2+B^2+2A\cdot B,\qquad
p_a(A+B)=p_a(A)+p_a(B)+A\cdot B-1,
\]
where
\[
p_a(D)=1+\frac{D^2+D\cdot K_X}{2}.
\]

For an effective divisor this equals \(1-\chi(\mathcal O_D)\); for a formal divisor class the same numerical expression defines its virtual arithmetic genus. Enriques writes these as \(n=n_1+n_2+2i\) and \(\pi=\pi_1+\pi_2+i-1\), with degrees and genera evaluated after resolving the assigned base cluster. If the general curves are smooth there, their geometric genera equal these arithmetic genera. The first formula is bilinearity; Enriques assumes the second from Noether and cites Enriques--Chisini, book V, vol.~III, p.~399 (Enriques, 1949, p.~31).

A proof valid also for nonreduced divisors uses
\[
0\longrightarrow\mathcal O_X(-D)\longrightarrow\mathcal O_X
\longrightarrow\mathcal O_D\longrightarrow0
\]
and surface Riemann--Roch. The latter says
\[
\chi(\mathcal O_X(D))=\chi(\mathcal O_X)
+\frac{D\cdot(D-K_X)}2.
\]

Subtracting Euler characteristics gives the displayed genus formula; expanding its quadratic expression gives the addition formula. This explains precisely the ``continuity'' used in the text: Euler characteristic is constant in a flat proper family, whereas normalization genus can drop. The required intersection and Riemann--Roch framework is given in Beauville (1996, chap.~I); an independently accessible proof is Vakil (2002, class 6, §2). No claim is made that these modern expositions were the first historical repairs.

Enriques defines the virtual degree of an isolated curve \(C\) by choosing \(|K|\) such that \(|K|\) and \(|C+K|\) have irreducible general members, then setting
\[
n=N-m-2i,\qquad N=(C+K)^2, m=K^2, i=C\cdot K.
\]

Existence of such an auxiliary system follows by taking an ample \(H\) and \(m\gg0\), so that both \(mH-C\) and \(mH\) are very ample. Its independence is not merely asserted: p.~32 computes the degree of \(C+K_1+K_2\) in two orders and cancels terms to obtain \(n_1=n_2\). This is a complete algebraic verification once the addition formula and the availability of sufficiently positive auxiliaries are granted. The analogous genus calculation, only indicated in the text, is
\[
p_a(C+K_1+K_2)
=p_a(C)+p_a(K_1)+p_a(K_2)
+C K_1+C K_2+K_1K_2-2.
\]

It is visibly symmetric in \(K_1,K_2\). The same argument applies to differences \(C-K\), regardless of whether their linear systems contain an effective divisor. Serre vanishing and very-ampleness after sufficiently high twisting supply the auxiliary systems (Stacks Project, Tag 0B5U).

Multiple components cause no difficulty. For an integral \(C\) and integer \(m>0\), for example,
\[
(mC)^2=m^2C^2,\qquad
p_a(mC)=1+m(p_a(C)-1)+\frac{m(m-1)}2C^2.
\]

This is the scheme-theoretic genus, not the genus of the reduced support. It can be negative. The assertion on p.~32 is therefore stronger and more useful than a statement only about smooth moving curves.

\subsection{Cohomological justification of the virtual formulas}

For a smooth curve \(C\subset X\), the conormal sequence
\[
0\to\mathcal O_C(-C)\to\Omega_X^1|_C\to\Omega_C^1\to0
\]
gives, after taking determinants,
\[
\omega_C\simeq(\omega_X\otimes\mathcal O_X(C))|_C,\qquad
2g(C)-2=C\cdot(C+K_X).
\]

Enriques does not prove surface Riemann--Roch in Chapter I; its dedicated treatment is Chapter IV. The complete reduction to curve Riemann--Roch is given in Chapter IV, Section 11. Its short form writes \(D=A-B\) with \(A,B\) smooth very ample divisors, obtained by a sufficiently positive twist and Bertini. The two restriction sequences then give
\[
\begin{aligned}
\chi(\mathcal O_X(D))-\chi(\mathcal O_X)
 &=\chi(\mathcal O_A(A))-\chi(\mathcal O_B(A))\\
 &=\frac{D\cdot(D-K_X)}2.
\end{aligned}
\]
Thus the virtual character formulas use an Euler-characteristic identity, without an assumption of vanishing.

Serre duality \(h^2(\mathcal O_X(D))=h^0(\mathcal O_X(K_X-D))\) rewrites this as
\[
h^0(D)-h^1(D)+h^0(K_X-D)
=1+p_a(X)+\tfrac12D\cdot(D-K_X).
\]

This identity is not the assertion that \(h^1(D)=0\). Treating an expected dimension as an actual dimension without a vanishing theorem is a logical step requiring separate justification. The standard textbook locations are Hartshorne (1977), Chapter V, §§1 and 3, with surface Riemann--Roch at Theorem V.1.6; the underlying curve formula, divisor sequences, and projective cohomology can also be checked in the separately identified Stacks Project references in the bibliography. The algebra displayed here is supplied in full so that the check does not depend on an inaccessible book passage.

For any effective Cartier divisor \(D\), possibly reducible or nonreduced, the sequence \(0\to\mathcal O_X(-D)\to\mathcal O_X\to\mathcal O_D\to0\) now yields
\[
\boxed{p_a(D):=1-\chi(\mathcal O_D)=1+\tfrac12D\cdot(D+K_X).}
\]

This is Enriques's virtual genus on an unmarked smooth model. In particular,
\[
\begin{aligned}
(A+B)^2&=A^2+2A\cdot B+B^2,\\
p_a(A+B)&=p_a(A)+p_a(B)+A\cdot B-1,\\
p_a(sD)&=1+\tfrac12(s^2D^2+sD\cdot K_X),\\
p_a(A-B)&=p_a(A)+p_a(B)-1-A\cdot B-B\cdot K_X.
\end{aligned}
\]

The last formula follows by expansion; it shows that arithmetic genus is not additive under formal subtraction. For a reduced integral curve, normalization gives \(p_a(C)=g(\widetilde C)+\sum_P\delta_P\). For a disconnected divisor, arithmetic genus may be negative. For the zero divisor the displayed virtual-genus polynomial gives 1, consistently with \(1-\chi(\mathcal O_{\varnothing})=1\). Thus a virtual genus is a numerical function, not an assertion that a smooth curve of that genus exists.

\subsection{Birational behavior and assigned points}

Let \(\pi:Y\to X\) blow up a smooth point \(p\in X\), with exceptional divisor \(E\), and let a curve \(C\) have multiplicity \(m\) at \(p\). Then
\[
\pi^*C=\widetilde C+mE,\quad E^2=-1,\quad
K_Y=\pi^*K_X+E,\quad\pi^*C\cdot E=0,
\]
and hence
\[
\widetilde C^{\,2}=C^2-m^2,\qquad
p_a(\widetilde C)=p_a(C)-\binom m2.
\]

The canonical coefficient can also be checked in the chart \(x=u,\ y=uv\), where \(dx\wedge dy=u\,du\wedge dv\). Total transform preserves both \(C^2\) and \(p_a(C)\). Strict transform does not. Enriques's \(\bar C+o\) on pp.~32--33 is the multiplicity-one illustration; the general expression requires \(mE\). His discussion is not a claim that self-intersection is an invariant of a bare curve under arbitrary birational maps. It is about a divisor together with the decision whether particular proper or infinitely near points are assigned base points.

More precisely, for an assigned cluster with multiplicities \(m_i\), let \(E_i^*\) denote the total transforms of the exceptional divisors. The corresponding class is
\[
D'=\pi^*D-\sum_i m_iE_i^*.
\]

Because \(E_i^*\cdot E_j^*=-\delta_{ij}\), one obtains
\[
(D')^2=D^2-\sum_i m_i^2,\qquad
p_a(D')=p_a(D)-\sum_i\binom{m_i}{2}.
\]

These equations also explain the unusual but deliberate permission on p.~33 to assign a multiplicity smaller than the curve's actual multiplicity. If the actual multiplicity is \(a>m\), the virtual transform includes \((a-m)E\); it need not equal the reduced strict transform. The appropriate modern setting is the divisor class on the specified blowup, or the language of virtual multiplicities and clusters (Casas-Alvero, 2000, chaps. 3--4).

Two qualifications are essential. First, \(\binom m2\) is the \textbf{arithmetic genus drop of one blowup}. The normalization-genus defect of an arbitrary multiplicity-\(m\) singularity may be larger, because additional singularities remain infinitely near. For \(y^2=x^5\), the first drop is one and the total delta invariant is two. Second, \(m^2\) is the contribution removed by the first blowup from the intersection of two multiplicity-\(m\) curves. Their entire local intersection number equals \(m^2\) only if their tangent cones have no common direction. For instance \(y=0\) and \(y=x^2\) have multiplicities one but local intersection two; one unit remains infinitely near. Enriques's infinitesimal conventions accommodate both facts; the last two sentences of p.~33 are to be read with them, and not as formulas for the normalization genus or for the total local intersection.

\section{Curve eccezionali}
\label{enriques-I-11}
\BookPages{sec.I.11}{33}{Exceptional curves}

\subsection{Definitions and examples}

An irreducible exceptional curve of the first kind is, in the modern smooth-surface formulation, a smooth rational curve \(E\simeq\mathbb P^1\) with \(E^2=-1\). Equivalently, it is the entire exceptional fiber of the blowup of a smooth point, or a curve contractible by a birational morphism to a smooth point with no other exceptional component in that local fiber. The qualification ``entire'' matters: a \((-2)\)-component of a larger exceptional fiber need not itself be contractible to a smooth point. Enriques explains this distinction explicitly in §12. His words about the neighborhood of a smooth point are stronger than simply ``a curve mapped to some point'' (pp.~33--35).

His second kind refers to curves made exceptional through a birational transformation with assigned base points on the curve. For a smooth rational curve with self-intersection \(\nu\ge0\), blowing up \(\nu+1\) smooth points on it gives a \((-1)\)-curve, which can then be contracted. The distinction depends on the model, not solely on the birational class of the surface. A safely formulated version of the converse requires keeping track of the assigned singularity cluster and of the entire exceptional fiber. Resolving an arbitrary rational map can produce several exceptional components, so ``resolve the base points'' alone is not a proof that every named component is a \((-1)\)-curve.

All the elementary examples on p.~34 fit this interpretation. On a smooth cubic surface the 27 lines are \((-1)\)-curves. Its familiar presentation as the blowup of six general plane points gives their classes: the six \(E_i\), fifteen \(H-E_i-E_j\), and six \(2H-\sum_{j\ne i}E_j\). Each has square \(-1\), arithmetic genus zero, and anticanonical degree one; the anticanonical embedding therefore makes it a line. This uses the classical cubic-surface representation assumed in Enriques's example. Its plane representation may be chosen so that any prescribed one of the 27 lines is one of the exceptional divisors over the six base points; that choice is imported from the classical representation theorem. In the plane, a degree-\(d\) curve has square \(d^2>0\), so there is no first-kind curve. A line is contracted by the standard quadratic map after assigning two of its base points on the line; its strict transform has square \(1-1-1=-1\). A smooth conic is contracted by a homaloidal cubic net of type \((3;2,1,1,1,1)\), whose five base points lie on it: the net meets the conic in \(6=2+1+1+1+1\) assigned intersections, and the conic's strict transform has square \(4-5=-1\). The double point here is a double base point of the \emph{net}, not a double point of the conic. Generic placement is required for this to be the stated homaloidal net.

The intersection count \(C\cdot\omega=\sum i_j\) in the transformation discussion on p.~34 likewise presupposes multiplicity-one branches of \(\omega\) at the assigned centers. For a singular curve the resolved formula is \(\sum i_j\operatorname{mult}_{p_j}\omega_j\), including the infinitely near centers and strict transforms. Adding a positive auxiliary system should be understood as constructing a projective model of the resolved graph: a sufficiently ample auxiliary realizes the required morphisms. Multiplying sections alone on the original surface does not erase their original base ideal.

The formulas \(\varrho=0,\nu=-1\) for the first kind are correctly obtained by Enriques from \(C=E+C_1\), \(E\cdot C_1=1\), and the sum formulas. Explicitly his equations are \(n=(n-1)+\nu+2\) and \(\pi=\pi+\varrho+1-1\), giving \(\nu=-1\) and \(\varrho=0\). In modern terms, \(N_{E/X}\simeq\mathcal O_{\mathbb P^1}(-1)\), so \(E^2=-1\); adjunction gives \(p_a(E)=0\). Conversely, an integral curve of arithmetic genus zero is smooth rational: its normalization sequence gives \(p_a(E)=g(\widetilde E)+\sum\delta_p\), with nonnegative summands. Thus Enriques's assertion that a first-kind curve cannot have a double point is correct. It does not depend on an unproved general smoothing principle.

For the second kind, \(\varrho=0\) on p.~35 must be read with the assigned-point convention of §10 when the original curve is singular. It is \textbf{not} a true assertion that every birationally contractible integral plane curve has arithmetic genus zero. A nodal plane cubic has \(p_a=1\); blow up its node to get a smooth rational curve of square \(9-4=5\), then blow up six smooth points on its strict transform to obtain a \((-1)\)-curve and contract it. The resulting rational map contracts the original cubic to a smooth point. Its adjusted genus is \(1-\binom22=0\), exactly as the assigned-cluster convention predicts. The stated numerical examples \(\nu=0,1,4\) for a ruling fiber, a line, and a conic are their self-intersections on the indicated models.

\subsection{The converse on p. 36}

Enriques anticipates Castelnuovo's criterion. Starting with a sufficiently general system \(|C|\), he adds \(E\) until \(C+iE\), where \(i=C\cdot E\), has zero intersection with \(E\). The first addition has \((C+E)\cdot E=i-1\). The calculations
\[
(C+E)^2=n+2i-1,\qquad
p_a(C+E)=\pi+i-1,
\]
are correct, and \(n-2\pi\) increases by one. The crucial assertion is that the addition actually produces new sections and eventually a base-point-free contracting system. Enriques explicitly says that its effectiveness will be justified later. Thus these pages offer a sketch with an acknowledged dependency, not a completed proof of contraction.

A modern completion makes the positivity requirement explicit. Choose a very ample \(H\), sufficiently positive that \(H^1(X,\mathcal O_X(H))=0\), and put \(i=H\cdot E>0\). For \(1\le j\le i\), use
\[
0\to\mathcal O_X(H+(j-1)E)\to\mathcal O_X(H+jE)
\to\mathcal O_{\mathbb P^1}(i-j)\to0.
\]

Inductively, \(H^1(H+jE)=0\), the restriction map is onto, and
\[
h^0(H+jE)-h^0(H+(j-1)E)=i-j+1.
\]

The old sections generate away from \(E\); the lifted sections of \(\mathcal O_{\mathbb P^1}(i-j)\) generate on \(E\). Hence \(|H+iE|\) is generated everywhere and restricts trivially to \(E\). Its map contracts \(E\) and is birational and quasi-finite off \(E\). Take its Stein factorization \(b:X\to Y\). The remaining issue is that \(b(E)\) is smooth, which does not follow just from \(E\cdot(H+iE)=0\).

For that last step, successive infinitesimal neighborhoods of \(E\) have quotients \(\mathcal O_E(-mE)\simeq\mathcal O_{\mathbb P^1}(m)\). Their first cohomology vanishes. The associated graded ring at the contracted point is generated by the two sections of \(\mathcal O_{\mathbb P^1}(1)\), with degree-\(m\) piece of dimension \(m+1\); the formal-functions argument identifies the completed local ring with \(\mathbb C[[u,v]]\). Thus the point is regular and \(b\) is its blowup. This supplies precisely the step missing from a purely numerical contraction argument. Full scheme-theoretic versions of the construction and smoothness argument are Stacks Project, Tags 0C2M and 0C2L. The name Castelnuovo's criterion is standard; this commentary does not attribute the first complete historical proof to the modern online exposition.

\subsection{Birational invariants and the chosen model}

For a smooth projective surface, \(p_g=h^0(K_X)\), \(q=h^1(\mathcal O_X)\), and \(P_m=h^0(mK_X)\) are birational invariants. One can check this for a blowup and then use factorization of birational maps between smooth surfaces. Indeed \(\pi_*\mathcal O_Y=\mathcal O_X\) and \(R^1\pi_*\mathcal O_Y=0\), while any pluricanonical form on \(Y\) is a pluricanonical form away from the exceptional point and extends across that codimension-two point on smooth \(X\). Pullback gives the reverse inclusion. Therefore \(p_a(X)=p_g-q\) is invariant too. By contrast \(K_Y^2=K_X^2-1\); an expression involving \(K_X^2\), such as \(p_a(K_X)=K_X^2+1\), requires its chosen-model or minimal-model convention.

\subsection{Numerical inequality, ruled surfaces, and termination}

For a smooth general member \(D\) of a moving system, adjunction rewrites Enriques's inequality as
\[
N>2\Pi-2\quad\Longleftrightarrow\quad K_X\cdot D<0.
\]

After resolving its base points, \(D\) is nef. An effective pluricanonical divisor would have nonnegative intersection with it. Hence all plurigenera \(P_m(X)\) vanish. Over \(\mathbb C\), the classification identifies these surfaces as birationally ruled, including rational surfaces. Conversely, sufficiently positive sections on a ruled model have square larger than \(2g-2\). Enriques announces that classification implication for later chapters; it is not proved within pp.~1--40. The modern classification is summarized in Beauville (1996, chaps. III, V, and the classification chapters). The stated bound \(n\le2\pi-2\) on a nonruled surface is consequently correct with the same resolved-system convention.

There is also a clean proof of the claim about second-kind curves in its smooth rational formulation. If \(E\simeq\mathbb P^1\) and \(E^2=\nu\ge0\), then \(E\) is nef and \(K_X\cdot E=-\nu-2<0\). Again no pluricanonical divisor can be effective. Alternatively, Enriques's repeated addition is made effective by starting with a sufficiently positive \(H\) as above; restriction degrees now never decrease. Direct calculation gives
\[
(H+jE)^2-2p_a(H+jE)+2
=H^2-2p_a(H)+2+j(\nu+2),
\]
which eventually becomes positive. This justifies his iterative argument on pp.~36--37, without treating arithmetic growth alone as a guarantee of sections. Equivalently, the normal bundle of a smooth rational curve with nonnegative square has vanishing \(H^1\) and positive-dimensional sections; its unobstructed deformations sweep an open subset. The resulting uniruledness implies ruledness over \(\mathbb C\).

For finitely many first-kind curves \(E_j\), one must preserve the original numerical hypothesis when choosing the positive starting divisor. On the smooth model under discussion, the moving divisor \(C\) is nef. Put \(G=\sum_jE_j-K_X\). The source's hypothesis is exactly \(C\cdot G>0\), by adjunction. Choose an ample divisor \(A\) and then \(m\gg0\) so that \((mC+A)\cdot G>0\). Since \(C\) is nef, \(mC+A\) is ample. A sufficiently large multiple \(H=t(mC+A)\) is very ample, has \(H^1(X,\mathcal O_X(H))=0\), and still satisfies \(H\cdot G>0\). Thus replacement by \(H\) retains the needed inequality; an arbitrary positive replacement would not justify that step.

Now set \(i_j=H\cdot E_j\). If the curves are disjoint, simultaneous contraction gives
\[
D=H+\sum_j i_jE_j,\quad
D^2=H^2+\sum_j i_j^2,\quad
p_a(D)=p_a(H)+\sum_j\binom{i_j}{2}.
\]

Thus the displayed hypothesis \(\sum i_j>2\pi-2-n\) implies the desired inequality. Intersecting \((-1)\)-curves cannot be simultaneously interpreted as disjoint blowup fibers. Nevertheless the \emph{existence inequality} need not be discarded: starting with sufficiently positive \(H\), add each \(E_j\) exactly \(i_j\) times. At each stage the restriction degree is at least \(i_j-m\ge0\), augmented by nonnegative intersections with previously added curves, so the same cohomology argument gives a generated system with irreducible general member. Cross terms change its square and genus, but cancel in
\[
-K_X\cdot D=-K_X\cdot H+\sum_j i_j.
\]

Finally, a succession of actual \((-1)\)-contractions terminates because each lowers the Picard number by one. This yields a minimal smooth model without any numerical circularity. Uniqueness for a nonruled surface is a further theorem, not a consequence of termination alone. On a nonruled surface the second-kind phenomenon above is absent, so this is the interpretation of Enriques's model ``without exceptional curves.'' It may still contain rational \((-2)\)-curves. Such curves can contract to singular points and are not exceptions to the smooth-point assertion.

\section{Nota sulle curve eccezionali riducibili}
\label{enriques-I-12}
\BookPages{sec.I.12}{37}{Note on reducible exceptional curves}

The correct modern objects are \textbf{total exceptional divisors}, distinguished from the strict transforms of their components. Blow up a sequence of proper or infinitely near points \(p_0=O,p_1=O_1,\ldots,p_s=O_s\). Denote the final strict transforms by \(E_0,\ldots,E_s\), and by \(E_i^*\) the total transform of the exceptional divisor created at step \(i\). At creation each is a \((-1)\)-curve. The total-transform classes always satisfy
\[
E_i^*\cdot E_j^*=-\delta_{ij},\qquad
p_a(E_i^*)=0.
\]

For distinct proper points these cycles are disjoint reduced curves. Here ``connected'' refers to intersections of components; Chapter I does not define numerical \(1\)-connectedness, which would require \(A\cdot B\ge1\) for every decomposition into nonzero effective divisors. Nor does it prove a converse for arbitrary connected divisors with square \(-1\) and arithmetic genus zero. The actual cycles carry the stronger structure of successive blowups and proximity relations. Specializing centers to infinitely near points makes their supports connected and can make the cycles nonreduced. This supplies a rigorous replacement for the ``principle of continuity'': use pullbacks in a sequence of blowups, or a flat family of blowups when a specialization is explicitly desired. Numerical invariance follows immediately from pullback, rather than from an unspecified degeneration.

For a free chain along a smooth branch, the source's formulas become
\[
\Omega_i=E_i^*=E_i+E_{i+1}+\cdots+E_s,\qquad 0\le i\le s.
\]

The graph is a chain with \(s+1\) vertices and \(s\) edges. One has \(E_j^2=-2\) for \(j<s\), \(E_s^2=-1\), adjacent intersections one, and all other intersections zero. Therefore
\[
\Omega_0^2=s(-2)-1+2s=-1,\qquad
p_a(\Omega_0)=\sum_{j=0}^s0+s-s=0.
\]

Page 38 has \(s-1\) in both calculations and stops the sequence of blowups at \(F_s\), although it lists \(O,O_1,\ldots,O_s\). This is an indexing slip, and it does not affect the characters. Under the displayed indexing, the last surface must be \(F_{s+1}\) and the edge count must be \(s\). The same shift affects the sentence locating the creation of \(\omega_i\) on \(F_i\).

The degrees \(i-i_1,i_1-i_2,\ldots,i_s\) on p.~37 are \textbf{projective orders with respect to the transforming system}, not self-intersections. On the blown-up surface that system has class \(L=\pi^*A-\sum m_iE_i^*\). For a free chain,
\[
L\cdot E_j=m_j-m_{j+1},\quad j<s,\qquad
L\cdot E_s=m_s.
\]

These are degrees of the restricted line bundles. As in §6, if the induced map on \(E_j\) has degree \(d_j\) onto its image, the precise equality is \(L\cdot E_j=d_j\deg\varphi(E_j)\). The printed projective orders therefore require degree one on each component; sufficiently strong separation of the relevant jets supplies that condition. Positivity of the differences alone does not. Subject to this mapping-degree qualification, the formulas give the stated telescoping degree sum. These positive orders are different from the negative virtual degrees computed on p.~38.

The first satellite example is equally exact. Blow up \(p_0\), then \(p_1\in E_0\), then the intersection of the two resulting exceptional components. On the final surface,
\[
E_0^2=-3,\quad E_1^2=-2,\quad E_2^2=-1,\qquad
E_0E_1=0, E_0E_2=E_1E_2=1,
\]
and
\[
\Omega_0=E_0+E_1+2E_2,\quad
\Omega_1=E_1+E_2,\quad\Omega_2=E_2.
\]

For assigned multiplicities \(m_0,m_1,m_2\), the same example gives \[
L\cdot E_0=m_0-m_1-m_2,\qquad
L\cdot E_1=m_1-m_2,\qquad L\cdot E_2=m_2.
\] In particular the first order drops from \(m_0-m_1\) to \(m_0-m_1-m_2\) and the new component has restricted degree \(m_2\), with the same mapping-degree qualification as above. The factor two occurs because the last center has multiplicity two on the previous total exceptional divisor. Directly,
\[
\Omega_0^2=-3-2-4+4+4=-1,\qquad
K_Y\Omega_0=1+0-2=-1,\qquad p_a(\Omega_0)=0.
\]

Page 38 has \(\omega+\omega_1+2\omega_2\). Page 39 says that the transformed \(\omega_1\) is counted twice, where \(\omega_2\) is meant.

In general, write \(p_j\succ p_i\) when \(p_j\) lies on the current strict transform of the exceptional divisor created at \(p_i\). Then
\[
E_i=E_i^*-\sum_{p_j\succ p_i}E_j^*.
\]

If \(t_i\) later centers are proximate to \(p_i\), this gives \(E_i^2=-1-t_i\). For the degree of the restricted line bundle, and hence for projective order under the same degree-one qualification, it gives the proximity expression
\[
L\cdot E_i=m_i-\sum_{p_j\succ p_i}m_j.
\]

The triangular proximity matrix is invertible over the integers; its inverse expresses every total transform as an effective weighted sum of strict components. This provides a reproducible calculation with Gram matrix \(-I\), and tests free and satellite configurations alike. The final intersection graph must be updated at every blowup: blowing up a smooth point of one component appends an edge; blowing up an intersection removes that edge and inserts the new component between its two endpoints. This is the precise version of Enriques's statement that \(\omega_i\) may meet \(\omega_{i+t}\) rather than its chronological successor. Merely knowing that two centers were consecutive does not determine the final adjacency.

The coefficients in \(\Omega_0=\sum h_iE_i\) have a simple recursion. The initial coefficient is one; a free blowup inherits the coefficient of the component through its center, while a satellite blowup receives the sum of the two coefficients through its center. To interpret Enriques's minimum-order rule, choose a curvette transverse to \(E_i\) away from the other exceptional components. Its image is a branch through the specified chain, with multiplicity \(h_i\) at \(O\). Any branch passing through that chain has at least this multiplicity; this follows by intersecting its strict transform with the total transform of a general line through \(O\). Thus the coefficient equals the minimum possible order of such a branch. Apply the same construction starting at \(p_i\) to obtain every \(\Omega_i\).

Enriques attributes the general analysis to Barber and Zariski. The paper is Barber, S. F., and Zariski, O. (1935), ``Reducible exceptional curves of the first kind,'' American Journal of Mathematics, 57(1), 119--141, DOI 10.2307/2372025 (the book prints ``E. Barber'' and ``Ann. Journ. of Math.''). We did not consult its proof; the recurrence above is derived directly. Casas-Alvero (2000, chaps. 3--4) is a modern reference for the infinitely near and virtual-multiplicity framework.

In the footnotes, the mark after ``Enriques'' is printed (2), where (3) is meant: note (2) explains how to regard an infinitely near point as proper, and note (3) is the Enriques--Chisini reference.

\textbf{Relative canonical interpretation.} The final sum on p.~39 has a natural interpretation not yet given there:
\[
\Omega_0+\cdots+\Omega_s=K_Y-\pi^*K_X.
\]

It is the relative canonical divisor of the composite blowup. This follows by applying the one-point canonical formula at each step. In the satellite example it is \(E_0+2E_1+4E_2\). Its square is \(-(s+1)\) and its arithmetic genus is \(-s\), as expected for a flat limit of \(s+1\) disjoint rational curves. Connected nonreduced support therefore does not force arithmetic genus to be nonnegative. This is a useful preparatory example for the canonical systems of the next chapter; it is an explanatory extension, not a claim of a new result.

\section{Serie caratteristica virtuale}
\label{enriques-I-13}
\BookPages{sec.I.13}{40}{The virtual characteristic series}

For a smooth effective curve \(C\subset X\), its intrinsic virtual characteristic series is
\[
|N_{C/X}|=|\mathcal O_C(C)|,\qquad \deg N_{C/X}=C^2.
\]

The characteristic series obtained by deforming \(C\) \emph{within its complete linear system} is the projectivized image of
\[
H^0(X,\mathcal O_X(C))/\mathbb C\longrightarrow H^0(C,N_{C/X}).
\]

The two need not be equal on an irregular surface. The defining sequence is
\[
0\to\mathcal O_X\to\mathcal O_X(C)\to N_{C/X}\to0.
\]

Its boundary \(\delta:H^0(N_{C/X})\to H^1(\mathcal O_X)\) measures the missing directions. Thus the defect in vector-space dimension is \(\dim\operatorname{im}\delta\le q\), with equality if \(H^1(X,\mathcal O_X(C))=0\). This makes the relation to the front matter's irregularity discussion precise.

Enriques constructs the virtual series using an auxiliary \(|K|\), restricting \(|C+K|\) to \(C\), imposing the divisor \(C\cap K_0\) for a fixed \(K_0\in|K|\), and removing it. The words ``passes through the intersections'' must include this removal: the unreduced degree would be \(C^2+C\cdot K\). After removal, the underlying line bundle is intrinsically \(N_{C/X}\). His final sentence about choosing \(K\) sufficiently large is justified by
\[
0\to\mathcal O_X(K)\to\mathcal O_X(C+K)
\to\mathcal O_C(C+K)\to0.
\]

For \(K=mH\), \(m\gg0\), Serre vanishing gives \(H^1(X,\mathcal O_X(K))=0\), so restriction is surjective and the residual series is the entire \(|N_{C/X}|\). This is a correct modern completion of the existence claim (Stacks Project, Tag 0B5U).

There is, however, a real qualification to the preceding independence assertion. Arbitrary auxiliary systems satisfying only the two stated irreducibility conditions can produce different \textbf{subseries}. If \(k\in H^0(X,\mathcal O_X(K))\) defines \(K_0\), a diagram of the two exact sequences shows that the vector space of residual sections obtained from this \(K_0\) is
\[
V_K=\{s\in H^0(N_{C/X}):
 k_*\delta(s)=0\text{ in }H^1(X,\mathcal O_X(K))\}.
\]

It equals all of \(H^0(N_{C/X})\) when \(H^1(K)=0\), but this need not happen for a small auxiliary pencil. Consequently the line bundle, its complete series, or the eventual sufficiently positive construction is independent; for every subseries that is actually cut out, the assertion does not hold literally. Comparing three sum systems does not by itself prove that all their restriction maps are surjective.\footnote{Independence is proved above for a sufficiently ample auxiliary system; the example below concerns the unrestricted sentence. On p. 40 Enriques first says ``Questa serie invero riesce indipendente dalla scelta di \(|K|\)'' and then that \(|K|\) may be chosen to cut a complete series. The invariant is the complete intrinsic series.}

\textbf{Worked example.} Let \(E\) be an elliptic curve, \(f:E\to\mathbb P^1\) a map of degree two, \(A=f^*\mathcal O_{\mathbb P^1}(1)\), and \(X=E\times\mathbb P^1\). Let \(C\) be the graph of \(f\), and let \(|K|\) be the pencil \(E\times\{t\}\). Then
\[
\mathcal O_X(C)=p_1^*A\otimes p_2^*\mathcal O(1),\quad
C^2=4,\quad N_{C/X}=A^2,
\]
\[
h^0(X,\mathcal O_X(C))=2\cdot2=4,\qquad
h^0(C,N_{C/X})=4.
\]

The ordinary characteristic image has vector dimension three after quotienting by the section defining \(C\). Multiplication \(H^1(\mathcal O_X)\to H^1(\mathcal O_X(K))\) by \(k\) is injective, by the product cohomology formula. Therefore this auxiliary pencil still yields vector dimension three, whereas a sufficiently ample auxiliary system yields four. Both \(|K|\) and \(|C+K|\) have irreducible general members; the latter system is base-point-free with a two-dimensional image, so its general member is smooth and irreducible by Bertini. For an explicit double cover \(E:y^2=q_4(x)\), the three pullback sections \(1,x,x^2\) lie in \(H^0(A^2)\), while \(y\) supplies its fourth direction. This verifies the defect.

The hypothesis \(n=C^2>0\) on p.~40 is not needed to define the normal bundle. Nor does positive degree alone ensure a nonempty complete linear series on a curve of high genus. The modern definition allows an empty projectivized space, degree zero, and negative degree. For Cartier divisors that are singular or nonreduced, \(\mathcal O_C(C)\) and its normal sheaf still make sense; interpreting a linear series via moving effective point divisors requires the usual additional care about sections which vanish on a component.

\begin{example}[Positive square with empty virtual characteristic series]
Choose a smooth curve \(B\) of genus \(g\ge2\) and a line bundle \(N\) of degree \(1\le d<g\) with \(H^0(B,N)=0\). On the ruled surface \(\mathbb P(\mathcal O_B\oplus N)\), using the quotient convention, the section corresponding to the quotient onto \(N\) has normal bundle \(N\), square \(d>0\), and no infinitesimal normal section. This example gives the precise reason that positive virtual degree does not guarantee an effective characteristic series.
\end{example}

Finally, first-order embedded deformations of a Cartier divisor have tangent space \(H^0(N_{C/X})\). A family \(C_t\) differentiates to such a section, and the characteristic divisor is its zero divisor when defined. This proves the local meaning of the final paragraph's ``infinitely near curves.'' Locally a deformation over \(\mathbb C[\varepsilon]/(\varepsilon^2)\) is described by an \(\mathcal O_X\)-linear map \(\mathcal I_C\to\mathcal O_C\), factoring through \(\mathcal I_C/\mathcal I_C^2\); gluing identifies these with \[
H^0\bigl(\mathcal{H}om(\mathcal I_C/\mathcal I_C^2,\mathcal O_C)\bigr)
=H^0(N_{C/X}).
\] The normal bundle and divisor sequence are The Stacks Project Authors (2026), Tags 0C4S and 0B3P; the local deformation interpretation and its gluing obstructions are treated by Hartshorne (2010, Chapters 1--2). It does \textbf{not} assert that every tangent vector integrates to an actual smooth family, or that every family has complete characteristic series. Obstructions and semiregularity are separate questions; the precise modern treatment is the normal-sheaf and Picard-scheme framework discussed in Kleiman (2005, Remark 5.18), together with the sources cited there. Thus p.~40 introduces the object needed for the later completeness problem, rather than solving that problem.

The historical notes distinguish three attributions. Enriques cites his 1896 \emph{Introduzione}, §§15--16, for virtual characters; Severi's 1904 paper for the virtual characteristic series; and a Castelnuovo communication dated 25 December 1898, no. 4, for the implicit earlier appearance. The verified full Severi reference is \emph{Osservazioni sui sistemi continui di curve appartenenti ad una superficie algebrica}, \emph{Atti della Reale Accademia delle Scienze di Torino}, 39, 376--392. We have not seen the letter; the attribution is Enriques's. His genus-two symmetric-product example concerns the surface of unordered pairs of points of a genus-two curve; it is birational to its Jacobian by the degree-two Abel map, with the canonical pencil contracted. The old adjective ``iperellittica'' does not mean the modern class of bielliptic surfaces.

\subsection{Semiregularity and the later completeness theorem}

For an effective Cartier divisor \(C\), put \(N=\mathcal O_C(C)\) and consider the two connecting maps
\[
H^0(N)\xrightarrow{\delta}H^1(\mathcal O_X),\qquad
H^1(N)\xrightarrow{\sigma}H^2(\mathcal O_X).
\]

The first measures the difference between deformations within one linear system and deformations which change the line bundle. The second is the semiregularity map: \(C\) is \textbf{semiregular} when \(\sigma\) is injective. These are different assertions.

Set
\[
R=q+h^0(\mathcal O_X(C))-1-h^1(\mathcal O_X(C)).
\]

The long exact sequence itself gives
\[
h^0(N)=R+\dim\ker\sigma.
\]

To check this without an expected-dimension shortcut, write \(a\) for the rank of \(H^1(\mathcal O_X)\to H^1(\mathcal O_X(C))\). Exactness gives \(h^0(N)=h^0(C)-1+q-a\) and \(\dim\ker\sigma=h^1(C)-a\), which is the asserted identity.

The additional deformation theorem says, over \(\mathbb C\), that semiregularity implies smoothness of the divisor scheme at \([C]\). Obstruction classes lie in \(H^1(N)\) and have zero image under \(\sigma\); injectivity therefore kills them. The assertion about their image is a genuine theorem, not a consequence of the preceding dimension count: Mumford (1966, pp.~157--159) gives the obstruction calculation, and Kleiman (1973, theorem on p.~307; 2005, Remark 5.18) gives the algebraic formulation. Together with the tangent-space identification \(T_{[C]}\operatorname{Div}(X)=H^0(N)\), this yields the precise equivalence
\[
C\text{ semiregular}
\quad\Longleftrightarrow\quad
\operatorname{Div}(X)\text{ smooth of dimension }R\text{ at }[C].
\]

The dimension qualification cannot be omitted. In the sufficiently positive case actually used in the front-matter proof, \(H^1(\mathcal O_X(C))=0\); here the Abel map to the smooth Picard scheme is smooth, and the required family is already explicitly constructed as a projective bundle. Thus that argument does not assume the full semiregularity theorem in order to manufacture the family it needs. Grothendieck (1961, Exposé 221, Corollary 5.4 and §§5.5--5.6) directly treats the normal-sheaf tangent space and the two relevant vanishing cases. Page 40 of Enriques introduces the characteristic object; none of these later deformation-theoretic conclusions is claimed to be proved on that page.

The auxiliary formula \(V_K=\ker(k_*\delta)\) also leaves a concrete exercise: for a fixed \((X,C)\), determine the effective auxiliaries whose multiplication map annihilates \(\operatorname{im}\delta\). This is a problem about specified cohomology maps, not an asserted open theorem. The surviving historical ambiguity is whether Enriques intended an implicitly completed series or an unstated positivity condition in the earlier independence sentence; either reading must retain the distinction proved above. Similarly, general contraction to singular points requires more than Castelnuovo's smooth-point criterion: rational \((-2)\)-curves and the nonreduced cycles of Section 12 already mark that boundary.

\Entry{comm}{6}\chapter{Sistemi covarianti e invarianti}\ChapterEnglish{Covariant and invariant systems}

The divisor theory of Chapter I now acquires its intrinsic covariant class. Enriques constructs the Jacobian system, subtracts three copies of the original system to obtain the canonical class, and uses adjunction to define the geometric genus, linear genus, and plurigenera (pp.~41--65; p.~66 is blank). The governing identities are \[
J(D)\sim K_X+3D,\qquad D'=K_X+D.
\] They are identities of line-bundle classes, including virtual classes without effective representatives. In the notation used here, \(X\) is smooth and projective over \(\mathbb C\), \(K_X\) is its canonical class, and \(p_a(D)=1+(D^2+K_X\cdot D)/2\). Enriques's relative characters are \(p^{(1)}=1+K_X^2\) and \(p^{(2)}=K_X^2\); his surface genus is \(p_g=h^0(X,\omega_X)\). His ``degree'\,' in these formulas is self-intersection, with assigned base conditions resolved, rather than projective order. The distinctions between complete systems and their restricted series, between strict and total transforms, and between discrepancy and inherited fixed components remain essential.

\section[Curve jacobiane]{Curve jacobiane (pp.~41--42)}\label{commentary-II-1}
\BookPages{sec.II.1}{41}{Jacobian curves}

\subsection{Definition and Enriques's argument}

A net is a projective two-dimensional linear system. Its Jacobian is the locus where a member has a double point, equivalently where two members are tangent. At a point where the evaluation and first-derivative conditions have their expected rank, a linear combination of two tangent local equations has zero value and zero differential, proving the equivalence. This is a determinantal construction: its multiplicities, not just its reduced support, are essential.

For plane curves of degree \(n>1\), Enriques states that the Jacobian has degree \(3n-3\). At an ordinary assigned base point of multiplicity \(i\), its multiplicity is generically \(3i-1\). A simple base point gives a double point of the Jacobian; a common tangent there gives generically a triple point with that tangent. ``In general'' is essential: further infinitesimal conditions can raise multiplicity. The planar multiplicities are imported from Enriques and Chisini (1918, Book III, chapter I, Section 5); the surface extension is sketched by osculation. Transfer to a smooth surface is justified by finite-order osculation and rational local models. An exact local-coordinate calculation makes the required finite-order argument precise.

For a fixed irreducible system of projective dimension greater than two, Enriques proves linear equivalence of its defined Jacobian divisors. Two nets sharing a pencil span a projective three-dimensional subsystem. Nets through that pencil form a \(\mathbb{P}^1\); their Jacobians form a rational pencil of curves. Two nets sharing only one curve are compared through an auxiliary net sharing a pencil with each. Nets with no common member are linked through a third sharing one member with each. Transitivity finishes the proof. It uses the earlier result that a rational pencil is linear.

An implicit hypothesis must be retained in ``arbitrary nets'': each Jacobian under comparison must be a divisor, not an identically zero determinant. An irreducible net over \(\mathbb C\) gives a generically finite map, but a special subnet of a larger irreducible system may be composed with a pencil. For example \(\langle x^2,xy,y^2\rangle\subset H^0(\mathbb{P}^2,\mathcal O(2))\) has identically zero Jacobian. This is a convention of genericity; the equivalence of the Jacobian divisors that are defined is not affected.

\subsection{Modern proof by principal parts}

For \(L=\mathcal O_X(D)\), the first-principal-parts sequence is \[
0\longrightarrow\Omega_X^1\otimes L\longrightarrow P_X^1(L)
\longrightarrow L\longrightarrow0.
\] The middle bundle has rank three and determinant \(\omega_X\otimes L^3\). See the Stacks Project (n.d., Section 18.34, Lemma 18.34.6) for the principal-parts sequence. Three sections \(V\subset H^0(X,L)\) give \[
V\otimes\mathcal O_X\longrightarrow P_X^1(L).
\] Its determinant, when nonzero, defines a divisor in \(|K_X+3D|\). In local coordinates and a trivialization of \(L\), its equation is \[
\det\begin{pmatrix}
f_0&f_1&f_2\\
\partial_x f_0&\partial_x f_1&\partial_x f_2\\
\partial_y f_0&\partial_y f_1&\partial_y f_2
\end{pmatrix}=0.
\] Thus the result concerns a line-bundle class, not merely a numerical class. On \(\mathbb{P}^2\), \(K_X=-3H\), giving degree \(3n-3\).

At an \(i\)-fold assigned point, the naïve lowest determinant order is \(3i-2\). Euler's relation on the initial homogeneous degree-\(i\) terms makes that leading determinant vanish, so the generic order becomes \(3i-1\). Equivalently, on the blowup, \[
\widetilde D=\pi^*D-iE,\quad
K_{\widetilde X}=\pi^*K_X+E,\quad
K_{\widetilde X}+3\widetilde D=\pi^*(K_X+3D)-(3i-1)E.
\] Excess actual multiplicity does not change this virtual prescribed coefficient.

The same determinant explains the dimension extension stated without proof on p.~64. On a smooth variety of dimension \(d\), the first-principal-parts bundle has rank \(d+1\), with determinant \(\omega_X\otimes L^{d+1}\). A nonzero determinant of \(d+1\) sections has class \(K_X+(d+1)D\); a common fixed factor occurs \(d+1\) times. This calculation assumes that the determinant is nonzero. In positive characteristic inseparability can make it vanish identically, and the homogeneous proof below also divides by degrees. These qualifications delimit an extension of the argument; the commentary remains in characteristic zero.

\section[Sistema jacobiano]{Sistema jacobiano (pp.~42--48)}\label{commentary-II-2}
\BookPages{sec.II.2}{42}{The Jacobian system}

\subsection{Completion and infinitely near conditions}

Enriques defines the completion and then gives local, analytic, and projective proofs of the fixed-component rule. The complete Jacobian system contains the Jacobians already constructed, imposing multiplicity \(3i-1\) at each assigned \(i\)-fold base point. Without assigned base conditions, completion adds none. This does not imply that the completed system has no actual base points.

For successive simple points \(O,O_1\), with \(O_1\) specifying the common tangent, Enriques distinguishes an actual triple point at \(O\) plus a simple point at \(O_1\) from the virtual pair of double points. On the twice-blown-up surface, let \(E_1^*\) be the total transform of the first exceptional divisor and \(E_2\) the second. The intrinsic Jacobian class is \[
\pi^*(K_X+3D)-2E_1^*-2E_2.
\] An actual strict Jacobian with multiplicities \(3,1\) has class \[
\pi^*(K_X+3D)-3E_1^*-E_2.
\] Their difference is \(E_1^*-E_2\), the strict first exceptional curve. This exactly explains the virtual adjustment. It does not guarantee an actual enlargement with precisely two ordinary double points; Enriques explicitly allows the enlargement to fail.

Adding a fixed curve \(A\) to a net yields \[
J(A+D)=3A+J(D).
\] Enriques calls this fixed curve \(K\) temporarily, before introducing the canonical notation. The coefficient is exactly three unless the residual Jacobian already contains \(A\). Locally replace every \(f_i\) by \(af_i\) in the jet determinant. Row subtraction on \(a\ne0\) gives \(a^3J(f_0,f_1,f_2)\), an identity of regular expressions extending everywhere. This proves the statement without osculating surfaces.\footnote{Enriques refers here to Enriques--Chisini, Book IV, chapter IV, \S~39, volume II, pp.~634 ff.; the print has ``Libro XV.'' The proof by jets does not use this reference.}

\subsection{Analytic verification of the determinant}

Let \(Y=(f=0)\subset\mathbb{P}^3\) be smooth of degree \(n\); let \(\varphi_i\) have degree \(m\) and \(\varphi\) degree \(s\). Enriques chooses an auxiliary curve \(L\), not containing the fixed component, such that \(C+L\) is cut by degree-\(m\) hypersurfaces. The net is represented by \[
\varphi(\lambda_1\varphi_1+\lambda_2\varphi_2+\lambda_3\varphi_3)=0.
\] Completeness of these residual systems is assumed from the completeness theorem for adjoints, expressly referred forward to Chapter III. For a smooth hypersurface, completeness itself follows from \(0\to\mathcal O_{\mathbb{P}^3}(m-n)\to\mathcal O_{\mathbb{P}^3}(m)\to\mathcal O_Y(m)\to0\) and the vanishing of the intervening \(H^1\); sufficiently positive twisting supplies the auxiliary residual divisor avoiding the chosen fixed component.

Write \([g_1,g_2,g_3,g_4]\) for the determinant with their four gradients as columns. The first determinant on p.~44 is \[
D=[\varphi\varphi_1,\varphi\varphi_2,\varphi\varphi_3,f].
\] In its bottom row, the third entry has misplaced parentheses. It must read \(\partial(\varphi\varphi_3)/\partial x_4\), in place of the printed \((\partial\varphi\varphi_3)/\partial x_4\). Multilinearity gives \[
D=\varphi^3 A+\varphi^2\Phi,\qquad A=[\varphi_1,\varphi_2,\varphi_3,f],
\] \[
\begin{aligned}
\Phi={}&\varphi_1[\varphi,\varphi_2,\varphi_3,f]\\
&+\varphi_2[\varphi_1,\varphi,\varphi_3,f]\\
&+\varphi_3[\varphi_1,\varphi_2,\varphi,f].
\end{aligned}
\] Terms with two columns proportional to \(d\varphi\) vanish. After the stated column exchanges, these three terms are the first-row expansion of \[
\Phi=\det\begin{pmatrix}
\varphi_1&\varphi_2&\varphi_3&0&0\\
\partial_1\varphi_1&\partial_1\varphi_2&\partial_1\varphi_3&\partial_1\varphi&\partial_1f\\
\partial_2\varphi_1&\partial_2\varphi_2&\partial_2\varphi_3&\partial_2\varphi&\partial_2f\\
\partial_3\varphi_1&\partial_3\varphi_2&\partial_3\varphi_3&\partial_3\varphi&\partial_3f\\
\partial_4\varphi_1&\partial_4\varphi_2&\partial_4\varphi_3&\partial_4\varphi&\partial_4f
\end{pmatrix}.
\]

Multiply the first row by \(m\), then subtract \(x_1,\ldots,x_4\) times the derivative rows. Euler's identity gives \[
(0,0,0,-s\varphi,-nf).
\] The resulting determinant is \(m\Phi\), vanishing when \(f=\varphi=0\). More precisely, with \(B=[\varphi_1,\varphi_2,\varphi_3,\varphi]\), expansion gives \[
m\Phi=s\varphi A-nfB,
\] \[
D=\frac{m+s}{m}\varphi^3A-\frac nm f\varphi^2B,\qquad
D|_Y=\frac{m+s}{m}\varphi^3A|_Y.
\] This exact factorization streamlines the analytic argument. It shows why a fourth copy occurs only when \(A|_Y\) already contains the fixed component. Division by \(m\) and the nonvanishing of \(m+s\) use characteristic zero.

On pp.~46--47 Enriques instead differentiates at \(P\) with \(f(P)=\varphi(P)=0\). The first three differentiated-column determinants vanish because the first row is zero; the other two give \[
m(\partial_i\Phi)_P=s(\partial_i\varphi)_P A(P)-n(\partial_i f)_P B(P).
\] If the tangent planes coincide, write \[
(\partial_i\Phi)_P=\rho(\partial_i f)_P,\quad i=1,\ldots,4.
\] Then \[
(m\rho+nB(P))df_P=sA(P)d\varphi_P.
\] If \(A(P)\ne0\), \(df_P,d\varphi_P\) are proportional, contradicting the generic transversality of the simple fixed component. Otherwise \(A(P)=0\), precisely the residual-Jacobian alternative. Multiplicity is tested at its generic smooth point; special singular or tangency points do not invalidate that argument.

\subsection{The projective verification}

The last proof uses four degree-\(m\) forms: \[
\lambda_1\varphi_1+\lambda_2\varphi_2+\lambda_3\varphi_3+\lambda_4f\psi=0,
\qquad\deg\psi=m-n.
\] Their ambient Jacobian has degree \(4m-4\). Its restriction to \(Y\) contains \(\psi\cap Y\), of order \(n(m-n)\), besides the net Jacobian. Hence the latter has order \[
n(4m-4)-n(m-n)=n(3m+n-4).
\] The text chooses \(m>n\); the displayed construction only needs \(m\ge n\), which is achieved by enlarging the auxiliary residual choice. Multiplying by the fixed degree-\(s\) form gives four copies in the ambient Jacobian and removes one in the extraneous intersection, leaving three. The resulting order is \[
n\{3(m+s)+n-4\}.
\] Intrinsically \(K_Y=(n-4)H\), \(H^2=n\), and \((K_Y+3mH)H=n(3m+n-4)\), confirming the count.

\section[Teorema fondamentale]{Teorema fondamentale (pp.~48--49)}\label{commentary-II-3}
\BookPages{sec.II.3}{48}{The fundamental theorem}

For systems without assigned base conditions, the fixed-component calculation in both orders gives \[
J(C+L)\sim J(C)+3L\sim3C+J(L),\qquad
J(C)-3C\sim J(L)-3L.
\] Enriques extends to a pencil or isolated curve by defining \[
J(C):=3C+J(L)-3L
\] using a sufficiently ample auxiliary \(L\). This may have no effective representative; independence of \(L\) follows from the proved relation.

If \(C\) has an assigned \(i\)-fold point \(O\) and \(L\) an assigned \(s\)-fold point \(O'\), distinct, let \(E,E'\) be their exceptional divisors on a common blowup. Then \[
\widetilde C=\pi^*C-iE,\quad \widetilde L=\pi^*L-sE',
\] \[
\widetilde J_C=\pi^*(K_X+3C)-(3i-1)E,\quad
\widetilde J_L=\pi^*(K_X+3L)-(3s-1)E'.
\] The equality is \[
3\widetilde C+\widetilde J_L+E
\sim3\widetilde L+\widetilde J_C+E'.
\] Here the symbols \(\widetilde J_C,\widetilde J_L\) mean transforms of the Jacobian classes built with each system's own assigned conditions. They are not the intrinsic Jacobian classes of the two transformed systems on the common blowup \(Y\): those are respectively \(K_Y+3\widetilde C=\widetilde J_C+E'\) and \(K_Y+3\widetilde L=\widetilde J_L+E\). This distinction explains the exceptional terms and avoids treating two different constructions as identical.

This is the displayed \(|3C+L_j+O|=|3L+C_j+O'|\) on p.~48. A point symbol records the exceptional correction.\footnote{In the sentences on pp. 48--49 the print names the two points, and then the two systems, in the opposite order. The displayed formula is right, as the exceptional coefficients above show.}

Define \[
K_X=J(C)-3C,\qquad C'=J(C)-2C=C+K_X.
\] For plane degree-\(m\) curves with prescribed \(i\)-fold points, adjoints have degree \(m-3\) and prescribed multiplicities \(i-1\), because \[
K_X+\widetilde C=(m-3)H-\sum(i-1)E_i.
\] The fundamental adjunction identity is \[
C'+L=L'+C.
\] It holds in the Picard group even when some systems are empty. Enriques also says that adjoints will generally be effective for sufficiently positive systems and leaves the relevant bounds to later theory. A precise modern sufficient condition is \(C=mH\) with \(H\) ample and \(m\gg0\): Serre vanishing and surface Riemann--Roch give \(h^0(K_X+mH)>0\). The passage should not be converted into a theorem about every divisor of large arithmetic genus without positivity hypotheses. Absence of assigned base conditions does not erase the actual common points of a complete system.

\section[Curve canoniche]{Curve canoniche (pp.~50--52)}\label{commentary-II-4}
\BookPages{sec.II.4}{50}{Canonical curves}

\subsection{Birational covariance and the hypersurface description}

The covariance argument is proved from the fundamental relation; the projective adjoint description is a sketch whose completeness is explicitly deferred. Enriques compares canonical classes constructed from systems on birational surface models. Without fundamental points or exceptional curves they transform to the same system. Under a blowup, the transformed canonical system acquires the exceptional divisor once. This is covariance of divisor classes: an individual canonical divisor's strict transform need not be canonical on the blowup.

For \(Y_n\subset\mathbb{P}^3\) with ordinary singularities, the Jacobian of a plane-section net is cut by a polar of degree \(n-1\), removing the double curve. Subtracting three hyperplane sections suggests adjoints of degree \(n-4\). Enriques discusses forced cusp or pinch points of the polar construction: these belong to that subsystem, not to the prescribed conditions of its completion. Degree-\(n-4\) adjoints through the double curve cut canonical curves outside it.

That these hypersurfaces cut the \emph{complete} canonical system is expressly anticipated from Chapter III, as is completeness in other degrees. Polar counting alone does not prove it.

\subsection{Modern proof for ordinary singular models}

Let \(\nu:X\to Y\subset\mathbb{P}^3\) be the smooth normalization of a hypersurface with ordinary double-curve, triple-point, and pinch-point singularities. Let \(\mathfrak c\subset\mathcal O_Y\) be the conductor and \(\Delta\) its divisor upstairs. Finite duality gives \[
\nu_*\omega_X\simeq
\mathcal{H}om_F(\nu_*\mathcal O_X,\omega_Y)
\simeq\mathfrak c\otimes\mathcal O_Y(n-4),
\] equivalently \[
K_X\sim(n-4)H-\Delta.
\] For these ordinary singularities \(\mathfrak c\) is the ideal of the double curve with its proper scheme structure. Dolgachev (2016, Section 2, pp.~3--4) explicitly verifies this conductor formulation and the ordinary local models. This is the modern justification.

If \(\Gamma\subset\mathbb{P}^3\) denotes the conductor subscheme on \(Y\), then \[
0\to\mathcal O_{\mathbb{P}^3}(d-n)\to\mathcal I_\Gamma(d)
\to\mathfrak c(d)\to0.
\] Since \(H^1(\mathbb{P}^3,\mathcal O(k))=0\) for every \(k\), degree-\(d\) adjoints cut the complete system \[
\bigl|K_X+(d-n+4)H\bigr|.
\] Local duality identifies the correct ideal; projective-space cohomology proves completeness. At \(d=n-4\) this is \(|K_X|\).

Enriques also states the orders \(i-1\) along an ordinary \(i\)-fold curve and \(s-2\) at an ordinary isolated \(s\)-fold conical point, without their full local proofs. The isolated-point rule follows by blowing up the ambient smooth threefold: its canonical divisor gains \(2E\), while the strict surface subtracts \(sE\). Adjunction gives discrepancy \((2-s)E\), requiring the adjoint numerator to vanish \(s-2\) times. This assumes an ordinary point with smooth projectivized tangent cone. Multiplicity alone does not determine the adjoint ideal at an arbitrary singularity.

For a sequence of blowups \(f:X\to Y\), \[
K_X=f^*K_Y+K_{X/Y}.
\] Enriques's ``impure'' system includes the discrepancy divisor. His later precise ``pure'' system is the pullback of the canonical system on the contracted model. It is \textbf{not} obtained by removing every fixed component: base points of \(|K_Y|\) may force further exceptional components in \(f^*|K_Y|\), which he retains as pure.

\section[Proprietà delle curve canoniche]{Proprietà delle curve canoniche (pp.~52--53)}\label{commentary-II-5}
\BookPages{sec.II.5}{52}{Properties of the canonical curves}

\subsection{The characteristic-series proof}

Let \(C\) be a smooth general member of a mobile system, of genus \(\pi\) and self-intersection \(n\). Its characteristic pencil has degree \(n\). Curve Riemann--Hurwitz gives ramification degree \(2n+2\pi-2\) and class \(K_C+2C|_C\). Enriques identifies this ramification divisor with the cut of the net Jacobian. Subtracting two characteristic divisors shows that adjoints cut canonical groups; subtracting three gives the characteristic residual: \[
(K_X+C)|_C\simeq K_C,\qquad K_X|_C\simeq K_C-C|_C.
\] Consequently \[
C\cdot C'=2\pi-2,\qquad C\cdot K_X=2\pi-2-n.
\] This proves the assertion in the stated smooth, mobile setting, using curve Riemann--Hurwitz as an earlier result.

For arbitrary curves Enriques adds a sufficiently positive auxiliary \(L\), so that \(C+L\) has a mobile irreducible representative, and subtracts the formulas for \(L\). If \(p_a(C)=\pi\), \(p_a(L)=\rho\), and \(CL=s\), then \[
p_a(C+L)=\pi+\rho+s-1,\qquad(C+L)^2=C^2+2s+L^2.
\] Cancellation yields the same formula for \(C\). For singular or reducible curves \(\pi\) is the arithmetic/virtual genus, not normalization genus.

\subsection{Modern adjunction and its limits}

For smooth \(C\), determinants in \[
0\to\mathcal O_C(-C)\to\Omega_X^1|_C\to\Omega_C^1\to0
\] give \(\omega_C\simeq(\omega_X(C))|_C\). The same identity using the dualizing sheaf holds for any effective Cartier divisor on a smooth surface. Riemann--Roch supplies the virtual version: \[
\chi(\mathcal O_X(D))=\chi(\mathcal O_X)+\frac{D(D-K_X)}2.
\] From \(0\to\mathcal O_X(-D)\to\mathcal O_X\to\mathcal O_D\to0\), \[
\chi(\mathcal O_D)=-\frac{D(D+K_X)}2,\qquad
p_a(D)=1+\frac{D(D+K_X)}2.
\] References are Hartshorne (1977), II, Proposition 8.20, and V, Theorem 1.6; Brosnan's course notes (n.d., Sections 3.1--3.2) give these statements and textbook cross-references.

The line-bundle identity does \textbf{not} imply that every canonical section on \(C\) lifts to an adjoint on \(X\). In \[
0\to\omega_X\to\omega_X(C)\to\omega_C\to0,
\] the restriction on global sections can have cokernel in \(H^1(X,\omega_X)\). Completeness of adjoint hypersurfaces on \(X\) and completeness of the canonical series they induce on \(C\) are different questions. Enriques says that the cuts are canonical groups; Section 5 does not claim surjectivity.

An abelian surface makes the distinction concrete. On an abelian surface, take a smooth sufficiently ample \(C\) with \(H^1(\mathcal O_X(C))=0\). Then \(K_X=0\), \(g(C)=1+C^2/2\), and \(h^0(\mathcal O_X(C))=g(C)-1\). Restriction to \(\omega_C\) has a one-dimensional kernel, hence image of dimension \(g(C)-2\), versus \(h^0(\omega_C)=g(C)\). The defect is two, the irregularity. This illustrates the exact-sequence obstruction without contradicting adjunction.

\section[Genere superficiale e lineare]{Genere superficiale e genere lineare (pp.~53--56)}\label{commentary-II-6}
\BookPages{sec.II.6}{53}{Surface genus and linear genus}

\subsection{Definitions and geometric genus}

An absolute invariant survives every birational map of smooth models. A relative invariant survives transformations without fundamental points or exceptional curves but may change under blowups. Enriques defines \[
p_g(X)=h^0(X,\omega_X)=\dim|K_X|+1,
\] with \(p_g=0\) if the system is empty. The ``number of linearly independent curves'' is the dimension of a section space.

For a smooth degree-\(n\) hypersurface, \[
p_g=\binom{n-1}{3}=\frac{(n-1)(n-2)(n-3)}6,
\] obtained by counting degree-\(n-4\) forms. It vanishes for \(n=1,2,3\). This concerns a general, thus smooth, hypersurface, not every singular surface of that degree. Rational surfaces have \(p_g=0\), by birational invariance and \(K_{\mathbb{P}^2}=-3H\). Enriques qualifies his cubic rationality assertion to exclude cones.

For a ruled surface, a general fibre \(f\simeq\mathbb{P}^1\) has \(f^2=0\) and \(K_X f=-2\). An effective canonical divisor cannot have negative intersection with a general moving fibre. Hence \(p_g=0\); likewise \(P_m=0\) for every \(m>0\). Enriques states this in adjoint language: a curve cutting a fibre in \(n\) points has adjoint cutting it in \(n-2\).

\subsection{Linear genus, canonical degree, and blowups}

The relative linear genus and degree are \[
p^{(1)}=p_a(K_X),\qquad p^{(2)}=K_X^2.
\] As \(|K_X'|=|2K_X|\), adjunction gives \[
K_X(2K_X)=2p^{(1)}-2,\qquad
p^{(2)}=p^{(1)}-1,\qquad p^{(1)}=K_X^2+1.
\] These use the entire virtual class; the genus of its moving part need not obey the identity.

For a blowup at a smooth point, \[
K_{\widetilde X}=\pi^*K_X+E,\quad E^2=-1,\quad
\pi^*D\cdot E=0,\quad K_{\widetilde X}^2=K_X^2-1.
\] In a local chart \(x=u,y=uv\), the identity \(\pi^*(dx\wedge dy)=u\,du\wedge dv\) gives the single exceptional zero. Projection and the normal bundle \(\mathcal O_{\mathbb{P}^1}(-1)\) give the intersection formulas. Both relative invariants decrease by one. See Hartshorne (1977, V, Propositions 3.1--3.3) and Brosnan (n.d., Section 4.2) for these blowup formulas.

For \(f:X\to X_{\min}\) comprising \(\sigma\) blowups over a nonruled minimal model, \[
\bar p^{(1)}=p^{(1)}+\sigma,\quad
\bar p^{(2)}=p^{(2)}+\sigma,\quad
\bar p^{(2)}=\bar p^{(1)}-1.
\] Here \(\sigma\) counts blowup steps, including infinitely near points, or the rank of the exceptional lattice. It is not the number of currently visible irreducible \((-1)\)-curves: after two infinitely near blowups their strict exceptional curves have squares \(-2,-1\), although \(\sigma=2\).

The assertion that ruled surfaces lack a model free of exceptional curves uses the classical notion including second-kind exceptions. In modern terms, ruled surfaces do have models without \((-1)\)-curves, the minimal ruled surfaces. Enriques separately defines a maximal relative linear genus across a ruled birational class.

\subsection{The numerical examples}

Plane quartics have \(\pi=3\), \(C^2=n=16\), and adjoint lines have \(\pi'=0\). The genus-sum identity \[
\pi'=\pi+p^{(1)}+(2\pi-2-n)-1
\] gives \(p^{(1)}=10\), agreeing with \(K_{\mathbb{P}^2}^2=9\). Thus both the printed self-intersection 16 and the final subtraction of one are correct.

For a ruled surface with base genus \(g>0\) and hyperplane class \(H\), \(H^2=m\), Enriques obtains \[
p_a(2H)=2g+m-1,\quad (2H)^2=4m.
\] The adjoint \(K_X+2H\) is pulled back from a degree-\(m+2g-2\) divisor on the base, represented by that many fibres when effective. Thus \[
p_a(K_X+2H)=1-(m+2g-2)=-m-2g+3,
\] and substitution yields \[
p^{(1)}=9-8g=-8(g-1)+1,\qquad K_X^2=8(1-g).
\] Negative arithmetic genus of a disconnected fibre sum is legitimate.

For a direct check in the quotient convention \(X=\mathbb{P}_B(\mathcal E)\), put \(\xi=c_1(\mathcal O_X(1))\). Then \[
K_X=-2\xi+\pi^*(K_B+\det\mathcal E).
\] For \(H=\xi+\pi^*A\), the base degree of \(K_X+2H\) is \(2g-2+\deg\mathcal E+2\deg A=2g-2+H^2\), proving the asserted fibre count.

Maximality of 10 in the rational class and \(9-8g\) in an irrational ruled class requires classification of minimal rational and ruled models. The arithmetic does not prove maximality. Enriques attributes the invariant to Castelnuovo (1897) and refers forward. In modern classification (Beauville, 1996), minimal rational models have \(K_X^2=9\) on \(\mathbb{P}^2\) or \(8\) on Hirzebruch surfaces; minimal irrational ruled models have \(K_X^2=8(1-g)\). Blowups only lower it.

\section[Curve eccezionali e sistema canonico]{Le curve eccezionali come parti fisse del sistema canonico (pp.~56--60)}\label{commentary-II-7}
\BookPages{sec.II.7}{56}{The exceptional curves as fixed parts of the canonical system}

\subsection{Fixed components and disjointness}

The arguments using negative intersection are complete. For composite divisors the discrepancy rule is justified by continuity, and existence of the contracted model is expressly deferred. Assume \(p_g>0\), so an effective canonical divisor exists. For a \((-1)\)-curve \(E\simeq\mathbb{P}^1\), adjunction gives \(K_X E=-1\); thus every effective canonical divisor contains \(E\).

Enriques correctly proves that two such curves cannot meet. If \(EF=i\ge1\), remove their full multiplicities \(r,s\) from an effective \(K_X\), leaving \(R\) containing neither. Then \[
RE=-1+r-si,\qquad RF=-1+s-ri.
\] Both must be nonnegative, whereas their sum is \(-2+(r+s)(1-i)<0\). Finiteness follows because all such curves are components of any one effective canonical divisor. This concerns irreducible \((-1)\)-curves on the current model, not every prime component of an exceptional configuration.

A classical second-kind exceptional curve can, by the earlier argument, be represented on a birational model by a rational curve \(E\) with square \(\nu\ge0\). There \[
K_X E=-2-\nu,\qquad (K_X-sE)E=-2-(s+1)\nu<0
\] for every \(s\ge0\). No finite fixed multiplicity can suffice. Birational invariance of \(p_g\) preserves the effective canonical divisor on that model, giving the contradiction.

After removing one \(E\), the residual class has intersection zero with it, but may still contain it. If the blowdown point has canonical base multiplicity \(a\), then \[
|K_X|=f^*|K_Y|+E
\] has \(a+1\) copies of \(E\), of which \(a\) still belong to the pure pullback system. Enriques explicitly recognizes this on p.~57. ``Virtually absent'' describes an unassigned point, not an empty actual base scheme.

\subsection{Infinitely near points and discrepancy}

The text invokes continuity and cites Franchetta (1940) for composite exceptional multiplicities. Blowup induction gives an exact modern proof. If \(E_j^*\) is the total transform on \(X\) of the exceptional divisor born at step \(j\), then \[
K_X=f^*K_Y+\sum_{j=1}^{\sigma}E_j^*.
\] The total-transform classes are orthogonal: \(E_i^*E_j^*=-\delta_{ij}\). Each prime component's discrepancy coefficient is the sum of its multiplicities in these total transforms. This proves the stated rule without specialization. Additional fixed multiplicity inherited from \(|K_Y|\) is still possible.

For three points following a smooth branch the total exceptional curves are \[
\omega+\omega_1+\omega_2,\qquad\omega_1+\omega_2,\qquad\omega_2,
\] giving coefficients \(1,2,3\). For a satellite third point at the intersection of the first two prime components they are \[
\omega+\omega_1+2\omega_2,\qquad\omega_1+\omega_2,\qquad\omega_2,
\] giving \(1,2,4\). These are different proximity configurations.

The rigorous existence of a model free of exceptional curves is expressly deferred to surface Riemann--Roch and Castelnuovo--Enriques (1901). The modern completion uses Castelnuovo contraction: a smooth rational curve of square \(-1\) contracts to a smooth point on a projective surface. Each contraction lowers the Picard number, so the process terminates. The Stacks Project, Lemma 54.16.8 (Tag 0C2M), provides the algebraic construction: twist a sufficiently positive line bundle \(L\) by \((L\cdot E)E\), use the resulting system trivial on \(E\), and take its Stein factorization; the local contraction criterion ensures smoothness. This is a modern proof source, without a first-repair attribution.

For \(p_g>0\), the minimal model is nonruled and unique. Given a common resolution of two minimal models, remove any \((-1)\)-curve exceptional for both morphisms. A remaining first curve to be contracted for one side is a \((-1)\)-curve not exceptional for the other. Every \((-1)\)-curve contracted on the other side is disjoint from it by the proved disjointness theorem. It therefore remains a \((-1)\)-curve throughout those contractions, contradicting minimality on the other side. This uses standard elimination of indeterminacy and factorization into point blowups.

\subsection{Additivity and the irreducible criterion}

The function \[
D\longmapsto2p_a(D)-2-D^2=K_X D
\] is additive. This also follows by cancelling the cross term in the genus-sum formula, as the text notes. If integral \(C\) satisfies \[
C^2>2p_a(C)-2,
\] then \(K_X C<0\), so \(C\) occurs in every effective canonical divisor. After removing its full multiplicity \(s\), the residual intersection is \[
2p_a(C)-2-(s+1)C^2.
\] If \(C^2\ge0\), it is still negative, impossible. Thus \(C^2<0\). Since \(p_a(C)\ge0\), the original strict inequality forces \(p_a(C)=0,C^2=-1\). Arithmetic genus zero of an integral curve implies that its normalization genus and all singularity \(\delta\)-invariants are zero. Hence \(C\) is smooth rational, exactly a \((-1)\)-curve. This proof is substantially present in Enriques.

\subsection{A qualification of the general composite assertion on p.~59}

For effective divisors, define numerical 1-connectedness by \(A\cdot B\ge1\) for every expression \(D=A+B\) with \(A,B>0\), including shared prime components. For reduced curves this agrees with connected support; for nonreduced divisors it does not. On p.~59 Enriques glosses \emph{sconnesse} by ``aventi con esse un numero virtuale nullo di punti comuni'\,'; the exercise on p.~60 requires attention to decompositions with shared components. Neither Chapter I nor this passage states the fully quantified definition of numerical 1-connectedness. Numerical 1-connectedness is the precise sufficient hypothesis used in the repaired criterion (see also Alzati and Tortora, 2002, for the modern terminology). The exercise excludes the reading ``connected support'', but does not by itself fix the definition that Enriques had in mind.

The preceding broader assertion on p.~59 deserves a separate qualification. Read literally as an assertion about effective summands, it says that every \(D\) with \(K_X D<0\) is obtained by adding exceptional curves orthogonal to an effective remainder \(A\) with \(K_X A\ge0\). This claim on orthogonal decompositions does not hold for arbitrary nonreduced effective divisors. The text speaks of zero intersection, not of nonpositive intersection.

An effective-divisor counterexample is obtained as follows. Blow up a smooth quartic at a point and then at a point on the first exceptional curve. On the final surface let \(F\) be the first strict exceptional curve and \(E\) the second. Then \[
F^2=-2,\quad E^2=-1,\quad FE=1,\quad K_X=F+2E.
\] For \(D=2F+E\), \[
D^2=-5,\qquad K_X D=-1,\qquad p_a(D)=-2,
\] so \(D^2>2p_a(D)-2\). An effective remainder \(A\le D\) with \(K_X A\ge0\) must be \(aF\), where \(a=0,1,2\). The only first-kind exceptional cycles supported there are \(E\) and \(F+E\): a cycle \(uF+vE\) with genus zero and square \(-1\) has \(K_X(uF+vE)=-v=-1\), hence \(v=1\), and the square then forces \(u=0\) or 1. If \(A=0\), \(D\) is not a positive sum of these cycles, because two copies of \(F\) require at least two of \(E\). If \(A=F\), the exceptional remainder \(F+E\) meets \(A\) in \(-1\), not zero. If \(A=2F\), the remainder \(E\) meets \(A\) in 2.

Thus the orthogonal decomposition fails \textbf{if its remainder is required effective}. Chapter I permits virtual divisor classes, so a classical reading with virtual classes remains possible. Indeed the very same example has \[
D=-E+2(F+E),\qquad K_X(-E)=1,\qquad(-E)(F+E)=0.
\] The virtual remainder \(-E\) salvages the statement.

There is a precise general modern formulation. Contract to a minimal model \(f:X\to Y\) and use the orthogonal total-transform basis \(E_i^*\). Write \[
D=f^*D_0+\sum a_iE_i^*,\qquad
K_XD=K_YD_0-\sum a_i.
\] Here \(D_0=f_*D\) is effective or zero and \(K_Y\) is nef: the irreducible criterion proves nefness on a minimal surface with \(p_g>0\). Put \[
B=\sum_{a_i>0}a_iE_i^*,\qquad
A=f^*D_0+\sum_{a_i\le0}a_iE_i^*.
\] Then \(B\) is a positive sum of total exceptional divisors, \(A\cdot E_i^*=0\) for every positive coefficient in \(B\), and \[
K_XA=K_YD_0-\sum_{a_i\le0}a_i\ge0.
\] Moreover \(K_XD<0\) forces at least one positive \(a_i\). This proves the text's orthogonal-addition statement with a \textbf{possibly virtual remainder}, and explains why the coefficients cannot all be presumed nonnegative. This qualifies the sketched argument by allowing a virtual remainder, without attributing the reconstruction to a historical source. The example is not 1-connected and does not invalidate p.~60, whose effective criterion is proved next.

\subsection{Complete modern proof of the composite exceptional criterion}

\textbf{Statement.} If \(p_g(X)>0\), an effective 1-connected divisor \(D\) with \(p_a(D)=0,D^2=-1\) is a total exceptional divisor of a contraction to a smooth point. Conversely a total pullback of a \((-1)\)-curve under successive point blowups is 1-connected with these invariants.

For the forward implication, \(K_X D=-1\). Some prime component has negative canonical intersection, hence is a \((-1)\)-curve \(E\). If \(D\ne E\), 1-connectedness applied to \(E+(D-E)\) gives \(t=DE\ge0\). Contract \(E\), put \(D'=\pi_*D\), and obtain \[
D=\pi^*D'-tE,\qquad (D')^2=D^2+t^2,\qquad
K_YD'=K_XD-t<0.
\] The pushforward \(D'\) is again 1-connected. For \(D'=A'+B'\), let \(m_A,m_B\) be the \(E\)-coefficients of the total pullbacks. Since \(D\) contains \(E\), \(m_A+m_B-t\ge1\). Choose integers \(a,b\ge0\), \(a\le m_A,b\le m_B,a+b=t\). Then \[
D=(\pi^*A'-aE)+(\pi^*B'-bE)
\] is an effective decomposition. Its product is \(A'B'-ab\ge1\), so \(A'B'\ge1\).

Again \(K_YD'<0\) supplies a \((-1)\)-component. Picard number decreases at each step, so eventually the entire divisor is one \((-1)\)-curve; a multiple \(rE\), \(r>1\), is excluded by 1-connectedness. Initial and final squares are both \(-1\), while each step increases square by \(t^2\). Every \(t\) is therefore zero. The original \(D\) is the total pullback of that last exceptional curve.

Conversely total pullback preserves square and arithmetic genus and preserves 1-connectedness. Indeed, decompose \(\pi^*D=A+B\), write \(A=\pi^*A'+aE,B=\pi^*B'-aE\), and compute \(AB=A'B'+a^2\). If both pushforwards are nonzero this is at least one; if one is zero, its summand is a positive multiple of \(E\), giving \(a^2\ge1\). Induction from a reduced \((-1)\)-curve finishes the proof. This blowdown proof is a modern reconstruction; it is not attributed to Franchetta's original article.

\subsection{The quartic exercise}

Let \(S\subset\mathbb{P}^3\) be smooth quartic containing a line \(a\). With hyperplane class \(H\), \(K_S=0,H^2=4,Ha=1,a^2=-2\). The residual plane cubics through \(a\) have class \(F=H-a\), so \[
F^2=0,\qquad p_a(F)=1.
\] Blow up a smooth point of a smooth such cubic; let \(E\) be exceptional and \(C=\pi^*F-E\). Then \[
C^2=-1,\quad CE=1,\quad E^2=-1,\quad K_X=E.
\] The exercise divisor is \[
D=C+2E=\pi^*F+E,\qquad D^2=-1,\quad K_X D=-1,\quad p_a(D)=0.
\] It is not exceptional. Its support contains an elliptic curve, and the intersection matrix \[
\begin{pmatrix}-1&1\\1&-1\end{pmatrix}
\] is not negative definite. Most directly \(D=(C+E)+E\) with \((C+E)E=0\). Thus it is not 1-connected although its support is connected. This resolves Enriques's paradox and shows why topological connectedness is not enough for the criterion. Numerical 1-connectedness is the explicit sufficient replacement adopted here, not a definition quoted from Chapter I.

The footnote extends the criterion to \(p_g=0\), with an exception concerning a rational pencil and its fixed components, citing Franchetta (1941). This is assumed earlier work here. Its full original formulation and proof were not verified in that paper. The proof above retains \(p_g>0\), where all inputs have been established.

\section[Curve pluricanoniche]{Curve bicanoniche e pluricanoniche (pp.~60--62)}\label{commentary-II-8}
\BookPages{sec.II.8}{60}{Bicanonical and pluricanonical curves}

\subsection{Definitions and identities}

A class may lack effective representatives while a multiple has them. Since \(C'=C+K_X\), \[
|2K_X|=|2C'-2C|,\qquad |iK|=|iC'-iC|,
\qquad |iC'-iC|=|iL'-iL|.
\] If \(C''=(C')'=C+2K_X\), then \[
|(C+C')'|=|C+C''|=|2C'|,\qquad |2K_X|=|C''-C|.
\] Enriques proves these Picard-group identities; none presumes that a lower multiple is effective. He states birational invariance of the dimensions, whose blowup proof is given below.

The \(i\)-th plurigenus is \(P_i=h^0(X,\mathcal O_X(iK_X))\), with bigenus \(P_2\). Enriques defines these and states absolute birational invariance. The virtual genera and degrees are relative: \[
p_a(2K_X)=2p^{(1)}+p^{(2)}-1=3p^{(1)}-2,\qquad
(2K_X)^2=4p^{(2)}=4(p^{(1)}-1),
\] \[
p_a(iK)=1+\frac{i(i+1)}2(p^{(1)}-1),\qquad
(iK)^2=i^2(p^{(1)}-1).
\] Substitution in arithmetic adjunction proves all these. They concern entire divisor classes, not the genus of a moving part or the smoothness of a general representative.

\subsection{The tetrahedral sextic}

For a sufficiently general sextic with the six tetrahedron edges as double curves, the smooth normalization \(X\) has \(p_g=0\) and \(2K_X\sim0\). The unique effective bicanonical divisor is the zero divisor. Its plane-section class \(H\) has \(H^2=6,p_a(H)=4\); \(H'=H+K_X\) is cut by cubics through the edges. Although \(H'\not\sim H\), \(2H'\sim2H\). Smooth normalization with the expected ordinary singularities is required; this does not apply to every degenerate sextic containing the doubled edges.

These statements are announced and sketched here; their full conductor and monomial verification belongs with the developed example in Chapter III, Section 12 (Dolgachev, 2016, Section 2, pp.~3--4). The residual cuts by sextics double along the six edges represent \(|2H'|=|2H|\). Their completeness uses the adjoint/conductor description, while the prescribed double-edge conditions, the span of products of cubics, and the vertex conditions must be distinguished as in that later discussion.

Torsion excludes \((-1)\)-curves because their canonical intersection would be \(-1\). The general exceptional-curve extension below also excludes second-kind exceptions. After one blowup \(K_{\widetilde X}=\pi^*K_X+E\), so the unique bicanonical divisor becomes \(2E\), exactly as on p.~61.

\subsection{Birational invariance and positive plurigenera}

For one blowup, \[
iK_{\widetilde X}=\pi^*(iK_X)+iE.
\] Every effective divisor in this class contains \(E\) at least \(i\) times: its intersection with \(E\) is \(-i\), and remains negative after removing \(r<i\) copies. Removing \(iE\), then using \(\pi_*\mathcal O_{\widetilde X}=\mathcal O_X\), gives \[
H^0(\widetilde X,iK_{\widetilde X})\simeq H^0(X,iK_X).
\] A common resolution proves invariance for arbitrary smooth birational models. Hartshorne (1977, V, Propositions 3.3--3.4) and Brosnan (n.d., Section 4.2) supply the blowup and pushforward facts.

If some \(P_i>0\), replace the effective canonical divisor in Section 7 by an effective \(iK\). For two meeting \((-1)\)-curves the residual intersection equations begin with \(-i\), and their sum is again negative. For a rational curve with nonnegative square, subtraction again never terminates. Thus irreducible exceptional curves are finite, pairwise disjoint, and first-kind. Their forced multiplicity is \(i\) times the canonical discrepancy; more copies may come from pluricanonical base points downstairs. This is Enriques's ``in general \(i\) times,'' including composite cycles through the total-transform rule.

The same contraction theory supplies a nonruled minimal model even if \(p_g=0\) but \(P_i>0\), and the absolute linear genus is \(K_{X_{\min}}^2+1=p^{(1)}+\sigma\). This does not assert positive plurigenus for ruled surfaces: all their positive plurigenera vanish.

Canonical self-intersection alone loses torsion information. A smooth quartic has \(K_X\sim0\), whereas the tetrahedral sextic normalization has \(K_X\not\sim0\), \(2K_X\sim0\). Both have \(K_X^2=0\) and \(p^{(1)}=1\), but their geometric genera and plurigenera differ. This is why the line-bundle class and its section spaces must be retained before passing to numerical characters.

\section[Nota storica]{Nota storica (pp.~62--65)}\label{commentary-II-9}
\BookPages{sec.II.9}{62}{Historical note}

The historical note restates the preceding mathematics and attributes its development. Its citations are reports of earlier work, not proofs in this chapter.

Enriques attributes geometric genus to Clebsch's 1868 number of everywhere finite double integrals. Their integrands are holomorphic two-forms, a space of dimension \(h^0(\omega_X)\). In hypersurface language, adjoint numerators of degree \(n-4\) multiply residue two-forms, parallel to degree-\(n-3\) adjoints for plane curves. This explains the canonical divisors' birational covariance.

Noether is credited with an algebraic invariance proof and the linear genus. Enriques emphasizes that \(p^{(2)}=p^{(1)}-1\) holds for virtual canonical characters, not necessarily the genus and degree of a moving effective part. The footnote gives Mathematische Annalen volumes 2 and 8, dated 1869 and 1874. Bibliographic references usually give 1870 and 1875 as the years of publication; the earlier dates may be those of writing or submission. We did not consult the journal pages.

The Ricerche and Introduzione are said to characterize canonical restrictions, subject to an explicit exception and exclusions for proper fundamental curves, then prove birational invariance by special transformations. The exception is not completely specified in this passage, which refers forward to Chapter III. This cannot be replaced by the unrestricted assertion that restriction to one moving curve determines a line bundle on the surface.

The Ricerche date 1893 is defensible: the official collected-works archive lists a Clausen offprint of 1893 and the journal publication in volume 44 in 1894. The archive also records the 1896 Introduzione. A blanket ``1893 to 1894'' correction would erase a real distinction.

The conceptual extension is the canonical class when \(p_g=0\): \[
C+D'=C'+D,\qquad K_X=C'-C=D'-D.
\] Its virtual numerical characters remain defined, and \(sK_X\) may be effective although \(K_X\) is not. Plurigenera supply additional \emph{dimensions}; their numerical genus and degree are already polynomials in \(K_X^2\).

The account also states its extension to arbitrary dimension, verified by the principal-parts calculation in Section 1, and locates the Jacobian presentation in the Bologna course of 1897--98, the 1899 published programme, and the 1901 Intorno ai fondamenti della geometria sopra le superficie algebriche. The official archive confirms the programme's 1897--98 title and the paper in Atti of Turin, 37, 19--40. The opening of the paper names a different year for the lectures; we have not settled this point.

Enriques compares Segre's and Bertini's 1894 expositions, citing Segre Section 75 and Bertini Section 21(b),(g), and says their proof uses uniqueness of the canonical \(g_{2g-2}^{g-1}\) via curve Riemann--Roch. The mathematical uniqueness is immediate: if \(\deg L=2g-2,h^0(L)=g\), Riemann--Roch yields \[
h^0(K_C\otimes L^{-1})=1.
\] A degree-zero line bundle with a nonzero section is trivial; hence \(L\simeq K_C\). The effective-series formulation has \(g\ge1\); on \(\mathbb{P}^1\) the canonical class is the ineffective \(\mathcal O(-2)\). This proves the comparison's mathematics, but not the universal historical assertion that no other proof was known. We have not compared the papers of Segre and Bertini in full.

The closing references to Enriques--Chisini volume III and Enriques's Bologna memoir of 1914 point to variants of the method. The preference for simplicity is an expository judgment, not an additional theorem.

We have not verified the reference to Enriques and Chisini on p.~43, the original formulations in the papers of Franchetta of 1940 and 1941 on exceptional curves, or the question of priority between Segre and Bertini. The mathematical replacements above therefore stand on their displayed calculations and modern references. They do not imply a first-repair attribution to an unexamined historical paper.

\Entry{comm}{7}\chapter{Le superficie aggiunte}\ChapterEnglish{Adjoint surfaces}

Chapter III gives the projective meaning of the classes constructed in Chapter II: which hypersurfaces cut canonical, adjoint, and bicanonical systems, and which local conditions are required at singular points (pp.~67--100). Write \(Y\subset\mathbb P^3\) for a projective model, \(X\) for a smooth resolution, and \(H\) for the pullback of a plane section. Enriques's \(p\) and \(P\) become \(p_g\) and \(P_2\), both vector-space dimensions. For a divisor \(C\), one has \(C'=K_X+C\), \(C''=2K_X+C\), but \((2C)'=K_X+2C\). The characteristic series is the image of restriction, with underlying bundle \(\mathcal O_C(C)\), and need not be complete.

Three questions must be kept separate: completeness of an ambient system on \(X\); surjectivity of its restriction to a curve; and independence, in the chosen degree, of the local adjunction conditions. Enriques explicitly recognizes the third distinction on p.~74. Similarly, reduced exceptional support, fundamental cycle, and maximal-ideal fiber cycle need not coincide. These distinctions organize both the singularity calculations and the final equivalence criteria. The background identities are surface Riemann--Roch, Serre duality, and adjunction (Beauville, 1978, I.12--I.16 and III.20).

\section[Superficie aggiunte di ordine n-3]{\texorpdfstring{Superficie d'ordine \(n-3\) aggiunte ad una superficie d'ordine \(n\) priva di punti multipli propri (pp.~67--69)}{Superficie d'ordine n-3 aggiunte ad una superficie d'ordine n priva di punti multipli propri (pp.~67--69)}}\label{commentary-III-1}
\BookPages{sec.III.1}{67}{Surfaces of order $n-3$ adjoint to a surface of order $n$ without proper multiple points}

\subsection{Singular curves, neutral groups, and proper singular points}

Enriques begins with a generic \(i\)-fold curve of \(Y\). On a model separating its \(i\) local sheets, a point on that curve is represented by a group of \(i\) points. A hyperplane containing the original point contains the entire group and imposes one linear condition, not \(i\) independent conditions. This is the meaning of a neutral group relative to \(|H|\). It is a statement about the image of the chosen linear system, not a claim that distinct points never impose independent conditions on a complete linear system.

Exceptional multiple curves are handled in the source by adjoining their infinitely near multiple curves, without a general resolution proof here; the modern adjoint ideal below supplies the invariant formulation. A multiple point is called improper when a general plane section constrained to pass through it has the same geometric genus as an unconstrained general section. It is proper when that genus decreases. Ordinary intersections of sheets, such as a triple point of both the surface and its double curve, are the first sort. The words ``ordinary'' and ``general'' matter: additional tangencies or singularities of the sheets can create proper singularity data that are invisible in the multiplicity alone.

If an improper point has been replaced by exceptional curves, each connected component of the appropriate exceptional cycle has arithmetic genus zero and meets the residual plane-section system once. The genus-of-a-sum identity \[
p_a(A+B)=p_a(A)+p_a(B)+A\cdot B-1
\] explains the absence of a genus loss. Enriques refers back to the theory of exceptional curves from the earlier chapters for contractibility. This is not an assertion that every reduced configuration of rational curves is a single \((-1)\)-curve. A connected configuration can be contracted by a succession of blowdowns, with the relevant multiplicities retained.

\subsection{The sweeping argument}

Assume \(Y\) is not ruled and its general plane section \(C\) has genus \(\pi>1\). Suppose a curve \(L\) on \(Y\) cuts a canonical divisor on every general \(C\). The plane adjunction theorem supplies a curve of degree \(n-3\) through the singularities of the plane curve \(C\), with multiplicity \(i-1\) at an ordinary \(i\)-fold point. That point absorbs \(i(i-1)\) intersections. The remaining intersection divisor has degree \(2\pi-2\). The plane adjoint is unique for the specified residual divisor because its degree is smaller than \(n\).

Enriques fixes a general line \(a\), takes this plane adjoint in each plane through \(a\), and sweeps out a surface of degree \(n-3+h\) having multiplicity \(h\) along \(a\). If \(h>0\), take \(A\in a\cap Y\) outside \(L\) and the multiple curve. A suitable plane through \(a\), tangent to the swept surface at \(A\), makes its residual degree-\(n-3\) curve pass through \(A\). The prescribed canonical and singularity intersections already account for the full Bézout number with the section of \(Y\); the additional point forces a common component. Since the residual adjoint has smaller degree, that section of \(Y\) must be reducible. Varying the generic axis gives a two-dimensional family of such reducible sections. The conclusion is conditional on an imported classification: exclusion of the ruled and Steiner alternatives uses the Kronecker--Castelnuovo classification cited by Enriques through Enriques--Conforto, Book II, Chapter II, Section 7, p.~273. That classification is assumed, not proved in these pages. The assertion that the plane curves vary algebraically also uses the algebraic dependence of the solutions of their linear equations on the plane; uniqueness on a dense open set supplies a rational family. With these inputs, the sweeping argument identifies an adjoint surface of degree \(n-3\).

The local condition along an ordinary \(i\)-fold curve is multiplicity \(i-1\). The elementary translational model in the footnote explains that condition at a general point of the multiple curve. It does not by itself settle the extra conditions at exceptional points of that curve or at isolated singularities; precisely those questions occupy the subsequent sections.

\subsection{A modern completeness theorem}

A modern replacement for the construction follows, valid without the ruled-surface exclusion. Let \(Y\) be a reduced degree-\(n\) hypersurface in \(\mathbb{P}^3\), and let \(\pi:X\to Y\) be a resolution. The adjoint ideal \(\operatorname{adj}(Y)\) is defined on an embedded resolution \(\mu:W\to\mathbb{P}^3\), with smooth strict transform \(\widetilde Y\), by \[
\operatorname{adj}(Y)
=\mu_*\mathcal O_W(K_{W/\mathbb{P}^3}-\mu^*Y+\widetilde Y).
\] Ein and Lazarsfeld (1997, Proposition 3.1, p.~254) prove the exact sequence \[
0\longrightarrow\mathcal O_{\mathbb{P}^3}(-4)
\longrightarrow\operatorname{adj}(Y)(n-4)
\longrightarrow\pi_*\omega_X\longrightarrow0.
\] Twisting by \(r\), and using \(H^1(\mathbb{P}^3,\mathcal O(r-4))=0\), gives a surjection \[
H^0(\mathbb{P}^3,\operatorname{adj}(Y)(n-4+r))
\twoheadrightarrow H^0(X,K_X+rH).
\tag{III.1}
\] Thus adjoint forms cut the complete system \(|K_X+rH|\); forms differing by the equation of \(Y\) times a form of degree \(r-4\) have the same section on \(Y\). The proof pushes forward the ordinary adjunction sequence on \(W\); the vanishing of \(R^1\mu_*\omega_W\) is the vanishing input. This is a complete modern replacement for the construction, without a claim of historical first repair.

If the normalization of \(Y\) is smooth, finite-morphism duality describes its canonical sheaf through the conductor. If that normalization still has proper singularities, one must pass on to its resolution: the conductor alone need not impose all adjunction conditions. This is exactly why the first sweeping construction has to be modified at proper multiple points.

The surjectivity in (III.1) concerns sections on \(X\). Restriction to \(C\) is governed by \[
0\to\omega_X\to\omega_X(C)\to\omega_C\to0,
\] and its cokernel can involve \(H^1(X,\omega_X)\). No claim that every canonical section on \(C\) extends to \(X\) should be read into Enriques's completeness statement.

\section[Superficie aggiunte]{Superficie aggiunte d'ordine qualsiasi (pp.~69--70)}\label{commentary-III-2}
\BookPages{sec.III.2}{69}{Adjoint surfaces of any order}

On a plane section, an adjoint of degree \(n-3+r\) cuts \[
K_C+rH|_C.
\] For \(r\geq3\), adding the equation of \(C\) times a form of degree \(r-3\) leaves the residual divisor unchanged. The vector space of these additions has dimension \[
\binom{r-1}{2}=\frac{(r-1)(r-2)}2.
\] This explains the loss of uniqueness. For a fixed section, the representatives form an affine translate of this kernel. For a fixed residual divisor, they form an open part of the projectivization of the span of one representative and the kernel, of projective dimension \(\binom{r-1}{2}\), as on p.~70.\footnote{The text above describes an affine family of representatives, while the source records a projective dimension. These concern a fixed section and a fixed divisor respectively; their dimensions agree.} Enriques suggests specifying points and tangencies along the axis to choose one representative; the independence of such conditions is not proved for arbitrary choices. On a dense open set, choosing a linear complement to the kernel makes the required rational selection. For negative \(r\), Enriques adds an auxiliary surface to reduce to a positive degree and then uses the forced common factor to subtract it. Modern twisting of the adjoint sequence gives the same conclusion directly, with an empty linear system permitted when there are no sections.

For the adjoint of \(rH\), however, the formula is \[
(rH)'=K_X+rH=H'+(r-1)H.
\] Consequently its restriction to a general \(H\) is \[
(K_X+rH)|_H=K_H+(r-1)H|_H.
\tag{III.2}
\] The printed statement on p.~70 uses the \(r\)-fold characteristic series alongside \(|(rC)'|\), where the \((r-1)\)-fold series is meant.\footnote{The text has ``dello \(r\)-plo della serie caratteristica.'' The preceding displayed identity has \(C'+(r-1)C\), which gives the restriction above.} The same shift occurs in Section 3. The earlier plane-curve formula agrees with this: it uses degree \(n-3+r\), one higher than the degree \(n-4+r\) of adjoints representing \(K_X+rH\).

At \(r=0\), degree-\(n-4\) adjoint forms represent canonical sections. At \(r=1\), degree-\(n-3\) adjoints represent \(|K_X+H|\). For a smooth hypersurface this is the familiar identity \(K_Y=(n-4)H\). The remainder of the chapter explains how singularities change the ideal of admissible numerators.

There is a separate completeness warning on p.~70. The complete multiple \(|rH|\) can be larger than the subsystem cut by ambient degree-\(r\) hypersurfaces. The relevant comparison is between \(H^0(X,rH)\) and the image of \(H^0(\mathbb{P}^3,\mathcal O(r))\); equality for all degrees is a projective-normality issue. It does not follow from the completeness of the adjoint systems, which the twisted adjoint sequence gives.

\section[Superficie rigate]{Superficie rigate (pp.~70--71)}\label{commentary-III-3}
\BookPages{sec.III.3}{70}{Ruled surfaces}

Let \(\rho:X=\mathbb{P}_B(\mathcal E)\to B\) be a smooth ruled model over a curve of genus \(g\), let \(f\) be a ruling fiber, and suppose the chosen hyperplane class \(H\) is a unisection: \(Hf=1\). Then \(K_Xf=-2\). Hence \[
(K_X+H)f=-1,
\] so \(|K_X+H|\) is empty: an effective divisor cannot have negative intersection with a general moving fiber.

Nevertheless, a canonical divisor on \(B\), pulled back to \(X\), cuts a canonical divisor on every unisection \(C\simeq B\). For \(g>1\), this consists of \(2g-2\) generators; for \(g=1\) it is the zero divisor. Thus the property of cutting canonical groups on the plane sections does not characterize \(|K_X+H|\) for scrolls. This is an exception to the characterization; the completeness theorem (III.1) is not affected.

Enriques's projective obstruction agrees with the intersection argument. Let \(\Delta\) be the conductor divisor on the smooth normalization of the ordinary scroll. Conductor adjunction gives \(K_X=(n-4)H-\Delta\); intersecting with a general ruling fiber gives \(-2=n-4-\Delta f\), hence \(\Delta f=n-2\). These are the \(n-2\) intersections of a generator with the double curve counted in the source. This is an added proof of a fact Enriques assumes (Dolgachev, 2016, Section 2, equation (1), gives the conductor formula). A degree-\(n-3\) surface cannot meet the generator at that many points without containing it. Requiring this for every generator forces the whole scroll as a component, which is impossible in the stated degree.

In the convention \(H=\mathcal O_{\mathbb{P}(\mathcal E)}(1)\), \(H^2=\deg\mathcal E=n\), \[
K_X=-2H+\rho^*(K_B+\det\mathcal E),
\qquad K_X+2H=\rho^*(K_B+\det\mathcal E).
\] This vertical system cuts the series \(K_C+H|_C\), of degree \(2g-2+n\). More generally, \((K_X+rH)f=r-2\). Therefore the vertical system that merely reproduces the restricted divisors agrees with an adjoint of \(rH\) only for \(r=2\). The printed \(r\)-fold characteristic series must again be replaced by \((r-1)\)-fold in this comparison. For higher \(r\), genuine adjoints have a horizontal part. For higher degree Enriques sketches adjunction on an auxiliary degree-\(r\) surface, then explicitly postpones the dimension argument for completeness. Equation (III.1) supplies that missing proof independently of the ruled-surface exclusion.

\section[Proprietà caratteristica degli aggiunti]{Proprietà caratteristica delle curve canoniche e delle curve aggiunte ad un sistema lineare (pp.~71--72)}\label{commentary-III-4}
\BookPages{sec.III.4}{71}{The characteristic property of the canonical curves and of the curves adjoint to a linear system}

The projective construction can be applied to a net represented by planes through a point \(O\) of multiplicity \(s\) on a surface of degree \(m=n+s\). The adjoint has degree \(m-3\), multiplicity \(i-1\) along an \(i\)-fold curve, and multiplicity \(s-1\) at \(O\); the latter includes the one additional order imposed by taking plane sections through \(O\). These are conditions for the adjoint to the chosen net, not the \(s-2\) condition for canonical adjoints of unrestricted hyperplanes in Section 6.

The two projective hypotheses on p.~72 are that the net has no one-dimensional family of reducible sections and that it has no unresolved proper multiple points, including infinitely near points over \(O\), or multiple lines through \(O\) along which the constructed adjoint has insufficient multiplicity.\footnote{The second condition excludes ``punti multipli proprii'' and the specified ``rette multiple per \(O\)''; it is not the condition that a general member is not composite.} The theorem then applies to a system of dimension \(r>1\) whose reducible locus has dimension at most \(r-2\). The strict inequality is essential. A fundamental curve for a system of dimension \(r\) produces an \((r-1)\)-dimensional family of reducible members: sections vanishing at its contracted image acquire that divisor. This explains the invariant reducible-locus condition. The statement does not extend to a pencil, since one can add fiber divisors without changing the restriction to a general fiber.

Here is a modern justification of the characterization under the stated base-locus and completeness conventions. Choose a general pencil in the parameter space that misses the reducible locus. If \(L\) cuts \(K_C\), the line bundle \[
M=\mathcal O_X(L-K_X-C)
\] is trivial on the generic member of that pencil. Resolve the pencil to \(f:\widetilde X\to\mathbb{P}^1\). A trivialization on its generic fiber gives a rational section of the pullback of \(M\), whose divisor is vertical. Push down to \(X\). Exceptional curves of the resolution disappear; since all the original pencil members are integral, the remaining divisor is an integral sum of pencil members. They are linearly equivalent, so \(M\simeq\mathcal O_X(sC)\). Restriction to \(C\) gives \(sC^2=0\). A noncomposite system of dimension \(>1\) has \(C^2>0\), and therefore \(s=0\).

This proves \(L\sim K_X+C\). Replacing the cut canonical series by its residual to the characteristic series proves the corresponding characterization of canonical divisors. If the chosen system contracts proper curves, vertical correction terms can survive on \(X\); those are precisely the exceptions that subsequent sections analyze. This generic-fiber argument reconstructs the proof; it is not the argument written in the book. The same comparison treats adjoints of multiples, with restriction \(K_C+(r-1)C|_C\).

\section[Punti multipli isolati]{Punti multipli isolati (pp.~72--73)}\label{commentary-III-5}
\BookPages{sec.III.5}{72}{Isolated multiple points}

With a proper multiple point present, a curve \(L\) cutting canonical groups on general hyperplane sections still comes from an ambient form satisfying the multiple-curve conditions. Its system can exceed \(|K_X+H|\) by an exceptional divisor \(\theta\), because those general sections do not meet the isolated singular point. The additional point conditions must be determined on a smooth model, rather than inferred from their restrictions alone.

A polar of \(Y\) has degree \(n-1\). At an ordinary \(i\)-fold curve its multiplicity is \(i-1\); at an ordinary isolated \(s\)-fold point it has multiplicity \(s-1\). The polar cut omits one exceptional copy from the complete Jacobian divisor at an isolated point. Adding that copy relaxes the numerator condition from \(s-1\) to \(s-2\), the canonical adjunction order. The text explains this through a reducible net member singular at a general point of the exceptional curve and through subsequent examples. This is a geometric sketch; the ambient blowup calculation below proves the coefficient.

The same order \(s-2\) is a lower bound at a proper \(s\)-fold point lying on the multiple curve, under the genericity stated by Enriques. The multiple-curve conditions and infinitely near singularities may force additional orders. The point multiplicity alone is not a complete classification.

\section[Aggiunte e subaggiunte]{Aggiunte e subaggiunte (pp.~73--75)}\label{commentary-III-6}
\BookPages{sec.III.6}{73}{Adjoints and subadjoints}

Enriques separates two ideals of conditions. A subadjoint satisfies the generic conditions along multiple curves and cuts the intended groups on general plane sections. An adjoint additionally satisfies the conditions at proper multiple points that are necessary for the resulting differential to extend over a smooth model. This distinction is essential: a general plane misses an isolated point and cannot detect those extra extension conditions.

The number of local linear conditions eventually stabilizes as the ambient degree grows. In modern language, an adjunction ideal of finite colength defines a zero-dimensional quotient, and Serre vanishing makes the global restriction map onto that quotient surjective after a sufficiently positive twist. In small degree the image can be smaller. Enriques explicitly warns of dependence between point conditions and conditions already imposed by the multiple curve or other singularities. The ``diminution of genus'' is therefore virtual unless independence is checked. This is why the later numerical losses are called virtual.

The numerical genus that he anticipates is \(p_a(X)=\chi(\mathcal O_X)-1=p_g-q\) on a smooth surface. For a singular projective hypersurface one must distinguish its arithmetic genus from that of its resolution; the resolution defect is what the local conditions measure in the examples. Surface Riemann--Roch packages these virtual counts, while \(H^1\) records the possible global dependence (Beauville, 1978, I.12--I.13).

\subsection{\texorpdfstring{The order \(s-2\) and its condition count}{The order s-2 and its condition count}}

Suppose the tangent cone of an isolated \(s\)-fold point is smooth. Blow up the point in the ambient smooth threefold. If \(E\) is the exceptional divisor, then \[
K_W=\mu^*K_{\mathbb{P}^3}+2E,\qquad
\widetilde Y=\mu^*Y-sE.
\] Adjunction on \(\widetilde Y\) gives \[
K_{\widetilde Y}=\pi^*K_Y+(2-s)E|_{\widetilde Y}.
\] Thus an ambient canonical numerator must vanish to order at least \(s-2\). The number of coefficients of degree \(<s-2\) in three local variables is \[
\ell\bigl(\mathcal O_{\mathbb A^3,O}/\mathfrak m_O^{s-2}\bigr)
=\binom{s}{3}=\frac{s(s-1)(s-2)}6.
\tag{III.3}
\] This proves the local count in the ordinary case. A singular tangent cone can require further infinitely near conditions, which are not determined by \(s\) alone.

An ordinary double point imposes no canonical condition. An ordinary triple point imposes one; a quadruple point imposes four. A smooth quartic has \(p_g=1\). A quartic with an ordinary triple point has \(p_g=0\), and is rational by projection from that point: a general line through a point of multiplicity \(n-1\) has one residual intersection. The same argument makes a quintic with an ordinary quadruple point rational. A nodal quartic retains \(p_g=1\).

\subsection{A double line and a triple point on a quintic}

For a general quintic with a double line \(a\), canonical adjoints are planes containing \(a\). Their vector dimension is two, so \(p_g=2\), and the residual canonical curves are plane cubics. An additional ordinary triple point \(O\notin a\) imposes the extra condition that the plane contain \(O\), leaving one canonical divisor and \(p_g=1\). The unique plane \(Oa\) has residual intersection three lines; these are exceptional curves on the smooth model.

Enriques sketches the birational construction using quadrics through \(a\) and \(O\), obtaining a degree-eight genus-five surface in \(\mathbb{P}^5\), and reversing the projection from a line through three points of a plane cubic. The following intersection calculation makes the construction transparent. Let \(S\) be a smooth K3 surface with a very ample divisor \(A\), \(A^2=8\), and an elliptic plane cubic \(E\), \(AE=3\), \(E^2=0\). Blow up three distinct collinear points \(P_i\) of \(E\), with exceptional curves \(e_i\), and set \[
H=A-e_1-e_2-e_3.
\] Then \(H^2=5\), \(K_X=e_1+e_2+e_3\), \(H K_X=3\), and \(p_a(H)=5\). The strict transform \(E'=E-\sum e_i\) has \(H E'=0\), \(E'^2=-3\), and genus one. Each \(e_i\) has image degree one. Because the three points are collinear in the degree-eight embedding, hyperplanes through them impose only two independent conditions on \(H^0(A)\), leaving four sections. Under the genericity assumptions in the construction this gives the quintic model, contracts \(E'\) to the triple point, and realizes the canonical divisor as the three exceptional lines.

The genus-five K3 surface containing this plane elliptic cubic is a special, trigonal model, and not a complete intersection of three quadrics. Beauville (1978, VIII, Exercise 11) explicitly distinguishes this situation. The genus and intersection computations above verify the claimed birational model numerically; the particular ordinary-singularity presentation still uses the generic projection assumptions of Enriques's construction.

\section[Punti multipli di prima specie]{Punti multipli di prima specie (pp.~76--77)}\label{commentary-III-7}
\BookPages{sec.III.7}{76}{Multiple points of the first kind}

A proper singular point is of first species when, after removing its first exceptional cycle from the hyperplane system, no further proper fundamental curve remains. The plane-section test is then sufficient: an adjoint numerator, together with one line through the point in the section plane, must be a plane adjoint to the constrained section. Enriques proves this by Section 4 under the no-pencil-of-reducibles hypothesis. Where that hypothesis fails for plane sections, he directs the reader to use intersections with sufficiently high-degree surfaces instead.

A tacnode has general plane sections with two consecutive double points; an oscnode has three. The text obtains:

A first-species tacnode requires the canonical numerator to pass through the point, giving one virtual condition. A first-species oscnode requires passage through the point and the prescribed tangent plane, giving three virtual conditions.

Here ``have the prescribed tangent plane'' means that the linear term is a multiple of the linear equation of that plane. It gives three conditions in the local three-variable ring: one constant coefficient and two tangential linear coefficients.

For explicit modern checks, take \(z^2+f_4(x,y)+\cdots=0\), with \(f_4\) a product of four distinct linear factors. The weighted blowup of weights \((1,1,2)\) has discrepancy \(-1\); its exceptional curve is the genus-one double cover of \(\mathbb{P}^1\) branched at four points and has square \(-2\). The canonical ideal is \((x,y,z)\). For \(z^2+f_6(x,y)+\cdots=0\), weights \((1,1,3)\) give discrepancy \(-2\), an exceptional curve of genus two and square \(-2\), and ideal \((x^2,xy,y^2,z)\). These calculations prove the stated local counts for these ordinary models. They do not equate all singularities sharing a coarse plane-section description.

\subsection{The tacnodal quintic and its quartic model}

For the quintic with a double line and a tacnode off the line, the unique canonical plane through both contains, residually, a conic and a line tangent at the tacnode. The conic and line are exceptional in the map to a smooth quartic K3 surface containing a line \(a'\).

On that quartic let \(H\) be a hyperplane section and \(E=H-a'\) the elliptic cubic pencil. Then \[
\begin{aligned}
H^2&=4,\quad E^2=0,\quad HE=3,\\
D&=2H-a'=H+E,\quad D^2=10,\quad p_a(D)=6.
\end{aligned}
\] The system \(|D|\) has seven sections. At a general \(P\in E\), imposing a double point removes three independent first-jet conditions, leaving four sections. On \(E\), the remaining divisor has degree \(3-2=1\), so there is an automatic residual base point \(B\) with \(2P+B\sim H|_E\). For general \(P\), \(B\ne P\). Blowing up \(P,B\) gives \[
\widetilde D=D-2e_P-e_B,\quad
\widetilde D^2=5,\quad
K_X=e_P+e_B,\quad K_X\widetilde D=3.
\] The strict transform \(E'=E-e_P-e_B\) has square \(-2\), genus one, and zero intersection with \(\widetilde D\). The two exceptional curves have image degrees two and one. This checks the quintic, the tacnode, and the canonical conic-plus-line description.

The two references to \(C_4\) in the inverse construction must read \(C_7\), the degree-seven residual cuts by quadrics through \(a'\).\footnote{Page 77 prints \(C_4\) twice, after introducing \(C_7\).} The dimension calculation and the automatic base point are correct. The more special case \(B=P\), namely a flex, is relevant to the correction in Exercise 2 below.

\section[Piani doppi]{Piani doppi (pp.~77--79)}\label{commentary-III-8}
\BookPages{sec.III.8}{77}{Double planes}

A double plane has function field \(\mathbb{C}(x,y)(\sqrt f)\). Replacing \(f\) by \(f g^2\) does not change that field. A branch curve of odd affine degree must be completed by the line at infinity; in projective language the branch divisor has even degree \(2n\).

Enriques uses the ordinary projective closure of \(z^2=f_{2n}(x,y)\), of degree \(2n\). Its point at infinity on the \(z\)-axis has multiplicity \(2n-2\). A general plane through the axis gives a hyperelliptic curve of genus \(n-1\). The plane-curve arithmetic genus is \((2n-1)(n-1)\), so the total delta contribution at infinity is \(2(n-1)^2\). The initial multiplicity contributes \((n-1)(2n-3)\), leaving \(n-1\) double-point contributions infinitely near. This is the source's count. Its ambient canonical numerator factors as the infinity-plane equation to power \(n-1\), times a degree-\(n-3\) form; the factor accounts for exceptional intersections at infinity.

\subsection{Intrinsic double-cover formulas}

Let \(f:S\to Y\) be a smooth double cover with branch \(B\in|2L|\). Directly from the algebra \(\mathcal O_Y\oplus L^{-1}\) and the ramification formula, \[
f_*\mathcal O_S=\mathcal O_Y\oplus L^{-1},\qquad
K_S=f^*(K_Y+L).
\] The projection formula then gives \[
H^0(S,mK_S)=H^0(Y,mK_Y+mL)
\oplus H^0(Y,mK_Y+(m-1)L).
\tag{III.4}
\] These basic identities are stated in Calabri and Ferraro (2002, Section 3, equations (3.2)--(3.3)); their Section 14 applies the same decomposition to pluricanonical conditions. For a smooth branch curve of degree \(2n\) in \(\mathbb{P}^2\), they yield, by direct substitution, \[
p_g=\binom{n-1}{2},\quad q=0,\quad K_S^2=2(n-3)^2,
\] with \(h^0(\mathcal O(d))=0\) for \(d<0\). Canonical divisors are represented by degree-\(n-3\) plane curves because the second canonical summand is \(H^0(K_{\mathbb{P}^2})=0\). For bicanonical divisors the second summand can be nonzero; this is the point of the footnote on pp.~91--92.

\subsection{The branch blowup rule and unloading}

Blow up a point of multiplicity \(m\) in the current branch divisor, put \(r=\lfloor m/2\rfloor\), and let \(E\) be the new exceptional curve. Normalize the pulled-back double cover. Its branch divisor and half-branch class are \[
B'=\widetilde B+(m\bmod2)E,\qquad
L'=\sigma^*L-rE.
\] Thus \[
K_{Y'}+L'=\sigma^*(K_Y+L)-(r-1)E.
\tag{III.5}
\] An even point of multiplicity \(2i\) imposes multiplicity \(i-1\) on the canonical plane numerator. An odd point of multiplicity \(2i+1\) has the same first correction, but the exceptional curve is itself branch; consequently a following point must be tested against the transformed branch divisor including that exceptional component. This is why an odd cluster cannot be replaced by a list of independent ordinary multiplicities.

For two successive odd points \([2i+1,2i+1]\), the initial formal multiplicities \((i-1,i)\) violate proximity. Subtracting the forced exceptional component, or ``unloading,'' replaces them by \((i,i-1)\). In particular a \([3,3]\) branch point imposes one ordinary base point on the degree-\(n-3\) canonical curves. A branch point of multiplicity \(2i\), or \(2i+1\) without further nonnegligible infinitely near data, contributes \(i(i-1)/2\) to the virtual genus loss.

For completeness, the Euler-characteristic calculation underlying the count is short. From \(f_*\mathcal O_S\) and Riemann--Roch, \[
\chi(\mathcal O_S)=2\chi(\mathcal O_Y)+\tfrac12 L(L+K_Y).
\] Substitute \(L'=\sigma^*L-rE\), \(K_{Y'}=\sigma^*K_Y+E\), \(E^2=-1\). The loss is \(r(r-1)/2\). Similarly \(K_X^2\) drops by \(2(r-1)^2\) before any exceptional \((-1)\)-curves of the covering surface are contracted. This is a local virtual calculation; global dependencies remain as in Section 5.

The historical paragraph credits Clebsch with rational double planes of branch degrees two and four and with sextics having a quadruple point; Geiser's cubic-surface projection supplies the quartic-branch example. It credits Noether (1878) with reduction to three birational types, related through De Paolis's transformations to Bertini's plane involutions; the third type has a sextic branch curve with a {[}3,3{]} point. Enriques's own 1896 memoir treats genus-one double planes. These are citations of earlier classifications, not classifications proved in this section. The date given for Clebsch is a misprint:\footnote{Page 79 has ``Math. Annalen, Bd. III, 1861.'' The paper is dated 1870 by the publisher and often 1871, the year of the bound volume, as in the bibliography of Dolgachev (2012).} the paper is in volume 3, pp.~45--75 (Clebsch, 1870/1871). The other historical references are given as Enriques cites them; we have not read the proofs in all of these papers.

\section[Genere delle curve fondamentali]{Il genere delle curve fondamentali e l'influenza sulle aggiunte (pp.~80--82)}\label{commentary-III-9}
\BookPages{sec.III.9}{80}{The genus of the fundamental curves and its influence on the adjoints}

Let \(E=\theta\) be an irreducible first-species fundamental curve with \(p_a(E)=\rho\), \(E^2=-s<0\), and \(H E=0\). In this first-species single-cycle situation the source identifies \(s\) with the multiplicity of the contracted point. That identification uses the actual hyperplane/fiber cycle; it does not apply to an arbitrary reduced exceptional support. Write \(H=C_1+E\). Then \(C_1E=s\). Since \(C'=K_X+H\) and \(E'=K_X+E\), \[
C'=C_1+E',\qquad
E C'=E C_1+E E'=s+2\rho-2.
\] Enriques's adjunction identity here is correct.

If the subadjoint system extends \(|C'|\) by \(xE\), and \(E\) is not to remain a forced fixed component in the enlarged system, a necessary condition is \[
(C'+xE)E=2\rho-2-(x-1)s\geq0,
\qquad
x\leq1+\frac{2\rho-2}{s}.
\tag{III.6}
\] The preceding prose says the extension stops when intersection becomes ``zero or negative,'' whereas the displayed inequality correctly permits zero. Degree zero is the boundary case: a nontrivial degree-zero line bundle has no sections; the trivial one has one. Read the prose as a warning about that boundary, not as a strict inequality.

The exact sequence for adding the \(x\)-th copy is \[
0\to\mathcal O_X(C'+(x-1)E)
\to\mathcal O_X(C'+xE)
\to\mathcal O_E(K_E+(x-1)E)\to0.
\tag{III.7}
\] This gives two possible obstructions beyond the degree bound: the line bundle on \(E\) may have no section, and a section may fail to lift because of \(H^1\) on \(X\). Sufficient positivity in the external hyperplane twist removes the latter obstruction, not the former. Enriques explicitly demonstrates that the numerical bound need not be attained; there is no missing assertion of universal sufficiency.

For \(\rho=0\), a proper first-species exceptional curve has \(s\geq2\), so (III.6) forces \(x=0\). Such rational singularities impose no canonical correction; the source includes an ordinary conical double point and an ordinary triple point that is simple on the double curve. For \(\rho=1\), the first boundary bundle is \(K_E\simeq\mathcal O_E\), giving the familiar one-condition correction. More generally, a degree-\(s\) tangent cone with \(\binom{s-1}{2}-1\) ordinary double generators has normalization genus one. Its subadjoints can have order \(s-3\), whereas true adjoints have order \(s-2\); the extra exceptional copy expresses the single elliptic correction. The tacnode has \((\rho,s)=(1,2)\). The oscnode has \((2,2)\), permits \(x=2\), and contributes three canonical conditions, as already computed.

Enriques's counterexample to attaining the upper bound is particularly instructive. An ordinary sextuple tangent cone with six nodes has normalization of genus \(10-6=4\). The six nodes correspond to six branches of the surface's double curve. Here \(s=6\), so (III.6) permits \(x=2\). Let \(h\) be the plane-section divisor on the normalized sextic, and let \(\Delta\) be the twelve preimages of its six nodes. Then \[
K_E=3h-\Delta,\qquad
\mathcal O_E(E)=\mathcal O_E(-h),\qquad
K_E+E=2h-\Delta.
\] This last bundle has degree zero. It is trivial exactly when a conic passes through the six nodes. For general six nodes there is no such conic. Hence the last possible numerical enlargement does not occur: the subadjoint has order three at the point, whereas the adjoint has order four, so only one copy is added. This supplies a precise line-bundle explanation of the source's geometric example.

\section[Singolarità di specie superiore]{Singolarità puntuali di specie superiore (pp.~82--89)}\label{commentary-III-10}
\BookPages{sec.III.10}{82}{Point singularities of higher kind}

\subsection{Successive fundamental cycles}

Enriques defines higher species inductively: after the first fundamental part is removed, a further fundamental part remains for the residual system. His descriptions of connectedness and monovalence concern the successive systems, not just the unweighted support of an exceptional divisor. The conditions on sections must therefore be computed with the actual multiplicities and proximity relations. A monovalent removal is the exceptional cycle forced by one point condition; adding the appropriate next cycle gives a bivalent removal. Independence of these successive conditions is secured by sufficiently positive jet separation, and need not hold for every small system.

On a modern resolution there are at least three relevant objects: the reduced exceptional divisor, the smallest positive exceptional cycle with nonpositive intersection with every exceptional component, and the fiber cycle defined by the divisorial part of the pulled-back maximal ideal. They can differ. Calabri and Ferraro (2002, Theorem 9.7 and Sections 10--11) explicitly compute the fiber and fundamental cycles for double points. Their distinction provides a precise framework for the source's successive-removal procedure; it does not make the historical word ``fundamental curve'' automatically synonymous with one modern cycle.

\subsection{A uniplanar double point and the cubic-surface calculation}

An ordinary uniplanar double point has a double tangent plane and three exceptional tangent directions. A local model is \[
z^2+xy(x+y)=0,
\] a rational double point of type \(D_4\). Its minimal resolution has a central rational curve \(E_0\) and three arms \(E_1,E_2,E_3\), all of square \(-2\), with \(E_0E_i=1\) and pairwise disjoint arms. The maximal-ideal cycle is \[
Z=2E_0+E_1+E_2+E_3,\qquad Z^2=-2,\qquad p_a(Z)=0.
\] The exceptional intersection matrix is negative definite, and \(K_XE_i=0\) for all four components by adjunction. The resolution is crepant, so the point imposes no canonical adjunction condition.

Enriques checks the configuration using a rational cubic surface represented by plane cubics through six points, three collinear and three infinitely near. A quartic de Jonquières transformation of type \((4;3,1^6)\) changes the hyperplane system to \[
D=9h-6p-3(a_1+a_2+a_3)-2(b_1+b_2+b_3)-(o_1+o_2+o_3).
\] All the letters on the right denote total-transform classes on the blown-up plane. Direct calculation gives \[
D^2=81-36-27-12-3=3,\qquad K_XD=-27+6+9+6+3=-3,
\] so \(p_a(D)=1\), as required for a cubic surface.

The central line has class \(E_0=h-a_1-a_2-a_3\); the arms have \(E_i=h-p-b_i-o_i\). Their weighted sum is \[
Z=5h-3p-2\sum a_i-\sum b_i-\sum o_i.
\] Hence \[
D-Z=4h-3p-\sum a_i-\sum b_i.
\] This residual system has square one and arithmetic genus zero. It meets \(E_0\) once and is orthogonal to the three arms. This verifies both the stated quartic residual system and the continued fundamentality of the arms. In the source \(\theta_0\) already denotes the central line counted twice in the relevant cycle; the degree calculation needs this weight.

\subsection{The Noether double point with an infinitely near tacnode}

For the next singularity, a convenient local model is \[
z^2+x^3+y^6=0.
\tag{III.8}
\] Its plane branch curve has three smooth branches with common tangent and distinct second-order terms, hence a \([3,3]\) cluster. The weights \((2,1,3)\) give weighted degree six and discrepancy \(-1\). Its minimal resolution has one elliptic exceptional curve \(E\) of square \(-1\). A canonical numerator must lie in the maximal ideal, so the local canonical loss is one.

The arithmetic of pp.~85--87 is most clearly checked on two explicitly different models. On the minimal resolution, a hyperplane pullback \(H\) has \(HE=0\), while \((H-E)E=1\). A degree-one line bundle on an elliptic curve has one section, so this intersection is a fixed point of the residual system. Thus \[
(H-E)^2=H^2-1,
\] but after removing that remaining simple base point the effective moving degree is \(H^2-2\). This is the distinction between virtual and effective degree that Enriques explicitly makes on p.~86.

Blow up that fixed point. Let \(E_0\) be the new rational exceptional curve and \(E_1\) the strict transform of \(E\). Then \[
E_0^2=-1,\quad E_1^2=-2,\quad E_0E_1=1.
\] The reduced total transform \(E_0+E_1\) has genus one and square \(-1\). The maximal-ideal cycle of the original double point is instead \[
Z=2E_0+E_1,\qquad Z^2=-2,\qquad p_a(Z)=0.
\] Removing this cycle accounts for the first genus drop of one; a subsequent removal associated with \(E_1\) accounts for the tacnodal drop of two. Contracting \(E_0\) restores the elliptic curve of square \(-1\).

The genus computation on p.~87 is \(\pi=(\pi-1)+\rho+x-1\). Together with \(x\ge1\) and the known elliptic component, hence \(\rho\ge1\), it gives \(x=\rho=1\); mere nonnegativity would not suffice. The subsequent genus drop of two gives \(C_2E_1=2\) and \(E_1^2=-2\). This bookkeeping explains the intended conclusion without treating every occurrence of \(\theta\) as the same divisor on the same surface. The source passes between a model with a remaining base point and one where it is separated, and between reduced and weighted neighborhoods. A modern proof would state these changes. One sign on this page is not consistent: \(\nu\) is introduced as the signed square \(-1\), but p.~87 occasionally writes ``degree \(-\nu\)'' and \(-\nu=-\nu_0-\nu_1+2=-1\). Retain \(\nu=E^2=-1\), and take \(\nu_i=-E_i^2>0\); then the left side of the latter identity is \(\nu\), not \(-\nu\).

The two rational quartic models cited from Noether are numerically consistent: \[
(7;3,2^9),\qquad (9;3^8,2,1).
\] In either case \(D^2=4\), \(K_XD=0\), and \(p_a(D)=3\). The cubic through the ten specified base points has genus one, square \(-1\), and zero intersection with \(D\). Its intersection with \(D-E\) is one, but that one point is fixed. Thus the statement that it is still fundamental for the residual system means there are no variable intersections; it does not assert that the intersection number remains zero. In the second model, the source itself explains that the tacnodal plane contains the original point and forces splitting of certain plane sections; using a more positive system removes that projective complication.

The source cites Pedoe (1937) for accidental canonical base points. We have seen the abstract, not the article. The calculation above does not depend on it.

\subsection{The double-plane verification}

For a double plane branched in degree \(2n\), the pullback of a general conic has genus \(2n-1\), by Riemann--Hurwitz with \(4n\) branch points. A conic through the first point of a \([3,3]\) cluster removes two branch contributions modulo parity, lowering the genus by one; imposing the prescribed infinitely near condition produces a further loss of two. This matches the double point followed by a tacnode. The canonical cluster condition is a single base point, so the virtual canonical loss is one.

The two quartic rational examples project to sextic double planes with, respectively, an ordinary quadruple branch point and a \([3,3]\) branch point. Each imposes one condition on canonical plane constants, leaving no canonical section. These are consistency checks of the already constructed rational models; \(p_g=0\) alone would not prove rationality.

\subsection{Exercise 1: two infinitely near triple points}

Each ordinary triple point gives one canonical condition. For two successive triple points, these are a simple point and the prescribed infinitely near simple point; their local cluster has length two. For a quintic with a double line \(a\), the space of canonical planes through \(a\) has vector dimension two. Assuming the specified cluster is in the stated general position off \(a\), the two conditions remove both sections, giving \(p_g=0\).

Let \(\ell=OO_1\) denote the line in the prescribed tangent direction. If it were not contained in the quintic, its intersection multiplicity at the two successive triple points would be at least six, exceeding five. Hence \(\ell\subset Y_5\). Planes through \(\ell\) have residual quartics. Their plane arithmetic genus is three; the double-line intersection contributes one node and the cluster contributes the other two double-point losses. The general residual quartic is rational. For a complete modern proof of rationality from this pencil, resolve its base points. The smooth generic fiber over \(\mathbb{C}(t)\) has genus zero, hence is a conic via its anticanonical system. Tsen's theorem gives it a \(\mathbb{C}(t)\)-point, so it is \(\mathbb{P}^1_{\mathbb{C}(t)}\) and the surface function field is \(\mathbb{C}(t,u)\). This proves rationality independently of the unspecified spatial transformation (Stacks Project, Theorem 59.67.10, Tag 03RD).

The quadratic spatial transformation cited in the exercise has base the double line and three points of the surface, including \(O,O_1\). Under the genericity assumptions of that transformation, the image is a quartic with a double line, which is a standard rational model. The text does not write coordinates for the transformation; the genus calculation, line containment, and rational pencil above give the requested substantive verification without pretending that its full base scheme was displayed.

\subsection{Exercise 2: a flex imposes one dependent triple-point condition}

The conclusions of Exercise 2 are stated without proof. Read for the full system, one of the dimensions has to be changed, and the proposed projective model needs a specified subsystem. Let \(S\subset\mathbb{P}^3\) be a smooth quartic containing a line \(a\), let \(H\) be its hyperplane class, and let \(E=H-a\) be the elliptic cubic pencil. Set \(D=H+2E\). Then \[
D^2=16,\qquad p_a(D)=9,\qquad h^0(S,D)=10.
\] These agree with the source. Let \(P\in E\) be a flex of the plane cubic \(E\), and blow it up, with exceptional curve \(e\). Put \[
A=\pi^*D-3e,\qquad E'=\pi^*E-e,\qquad
B=A-E'=\pi^*(H+E)-2e.
\] The numerical assertions also agree: \[
A^2=7,\quad K_XA=3,\quad p_a(A)=6,\quad
E'^2=-1,\quad AE'=0.
\tag{III.9}
\]

The complete imposed subsystem has projective dimension four.\footnote{Page 89 has \(\infty^3\). Although the final sentence does not repeat ``complete,'' imposing the triple-point condition on the previously specified complete \(\infty^9\) naturally means the full linear subspace. The calculation below gives \(\infty^4\); a specified \(\infty^3\) subsystem recovers the stated septimic presentation.} Here is a proof that also explains the dependence. The pencil \(|E|\) is globally generated and \(H\) is very ample, so \(H+E\) is very ample. It has \(h^0=7\), and its first-jet evaluation at \(P\) is surjective. Therefore \[
h^0(X,B)=7-3=4.
\] Riemann--Roch on \(X\) gives \(\chi(B)=4\), while \(h^2(B)=0\), so \(h^1(B)=0\). Since \(P\) is a flex, \[
A|_{E'}\simeq H|_E(-3P)\simeq\mathcal O_E.
\] The exact sequence \[
0\to B\to A\to\mathcal O_{E'}\to0
\] then gives \[
h^0(X,A)=5,\qquad \dim|A|=4.
\tag{III.10}
\] Equivalently, \(\chi(A)=4\) and \(h^1(A)=1\). The flex is exactly the reason that the six nominal triple-point conditions have rank five. If \(P\) is not a flex, \(A|_{E'}\) is a nontrivial degree-zero bundle, all four remaining sections contain \(E'\), and it is a fixed component rather than the intended contracted curve.

The source does not literally say ``complete'' in its last sentence. Nevertheless, ``the system obtained by imposing a triple point'' on the previously specified complete \(\infty^9\) naturally denotes the full imposed subsystem, and that reading requires \(\infty^4\). A specified projective three-dimensional subsystem does recover the claimed projective model. The following reconstruction preserves the exercise's projective conclusion by making the projection choice and the additional generic hypotheses explicit.

\subsection{A complete construction of the special subsystem}

Assume \(E_0\) is a smooth fiber, \(P\in E_0\setminus a\) is its flex, the tangent plane has contact exactly two with \(S\) at \(P\), and \(S\) contains no line other than \(a\). The condition \(P\notin a\) is printed in the source. The last two are additional general-position hypotheses used for this construction. They hold for general input: imposing another line on a quartic containing \(a\) gives incidence dimensions at most \(24+4=28\) for a disjoint line or \(25+3=28\) for an intersecting one, inside the projective space of dimension 29 of quartics through \(a\). Exact tangent contact two is also available. In the equation \(gC+hT\) used below, keep \(C\) fixed and vary the coefficient \(\beta\) of \(-g^2l\) in \(T\). This changes the quadratic term \(\beta Ux\), while preserving \(a\), \(E_0\), and its flex; choose a smooth general quartic with \(\beta\ne0\). Global generation and the local elliptic calculation below do not require these last two hypotheses.

Choose hyperplane forms \(g,h,l,t\), with \(a=(g=h=0)\), \(h=0\) cutting \(a+E_0\), \(g(P)\ne0\), \(t=0\) the tangent plane, and \(l(P)=0\) a local parameter along \(E_0\). If \(s_a\) cuts out \(a\), put \(u=h/s_a\), \(v=g/s_a\); these generate \(H^0(E)\). Near \(P\) use \[
U=u/v=h/g,\qquad x=l/g,\qquad w=t/g.
\] The flex condition gives \[
w=\alpha U^2+\beta Ux+O(3),\qquad
\operatorname{ord}_x w(0,x)=3.
\] The seven sections of \(H+E\), in this local trivialization, are \[
1,\ U,\ x,\ U^2,\ Ux,\ w,\ Uw.
\] Thus \(B=H+E-2e\) has basis \(U^2,Ux,w,Uw\), represented globally by \(hu,lu,tv,tu\). Away from \(P\), their common vanishing is impossible: if \(u\ne0\), it forces \(h=l=t=0\), whose only ambient point is \(P\); if \(u=0\), it forces \(t=0\) on \(E_0\), whose intersection with the tangent plane is \(3P\). On \(e\), the initial quadrics span \(U^2,Ux\), with the single common zero \(E'\cap e=[0:1]\). Hence \(|B|\) has just that base point. The established surjection \(H^0(A)\to H^0(\mathcal O_{E'})\), together with \(E'+|B|\subset|A|\), removes it and proves that \(|A|\) is globally generated.

Set \(M=A-E=H+E-3e\). The unique tangent-plane section gives \(h^0(H-2e)=1\); Riemann--Roch gives \(h^1(H-2e)=0\). Since \(M=(H-2e)+E'\) and \(M|_{E'}=\mathcal O_{E'}\), one obtains \(h^0(M)=2\). The pencil trick identifies the kernel of \[
H^0(M)\otimes H^0(E)\longrightarrow H^0(A)
\] with \(H^0(H-3e)\). Exact tangent contact two makes this kernel zero. Choose bases \(m_0,m_1\) of \(H^0(M)\) and \(u,v\) of \(H^0(E)\), and a fifth section \(r\). The complete map has image \[
Y\subset Q:\ z_{00}z_{11}-z_{01}z_{10}=0\subset\mathbb{P}^4,
\] where \[
(z_{00},z_{01},z_{10},z_{11},z_4)
=(m_0u,m_0v,m_1u,m_1v,r).
\] The quadric has rank four. Since \(A^2=7\) and the image is nondegenerate, the map is birational and \(\deg Y=7\).

The pencil \(|M|\) has no fixed curve. Its local generators are \(Uw\) and \(w-\alpha U^2-\beta Ux\). The restriction to \(E'\) excludes \(E'\) as a fixed component, and the exact order three of \(Uw\) excludes \(e\). Any other possible fixed curve would be the line \(t=\alpha h+\beta l=0\), excluded by the hypothesis on lines. Because \(M^2=1\), its base scheme consists of one reduced point, disjoint from \(E'\). Blow up that point. The exceptional curve is a section of the resulting pencil, so the general fiber is connected; Bertini gives a smooth irreducible member of genus three. Its image is a plane quartic, since \(AM=4\); birationality on a general member and the equality of its genus with the plane-quartic arithmetic genus three show that this plane image is smooth. A general \(E\)-fiber maps to a smooth plane cubic: \(AE=3\), and \(h^0(A)-h^0(M)=3\) supplies the complete degree-three series.

Choose general members \(M_1=(m_1=0)\), \(E_1=(v=0)\) whose ruling planes avoid \(q=\varphi_A(E')\). Those planes are \[
\Pi_4=(z_{10}=z_{11}=0),\qquad
\Pi_3=(z_{01}=z_{11}=0).
\] Choose \(R=(1,0,0,0,\lambda)\) on their common generator, outside \(Y\) and outside the quadric vertex. The required subsystem is now explicit: \[
V_R=\langle m_0v,\ m_1u,\ m_1v,\ r-\lambda m_0u\rangle.
\] It has vector dimension four and is base-point-free because \(R\notin Y\). In target coordinates \([X:Y:Z:W]\), after shifting the fifth coordinate by \(\lambda z_{00}\), the inverse of projection on \(Q\) is \[
[X:Y:Z:W]\longmapsto[XY:XZ:YZ:Z^2:WZ].
\] Projection is therefore birational. It contracts \(\Pi_4\) to \(L_4=(Y=Z=0)\) and \(\Pi_3\) to \(L_3=(X=Z=0)\). Their curves map onto these lines with degrees four and three.

These are the actual generic sheet multiplicities. Near a general point of \(L_4\), use \(X=1\) and coordinates \((\tau,\rho,w)\) on \(Q\) with \[
z_{00}=\tau,\quad z_{01}=1,\quad z_{11}=\rho,\quad
z_{10}=\tau\rho.
\] Projection is \((\tau,\rho,w)\mapsto(y=\tau\rho,z=\rho,w)\). The plane quartic meets a general projection fiber in four distinct points \(\tau_i\); each local sheet becomes \(y=z\tau_i(z,w)\). Their tangent planes are distinct. Thus \(L_4\) is an ordinary quadruple line at its general point; the same calculation gives the ordinary triple line \(L_3\).

A general plane section has normalization of genus six and already has delta contribution \(6+3=9\) from those two lines, accounting for the whole difference \(15-6\). Hence no further singular curve occurs. Nor does \(A\) contract another curve: for an irreducible \(C\ne E_0\), with \(m=\operatorname{mult}_P C\), one has \(EC\ge m\) and \(HC\ge m\); equality \(AC=0\) forces \(HC=m\), which makes \(C\) a line through \(P\), excluded by hypothesis. Also \(Ae=3\). Away from the two multiple lines and the image of \(E'\), the proper birational map is finite onto a normal hypersurface and hence an isomorphism. The remaining isolated singularity is checked directly next.

\subsection{The double point and its infinitely near tacnode}

Write the original quartic equation as \[
gC(g,l,t)+hT(g,h,l,t)=0,
\] where the smooth cubic \(E_0\) and its flex allow \[
C=g^2t+c_1glt+c_2gt^2+\kappa l^3+c_3l^2t+c_4lt^2+c_5t^3,
\quad\kappa\ne0,
\] and \[
T=-\alpha g^2h-\beta g^2l+\gamma g^2t+gQ_2(h,l,t)+Q_3(h,l,t).
\] Here \(Q_2,Q_3\) are homogeneous forms of degrees two and three. A convenient basis for the five sections of \(A\), expressed as local ratios, is \[
[a_0:b_0:c_0:d_0:f_0]
=[U^3:U^2x:Uw:U^2w:w-\alpha U^2-\beta Ux].
\] These coordinates satisfy \[
d_0f_0=c_0(c_0-\alpha a_0-\beta b_0),\qquad
q=[0:0:0:0:1].
\] On \(f_0=1\), write \(a,b,c\) for the first three coordinates and \(s=c-\alpha a-\beta b\). Then \(d=cs\), and the inverse coordinates on the quartic are \[
[g:h:l:t]=[a:as:bs:cs^2].
\] Substituting into the quartic and dividing out the factor \(as^3\) gives the image equation \[
\begin{aligned}
\Phi={}&a^2+c_1abc+c_2ac^2s+\kappa b^3+c_3b^2cs
+c_4bc^2s^2+c_5c^3s^3\\
&+\gamma a^2c+aQ_2(a,b,cs)+sQ_3(a,b,cs)=0.
\end{aligned}
\] For weights \((a,b,c)=(3,2,1)\), its initial form is \[
\Phi_6=a^2+c_1abc+c_2ac^3+\kappa b^3
+c_3b^2c^2+c_4bc^4+c_5c^6.
\] Every omitted term has weight at least seven. The weighted projective curve \(\Phi_6=0\) is the smooth \(E_0\), via \([g:l:t]=[a:bc:c^3]\). Its cone has an isolated critical point. Consequently \(\Phi=0\) is an isolated normal double hypersurface germ. The first four sections vanish precisely along \(E'\), so its exceptional fiber is the single elliptic curve \(E'\), with square \(-1\).

Blow up this double point in the \(c\)-chart, \(a=cz,b=cy\). Analytic completion of the square gives \[
\begin{aligned}
0={}&Z^2+c\bigl[\kappa y^3+(c_3-c_1^2/4)cy^2\\
&\qquad +(c_4-c_1c_2/2)c^2y+(c_5-c_2^2/4)c^3\bigr]\\
&+\text{terms of degree at least five}.
\end{aligned}
\] Terms of original weight at least seven contribute order at least five to this branch equation: the critical value of \(z\) has order at least two, so an original monomial of weight \(w\) contributes order at least \(w-2\) after division by \(c^2\). The displayed binary quartic has four distinct linear factors: its cubic factor has distinct roots because \(E_0\) is smooth, and \(\kappa\ne0\) separates the factor \(c\). This is the ordinary tacnode of the source. It is the unique singular point on the first exceptional line; the other charts are smooth there. The chosen projection is an isomorphism near \(q\), because \(q\) belongs to neither contracted ruling plane. Thus the septimic has exactly the stated double point with an infinitely near tacnode, under the explicit generic hypotheses.

\subsection{The adjoint cubic}

Let \(\Pi_0=(Z=0)\), the plane containing both multiple lines, and let \(\Pi_q\) be the plane through \(L_4\) and \(q\). On \(X\) their pullbacks are \(M_1+E_1\) and \(M_1+E'+e\). Hence \[
\operatorname{div}(\Pi_0^2\Pi_q)=3M_1+2E_1+E'+e.
\] Removing conductor orders three and two along the ordinary multiple lines and the elliptic adjoint correction \(E'\) leaves \(K_X=e\). This proves the asserted adjoint cubic. Equivalently, the cubic forms in \((Y,Z)^3\cap(X,Z)^2\) are \(Z^2(aY+bZ)\), and passing through \(q\) fixes their ratio. Its residual curve is the plane cubic image of \(e\), whose degree is \(Ae=3\). It is rational, with a cusp at \(q\), as the exceptional-curve parametrization \([U^3:U^2x:f_3(U,x)]\) shows.

If tangent contact at \(P\) is at least three, \(\alpha=\beta=0\) and the quadric drops to rank three. The dimension correction remains valid, but this proof does not assert the same two-line presentation in that special case.

The inverse requested by the exercise has a clean intrinsic answer on the common smooth model: \[
\pi^*H=A+K_X-2E'.
\tag{III.11}
\] Indeed \(K_X=e\), so the right side is \[
(H+2E-3e)+e-2(E-e)=H.
\] Thus the complete system \(|A+K_X-2E'|\) contracts \(e\) and recovers the original quartic embedding. There is also an explicit ambient inverse. In the complete-image coordinates above, put \(s=c_0-\alpha a_0-\beta b_0\). The four quadrics \[
[g:h:l:t]=[a_0f_0:a_0s:b_0s:d_0s]
\tag{III.11a}
\] recover the original quartic coordinates on the common dense open set; this follows immediately from \(d_0f_0=c_0s\). Compose them with the quadratic inverse \([XY:XZ:YZ:Z^2:WZ]\) of the chosen projection, and the intervening linear change from the product basis to \((a_0,b_0,c_0,d_0,f_0)\). This gives four explicit degree-four forms defining the rational inverse from the septimic to \(S\). Their common zero set is the base locus of this chosen presentation; common factors can be cancelled. On the smooth common model the resolved inverse is exactly (III.11). No minimal-degree assertion is made for these quartic representatives. For a fully expanded prescription when \(\beta\ne0\), choose the global sections \(m_0=tu\), \(m_1=tv-\alpha hu-\beta lu+\mu tu\) with general \(\mu\), and complementary section \(r=hu^2=a_0\). Given \([X:Y:Z:W]\), form the quadrics \[
d=XY,\quad c=XZ,\quad s=Y(Z-\mu X),\quad f=Z(Z-\mu X),
\] \[
a=WZ+\lambda XY,\qquad b=(c-s-\alpha a)/\beta.
\] Then the quartic representatives are simply \([af:as:bs:ds]\). In this basis they share the factor \(Z-\mu X\). Cancelling it gives the cubic representatives \([aZ:aY:bY:XY^2]\), without asserting minimality. This illustrates why a chosen presentation degree must be distinguished from the rational map itself.

\subsection{The chapter's explicit limit}

The note on p.~89 expressly says that the preceding examples do not exhaust the singularities or fundamental curves. It asks the reader to examine chains of quadruple points, longer chains of triple points, and mixed clusters. This is not an unproved assertion of a complete classification. The modern branch blowup algorithm (III.5), together with proximity and the actual fiber cycle, is the appropriate extension. Franchetta's Notes I--II are cited on p.~89 as 1945; Calabri and Ferraro's bibliography (2002, reference 13) gives series VIII, volume 1 (1946), pp.~49--57 and 162--168.

\section[Curve e superficie biaggiunte]{Curve bicanoniche e superficie biaggiunte (pp.~89--92)}\label{commentary-III-11}
\BookPages{sec.III.11}{89}{Bicanonical curves and biadjoint surfaces}

For a degree-\(n\) projective surface, biadjoint forms have degree \(2n-8\), and forms representing \(2K_X+rH\) have degree \(2n-8+r\). The bicanonical space is \(H^0(2K_X)\), not the image of \(\operatorname{Sym}^2H^0(K_X)\). The latter can be zero while the former is nonzero, as the next section shows.

Along an ordinary double curve, a biadjoint vanishes to order two. Along an \(i\)-fold curve for \(i>2\), the intrinsic condition is twice the canonical vanishing on each separated sheet. It need not be represented by ambient order \(2i-2\): in the local ring of \(Y\), forms differing by a multiple of its equation agree. In transverse local coordinates, a useful expression is \[
g\in I^{\,2i-2}+(f),
\] where \(I\) is the ideal of the multiple curve. A representative can have ambient order \(i\), with the leading and subsequent jets chosen to agree with multiples of the equation of \(Y\). For a triple curve, a third-order numerator with the appropriate tangent-cone contact represents the same intrinsic condition as a fourth-order one.

The source proposes combining \(\psi\) with the defining equation \(f\) of \(Y\). This must be understood locally, or after multiplication by forms that equalize their degrees. When \(2n-8<n\), there is no nonzero global degree-\((n-8)\) multiplier available. Two homogeneous equations of unequal degree cannot be added literally. This concerns the representatives only; the intrinsic contact condition and the complete biadjoint system are not affected.

At an ordinary isolated \(s\)-fold point, the intrinsic numerator condition is \[
g\bmod f\in\mathfrak m^{\,2s-4}\mathcal O_Y.
\tag{III.12}
\] For \(s=3\), the ambient numerator has a double point. For \(s=4\), it has a quadruple point. For \(s\geq5\), it may have order \(s\) together with the extra contact making its class satisfy (III.12). Thus the source's general multiplicity-\(s\) phrase is to be read together with its explicit \(s=3\) exception. In particular, at a quintuple point, matching the tangent cone supplies the next necessary order. The local count, if the tangent cone is ordinary, can be checked from \[
\ell\frac{\mathbb{C}[[x,y,z]]}{(f,\mathfrak m^{2s-4})}
=\binom{2s-2}{3}-\binom{s-2}{3},
\] with the second binomial taken as zero when appropriate. This local refinement is obtained by subtracting the multiples of the degree-\(s\) initial equation; as elsewhere, it is a local condition count, not automatically a global loss.

\subsection{Canonical and bicanonical extension ideals}

For the tacnode \(z^2+f_4(x,y)=0\), the relevant weighted valuation has \(v(x)=v(y)=1\), \(v(z)=2\). A canonical numerator has valuation at least one, but a bicanonical numerator needs valuation at least two. Hence \[
J_1=(x,y,z),\qquad J_2=(x^2,xy,y^2,z).
\] The second ideal has colength three. It is larger than \(J_1^2\), which would impose the unnecessary vanishing of the linear \(z\)-term. This is exactly Enriques's condition: pass through the tacnode and have the prescribed tangent plane. His plane-section ``unloading'' is an elementary way to obtain the same result.

For the Noether point (III.8), \(v(x)=2,v(y)=1,v(z)=3\). The analogous ideals are \[
J_1=(x,y,z),\qquad J_2=(x,z,y^2),
\] of colength one and two respectively. The two bicanonical conditions are the first point and its prescribed infinitely near point. In a double-plane calculation, the formal cluster \((0,2)\) unloads to \((1,1)\). This verifies the stated bigenus loss of two for a \([3,3]\) branch point.

The degree-\(n-4\) plane adjoint named on p.~91 is an index slip: adding a line to the section of a degree-\(n-4\) surface gives degree \(n-3\).\footnote{The text has \(\varphi_{n-4}\), where \(\varphi_{n-3}\) is meant.}

\subsection{The complete footnote on pp.~91--92}

The long footnote runs over pp.~91--92.

The footnote correctly warns that a complete system downstairs need not pull back to a complete system upstairs. For a smooth double plane branched in degree \(2n\), (III.4) gives \[
P_2=h^0(\mathbb{P}^2,\mathcal O(2n-6))
+h^0(\mathbb{P}^2,\mathcal O(n-6)).
\tag{III.13}
\] The second summand first appears at \(n=6\). For example, a smooth branch curve of degree twelve gives \(28+1=29\) bicanonical sections, whereas pulling back only sextics gives 28. This follows directly from the cover algebra; the plane system itself is complete.

The quartic-branch illustration in the footnote concerns pullbacks of conics, not an effective bicanonical system of that rational double plane. Here \(L=\mathcal O(2)\), and \[
h^0(f^*\mathcal O(2))=h^0(\mathcal O(2))+h^0(\mathcal O)=6+1=7.
\] Thus the pulled-back conics form a projective five-dimensional subsystem of a complete projective six-dimensional system. The extra generator is the covering coordinate.

Finally, the footnote uses \(Y\) of degree \(2n\), yet labels its biadjoints \(\psi_{2n-8}\). They must have degree \(2(2n)-8=4n-8\). The printed multiplicity \(2n-2\) at the point at infinity can stay: it is compatible with the corrected degree and the necessary contact. For instance, an invariant representative can be written, in homogeneous coordinates with infinity equation \(w\), \[
w^{2n-2}h_{2n-6}(x,y,w),
\] of degree \(4n-8\). The anti-invariant summand, when present, has representatives of the form \[
z\,w^{3n-3}h_{n-6}(x,y,w).
\] Both degrees check. Multiples of the defining equation can change the ambient multiplicity while preserving the section on \(Y\).

For the ordinary oscnode \(z^2+f_6(x,y)=0\), the same weighted calculation extends to pluricanonical numerators: \(v(g)\ge2m\), with weights \((1,1,3)\). At \(m=2\), the excluded monomials are the ten monomials in \(x,y\) of degree at most three and the monomial \(z\), so the local bicanonical defect is eleven. The double-cover calculation agrees, giving \(3+2\cdot4=11\), the canonical Euler defect plus the bicanonical contribution of the canonical-square loss. This calculation is restricted to the ordinary weighted model; further infinitely near degenerations require their own valuations.

\section[Genere zero e bigenere positivo]{\texorpdfstring{Superficie di genere \(p_g=0\) e di bigenere \(P_2>0\) (pp.~92--96)}{Superficie di genere p\_g=0 e di bigenere P\_2\textgreater0 (pp.~92--96)}}\label{commentary-III-12}
\BookPages{sec.III.12}{92}{Surfaces of genus $p=0$ and bigenus $P>0$}

\subsection{The tetrahedral sextic}

Positive bigenus excludes rationality by birational invariance of plurigenera. The first example is the tetrahedral sextic already announced in Chapter II, Section 8; its complete numerical verification follows here. The displayed equation means \[
Y_6=\varphi(x_2x_3x_4,x_3x_4x_1,x_4x_1x_2,x_1x_2x_3)
+x_1x_2x_3x_4 f(x_1,x_2,x_3,x_4)=0,
\] where both \(f\) and \(\varphi\) are quadratic forms in their respective four arguments. The absence of commas in the last argument list is nineteenth-century notation, not a degree-ten term \(f(x_1x_2x_3x_4)\) in one variable. A general member has double curves along the six edges and the stated ordinary triple and pinch-point behavior.

The source's ``double system'' must be distinguished from the smallest span of products of the four cubics \(t_i=\prod_{j\ne i}x_j\) through the edges. The ten products \(t_it_j\), \(i\leq j\), are distinct monomials, with exponent patterns \((2,2,2,0)\) or \((2,2,1,1)\). The entire degree-six space satisfying the double-edge conditions has dimension fourteen: there are also the four monomials \(x_1x_2x_3x_4x_i^2\), with pattern \((3,1,1,1)\). Indeed an exponent vector \((a_1,\ldots,a_4)\) of sum six must have \(a_i+a_j\geq2\) for every pair corresponding to a coordinate edge ideal; these three patterns exhaust the possibilities. The displayed \(\varphi(t)+x_1x_2x_3x_4f(x)\) spans this full space: its two ten-dimensional summands have a six-dimensional intersection. This is the distinction between the prescribed double-edge system and the minimum product system. On a model resolving the entire base ideal, one must additionally track the tetrahedron vertices: each cubic vanishes to order two at a vertex, while the four extra sextics have order three at the corresponding vertex. One should therefore not identify this fourteen-dimensional ambient space with the product span or with a doubled resolved divisor class without specifying those vertex conditions.

No quadric vanishes on all six edges. Indeed a quadratic monomial involves at most two coordinates, so it restricts nontrivially to at least one coordinate edge unless its coefficient is zero. Thus \(p_g=0\). The only quartic vanishing doubly along all six edges is, up to scalar, the product of the four coordinates: the required pairwise exponent inequalities force every exponent to be one. Its divisor on the normalization is twice the conductor divisor. Consequently \[
2K_X\sim0,\qquad K_X\not\sim0,\qquad P_2=1.
\tag{III.14}
\] The normalization is a complex Enriques surface. Dolgachev (2016, Section 2, pp.~3--4, equation (1)) gives the conductor calculation and verifies \(p_g=q=0\) for this model. The genericity qualification is essential: special equations may acquire further singularities or split.

For the hyperplane class, \[
H^2=6,\quad K_XH=0,\quad p_a(H)=4.
\] Because \(q=0\), the characteristic series is complete. It has degree six and projective dimension two and is nonspecial. To see the last assertion directly, Kodaira vanishing gives \(h^0(H)=4\), and the restriction sequence gives \(h^0(H|_C)=3\). A canonical series on a genus-four curve has four sections, so \(H|_C\) is not canonical. Nevertheless, \[
2H|_C\sim2K_C,
\] because \(K_C=(K_X+H)|_C\) and \(2K_X=0\). Thus the example exhibits a nontrivial two-torsion difference between the characteristic and canonical line bundles.

The adjoint system is \(|H+K_X|\), again degree six and genus four. Its double equals \(|2H|\), and applying adjunction twice returns \(|H|\). The source's formulas involving \((2C)''\), \(2C'\), and \(C+C''\) are correct once prime placement is respected. Finally \(K_X^2=0\), so \(p^{(1)}=1\). None of this says that \(K_X\) itself is effective: \(p_g=0\) says the opposite.

\subsection{Castelnuovo's septimic}

The second model is a degree-seven surface with a triple line \(r\), a double conic \(\Gamma\) disjoint from \(r\), and three tacnodes \(A_i\), whose tangent planes \(\alpha_i\) contain \(r\). Enriques constructs a pencil from two reducible surfaces: a quartic double along \(\Gamma\), tangent to the prescribed planes at \(A_i\), multiplied by \(\alpha_1\alpha_2\alpha_3\); and the square of a cubic through \(r,\Gamma\), multiplied by a plane through \(r\). The assertion that a general member is irreducible uses general position and the absence of a forced common component. ``Take a pencil'' alone would not establish irreducibility for arbitrary choices, so this part is an existence sketch rather than a complete parameter-space verification.

A canonical cubic must contain \(\Gamma\) and be double along \(r\). Its restriction to the plane of \(\Gamma\) is forced to contain that plane; the residual quadric is two planes through \(r\). The three tacnodes require three distinct planes through \(r\), which two planes cannot supply. Hence \(p_g=0\).

The exhibited biadjoints are sextics \[
(\text{plane of }\Gamma)^2\alpha_1\alpha_2\alpha_3\beta,
\] where \(\beta\) varies among planes through \(r\). They cut a pencil of plane quartics. The two intersections with the double conic account for two nodes, so the quartics have genus \(3-2=1\). The pencil has square zero and no base points.

The completeness argument needs more than square zero: the general residual quartic is irreducible, so the induced morphism \(f:X\to\mathbb{P}^1\) has connected fibers. Its fiber divisor \(F\) is the exhibited bicanonical divisor. Therefore \[
H^0(X,\mathcal O_X(F))
=H^0(\mathbb{P}^1,f_*\mathcal O_X\otimes\mathcal O(1))
=H^0(\mathbb{P}^1,\mathcal O(1)),
\] and \(P_2=2\). This supplies the missing justification for the source's short completeness sentence. In this model the contact conditions along the triple line force the stronger ambient quadruple vanishing; the intrinsic criterion was not simply ambient fourth order in every situation.

Since \((2K_X)^2=0\) and \(p_a(2K_X)=1\), the source's identities \[
4p^{(1)}-4=0,\qquad 3p^{(1)}-2=1
\] both give \(p^{(1)}=1\). On its minimal model this is a properly elliptic surface, rather than an Enriques surface: \(P_2=2\) and an elliptic bicanonical pencil distinguish it from (III.14). This conclusion uses the actual bicanonical fibration.

\subsection{Godeaux and Campedelli: what the historical sentence establishes}

The source refers to the examples of Godeaux (1931) and Campedelli (1932), with respectively \(p_g=0,P_2=2\) and \(p_g=0,P_2=3\). These distinguish \(K_X^2=1\) and \(K_X^2=2\) general-type examples from the preceding \(K_X^2=0\) models. The broad preceding question asks also for a bicanonical system of dimension greater than one. Godeaux's \(P_2=2\) gives only a pencil; Campedelli's \(P_2=3\) supplies the net that meets that additional requirement. One should not turn the combined historical sentence into a claim that both examples have bicanonical projective dimension greater than one.

\subsection{An explicit verification of Campedelli's construction}

Choose nonzero \(a,b\) with \(a^2\ne b^2\), and put \[
q_1=x^2+y^2-a^2z^2,\quad
q_2=x^2+y^2-b^2z^2,\quad
q_3=x^2/a^2+y^2/b^2-z^2.
\] The first two conics are concentric circles in the affine real picture; the third ellipse touches them at the ends of perpendicular axes. Over \(\mathbb{C}\), their six pairwise contacts are \[
I=(1:i:0),\ J=(1:-i:0),\
P_\pm=(\pm a:0:1),\
Q_\pm=(0:\pm b:1).
\] They are distinct. A conic through \(I,J\) has equation \[
\lambda(x^2+y^2)+\ell xz+myz+cz^2=0.
\] The two \(P\)'s force \(\ell=0,c=-\lambda a^2\), and the two \(Q\)'s force \(m=0,c=-\lambda b^2\). Hence all coefficients vanish. There is no conic through the six points. This proves the canonical vanishing without a generic-position slogan.

The quartics having the six prescribed tangent contacts form exactly the vector space \[
\langle q_1q_2,\ q_1q_3,\ q_2q_3\rangle.
\tag{III.15}
\] To prove completeness, restrict any such quartic \(G\) to \(q_1\). Its eight intersections are the four contacts counted twice, precisely the divisor of \(q_2q_3|_{q_1}\). Subtract a scalar multiple of \(q_2q_3\); the remainder is \(q_1R\) for a conic \(R\). At the two contacts of \(q_2,q_3\), the residual conditions force \(R\) into their pencil. This gives (III.15). The three displayed forms are independent. Thus the twelve point-and-tangent conditions on the fifteen-dimensional quartic space are independent.

For a general \[
G=\alpha q_1q_2+\beta q_1q_3+\gamma q_2q_3,
\] the quartic is smooth and its curvature at each contact differs from those of the two conics there. Bertini applies away from the finite base scheme; nonvanishing of the relevant linear terms and distinct second-order terms are open conditions at the six base points. The branch curve \[
B=q_1q_2q_3G=0
\] has degree ten and exactly the six intended \([3,3]\) clusters under these generality assumptions.

Canonical plane numerators would be conics through all six first points. None exists, so \(p_g=0\). The smooth degree-ten double plane has \(\chi=7\); each \([3,3]\) cluster lowers it by one, giving \(\chi=1\), hence \(q=0\). Bicanonical invariant numerators are the quartics in (III.15), with the six \((1,1)\) clusters. The other summand in (III.4) has negative plane degree \(n-6=-1\) and no sections; after resolution it cannot acquire sections, since pushing down to the plane would give an effective divisor of negative degree. Therefore \[
P_2=3.
\tag{III.16}
\]

The source also interprets a virtual canonical double conic as having eight branch points, hence genus \(3\) by Riemann--Hurwitz. This is a virtual computation: no effective conic through the six contacts exists. The following intersection check proves the claimed linear genus without requiring such a conic. On the blown-up plane the quartic system has square \(16-12=4\), and its pullback has square eight. Thus \[
(2K_{\min})^2=8,\qquad K_{\min}^2=2,\qquad p^{(1)}=3.
\] The canonical-resolution calculation provides the same result: start with \(K_X^2=8\), lose two at the second blowup of each of the six clusters, reaching \(-4\), then contract the six disjoint rational \((-1)\)-curves above the first exceptional branch curves, reaching \(2\). These six contractions are needed for the result.

Enriques also proves completeness directly by restricting to the quartic branch component \(G\), of genus three. The residual series has degree four. If it were canonical, the twelve imposed cluster points would lie on a cubic. Such a cubic would meet each \(q_i\) at four prescribed tangencies, at least eight intersections, exceeding its Bézout number six unless it contained \(q_i\). Containing all three conics is impossible for a cubic. The degree-four series is therefore nonspecial and has two sections. There is only one bicanonical divisor containing the ramification curve over \(G\), namely its double. Restriction bounds the total space by \(1+2=3\), matching (III.15). This is a complete argument once the stated intersection interpretation of the cluster is made explicit.

The explicit base ideal also determines the bicanonical map. The ideal of the quartic net at each contact is locally \((u,v^2)\), so the two successive base-point blowups resolve it. It has no other base points and defines a degree-four map of the blown-up plane to \(\mathbb{P}^2\). After lifting to the double cover and contracting the six extraneous \((-1)\)-curves, the complete bicanonical map has degree eight onto \(\mathbb{P}^2\). This follows directly from the explicit base ideal and \((2K_X)^2=8\); it is not needed for Enriques's calculation of \(P_2\).

\section[Criteri d'equivalenza]{Criteri d'equivalenza (pp.~96--100)}\label{commentary-III-13}
\BookPages{sec.III.13}{96}{Criteria of equivalence}

\subsection{From adjoints to equivalent restrictions}

Enriques cites Severi's Il teorema d'Abel sulle superficie algebriche (1906, announced in 1905), Osservazioni varie di geometria sopra una superficie algebrica (1906), and Alcune relazioni di equivalenza (1911, abbreviated title in the source) as earlier approaches independent of adjoint surfaces. These are the references given in the book. The opening observation says that if \(L,M\) cut equivalent divisors on every general member of a sufficiently ample, nonruled system without proper fundamental curves, they are equivalent on the surface. To reduce to the special adjoint form, Enriques chooses a sufficiently high-degree adjoint containing \(L\), with residual curve \(D\), and compares \(L+D\) with \(M+D\). The existence of that adjoint is supplied in modern terms by Serre vanishing for the ideal of \(L\). Proper fundamental divisors remain a possible kernel of restriction; excluding them is necessary.

This is a statement about equivalent line bundles on curves, not equality of numerical degrees. Equal degrees alone are much weaker. Nor does the argument imply that restriction to one arbitrary ample curve is injective on all of \(\operatorname{Pic}(X)\): on \(\mathbb{P}^1\times\mathbb{P}^1\), for example, \(\mathcal O(1,-1)\) restricts trivially to a smooth \((1,1)\)-curve.

\subsection{First criterion: a pencil with a simple base point}

The source assumes a linear pencil of integral curves, no reducible members, and a simple base point \(O\) avoided by \(K_0,K_\infty\). If the restrictions of \(K_0,K_\infty\) are equivalent, a rational function on each member can be normalized to take value one at \(O\). Enriques correctly recognizes that the zero and pole divisors of the resulting function might acquire extra pencil members, and tries to exclude them by the normalization.

A rigorous modern proof can avoid delicate pointwise assertions about a rational function at an indeterminacy point. Resolve the pencil and work over the function field of its parameter line. The line bundle \(M=\mathcal O_X(K_0-K_\infty)\) is trivial on its generic fiber, so choose a rational section trivializing it there. Its divisor is vertical. Push down from the resolved pencil to \(X\): exceptional components disappear, and each remaining vertical prime is a pencil member, because all those members are integral. Consequently \[
K_0-K_\infty\sim sC.
\] The assumed equivalence on \(C\) gives \((K_0-K_\infty)C=0\). A simple base point makes \(C^2>0\), so \(s=0\). This proves the criterion. It also shows why the base-point hypothesis matters and why restrictions must count any intersections at base points rather than leaving them out.

The transition from fiberwise triviality to generic-fiber triviality uses algebraicity. On a proper flat family of integral curves, a degree-zero line bundle having a section on general fibers has a section on the generic fiber by semicontinuity and base change; a nonzero section of degree zero on an integral proper curve trivializes it. Merely choosing unrelated analytic functions on each complex fiber would not establish rational dependence.

\subsection{Second criterion: equivalence up to vertical divisors}

For a proper pencil \(f:X\to B\) with integral fibers, the same generic-fiber argument yields \[
K_0+\sum a_i C_i\sim K_\infty+\sum b_j C_j,
\tag{III.17}
\] where the sums are effective vertical divisors after separating positive and negative coefficients. This is the criterion on p.~97. If \(B\simeq\mathbb{P}^1\), all fibers are equivalent, so the difference is \(sC\). If the pencil has base points on the original model and those intersections are included, the degree calculation above forces \(s=0\).

The integral-fiber qualification is substantive. With reducible fibers, individual components occur in the vertical divisor; with multiple fibers, primitive components and their multiplicities must be retained. The loose phrase ``a sum of members'' should not erase that information.

\subsection{Trace normalization and extra poles}

The printed proof sets \[
f=\frac{\varphi}{\varphi_1+\cdots+\varphi_m},
\] using the intersection with an auxiliary curve \(L\). The denominator indeed removes the scalar ambiguity when its trace is nonzero. It can, however, vanish on fibers that meet neither \(L\cap K_0\) nor \(L\cap K_\infty\). Replacing \(f\) by \(1/f\) does not replace the trace of \(\varphi\) by the trace of \(1/\varphi\). So the extra pole group on p.~98 cannot be identified in this way.

An explicit counterexample is as follows. On \(X=\mathbb{P}^1_x\times\mathbb{P}^1_t\), take fibers \(C_t\), \(K_0=(x=0)\), \(K_\infty=(x=\infty)\), and \(\varphi=x\). Let \[
L:\quad x^2-tx+1=0.
\] This is an irreducible curve, the graph \(t=x+x^{-1}\), with two points over a general \(t\). Their \(\varphi\)-trace is \(t\). Therefore \(f=x/t\), and \[
\operatorname{div}(f)=K_0+C_\infty-K_\infty-C_0.
\tag{III.18}
\] Both \(L\cap K_0\) and \(L\cap K_\infty\) lie over \(t=\infty\), but the additional pole fiber is \(t=0\). It contains neither intersection. This differs from the printed description of \(\sum' C\). It does not contradict (III.17), since the actual correction is still vertical.

The trace need not even be nonzero: with \(L:x^2=t\), the two values are opposite and the trace vanishes identically. A generic auxiliary choice can often avoid this, but the proof must say why and must still handle the resulting trace-zero fibers. The generic-fiber divisor proof supplies both requirements without that identification.

\subsection{Third criterion: a complete family of index greater than one}

The index \(\nu\) is the number of members through a general point. Enriques states that if a one-dimensional family has index \(\nu>1\), all members are irreducible, and \(K_0,K_\infty\) restrict equivalently to them, then \(K_0\sim K_\infty\). He forms a second trace \[
\psi(P)=f_1(P)+\cdots+f_\nu(P)
\] over the curves through \(P\). He acknowledges possible cancellation of poles, but assumes that all poles are on \(K_\infty\). The first normalization does not establish this, since its denominators create other poles. Nor is \(\psi\not\equiv0\) established. The final nonnegative-degree calculation is valid only after these missing premises and the absence of curves orthogonal to the family have been supplied.

Completeness of the family is also essential. Let \(X=\operatorname{Bl}_p\mathbb{P}^2\), with exceptional curve \(E\). Choose a smooth conic in the dual plane, parametrizing a one-dimensional family of lines of index two, and remove the finitely many parameters whose lines pass through \(p\). Their strict transforms are all integral and disjoint from \(E\). Thus \(E\) restricts trivially to every member but is not linearly trivial. To make both compared divisors nonzero and effective, take \(K_0=D+E,K_\infty=D\). Restoring the omitted parameters in the flat closure introduces reducible members containing \(E\). This example shows precisely what an open-family reading of the printed statement would miss.

\subsection{A modern proof with the hypotheses made explicit}

The following modern proof makes the sufficient hypotheses explicit and replaces the incomplete trace argument. Let \(B\) be a smooth complete connected curve parametrizing a flat family of pairwise distinct integral curves \(C_t\subset X\). Let \(I\subset X\times B\) be its incidence surface, \(p:I\to B\), \(q:I\to X\), and assume \(q\) is generically finite of degree \(\nu>1\). Let \(M\) be a line bundle whose restriction to every fiber \(C_t\) is trivial. The same conclusion follows from generic triviality if its extension to all fibers is separately justified; including it in the hypothesis avoids that hidden step.

\begin{enumerate}
\item
  Proper flat base change gives \(p_*\mathcal O_I=\mathcal O_B\) universally. The see-saw lemma gives \(q^*M=p^*N\) for a line bundle \(N\) on \(B\) (Stacks Project, Lemma 37.33.2, Tag 0EX7).
\item
  Resolve \(I\) if necessary. On the resolved incidence surface a divisor pulled back from \(B\) has square zero. The projection formula for the generically finite map therefore gives \[
  \nu M^2=(q^*M)^2=(p^*N)^2=0.
  \] Also \(M C=0\), since its restriction has degree zero.
\item
  Two distinct family members pass through a general point because \(\nu>1\). They have positive local intersection there, so their common numerical class satisfies \(C^2>0\).
\item
  The class \(C\) is ample. Indeed, its intersection with any irreducible curve \(E\) is nonnegative, by taking a different member. If \(CE=0\), completeness makes the proper incidence projection \(q\) surjective onto \(X\). Some member must meet a general point of \(E\); positive local intersection then forces that member to equal \(E\). But its class is \(C\), giving \(CE=C^2>0\), a contradiction. Thus \(CE>0\) for every curve, and the Nakai--Moishezon criterion applies.
\item
  Hodge index, together with \(MC=0,M^2=0,C^2>0\), makes \(M\) numerically trivial. This is numerical, not yet linear, equivalence.
\item
  Since \(C-M\) is ample, Kodaira vanishing and Serre duality give \[
  H^1(X,M-C)^\vee=H^1(X,K_X+C-M)=0.
  \] In the restriction sequence \[
  0\to M(-C)\to M\to\mathcal O_C\to0,
  \] the constant section of \(\mathcal O_C\) therefore lifts to a nonzero global section of \(M\). Its divisor is effective and numerically trivial. An ample divisor has positive intersection with every nonzero effective divisor, so this divisor is zero. Hence \(M\simeq\mathcal O_X\).
\end{enumerate}

This proves the claimed linear equivalence under the displayed complete-family hypotheses. The modern inputs are the Stacks Project (n.d., Tag 0EX7); Brosnan (n.d., Theorems 2.1 and 3.15) for Nakai--Moishezon and Hodge index; and Lazarsfeld (1994, Vanishing Theorem 5.2) for Kodaira vanishing. None of these uses the trace calculation of p.~98.

\subsection{The continuous-family observations on p.~100}

A rationally parametrized family of divisors has constant line-bundle class. One modern proof maps the parameter \(\mathbb{P}^1\) to the appropriate component of the Picard variety. Translating to \(\operatorname{Pic}^0(X)\), an abelian variety, makes this map constant: invariant one-forms span its cotangent spaces, whereas \(\mathbb{P}^1\) has no nonzero holomorphic one-forms. Thus the divisors lie in one complete linear system. Enriques attributes the criterion to his 1895 work and refers to Enriques--Chisini for the curve analogue.

The next criterion, attributed to Severi, concerns a connected family \(D_t\) of divisors whose restrictions to one sufficiently general test curve are equivalent. Its modern justification is simpler once the test curve is ample. The differences \(M_t=\mathcal O_X(D_t-D_0)\) lie in \(\operatorname{Pic}^0(X)\), hence are numerically trivial. If \(M_t|_C\) is trivial, the Kodaira-and-restriction argument in step 6 above proves \(M_t\) trivial on \(X\). A complete integral family of test curves with index greater than one supplies ampleness by steps 3--4. This proves the continuous-family version with explicit hypotheses.

The source instead invokes Castelnuovo's enumerative criterion for a series of point groups and a continuity argument that a maximum double-point count persists. It does not write the formula or the conditions preventing specializations of the count. Accordingly it is a sketch relying on the cited curve theory. Baker (1936) revisits a related Severi lemma for point series. We have seen only the abstract, and it does not say whether the proof on the traces of a surface can be repaired in this way.

The final paragraph attributes to Torelli an inequality for the number of nodal curves in a one-dimensional series, involving the Zeuthen--Segre invariant, with maximum in the linear case. No inequality, normalization of multiplicities, or equality hypotheses are given in these pages. The bibliographic entry can be located as Torelli (1907), volume 42, pp.~86--99, but we have not consulted its text. It remains an assumed earlier result. We do not know which inequality is meant.

\Entry{comm}{8}\chapter[Il genere numerico]{Il genere numerico e il teorema di Riemann--Roch per le superficie}\label{enriques-iv}\ChapterEnglish{The arithmetic genus and the Riemann--Roch theorem for surfaces}

This chapter constructs the numerical genus from adjoint postulation, proves the surface Riemann--Roch inequality through restriction and subtraction, and then studies regularity, connectedness, and pluricanonical systems. Its twenty-one sections occupy pp.~101--165; p.~166 is blank. The central distinction is between a numerical identity and the geometric hypotheses that make a restriction complete or a system regular. With the notation fixed above,
\[
\begin{aligned}
r&=h^0(X,\mathcal O_X(D))-1\\
 &=p_a(X)+D^2-p_a(D)+1\\
 &\qquad-h^0(X,K_X-D)+h^1(X,\mathcal O_X(D)).
\end{aligned}
\]

Thus the speciality index is \(h^2(D)=h^0(K_X-D)\), while superabundance is \(h^1(D)\). The numerical inequality omits only the nonnegative superabundance term. The empty complete system has dimension \(-1\). Assigned proper and infinitely near base points are incorporated on their resolved smooth model before squares and genera are calculated. The source's ``normal singularities'' remain ordinary projection singularities; its projective ``normality'' means completeness of the hyperplane series. Its ``more ample'' order relation is not automatically positivity in the modern sense.

Enriques supplies complete dimension calculations alongside sketches and imported results. The commentary separates those statuses from the truth of the modern statements. In particular, his explicit working hypothesis for nonreduced connected curves at p.~155 is repaired by the constant-functions theorem for numerically 1-connected divisors (Ramanujam, 1972, Lemma 3; Reid, 1996, Lemma 3.11). The subsequent bicanonical discussion requires the pure, minimal-model interpretation of the canonical system. None of these repairs is retrospectively attributed to the original argument.

\section[Introduzione]{Introduzione (pp.~101--102)}\label{enriques-iv-1}
\BookPages{sec.IV.1}{101}{Introduction}

Enriques starts from results already established in Enriques--Chisini, Book V, volume III: complete linear series on a curve, the birational invariance of the canonical series, completeness of plane adjoints, and curve Riemann--Roch. The opening section imports these foundational theorems rather than proving them. It explains why their method suggests a surface analogue.

Let \(C_0\subset\mathbb P^2\) be an integral plane curve of degree \(m\) with only ordinary nodes, let \(\nu:C\to C_0\) be its normalization, and let \(g=g(C)\). If \(Z\) is the node scheme, its length is
\[
 d=\frac{(m-1)(m-2)}2-g.
\]

Each node has normalization delta-invariant one. With \(H=\nu^*\mathcal O_{C_0}(1)\) and \(G\) the sum of the two branches over every node, adjunction gives
\[
 K_C\sim(m-3)H-G.
\]

Thus degree-\(m-3+s\) plane adjoints, after the conductor contribution is removed, cut \(|K_C+sH|\). ``Complete'' concerns the resulting series on the normalization; it does not mean that arbitrary ambient forms have no kernel. For large \(s\), curve Riemann--Roch and \(H^1(K_C+sH)=0\) give
\[
 \deg(K_C+sH)=2g-2+sm,
 \qquad \dim|K_C+sH|=g-2+sm.
\]

The argument in the introductory paragraph then imposes independent points on a nonspecial complete series. Independence is essential: a special configuration can impose fewer conditions, and that is precisely what the later surface argument is designed to measure. At \(s=0\), the complete series is canonical, of dimension \(g-1\). The nodes impose independent conditions on forms of degree \(m-3\). When \(g=0\), this says the adjoint space is zero-dimensional as a vector space and the projective system is empty; it is not an exception to the formula.

For any divisor \(D\) of degree \(n\), the ``index of speciality'' is the \textbf{vector} dimension
\[
 i(D)=h^0(K_C-D)=h^1(D),
\]
and the precise theorem is
\[
 \dim|D|=n-g+i(D).
\]

This resolves the otherwise easy confusion between ``number of independent canonical groups'' and projective dimension. Vakil's (2002, p.~1) \emph{Complex algebraic surfaces, Class 5} gives a concise modern statement of curve Riemann--Roch, Serre duality, and adjunction on its first page. With the cited curve theory and the ordinary-node model, the argument of §1 is complete.

\section[Formule di postulazione]{Condizioni imposte ad una superficie dal passaggio per una curva: formule di postulazione (pp.~102--106)}\label{enriques-iv-2}
\BookPages{sec.IV.2}{102}{The conditions imposed on a surface by passing through a curve: postulation formulas}

\subsection{The invariant being counted}

For \(C\subset\mathbb P^3\), the number of independent conditions imposed by containing \(C\) is
\[
 \operatorname{post}_C(N)
 =\operatorname{rank}\bigl[H^0(\mathbb P^3,\mathcal O(N))
 \longrightarrow H^0(C,\mathcal O_C(N))\bigr].
\]

For a smooth degree-\(m\), genus-\(g\) curve, let \(e_N\) be the cokernel dimension of this restriction. Riemann--Roch gives the exact diagnostic identity
\[
 \operatorname{post}_C(N)=mN+1-g+h^1(C,\mathcal O_C(N))-e_N.
\]

Speciality and incompleteness have opposite signs. Enriques correctly distinguishes them. Once \(mN>2g-2\), speciality vanishes and the postulation is at most \(mN+1-g\). Equivalently,
\[
 h^0(\mathcal I_C(N))\geq\binom{N+3}{3}-mN+g-1.
\]

The sentence on p.~103 calling \(C\) a degree-\(n\) curve is printed that way; the curve degree should be \(m\), while \(n\) there denotes the degree of the containing surfaces.

\subsection{\texorpdfstring{Why \(N\geq m-2\) suffices}{Why N\textbackslash geq m-2 suffices}}

The argument is attributed to Castelnuovo's 1893 paper \emph{Sui multipli di una serie lineare di gruppi di punti appartenente ad una curva algebrica}, reprinted at the cited place in \emph{Memorie scelte}. Its structure is a genuine proof, not merely an invocation of ``general position.'' Work over characteristic zero and take a generic projection of the smooth nondegenerate spatial curve to a plane. The projection has
\[
 d=\binom{m-1}{2}-g
\]
ordinary nodes, whose inverse images give a divisor \(G\) of degree \(2d\) on \(C\). Cones over plane adjoints of degree \(N\geq m-2\) give the complete residual series
\[
 |NH-G|=|K_C+(N-m+3)H|.
\]

This is nonspecial because \(N-m+3\geq1\). It remains to show that the \(2d\) points of \(G\) impose independent conditions on spatial forms of degree \(N\). For \(N=m-2\), fix one selected branch point \(P\). By the independence of the \(d\) plane nodes for adjoints of degree \(m-3\), choose a cone of degree \(m-3\) containing the \(d-1\) other secant lines but not the secant containing \(P\). Multiply its equation by that of a plane passing through the other endpoint of this secant but avoiding \(P\). The product vanishes at every point of \(G\) except \(P\). Repeating for each point gives a basis of separators. For larger \(N\), multiply by a form avoiding all of \(G\).

The restriction series therefore contains the complete residual series and acquires exactly \(2d\) independent values along \(G\). It is all of \(H^0(C,NH)\). Consequently
\[
 \operatorname{post}_C(N)=mN-g+1\qquad(N\geq m-2).
\]

This proof assumes the generic nodal-projection theorem and plane-adjoint completeness, already part of the cited curve theory. These are prerequisites of the section.

\subsection{Nodes, noncoplanar triple points, and component genera}

For singular curves the geometric genus of the normalization is insufficient by itself. Enriques's coefficient \(2t\) is correct because his triple points have three \textbf{noncoplanar} branches. Their completed local ring is modeled by
\[
 k[[x,y,z]]/(xy,xz,yz).
\]

Its normalization is the direct sum of three branch rings. The local functions are triples with one common constant, so the normalization quotient has length two. An ordinary plane triple point, by contrast, has delta-invariant three. So the plane value does not apply here, and the printed formula is right.

A containing surface must vanish to order at least two at such a triple point: a nonzero linear term cannot vanish on three independent tangent directions. This entails four ambient jet conditions. On the three normalization branches, the forced double-point vanishing removes six intersection conditions. Hence one triple point changes the smooth residual count by \(4-6=-2\). At an ordinary node, the corresponding change is \(1-2=-1\). For an irreducible curve of degree \(m\), normalization genus \(g\), \(t\) such triple points, and \(\tau\) nodes, the eventual result is
\[
 \operatorname{post}_C(N)=mN-2t-\tau-g+1.
\]

Enriques first explains this through residual intersections, then treats several components. The clean modern proof packages all cases into
\[
 0\longrightarrow\mathcal O_C\longrightarrow
 \nu_*\mathcal O_{\widetilde C}\longrightarrow Q\longrightarrow0,
 \qquad\ell(Q)=2t+\tau.
\]

If \(\widetilde C=\coprod_{i=1}^h C_i\), define
\[
 \rho=\sum_{i=1}^h g(C_i)-h+1.
\]

Then \(\chi(\mathcal O_{\widetilde C}(N))=mN+1-\rho\), and
\[
 \chi(\mathcal O_C(N))=mN+1-\rho-2t-\tau.
\]

Serre vanishing makes this the actual restriction rank for \(N\gg0\). Thus the final formula includes all configurations where the stated singularities are ordinary and no other singularities intervene:
\[
 p_a(C)=\rho+2t+\tau,
 \qquad\operatorname{post}_C(N)=mN-2t-\tau-\rho+1.
\]

The integer \(\rho\) is the arithmetic genus of the \textbf{disjoint normalization}, not the sum of its component genera and not the arithmetic genus of the singular curve. It may be negative. This point is what makes the component calculation on pp.~105--106 coherent. The source's repeated minus sign in the broken display \(x=mn-6t-2\tau\) is again a continuation convention.

\section[Dimensione dei sistemi aggiunti]{Dimensione dei sistemi di superficie aggiunte ad una data (pp.~107--110)}\label{enriques-iv-3}
\BookPages{sec.IV.3}{107}{The dimension of the systems of surfaces adjoint to a given one}

Let \(Y\subset\mathbb P^3\) be a degree-\(n\) projected surface with ordinary singularities, and let its double curve \(\Gamma\) have degree \(d\), normalization-disjoint genus \(\rho\), \(t\) noncoplanar triple points, and \(\tau\) ordinary nodes. The eventual vector dimension of degree-\(m\) adjoint forms is
\[
 N_m=\binom{m+3}{3}-dm+2t+\tau+\rho-1.
\]

Its finite difference is
\[
 N_m-N_{m-1}=\binom{m+2}{2}-d.
\]

Here ``normal singularities'' is the classical term for the prescribed ordinary projection singularities; it does not mean that \(Y\) is normal in the modern scheme-theoretic sense. A surface with a double curve is nonnormal.

The displayed index \(m-1\) on p.~107 is the correct one.\footnote{The sentence before the display has \(N_m-N_{w-1}\), with \(w\) for \(m\).} The right side is the vector dimension of the plane adjoints to a general plane section, whenever the \(d\) nodes impose independent conditions. Their \textbf{projective} dimension is \(m(m+3)/2-d\), one less. Enriques keeps those two counts consistent.

The argument descends from high degrees: the kernel of restriction to a plane consists of adjoints divisible by that plane's equation. If the restriction image loses \(\delta\) dimensions, the previous-degree adjoint space gains \(\delta\) relative to the virtual polynomial. Independence of planar nodes in degree at least \(n-3\) lets this continue down to ambient adjoint degree \(n-4\). It gives actual count at least virtual count, and therefore \(p_g\geq p_a\). Below that degree the planar independence guarantee ends. The sentence saying the degree-\(n-4\) plane system \emph{is} superabundant is too categorical; it may be superabundant, and that weaker statement is all the proof needs. A smooth plane curve has no node conditions at all, so cannot exhibit their superabundance.

\subsection{\texorpdfstring{Why the virtual value is \(\chi(\mathcal O_X)-1\), not a convention without content}{Why the virtual value is \textbackslash chi(\textbackslash mathcal O\_X)-1, not a convention without content}}

Let \(\nu:X\to Y\) be the smooth normalization of the ordinary projected model, and write \(H=\nu^*\mathcal O_Y(1)\). Finite duality identifies the conductor ideal on \(Y\) with
\[
 \mathcal{H}om_Y(\nu_*\mathcal O_X,\mathcal O_Y)
 \simeq\nu_*\omega_X\otimes\omega_Y^{-1}.
\]

Since \(\omega_Y\simeq\mathcal O_Y(n-4)\), its preimage in \(\mathcal O_{\mathbb P^3}\) gives the exact sequence
\[
 0\longrightarrow\mathcal O_{\mathbb P^3}(m-n)
 \longrightarrow\mathcal I_\Gamma(m)
 \longrightarrow\nu_*\omega_X(m-n+4)
 \longrightarrow0. \tag{IV.3.1}
\]

For ordinary double curves, including the standard triple/pinch-point local models, this is the classical adjoint ideal. For an arbitrary singular model one must use the actual canonical/resolution adjoint ideal, not assume that vanishing on the reduced singular set alone suffices.

Taking Euler characteristics in (IV.3.1) at \(m=n-4\) gives
\[
 N_{n-4}=\chi(\omega_X)+\chi(\mathcal O_{\mathbb P^3}(-4))
 =\chi(\mathcal O_X)-1=p_a(X).
\]

The contribution \(\chi(\mathcal O_{\mathbb P^3}(-4))=-1\) is essential. The actual canonical forms have dimension \(p_g\), and their excess over \(N_{n-4}\) is precisely \(q\). This modern derivation verifies the intended invariant, while also explaining why the arithmetic genus of the singular hypersurface \(Y\), computed directly from its degree, is generally \textbf{not} Enriques's birational numerical genus.

Substituting into the postulation polynomial gives the printed expression
\[
 p_a=\binom{n-1}{3}-(n-4)d+2t+\tau+\rho-1.
\]

For \(m=n-4+s\), the adjoint divisor is \(K_X+sH\). Let \(\pi=p_a(H)\) and \(\pi_s=p_a(sH)\). Adjunction gives
\[
 \pi_s=1+s(\pi-1)+\frac{s(s-1)}2n,
 \qquad\pi=\binom{n-1}{2}-d.
\]

The dimension of the induced system is obtained by subtracting the scalar dimension and the kernel of restriction to \(Y\): for \(s\gg0\),
\[
 \dim|K_X+sH|=N_{n-4+s}-1-h^0(\mathbb P^3,\mathcal O(s-4))
 =p_a+\pi_s-1.
\]

For \(s=1,2,3\), the kernel is zero. The polynomial \(\binom{s-1}{3}\) does not extend to \(s=0\), where its value \(-1\) is not the dimension of a vector space. At that endpoint, (IV.3.1) and the actual canonical space must be used. On p.~109 the middle binomial identity has a printed minus in front of \(s(s-1)n/2\); it must be plus. The preceding genus formula, the succeeding binomial expression, and direct expansion all agree on the correction.

The conductor calculation also indicates a further comparison: for explicitly chosen nonordinary singularities, one can track the extra conductor or local geometric-genus contributions to the postulation polynomial. The formulas proved here apply to the stated ordinary class; such an extension is a proposed calculation, not an established generalization.

\section[Il genere numerico]{Il genere numerico (pp.~110--114)}\label{enriques-iv-4}
\BookPages{sec.IV.4}{110}{The arithmetic genus}

\subsection{A single exact sequence organizes the whole section}

For a smooth connected effective divisor \(C\subset X\), adjunction gives
\[
 0\longrightarrow\omega_X\longrightarrow\omega_X(C)
 \longrightarrow\omega_C\longrightarrow0. \tag{IV.4.1}
\]

Let \(\delta(C)\) denote the cokernel dimension of the induced map
\[
H^0(\omega_X(C))\to H^0(\omega_C).
\]

Then
\[
 \dim|K_X+C|=p_g+g(C)-1-\delta(C). \tag{IV.4.2}
\]

This includes empty systems without changing conventions. Over a fixed nonzero projective canonical section, the adjoints restricting to it have an affine fibre of dimension \(p_g\), whose projective closure has the same dimension; the kernel itself is \(\mathbb P H^0(K_X)\), dimension \(p_g-1\). This clarifies the source's elementary counting language.

Because \(C\) is connected, \(H^1(K_C)\to H^2(K_X)\) is an isomorphism: its dual is \(H^0(\mathcal O_X)\to H^0(\mathcal O_C)\), the isomorphism on constants. Also \(H^2(K_X+C)=H^0(-C)^*=0\). Therefore the long exact sequence yields
\[
 \delta(C)=q-h^1(K_X+C),\qquad 0\leq\delta(C)\leq q, \tag{IV.4.3}
\]
and hence
\[
 \dim|K_X+C|=p_a+g(C)-1+h^1(K_X+C). \tag{IV.4.4}
\]

Equivalently, by dualizing the relevant restriction sequence,
\[
 \delta(C)=\operatorname{rank}\bigl[H^1(X,\mathcal O_X)
 \longrightarrow H^1(C,\mathcal O_C)\bigr].
\]

The deficiency is thus a rank. Completeness is exactly \(\delta(C)=0\).

\subsection{The comparison argument is valid under its stated hypotheses}

Enriques compares \(C\) with \(C+L\). He assumes moving irreducible systems and an irreducible sum; two pencils must be distinct, so that the relevant intersection \(i=C\cdot L\) is positive. For a smooth \(L\), the restriction
\[
 (K_X+C+L)|_L=K_L+C|_L
\]
has degree \(2g(L)-2+i\), hence is nonspecial and has projective dimension \(g(L)+i-2\). The genus addition formula is
\[
 p_a(C+L)=p_a(C)+p_a(L)+C\cdot L-1.
\]

Subtracting the two instances of (IV.4.2), or using the long exact sequence of restriction to \(L\), gives
\[
 \delta(C)\leq\delta(C+L).
\]

In fact the codimension of the restriction of \(|K_X+C+L|\) inside the complete series on \(L\) is \(\delta(C+L)-\delta(C)\). Thus equality of the deficiencies is equivalent to completeness of this restriction. Both statements are proved in the text. For a reducible added divisor, the source carefully asks that its components not be fundamental for the original system and that successive additions retain irreducibility; that positivity is needed for the nonspeciality used in the calculation.

The discussion of base points is most cleanly expressed on a common blowup. If \(\sigma:\widetilde X\to X\) blows up one point of multiplicity \(i\) on \(C\), then
\[
 K_{\widetilde X}=\sigma^*K_X+E,
 \qquad\widetilde C=\sigma^*C-iE,
 \qquad K_{\widetilde X}+\widetilde C
 =\sigma^*(K_X+C)-(i-1)E.
\]

The corresponding adjoint condition has length \(i(i-1)/2\), the number of monomials in two variables of total degree below \(i-1\). For a sufficiently positive system the jets are independent. The source's infinitesimal exceptional curve is the geometric form of this calculation.

For \(L_s=sH\), the large-degree formula of §3 and (IV.4.2) imply \(\delta(L_s)=p_g-p_a=q\). Given a fixed moving \(C\), the difference \(sH-C\) is very ample for \(s\gg0\); comparison then yields \(\delta(C)\leq q\). The p.~112 opening sentence inadvertently calls the adjoint system itself \(|L_s|\), whereas the following formulas require \(L_s=sH\) and \(L'_s=K_X+sH\). This is a slip of notation.

The maximum-deficiency characterization implies birational invariance of \(p_a\), once canonical forms and moving systems are transferred to smooth models. Modernly, blowing up a smooth point preserves \(H^i(\mathcal O_X)\); birational maps of smooth surfaces factor into such modifications. Thus \(p_g,q,p_a\) are birational invariants. The source defines regularity as \(p_a=p_g\), i.e.~\(q=0\).

There is no contradiction between these preliminary inequalities and the later stronger regularity criterion. In characteristic zero, if \(|C|\) is a moving irreducible system of dimension at least two, resolve its base points. The resulting free class is nef and big: its morphism has two-dimensional image, since a free system composed with a curve would have a general member that is a sum of fibres unless it were a pencil. Ramanujam's vanishing theorem then gives \(H^1(K_X+C)=0\), hence \(\delta(C)=q\). The nef-and-big proof does not address square-zero pencils; moving linear pencils require a separate fibration argument. Isolated or nonmoving divisors can have \(\delta(C)<q\). No strict-deficiency example among complete moving irreducible linear pencils is being claimed. Enriques's earlier estimate is weaker, and it remains valid.

\subsection{The numerical formulas at the end of §4}

Let \(n=C^2\), \(\pi=p_a(C)\), \(C'=K_X+C\), and \(p^{(1)}=K_X^2+1\) on the chosen smooth model. Then \(K_X C=2\pi-2-n\), so
\[
 \begin{aligned}
 \pi'&=p_a(C')=3\pi-3-n+p^{(1)},\\
 n'&=(C')^2=4\pi-5-n+p^{(1)},\\
 \pi-1&=n'-\pi'+1.
 \end{aligned}
\]

In the second formula on p.~113 the last \(n\) seems to carry a prime; the intersection calculation requires \(n\) without a prime. The parameter \(p^{(1)}\) is called ``relative'' for good reason: \(K_X^2\) decreases by one under blowup. It is not a birational invariant unless an appropriate minimal-model convention is introduced.

Equation (IV.4.4) gives
\[
 \dim|C'|\geq p_a+\pi-1=p_a+n'-\pi'+1.
\]

Relabelling an adjoint divisor yields the numerical Riemann--Roch inequality printed on p.~114. In full modern form,
\[
 h^0(D)-1=p_a+\frac{D(D-K_X)}2+h^1(D)-h^2(D).
\]

For an adjoint to a nonzero effective divisor, \(h^2(D)=0\); its excess over the numerical value is \(h^1(D)\geq0\). This is the modern content of the regular/superabundant distinction made here. The present section does not yet state the full theorem for all divisors; that is developed later in the chapter.

\section[Complementi]{Complementi (pp.~114--117)}\label{enriques-iv-5}
\BookPages{sec.IV.5}{114}{Supplements}

\subsection{A direct proof of the multiple-curve formula}

Let \(C\subset\mathbb P^3\) be smooth of degree \(m\) and genus \(g\), with ideal \(\mathcal I\). The \(s\)-fold thickening used here is defined by \(\mathcal I^s\). Since \(C\) is a regular embedding of codimension two, \[
 \mathcal I^j/\mathcal I^{j+1}\simeq\operatorname{Sym}^j N_{C/\mathbb P^3}^{\vee}.
\] The normal bundle has rank two and degree \(4m+2g-2\), by adjunction. Its \(j\)th symmetric conormal power has rank \(j+1\) and degree \[
 -\frac{j(j+1)}2(4m+2g-2).
\] Riemann--Roch for vector bundles on a curve therefore gives \[
 \chi\!\left(\operatorname{Sym}^jN^\vee\otimes\mathcal O_C(N)\right)
 =(j+1)(Nm+1-g)-\frac{j(j+1)}2(4m+2g-2).
\] Summing from \(j=0\) to \(s-1\), using \[
 \sum(j+1)=\frac{s(s+1)}2,\qquad
 \sum j(j+1)=\frac{s(s-1)(s+1)}3,
\] produces exactly \[
 \operatorname{post}_{sC}(N)
 =\frac{s(s+1)}6
 \left[(3N-4s+4)m-(2s+1)(g-1)\right]
 \qquad(N\gg0).
\] Thus the displayed Noether--Campedelli formula is correct. The source credits Noether and cites Campedelli's 1931 article; it does not provide this derivation. The footnote saying that singular points of \(C\) require modification is substantive: the conormal filtration need not remain a rank-two vector-bundle calculation, and no correction depending only on degree and normalization genus is supplied. For an isolated assigned \(s\)-fold point in \(\mathbb P^3\), the independent conditions number \[
 \ell\bigl(k[x,y,z]/(x,y,z)^s\bigr)=\binom{s+2}{3}.
\]

\subsection{The indices on pp.~115--116 and the telescoping invariant}

Set \(H\) equal to a plane section. On p.~115, degree-\(n-3+s\) adjoints correspond to \[
 K_X+(s+1)H,
\] not to \(K_X+sH\). Since the same paragraph defines \(\pi_s=p_a(sH)\), the printed dimension \(p_a+\pi_s-1\) has to be \(p_a+\pi_{s+1}-1\). The restriction degree \(2\pi-2+sn\) printed immediately afterward is correct, because the restriction to \(H\) is \(K_H+sH_H\).

The eventual finite difference in the number of adjoint forms is \[
 \binom{n+s-1}{2}-d
 =\pi+sn+\frac{s(s-3)}2.
\] This validates the ``arithmetic progression of third order'': it is an eventual cubic Hilbert polynomial whose first difference is this quadratic. Its extrapolated values are virtual counts. The footnote's extension to arbitrary fixed schemes of points and curves is the Hilbert-polynomial theorem; it does not require those base schemes to arise as the singularities of a surface.

Let \(\delta_s\) denote the failure of restriction \[
 H^0(K_X+(s+1)H)\longrightarrow H^0(K_H+sH_H)
\] to be surjective, for \(s\geq0\). The source fixes a threshold \(h\) beyond which all deficiencies vanish. The descent gives \[
 q=\delta_0+\delta_1+\cdots+\delta_{h-1}.
 \tag{IV.5.1}
\] For \(s\geq1\), the curve bundle \(K_H+sH_H\) is nonspecial. The long exact sequence gives \[
 \delta_s=h^1(K_X+sH)-h^1(K_X+(s+1)H).
\] At \(s=0\), the trace isomorphism used in §4 gives \[
 \delta_0=q-h^1(K_X+H).
\] These formulas telescope to (IV.5.1). They explain exactly why the canonical endpoint differs from an ordinary positive-twist step.

The first displayed descending dimension on p.~116 must use \(\pi_{h-1}\), not \(\pi_{h-2}\). The next must use \(\pi_{h-2}\), not \(\pi_{h-3}\), and must include the missing constant \(-1\). When a descent reaches \(K_X\) itself, one uses the separately printed formula \(p_g-1\), rather than forcing the positive-twist notation beyond its range. The sum in the last formula of the text begins at \(s=1\), where \(s=0\) is needed.

Under the smooth finite-normalization hypothesis and in characteristic zero, \(H\) is ample. Kodaira vanishing gives \(H^1(K_X+sH)=0\) for every \(s\geq1\). Consequently all \(\delta_s\) with \(s\geq1\) vanish and \(\delta_0=q\). Enriques is working toward that stronger picture through classical geometric arguments. His provisional sequence of possible defects is a valid formal estimate, not evidence of actually existing higher defects under these positivity assumptions. If one changes to an arbitrary resolution with exceptional curves, positivity must be checked anew.

\subsection{The multiplication lemma and its special boundary case}

Let \(M,L\) be line bundles on a smooth curve. Suppose \(V\subset H^0(L)\) is a pencil without base points. The exact sequence \[
 0\longrightarrow L^{-1}\longrightarrow V\otimes\mathcal O_C
 \longrightarrow L\longrightarrow0
\] tensored with \(M\) shows that \[
 H^1(M-L)=0
 \quad\Longrightarrow\quad
 V\otimes H^0(M)\twoheadrightarrow H^0(M+L).
 \tag{IV.5.2}
\] This is the modern basepoint-free pencil trick. Enriques's argument with two disjoint divisors is the same proof in projective dimensions. If \(\deg M=m\), \(\deg L=n\), and \(M,M-L\) are nonspecial, the two copies of \(H^0(M)\) meet in \(H^0(M-L)\); their vector-space span has dimension \(m+n-g+1\). The source's ``minimum sum'' means this linear span of products, not the set of pairwise sums of divisors alone. A modern explicit reference is Voight and Zureick-Brown, \emph{The canonical ring of a stacky curve}, §2.4, Lemma 2.4.1.

For \(M=K_C+sL\) with \(s>1\), the residual \(M-L\) has positive twist and (IV.5.2) applies. At \(s=1\), \(M-L=K_C\) has \(h^1=1\). The two-pencil-section image is therefore one dimension short. Its projective dimension is \[
 2(g+n-1)-g-1=g+2n-3,
\] while the complete target \(|K_C+2L|\) has dimension \(g+2n-2\). Page 117 has \(g+n-3\) and \(g+n-2\): each occurrence is missing a second \(n\) contribution.

For the plane-line series, a pencil corresponds to lines through a point \(P\) off the curve. The deficient plane adjoints are precisely those through \(P\). Two generic distinct centres give distinct evaluation hyperplanes, whose span is the entire adjoint space. This repairs the boundary case without pretending that \(H^1(K_C)\) vanishes. The argument does not yet prove the \(s=0\) assertion; §6 deals with that case.

\section[Condizioni di regolarità]{Nota sulle condizioni di regolarità di una superficie (pp.~117--120)}\label{enriques-iv-6}
\BookPages{sec.IV.6}{117}{Note on the conditions for a surface to be regular}

For a smooth surface and a smooth ample hyperplane section \(C\), the decisive exact sequence is (IV.4.1). Kodaira vanishing gives \(H^1(K_X+C)=0\), and hence \[
 \operatorname{coker}\!\left[H^0(K_X+C)\to H^0(K_C)\right]
 \simeq H^1(K_X),\qquad
 \dim\operatorname{coker}=q.
 \tag{IV.6.1}
\] Therefore the adjoints restrict to the \textbf{complete canonical series if and only if \(q=0\)}. In that case \[
 \dim|K_X+C|=p_g+g(C)-1.
\] Kodaira's 1952 paper supplies the later vanishing machinery; this is a modern proof, not a claim that he was the first person to repair the precise 1897 argument reproduced here.

Enriques explicitly calls the ensuing classical demonstration a ``rapid sketch,'' and cites Castelnuovo's \emph{Alcune proprietà fondamentali dei sistemi lineari di curve tracciati sopra una superficie algebrica} (1897). Its first lemma is sound. A divisor \(G\) of degree \(m\) moving in a \(g_m^h\) imposes \(m-h\) canonical conditions, by Riemann--Roch. Under canonical completeness those are the same fixed linear conditions on the global adjoints. Therefore their rank is independent of the smooth plane section through the fixed axis. ``Every plane'' must be read within the smooth/generic-section framework or reformulated using dualizing sheaves at singular members.

The longer construction on pp.~118--119 seeks an adjoint of degree \(n-2\) by sweeping plane adjoints through a pencil of planes. In each plane it imposes: the canonical group cut by \(C'\), \(s-1\) selected axis intersections, and a tangent-plane condition at one selected point. The text asserts a unique curve after these conditions; the swept surface initially has degree \(n-2+h\) and contains the axis with multiplicity \(h\). A tangent-plane argument at one further intersection point is used to force \(h=0\) via the preceding special-series lemma. Varying the data is then said to produce \(s+1\) dimensions of adjoints and \(s\) dimensions of characteristic series.

This is the outline of a geometric proof. It does not give the full incidence calculation: independence of the chosen point and tangency conditions, algebraicity of the swept family, control of its degree and fixed components, the limiting tangent-plane argument, and the final dimension variation are compressed. Formula (IV.6.1) proves the desired criterion without those auxiliary choices.

Once \(q=0\), characteristic completeness follows directly from \[
 0\longrightarrow\mathcal O_X\longrightarrow\mathcal O_X(C)
 \longrightarrow\mathcal O_C(C)\longrightarrow0.
\] The cokernel of restriction injects into \(H^1(\mathcal O_X)=0\). This proof works for every effective Cartier divisor for which the characteristic-series interpretation is appropriate, and does not need Kodaira vanishing in this direction.

\subsection{The curve multiplication result used at the end}

The additional curve theorem on p.~120 says: if \(L\) is a complete basepoint-free linear series on a positive-genus smooth curve and its map is birational onto its image, then \[
 H^0(K_C)\otimes H^0(L)\twoheadrightarrow H^0(K_C+L).
 \tag{IV.6.2}
\] The phrase ``not composed with an involution'' is the birationality hypothesis. It is needed: let \(A\) be the hyperelliptic pencil on a curve of genus \(g\geq2\) and put \(L=2A\). Then \(h^0(L)=3\), while the canonical products have dimension \(g+2\) and \(h^0(K_C+2A)=g+3\). The deficiency is one. This does not describe arbitrarily high multiples, which eventually become very ample.

The source gives a dimension argument using a product-series lemma from Castelnuovo (1893). If \(G\in|L|\) is general, of degree \(n\), and \(h^0(L)=s+1\), the two evaluated spaces have dimensions \(s\) and \(n-s\). The cited lemma gives at least \(n-1\) conditions on their product. Adding the canonical subspace gives \(n+g-2\), exactly the Riemann--Roch dimension of the target. The \(n-1\) lower bound is a substantive lemma about these series; it is not a valid dimension inequality for arbitrary coordinate subspaces.

A modern version of the same proof can use the usual secant lemma for a birational curve series: choose \(s-1\) general points \(D\) so that \(L(-D)\) is a complete basepoint-free pencil. This is the geometric ingredient in the classical multiplication theorem. For \(M=L(-D)\), the pencil trick tensored with \(K_C\) gives a surjective product map, because the dual of \[
 H^1(K_C-M)\longrightarrow H^0(M)\otimes H^1(K_C)
\] is the isomorphism from the dual pencil to \(H^0(M)\). Thus the products already contain \(H^0(K_C+L-D)\). Evaluation of \(H^0(L)\) at \(D\) is surjective. For each point of \(D\), choose a section of \(L\) vanishing at the other points but not there, and a canonical section nonzero there; the products fill every missing coordinate at \(D\). Since \(H^1(K_C+L-D)=H^0(D-L)^*=0\), this fills the entire target. This isolates precisely the secant/general-position input rather than hiding it in a dimension count.

Finally, the note extends the surface criterion to irreducible systems of dimension at least two that need not define birational maps. After resolving base points the moving class is free, nef, and big. Ramanujam's characteristic-zero vanishing gives \(H^1(K_X+C)=0\), so (IV.6.1) remains valid. This proves the extension in the stated dimension range. The source excludes pencils from this formulation, and the nef-and-big proof does not cover square-zero classes. Complete moving irreducible linear pencils can be treated separately by fibration methods in characteristic zero; they are not being offered as counterexamples. Arbitrary isolated effective divisors cannot replace the moving-system hypothesis.

\section[Superficie irregolari]{Esempi di superficie irregolari (pp.~120--123)}\label{enriques-iv-7}
\BookPages{sec.IV.7}{120}{Examples of irregular surfaces}

\subsection{Smooth hypersurfaces, rational surfaces, and ruled surfaces}

For a smooth degree-\(n\) hypersurface in \(\mathbb P^3\), \[
 K_X=\mathcal O_X(n-4),\qquad
 p_g=p_a=\binom{n-1}{3},\qquad q=0.
\] The canonical form count follows from the hypersurface sequence and the cohomology of projective space. Smoothness suffices; the surface need not be general in its degree. Planes, smooth quadrics, and smooth cubics give zero. Birational invariance then yields \(p_g=p_a=0\) for every smooth rational surface. The p.~120 footnote formally assigns the empty double curve genus \(\rho=1\), so that its Euler characteristic is zero. That is a useful convention, not the genus of a connected empty curve. Its degree should be denoted \(d=0\), not the printed \(n=0\).

For a ruled surface with base \(B\) of genus \(g\), pass to a smooth \(\mathbb P^1\)-bundle \(f:X\to B\). Then \[
 f_*\mathcal O_X=\mathcal O_B,\qquad R^1f_*\mathcal O_X=0,
\] and Leray gives \(q=g\) and \(p_g=0\), hence \(p_a=-g\). The cone proof in the source is a geometrical counterpart. The first adjoint is empty, yielding a deficiency equal to the plane-section genus; the next adjoint restricts completely, eliminating further deficiencies. Its conclusion is correct. The alternative direct statement about ruled surfaces is only sketched, but the bundle calculation supplies a full proof.

The sentence saying that surfaces with simple double curves are ``usually'' regular is a qualitative observation, not a theorem with specified numerical hypotheses. The historical credits to Cayley, Noether, and Castelnuovo are reported as Enriques's credits. We have not checked that it was the first example.

\subsection{Why the elementary sextic dimension count needs a generality argument}

A sextic surface has 84 coefficients, hence projective dimension 83. An assigned triple point imposes ten jet conditions. The subtraction \(83-8\cdot10=3\) is only an expected dimension: independence at eight points needs proof. Moreover ``arbitrarily assigned'' cannot mean every configuration, since the next paragraph deliberately supplies a special configuration where independence fails.

Here is an explicit modern repair for eight sufficiently general points. Let \(W=\operatorname{Bl}_{P_1,\ldots,P_8}\mathbb P^3\), let \(H\) be the pullback of a plane, and put \[
 L=2H-\sum E_i.
\] The quadrics through the points form a pencil. On a smooth member \(Q\), blow up the eight points to obtain \(S\) and let \(D=L|_S=-K_S\). The pencil base curve is a smooth elliptic quartic \(E\). The degree-zero bundle \(N=\mathcal O_E(D)\) is not torsion of order 1, 2, or 3 for a sufficiently general configuration. From \[
 0\longrightarrow\mathcal O_S((k-1)D)
 \longrightarrow\mathcal O_S(kD)\longrightarrow N^k\longrightarrow0
\] one obtains \(h^0(S,kD)=1\) for \(k=1,2,3\). Restriction to \(S\in|L|\) on \(W\) then gives \(h^0(W,kL)\leq h^0(W,(k-1)L)+1\). Binary degree-\(k\) polynomials in the two pencil quadrics already give \(k+1\) independent sections. Hence equality holds and \(h^0(W,3L)=4\). Every binary cubic factors over \(\mathbb C\), so every such sextic is a union of three quadrics from the pencil. This is the missing independence argument, with its generality hypothesis explicit.

\subsection{The Cayley-octad net: a complete calculation}

Now let the eight points be the reduced transverse base scheme of a general net of quadrics. On the same blowup \(W\), \(L\) is generated by three sections and defines \[
 f:W\longrightarrow\mathbb P^2.
\] The general fibre is the strict transform of a complete intersection of two quadrics, hence an elliptic quartic. For a general net the morphism is equidimensional with connected fibres; the smooth target and Stein factorization give \(f_*\mathcal O_W=\mathcal O_{\mathbb P^2}\). Consequently \[
 h^0(W,kL)=\binom{k+2}{2}.
\] In particular the sextics triple at the octad form projective dimension 9. This supplies both the lower bound by cubic expressions in the net and the upper bound relegated to the source's footnote.

Let \(B\subset\mathbb P^2\) be a general smooth plane curve of degree \(n\geq3\) and let \(X=f^{-1}(B)\in|nL|\). Generality ensures \(X\) is smooth on the blowup; its image in \(\mathbb P^3\) is a degree-\(2n\) surface with eight ordinary \(n\)-fold points. Since \[
 K_W=-4H+2\sum E_i=-2L,
\] adjunction gives \(K_X=(n-2)L|_X\). With \(f_X:X\to B\) and connected fibres, \[
 p_g(X)=h^0(B,\mathcal O_B(n-2))=\frac{n(n-1)}2.
\] The relative dualizing bundle is \[
 \omega_{X/B}=f_X^*\mathcal O_B(1),
\] because \(\omega_B=\mathcal O_B(n-3)\). Relative duality for this flat genus-one fibration gives \[
 R^1(f_X)_*\mathcal O_X=\mathcal O_B(-1).
\] Leray and \(H^0(B,\mathcal O_B(-1))=0\) now show \[
 q(X)=g(B)=\frac{(n-1)(n-2)}2,\qquad
 \chi(\mathcal O_X)=n,\qquad p_a=n-1.
\] For \(n=3\) these are \(p_g=3,p_a=2,q=1\), exactly as printed. This is a full proof of the general family formulas stated without calculation on p.~122.

Each exceptional \(E_i\simeq\mathbb P^2\) maps isomorphically to the parameter plane of the net, because the three local linear parts of the quadrics are independent at a transverse base point. Therefore \(E_i\cap X\simeq B\). This verifies the source's statement that the tangent-cone section at an ordinary \(n\)-fold point has the same genus as the irrational pencil's base. The exceptional curve also supplies a section of the resolved elliptic fibration. The equality \(q=g(B)\) is a computed fact of this family, not a consequence of having an arbitrary irrational pencil.

\subsection{Campedelli's degree notation}

The p.~123 paragraph cites Campedelli (1936), without title or pages, and says that the construction depends on a genus-one pencil on a quadric ``of degree \(m\),'' with \(m\mid n\), \(n=ms\), and eight ``\(s\)-fold'' base points. It then says that projection gives a Halphen pencil of plane curves of degree \(3m\) with nine \(m\)-fold base points. These data do not fit together.

What follows is a \textbf{modern construction}. We have not seen Campedelli's article, so we do not know how near it is to his. The construction is proved below; which letters in Enriques's text should be changed to match it remains uncertain.

On \(Q\simeq\mathbb P^1\times\mathbb P^1\), let \(E\in|\mathcal O_Q(2,2)|\) be a smooth elliptic quartic through the eight points, and let \(Z=P_1+\cdots+P_8\). Set \[
 N=\mathcal O_E(2,2)(-Z).
\] Its degree is zero. If \(N\) has exact finite order \(m\), then on \(S=\operatorname{Bl}_8Q\) the anticanonical class \(D=-K_S\) has \(D^2=0\) and normal bundle \(N\) along its unique member for \(m>1\). The exact sequences above show \(h^0(kD)=1\) for \(1\leq k<m\) and \(h^1(kD)=0\) in that range, since \(\chi(kD)=1\) and \(h^2(kD)=0\). At \(k=m\), the restriction to \(N^m\simeq\mathcal O_E\) lifts and gives \(h^0(mD)=2\). A new member is disjoint from \(E\), so this pencil is basepoint-free. Its fibres are connected: writing \(S\to B\to\mathbb P^1\) for the Stein factorization, \(H^1(B,\mathcal O_B)\) injects into \(H^1(S,\mathcal O_S)=0\) because \(S\) is rational, so \(B\simeq\mathbb P^1\). If its finite map to the pencil parameter line had degree \(d\), connected-fibre pushforward would give \(h^0(S,mD)=h^0(\mathbb P^1,\mathcal O(d))=d+1\). Thus \(d=1\). Bertini and adjunction then make a general member a smooth connected genus-one curve. This is the quadric form of a Halphen pencil of index \(m\).

Its image on \(Q\) has \textbf{bidegree \((2m,2m)\), spatial degree \(4m\), and eight base points of multiplicity \(m\)}. Projection from one of the base points has plane degree \(4m-m=3m\). The two ruling lines through the projection point contract to two plane base points of multiplicity \(m\); the other seven points give the remaining seven. Thus there are nine \(m\)-fold plane base points, exactly as the final clause says. Neither spatial degree \(m\) nor spatial degree \(2m\) can give that clause.

The other printed condition, that the eight-point group comes by ``division by \(n\)'' from the series cut on \(E\) by degree-\(2n\) surfaces, is coherent: \[
 nZ\sim\mathcal O_E(2n)
 \quad\Longleftrightarrow\quad N^n\simeq\mathcal O_E.
\] It means that the minimal index \(m\) divides \(n\). The degrees are \(8n\) on both sides. So the torsion condition is right, and only the orders and the multiplicities of the base points have to be corrected.

\subsection{Further reconstruction: parameter range and irregularity}

One can push this reconstruction far enough to explain the irregularity and expose a boundary qualification omitted from the short paragraph. This derivation is supplied here, not attributed to an unread historical proof.

On \(W=\operatorname{Bl}_8\mathbb P^3\), again put \(L=2H-\sum E_i\). Suppose the quadric pencil is general subject to the torsion condition of exact index \(m\). For \(k<m\), restriction to \(S\) gives \(h^0(W,kL)=k+1\). The fat-point ideal description gives \[
 \begin{aligned}
 \chi(W,kL)&=\binom{2k+3}{3}-8\binom{k+2}{3}=k+1,\\
 H^2(W,kL)&=H^3(W,kL)=0 \qquad(k\geq0).
 \end{aligned}
\] Hence \(H^1(W,(m-1)L)=0\), and the new section of \(mD\) lifts to a section \(\theta\in H^0(W,mL)\). If \(u,v\) are the pencil quadrics, their common zero scheme on \(W\) is the strict transform of \(E\). The restriction \(\theta|_E\) is a nonzero constant in \(N^m\simeq\mathcal O_E\). Consequently \(u^m,v^m,\theta\) have no common zero, and \(|mL|\) is generated. This supplies the morphism used below and makes Bertini applicable to \(|nL|\) when \(m\mid n\). Moreover, \(u,v,\theta\) are algebraically independent in the graded section ring: \(\theta\) varies along a general quadric, where its restriction supplies the nonconstant Halphen-pencil parameter.

The complete section ring is consequently \[
 \bigoplus_{k\geq0}H^0(W,kL)\simeq\mathbb C[u,v,\theta],
 \qquad\deg u=\deg v=1,\quad\deg\theta=m.
 \tag{IV.7.1}
\] For completeness, the dimension check is not assumed: \(h^0(S,kD)=\lfloor k/m\rfloor+1\) follows from the genus-one pencil, and restriction gives an upper bound whose successive increments are these numbers. The weighted monomials in \(u,v,\theta\) attain precisely that upper bound. They therefore span each graded piece, proving (IV.7.1).

For \(n=ms\), a general \(X\in|nL|\) is the inverse image of a weighted-plane curve \(B\) of degree \(n\) in \(\mathbb P(1,1,m)\). The coefficient of \(\theta^s\) can be chosen nonzero, so \(B\) avoids the weighted-plane singular vertex. The ratio \([u:v]\) gives a degree-\(s\) map \(B\to\mathbb P^1\); the discriminant has degree \(ms(s-1)\) and is simply branched for a general equation. Riemann--Hurwitz yields \[
 g(B)=\frac{(s-1)(ms-2)}2=\frac{(s-1)(n-2)}2.
 \tag{IV.7.2}
\] Adjunction still gives \(K_X=(n-2)L|_X\). Since \(W\) is rational and \(K_W=-2L\), the restriction sequence gives \[
 p_g(X)=h^0(W,(n-2)L),\qquad
 \chi(\mathcal O_X)=n,\qquad p_a(X)=n-1.
\] Using the monomial count in (IV.7.1), \[
 p_g(X)-(n-1)
 =\sum_{j=1}^{\lfloor(n-2)/m\rfloor}(n-jm-1)
 =\frac{(s-1)(n-2)}2.
\] Thus \(q(X)=g(B)\), agreeing with the type of equality asserted by Enriques. The generic fibres of \(X\to B\) are the genus-one members of the quadric Halphen pencil. This supplies a coherent modern explanation for the generalized family under explicit ordinary/genericity hypotheses.

It also makes the parameter qualification visible: with \(n\geq3\), these surfaces are irregular precisely when \(s>1\). The boundary \(s=1\), namely \(n=m\geq3\), has \(q=0\). The source's phrase ``one obtains irregular surfaces'' is safe as an existence assertion after choosing the parameters to make (IV.7.2) positive. Read as an assertion about every divisor \(m\mid n\), it requires this omitted restriction. We have not seen the article of Campedelli; the remark concerns only the short account on p.~123.

\subsection{The general irrational-pencil inequality}

Finally, if \(f:X\to B\) is a proper morphism with connected fibres and \(B\) smooth, so \(f_*\mathcal O_X=\mathcal O_B\), the low-degree Leray sequence begins \[
 0\longrightarrow H^1(B,\mathcal O_B)
 \longrightarrow H^1(X,\mathcal O_X)
 \longrightarrow H^0(B,R^1f_*\mathcal O_X)\longrightarrow0.
\] Therefore \(q(X)\geq g(B)\), and a positive-genus base forces irregularity. The source states the inequality and postpones its proof. This proof only needs the connected-fibre direct-image hypothesis; no assertion about injectivity of differentials under an arbitrary inseparable map is being substituted for it.

The constructions also clarify the scope of the methods. An ambient adjoint of degree \(n-4+t\) represents \(K_X+tH\), which checks all the index shifts in §§3--5. The defect of §4 is a restriction rank on \(H^1(\mathcal O_X)\); the defects of §5 telescope differences of \(h^1(K_X+sH)\). They are not interchangeable. On the quadric the Halphen pencil has spatial degree \(4m\), and projection from an \(m\)-fold point leaves plane degree \(3m\). The boundary \(s=1\) in the weighted construction is regular. How the cases and the notation correspond to those of Campedelli's paper of 1936 can only be seen from the paper itself.

The Hilbert-polynomial identities, local normalization lengths, blowup formulas, and Leray inequality have broader characteristic validity. The generic nodal-projection arguments, secant lemma for birational curve series, and Kodaira--Ramanujam vanishings have been used in characteristic zero. No unrestricted positive-characteristic version of the regularity equivalences is implied.

\section[Sistemi oltre il canonico]{Il teorema di Riemann--Roch per le superficie: sistemi più ampi del sistema canonico (pp.~123--127)}\label{enriques-iv-8}
\BookPages{sec.IV.8}{123}{The Riemann--Roch theorem for surfaces: systems larger than the canonical system}

The dimension statements concern complete systems. For \(n=C^2\), \(\pi=p_a(C)\), \(r=h^0(C)-1\), \(i(C)=h^0(K_X-C)\), and \(\omega(C)=h^1(C)\), their exact modern form is
\[r=p_a(X)+n-\pi+1-i(C)+\omega(C). \tag{IV.8.1}\]

A regular system has \(\omega(C)=0\), whereas a regular surface has \(q=0\). These conditions are distinct. Arithmetic genus is required for reducible or virtual divisors. The canonical degree denoted \(p^{(2)}\) on p.~144 is \(K_X^2\), not the plurigenus \(P_2\).

\subsection{The main proof and the distinction between containment and positivity}

Enriques recalls the inequality for adjoints \(C=K_X+L\) with \(L\) irreducible. He defines a system ``more ample than the canonical system'' by effective nonzero containment \(C-K_X>0\). This is an order relation among divisor classes, not the modern definition of an ample line bundle. He correctly observes that the residual can have fixed components and need not be irreducible. The subtraction argument removes that restriction.

The proof on pp.~124--125 becomes precise as follows. Fix an ample \(H\), take \(s\) sufficiently large, and set \(A=K_X+sH\), \(D=A-C\). The complete systems can be chosen with the regularity, global generation, and irreducibility required in the argument. These facts follow from Serre vanishing and eventual very ampleness for a fixed line bundle twisted by \(sH\) (Stacks Project, Lemma 30.17.1, Tag 01XO). Choose \(D\) smooth. Since \(C-K_X\) is effective and nonzero, \((K_X-C)D<0\), so adjunction and curve duality give
\[
h^1(D,\mathcal O_D(A))=h^0(D,\mathcal O_D(K_X-C))=0.
\]

Write \(D^2=\nu\), \(p_a(D)=\rho\), and \(CD=t\). The complete restricted line bundle has \(h^0=\nu+t-\rho+1\), and the image of surface sections has no larger dimension. Consequently
\[
r(C)\ge r(A)-(\nu+t-\rho+1).
\]

Together with
\[
A^2=n+\nu+2t,\qquad p_a(A)=\pi+\rho+t-1,
\]
this gives \(r(C)\ge p_a+n-\pi+1\), including reducible \(C\). In (IV.8.1), the reason is \(i(C)=0\) and \(\omega(C)\ge0\). Enriques supplies the subtraction calculation; the high-degree existence assertions are sketches dependent on earlier postulation results.

\subsection{The singular-point illustration on p.~124}

If \(\bar C=C-\theta\), \(C\theta=0\), and \(\theta^2=-\nu\), then
\[
n=\bar n+\nu,\qquad \pi=\bar\pi+\rho+\nu-1.
\]

In the first formula the print has \(n=\bar n-\nu\).

There is a further hypothesis issue. The formulas \(\theta^2=-\nu\) and \(g(\theta)=(\nu-1)(\nu-2)/2\) describe an \textbf{ordinary} isolated hypersurface point with smooth plane tangent cone, not an arbitrary isolated point of multiplicity \(\nu\). Moreover, subtracting one \(\theta\) from \(L=C-K_X\) need not leave an irreducible residual. On the resolution of an ordinary \(\nu\)-fold point of a degree-\(d\) surface,
\[
K_X=(d-4)H-(\nu-2)\theta.
\]

For large \(C=sH\), \(L\) contains fixed contribution \((\nu-2)\theta\), and \(L-\theta\) retains \((\nu-3)\theta\) when \(\nu>3\). The assertion needs a restriction or a different subtraction. This affects an illustration, not the subsequent general proof.

Under the illustration's intended extra assumptions, the corrected calculation does give strict superabundance. Basepoint freedom gives \(h^0(C)-h^0(C-\theta)=1\), while \(\bar n-\bar\pi=n-\pi+\rho-1\). The adjoint lower bound therefore gives \(r(C)\ge p_a+n-\pi+1+\rho\).

\subsection{The addition of curves on p.~126}

For regular nonspecial \(C\), and irreducible smooth \(D\) with genus \(\rho\), square \(\nu\), and \(m=CD>0\), the source correctly obtains
\[
(C+D)^2=n+\nu+2m,\qquad p_a(C+D)=\pi+\rho+m-1.
\]

The condition \(m\ge\rho-\nu\) makes the virtual dimension of \(C+D\) strictly exceed \(r(C)\). With the moving-system and Bertini hypotheses, the intended irreducibility conclusion follows. This does \textbf{not} imply the next assertion that \(C+D\) is regular and its restriction to \(D\) nonspecial. The obstruction is explicit in
\[
0\longrightarrow\mathcal O_X(C)\longrightarrow\mathcal O_X(C+D)
\longrightarrow\mathcal O_D(C+D)\longrightarrow0.
\]

Since \(h^1(C)=h^2(C)=0\), it gives
\[
h^1(C+D)=h^1(D,\mathcal O_D(C+D))
=h^0(D,\mathcal O_D(K_X-C)).
\tag{IV.8.2}
\]

Restriction is complete because \(h^1(C)=0\), but it can be special. A sufficient extra condition is \((C-K_X)D>0\). The source's weaker inequality does not force this.

\textbf{Counterexample.} Let \(X\subset\mathbb P^1\times\mathbb P^2\) be a smooth hypersurface of bidegree \((2,4)\). Put \(F=\mathcal O_X(1,0)\), \(H=\mathcal O_X(0,1)\). Adjunction and intersections give
\[
K_X=H,\quad F^2=0,\quad FH=4,\quad H^2=2,\quad
q=0,\quad p_g=p_a=3.
\]

Take very ample \(C=H+F\) and a smooth fibre \(D\in|F|\), a plane quartic. Then \(\rho=3,\nu=0,m=4\ge3\). Ambient restriction sequences and projective-space cohomology yield:

\textbf{Divisor: \(H+F\).} \(h^0\): 6; \(h^1\): 0; Square: 10; Arithmetic genus: 9; Actual \(r\): 5; RR value with \(i=0\): 5.

\textbf{Divisor: \(H+2F\).} \(h^0\): 9; \(h^1\): 1; Square: 18; Arithmetic genus: 15; Actual \(r\): 8; RR value with \(i=0\): 7.

The ambient exact sequences use \(\mathcal O(-1,-3)\) for the first divisor and \(\mathcal O(0,-3)\) for the second. The latter has one-dimensional second cohomology, producing \(h^1_X(H+2F)=1\); the former has none. Moreover \((H+2F)|_D=\mathcal O_D(1)=K_D\), with speciality one. Every numerical hypothesis in the printed assertion holds, while regularity fails. This is an explicit verification, not a claim of historical novelty.

The asymptotic conclusion on pp.~126--127 survives: for a fixed \(C\), choose \(D=sH_0\) with \(H_0\) ample and \(s\gg0\). Both \(D\) and \(C+D\) are regular and very ample. The assertion for arbitrary \(D\) is not needed. Finally, strict negativity of a fundamental curve's square requires a big moving system. From \(CD=0\) alone one cannot infer \(D^2<0\): fibres of a pencil have square zero. In the big case, the Hodge index theorem supplies the required negativity.

\section[Curve eccezionali]{Eliminazione delle curve eccezionali (pp.~127--128)}\label{enriques-iv-9}
\BookPages{sec.IV.9}{127}{Elimination of the exceptional curves}

The source distinguishes a rational curve \(E\) with \(E^2=-1\), an exceptional curve of the first kind, from a rational curve with nonnegative square, called the second kind. The latter terminology is not modern exceptional-curve terminology.

Here the addition argument is valid, although the general statement before it is not. If \(m=CE>0\) and \(E^2=\nu\ge-1\), then \(\mathcal O_E(C+E)\) on \(\mathbb P^1\) has degree \(m+\nu\ge0\), so \(H^1\) vanishes. The exact sequence proves regularity at every allowed step. Intersections evolve as
\[
(C+kE)E=m+k\nu.
\]

For \(\nu=-1\), the process ends at \(k=m\), when \(E\) has degree zero for \(C+mE\). For \(\nu\ge0\), it continues indefinitely. The additive character is
\[
a(C)=2p_a(C)-2-C^2=K_X C,
\]
and \(a(E)=-2-\nu\le-1\). Indefinite addition therefore produces moving classes with negative canonical intersection. These numerical steps are explicitly proved.

The geometric steps are sketches. Degree zero on \(E\) alone does not establish a birational morphism or a smooth image point. The precise input is Castelnuovo contraction: a smooth rational \((-1)\)-curve contracts to a smooth point. The construction with sufficiently ample \(C\) and \(C+mE\) has a modern proof in Stacks Project, Lemma 54.16.8, Tag 0C2M. This is a modern justification, not a claim that this source was the first historical repair.

Enriques asserts finiteness and excludes intersecting exceptional curves under his nonruled hypothesis; global finiteness is not proved here. If another \((-1)\)-curve \(E'\) meets \(E\) in \(a>0\), its image has square \(-1+a^2\ge0\); for \(a>1\), that image can be singular, so a smooth-rational-curve argument alone does not finish the reasoning. Modern nonruled minimal-model theory supplies the full interpretation. Successive contractions terminate because each lowers Picard number. The reducible configurations discussed are those arising from successive point blowups, contracted in reverse order, not arbitrary negative reducible divisors. Infinitely near points mean centres on successive models.

The closing statement that the transformation ``fails'' for ruled surfaces concerns eliminating both of the source's kinds. Ruled surfaces also have minimal models, meaning models without \((-1)\)-curves, but can retain fibres of square zero. Every positive plurigenus of a ruled surface vanishes because \(K_X\) restricts as \(\mathcal O_{\mathbb P^1}(-2)\) on a general fibre. The classification of the negative-canonical moving-system alternative as ruled is deferred, not proved here.

\section[Restrizione dei sistemi lineari]{Integrità della serie segata da un sistema lineare piccolo sulle curve di un sistema grande (pp.~128--131)}\label{enriques-iv-10}
\BookPages{sec.IV.10}{128}{Completeness of the series that a small linear system cuts out on the curves of a large system}

\subsection{A precise statement and complete modern proof}

For fixed divisors \(C,E_0\), an ample \(H\), and a smooth general \(D_s\in|sH+E_0|\) with \(s\gg0\), the restriction
\[
H^0(X,\mathcal O_X(C))\longrightarrow H^0(D_s,\mathcal O_{D_s}(C))
\]
is surjective, and eventually an isomorphism. In
\[
0\to\mathcal O_X(C-D_s)\to\mathcal O_X(C)
\to\mathcal O_{D_s}(C)\to0,
\]
duality identifies \(H^1(C-D_s)^*\) with \(H^1(K_X-C+D_s)\), which vanishes by Serre vanishing. Negative ample intersection gives \(H^0(C-D_s)=0\). This works for any fixed line bundle \(C\), effective or not, and identifies the required positivity precisely.

\subsection{The geometric proof and its dimension step}

Enriques starts from arbitrary \(G\in|\mathcal O_D(C)|\). He seeks \(G'\) such that \(G+G'\) is characteristic and \(G'\) is cut by an irreducible \(B\in|D-C|\). Once available, the pencil through \(G+G'\) has a member containing \(B\); its residual \(C\) cuts \(G\). Resolve the basepoints: the induced pencil has residual degree zero on \(B\), hence is constant there, which gives the claimed reducible member.

The linear-algebra step is sound. Two projective subseries of \(\mathbb P^N\), of dimensions \(a,b\), whose deficiencies are less than their own dimensions satisfy \(N-a<a\) and \(N-b<b\). Thus \(a+b>N\), and they intersect. This is stronger than necessary but valid.

In the growth calculation that follows, two statements have to be changed and a condition has to be added:

\begin{enumerate}
\item
  \(n_s=s^2n\) and \(\pi_s=s\pi+s(s-1)n/2-s+1\) are correct. Substitution gives \[
  r_s\ge p_a+\frac{s^2n}{2}+\frac{sn}{2}-s\pi+s.
  \] The print instead has \(-sn/2\) and constant \(-1\). Its quadratic leading term still supplies the intended asymptotic growth.
\item
  For characteristic defect \(d\) and speciality \(i=h^1(D,\mathcal O_D(D))\), the general identity is \[
  i=d+p_a+\omega(sL).
  \] The printed \(i=d+p_a\) assumes regularity not established at that stage. The weaker \(d\le i-p_a\) is sufficient.
\item
  The strict bound \(i<\deg(K_X|_D)\) does not hold in general. Use \[
  h^0(M)\le\max(\deg M+1,0)
  \] on a smooth connected curve. On a K3 surface, \(K_X|_D\) has degree zero and one section. The corrected bound still gives \(i=O(s)\), since \(K_X D=s(2\pi-2-n)\).
\end{enumerate}

Imposing \(G\) of length \(sn\) costs at most \(sn\) conditions, so the relevant series retain leading dimension \(s^2n/2\), and the common subseries exists for large \(s\). The print does not separately ensure that a suitable common divisor comes from an \textbf{irreducible} \(B\), and only sketches passage from the worked special case to general fixed \(C,E_0\). These are missing justifications, not counterexamples to the precise restriction theorem. The cohomological argument above supplies a complete replacement.

\subsection{How effective domination is to be understood}

The phrase ``more ample than \(sL\)'' on p.~129 cannot safely mean mere effective domination with an arbitrary residual varying with \(s\).

\textbf{Counterexample.} On \(X=\operatorname{Bl}_p\mathbb P^2\), let \(\ell\) be the pulled-back line and \(E\) the exceptional curve. The divisor \(H=C=2\ell-E\) is very ample. Put \(D_s=2s\ell\), choosing a smooth member avoiding \(E\), for \(s\ge2\). Then
\[
D_s-C-(s-2)H=2\ell+(s-1)E
\]
is effective, so \(D_s-C\) contains arbitrarily high multiples of an ample system in the literal order sense. Yet \(D_s\) contracts \(E\), and \(D_s-C=(2s-2)\ell+E\) has fixed \(E\). On \(D_s\), \(C|_{D_s}\simeq\mathcal O_{D_s}(2)\), which has six sections; \(H^0(X,C)\), conics through \(p\), has dimension five. Restriction is incomplete for every \(s\ge2\).

So the term needs to be made precise; the interpretation by ample twists and the book's own warning about fundamental curves stand. A sufficient modern formulation is \(D_s=sH+E_0\) with \(E_0\) fixed, or directly \(H^1(K_X-C+D_s)=0\). The footnote's printed \(L_1\) is also an index slip: surrounding notation requires \(L_s\).

\section[Riemann--Roch per ogni sistema]{Il teorema di Riemann--Roch per i sistemi lineari qualunque (pp.~131--134)}\label{enriques-iv-11}
\BookPages{sec.IV.11}{131}{The Riemann--Roch theorem for arbitrary linear systems}

Adjunction gives \(K_D-D|_D=K_X|_D\). For large \(D\), restriction identifies \(H^0(K_X|_D)\) with \(H^0(K_X)\), so the complete characteristic line bundle has speciality \(p_g\), including \(p_g=0\). Enriques treats the zero case separately: hypothetical speciality forces a sufficiently small \(C\) to lie in its adjoint \(C'\), contradicting absence of canonical divisors. The componentwise intersection comparison works once \(D\) is sufficiently large against every component involved.

For any fixed effective \(C\), the same reasoning gives
\[
h^1(D,\mathcal O_D(C+D))
=h^0(D,(K_X-C)|_D)=h^0(K_X-C)=i(C).
\]

Subtract \(D\) from regular sufficiently positive \(C+D\) to obtain \(r\ge p_a+n-\pi+1-i\). This is the source's general inequality. Equation (IV.8.1) identifies the omitted nonnegative quantity as \(h^1(C)\). The proof is complete once the previous restriction lemma and positivity construction are made precise.

A multiplicity-\(m\) basepoint condition has length \(m(m+1)/2\), and imposes at most that many independent conditions. On the blowup,
\[
\widetilde C=f^*C-mE,\quad
\widetilde C^2=C^2-m^2,\quad
p_a(\widetilde C)=p_a(C)-m(m-1)/2.
\]

Use the complete prescribed-basepoint system on the blowup, not an arbitrary incomplete subsystem. Speciality is compatible because
\[
K_{\widetilde X}-\widetilde C=f^*(K_X-C)+(m+1)E
\]
has the same sections as \(K_X-C\). The calculation iterates for infinitely near conditions. In the same notation, \(\chi(\widetilde C)=\chi(C)-\binom{m+1}{2}\); equality between the length of the assigned jet scheme and its number of independent conditions still requires independence. These formulas follow from the canonical blowup formula and the surface Riemann--Roch identity just obtained.

The residual formulas on pp.~133--134 are correct. For \(C_1+C_2=K_X\), \(n_j=C_j^2\), \(\pi_j=p_a(C_j)\), and \(m=C_1C_2\),
\[
p^{(1)}=\pi_1+\pi_2+m-1,\quad
p^{(1)}-1=n_1+n_2+2m,\quad
m=2\pi_1-2-2n_1.
\]

Hence
\[
\pi_2=p^{(1)}-3\pi_1+2n_1+3,\qquad
n_2=p^{(1)}+3n_1-4\pi_1+3.
\]

The prose once reverses ``genus and degree'' for \(n_1,\pi_1\); the equations consistently use degree and genus. Since \(i(C_1)=r_2+1\), the paired equalities
\[
r_1=p_a+n_1-\pi_1-r_2+\omega_1,\qquad
r_2=p_a+n_2-\pi_2-r_1+\omega_2
\]
give \(\omega_1=\omega_2\). Modern duality is exactly this symmetry, \(h^1(C)=h^1(K_X-C)\). No residual formula needs a sign correction.

\subsection{A complete derivation from curve Riemann--Roch}

Let \(X\) be smooth and projective and put
\[
Q(D)=\chi(\mathcal O_X(D))-\chi(\mathcal O_X)-\tfrac12D(D-K_X).
\]

For a smooth effective curve \(C\subset X\), the exact sequence
\[
0\longrightarrow\mathcal O_X(D-C)\longrightarrow\mathcal O_X(D)
\longrightarrow\mathcal O_C(D)\longrightarrow0
\]
and curve Riemann--Roch give
\[
\chi(D)-\chi(D-C)=D\cdot C+1-g(C).
\]

Adjunction gives \(2g(C)-2=C(C+K_X)\). Substituting shows \(Q(D)=Q(D-C)\). Choose a very ample \(H\) and a sufficiently large \(m\). Choose smooth divisors \(E\in|D+mH|\) and \(T\in|mH|\). Applying the preceding equality to \(E\), with the subtracted curve also \(E\), gives \(Q(E)=Q(0)=0\). Applying it again with the subtracted curve \(T\) gives \(Q(D)=Q(E-T)=Q(E)=0\). This proves
\[
\chi(D)=\chi(\mathcal O_X)+\tfrac12D(D-K_X)
\]
for every divisor class, including classes with no effective representative. Serre duality identifies \(h^2(D)=h^0(K_X-D)\), giving the chapter's exact dimension formula and inequality. This proof makes the extension to ``virtual curves'' automatic; it is not necessary to assume existence of an intermediate effective difference. For the standard theorem and duality statement, see Beauville (1996, I.11--I.12). Curve Riemann--Roch, including the Gorenstein case, is stated in The Stacks Project Authors (2026, Tag 0BS6).

\section[Deficienza della serie caratteristica]{Deficienza della serie caratteristica (pp.~134--137)}\label{enriques-iv-12}
\BookPages{sec.IV.12}{134}{The deficiency of the characteristic series}

\subsection{Exact meaning and proof of the bound}

For a smooth connected member \(C\) of a complete moving system,
\[
0\to\mathcal O_X\to\mathcal O_X(C)\to\mathcal O_C(C)\to0
\]
identifies the characteristic vector space with the image of \(H^0(C)\) modulo the defining section. Therefore
\[
\boxed{d=\dim\ker[H^1(\mathcal O_X)\to H^1(\mathcal O_X(C))]\le q.}
\tag{IV.12.1}
\]

If \(h^1(C)=0\), equality holds, so sufficiently ample systems attain the maximum \(q\).

The source first assumes \(i(C)=0\) and uses defects \(d,d'\) of the characteristic and canonical restriction series. Curve RR gives
\[
r=n-\pi+p_g+d'-d+1,\qquad
\omega(C)=q+d'-d.
\]

For a regular sufficiently large system, \(d'=0\), hence \(d=q\). The comparison lemma then proves the general bound. Its rank calculation is sound: for \(A=C_1+C_2\), dimensions \(r=\dim|A|\), \(r_j=\dim|C_j|\), and intersection scheme \(G\) imposing \(s-\varepsilon\) conditions, completeness on \(C_1\) gives
\[
d_1=r-r_1-r_2-(s-\varepsilon).
\]

The corresponding image on \(C_2\) has relative defect equal to this expression, which is at most \(d_2\). Thus \(d_1\le d_2\). Scheme lengths replace point counts for nontransverse intersections.

Choose \(D\) sufficiently ample. Then \(C+D\) is regular and restricts completely to \(C\) because \(H^1(D)=0\). The printed condition \((CD)>n-\pi\) reverses the threshold in §8, and the statement on regularity under addition, which it uses, needs the restriction given above. Neither defeats this asymptotic proof: the available ample \(D\) supplies all required vanishings.

When \(q=0\), every complete smooth moving system has complete characteristic series. In the projective reformulation, ``normal'' means \textbf{linearly normal}, not normality of local rings or projective normality in all degrees. A linearly normal embedding of a regular surface has linearly normal smooth hyperplane sections. Failure of section linear normality implies irregularity.

\subsection{The scroll illustration}

For a ruled surface over a genus-\(g\) curve, \(p_g=0,q=g,p_a=-g\). If \(H\) embeds it as a scroll, then \(H\) has fibre degree one and a smooth general member has genus \(g\). The correct formulas are
\[
r=n-2g+1+h^1(X,H),\qquad
d=g+h^1(C,H|_C)-h^1(X,H).
\tag{IV.12.2}
\]

The source describes the extra term in \(r\) as the speciality of the hyperplane section and concludes that \(d=g\) in every nonconical normal case. This identifies two different cohomology groups, and it needs another condition.

\textbf{Counterexample.} Let \(B\subset\mathbb P^2\) be a smooth plane quartic, \(X=B\times\mathbb P^1\), and
\[
H=K_B\boxtimes\mathcal O_{\mathbb P^1}(1).
\]

The Segre embedding in \(\mathbb P^5\) is a smooth nonconical linearly normal scroll. One has \(H^2=8\), \(p_a(H)=3\), \(h^0(H)=6\), and \(h^1(H)=2\) by Künneth. A general section is the graph of a degree-four map \(B\to\mathbb P^1\) from a basepoint-free pencil in \(H^0(K_B)\). Hence \(C\simeq B\), \(H|_C\simeq2K_B\), \(h^0(H|_C)=6\), and \(h^1(H|_C)=0\). The characteristic vector image has dimension \(6-1=5\), so \(d=1\), whereas \(q=g=3\). This does not rely on an incomplete embedding or a cone.

The Segre footnote also has a date mismatch. Institutional author and BDIM catalogues identify the relevant \emph{Recherches générales\ldots{}}, part II on ruled surfaces, as \emph{Mathematische Annalen}, 34 (1889), 1--25; the abbreviated printed reference says 1892. This gives the date of the work; we have not read the whole article.

\subsection{Irrational pencils and algebraic families}

For a morphism \(f:X\to B\) with connected fibres, Leray injects \(H^1(B,\mathcal O_B)\) into \(H^1(X,\mathcal O_X)\), so \(q(X)\ge g(B)\). Resolve a rational pencil and use Stein factorization before applying this. The source attributes the result to Castelnuovo and relates it to the inequality for families of inequivalent divisors.

Precisely, a family whose image in \(\operatorname{Pic}(X)\) has dimension \(d\) satisfies \(d\le q\). In characteristic zero the Picard scheme is smooth of dimension \(h^1(\mathcal O_X)\), and its tangent space at the identity is \(H^1(\mathcal O_X)\) (Kleiman, 2005, Theorem 5.11 and Corollary 5.14). The source's infinitesimal argument requires a smooth parameter point and the expected tangent rank. It is not a proof that every infinitesimal normal deformation integrates, nor a general completeness theorem for continuous characteristic systems. No stronger assertion is needed. The construction using groups of \(g\) fibres corresponds to the dominant Abel map \(\operatorname{Sym}^gB\to\operatorname{Pic}^gB\).

\subsection{Comparing the three defects}

For a smooth connected member, let \(d\) be the characteristic deficiency and \(d^\prime\) the deficiency of \(H^0(X,K_X)\to H^0(C,K_X|_C)\). Curve and surface Riemann--Roch give
\[d-d^\prime=q-h^1(X,\mathcal O_X(C)).\]

Thus characteristic deficiency, canonical restriction deficiency, and superabundance are distinct. A regular surface has complete characteristic series even for a superabundant complete system. No nonspeciality assumption on the restricted line bundle is needed for the bound \(d\le q\).

\section[Nota storica]{Nota storica (pp.~137--142)}\label{enriques-iv-13}
\BookPages{sec.IV.13}{137}{Historical note}

\subsection{Enriques's historical account}

These pages are Enriques's own account, as a participant. We have not examined the questions of priority. In short, the account says the following.

\textbf{Pages: 137--138.} Cayley's negative arithmetic count for ruled surfaces; Zeuthen's invariance with singularity restrictions; Noether's early comparison of the genera. The modern invariants are checked here; the exact restrictions in the original papers are not.

\textbf{Pages: 138.} Castelnuovo 1891 and Picard/Humbert irregular examples; ``hyperelliptic'' surfaces with \(p_g=1,p_a=-1\). These invariants fit abelian-type examples. More generally, smooth products of positive-genus curves supply modern irregular examples, so nonnegative arithmetic genus does not force equality with geometric genus. The old term is not today's bielliptic surface, whose \(p_g=0,q=1\).

\textbf{Pages: 138--139.} Enriques 1893/1896; Picard 1905 adjoint regularity; Severi 1908 algebraic route. The commentary gives the mathematics in modern form; we have not checked the original proofs in full.

\textbf{Pages: 139.} Noether 1886 implicitly assumed completeness of two restricted series. This is Enriques's own remark, and the defect identity shows why it matters.

\textbf{Pages: 139--140.} Castelnuovo 1896/1897 maximum defect and Severi 1903/1905 simplifications. The resulting theorem and the route of the proof are checked here; the chronology is Enriques's.

\textbf{Pages: 141--142.} The 1940 proof is simpler; reducible cases were known early ``at least implicitly,'' and explicit in joint work around 1900. The proof by subtraction does cover reducible classes. The joint paper is dated 1900 or 1901.

The Noether paragraph has a misprint: the restricted canonical series should have projective dimension \(p_g-i-1\), since \(p_g-i\) is its vector dimension. The printed exponent is \(p-i\). With defects \(d,d'\), the correct equality is
\[
r=p_g+n-\pi+1-i+d'-d.
\]

Completeness of the surface systems alone does not establish completeness of either restriction. Both restriction defects zero suffice for the displayed Noether equality; the defects could also cancel, so the equality alone does not prove individual completeness.

The next historical paragraph displays \(r\ge p_g+n-\pi+1\) without specifying nonspeciality. This cannot apply to every system: on a regular surface with \(p_g>1\), taking \(C=K_X\) gives \(r=p_g-1\), whereas that right side is \(p_g\). The summary therefore needs the restriction \(i(C)=0\), or the missing speciality term. This is a scope qualification of the retrospective paragraph, not a finding about the exact wording of Enriques's 1893 original paper.

Picard's theorem is discussed for simple systems with at least three parameters. A modern translation must retain the actual positivity/birational hypotheses. Fixed ample twists are handled by Serre vanishing; broader big-nef adjoint vanishing is a characteristic-zero theorem. This commentary does not identify an unspecified modern result as the first historical repair by a named author.

\subsection{\texorpdfstring{The \(Af+B\varphi\) route}{The Af+B\textbackslash varphi route}}

Let \(G\) be the plane complete-intersection scheme defined by \(f_n,f_s\) on \(z=0\). If \(f_m\) vanishes on \(G\), then modulo \(z\) its class lies in the ideal generated by \(f_n|_{z=0}\) and \(f_s|_{z=0}\). Choose homogeneous coefficients of degrees \(m-n,m-s\), lift them, and divide the remaining polynomial by \(z\):
\[
f_m=Af_n+Bf_s+zf_{m-1}.
\]

Negative coefficient degree means that coefficient is zero. For general transverse sections, pointwise and scheme-theoretic vanishing coincide. For nonreduced intersections, scheme-theoretic vanishing is required; merely passing through the support is insufficient.

Enriques summarizes Severi's descent from degree \(m\) to \(m-1\) for adjoints through the double points of \(D_s=F_n\cap F_s\). The descent and exact adjoint/conductor conditions are not developed here; they are assumed input, not proved by the polynomial identity alone. For \(s>n-4\), a degree-\((n-4)\) surface through all intersections of \(F_s\) with each double-curve component must contain that component by Bézout, provided the intersections are general and transverse. It is therefore an adjoint of \(F_n\), giving the stated completeness in this setting.

The remaining deductions repeat the preceding route: restriction completeness gives RR; sufficiently high regularity gives characteristic defect \(q\); the comparison lemma gives the universal bound. Eventual regularity is explicitly deferred to §15. The comparison later on p.~141 concerns \(|D_s|\), as does the argument throughout.\footnote{The text seems to have \(|D'_s|\) here. No second system has been introduced, and \(|D_s|\) is meant.}

\section[Curve virtuali]{Curve virtuali (pp.~142--147)}\label{enriques-iv-14}
\BookPages{sec.IV.14}{142}{Virtual curves}

\subsection{Numerical tests and the positive-square criterion}

A virtual curve \(C=A-B\) is a divisor class whose complete system may be empty. Adding a common sufficiently ample divisor makes \(A,B\) regular, smooth in general, basepoint free, and without contracted curves while preserving \(C\). This reduction is crucial; arbitrary nonample representatives cannot be substituted.

If \(C\) is effective,
\[
C(A+B)=A^2-B^2\ge0,\quad
CB=AB-B^2\ge0,\quad CA=A^2-AB\ge0.
\]

Thus \(A^2\ge B^2\) and \(B^2\le AB\le A^2\), also necessary if any positive multiple of \(C\) is effective. For nonzero effective \(C\) and ample \(A,B\), the latter inequalities are strict. The possible zero divisor explains the weak form.

The sufficient criterion is correct: if \(C^2>0\) and \(A^2>AB>B^2\), every sufficiently large \(mC\) is effective. Indeed \(BC>0\), so \(B(K_X-mC)<0\) for \(m\gg0\), and \(h^0(K_X-mC)=0\). Meanwhile
\[
\chi(mC)=\chi(\mathcal O_X)+\frac{m^2C^2-mK_X C}{2}
\]
has positive quadratic leading term. Hence
\[
h^0(mC)=\chi(mC)+h^1(mC)>0.
\]

Enriques instead subtracts \(B\) repeatedly from \(mA\). At the last step the restriction degree is
\[
(mA-(m-1)B)B=AB+(m-1)(AB-B^2),
\]
eventually greater than \(2g(B)-2\). All earlier restriction degrees are at least as large, so they too are nonspecial. This supplies the uniform induction needed to justify the apparently assumed existence of the penultimate residual. The book addresses this point. The formulas
\[
n_m=m^2n,\qquad \pi_m=m\pi+\frac{m(m-1)}2n-m+1
\]
are correct, including the final sign and constant.

\subsection{A further hypothesis in the plurigenus bound}

The simplified inequality printed on pp.~142--144 is
\[
P_m\ge p_a+1+\frac{m(m-1)}2K_X^2\qquad(m>1).
\]

The exact modern equality is
\[
\boxed{P_m=\chi(\mathcal O_X)+\frac{m(m-1)}2K_X^2+
h^1(mK_X)-h^0((1-m)K_X).}
\tag{IV.14.1}
\]

The simplified bound follows if \(h^0((1-m)K_X)=0\). A sufficient hypothesis is positive \(K_X H\) for an ample \(H\), as in the intended nontrivial positive canonical class of the nonruled setting. The condition \(K_X^2>0\) alone does not choose the positive component: \(\mathbb P^2\) has \(K_X^2=9\) but every \(P_m=0\). The unrestricted formula does not hold on a K3 surface either: \(K_X=0,p_a=1,P_m=1\), whereas the claimed lower bound is two. There \((B+mK_X)|_B=\mathcal O_B(B)=K_B\), so the asserted nonspeciality on p.~143 fails by one. Retain canonical positivity or the full term in (IV.14.1).

\subsection{Boundary square and torsion}

The source correctly says the positive-square argument is inconclusive for \(C^2=0\) and \(C^2<0\). An explicit square-zero example clarifies why. On \(X=B\times E\), with \(E\) elliptic, take \(b\in B\) and a nontorsion degree-zero \(P\in\operatorname{Pic}^0(E)\). Put
\[
L=\operatorname{pr}_B^*\mathcal O_B(b)\otimes\operatorname{pr}_E^*P.
\]

Then \(L^2=0\) and \(L\) meets an ample divisor positively, yet \(h^0(mL)=0\) for all \(m>0\), because \(P^m\) has no sections. Removing the twist yields a numerically equivalent class with effective multiples. It shows that numerical data do not settle boundary effectivity. For negative square, an effective negative curve and its negative already illustrate opposite effectivity behavior at the same square. Even positive square requires an orientation: on \(\mathbb P^2\), both \(H\) and \(-H\) have square one, while only positive multiples of \(H\) are effective. Intersecting with an ample class selects the relevant component of the positive cone.

Now assume \(A^2=AB=B^2\), retaining positive representatives. Then \(C^2=0\), \(C(A+B)=0\), and \(C\) is numerically trivial. An effective numerically trivial divisor must be zero because every nonzero effective divisor meets an ample divisor positively. Hence
\[
|mC|\ne\varnothing\quad\Longleftrightarrow\quad mC\sim0.
\]

Enriques's \(\equiv\) in this passage means linear equivalence; reading it as today's numerical-equivalence symbol would erase the substantive issue.

On a regular complex surface, numerical triviality implies torsion: some multiple is algebraically trivial, the torsion components of the Picard scheme form a finite group, and \(q=0\) makes \(\operatorname{Pic}^0\) trivial. Therefore some \(mA\sim mB\). Without regularity, some multiples are still algebraically equivalent, but need not be linearly equivalent (Kleiman, 2005, Definition 6.1, Theorem 6.3, Theorem 6.16, Corollary 6.17). Equal zero intersections for arbitrary nonample isotropic divisors do not suffice for this conclusion.

The source's bounded-degree-family argument sketches the existence and boundedness of infinitely many twists; the Picard proof supplies the missing precision. The references to Severi, Todd, Hodge, B. Segre, and Bronowski are Enriques's.

\subsection{General virtual RR and speciality}

For \(C=A-B\), define \(i=h^0(K_X-C)\) even when \(|C|\) is empty. Equation (IV.8.1) remains valid. Thus
\[
p_a+n-\pi+1-i\ge0
\]
implies \(h^0(C)\ge1\). This ensures effectivity, not irreducibility or a moving system. The source takes large \(D=sB\), restricts \(K_X-C\) completely to it, and obtains speciality \(i\) for \(\mathcal O_D(C+D)\). Subtraction then gives the inequality. Although written for \(i>0\), the same exact-sequence proof treats \(i=0\).

For effective \(C\), multiplication by its defining section injects \(H^0(K_X-C)\) into \(H^0(K_X)\), giving \(i\le p_g\). For virtual \(C=-mH\), \(i=h^0(K_X+mH)\) grows quadratically and is unbounded. The final assertion that the residual lies inside the canonical system is correct when this means translation by a fixed effective divisor representing \(C\), not literal inclusion of unrelated vector spaces without specifying the multiplier.

\subsection{Limits of the constructions}

Specific limits remain. The isolated-point wording does not state all singularity assumptions. ``Normally large'' admits an overly literal reading, which has been tested separately from a precise sufficient statement. We have not read all of the original papers; the history is given as Enriques tells it. Faint punctuation and ink distinctions remain optically uncertain; those uncertainties do not change a mathematical formula. The uncertainty over the high stroke after \(n\) on p.~113 is recorded where that formula is discussed.

For a concrete comparison, on a product with an elliptic factor let \(M\) be a nontorsion degree-zero line bundle pulled back from that factor and let \(A\) be ample. Then \(A\) and \(A\otimes M\) have identical intersection numbers and are algebraically equivalent, while no positive tensor power of their difference is trivial. This verifies why the regularity assumption in the torsion conclusion is essential.

\section[Sistemi regolari e sovrabbondanti]{Sistemi lineari regolari e sovrabbondanti (pp.~147--150)}\label{enriques-iv-15}
\BookPages{sec.IV.15}{147}{Regular and superabundant linear systems}

\subsection{Model and cohomological conventions}

Throughout the modern reconstructions, \(X\) is a smooth connected projective surface over \(\mathbb C\). An effective divisor is a nonzero integral combination \(D=\sum m_i\Gamma_i\) of irreducible curves, with \(m_i>0\); it is allowed to be reducible or nonreduced. We write
\[
p_g=h^0(K_X),\qquad q=h^1(\mathcal O_X),\qquad
p_a(X)=\chi(\mathcal O_X)-1=p_g-q,
\]
\[
\begin{aligned}
n&=D^2, &\pi&=p_a(D)=1+\tfrac12(D^2+K_X D),\\
r&=h^0(D)-1, &i&=h^0(K_X-D).
\end{aligned}
\]

The surface Riemann--Roch formula becomes
\[
r=p_a(X)+n-\pi+1-i+h^1(D).
\tag{IV.15.1}
\]

Consequently Enriques's superabundance is precisely \(\omega=h^1(D)\). Empty complete systems have projective dimension \(-1\). Arithmetic genus, rather than the sum of the genera of the reduced components or the genus of a normalization, is required in all addition formulas. Where the classical system has prescribed multiple base points, one must first specify the smooth model and strict-transform system on which its degree and genus are calculated; an adjoint on that model need not be the naive divisor \(K_X+D\) on a model before resolving those base points.

The ``pure'' canonical system in §§18--20 is interpreted on a minimal smooth model. For a surface of general type this gives \(K_X\) nef and \(K_X^2>0\), and the historical absolute linear genus is \(p^{(1)}=K_X^2+1\). On a nonminimal model the actual canonical square is smaller. Purity does \textbf{not} mean that every canonical member is irreducible, reduced, or free of fixed components: the examples of §18 show this. An elliptic curve of square \(-1\) is not an exceptional curve of the first kind; that term refers to a smooth rational curve of square \(-1\).

The nefness used below can be justified directly in the situation of the source. Since \(p_g>0\), choose an effective canonical divisor. If an integral curve \(\Gamma\) satisfied \(K_X\Gamma<0\), it would occur in that divisor and would have \(\Gamma^2<0\). Adjunction then gives \(2p_a(\Gamma)-2=K_X\Gamma+\Gamma^2\le-2\). Both negative intersection numbers must equal \(-1\), and \(p_a(\Gamma)=0\), so \(\Gamma\) is a smooth rational \((-1)\)-curve. Removing such curves therefore makes \(K_X\) nef. With \(K_X^2>0\), Riemann--Roch gives quadratic pluricanonical growth, hence bigness and general type. Thus the modern positivity assumptions follow from the stated effective canonical class, absolute linear genus greater than one, and passage to the pure/minimal model; they are not additional unexplained conclusions.

\subsection{Riemann--Roch and the Picard argument}

The definitions at p.~147 follow directly from (IV.15.1). The main adjoint assertion is
\[
h^1(K_X+C)=0,\qquad \dim|K_X+C|=p_a(X)+p_a(C)-1.
\tag{IV.15.2}
\]

For effective \(C>0\), \(h^2(K_X+C)=h^0(-C)=0\), so the dimension follows from the vanishing. The general cohomological diagnostic, valid for every effective divisor, is
\[
h^1(K_X+C)
=h^0(\mathcal O_C)-1+
\dim\ker\bigl[H^1(\mathcal O_X)\longrightarrow H^1(\mathcal O_C)\bigr].
\tag{IV.15.3}
\]

Indeed, take cohomology of \(0\to\mathcal O_X(-C)\to\mathcal O_X\to\mathcal O_C\to0\), use \(H^0(-C)=0\), and apply Serre duality. This is recorded explicitly as Fact 1 in Mendes Lopes (1996, p.~2 of the author manuscript). Formula (IV.15.3) isolates two logically different issues: global functions on a possibly nonreduced curve, and injectivity of the irregularity restriction map.

Enriques states his version with \(\dim|C|\ge q\), but his proof on p.~148 starts with \(\dim|C|>q\). His auxiliary lemma is introduced, ``for simplicity,'' for both systems of dimension greater than one. Thus the displayed proof does not itself cover the equality case or all pencil cases of its statement. So the printed proof covers less than the statement.

The lemma says that \(|C|\) restricts completely to a general \(L\in|C+D|\) when \(\dim|D|>q\). Its characteristic-series proof uses the earlier bound \(\delta\le q\), a projective dimension count to find a residual group \(G'\), and a pencil from which \(D\) can be detached. It suppresses the exact restriction maps and the assumptions excluding extra fixed intersections. The modern sequence is
\[
0\longrightarrow\mathcal O_X(-D)
\longrightarrow\mathcal O_X(C)
\longrightarrow\mathcal O_L(C)\longrightarrow0.
\tag{IV.15.4}
\]

Thus \(H^1(-D)=0\) is a transparent sufficient condition for complete restriction. When the moving system has a surface as image, its divisor is nef and big on the relevant smooth model; Ramanujam vanishing supplies this condition in characteristic zero. Reid (1996, Theorem 3.13) gives the precise effective nef-and-big statement \(H^1(-D)=0\).

For completeness, the exceptional numerical case of a moving irreducible system with \(C^2=0\) can be treated separately in the complex setting. Its complete irreducible pencil has rational base, since a moving degree-one linear system on its Stein-factor base curve forces that curve to be \(\mathbb P^1\). A holomorphic one-form restricting to zero on a general fiber descends to the base: on the smooth locus of the fibration it has no vertical part, and closedness forces its horizontal coefficient to be constant along fibers; extension across the finitely many exceptional fibers gives a form on the base. Since \(H^0(\mathbb P^1,\Omega^1)=0\), restriction of holomorphic one-forms is injective. Hodge conjugation then gives the required injection on \(H^1(\mathcal O)\). This supplies a modern proof route for the pencil boundary, rather than pretending that the strict inequality in the printed proof covers it. This argument is a modern reconstruction using standard complex Hodge theory, not an identification of Picard's original proof.

The numerical residual calculation on p.~148 is correct. Put \(L=C+D+K_X\), \(\rho=p_a(D+K_X)\), \(m=(D+K_X)^2\), and \(s=C(D+K_X)\). Then
\[
p_a(L)=\pi+\rho+s-1,\qquad
\deg((D+K_X)|_L)=m+s.
\]

The two restricted systems are residual because
\[
(K_X+C)+(K_X+D)=K_X+L.
\]

When their restrictions are complete, curve Riemann--Roch gives
\[
\dim|(K_X+C)|_L|
=p_a+m-\rho+1-\{m+s-p_a(L)\}-1
=p_a+\pi-1.
\]

The kernels \(H^0(-C)\) and \(H^0(-D)\) vanish, so the restricted and surface projective dimensions agree. These are the missing cohomological justifications for the dimension identifications.

\subsection{High multiples and the exact positivity needed}

At pp.~148--149 Enriques proves that high multiples of an irreducible system of dimension at least two are regular when there are no fundamental, that is contracted, curves. On a base point free model, such a divisor \(C\) is nef, has \(C^2>0\), and satisfies \(C\Gamma>0\) for every irreducible curve. Nakai--Moishezon makes it ample; Serre vanishing then gives \(H^1(sC)=0\) for \(s\gg0\). Mere bigness does not give this conclusion.

The source chooses \(D=hC-K_X\ge0\), starts from the regular \(K_X+sC\), and adds the finitely many irreducible components of \(D\), counting repetitions. If \(L^2=\nu\), \(p_a(L)=\rho\), and \(C L=t>0\), the correct identity is
\[
(K_X+sC)L=st+2\rho-2-\nu.
\tag{IV.15.5}
\]

Page 149 has \(r\) in place of \(\nu\), a misprint. If \(L\) is added again, its self-intersection contributes once more. In the printed negative case \(L^2=-\nu'\), the next intersection is \(st+2\rho-2\), as stated.

This argument uses the addition criterion of §8, whose numerical condition is too weak in general, as shown there. Here \(s\gg0\) gives more than the displayed weak inequality: at every one of the finitely many additions, the restriction to the integral component \(L\) has arbitrarily large degree, so its residual to \(\omega_L\) has negative degree and its \(H^1\) vanishes. Explicitly, for any fixed partial sum \(E\le D\),
\[
\deg\bigl((K_X+sC+E+L)|_L\bigr)
=st+(K_X+E+L)L\longrightarrow+\infty.
\]

The finitely many thresholds can be met simultaneously. The restriction exact sequence then preserves \(H^1=0\) at each addition. So the conclusion does not depend on the general addition criterion; what makes the proof work is the unbounded \(st\) term.

\subsection{Positive-genus contracted curves and a sign}

Let a base point free \(C\) contract an integral curve \(\theta\) of genus \(\rho>0\), with \(\theta^2=-\nu<0\). Because the associated morphism contracts \(\theta\), \(\mathcal O_X(sC)|_\theta\simeq\mathcal O_\theta\), and a section not vanishing at the image point shows that restriction has rank one. Consequently
\[
r(sC-\theta)=r(sC)-1.
\]

The weaker numerical assertion \(sC\cdot\theta=0\) alone would not establish triviality or rank one. Adjunction gives
\[
(sC-\theta)^2=(sC)^2-\nu,
\qquad
p_a(sC-\theta)=p_a(sC)-\nu-\rho+1.
\]

For large \(s\), the speciality indices vanish, and the virtual dimension therefore \textbf{increases} by \(\rho-1\) upon removing \(\theta\). The printed p.~150 says that it decreases. The final formula is nevertheless correct:
\[
\omega(sC)=\omega(sC-\theta)+\rho\ge\rho.
\tag{IV.15.6}
\]

The extra term can come from the infinitesimal neighborhoods of the exceptional curve; its reduced genus need not exhaust the defect.

\subsection{Completing the omitted ordinary-multiple-point calculation}

The final example is uniform only with an ordinary isolated hypersurface point. For the displayed total global defect, assume that this point is the only singularity contributing higher direct-image cohomology of the resolution (for example, the projective hypersurface is otherwise smooth). Contributions from other nonrational singularities would have to be added. Assume the degree-\(i\) tangent cone is a smooth plane curve, \(i>3\), and the blowup resolves the point. Its exceptional curve \(E\) then satisfies
\[
g(E)=\frac{(i-1)(i-2)}2,\qquad
\mathcal O_E(-E)=\mathcal O_E(1),\qquad E^2=-i.
\]

Let \(H\) be the pullback of a hyperplane section and \(D_j=sH-jE\). The exact sequences
\[
0\to\mathcal O_X(D_{j+1})\to\mathcal O_X(D_j)
\to\mathcal O_E(j)\to0
\]
have surjective maps on \(H^0\) for \(s\gg0\) and fixed \(j\le i-3\): ambient homogeneous degree-\(j\) initial forms supply every section of \(\mathcal O_E(j)\), and high-degree global sections interpolate the finitely many required jets. Curve duality gives
\[
h^1(\mathcal O_E(j))
=h^0(\mathcal O_E(i-3-j))
=\binom{i-1-j}{2}.
\]

For \(j\ge i-2\), all the subsequent exceptional-neighborhood graded pieces have \(H^1=0\); formal functions and high-degree Serre vanishing give
\[
h^1(D_{i-2})=0.
\]

The recurrence therefore yields the omitted answer
\[
\boxed{h^1(D_j)=\binom{i-j}{3}\quad(0\le j\le i-2),\qquad
\omega(sH)=\binom i3.}
\tag{IV.15.7}
\]

This is a worked calculation under the stated ordinary-point and global-positivity hypotheses. It is not asserted for arbitrary isolated singularities of multiplicity \(i\). For \(i=4\), the exceptional genus is 3 while the defect is 4, concretely explaining the strict inequality in (IV.15.6).

\section[Regolarità degli aggiunti]{Precisazioni sulla regolarità del sistema aggiunto ad una curva sopra una superficie regolare (pp.~150--152)}\label{enriques-iv-16}
\BookPages{sec.IV.16}{150}{More precise results on the regularity of the system adjoint to a curve on a regular surface}

\subsection{The reduced argument is sound}

In §16, \(q=0\) and \(p_g=p_a=p>0\). Every system containing the canonical system has an effective residual \(L\), hence is \(|K_X+L|\). For integral \(L\), the adjunction sequence
\[
0\to\mathcal O_X(K_X)\to\mathcal O_X(K_X+L)
\to\omega_L\to0
\]
is surjective on global sections because \(h^1(K_X)=q=0\). Since \(h^0(\mathcal O_L)=1\), duality on the Gorenstein curve \(L\) gives \(h^0(\omega_L)=p_a(L)\), and \(\dim|K_X+L|=p+p_a(L)-1\). Smoothness of the integral curve is unnecessary if dualizing sheaves and arithmetic genus are used.

For a reduced connected divisor, the intersection graph admits an ordering with every initial union connected. Grow a connected set of vertices one vertex at a time; a proper connected set has an edge to its complement. This proves the lemma and corollary at p.~151 without relying on any self-intersection sign.

At each step write \(L=A+B\), where \(B\) is the newly added \textbf{integral} component, \(A\) is the previous connected union, and \(j=AB\ge1\). Then
\[
p_a(L)=p_a(A)+p_a(B)+j-1,
\]
\[
(K_X+L)|_B=\omega_B(A),\quad
\deg\omega_B(A)=2p_a(B)-2+j.
\]

The dual \(H^0(\mathcal O_B(-A))\) vanishes because it has negative degree on the integral curve. This proves nonspeciality and the upper bound \(r_B\le p_a(B)-2+j\) for the image series. Comparing with the surface Riemann--Roch lower bound forces equality, proves regularity, and completes the induction. One cannot replace integral \(B\) by an arbitrary connected reducible curve and infer nonspeciality from its total degree alone: degree can be distributed unevenly among its components.

For a reduced curve with \(s\) connected components, (IV.15.3) gives exactly
\[
h^1(K_X+L)=s-1.
\tag{IV.16.1}
\]

The two-disjoint-components calculation at p.~152 is correct: \(p_a(L)=\pi_1+\pi_2-1\), \(\dim|K_X+L|=p+p_a(L)\), and \(\omega=1\). The last sentence of §16 says that analogous exceptional-multiple calculations are easy, but gives no formula. For nonreduced cycles the answer is controlled by \(h^0(\mathcal O_L)\), not merely the count of connected supports.

\section[Aggiunti di curve nonridotte]{Segue: il sistema aggiunto ad una curva connessa formata di componenti multiple sopra una superficie regolare (pp.~152--156)}\label{enriques-iv-17}
\BookPages{sec.IV.17}{152}{Continued: the system adjoint to a connected curve with multiple components on a regular surface}

\subsection{Numerical 1-connectedness as the definition for nonreduced curves}

Enriques's ``arithmetically connected'' means
\[
D=A+B,\quad A,B>0\quad\Longrightarrow\quad AB>0.
\tag{IV.17.1}
\]

Every effective integral subcycle counts; the two pieces may share underlying components. This is modern numerical 1-connectedness. For reduced divisors it agrees with ordinary connectedness, because distinct effective components have nonnegative intersection. For nonreduced divisors, negative self-intersections change the condition.

A simple example shows why connected support is not enough. If \(E\simeq\mathbb P^1\) is an exceptional curve with \(E^2=-1\), then \(2E\) has connected support, but
\[
0\to\mathcal O_E(1)\to\mathcal O_{2E}\to\mathcal O_E\to0
\]
gives \(h^0(\mathcal O_{2E})=3\). It is not 1-connected because the split \(E+E\) has intersection \(-1\). These extra sections are nilpotents; no topological path argument can exclude them. For a fully numerical example, blow up a K3 surface at one point. Then \(K_X=E\) and \(q=0\), so \(h^1(K_X+2E)=h^0(\mathcal O_{2E})-1=2\).

The book cites Franchetta for cases in which components cannot simply be added, without displaying the examples. The following worked example makes the phenomenon explicit; it is \textbf{not identified with Franchetta's historical example}. In \(\mathbb P^2\), choose a smooth conic \(A_0\) and a transverse line \(B_0\). Blow up five points of \(A_0\setminus B_0\) and four points of \(B_0\setminus A_0\). Their strict transforms satisfy
\[
A^2=-1,\quad B^2=-3,\quad AB=2.
\]

The cycle \(L=2A+B\) is 1-connected: up to exchanging the two sides, its nontrivial splits have intersections \(A(A+B)=1\) and \(2AB=4\). Moreover \(LB=1>0\). Nevertheless \(L+B=2(A+B)\) is not 1-connected, since the split \((A+B)+(A+B)\) has intersection 0. This directly verifies the phenomenon described at p.~153. The listed splits exhaust its proper subcycles up to exchanging the two sides.

\subsection{Franchetta's two lemmas, as proved in the text}

Theorem I is a useful finite descent. If \(D=A+B\) with \(AB\le0\), and \(A\) is not 1-connected, write \(A=A_1+A_2\) with \(A_1A_2\le0\). At least one \(A_iB\le0\), since their sum is \(AB\le0\). For that \(A_i\), its intersection with the entire residual remains nonpositive. Repeating decreases the sum of the coefficients, so the process terminates with a 1-connected subcycle having nonpositive boundary. This proves the contrapositive of the stated criterion.

Theorem II requires \(D\) to have a nontrivial decomposition. Choose a proper 1-connected subcycle \(B\) minimizing its positive boundary \(B(D-B)\). If \(A=D-B\) is not 1-connected, Theorem I provides a 1-connected \(A_1\le A\) with \(A=A_1+A_2\), \(A_1A_2\le0\). Connectedness of \(D\) implies \(BA_1,BA_2>0\). Hence
\[
A_1(B+A_2)\le A_1B<AB,
\]
contradicting minimality. Thus both pieces are 1-connected. The wording must exclude an irreducible reduced divisor, which admits no proper nonzero effective split; this is a harmless scope qualification, not a counterexample to the intended statement.

\subsection{The working hypothesis on p.~155}

The geometric proof on pp.~154--155 takes a very positive regular \(C\), sets \(D=C+L\), and aims to prove that \(|C|\) cuts a complete series on \(D\). Restrictions of the fixed \(L\) and \(K_X+L\) to a sufficiently positive \(D\) can be justified by Serre vanishing and duality. The remaining obstruction is specifically \(H^1(-L)\), which does not disappear merely because \(C\) is large.

Enriques constructs a pencil with a prescribed characteristic group and asserts that imposing an additional point on \(L\) forces the entire \(L\), with every multiplicity, to detach. He then explicitly says that he lacks an exhaustive proof and introduces this as a working hypothesis, to which the following result and its consequences are subordinate.\footnote{P. 155: ``Tale proprietà ci pare vera, ma non ne possediamo una dimostrazione esauriente. Noi la introdurremo come ipotesi di lavoro, restando così inteso che il risultato precedente e le conseguenze che ne trarremo, sono subordinati alla validità di tale ipotesi.''} The result is therefore conditional in the printed argument. Support containment of a nonreduced divisor is insufficient to prove containment of its full scheme structure.

Conditional on complete restriction, the calculation itself is correct. With \(n=C^2\), \(\rho=p_a(C)\), \(m=CL\), and \(\pi=p_a(L)\), the series \(C|_D\) has degree \(n+m\), projective dimension \(p+n-\rho+1\), and ambient curve genus \(\pi+\rho+m-1\). Its speciality index is \(p+\pi\), so its canonical residual has dimension \(p+\pi-1\). The text has \((CL')\) for this residual; it should be \((DL')\), since it lies on \(D\).

\subsection{A complete modern proof replacing the hypothesis}

The exact needed theorem is that numerical 1-connectedness implies
\[
H^0(\mathcal O_L)=\mathbb C.
\]

Ramanujam (1972, Lemma 3, reprinted at p.~127 of \emph{C. P. Ramanujam---A tribute}) proves this for effective divisors; Reid (1996, Lemma 3.11(ii)) gives a particularly transparent induction. These are references for a complete proof; we do not know which was the first.

Here is the short induction in the present notation. Start with a reduced integral component \(A\le L\), so \(h^0(\mathcal O_A)=1\). If \(A<L\), numerical connectedness of the \textbf{whole} \(L\) gives \(A(L-A)>0\), so some integral component \(\Gamma\le L-A\) satisfies \(A\Gamma>0\). The divisor restriction sequence
\[
0\to\mathcal O_\Gamma(-A)\to\mathcal O_{A+\Gamma}
\to\mathcal O_A\to0
\]
has \(H^0(\mathcal O_\Gamma(-A))=0\). Therefore \(h^0(\mathcal O_{A+\Gamma})\le1\), while constants supply a nonzero section. Induct until \(A=L\), counting repeated components. Crucially, the induction preserves \(h^0=1\); it does \textbf{not} claim that every partial sum is 1-connected. This is precisely why Franchetta's obstruction to the naive geometric composition lemma does not invalidate it.

Now \(q=0\), and
\[
0\to\mathcal O_X(-L)\to\mathcal O_X\to\mathcal O_L\to0
\]
gives \(H^1(-L)=0\), because the map on constants is an isomorphism. Duality yields \(H^1(K_X+L)=0\). The assumption \(p_g>0\) is not needed for this adjoint-vanishing argument; \(q=0\) and numerical connectedness suffice. This proves the theorem at p.~156 for all effective 1-connected divisors, including arbitrary negative multiple components, and fills the exact restriction obstruction in the preceding proof. It does not assert that every informal pencil formulation of the detachment principle is valid without its additional base-locus hypotheses.

\section[Riducibilità del sistema canonico]{Sulla riducibilità del sistema canonico\\(pp.~156--158)}\label{enriques-iv-18}
\BookPages{sec.IV.18}{156}{On the reducibility of the canonical system}

\subsection{What the counterexamples show}

The alternatives attributed to Noether are exceptional rational curves of square \(-1\), or a pure canonical system of square zero composed with elliptic curves. They are not an exhaustive classification. A minimal general-type surface can have fixed rational \((-2)\)-curves or fixed positive-genus curves. The three examples in the text establish this once their branch curves, resolutions, and minimal models are constructed. The source abbreviates all three constructions and gives only a partial constant-count argument for the second.

The following \textbf{worked reconstructions} verify existence, exact singularity type, and every stated invariant. No claim is made that these are historically new surfaces or the original constructions intended by Enriques. The generic choices and their local consequences are specified below.

\subsection{Interpolation at proper and infinitely near points}

Fix \(r=3\) or 4 distinct points \(p_1,\ldots,p_r\) on the line \(a=(z=0)\subset\mathbb P^2\), with a prescribed tangent direction at each point transverse to \(a\). Blow up each point and then the prescribed point on its first exceptional curve. In the orthogonal total-transform basis write \(H,E_i,E_i'\), with each exceptional basis vector of square \(-1\). Put
\[
A=rH-\sum_{i=1}^r(E_i+E_i').
\tag{IV.18.1}
\]

The system \(|A|\) is base point free. To see every base point explicitly, use an affine coordinate \(x\) on \(a\), write \(p_i=(t_i,0)\), and let the prescribed tangent be \(x-t_i=\alpha_i z\). Choose a homogeneous degree-\(r\) form \(F_0\) whose restriction to \(a\) is \(\prod_i(x-t_i y)\). Its coefficient of \(z\), a degree-\((r-1)\) binary form, can be chosen to have the \(r\) values required to impose the prescribed tangents. These values determine it by interpolation. The system contains
\[
cF_0+z^2R_{r-2}(x,y,z).
\tag{IV.18.2}
\]

Away from \(a\), \(z^r\) is an available nonvanishing section. On \(a\setminus\{p_i\}\), \(F_0\ne 0\). Near \(p_i\), set \(u=x-t_i-\alpha_i z\). The two kinds of sections have leading terms \(u+O(2)\) and \(z^2 R(p_i)+O(3)\), and \(R(p_i)\) can be nonzero. Their common local ideal is the curvilinear length-two ideal \((u+O(2),z^2)\). After the first blowup, using \(u=zt\), and dividing by the prescribed exceptional factor, the leading sections are \(t+O(z)\) and \(z R(p_i)+O(z^2)\). They have exactly one simple base point, the prescribed infinitely near point, and their differentials span its cotangent space. Blowing it up resolves the base ideal; the restrictions to the new exceptional \(E_i'\) span \(H^0(\mathbb P^1,\mathcal O(1))\). There are no other base points on either exceptional curve. This proves the claimed global generation, not merely an expected dimension count.

Also \(A^2=r^2-2 r>0\), so \(A\) is nef and big. The classes \(3 A+H\) for \(r=3\), and \(3A\) for \(r=4\), are therefore free and big. Their general members are smooth irreducible curves on the blown-up surface by Bertini. They avoid the strict transforms \(E_i-E_i'\), on which they have degree zero, and meet each \(E_i'\) transversely in three distinct points. The degree-three restriction is general: products of the full degree-one restrictions of \(|A|\) span all binary cubics on \(E_i'\); multiplying by a section of \(H\) nonzero at \(p_i\) does not change this in the degree-ten case.

Choose these three intersection points away from \(E_i'\cap(E_i-E_i')\). Blowing down the second exceptional curve gives three smooth branches with distinct tangent directions at the first infinitely near point, none tangent to the old exceptional curve. Blowing down the first exceptional curve gives three smooth branches with one common tangent and distinct quadratic terms
\[
u=\lambda_jz^2+O(z^3),\qquad \lambda_1,\lambda_2,\lambda_3\ \text{distinct}.
\]

Thus the downstairs singularity is exactly the ordinary \([3,3]\) cluster intended here: multiplicity 3, followed by an ordinary triple point after one blowup, with no further infinitely near singularity. Smoothness of the strict transform and transversality to the exceptional curves exclude any additional singularities. This is stronger than merely obtaining a nonempty linear system with virtual assigned multiplicities.

\subsection{The double-cover calculation and the exceptional contractions}

For a smooth double cover \(\pi:S\to W\) with branch \(2L\),
\[
\pi_*\mathcal O_S=\mathcal O_W\oplus L^{-1},\qquad
K_S=\pi^*(K_W+L),
\]
\[
\chi(\mathcal O_S)=2\chi(\mathcal O_W)+\tfrac12L(L+K_W),\qquad
K_S^2=2(K_W+L)^2.
\tag{IV.18.3}
\]

The decomposition and Hurwitz formula are the double-cover specialization of the abelian-cover framework described by Pardini (2010, PDF pages 4 and 10); the Euler-characteristic identity follows immediately by applying surface Riemann--Roch to \(L^{-1}\).

At a branch point of multiplicity \(m\), blow up and put \(b=\lfloor m/2\rfloor\). The new half-branch class is \(L'=f^*L-b E\). Direct substitution in (IV.18.3) gives
\[
\Delta\chi=-\tfrac12b(b-1),\qquad
\Delta K_X^2=-2(b-1)^2.
\tag{IV.18.4}
\]

An ordinary \([3,3]\) point has canonical-resolution branch multiplicities 3 and 4, not 3 and 3: the first odd exceptional curve belongs to the branch and passes through the second triple point. Thus \(b=1,2\), and the resolution decreases \(\chi\) by 1 and \(K_X^2\) by 2. After the second blowup the first exceptional curve has square \(-2\), belongs to the branch, and has smooth rational ramified preimage \(R\) with \(R^2=-1\). Contracting \(R\) raises \(K_X^2\) by 1. Therefore each such cluster contributes a net decrease of 1 to \(K_X^2\) on the minimal model. This final contraction is needed in all three examples.

The second exceptional curve is not a branch component and meets the branch in four distinct points. Its preimage is elliptic of square \(-2\) before contracting \(R\), and square \(-1\) afterwards. This accounts for the elliptic negative curves in the complete inverse images of the line, while distinguishing them from the rational exceptional curves that were contracted.

\subsection{\texorpdfstring{Example 1: degree \(2n\), one ordinary \((2n-6)\)-fold point, and two \([3,3]\) points}{Example 1: degree 2n, one ordinary (2n-6)-fold point, and two {[}3,3{]} points}}

Take distinct collinear \(O,p_1,p_2\), blow up \(O\) once and the two prescribed transverse length-two clusters at \(p_1,p_2\). Set
\[
A=3H-E_O-\sum_{i=1}^2(E_i+E_i'),\qquad F=H-E_O.
\]

Here \(A^2=4\) and \(|F|\) is the pencil of lines through \(O\). The interpolation proof above works with two tangent conditions and one ordinary point condition. On \(a\), a cubic restricts to the product of the three point factors; the coefficient of \(z\) has two prescribed values at \(p_1,p_2\) and a free value at \(O\). Consequently the two independent first-order directions at \(O\) are both available, so a single blowup resolves its base point. The local argument at each \(p_i\) is unchanged. Thus \(A\) is free, as is \(F\).

For \(n\ge 5\), take a general member of
\[
D_n=3A+(2n-9)F
=2nH-(2n-6)E_O-3\sum_{i=1}^2(E_i+E_i').
\tag{IV.18.5}
\]

This system is free and big. Its restriction to \(E_O\) includes the full space of binary forms of degree \(2n-6\), because the restrictions of both \(A\) and \(F\) span degree-one forms and their products span all the required degree. A general member meets \(E_O\) transversely in \(2n-6\) distinct points. It therefore has an ordinary \((2n-6)\)-fold point downstairs, together with exactly the two ordinary \([3,3]\) points already analyzed and no other singularities. The strict transform of \(a\) has intersection zero with \(D_n\), so a general branch does not contain \(a\).

For a smooth degree-\(2n\) double plane, \(\chi=1+\binom{n-1}{2}\) and \(K_X^2=2(n-3)^2\). The ordinary point has \(b=n-3\); the two clusters have the corrections just computed. Hence
\[
\chi=1+\binom{n-1}{2}-\binom{n-3}{2}-2=2n-6,
\]
\[
K_{\min}^2=2(n-3)^2-2(n-4)^2-2=4n-16.
\]

Canonical plane forms have degree \(n-3\), vanish to order \(n-4\) at \(O\), and pass through \(p_1,p_2\). Their assigned intersection with \(a\) exceeds their degree, so they contain \(a\). The residual forms have degree \(n-4\) and multiplicity \(n-5\) at \(O\), and their vector-space dimension is \(2n-7\). Therefore
\[
p_g=p_a=2n-7,\qquad q=0,\qquad p^{(1)}=4n-15.
\]

The strict line on the cluster surface has square \(-2\); its connected double cover is branched only at the two first exceptional branch curves, so it is rational. Its square on the resolved cover is \(-4\), which becomes \(-2\) after the two rational contractions. Thus the fixed canonical curve \(\theta\) has genus 0, square \(-2\), and
\[
\theta(K_X-\theta)=2p_a(\theta)-2-2\theta^2=2.
\]

The residual moving class is the pullback of \((n-4)H-(n-5)E_O\), which is free and nef. It has intersection 2 with \(\theta\). Consequently \(K_X\theta=0\), and \(K_X\Gamma\ge 0\) for every other irreducible curve \(\Gamma\), since it is a sum of that nef moving class and the effective \(\theta\). This verifies minimality rather than presuming that the contracted rational curves were the only possible \((-1)\)-curves.

\subsection{\texorpdfstring{Example 2: degree 10 and three collinear \([3,3]\) points}{Example 2: degree 10 and three collinear {[}3,3{]} points}}

Use \(D=3 A+H\) with \(r=3\). This is the promised free and big system giving an irreducible branch curve with precisely the required singularities. The constant count can also be completed. On this cluster surface \(K_W=-A\), so \(D-K_W=4 A+H\) is nef and big, and characteristic-zero vanishing gives \(H^1(D)=0\). Since \(D^2=46\) and \(DK_W=-12\), Riemann--Roch gives \(h^0(D)=30\), hence projective dimension 29, as printed.

For the subsystem consisting of twice \(a\) and an octic with three assigned tacnodes, the octic class is
\[
T=8H-2\sum(E_i+E_i')=2A+2H.
\]

Now \(T-K_W=3 A+2 H\) is nef and big, \(T^2=40\), and \(TK_W=-12\), so \(h^0(T)=27\), giving projective dimension 26. In subtracting \(2a\) from the degree-ten cluster class one must unload the old exceptional curves: if \(\widetilde a=H-\sum E_i\), then
\[
D-2\widetilde a=T+\sum(E_i-E_i').
\]

These fixed old exceptional components explain why twice \(a\) plus a tacnodal octic satisfies the virtual \([3,3]\) conditions. Comparing 29 with 26 alone does not rule out all branches containing \(a\) once; the free-system construction resolves that logical omission.

The cover has \(\chi=7-3=4\), \(K_X^2=8-3=5\), and canonical images equal to conics through the three collinear points, namely \(a\) plus arbitrary lines. Thus \(p_g=3\), \(q=0\), and \(p^{(1)}=6\). The line cover has four branch points---three from the first exceptional branch curves and one residual branch intersection---so its fixed component \(\theta\) is elliptic. Its resolved square is \(2(1-3)=-4\), increasing by 3 to \(-1\). Therefore \(\theta(K_X-\theta)=2\), exactly as stated.

The complete inverse image of \(a\) consists of \(\theta\) and three elliptic curves \(E_i^*\), each of square \(-1\), each meeting \(\theta\) once, and pairwise disjoint. Hence
\[
p_a(\theta+\sum E_i^*)=4,\qquad
(\theta+\sum E_i^*)^2=-1-3+6=2.
\]

The residual canonical system is the pullback of lines, so it is nef; \(K_X\theta=-1+2=1>0\), and \(K_X\) is nonnegative on all other curves. This proves that the resulting surface is minimal.

\subsection{\texorpdfstring{Example 3: degree 12 and four collinear \([3,3]\) points}{Example 3: degree 12 and four collinear {[}3,3{]} points}}

Take \(D=3 A\) with \(r=4\). The construction and local verification are identical. Canonical cubics through four collinear points contain \(a\); the residual conics have vector-space dimension 6. The source does not state the surface invariants here, but the same verified computation gives
\[
\chi=11-4=7,\quad p_g=p_a=6,\quad q=0,\quad
K_X^2=18-4=14,\quad p^{(1)}=15.
\tag{IV.18.6}
\]

The line cover is elliptic with four branch points. Its square is initially \(2(1-4)=-6\), and becomes \(-2\) after four contractions. The residual canonical conic system meets it in 4, giving \(\theta(K_X-\theta)=4\). The complete preimage of \(a\) is a star of five elliptic curves, with four edges; its arithmetic genus is 5 and its square is \(-2-4+8=2\). Nefness and minimality follow as in Example 2, now with \(K_X\theta=-2+4=2\).

\subsection{The irregular example in the footnote is also verifiable}

Choose a smooth conic \(Q=0\) and a quartic \(F=0\) transverse to it at eight distinct points, and take three distinct general parameters \(\lambda_j\). The degree-twelve branch
\[
B=\prod_{j=1}^3(F-\lambda_jQ^2)=0
\tag{IV.18.7}
\]
is the union of three smooth quartics in the pencil generated by \(F\) and \(Q^2\). They meet only at the eight base points, with common tangent and pairwise contact order 2. Thus the total branch has eight ordinary \([3,3]\) clusters and no further singularities. Canonical-resolution corrections give \(\chi=11-8=3\) and \(K_X^2=18-8=10\). Canonical cubics through the eight points contain \(Q\), since \(3\cdot 2<8\), and are \(Q\) times arbitrary linear forms. Therefore \(p_g=3\), \(q=1\), \(p_a=2\), and \(p^{(1)}=11\), all as printed.

The conic cover branches at eight points and has genus 3. Its square changes from \(-8\) on the resolved cover to 0 after the eight rational contractions. If \(H\) is the moving pullback of a line, \(K_X=\theta+H\), \(\theta H=4\), \(H^2=2\), and \(K_X^2=10\), confirming both the fixed curve and minimality.

The irrational base can be seen without invoking an unidentified theorem. In the function field of the double plane \(w^2=\prod(F-\lambda_j Q^2)\), put
\[
t=F/Q^2,\qquad u=w/Q^3.
\]

Then \(u^2=\prod(t-\lambda_j)\) defines a genus-one double cover of \(\mathbb P^1\), branched at the three \(\lambda_j\) and infinity. The generic quartic \(F-tQ^2\) is geometrically integral: general members of this pencil are smooth irreducible plane quartics. It remains geometrically integral after the extension of \(\mathbb C(t)\) by \(u^2=\prod(t-\lambda_j)\). Consequently the displayed elliptic function field is algebraically closed in the surface function field, so this is the full Stein-factor base, not merely a curve to which the surface maps. The text's reference to de Franchis is compatible with this calculation, but the book does not give the theorem or a reference, and we have not identified them.

\subsection{Canonical pencils and examples in the final edition}

The main-text claim that examples were not known at p.~158 is superseded by its own footnote naming Pompilj's 1948 examples. Burniat (1952, p.~1030) explicitly describes those regular double planes with canonical genus-two pencils and expands the range of examples. The commentary therefore does not report this as a present open problem or even an unresolved question in the final version of the book.

The numerical pencil bounds are correct on a minimal model. Write \(K_X=Z+sk\), where \(Z\) is fixed, \(p_a(k)=\pi\), and \(k^2=n\ge 0\). Intersecting with \(K_X\) gives
\[
K_X^2=s(2\pi-2-n)+\sum m_i(2p_a(\theta_i)-2-\theta_i^2).
\]

The fixed contributions are \(m_i K_X\theta_i\ge 0\). Moreover \(k(K_X-k)=2\pi-2-2 n\ge 0\). Thus \(n\le\pi-1\) and \(\pi\le K_X^2+1=p^{(1)}\), so \(n\le K_X^2\). The notation \(p^{(2)}=p^{(1)}-1\) on this page denotes canonical degree, not the bigenus \(P_2\).

\subsection{Boundaries of the verified examples}

The branch constructions above permit a finite further investigation: vary the prescribed infinitely near tangent directions and record the boundary cases in which directions coalesce, a line enters the branch, or additional singularities appear. Each branch multiplicity, discrepancy, and subsequent contraction must then be recomputed. This is a proposed extension of the verified generic calculations, not an assertion that their formulas remain valid at every boundary.

\section[Regolarità del sistema bicanonico]{Sulla regolarità del sistema bicanonico (pp.~158--162)}\label{enriques-iv-19}
\BookPages{sec.IV.19}{158}{On the regularity of the bicanonical system}

\subsection{The exact modern theorem and a noncircular proof}

Let \(X\) be a smooth minimal complex surface of general type with \(q=0\) and \(p_g=p>0\). Then every effective canonical divisor is numerically 2-connected, every effective positive multiple of \(K_X\) is numerically 1-connected, and
\[
H^1(mK_X)=H^2(mK_X)=0\qquad(m\ge2).
\tag{IV.19.1}
\]

Therefore
\[
\boxed{P_m=h^0(mK_X)=1+p+\binom m2K_X^2
=1+p+\binom m2\bigl(p^{(1)}-1\bigr)\quad(m\ge2).}
\tag{IV.19.2}
\]

The separate first plurigenus is \(P_1=p\). In particular \(P_2=p+p^{(1)}\), as the source correctly states.

Here is an intersection-theoretic proof of the connectedness step, which avoids first having to prove irreducibility of the bicanonical moving system. An effective nef divisor \(D\) with \(D^2>0\) is 1-connected; this is Reid's Lemma 3.11(i), also Mendes Lopes's Lemma 2.6. Suppose \(D=A+B\) and \(AB\le 0\). Put \(x=DA\ge 0\), \(y=DB\ge 0\), so \(x+y=D^2>0\). If \(x=0\), Hodge index implies \(A^2<0\), because a nonzero effective \(A\) cannot be numerically zero; but \(A^2=x-AB\ge 0\), a contradiction. Similarly \(y>0\). Hodge index now gives
\[
x^2\ge D^2A^2=(x+y)(x-AB)\ge(x+y)x,
\]
contradicting \(xy>0\). Thus \(AB>0\).

Apply this to \(D=m K_X\). For a canonical split \(K_X=A+B\), adjunction additionally gives
\[
AB=A(K_X-A)=2p_a(A)-2-2A^2,
\]
an even positive integer, hence at least 2. This argument is valid for nonreduced subcycles as well as reduced components. By §17, the divisor \((m-1)K_X\) has only constant global functions. Since \(q=0\), it follows that \(H^1(m K_X)=0\). Finally \(H^2(m K_X)=H^0((1-m)K_X)=0\), since a negative multiple of a nef big canonical class cannot be effective. Surface Riemann--Roch proves (IV.19.2).

In the complex setting the more general plurigenus identity is \(P_m=\chi(\mathcal O_X)+\binom m 2 K_X^2\) on every smooth minimal general-type surface for \(m\ge 2\), without the restriction \(q=0\): apply nef-and-big vanishing to \((m-1)K_X\). The elementary effective-divisor proof above uses \(q=0\) and \(p_g>0\); it does not prove the unrestricted statement. Conversely, its cohomological connectedness part is algebraic and does not intrinsically require characteristic zero once those hypotheses hold. No blanket claim about arbitrary positive-characteristic surfaces is being made.

\subsection{The formula for the plurigenera on p.~159}

The printed general formula is
\[
P_i=p+\frac{i(i-1)}2p^{(1)}.
\]

A different reading of \(p^{(1)}\) does not remove the difference, because the immediately preceding bigenus formula and the chapter's canonical-degree convention fix \(p^{(1)}=K_X^2+1\). For \(m\ge 3\), the printed expression exceeds the correct answer by \(\binom m 2-1\). For example, the verified degree-ten double plane of §18 has \(p=3\), \(K_X^2=5\), and \(p^{(1)}=6\). Its \(P_2=9\) agrees with the book, whereas \(P_3=19\); the printed general formula gives 21. So an example from the book itself shows the difference.

\subsection{The two arguments on bicanonical pencils}

The source first treats \(p\ge 2\). If a canonical moving pencil has general member \(C\) of genus \(\pi>1\), the adjunction restriction is complete because \(q=0\), and the system \(|K_X+C|\) has variable canonical intersections with \(C\) of degree \(2\pi-2>0\). This is the right geometric idea for ruling out composition of the bicanonical system with that pencil. The passage compresses the standard argument excluding every possible pencil; the independent proof of §20 below avoids this compression. The exclusion of an elliptic pencil is deferred in the source to later classification. On a minimal general-type model it follows immediately: an elliptic fiber \(F\) has \(F^2=K_X F=0\), incompatible with Hodge index and \(K_X^2>0\).

For \(p=1\), the assertion that the unique \(K_X\) decomposes into a fixed part and \(s\) half-fibers is not established. The next dimension estimate also uses the full-fiber genus for a half-fiber. If a resolved fiber is \(F=2 A\), \(F^2=0\), and \(p_a(F)=\pi\), then
\[
A^2=0,\qquad K_X A=\pi-1,\qquad
p_a(A)=\frac{\pi+1}{2},
\]
which is not \(\pi\). This arithmetic diagnosis does not, by itself, validate the earlier half-fiber decomposition. The general theorem is true, but this printed proof is incomplete.

The long footnote supplies a second approach. Its intersection identity
\[
2K_X^2=\sum m_i(2\rho_i-2-\nu_i)
+s(2\pi-2-n)
\]
is correct; nefness makes the fixed terms nonnegative. For a nonspecial complete pencil \(C\), Riemann--Roch gives \(p+n-\pi+1\le 1\), so \(n\le\pi-p\le\pi-1\). The text has the strict inequality \(n<\pi-1\). With \(\le\) the intended contradiction still follows for \(\pi>2\): one gets \(s(\pi-1)\le 2 K_X^2\), hence \(s\le K_X^2\), while \(\dim|2 K_X|\ge p+K_X^2>s\).

When the pencil is special and \(C\) is contained in \(K_X\), the footnote asserts the same weak bound by using \(|2C|\subset|K_X+C|\), but does not fully write the dimension argument. The independent connectedness and dualizing-sheaf proof below supplies the final theorem without requiring that compressed step.

The remaining genus-two case imports a double-plane normal form with specified elementary singularities. That classification is not established in these pages. More seriously, the existence of one doubled canonical member does not by itself show that the fixed plane part of the whole bicanonical system has even multiplicities: multiple-fiber and vertical contributions require separate control. The subsequent deduction \(s=2 h\), \(h\ge 1\Rightarrow p_g>1\), is conditional on that unproved bookkeeping. These are precise limits of these pages, not counterexamples to the bicanonical theorem.

\subsection{The proof of connectedness with a fixed subcycle}

Given an irreducible general moving bicanonical member, any nonpositive split of \(2 K_X=L+C\) has one side supported in the fixed part \(L\). The descent of §17 permits a 1-connected such subcycle \(D\). Let \(\rho=p_a(D)\ge 0\), \(\nu=D^2\). The displayed calculation is correct:
\[
D(2K_X-D)=4\rho-4-3\nu\le0,
\qquad \nu\ge\frac43(\rho-1).
\tag{IV.19.3}
\]

The nonnegativity of \(\rho\) follows from the source's valid induction using Franchetta's Theorem II; alternatively \(h^0(\mathcal O_D)=1\) makes \(\rho=h^1(\mathcal O_D)\ge 0\).

The two low-genus cases admit short rigorous replacements. If \(\rho=0\), integrality gives \(\nu\ge-1\), while nefness gives \(0\le K_X D=-2-\nu\), hence \(\nu\le-2\), contradiction. This avoids calling a reducible or nonreduced genus-zero cycle an irreducible exceptional curve. If \(\rho=1\), nefness and (IV.19.3) force \(\nu=K_X D=0\); Hodge index excludes a nonzero effective cycle of square zero orthogonal to a nef big \(K_X\). The source instead infers an elliptic pencil, but does not establish movement of \(D\), so its inference needs this repair.

For \(\rho>1\), (IV.19.3) gives \(\nu>\rho-1\). The source assigns speciality index \(i(D)=p\). That equality is unnecessary and is not justified for a subcycle of the fixed divisor of \(|2 K_X|\), especially with multiplicities. The always-valid injection \(H^0(K_X-D)\hookrightarrow H^0(K_X)\) gives \(i(D)\le p\). Hence
\[
\dim|D|\ge p+\nu-\rho+1-i(D)
\ge\nu-\rho+1>0.
\]

Replacing \(D\) by a different linearly equivalent effective divisor inside a complete bicanonical member contradicts its being fixed. Thus this part of Enriques's approach can be repaired economically. The direct nef-and-big proof above is shorter and avoids relying on the preceding pencil argument.

\subsection{Why purity and minimality are mathematically essential}

Let \(f:\widetilde X\to X\) blow up \(t\ge 1\) points of a smooth minimal regular general-type surface. Then
\[
K_{\widetilde X}^2=K_X^2-t,\qquad
P_m(\widetilde X)=P_m(X),\qquad
\chi(\mathcal O_{\widetilde X})=\chi(\mathcal O_X).
\]

Pluricanonical forms acquire the prescribed exceptional factors, so the dimensions of their spaces remain birationally invariant. But the Riemann--Roch polynomial on the new surface decreases by \(\binom m 2 t\). Since \(H^2(m K_{\widetilde X})=0\) for \(m\ge 2\), comparison gives the exact defect
\[
\boxed{h^1(mK_{\widetilde X})=\binom m2t\qquad(m\ge2).}
\tag{IV.19.4}
\]

Thus even though the plurigenera are unchanged, the full canonical multiples on the blowup are superabundant. Statements about the pure system cannot be extended to arbitrary blowups by treating minimality as a cosmetic choice. Formula (IV.19.4) is a consistency check derived directly from birational invariance and Riemann--Roch.

\section[Irriducibilità del bicanonico]{Nota sulla irriducibilità del sistema bicanonico (pp.~162--163)}\label{enriques-iv-20}
\BookPages{sec.IV.20}{162}{Note on the irreducibility of the bicanonical system}

The author explicitly limits the argument to a reduced canonical divisor. This limitation must be retained. Its first dimension calculation is sound whenever \(K_X=K_1+K_2\), \(K_1\) is integral, \(K_2\) is connected, and \(n=K_1 K_2\ge 2\):
\[
p_a(K_X)=\pi_1+\pi_2+n-1,\qquad
\dim|2K_X|-\dim|K_X+K_2|=\pi_1+n-1>0.
\]

Thus \(K_1\) is not fixed. The restriction to \(K_1\) has degree \(2\pi_1-2+n\ge 2\pi_1\), so its completeness does imply base point freeness on this integral curve; completeness alone, without the degree bound, would not suffice.

Two combinatorial steps are not justified in these pages. First, it chooses an irreducible component of minimum boundary and says the residual remains connected. Theorem II in §17 minimizes over connected subcurves, which need not be irreducible. A general weighted graph can be 2-connected in the numerical edge-cut sense and still have its minimum-degree vertex be a cut vertex: take two copies of a complete four-vertex graph, all edge weights 2, joined to a new central vertex by one weight 2 edge to each copy. The center has degree 4, all other vertices have degree at least 6, and its removal disconnects the graph. \textbf{This is only a diagnostic of the general graph inference; it is not asserted to occur as an effective canonical divisor with nef big \(K_X\), and no canonical counterexample is claimed.} Additional canonical intersection theory might rule out such a configuration, but that argument is absent here. A noncut component does exist by the reduced graph lemma, so minimum boundary is not needed for the first step.

Second, removing rational one-point ``handles'' from a general connected curve need not leave a 2-connected core: separating positive-genus subcurves are possible. The propagation of a fixed handle to a base point on the previously removed component also needs more geometric detail. Again these observations identify missing justification in these pages, not an established counterexample to the special canonical assertion. Mendes Lopes (1996) gives a later systematic treatment of adjoints and rational-chain obstructions; it is not necessary to reconstruct Enriques's peeling procedure to settle the theorem.

A complete modern proof covers nonreduced canonical divisors as well. Catanese, Franciosi, Hulek, and Reid (1999, Theorem 3.3, pp.~194--195) prove that the dualizing sheaf of a numerically 2-connected Gorenstein curve is globally generated unless the curve is \(\mathbb P^1\). Their proof uses duality and factorization through a subcurve: a hypothetical base-point obstruction factors through a generically injective map on a subcurve \(B\); for a proper subcurve, numerical 2-connectedness gives a degree gap at least 2, which cannot be consumed by a length-one base point. The remaining whole-curve case forces the exceptional rational curve. This is exactly the nonreduced case for which the classical argument lacks a proof.

Choose any effective \(D\in|K_X|\). It is a Cartier divisor on a smooth surface, hence Gorenstein; the previous section proves it numerically 2-connected. Its arithmetic genus is \(K_X^2+1\ge 2\), so the rational exception is impossible. Adjunction identifies
\[
\omega_D\simeq\mathcal O_D(2K_X).
\]

Moreover
\[
0\to\mathcal O_X(K_X)\to\mathcal O_X(2K_X)
\to\omega_D\to0
\]
is surjective on global sections because \(H^1(K_X)=q=0\). Thus \(|2 K_X|\) has no base point on \(D\). Outside \(D\), the square of the canonical section defining \(D\) is nonzero, so it has no base point there either. This proves global generation, stronger than absence of fixed components. The same restriction argument appears at the beginning of §6 in Catanese et al.~(1999, p.~206); their later embedding conclusions have stronger hypotheses, which are not being imported into this elementary base-point argument.

Finally \((2 K_X)^2>0\), so the associated morphism has two-dimensional image. Bertini gives a smooth general member, and numerical 1-connectedness makes it connected; a smooth connected curve is irreducible. Thus the general pure bicanonical member is irreducible under the hypotheses of §§19--20, without the source's reducedness restriction and without circularly assuming bicanonical irreducibility to prove canonical connectedness. This conclusion does not assert that the bicanonical map is an embedding or even birational.

\section[Generi di una superficie spezzata]{Generi di una superficie spezzata (pp.~163--165)}\label{enriques-iv-21}
\BookPages{sec.IV.21}{163}{The genera of a reducible surface}

\subsection{The model must be specified before invariants are compared}

The source discusses a projected surface with historical ``normal singularities,'' its limiting apparent double curve, and two components \(Y_1,Y_2\) glued through a further curve \(C\). The degree-\(\delta\) common part of the projected double locus is not automatically the same as the intrinsic gluing/conductor curve. On an arbitrary reducible or nonnormal surface these data can carry multiplicities and embedded structure; numerical formulas cannot be inferred from the reduced supports alone.

The existence of a positive-degree connecting curve is justified in the source by degeneration of plane sections. It relies on the particular connected projective degeneration and the cited degeneration principle. It is not an assertion that every unrelated reducible surface has a positive-dimensional intersection between components.

A clean modern setting is a projective reduced surface \(X_0=X_1\cup_CX_2\), with \(X_i\) smooth and \(C\) a smooth connected curve embedded as a Cartier divisor in both, locally a double normal crossing. Write \(\pi=g(C)\), \(n_i=C^2_{X_i}\), and \(p_i=\chi(\mathcal O_{X_i})-1\). This is an intrinsic gluing statement. To identify these numbers with those of a smooth nearby fiber, additionally assume a proper flat family. To identify canonical squares, require a compatible relative Gorenstein structure, or more generally an integer \(r>0\) for which \(\omega_{\mathcal X/T}^{[r]}\) is invertible and restricts to \(\omega_{X_t}^{[r]}\) on every fiber; flatness of the underlying schemes alone does not supply an arbitrary canonical-divisor comparison. The Stacks Project, Tag 0CBN, supplies the precise normal-crossing definition, and Tag 0B9T gives local constancy of Euler characteristic for proper flat families.

\subsection{Arithmetic genus and virtual dimension}

The exact sequence
\[
0\to\mathcal O_{X_0}\to
\mathcal O_{X_1}\oplus\mathcal O_{X_2}
\to\mathcal O_C\to0
\tag{IV.21.1}
\]
gives
\[
\chi(\mathcal O_{X_0})=\chi(\mathcal O_{X_1})+
\chi(\mathcal O_{X_2})-\chi(\mathcal O_C).
\]

Substituting \(\chi(\mathcal O_C)=1-\pi\) and \(p_a=\chi-1\) yields exactly
\[
\boxed{p_a(X_0)=p_1+p_2+\pi.}
\tag{IV.21.2}
\]

No regularity assumption on \(X_i\) occurs. In particular \(p_i\) cannot be replaced by \(p_g(X_i)\) when the components are irregular. The same Euler-characteristic inclusion-exclusion principle extends to higher dimensions; for unions with more components, higher intersections contribute alternating terms, and the sign convention for arithmetic genus must be respected.

Enriques's virtual count is consistent with this intrinsic proof. Adjoint hypersurfaces of degree \(m_1+m_2-4\) restrict to \(K_{X_1}+C\), with virtual projective dimension \(p_1+\pi-1\). The kernel containing \(Y_1\) consists of residual adjoints to \(Y_2\), with virtual projective dimension \(p_2-1\). Adding image and kernel vector-space dimensions introduces the extra 1 for projective dimensions, giving \(p-1=p_1+p_2+\pi-1\). At p.~165 the author explicitly acknowledges possible failure of actual restriction surjectivity and says that virtual dimensions, or high-degree adjoints, are intended. The Euler-characteristic formulation validates this distinction without presuming surjectivity. A general deformation claim would still need the flatness and conductor hypotheses just stated.

\subsection{Canonical square and the linear-genus formula}

For a double normal crossing, the dualizing sheaf restricts as
\[
\omega_{X_0}|_{X_i}\simeq\omega_{X_i}(C).
\tag{IV.21.3}
\]

Locally this is the residue description on \(xy=0\); the logarithmic poles on the two branches have opposite residues along the common curve. Equivalently it follows from Cartier-divisor adjunction, whose duality formulation is given in the Stacks Project, Tag 0B4A. The canonical square is therefore the sum of the two component squares:
\[
\begin{aligned}
K_{X_0}^2
&=(K_1+C)^2+(K_2+C)^2\\
&=K_1^2+K_2^2+2(K_1C+K_2C)+n_1+n_2\\
&=K_1^2+K_2^2+8\pi-8-n_1-n_2,
\end{aligned}
\tag{IV.21.4}
\]
because \(K_i C=2\pi-2-n_i\). Consequently, if \(p_i^{(1)}=K_i^2+1\) refers to the actual component models being glued,
\[
\boxed{p^{(1)}(X_0)=p_1^{(1)}+p_2^{(1)}+
8\pi-n_1-n_2-9.}
\tag{IV.21.5}
\]

The arithmetic checks in the text agree. On \(X_i\),
\[
p_a(K_i+C)=p_i^{(1)}+3\pi-3-n_i.
\]

Adding these two genera and the common canonical degree \(2\pi-2\), then subtracting 1, yields (IV.21.5). If \(\pi=0\), however, \(2\pi-2=-2\) is not an actual count of points in a canonical group. That part of the geometric language must be read virtually, or replaced by the canonical-square computation, which remains valid. The \(m_1+m_2+ +4\) on p.~165 is a misprint; the adjoint order is \(m_1+m_2-4\).

The words ``linear genus'' do not mean that the actual \(K_i^2+1\) in (IV.21.5) can be replaced by the birationally invariant value of a minimal model: blowing down curves in a component changes both its canonical class and the embedding/normal bundle of the gluing curve. Those adjustments have to be tracked explicitly. Likewise a normalization formula for an arbitrary nonnormal surface needs its complete conductor, not just the reduced intersection curve.

\subsection{A smoothing constraint and an independent numerical test}

If the total space of a semistable smoothing is smooth along \(C\), then
\[
N_{C/X_1}\otimes N_{C/X_2}\simeq\mathcal O_C,
\qquad n_1+n_2=0.
\tag{IV.21.6}
\]

Indeed \(X_1+X_2\) is the principal central fiber, and restricting its line bundle to \(C\) gives the tensor-product relation. This is an additional smooth-total-space condition, not a requirement for the abstract gluing identity (IV.21.4), and not a consequence of flatness alone.

As an explicit consistency test, degenerate a smooth quadric in \(\mathbb P^3\) to two planes meeting in a line. Each plane has \(p_i=0\), \(K_i^2=9\), and \(p_i^{(1)}=10\); the line has \(\pi=0\) and \(n_1=n_2=1\). Formula (IV.21.2) gives 0, and (IV.21.5) gives
\[
10+10-1-1-9=9,
\]
so \(K_X^2=8\), the correct square for a smooth quadric. The family can be written \(xy=tq(z,w)\), with a square-free binary quadratic \(q\). Its total space is singular at the two zeros of \(q\) on the common line, which explains why \(n_1+n_2=2\) does not contradict (IV.21.6). It is nevertheless a flat Gorenstein hypersurface family, so the invariant comparison is legitimate. This is an original consistency check, not an example from the source.

\Entry{comm}{9}\chapter{Invarianti numerici e piani multipli}
\label{cp1-ch-v}\ChapterEnglish{Numerical invariants and multiple planes}

Chapter V (pp.~167--215) connects the canonical invariants with singular members of pencils, ordinary projections, and branched covers, before turning to the dimension of families of surfaces. The distinctions established in the preceding chapters remain essential: invariants of a specified smooth model must be separated from invariants of its minimal model; an actual family must be separated from its infinitesimal characteristic system; and linear equivalence must be separated from numerical equivalence.

We work over \(\mathbb C\). On a smooth projective surface \(X\) put \(q=h^1(X,\mathcal O_X)\), \(p_g=h^0(X,K_X)\), \(p_a=p_a(X)=\chi(\mathcal O_X)-1=p_g-q\), and \(\lambda=p^{(1)}=K_X^2+1\). Unless minimality is expressly imposed, the last quantity belongs to the chosen model. Write \(e(X)\) for its topological Euler characteristic and \(P_m=h^0(X,mK_X)\) for its plurigenera. When \(H\) is a smooth general member of the system under discussion, \(H^2=n\), \(g(H)=\pi\), and \(K_X H=2\pi-2-n\). A ramification divisor lies on the covering surface; a branch curve lies on the target. Every count below uses intersection or local singularity multiplicities unless genericity makes it an ordinary count of distinct objects. In particular, the book's cusp-count symbol \(\chi\) is replaced by \(c\) when a holomorphic Euler characteristic occurs nearby.

The modern identities used here are adjunction, surface Riemann--Roch, duality, and the blowup formulas already established in the commentary; Beauville (1978, Theorems I.11--I.12 and Sections I.14--I.17) and Reid (1996, Sections A.10--A.12 and B.9) give the general framework. For the exact-sequence derivation of Riemann--Roch see also Brosnan (n.d., Theorem 3.4), referring to Hartshorne (1977, Theorem V.1.6). Enriques provides substantial comparison arguments in the first half of this chapter. The existence theorem for covers has a compressed sufficiency proof, while the stronger classical moduli calculation explicitly depends on an unproved working hypothesis. The sections below keep the two apart.

\section{L'invariante di Zeuthen--Segre}
\label{cp1-v-1}
\BookPages{sec.V.1}{167}{The Zeuthen--Segre invariant}

\subsection{Pencils and Euler defects}

Resolve the base scheme of a pencil on \(X\) by \(b\) point blowups, producing \(f:\widetilde X\to\mathbb P^1\) with smooth connected generic fibre \(F\) of genus \(g\). For every singular fibre define
\[
\Delta_t=e((F_t)_{\mathrm{red}})-(2-2g).
\]

Then
\[
I(X):=e(X)-4=\sum_t\Delta_t-b-4g. \tag{V.1.1}
\]

For a Lefschetz pencil with distinct simple base points and one node in each singular fibre, \(b=n\) and every \(\Delta_t=1\); this is precisely \(I=\delta-n-4\pi\) on p.~167. ``Relative invariant'' means that \(I\) belongs to a smooth model and changes under blowup. It does not mean a new birational invariant. The introductory claim that it is expressible using \(p_a,p^{(1)}\) is proved later, not here.

\subsection{Segre's comparison and its hypotheses}

On pp.~168--169 he reproduces Segre's comparison of two pencils. Put \(s=C_1C_2\), let \(L\) be their tangency locus, and use the normalizations whenever needed. A general \(C_i\) meets \(L\), outside its own base points, in the ramification divisor of the map to the other pencil; Riemann--Hurwitz gives degree \(2s+2\pi_i-2\). The two induced maps \(L\to\mathbb P^1\) therefore have total ramification
\[
4s+4(\pi_1-1)+2g(L)-2=\delta_1+\tau+n_2,
\] \[
4s+4(\pi_2-1)+2g(L)-2=\delta_2+\tau+n_1.
\]

Here \(\tau\) counts the common third-order tangencies. The terms are justified individually: nodal members of the first pencil, the common third-order contacts, and the base points of the other pencil. Subtraction cancels both \(g(L)\) and \(\tau\). This proves the invariant for pencils in the stated general position. Enriques cites Zeuthen (1871) for the original character and C. Segre (1896) for this comparison.

The argument needs the stated generic relative position, simple ramification in the auxiliary maps, and correct multiplicities at nongeneric contacts. It is not a proof that an unweighted count of singular members is invariant for every pencil. The ``continuity'' passage concerning infinitely near bases on p.~169 is a sketch; resolving the pencil and using (V.1.1) makes its content precise. The number of blowups is not the scheme length \(\sum m_i^2\) of a multiple base scheme. Enriques's convention for ``effective'' and infinitely near bases must be followed together with his corrections to \(\delta\), rather than extracting \(n\) alone and treating it as \(H^2\).

At an ordinary base point of multiplicity \(r\) with varying tangents, Enriques's auxiliary net has Jacobian multiplicity \(3r-1\); subtracting the member of the second pencil leaves multiplicity \(2r-1\) on the two-pencil Jacobian. The relevant intersection with a first-pencil member has multiplicity \(2r\), and after the ramification correction the base point still contributes one to the comparison. These local computations are sketched on pp.~168--169 and require the ordinary moving-tangent hypothesis. They do not identify a multiple base point with \(r^2\) distinct blowups. In the simplest infinitely near example on p.~169, all members have a prescribed common tangent at a simple base point; the two successive nodal degenerations at that point and its first neighbour add two to the relevant count. Resolution explains this convention without appealing only to continuity.

\subsection{An intrinsic proof and singularity weights}

Outside finitely many critical values the map is a differentiable fibre bundle. Additivity of Euler characteristic gives
\[
e(\widetilde X)=2(2-2g)+\sum_t\Delta_t.
\]

Every point blowup increases \(e\) by one; substitution proves (V.1.1). For an isolated reduced plane-curve singularity the local contribution is its Milnor number. An ordinary \(r\)-fold point has \(r\) smooth transverse branches and
\[
\mu=2\delta_{\rm loc}-r+1=r(r-1)-r+1=(r-1)^2.
\]

This proves the multiplicity asserted on p.~169. The adjective ``ordinary,'' or equivalently the generic transversal-branch assumption expressed by Enriques's ``in generale,'' matters: a cusp and a node are both double points but have different Milnor numbers. An arbitrary multiplicity-\(r\) point need not have contribution \((r-1)^2\).

For a generic degree-\(a\) pencil on \(\mathbb P^2\), the base count is \(a^2\), the generic genus is \((a-1)(a-2)/2\), and the nodal contribution is \(3(a-1)^2\). Substitution gives \(I(\mathbb P^2)=-1\) for every \(a\). This provides a check of both the normalization of \(I\) and the distinction between point multiplicity and singular-fibre weight.

\subsection{Reducible and multiple fibres}

The double-component calculation on pp.~170--171 is more explicit than the general formula subsequently quoted. Write a fibre without base points as \(2A+B\), put \(g(A)=\rho\), \(AB=i\), and \(C_2A=\sigma\) for the comparison pencil. The two-pencil Jacobian contains \(A\); write \(L_1\) for its residual curve. The two series on its normalization have degrees \[
m_1=2s+2\pi_1-2,\qquad m_2=2s+2\pi_2-2-\sigma.
\] The first ramification count comprises the ordinary nodal members \(\bar\delta\), the common third-order contacts \(\tau\), the \(n_2\) bases of the comparison pencil, twice the \(i\) intersections with \(B\), and \(2\sigma+2\rho-2\) ramification points on \(A\). Consequently \[
\begin{aligned}
2m_1+2g(L_1)-2&=\bar\delta+\tau+n_2+2i+2\sigma+2\rho-2,\\
2m_2+2g(L_1)-2&=\delta_2+\tau.
\end{aligned}
\] Elimination gives \[
\bar\delta-4\pi_1+2\rho-2+2i=\delta_2-n_2-4\pi_2,
\] so the special fibre replaces \(2\rho-2+2i\) nodal contributions. The method is credited to Castelnuovo and Enriques (1901). The extension from the double component to a component of multiplicity \(h\) is sketched; the fully general formula is quoted from the sources named below.

For a fibre \(F_0=\sum_i m_iD_i\) whose reduced components are smooth and meet transversely, with no triple intersections, write \(g_i=g(D_i)\), \(a_{ij}=D_iD_j\), and sum over unordered pairs \(i<j\). Enriques's Godeaux formula is
\[
\Delta_0=\sum_i(m_i-1)(2g_i-2)
 +\sum_{i<j}a_{ij}(m_i+m_j-1). \tag{V.1.2}
\]

It includes \(2A+B\), for which the contribution is \(2g(A)-2+2i\), and \(hA+B\), for which it is \((h-1)(2g(A)-2)+hi\), provided the residual intersections and components satisfy the same assumptions. These are weighted Euler defects, not literal counts of distinct singular fibres.

Here is a proof not requiring a deformation to nodal fibres. The fibre equations \(F_0D_i=0\), adjunction, and \(K_X F_0=2g-2\) give
\[
2g-2=\sum_i m_i(2g_i-2)+\sum_{i<j}(m_i+m_j)a_{ij}.
\]

On the other hand \(e((F_0)_{\rm red})=\sum_i(2-2g_i)-\sum_{i<j}a_{ij}\). Subtracting \(2-2g\) gives (V.1.2). Enriques provides the two-pencil calculation for a double component on pp.~170--171, sketches the extension to multiplicity \(h\), and cites Godeaux (1920; 1934) and Campedelli (1934) for the general formula. His residual-intersection count on p.~170 must be \(C_2L_1\); the text has \(C_2L\).

For a node on \(D_i\), use either its geometric genus and add \(2m_i-1\), or its arithmetic genus and add one. These two rules agree because a node lowers geometric genus by one. For more general singularities one must use the local delta invariant and the number of branches; the ``add one'' rule does not hold for all double points. A convenient generalization, derived here, is the correction \(2m_i\delta_p-(r_p-1)\) when the component's geometric genus is used. Blowups first reduce more complicated intersections and base clusters to a configuration where the same Euler-characteristic calculation applies.

A smooth multiple elliptic fibre has Euler defect zero, whereas a nodal elliptic fibre has defect one. Thus a generic genus-one pencil on a K3 surface has total defect \(24\). More generally these weights can include zero contributions; they are not a list of positive numbers of distinct members. This is the uniform interpretation needed in both Sections 1 and 2.

\section{Fascio irrazionale}
\label{cp1-v-2}
\BookPages{sec.V.2}{172}{Irrational pencil}

For a fibration \(f:X\to B\) over a smooth curve of genus \(b\), with connected generic fibre genus \(g\), the exact formula is
\[
e(X)=4(b-1)(g-1)+\sum_t\Delta_t,
\qquad
I(X)=\sum_t\Delta_t+4(b-1)(g-1)-4. \tag{V.2.1}
\]

This follows from the same Euler-characteristic proof. Enriques alternatively composes \(f\) with a simply branched degree-\(a\) map \(B\to\mathbb P^1\). Such a map can be obtained from a sufficiently ample pencil; his suggested degree \(b+1\) follows from the existence of suitable divisors on a curve. The generic fibre of the composite is a disjoint union of \(a\) fibres of \(f\), and its \textbf{arithmetic} genus is
\[
\Pi=ag-a+1.
\]

It may be disconnected, so this expression is not the genus of a connected Riemann surface. The \(2a+2b-2\) simple ramification points of \(B\to\mathbb P^1\) produce fibres containing a double component; each has defect \(2g-2\). Thus
\[
I=\Delta+(2g-2)(2a+2b-2)-4(ag-a+1),
\]
which simplifies to (V.2.1). On p.~173 the printed first factor is \(\pi-2\), whereas both the preceding sentence and the simplification require \(2\pi-2\). This is a misprint, and the theorem holds with the correction.

\section[Zeuthen--Segre e i generi]{Espressione dell'invariante di Zeuthen--Segre per mezzo dei generi}
\label{cp1-v-3}
\BookPages{sec.V.3}{173}{The Zeuthen--Segre invariant expressed by the genera}

\subsection{Noether's formula and the choice of model}

A blowup changes \(I\) by \(+1\) and \(\lambda=K_X^2+1\) by \(-1\). Hence \(I+\lambda\) is birationally invariant. Noether's formula is
\[
K_X^2+c_2(X)=12\chi(\mathcal O_X),
\qquad I+\lambda=12p_a+9. \tag{V.3.1}
\]

The modern proof is Hirzebruch--Riemann--Roch applied to \(\mathcal O_X\): the degree-two Todd term is \((c_1^2+c_2)/12\); \(c_1(T_X)^2=K_X^2\), and Chern--Gauss--Bonnet identifies \(c_2\) with \(e(X)\). The same expansion applied to \(\mathcal O_X(D)\) yields
\[
\chi(\mathcal O_X(D))=\chi(\mathcal O_X)+\tfrac12D(D-K_X).
\]

This explains exactly what the historical arithmetic genus measures. It does not replace \(p_a\) by \(p_g\) on irregular surfaces.

\subsection{The ordinary-projection calculation}

The classical proof, credited to Bonnesen (1906), assumes an ordinary projection to a degree-\(n\) surface in \(\mathbb P^3\), with an irreducible ordinary double curve of degree \(d\), normalization genus \(\rho\), ordinary triple points \(t\), and pinch points \(\tau\). Let \(\Delta\subset X\) be the conductor curve, \(\Pi\) its normalization genus, \(H\) a hyperplane section of genus \(\pi\), and \(J=3H+K_X\) the ramification curve of a general projection to the plane. The seven relations being used are
\[
\begin{aligned}
I&=\delta-n-4\pi,\\
\delta+\tau&=3n+12(\pi-1)+\lambda-1,\\
d&=\tfrac12(n-1)(n-2)-\pi,\\
2(\Pi+3t)-2&=2(n-4)d,\\
2\Pi-2&=2(2\rho-2)+\tau,\\
2n^2-7n+15+2\pi(n-7)-\lambda-\tau&=(n-2)d-3t,\\
p_a&=\binom{n-1}{3}-(n-4)d+2t+\rho-1.
\end{aligned} \tag{V.3.2}
\]

Here \(\delta\) is the degree of the dual surface, counted by the nodal members of a general hyperplane pencil. The first relation is the pencil formula. The second is \(J^2-\tau=\delta\). The third is the plane-section genus formula. The fourth uses \(\Delta+K_X\sim(n-4)H\), \(H\Delta=2d\), and adjunction, since \(p_a(\Delta)=\Pi+3t\). The fifth is Riemann--Hurwitz for the double covering of the normalized double curve. For the sixth, \(J\Delta=(n-2)d-3t+\tau\), obtained by the second polar, while direct intersection gives
\[
J\Delta=(3H+K_X)((n-4)H-K_X)
=2n^2-7n+15+2\pi(n-7)-\lambda.
\]

The seventh can be made precise through the conductor exact sequence. Locally at an ordinary triple point the double curve has three spatial branches and delta invariant two; its arithmetic genus is \(\rho+2t\). The conductor curve has three ordinary nodes over each such point, so its arithmetic genus is \(\Pi+3t\). The conductor sequence gives \(\chi(\mathcal O_X)=\chi(\mathcal O_F)+\chi(\mathcal O_\Delta)-\chi(\mathcal O_D)\). Inserting these genera and the fourth equation yields exactly the final equation of (V.3.2). Thus the triple-point corrections have a specific algebraic explanation. Eliminating \(d\) also gives the source's alternative expression \[
p_a=\frac{(n-1)(n-2)(9-2n)}6+\pi(n-4)+2t+\rho-1.
\]

The displayed expansion of \(J\Delta\) on p.~175 leaves out \(-\lambda\), and equation (6) there reads \(2n^2+n+14+2\pi(n-7)-\lambda=(n-2)d-3t\), which does not agree with the calculations before it; the sixth line of (V.3.2) has to take its place. The cross-reference for \(d\) should be to equation (3), not (2), and the list of ``seven characters'' on p.~176 leaves out \(d\).

Solving the corrected equations gives
\[
\begin{aligned}
\delta&=n+4\pi-\lambda+12p_a+9,\\
\rho&=\tfrac12(n^2-7n+48)+(n-12)\pi+9p_a-2\lambda,\\
\Pi&=n^2-6n+2(n-10)\pi+12p_a-3\lambda+36,\\
t&=\tfrac16(n^3-9n^2+26n-78)-(n-8)\pi-4p_a+\lambda,\\
\tau&=2n+8\pi-12p_a+2\lambda-22.
\end{aligned} \tag{V.3.3}
\]

These are the five formulas printed on p.~176; they agree with the system (V.3.2). Consequently \(I=12p_a-\lambda+9\), \(2n+8\pi-\tau=12p_a-2\lambda+22\), and \(2\delta-\tau=36p_a-4\lambda+40\). The last two are relative invariants of the surface expressed using a generic three-dimensional system. Their geometric counting interpretations require the ordinary-projection assumptions. They are not additional independent Chern numbers. In the geometric interpretation on p.~177, \(\tau\) counts the relevant double-base pencils in a generic three-dimensional system; the ordinary projection and the discriminant incidence supply the required multiplicities. This statement is presented without a separate proof there.

\subsection{The plane and ruled surfaces}

A general conic pencil on \(\mathbb P^2\) has four base points, genus zero, and three nodal reducible members; hence \(I=-1\), \(p_a=0\), and \(\lambda=10\), consistently with \(K_X^2=9\). A relatively minimal ruled surface over a genus-\(b\) curve has \(e=4-4b\), \(I=-4b\), \(p_a=-b\), and \(\lambda=9-8b\). ``Absolute linear genus'' for rational surfaces requires particular care: different minimal rational models need not have the same \(K_X^2\). The numerical calculations here are for the specified plane or ruled model.

\section{Curve cuspidate di una rete}
\label{cp1-v-4}
\BookPages{sec.V.4}{177}{The cuspidal curves of a net}

For a sufficiently general net in a sufficiently ample linear system \(H\), whose singular members have the expected stable singularities, the number of cuspidal members is
\[
i=24(p_a+\pi)=24\chi(\mathcal O_X)+12H(H+K_X). \tag{V.4.1}
\]

Enriques works on the ordinary projected surface. Its parabolic curve has class \(P=8H+4K_X\), and the cusp count is \(JP-2\tau\), because a pinch point lies simply on \(J\) and doubly on the parabolic divisor, contributing two to that intersection. Expanding,
\[
JP=24n+20(2\pi-2-n)+4\lambda-4,
\]
and substituting the last formula in (V.3.3) proves (V.4.1). The Hessian has degree \(4n-8\), and subtracting its fourfold double-curve contribution gives \(P\sim4K_X+8H\). The footnote gives a second route: the Jacobian of the polar net is \(J_2=P+H\), whereas its class is \(3J+K_X=9H+4K_X\).

The intermediate sentence on p.~178 does not hold for an arbitrary isolated biplanar double point, whose Hessian need not have order four. For example, the homogeneous cubic \(F=uxy+z^3\) has Hessian determinant \(12uxyz\), of local order three at \([0:0:0:1]\). The calculation must retain the surrounding assumption that the point lies on an ordinary double \textbf{curve}. This is a missing local hypothesis, not a counterexample to (V.4.1). The prime on one \(F\) in the Hessian does not mean a different function; the matrix is the symmetric matrix of second derivatives of one polynomial.

Enriques proves the formula for nets embedded in a three-dimensional system, and only sketches extension by adjoining an auxiliary fixed component. A modern intrinsic formulation is the universal \(A_2\)-locus calculation for the first jets of sections: its degree is \(12H^2+12HK_X+2K_X^2+2c_2\), which equals (V.4.1) by Noether. Here is the intrinsic calculation explicitly. On \(X\times\mathbb P^2\), the universal first jet of \(H\) cuts the incidence curve \(Z\) of singular members. With \(h=c_1(\mathcal O_{\mathbb P^2}(1))\), \[
[Z]=c_3(J^1H\otimes\mathcal O(1))
=c_1(J^1H)h^2+c_2(J^1H)h,
\] where \(c_1(J^1H)=K_X+3H\) and \(c_2(J^1H)=c_2(X)+2K_X H+3H^2\). On \(Z\), degeneracy of the Hessian is a section of the line bundle of class \(2K_X+2H+2h\). Its degree is \[
2(K_X+3H)(K_X+H)+2(c_2+2K_X H+3H^2)
=2K_X^2+12K_X H+12H^2+2c_2.
\] For a generic transverse incidence problem, these are precisely the ordinary cuspidal members; Noether gives (V.4.1). This supplies the calculation rather than merely naming a universal formula.

The general-position condition is essential. A deliberately special net, a net composed with a pencil, or a non-simple cover does not have this literal unweighted cusp count.

\section{Notizia storica}
\label{cp1-v-5}
\BookPages{sec.V.5}{180}{Historical note}

This section supplies historical attributions, not a new proof. Enriques credits Zeuthen (1871) with \(i-24\pi=24p_a\), notes that the early birational-invariance argument had restrictions on surface singularities, and credits Severi (1902) with a direct comparison of nets. Bonnesen (1906), Pannelli (1905), and Caporali are cited for forms of the proof used here. The discussion attributed to Painlevé and Castelnuovo concerns the curve correspondence formula, and the discussion of Severi's equivalence systems, with the bibliographic guide in Severi (1942), concerns an attempted higher-dimensional analogue of divisor linear series. This does not prove an equivalence between every such historical construction and modern Chow groups. The historical references are those of Enriques; we have not consulted every original article. Caporali's work is mentioned without a reference, and we could not identify it.

\section{Caratteri di una rete e piani multipli}
\label{cp1-v-6}
\BookPages{sec.V.6}{180}{The characters of a net, and multiple planes}

Let \(f:X\to\mathbb P^2\) be the finite morphism defined by a generic base-point-free net in \(H\), of degree \(n=H^2\), and suppose it is simply ramified along a smooth ramification curve \(R\sim K_X+3H\). Assume the branch curve \(B\) has only ordinary nodes and cusps and \(R\to B\) is its normalization. Write \(N=\deg B\), \(\rho=g(R)\), \(\delta=\deg B^\vee\), \(k=\#\text{cusps}(B)\), \(d=\#\text{nodes}(B)\), \(i=\#\text{ordinary flexes}(B)\), and \(t=\#\text{ordinary bitangents}(B)\). Then the seven formulas are
\[
\begin{aligned}
N&=2n+2\pi-2,\\
\rho&=\lambda+9\pi-9,\\
\delta&=n+4\pi+12p_a-\lambda+9,\\
k&=3(n+6\pi+\lambda-4p_a-11),\\
i&=24(\pi+p_a),\\
d&=2[(n+\pi)^2-5n-17\pi-2\lambda+6p_a+24],\\
t&=\tfrac12\bigl[(n+4\pi+12p_a-\lambda)^2\\
 &\qquad{}+15n-6\pi+132p_a-17\lambda+74\bigr].
\end{aligned} \tag{V.6.1}
\]

These have all been checked algebraically. The first is \(HR\). The second is adjunction for \(R\). The third is the pencil invariant. The fourth and sixth follow by eliminating \(d,k\) from
\[
\rho=\tfrac12(N-1)(N-2)-d-k,
\qquad \delta=N(N-1)-2d-3k.
\]

The fifth is (V.4.1), equivalently the Plücker flex formula \(i=3N(N-2)-6d-8k\). The last is the genus formula for the dual curve, \(t=\tfrac12(\delta-1)(\delta-2)-\rho-i\). Enriques states these eliminations without writing each line. No numerical inconsistency was found in (V.6.1).

The geometric dictionary is substantive: a triple contact in the net is a cusp of \(B\); a cuspidal member is a flex tangent to \(B\); a two-point tangency in the net gives a node of \(B\); and a two-nodal member gives a bitangent of \(B\). These identifications use stable local models and do not extend unchanged to more singular projections.

Conversely,
\[
\begin{aligned}
\lambda&=\rho-9\pi+9,& p_a&=i/24-\pi,\\
4p_a&=n+\rho-3\pi-k/3-2,& \pi&=N/2-n+1.
\end{aligned}
\]

In the concluding observation the printed \(3(n+6\pi-k)\) must be \(3(n+6\pi)-k\). Its constancy follows from the fourth equation, whereas the printed expression does not. The second invariant \(24\pi-i=-24p_a\) is correctly printed. These branch-curve formulas describe a general net, not every base-point-free net solely on the strength of its being base-point-free; the repeated ``in generale'' is mathematically necessary.

\begin{example}[The branch curve of a quartic]
For a generic projection of a smooth quartic, the tuple
\[
(N,\rho,\delta,k,i,d,t)=(12,19,36,24,96,12,480)
\]
follows by taking $n=4$, $\pi=3$, and $p_a=\lambda=1$.
In particular $t=480$ comes from the genus of the dual curve; it is not a
count obtained by interpreting crossings in a picture. This gives a numerical
check of all seven branch identities simultaneously.
\end{example}

\section[Corrispondenze e piani doppi]{Corrispondenza \texorpdfstring{$(1,n)$}{(1,n)} fra due superficie: piani doppi}
\label{cp1-v-7}
\BookPages{sec.V.7}{183}{$(1,n)$ correspondence between two surfaces: double planes}

\subsection{Canonical divisors under finite maps}

For a finite generically separable map \(f:X\to Y\) of smooth surfaces,
\[
K_X=f^*K_Y+R_f, \tag{V.7.1}
\]
where \(R_f\) is the divisor of the determinant of \(df\). At a simple ramification point the local model \((u,v)\mapsto(u,v^2)\) gives coefficient one. More generally, a tame ramification index \(e\) gives coefficient \(e-1\). In (V.7.1), \(R_f\) is the ramification divisor, not the whole pullback of the branch divisor: for a general cover \(f^*B\) also contains unramified components. Enriques proves the formula by comparing Jacobians of corresponding nets. That is a valid divisor calculation in the finite, separable situation he assumes.

For a generically finite map with exceptional curves, his instruction to add a ``fundamental curve'' needs the correct discrepancy multiplicities. A single blowup adds its exceptional divisor with coefficient one; a succession of infinitely near blowups can give larger coefficients when expressed on the final model. Thus the one-curve phrase on p.~183 is not a general coefficient-free formula for arbitrary birational correspondences. Resolve the map and apply (V.7.1) and the blowup formula at each stage.

\subsection{Double covers and the complete pluricanonical system}

A flat double cover is specified by a line bundle \(L\) on \(Y\) and a branch section of \(L^{\otimes2}\). Its algebra is
\[
f_*\mathcal O_X=\mathcal O_Y\oplus L^{-1},\qquad
K_X=f^*(K_Y+L).
\]

Projection formula therefore gives the complete plurigenus decomposition
\[
H^0(X,mK_X)=
H^0(Y,mK_Y+mL)\oplus H^0(Y,mK_Y+(m-1)L). \tag{V.7.2}
\]

The two summands give the projective fixed eigenspaces of the involution described on p.~184. For a smooth branch curve of degree \(2n\) on \(\mathbb P^2\), put \(L=\mathcal O_{\mathbb P^2}(n)\). Then
\[
H^0(X,mK_X)=H^0(\mathbb P^2,\mathcal O(m(n-3)))
\oplus H^0(\mathbb P^2,\mathcal O(m(n-3)-n)).
\]

For \(m=1\) the second summand vanishes, so canonical forms correspond to plane curves of degree \(n-3\). For \(m=2\), the eigenspaces are the degree-\(2n-6\) and degree-\(n-6\) systems. A section in the second summand is multiplied by the square-root coordinate; its zero divisor contains the ramification curve. This explains why the whole bicanonical system is invariant under the involution while its general member need not descend to the plane. If the two projective eigenspaces have dimensions \(r\) and \(t\), then \(P_2=r+t+2\), not \(r+t+1\); Enriques correctly writes \(P_2-1=r+t+1\). His \(\pi=t+1\) gives \(P_2=r+\pi+1\). Empty eigenspaces are allowed and have projective dimension \(-1\). The source further identifies \(r+1\) with the genus attached to the first adjoint curves of degree \(2n-3\), and \(\pi=t+1\) with that attached to the degree-\(n-3\) curves. These identifications use the complete adjoint series and the singular-branch conventions developed in Chapter III, rather than just the addition of vector-space dimensions. For any pulled-back plane curve the adjoint is its pulled-back plane adjoint plus ramification; the virtual plane canonical class is the difference of degrees \(m-3\) and \(m\), namely \(-3H\). The canonical transformation formula is therefore valid also when its canonical classes have no effective representatives.

The text permits singular branch curves, importing their multiplicity conventions from Chapter III §7. Those conventions are explained in the commentary on Chapter III. One cannot apply the smooth degree formulas without resolving the branch singularities. A canonical-resolution step at a point of branch multiplicity \(m\) replaces
\[
L\ \text{by}\ L'=\sigma^*L-\lfloor m/2\rfloor E,\qquad
B\ \text{by}\ B'=\sigma^*B-2\lfloor m/2\rfloor E.
\]

The exceptional divisor belongs to \(B'\) when \(m\) is odd. Then \(K_{Y'}+L'=\sigma^*(K_Y+L)+(1-\lfloor m/2\rfloor)E\). Iterating this construction gives the adjoint vanishing conditions and the actual plurigenera. This gives, in modern form, the resolution machinery that the book uses at this point.

The tricanonical and further ``adjoint plus branch'' constructions are instances of (V.7.2); they do not say that every pluricanonical curve belongs to the invariant eigenspace. The final rational/ruled assertion on p.~185 imports the Castelnuovo--Enriques classification of plane curves with vanishing successive adjoints (1900), cited through Conforto (1939, §27, p.~489), based on Enriques's lectures. Enriques does not prove that classification here. The three normal forms he explicitly lists are a degree-\(2n\) curve with a \((2n-2)\)-fold point, a quartic, and a sextic with two infinitely near triple points, together with specializations of these. These are imported Cremona/adjoint classification statements, not three cases derived in the present pages. Over \(\mathbb C\), a surface whose plurigenera all vanish has Kodaira dimension \(-\infty\) and is birationally ruled. In the double-plane case the nonrational base must admit a degree-two map to \(\mathbb P^1\), explaining ``hyperelliptic ruled'' in the historical statement. This implication belongs to surface classification; it does not follow merely by setting a few polynomial degree counts equal to zero.

\section{Formule di corrispondenza}
\label{cp1-v-8}
\BookPages{sec.V.8}{185}{Correspondence formulas}

Let \(f:X\to Y\) have degree \(n\), simple branch curve \(B\), smooth ramification curve \(R\) mapping birationally to \(B\), and no contracted curves. Let \(\rho=g(R)\), \(s=K_YB\), \(\nu=B^2\), \(\varepsilon\) be the number of nodes of \(B\), and \(c\) its number of ordinary cusps. Write \((p_a,\lambda)\) for \(Y\) and \((P_a,\Lambda)\) for \(X\). Pullback of holomorphic two-forms gives \(p_g(X)\ge p_g(Y)\), since the map is dominant and separable. Riemann--Hurwitz on the pullback of a canonical divisor, followed by the genus-addition formula, yields
\[
\Lambda=n(\lambda-1)+\rho+\frac32s. \tag{V.8.1}
\]

More explicitly, the inverse image of a canonical member downstairs has arithmetic genus \(n(\lambda-1)+s/2+1\). Adding the ramification divisor and applying the genus-addition identity gives (V.8.1). This is Enriques's proof on p.~185, with virtual divisors understood through their intersection classes. The term \(s\) can be negative because a canonical divisor may be virtual; the polynomial identity remains an intersection-theoretic statement. In the book the branch curve is \(d\) and the coincidence curve \(D\); here they are called \(B\) and \(R\).

\subsection{The pencil calculation on p. 186}

At the head of p.~186 Enriques adds that one has to put \(\varrho=1\) and \(s=0\) in the relation between the linear genera when there is no branch curve. He then looks for a second relation, between the arithmetic genera \(P_a\) and \(p_a\), and finds it by comparing the Zeuthen--Segre invariants of two corresponding pencils. The proof is complete, with the negative cusp term and the constant \(-4\).

Choose a sufficiently general Lefschetz pencil on \(Y\), in a sufficiently high very ample system, with \(m\) simple base points outside the branch, general member \(C\) of genus \(\pi\), and nodal contribution \(\delta\). Put \(t=CB\). Its pullback pencil has \(M\) base points, smooth general member of genus \(\Pi\), and nodal contribution \(\Delta\). The pullback line bundle is ample and the pullback system is generated; Bertini and connectedness give a smooth connected general member. In the unified notation used here, the printed calculations are \[
i=\delta-m-4\pi,\qquad M=mn,\qquad
\Pi=n(\pi-1)+1+\frac t2,
\] \[
\Delta=n\delta+2t+2\rho-2-c,
\] \[
\begin{aligned}
I&=\Delta-M-4\Pi\\
 &=n\delta+2\rho-2-c-nm-4n(\pi-1)-4.
\end{aligned}
\] Here \(i=I(Y)\) and \(I=I(X)\); the book writes \(\chi\) for the cusp count called \(c\) here. The term \(n\delta\) is explicitly weighted: a lifted singular member has \(n\) nodes and is counted \(n\) times. The phrase ``number of singular members'' cannot be read as an unweighted count.

Every base point is in the étale locus and therefore has \(n\) preimages, which proves \(M=mn\). Riemann--Hurwitz on a general member gives \(2\Pi-2=n(2\pi-2)+t\). Applying the same theorem to the degree-\(t\) map from the normalization of \(B\) to the pencil parameter line gives total ramification \(2t+2\rho-2\). A simple tangency to the smooth branch locus produces an ordinary node upstairs; its local equation is \(aw^2+bv^2+\cdots=0\) with \(ab\ne0\). A branch cusp contributes to the normalization's ramification count but does not produce such an extra node. In the ordinary three-sheet local model \[
f(x,z)=(x,z^3+xz),\qquad
B:\ (x,y)=(-3z^2,-2z^3),
\] a general pencil parameter \(h(x,y)=\alpha x+\beta y+\cdots\), with \(\alpha\ne0\), satisfies \(d(h\circ f)_0=\alpha\,dx\ne0\). Its inverse-image member is smooth there, while on the normalization \(h=-3\alpha z^2-2\beta z^3+\cdots\) has simple ramification. Subtracting one for every cusp gives exactly the displayed \(-c\). At a branch node the two disjoint simple-ramification charts produce no extra singularity for a transverse pencil. Each original Lefschetz node away from \(B\) lifts to \(n\) nodes. These local checks complete the compressed cusp explanation in the printed proof.

The \(2t\) in \(\Delta\) cancels the term \(4(t/2)\) in \(4\Pi\), removing dependence on the chosen pencil. The resulting relations are \[
\begin{aligned}
I(X)&=nI(Y)+4(n-1)+2\rho-2-c,\\
e(X)&=ne(Y)+2\rho-2-c.
\end{aligned}\tag{V.8.2}
\] The book does not write these relations down; it passes at once to the arithmetic genera. For empty branch the convention is \(\rho=1,c=0\), and the formula gives the expected \(e(X)=ne(Y)\).

An independent stratification verifies the same constant and sign. Let \(\varepsilon\) be the number of branch nodes. For an irreducible nodal-cuspidal branch curve, \(e(B)=2-2\rho-\varepsilon\). The fibre cardinalities are \(n\) outside \(B\), \(n-1\) on its smooth locus, and \(n-2\) at a node or cusp, provided node monodromy consists of disjoint transpositions and cusp monodromy is the ordinary three-sheet model. Thus \[
\begin{aligned}
e(X)={}&n\bigl(e(Y)-e(B)\bigr)
 +(n-1)\bigl(e(B)-\varepsilon-c\bigr)\\
 &+(n-2)(\varepsilon+c)\\
={}&ne(Y)-e(B)-\varepsilon-c
 =ne(Y)+2\rho-2-c.
\end{aligned}
\] Nodes cancel in this calculation; cusps do not. For a disconnected branch normalization, replace \(2-2\rho\) by the sum of its components' Euler characteristics. Kulikov and Kulikov (2010, equation (24), p.~138) give the plane-base specialization \(e(X)=3n+2(\rho-1)-c\). This agrees with the calculation. The notes on p.~186 cite Enriques (1893/1894) and Severi (1903).

\subsection{Canonical squares and holomorphic Euler characteristics}

Combining (V.8.1), (V.8.2), and Noether gives the displayed p.~187 formula
\[
24(P_a+1)=24n(p_a+1)+6\rho-6+3s-2c. \tag{V.8.3}
\]

Adjunction on the singular branch curve gives \(s=2(\rho+\varepsilon+c)-2-\nu\). Therefore
\[
\begin{aligned}
\Lambda&=n(\lambda-1)+4\rho+3(\varepsilon+c)-\tfrac32\nu-3,\\
24(P_a+1)&=24n(p_a+1)+12\rho-12+6\varepsilon+4c-3\nu.
\end{aligned} \tag{V.8.4}
\]

The printed second formula on p.~187 ends in \(-3\); it must end in \(-3\nu\). This is confirmed by the substitution, by the next page's \(-3N^2\), and by the double-cover examples. If \(R^2=x\), comparison of \(K_X^2=(f^*K_Y+R)^2\) with (V.8.1) gives
\[
x=\nu/2-(\varepsilon+c).
\]

For a smooth branch component in a double cover, this reduces to \(R^2=B^2/2\), also directly from \(f^*B=2R\) and \((f^*B)^2=2B^2\). With no branch divisor, the conventional \(\rho=1\) makes the terms \(2\rho-2\) vanish; it does not mean that an actual elliptic branch curve exists. For disconnected branch divisors, \(\rho\) must similarly be interpreted by \(2-2\rho=e(\widetilde B)\), not as a positive genus.

Putting \(Y=\mathbb P^2\), \(\lambda=10\), \(p_a=0\), \(\nu=N^2\), \(\rho=g(R)\), \(\varepsilon=d\), and \(c=k\) recovers the two inverse formulas in V.6. Enriques performs these substitutions explicitly on p.~188. This checks consistency on the conventions and the factor \(24\). In an intrinsic form, before introducing the historical genera, the same argument reads \[
12\bigl(\chi(\mathcal O_X)-n\chi(\mathcal O_Y)\bigr)
=K_X^2-nK_Y^2+2\rho-2-c.
\] The canonical squares on both sides refer to these same smooth models. Contracting exceptional curves requires the corresponding square corrections.

\begin{example}[Checks and the necessity of simple branching]
For a smooth sextic double plane, $\rho=10$, and the Euler formula gives
$e(X)=2\cdot3+20-2=24$. The double-cover formula gives
$K_X\sim0$ and $\chi(\mathcal O_X)=2$, confirming the result by Noether's
formula. For a smooth quartic double plane, $\rho=3$ gives $e(X)=10$;
here $K_X^2=2$ and $\chi(\mathcal O_X)=1$, so the relation is not confined
to numerically trivial canonical classes.

A smooth cyclic triple cover branched over a smooth sextic has fibre
cardinalities three off the branch and one on it. Its actual Euler number is
$3e(\mathbb P^2)-2e(B)=9+36=45$, whereas the simple-branch formula would
give $27$. Its covering algebra
$\mathcal O\oplus\mathcal O(-2)\oplus\mathcal O(-4)$ has holomorphic
Euler characteristic $4$, and $K_X=f^*\mathcal O(1)$ has square $3$,
again giving $e(X)=48-3=45$. Thus the generic local ramification hypotheses
cannot be suppressed. For a finite map with constant fibre cardinalities on
strata $T$, the general principle is
$e(X)=\sum_T\#f^{-1}(t)\,e(T)$; higher branch singularities require their
actual local fibre deficits, not a presumed cusp correction.
\end{example}

\subsection{The Kummer double cover (pp. 188--190)}

Enriques assumes the classical \(16_6\) configuration of nodes and trope planes of a Kummer quartic; its proof is referred to Enriques--Chisini, Book VI §40, vol.~IV, p.~246. He chooses a tetrahedron whose four vertices and remaining twelve nodes give odd vanishing orders for its defining product. Three trope planes through a node determine the tetrahedron; the remaining twelve nodes occur three on each face. The construction uses the imported \(16_6\) incidence configuration, rather than establishing that configuration anew. On the smooth Kummer resolution \(Y\), its double cover, which is connected because a split double cover would have no branch, is branched along the sixteen disjoint exceptional \((-2)\)-curves \(E_i\). Thus
\[
B=\sum_{i=1}^{16}E_i,\quad B^2=-32,\quad
\rho=1-16=-15,\quad \varepsilon=c=0.
\]

A generic quartic hyperplane section has genus three; its unramified degree-two inverse image has genus five and self-intersection eight, exactly the \(8=2\cdot5-2\) calculation on p.~189. The cover \(\widetilde X\) consequently has \(K_{\widetilde X}^2=-16\) and \(\Lambda=-15\). This is not a contradiction with the asserted minimal value \(\Lambda=1\): above each \(E_i\) lies a \((-1)\)-curve, and contracting all sixteen increases \(K_X^2\) by sixteen. Equation (V.8.3) gives \(\chi(\mathcal O_X)=0\), hence \(P_a=-1\). The constructed minimal surface has trivial canonical bundle, \(p_g=1\), \(q=2\), and every \(P_m=1\). In modern terminology it is an abelian surface (the Jacobian in the genus-two construction), whereas Enriques's ``hyperelliptic surface'' here uses an older, broader vocabulary.

One can verify the holomorphic Euler characteristic independently from the double-cover formula
\[
\chi(\mathcal O_{\widetilde X})
=2\chi(\mathcal O_Y)+\tfrac12 L(L+K_Y)
=4+\tfrac12(-8)=0,\qquad 2L\sim B.
\]

Since \(K_Y=0\), \(K_{\widetilde X}=f^*L\) is supported on the sixteen exceptional curves, and it disappears after contraction. The genus-two representation is imported from Klein's construction, cited through Enriques and Chisini and Enriques and Severi (1909, as cited). The symmetric square of a genus-two curve is \textbf{birational} to its Jacobian, not isomorphic to it: the Abel map contracts the curve coming from the hyperelliptic pencil. Enriques says ``equivale,'' so the source should not be accused of asserting an isomorphism. More specifically, for a degree-four class \(L\) with complete series \(g^2_4\), the involution on degree-two divisor classes is \(D\mapsto L-D\). Its fixed classes satisfy \(2D=L\); multiplication by two on the genus-two Jacobian has sixteen solutions. For general \(L\), these give the sixteen fixed points of the stated quotient construction.

\subsection{The tetrahedral sextic and its canonical cover (pp. 190--192)}

Let \(Y\) be the smooth model of the sextic double along the six edges of a tetrahedron. The constructed degree-two cover is unramified on the smooth model. The source imports \(p_a=p_g=0\), \(\lambda=1\), and nontrivial bicanonical triviality from Chapter II §8. Equations (V.8.1)--(V.8.3) give \(K_X^2=0\) and \(\chi(\mathcal O_X)=2\). A hyperplane section of the sextic has genus four; its étale double cover has genus seven and self-intersection twelve, so the equality \(12=2\cdot7-2\) on p.~191 is correct. The source's local argument excludes branching not only along the tetrahedral edges but also over each vertex: the normalization separates its three smooth branches and the relevant face-section multiplicity is even. These are the local facts accounted for intrinsically by the canonical-cover identification below.

One step on p.~191 needs an argument of its own, namely
\[
|2C'|=|2C|\quad\Longrightarrow\quad |C'|=|C|.
\]

Cancellation by two in \(\operatorname{Pic}\) is not valid: the nontrivial canonical two-torsion of an Enriques surface is precisely the counterexample. The conclusion for this \emph{particular} cover is right, but requires identifying the cover as the canonical cover. A direct repair uses the conductor divisor \(\Delta\) on \(Y\). Normalization adjunction gives \(K_Y\sim2H-\Delta\). The tetrahedron product \(T\), as a section of \(\mathcal O_Y(4H)\), has divisor \(2\Delta\). Consequently adjoining \(\sqrt T\) defines the étale cover associated to the two-torsion line bundle \(\mathcal O_Y(2H-\Delta)=\omega_Y\). Its pullback becomes trivial; therefore \(K_X\sim0\). Together with \(\chi=2\), this gives \(p_g(X)=1\), \(q(X)=0\), all \(P_m=1\), and the modern K3 identification. The numerical multiplication on p.~191 is \(24(P_a+1)=2\cdot24(p_a+1)=48\). The argument given here is ours; it uses the standard cyclic-cover construction.

The cover statement is compared on p.~192 with Enriques's earlier observation on bigenus one (Enriques, 1908, \emph{Un'osservazione}). The Comessatti splitting criterion in the p.~189 footnote has the following precise content: restricting a double cover to a curve tangent to its branch divisor gives a split cover exactly when the half-contact divisor is linearly equivalent to the restriction of the branch square-root line bundle. Even contact multiplicities alone do not suffice; the square-root class is essential.

\section{Teorema d'esistenza}
\label{cp1-v-9}
\BookPages{sec.V.9}{192}{Existence theorem}

\subsection{Discriminants and the line-cover problem}

A polynomial equation \(z^n=f(x,y)\) defines a cyclic cover of the affine plane when its function field has degree \(n\), but its \emph{discriminant divisor} includes \((n-1)(f=0)\) and may branch at infinity. If \(\deg f=m\), the monodromy around infinity is the inverse of an \(m\)th power of an \(n\)-cycle, so it is trivial exactly when \(n\mid m\). More precisely, the coefficient of the infinity component in the discriminant is \(n-\gcd(n,m)\) when it occurs. The latter numerical refinement is derived here from the ramification indices; Enriques only says ``one or more times.'' Irreducibility is automatic for a reduced irreducible branch polynomial over \(\mathbb C\), but not for an arbitrary perfect power.

The polynomial discriminant is obtained by eliminating \(z\) between \(F\) and \(\partial F/\partial z\). For a general projected singular model, it separates as \(\Delta=\Delta_1\Delta_2^2\): \(\Delta_1\) is genuine simple branch, while \(\Delta_2\) comes from the apparent double curve of the chosen equation. This factorization is not a universal factorization for every non-generic polynomial; it describes the ordinary projection under discussion. The finite normalization, not merely the raw polynomial resultant, is the geometric cover.

The degree of a reduced simply branched plane curve is even: Riemann--Hurwitz for a general line cover, or the sign of the product of its transpositions, gives this parity. Choose a line pencil through \(O\notin B\) and a generic fibre meeting a degree-\(2m\) branch curve in \(2m\) points. A connected degree-\(n\) cover of that line is determined by a transitive tuple of \(2m\) transpositions with product one, modulo simultaneous relabelling. Its genus is
\[
g=m-n+1.
\]

Page 194 has \(m/2-n+1\); with \(2m\) branch points, as here, the genus is \(m-n+1\). The statement that there are finitely many possibilities refers to covers with fixed branch locations and fixed degree, not to a finite set of curves independent of those locations. Enriques cites Riemann's existence theorem through Enriques--Chisini and mentions Hurwitz's enumeration without using its number.

\subsection{Local monodromy and the global compatibility conditions}

Moving the line gives braid monodromy. A class of line covers coming from a global surface cover must return to itself around every loop of the pencil parameter. Ordered noncrossing arcs can be transported continuously away from critical values, and a contractible loop in that complement adds no condition. After transporting the vanishing arcs so the colliding punctures are adjacent, with no intervening punctures, the required transpositions are:

At a simple tangent line, the two adjacent meridians become equal, so their transpositions must be identical. At a node, the meridians commute; for a smooth generic covering surface their transpositions are disjoint. At a cusp the relation is \(aba=bab\), and the two transpositions are distinct with one letter in common; their product is a three-cycle.

Equal transpositions also commute at a node but produce a singular double-cover local model; Enriques calls that a ``virtually nonexistent'' node for the generic smooth-cover enumeration. At a cusp, equal transpositions similarly give a singular local covering surface rather than the required generic triple-sheet model. This is why the smoothness/local-model conditions are stronger than an arbitrary representation into \(X_n\).

The reduction to adjacent arcs is the Hurwitz action, not a permission to move arcs through branch points while leaving their transpositions unchanged. In one convention the elementary move is \((a,b)\mapsto(b,b^{-1}ab)\); changing the convention reverses this formula but not the existence condition. Enriques explicitly notes the necessary change of the permutations on p.~197. The three classes of critical values generate the pencil monodromy, together with the projective product relation. Thus checking them is a finite topological formulation of a global condition, not merely three numerical tests on the numbers of nodes and cusps.

\subsection{Existence, algebraization, and the status of the original proof}

A connected degree-\(n\) finite cover of \(\mathbb P^2\) with prescribed simple branch \(B\) and the stated local models exists exactly when there is a transitive monodromy representation
\[
\pi_1(\mathbb P^2\setminus B)\longrightarrow X_n
\]
whose local meridians and local singularity representations have the preceding types. The representation first produces a finite topological cover of the complement. The complex Riemann existence theorem algebraizes it. Normalizing \(\mathbb P^2\) in its function field extends it to a finite normal projective cover, and the prescribed local models show that its total space is smooth. Conversely, any such cover supplies the representation. Grothendieck (Ed., 2003), SGA 1, Exposé XII, Theorem 5.1, is a precise modern reference for the algebraization step; the normalization and local checks are separate steps.

\textbf{What Enriques proves, and how the proof is completed.} The necessity is developed carefully on pp.~194--197. The sufficiency on p.~198 is a short construction: realize the varying line cover by finitely many sufficiently high-degree plane models, sum the corresponding functions, and vary the line. It assumes that the resulting family is algebraic and descends, and that the sum still generates the intended degree-\(n\) function field. A sum of primitive functions need not itself be primitive. The prescribed distinct points \(O_1,\dots,O_n\) can repair this last issue if they are consistently labelled in every summand: the sum then takes distinct values on that fibre. Nevertheless the algebraization and global gluing remain compressed; the preceding modern proof supplies them without claiming that every trace is automatically primitive. His exclusion of additional branch lines relies on the same distinct-fibre normalization.

\subsection{Deformation and uniqueness}

The existence property is constant along a connected, topologically locally trivial equisingular family, with the local covering types transported along the family. This does not mean that degree, number of nodes, and number of cusps determine the complement's fundamental group. Equisingular strata may have different connected components, and passage through worse singularities can change the answer. Zariski's examples and the modern deformation literature make this distinction indispensable. Likewise existence is different from \textbf{uniqueness}. Enriques's p.~193 appeal to Chisini's 1944 work is a qualified anticipation of a uniqueness problem; it is not a proved general uniqueness theorem in these pages. Modern results for generic linear projections and conjectures for more general generic covers must be distinguished. Kulikov (2008, Theorem, p.~902) proves uniqueness for generic linear projections, with the Veronese exception stated explicitly. That theorem is not a blanket theorem for every generically branched cover of a fixed degree.

\section[Le degenerazioni di Chisini]{Complementi: forme limiti della curva di diramazione secondo Chisini}
\label{cp1-v-10}
\BookPages{sec.V.10}{199}{Supplements: limiting forms of the branch curve, after Chisini}

Enriques credits the existence theorem to his 1923 paper and Zariski's topological reformulation to papers of 1929 and 1931. The statement that a cusp-free branch curve cannot give a connected simply branched cover of degree \(>2\) uses the standing irreducibility and nodal hypotheses. For an irreducible nodal plane branch curve, the complement group is cyclic; transitive monodromy generated by its one meridian is then cyclic, and a transposition permits only degree two. If multiplicities in the discriminant are allowed, cyclic covers explain the stated exception. With reducible branch divisors and more general ramification there are other abelian covers; the sentence should not be generalized to them. The history of the needed fundamental-group theorem matters: Deligne (1981), Introduction and Theorem 1, explains that Zariski's 1929 argument relied on Severi's then-unproved irreducibility result. Fulton (1980) proved the tame algebraic fundamental-group assertion; Deligne supplied the topological theorem. So the rigorous justification for nodal complements is later than the proof of 1929.

\subsection{Degeneration of the discriminant}

If a surface equation degenerates into \(F_1F_2=0\), the discriminant acquires the square of the resultant:
\[
\operatorname{disc}(F_1F_2)
=\operatorname{disc}(F_1)\operatorname{disc}(F_2)
 \operatorname{Res}(F_1,F_2)^2
\]
up to a nonzero normalization factor. Thus the limiting branch divisor is \(B_1+B_2+2C\), where \(C\) is the image of the common curve. This algebraic identity explains the construction. Its converse requires a smoothing with the correct monodromy; an arbitrary sum with a doubled curve is not enough.

For a smooth quartic projected from outside, \(n=4,\pi=3,p_a=\lambda=1\) in (V.6.1), so \(B=C_{12}\) has \(24\) cusps and \(12\) nodes. Letting the center move onto a smooth point produces \(C_{10}+2L\), where \(C_{10}\) is a triple-plane branch curve with \(18\) cusps and no nodes, and \(L\) is bitangent. Making the center an ordinary double point produces \(C_6+2Q+2L\), with \(Q\) a six-tangent conic. A triple center gives the further limit \(2C_3+2Q+2L\). The sextic in the second degeneration is \textbf{special enough to possess the six-tangent conic}; the phrase ``affatto generale'' cannot mean a general point of the full space of smooth sextics simultaneously with that condition.

The local counts are consistent: each tangency to an added double component absorbs three cusps; each simple crossing absorbs two nodes. Thus the two tangencies and six further intersections in \(C_{10}+2L\) account for six additional cusps and twelve nodes. The six conic contacts in \(C_6+2Q\) account for eighteen cusps. Enriques explains these through the first and second polars and the bitangents through the moving center, but refers the global smoothing construction to Chisini's papers of 1934, 1938, and 1939.

For the proposed K3 family, put \(n=2\pi-2\), \(p_a=\lambda=1\). The branch data become
\[
\deg B=3n=6\pi-6,\qquad
k(\pi)=24(\pi-2),\qquad
d(\pi)=18\pi^2-78\pi+84.
\]

If such a \textbf{smooth finite generic cover} exists, its pullback \(H\) is ample, \(K_X^2=0\), \(\chi=2\), and \(K_X H=0\). Riemann--Roch gives \(p_g=q+1>0\); a nonzero canonical section has an effective zero divisor of intersection zero with \(H\), hence no zero divisor. Therefore \(K_X\sim0\), \(p_g=1\), and \(q=0\). Kodaira vanishing then gives \(h^0(H)=\pi+1\). If the polarization is very ample, it embeds the surface with degree \(2\pi-2\) in \(\mathbb P^\pi\), with canonical hyperplane sections. Amplitude by itself does not establish this embedding: some K3 polarizations are not very ample, so the generic embedding hypothesis on p.~202 must remain visible. This supplies the content of Enriques's inference that these are surfaces with trivial canonical curve and a \(\pi\)-dimensional hyperplane system. It is stronger than merely saying that their two numerical invariants happen to be one.

The step \(\pi=3\to4\) adds eighteen cusps and twenty-four nodes at the conic stage, then six cusps and twenty-four nodes at the line stage, giving \(48\) cusps and \(60\) nodes for the sextuple plane. The intermediate branch has degree sixteen, \(42\) cusps and \(36\) nodes; the final branch has degree eighteen. These are the separate numerical stages displayed on p.~202. In general the conic stage adds eighteen cusps and \(12n-24\) nodes; the line stage adds six cusps and \(6n\) nodes. Their total node increment is \(18n-24=36\pi-60\), exactly \(d(\pi+1)-d(\pi)\).

The final p.~203 assertion about selecting the line has a more concrete reconstruction than the preceding conic step. The successful intermediate \((n+1)\)-plane has \(p_a=1\), \(K_X^2=-1\), \(H^2=n+1\), and \(K_X H=1\). Since \(\chi=2\), there is an effective canonical divisor. Its ample degree one forces it to be a single reduced irreducible curve \(E\); adjunction gives \(p_a(E)=0\) and \(E^2=-1\). Contracting it produces a K3 surface with a polarization of square \(n+2\). The curve \(E\) maps to a line because \(HE=1\), and its intersection with the ramification divisor is \((3H+E)E=2\), explaining the required two tangencies in the generic model. This fills the source's contraction argument, subject to its ordinary-projection and embedding assumptions. It does not remove the earlier conic-stage obstruction.

\textbf{What is not proved.} Having at least nineteen moduli does not alone establish the existence of a specialization with a prescribed six-tangent conic. Nor does the existence of such a conic ensure that its double can be smoothed with the desired branch monodromy. Enriques explicitly acknowledges the latter obstruction on p.~203 and does not claim to have carried out the induction for all \(\pi\). For the initial \(n=4\) step, Enriques sketches a suitable choice through a Chisini limit possessing a second six-tangent conic to the sextic; this remains a special construction. The low-degree construction is an illustration of Chisini's method; the general K3 existence/classification belongs to Chapter VII, §3. The historical dependencies on pp.~203--204 are Enriques (1896, 1898), Campedelli (1932a--1932c, 1940a--1940c), Libois (1934), B. Segre (1930), and Pompilj (1939a, 1939b, 1941), for double, biquadratic, triple, and dihedral planes. They are bibliographic pointers; the examples and classifications in those papers are not proved here.

\section{I moduli di una classe di superficie algebriche}
\label{cp1-v-11}
\BookPages{sec.V.11}{204}{The moduli of a class of algebraic surfaces}

The moduli number means the dimension of a component of birational equivalence classes with specified numerical characters and the polarization needed for the parameter count; it does not imply that every surface with those characters belongs to one smooth family. Enriques restricts first to a minimal regular nonruled surface, \(q=0\), \(p=p_a=p_g\), with some nonzero plurigenus. Choose \(H\) sufficiently positive that the complete linear system is base-point-free, simple, and regular and nonspecial in the cohomological sense \(H^1(H)=H^2(H)=0\). Surface Riemann--Roch gives
\[
r=\dim|H|=p+n-\pi+1.
\]

The inequality \(n\le2\pi-2\) is \(K_X H\ge0\), valid because \(K_X\) is nef on the minimal nonruled complex surface. For branch degree \(N=2n+2\pi-2\), a node imposes at most one condition and an ordinary cusp at most two on the space of degree-\(N\) plane curves when their locations may move. Consequently the equisingular component has dimension at least
\[
s_0=\frac{N(N+3)}2-d-2k
=(n+\pi-1)(2n+2\pi+1)-d-2k.
\]

This dimension lower bound does \textbf{not} assume that the equisingular scheme is smooth or reduced. Write its actual component dimension as \(s_0+\omega\), \(\omega\ge0\). Changing plane coordinates accounts for eight parameters, and choosing a net in the \((r+1)\)-dimensional space of sections accounts for \(\dim\operatorname{Gr}(3,r+1)=3r-6\). The generic degree of the map from covers to branch curves is finite for fixed branch curve and degree, by finite generation of the complement group; uniqueness is unnecessary for this dimension calculation.

For \(q=0\), a continuously varying line-bundle class on a fixed surface is constant, since \(\operatorname{Pic}^0(X)\) is zero-dimensional. The identity component of the automorphism group does not contribute for the regular nonruled surfaces under consideration; its polarized stabilizer is finite. Infinite \textbf{discrete} automorphism groups, such as those of many K3 surfaces, are not ruled out and do not invalidate a dimension calculation. This is the content behind the source's Picard-system argument and its appeal to Enriques--Fano on continuous projective automorphisms.

Subtracting the two redundant dimensions and inserting (V.6.1) gives
\[
M\ge9p-2\lambda+12,\qquad
M=9p-2\lambda+12+\omega. \tag{V.11.1}
\]

The equality expresses \(\omega\) as the actual excess of the relevant branch component, with the preceding fibre-dimension assumptions. Equivalently the first count is \(M\ge s_0-8-(3r-6)=s_0-3r-2\). It does not identify that excess with a tangent-space dimension.

\subsection{The base-point calculation and irregular surfaces}

The text addresses a possible degeneration from systems with base points to the chosen free system. If multiplicities are \(i_j\), moving self-intersection is \(n\), and the resolved generic member has geometric genus \(\pi\), then
\[
L^2=n+\sum i_j^2,\qquad
p_a(L)=\pi+\frac12\sum i_j(i_j-1),
\]
so adjunction gives
\[
K_X L=2\pi-2-n-\sum i_j,
\]
not the printed \(2\pi-2-n-\sum i_j^2\). Equivalently, on the resolved surface, \(K_{\widetilde X}\widetilde L=K_X L+\sum i_j\). The printed square is valid if one holds the \emph{unresolved arithmetic genus} fixed, but that conflicts with the phrase ``genere effettivo'' in this argument. If \(L\) specializes to \(H+\theta\), the corrected formula still gives \(K_X\theta=-\sum i_j<0\). This contradicts nefness. The corresponding residual-square identity is \[
\theta^2=2p_a(\theta)-2+\sum i_j>2p_a(\theta)-2.
\] The source's sum of squares must be replaced here too, and the genus is arithmetic if \(\theta\) is singular or reducible. Thus the intended exclusion survives the quantitative correction.

For an irregular surface, line bundles in \(\operatorname{Pic}^0\) add \(q=p_g-p_a\) parameters to the redundant family. The resulting expression is
\[
M=10p_a-p_g-2\lambda+12+\omega.
\]

If a continuous automorphism group acts, its dimension must be included in the fibre calculation; Enriques's footnote explicitly allows a changed meaning of \(\omega\). That redefined \(\omega\) differs from the original branch excess by a correction for the automorphisms.

The examples \(M=19\) for K3 surfaces and \(M=10\) for Enriques surfaces are asserted here and promised later proof. The first is the dimension of a family with a fixed polarization type. The local analytic deformation space of an unpolarized complex K3 surface has dimension twenty; projectivity with a specified polarization cuts out one condition. So nineteen is right, once the moduli problem is specified.

\section[La serie caratteristica delle curve piane]{Digressione sulla integrit\`a della serie caratteristica d'un sistema completo di curve piane dotate di nodi e di cuspidi}
\label{cp1-v-12}
\BookPages{sec.V.12}{207}{Digression on the completeness of the characteristic series of a complete system of plane curves with nodes and cusps}

Let \(D\) be an irreducible plane curve of degree \(n\) with \(d\) nodes and \(k\) ordinary cusps, and let \(\nu:C\to D\) be its normalization. The line bundle controlling its equisingular first-order deformations is
\[
A=\nu^*\mathcal O_D(n)
 \Bigl(-\sum_{\rm nodes}(P_i+Q_i)-3\sum_{\rm cusps}R_j\Bigr).
\]

The source attributes the absorbed-intersection observation to de Jonquières and Beck (1878, as cited), with a reference to Enriques--Chisini, Book II, Chapter II. At a node, the equisingular Jacobian ideal pulls back to order one on both branches; at a cusp \(x=t^2,y=t^3\), the ideal \((x^2,y)\) pulls back to order three. Hence
\[
m=\deg A=n^2-2d-3k,\qquad
g(C)=\frac{(n-1)(n-2)}2-d-k.
\]

The printed \(m=n-2d-3k\) on p.~208 omits the square. Put \(r=n(n+3)/2-d-2k\); then \(m-g+1=r\), and Riemann--Roch says
\[
h^0(A)=r+h^1(A).
\]

If the actual family dimension is \(r+\omega\), its characteristic \textbf{projective} series has dimension \(r+\omega-1\), whereas the complete projective series has dimension \(h^0(A)-1\). Therefore \(\omega\le h^1(A)\). The source's displayed phrase ``\(\ge r+\omega=m-\pi+\omega\)'' has a further off-by-one: with the corrected \(m\), \(r=m-\pi+1\). The intended characteristic dimension is \(r+\omega-1=m-\pi+\omega\).

Enriques correctly distinguishes a first-order deformation from an actual integrable deformation. He describes the possibility that local equations have dependent differentials while still cutting out the expected smaller-dimensional reduced locus. On p.~209 he explicitly labels the equality \(\omega=h^1(A)\) an \textbf{``Ipotesi di lavoro''} and says he has not proved it. So the book does not assume the disputed step silently.

The unrestricted hypothesis is not a theorem that was later proved in full. Nodal/cuspidal equisingular strata can be nonreduced and can have incomplete characteristic series. Wahl (1974), \emph{Deformations of plane curves with nodes and cusps}, is the classical deformation-theoretic treatment; Guffroy (2003), \emph{Sur l'incomplétude de la série linéaire caractéristique d'une famille de courbes planes à nœuds et à cusps}, supplies explicit further examples. Vakil's (2006) Murphy's law, Main Theorem 1.1, parts M5a--M5b, shows the severity of possible singularities for simple covers and nodal/cuspidal plane-curve strata. Consequently a universal replacement must retain an obstruction space; one cannot repair the argument merely by declaring every first-order direction integrable. Singular points of a reduced stratum and generically nonreduced components are logically different phenomena, and the latter are particularly relevant to a hypothesis made at a generic member.

For a precise sheaf-theoretic formulation, Tannenbaum (1984, §1, Definition 1.1 and Remarks 1.2) identifies the equisingular normal sheaf, its tangent sections, and its obstruction cohomology. The Introduction of that paper also records that the assertion on the characteristic series does not hold without restriction. In the nodal/cuspidal situation above that sheaf is \(\nu_*A\), as the displayed local ideals show.

A precise sufficient condition is \(H^1(C,A)=0\): then the equisingular deformation is unobstructed and of the expected dimension. In the nodal case, \(K_C-A=\nu^*\mathcal O_D(-3)\), so this group vanishes. With cusps, \(K_C-A=\nu^*\mathcal O_D(-3)+\sum R_j\), of degree \(k-3n\); thus \(k<3n\) is an elementary sufficient vanishing condition. This last bound is an explicit deduction in this commentary, not claimed as an optimal theorem from the literature. It also shows why elementary examples can support the hypothesis while more complicated ones invalidate it.

\section[I moduli delle superficie regolari]{I moduli delle superficie regolari di genere \texorpdfstring{$p>3$}{p > 3}}
\label{cp1-v-13}
\BookPages{sec.V.13}{209}{The moduli of the regular surfaces of genus $p > 3$}

This section is conditional throughout on V.12's completeness assumption. Enriques says so on p.~209, again on p.~210, and in his ``probabilmente'' conclusion on p.~213. His branch characteristic series pulls back to the ramification curve \(J=3H+K_X\) as the series cut by \(L=4H+K_X\), with the pinch-point divisor \(G\) removed. The geometric explanation on p.~210 is that polars through another point cut the first-polar series of the branch curve. One must distinguish the line bundle of the full infinitesimal series from the potentially smaller series of actual deformations. For a family of ordinary degree-\(n\) projected surfaces, the source also describes the surface characteristic system as cut by degree-\(n\) adjoints with the indicated tangency conditions at the pinch points. That comparison is sketched; it does not replace a proof about actual deformation families.

For sufficiently positive \(H\), the restriction and vanishing hypotheses allow
\[
\dim|4H+K_X|=p+4\pi+6n-4.
\]

If \(\tau=\deg G\) and the relevant speciality is \(\omega\), the characteristic family dimension is
\[
R=13p+4n-4\pi-2\lambda+19+\omega.
\]

Choosing a four-dimensional vector subspace of \(H^0(H)\) and spatial coordinates accounts for \(E_{\mathrm{mod}}=4r-12+15=4r+3=4p+4n-4\pi+7\). Thus \(R-E_{\mathrm{mod}}\) reproduces (V.11.1). At the preceding step the conditional characteristic dimension is \[
R-1=p+4\pi+6n-4-\tau+\omega.
\] The assumed system may be chosen with \(n>\pi-1\), together with the needed vanishing. The source also sketches an equivalence between completeness for ordinary projected surface deformations and the plane-branch hypothesis; it does not prove a full comparison of the two deformation functors. The vanishing and restriction statements are permissible after choosing a sufficiently high positive system; they are not automatic for every divisor merely because a net exists.

\subsection{The canonical calculation and its symbols}

Assume the canonical map has the generic birational properties required by the source, with \(p>3\). Put \(H=K_X\), so \(n=\lambda-1\), \(\pi=\lambda\), \(J=4K_X\), and by adjunction \(K_J=5K_X|_J\). Let
\[
\theta=\dim|G|_J=h^0(J,\mathcal O_J(G))-1.
\]

The group \(G\) lies in a canonical divisor on \(J\) and is therefore special. Serre duality gives \(h^1(J,K_J-G)=\theta+1\), and \(G\) imposes \(\tau-\theta\) independent conditions on the canonical series. Since \(q=0\), the restriction \(H^0(5K_X)\to H^0(K_J)\) is surjective with kernel \(H^0(K_X)\) of dimension \(p\). Using \(h^0(5K_X)=p+1+10K_X^2\) gives
\[
M=9p-2\lambda+16+\theta. \tag{V.13.1}
\]

This is the coherent meaning of the displayed formula on p.~212. The accompanying symbols are not coherent as printed: the original moduli excess in V.11 equals \(\theta+4\), so \(\theta=\omega_{\rm mod}-4\), whereas the speciality on the canonical ramification curve equals \(\theta+1\), so it cannot be that same \(\omega\). The printed sentence calls \(\theta\) the speciality and then calls it the projective dimension of \(|G|\); these differ by one. In particular, the first displayed characteristic-dimension formula on p.~212 must read
\[
\begin{aligned}
R-1&=p+4\pi+6n-4-\tau+\theta,\\
R&=13p-2\lambda+15+\theta,\qquad E_{\mathrm{mod}}=4p-1.
\end{aligned}
\]

If canonical speciality is denoted by \(\omega_{\rm can}=\theta+1\), the last term in the first equation is \(\omega_{\rm can}-1\), not \(\omega_{\rm can}\). Subtracting the displayed \(E_{\mathrm{mod}}\) gives (V.13.1). The commentary keeps three quantities distinct: branch-component excess \(\omega_{\rm mod}\), canonical speciality \(\theta+1\), and projective divisor-series dimension \(\theta\).

Keeping a canonical net fixed leaves a family, of dimension \(p-4\), of canonical systems of projective dimension three. Enriques argues that their pinch-point divisors on the fixed Jacobian curve move in \(|G|\), giving \(\theta\ge p-4\). The independence and genericity of this family are sketched, not developed as a deformation-theoretic proof. Inserting the inequality in (V.13.1) gives
\[
M\ge10p-2\lambda+12=10\chi(\mathcal O_X)-2K_X^2.
\]

\subsection{The Enriques--Kuranishi inequality}

The inequality holds without the general completeness hypothesis. The Kuranishi deformation space of a smooth surface has tangent space \(H^1(X,T_X)\) and an obstruction map into \(H^2(X,T_X)\); hence
\[
\dim\operatorname{Def}(X)
\ge h^1(T_X)-h^2(T_X)
=10\chi(\mathcal O_X)-2K_X^2+h^0(T_X).
\]

Here Hirzebruch--Riemann--Roch gives \(\chi(T_X)=2K_X^2-10\chi(\mathcal O_X)\). For a surface of general type the automorphism group is finite, so \(h^0(T_X)=0\), and the local moduli dimension has the stated lower bound. No claim that the obstruction map vanishes is needed. Catanese (2013), §1.3, arXiv version p.~13, explicitly identifies this as Enriques's inequality proved by Kuranishi. This repairs the numerical conclusion by a different theorem; it does not retroactively prove Enriques's completeness hypothesis.

\section{Nota storica e complementi}
\label{cp1-v-14}
\BookPages{sec.V.14}{213}{Historical note and supplements}

Enriques reports that Noether (1888) anticipated equality \(M=10p-2\lambda+12\) by a negative-postulation parameter count. The count ``number of parameters minus number of conditions'' is a heuristic unless actual local equations, their codimension, and the relevant fibres have been controlled. Equality is stronger than the modern lower bound and is not universal.

On p.~214 Enriques says openly that his papers of 1908 and 1912 had overlooked the distinction between the differential property and completeness, and that Zariski's \emph{Algebraic surfaces} (1935), V §8, had brought this out. He compares this with Severi's 1921 criticism of an earlier irregularity argument, to be discussed in Chapter IX §6. The last paragraph of p.~214 and the beginning of p.~215 distinguish the revised \emph{first} moduli bound, which uses actual branch-family dimensions and existence, from the \emph{second} bound still tied to the working hypothesis. The sentence on p.~214 that calls Noether's equality the case \(\omega=0\) needs the prime: it is \(\omega'=0\), the vanishing of the stronger excess in the immediately preceding formula.

The further displayed expressions are conditional historical proposals:
\[
M=12p_a-2p_g-2\lambda+12+\omega,\qquad \omega\ge0,
\] \[
M\ge10p-2\lambda+11,
\] \[
M=9p_a+p_g-2\lambda+11+\theta.
\]

The last two come from B. Segre's claimed estimates \(\omega\ge p-1\) and \(\omega\ge2p_g-p_a-1\) for the excess in the first formula of V.11. Enriques explicitly says that Segre's approach retained the disputed completeness assumption. We do not prove them here, and the symbols for the excess do not have the same meaning in all of these formulas. In particular, the general modern Kuranishi bound does not automatically establish every sharper irregular estimate simply by renaming an excess term.

The closing Castelnuovo communication asserts \(\omega\ge2p_a+p_g+\lambda-I-3\). If \(I\) retains its chapter-wide meaning as the Zeuthen--Segre invariant, Noether gives
\[
2p_a+p_g+\lambda-I-3=p_g-10p_a+2\lambda-12.
\]

Inserted in \(M=10p_a-p_g-2\lambda+12+\omega\), this yields only \(M\ge0\). Thus, with that symbol identification, the displayed bound is numerically consistent but adds no positive lower bound beyond nonnegativity. The book gives no derivation, and says nowhere that the communication was published.

\subsection{Excess dimensions and an explicit smooth deformation family}

The difference between an obstruction space and nonzero obstructions is visible in the example of a smooth sextic \(X\subset\mathbb P^3\). Here \(p_g=10\), \(K_X^2=24\), and the family of degree-six equations modulo coordinates has dimension \(\binom93-16=68\), while the Enriques--Kuranishi bound is \(110-48=62\). The normal sequence \[
0\longrightarrow T_X\longrightarrow T_{\mathbb P^3}|_X
\longrightarrow\mathcal O_X(6)\longrightarrow0
\] and the restricted Euler sequence give \[
\begin{gathered}
h^0(\mathcal O_X(6))=83,\qquad h^0(T_{\mathbb P^3}|_X)=15,\\
H^1(T_{\mathbb P^3}|_X)=0,\qquad h^2(T_{\mathbb P^3}|_X)=6.
\end{gathered}
\] The last number is the cokernel dimension for \[
H^2(\mathcal O_X)\longrightarrow H^2(\mathcal O_X(1))^{\oplus4}.
\] Its dual is the kernel of the surjective multiplication map \(H^0(\mathcal O_X(1))^{\oplus4}\to H^0(\mathcal O_X(2))\), from a space of dimension sixteen to one of dimension ten. Hence \(h^1(T_X)=68\) and \(h^2(T_X)=6\). Every first-order abstract deformation comes from an equation, and the smooth open parameter space of equations provides a smooth local deformation family. A finite stabilizer can still give a finite quotient in coarse moduli. Thus the obstruction space is nonzero although the Kuranishi family is smooth; Noether's predicted equality is not universal. The original branch excess of Section 11 is sixteen and the stronger excess is six in this example.

A useful continuing investigation, rather than an assertion of an open theorem, is to fix a nodal-cuspidal branch component and a monodromy representation and compare its branch and cover deformation functors. Actual dimension is bounded by tangent dimension, and higher-order obstructions determine whether equality holds. Likewise Chisini's proposed K3 induction calls for explicit braid and smoothing data: the listed cusp and node counts certify its numerical compatibility, not the existence of the smoothing.

\Entry{comm}{10}\chapter[Superficie regolari]{Superficie regolari: minimo dei generi e condizioni di razionalit\`a}
\label{cp1-ch-vi}\ChapterEnglish{Regular surfaces: the least values of the genera and the conditions for rationality}

The opening hypothesis of Chapter VI (pp.~217--235) is \(p_g=p_a=p\), equivalently \(q=0\). Enriques nevertheless points out when an argument does not require regularity. His initial reduction removes exceptional curves of the first kind, using Chapter IV, Section 9; thus \(p^{(1)}=K_X^2+1\) is the absolute linear genus on the nonruled minimal models under discussion. His \(p^{(2)}\) denotes \(K_X^2\), whereas \(P\), translated consistently as \(P_2\), denotes the bigenus. The plane computation later in the chapter concerns the specified plane model, not a model-independent value for every rational surface.

An effective canonical divisor of order zero is the zero divisor, so \(K_X\sim0\). A virtual canonical divisor of order zero has zero intersection with the chosen ample divisor; under the nefness hypotheses here this means \(K_X\equiv0\), and need not imply \(K_X\sim0\). The difference is decisive for the two possibilities \(K_X\sim0\) and \(K_X\not\sim0\), \(2K_X\sim0\). The genus of an arbitrary divisor remains its arithmetic genus \(p_a(D)=1+D(D+K_X)/2\); a singular model must be resolved and its exceptional curves accounted for before this convention is applied. Dolgachev (2016, Section 2) supplies modern context for the numerically trivial cases.

\section{Limite inferiore del genere lineare}
\label{cp1-vi-1}
\BookPages{sec.VI.1}{217}{Lower bound for the linear genus}

\textbf{Statement.} If \(X\) is a smooth minimal projective surface and \(P_m(X)>0\) for some \(m\geq1\), then \(K_X^2\geq0\), hence \(p^{(1)}\geq1\). Regularity is unnecessary. Enriques explicitly removes that hypothesis on p.~219. He does not assert the converse: for example, the plane has \(K_X^2=9\) and every positive plurigenus vanishes.

\textbf{The component proof is valid.} First let \(D=K_X=\sum s_iC_i>0\). Put \(\nu_i=C_i^2\), \(\rho_i=p_a(C_i)\), and \(n_{ij}=C_iC_j\geq0\) for \(i\ne j\). Adjunction gives
\[
K_SC_i=2\rho_i-2-\nu_i.
\]

If this were negative, integrality and \(\rho_i\geq0\) would give \(\nu_i\geq-1\). The case \(\nu_i=-1\) forces \(\rho_i=0\); an integral curve of arithmetic genus zero on a smooth surface is a smooth rational curve, so this is precisely an excluded \((-1)\)-curve. Otherwise \(\nu_i\geq0\), and
\[
K_SC_i=s_i\nu_i+\sum_{j\ne i}s_jn_{ij}\geq0,
\]
a contradiction. Hence \(K_SC_i\geq0\) for every component and \(K_X^2=\sum s_iK_SC_i\geq0\). The displayed quadratic expression on p.~218 is
\[
K_X^2=\sum_i s_i^2\nu_i+2\sum_{i<j}s_is_jn_{ij},
\quad
\frac{\partial K_X^2}{\partial s_i}=2K_SC_i.
\]

Euler's homogeneous-function identity gives the same conclusion. It does \textbf{not} show that the intersection matrix is positive semidefinite for arbitrary coefficients; it only evaluates this form at the positive coefficients of the effective canonical divisor. Read in this way, the argument is complete.

For \(D\in|mK_X|\), the identical argument works: if \(K_SC_i<0\), adjunction and minimality give \(C_i^2\geq0\), whereas \(mK_SC_i=D C_i\geq0\). Curves outside the support of \(D\) also have \(K_SC\geq0\). Thus the argument actually proves that \(K_X\) is nef whenever an effective positive multiple exists on a minimal model. If \(D=0\), then \(mK_X\sim0\), so \(K_X^2=0\). This deals with the separately discussed ``order-zero'' case without regarding the empty divisor as an ordinary curve.

Enriques's calculation with \(C'=C+K_X\) is another correct expression of the latter case. If \(K_X\sim0\), then \(C'=C\), \(n=2\pi-2\), and
\[
p_a(C+K_X)=p_a(C)+p_a(K_X)+C K_X-1
\]
reduces to \(\pi=\pi+p^{(1)}-1\), giving \(p^{(1)}=1\). This is an identity of \emph{virtual arithmetic genera}: \(p_a(0)=1\).

\textbf{The second argument is a sketch, with movable parts requiring care.} On pp.~219--220, Enriques follows the adjoint sequence \(C,C+K_X,C+2K_X,\ldots\). Its intersections with \(K_X\) are
\[
K_X(C+jK_X)=K_X C+jK_X^2.
\]

If \(K_X^2<0\), these strictly decrease. Once a movable divisor \(L\) has \(K_X L<0\), the degrees \((L+jK_X)H\) eventually become negative for a suitable positive test class, so effective adjoints terminate. An effective \(mK_X\), conversely, would give injections \(H^0(C+jK_X)\hookrightarrow H^0(C+(j+m)K_X)\) and prevent termination. These are the mechanisms behind the argument. The prose suppresses the control of fixed components, the choice of a positive test curve, and the construction of an irreducible system after adding sufficiently positive divisors. Those points are not proved in this subsection. The second observation on p.~220 also asserts that an adjoint of a regular irreducible system without fundamental curves should not be reducible in the reductio argument. No unrestricted irreducibility theorem is proved there: sufficient positivity, Bertini, and control of fixed parts are required. Nor does the assertion that a multiple of a reducible system can be added to a suitable irreducible one give, without such control, a general method for eliminating fixed components. This concerns the second proof and its observations; the proof by components is not affected.

The first observation on p.~220 must consequently not be read as a general assertion that the mere presence of an exceptional curve produces a \textbf{moving} system with negative canonical intersection and a terminating adjoint process. On the blow-up of a K3 surface, \(K_X=E\): every moving irreducible curve \(C\ne E\) has \(K_X C=EC\geq0\), while the isolated system \(|E|\) has \(E^2=-1>2p_a(E)-2=-2\) but its adjoints \(|(j+1)E|\) never terminate. The distinction between an isolated divisor and the movable systems needed in the proof matters. This is a limitation of the compressed second argument, not a counterexample to the theorem, already proved correctly by components. A modern minimal-model formulation supplies the missing framework; Hassett (2009, Corollary 2.20 and Theorem 2.26) is a verified reference.

\section{Il bigenere e i plurigeneri}
\label{cp1-vi-2}
\BookPages{sec.VI.2}{220}{The bigenus and the plurigenera}

\subsection{The lower bound and the degree-zero boundary}

Let \(H=C\) be a sufficiently positive smooth irreducible member, \(n=C^2\), \(\pi=g(C)\), and \(d=K_X C=2\pi-2-n\). The second adjoint is \(C''=C+2K_X\), and its restriction to \(C\) has degree \(2\pi-2+d\). If \(d>0\), it is nonspecial and has \(\pi-1+d\) independent sections. The exact sequence
\[
0\longrightarrow\mathcal O_X(2K_X)\longrightarrow
\mathcal O_X(C+2K_X)\longrightarrow
\mathcal O_C(C+2K_X)\longrightarrow0
\]
is the precise modern meaning of ``detaching \(C\).'' It bounds the number of conditions by \(h^0(C,\mathcal O_C(C+2K_X))\), without assuming that the restriction map is surjective.

The exceptional case is visible directly in surface Riemann--Roch and Serre duality:
\[
P_2=\chi(\mathcal O_X)+K_X^2+h^1(2K_X)-h^0(-K_X).
\tag{VI-RR2}
\]

When \(K_X H>0\), \(h^0(-K_X)=0\), so
\[
P_2\geq\chi(\mathcal O_X)+K_X^2=p_a+p^{(1)}.
\]

For a regular surface this is \(P_2\geq p+p^{(1)}\), the formulas on pp.~220--221. The argument on p.~220 initially says that the restricted series is certainly nonspecial even for \(d=0\); degree \(2\pi-2\) alone does not justify that assertion. The theorem on p.~221 also has \(d\geq0\). Enriques then explicitly separates the exceptional \(K_X\sim0\) case on the same page and treats nontrivial degree-zero canonical class on p.~222. So the theorem is to be read with this qualification.

\subsection{Equality and elliptic pencils}

If \(q=0\) and \(C_0\in|K_X|\) is an integral canonical divisor, adjunction and
\[
0\to\mathcal O_X(K_X)\to\mathcal O_X(2K_X)
\to\omega_{C_0}\to0
\]
show that restriction is surjective because \(H^1(K_X)\simeq H^1(\mathcal O_X)^*=0\). Since \(h^0(\omega_{C_0})=p_a(C_0)=p^{(1)}\), one obtains \(P_2=p+p^{(1)}\), as on p.~221. Smoothness is convenient but unnecessary if the divisor is integral and its dualizing sheaf is used.

For \(K_X^2=0\) and a nonzero moving pluricanonical system, the associated fibration has genus-one fibres. Its base is \(\mathbb P^1\) when \(q=0\): pullback injects \(H^1(B,\mathcal O_B)\) into \(H^1(X,\mathcal O_X)\). Enriques's assertion that the canonical system decomposes into elliptic members is a structural description, not a proof of semiampleness in all cases; when \(p_g=0\) there is no effective canonical system at all. The statement must concern the effective pluricanonical systems. The modern abundance and genus-one-fibration results cover that distinction (Reid, 1996, §§E.4--E.7).

If \(K_X\sim(p-1)F\) with \(F\) a fibre and no extra fixed part, then
\[
P_2=h^0(\mathbb P^1,\mathcal O(2p-2))=2p-1,
\]
giving Enriques's \(P_2-1=2p-2\). Multiple fibres can make a fixed component become movable after doubling; then \(P_2-1>2p-2\). These are effects of linear equivalence; the numerical bound holds.

For later verification, the precise characteristic-zero formula is useful. If \(f:X\to B\) is a relatively minimal genus-one fibration, \(F_j=m_jE_j\) its multiple fibres, and \(\mathcal L=(R^1f_*\mathcal O_X)^\vee\), then
\[
K_X\sim f^*(K_B+\mathcal L)+\sum_j(m_j-1)E_j,
\qquad \deg\mathcal L=\chi(\mathcal O_X).
\tag{VI-CBF}
\]

Thus, for \(B=\mathbb P^1\),
\[
P_m=\max\left\{0,\;1+m(\chi-2)+
\sum_j\left\lfloor\frac{m(m_j-1)}{m_j}\right\rfloor\right\}.
\tag{VI-F}
\]

The floor functions express the fact that only a whole multiple fibre moves. Reid (1996, §E.7.3) states the canonical-bundle formula and explains this divisor calculation; the applications to Enriques's particular examples below are independent computations. In positive characteristic, wild fibres require different coefficients; the formula of characteristic zero does not hold there unchanged.

\subsection{The two numerically trivial cases}

If \(q=0\) and \(K_X\sim0\), then \(p=1\), every \(mK_X\sim0\), and all \(P_m=1\). In (VI-RR2), the term \(h^0(-K_X)=1\) is precisely what defeats the preliminary bound \(P_2\geq p+p^{(1)}=2\). The adjoint identities \(|C|=|C'|=|C''|\), \(n=2\pi-2\), \(p^{(1)}=1\), and \(p-1=P_2-1=0\) on pp.~221--222 are all correct.

If \(q=p_g=0\) and \(K_X\equiv0\), then \(K_X\not\sim0\) and \(h^0(-K_X)=0\): a nonzero effective divisor has positive intersection with an ample divisor. Riemann--Roch for \(2K_X\) now gives \(h^0(2K_X)\geq1\). But an effective numerically trivial divisor must be zero. Hence \(2K_X\sim0\), \(P_2=1\), and \(K_X^2=0\). Therefore
\[
P_{2i}=1,\qquad P_{2i+1}=0.
\]

For sufficiently positive \(C\), the complete systems \(|C+K_X|\) and \(|C|\) differ because \(K_X\) is nontrivial, whereas \(|C+2K_X|=|C|\). This is the cohomological repair of the compressed restriction argument on p.~222: it does not assume, without proof, that two distinct systems have different restrictions to \(C\). Kumar (2008b, Lecture 17, Proposition 1) gives this order-two argument in modern notation. Such a complex surface is an Enriques surface; the \(K_X\sim0,q=0\) case is a K3 surface. These conclusions concern a minimal smooth model, not the branch-plane model before resolving and contracting exceptional curves.

\subsection{The plane calculation and a sign on p.~222}

On pp.~222--223, take \(C=7H\subset\mathbb P^2\). Then \(g(C)=15\), \(C^2=49\), \(K_X=-3H\), \(C'=4H\), and \(C''=H\). The line series on a septic is \(g^2_7\), with speciality
\[
h^1(C,\mathcal O_C(1))=h^0(C,\mathcal O_C(3))=10.
\]

Thus the nonspecial-series bound cannot be used. Enriques's genus addition calculation is \(0=p^{(1)}+3-12-1\), hence \(p^{(1)}=10=K_X^2+1\), while \(P_2=h^0(\mathbb P^2,-6H)=0\). All those numbers check. The virtual canonical system is \(|C_1-C_4|\), with \(K_X C_1=-3\) and \(K_X C_4=-12\). For negative canonical intersection the second-adjoint restriction has degree \(2\pi-2-d\), which is precisely why it may be special.

One sign on p.~222 is misprinted: the text has \(-d=n-(2\pi-2)\) and calls this the negative canonical degree. With \(d>0\) as the following restriction calculation requires, the consistent formulas are
\[
d=n-(2\pi-2)>0,
\qquad K_X C=-d=2\pi-2-n.
\]

The later \(-d=-3\) for a line on p.~223 confirms the intended convention.

\subsection{Higher plurigenera and the sixth plurigenus}

The square of an \(m\)-canonical divisor is \(m^2K_X^2=m^2(p^{(1)}-1)\). For \(m\geq2\) and \(K_X H>0\), the same calculation gives
\[
P_m=\chi(\mathcal O_X)+\binom m2K_X^2+h^1(mK_X)
\geq p_a+1+\binom m2(p^{(1)}-1).
\tag{VI-RRm}
\]

The restriction \(m\geq2\) is essential: setting \(m=1\) in the displayed lower bound on p.~223 would give \(p_g\geq p_g+1\) for a regular surface. It is implicit in the word ``plurigenera'' and in the extension from the bigenus. If \(q=0\) and \(C_0\in|(m-1)K_X|\) is integral, the exact sequence \(0\to\mathcal O_X(K_X)\to\mathcal O_X(mK_X)\to\omega_{C_0}\to0\) gives equality, since \(p_a(C_0)=1+\binom m2K_X^2\). This proves the particular equality Enriques states without needing a modern vanishing theorem. On a smooth minimal surface of general type in characteristic zero, nef-and-big vanishing gives the same equality for all \(m\geq2\), without the existence of an integral member at that particular level; this is an extension, not an extra hypothesis of the older proof. Apply Esnault and Viehweg (1992, Corollary 5.12(c), pp.~48--49) with zero boundary and then Serre duality to \((m-1)K_X\), which is nef and big.

For \(q=p_g=0,P_2=1\) with the bicanonical divisor of positive order, (VI-RRm) gives \(P_m\geq1\) for every \(m\geq2\), in particular \(P_3\geq1\). Let \(D_2\in|2K_X|\) and \(D_3\in|3K_X|\). The two effective divisors \(3D_2,2D_3\in|6K_X|\) are distinct: equality would imply \(D_2=2E,D_3=3E\), and \(2(E-K_X)\sim3(E-K_X)\sim0\) would imply \(E\sim K_X\), contradicting \(p_g=0\). Thus \(P_6\geq2\), justifying the step only briefly indicated on p.~224. The statement that all plurigenera are positive refers to indices at least two; \(P_1=p_g\) remains zero.

Consequently, within the stated \(q=p_g=0,P_2=1\) class, \(P_3=0\) or \(P_6=1\) detects the order-two, numerically trivial canonical class, whereas positive-order bicanonical divisors give \(P_3\geq1,P_6\geq2\). This is the distinction carried forward into Chapter VII.

\section[Esempi di piani doppi]{Esempi: piani doppi di genere lineare \texorpdfstring{$p^{(1)}=1$}{p(1) = 1}}
\label{cp1-vi-3}
\BookPages{sec.VI.3}{224}{Examples: double planes of linear genus $p^{(1)} = 1$}

\subsection{The imported classification (pp. 224--225)}

Enriques cites his \emph{Sui piani doppi di genere lineare \(p^{(1)}=1\)}, \emph{Rendiconti della R. Accademia dei Lincei}, April and May 1898. That is his reference, not a classification proved in these pages. We have not verified the pages of that paper or the completeness of its classification. The present excerpt supplies examples and calculations.

A double plane branched over a smooth sextic has \(K_X\sim0\), \(q=0,p_g=1\), and all \(P_m=1\). If \(K_X^2=0\) and some \(P_m>1\), the pluricanonical genus-one fibration is preserved by the covering involution. On an invariant smooth genus-one fibre, the involution either has quotient \(\mathbb P^1\), with four branch points, or has a genus-one quotient, in which case the degree-two map is étale. Alternatively it interchanges fibres, inducing a degree-two map on the base. These are the geometric alternatives behind Enriques's two categories.

In category I, the fibres map to lines through \(O\). A branch curve of degree \(2n\) with an ordinary point of multiplicity \(2n-4\) leaves four branch points on a general such line. With multiplicity \(2n-3\), three residual branch points and one odd contribution over \(O\) again give four. Riemann--Hurwitz gives genus one. The asserted normal forms and allowed additional quadruple or \([3,3]\) singularities are imported from the 1898 analysis; the four-point calculation by itself does not prove their exhaustiveness.

In category II, the quotient pencil is a Halphen pencil: after nine blow-ups, it is \(|-sK_Y|\) on a rational surface \(Y\), with plane members of degree \(3s\) and nine points of multiplicity \(s\). Horizontal branch components would ramify a general fibre and change its genus, so the relevant branch components are fibres and possibly the distinguished anticanonical cubic. Cantat and Dolgachev (2012, Proposition 2.2 and §2.2) verify the modern Halphen description, including infinitely near base points and the unique multiple fibre of multiplicity \(s\) when \(s>1\). Enriques cites Enriques--Conforto, \emph{Le superficie razionali}, for this earlier material. The \(\kappa=0\) Enriques examples below also carry chosen genus-one pencils, although such a pencil is not supplied by their constant pluricanonical ring.

\subsection{Resolution and exceptional contributions}

For a smooth double cover \(\pi:\widetilde X\to Y\) determined by \(B\in|2L|\),
\[
\pi_*\mathcal O_{\widetilde X}=\mathcal O_Y\oplus\mathcal O_Y(-L),\quad
K_{\widetilde X}=\pi^*(K_Y+L),
\] \[
\chi(\mathcal O_{\widetilde X})=2\chi(\mathcal O_Y)+\tfrac12L(L+K_Y),\quad
K_{\widetilde X}^2=2(K_Y+L)^2.
\tag{VI-DC}
\]

These formulas follow directly from the local algebra \(\mathcal O_Y\oplus L^{-1}\), the ramification formula, projection formula, and Riemann--Roch on \(Y\). They also give
\[
H^0(\widetilde X,mK_{\widetilde X})=H^0(Y,m(K_Y+L))
\oplus H^0(Y,m(K_Y+L)-L).
\]

For singular branch curves one first uses the \textbf{canonical resolution}: blowing up a point of branch multiplicity \(b\) replaces \(L\) by \(\sigma^*L-\lfloor b/2\rfloor E\), and adds the exceptional curve to the new reduced branch divisor precisely when \(b\) is odd. This rule follows by removing the largest even power of a local exceptional equation from \(z^2=f\). On the smooth canonical resolution \(\widetilde X\), a branch \((-2)\)-curve pulls back to twice a \((-1)\)-curve; the latter must be contracted before computing the absolute \(p^{(1)}\). Enriques's ``impure'' canonical divisors comprise these exceptional contributions. His ``infinitesimal'' elliptic curves are actual exceptional curves on the resolved double cover, not formal infinitesimals in the modern scheme-theoretic sense.

An aligned \([3,3]\) cluster means a triple point followed by a triple point at the specified first infinitely near point, with the prescribed direction through \(O\). Assume that the stated branch singularities are ordinary in the specified successive blow-ups and that no additional singularity changes the invariants. Write \(H,E_0,E_i,E_i'\) for the line class and the total-transform exceptional classes over \(O,A_i,A_i'\). For branch degree \(2n\), multiplicity \(2n-4\) at \(O\), and \(t\) aligned \([3,3]\) clusters, one obtains
\[
\begin{aligned}
L&=nH-(n-2)E_0-\sum_{i=1}^t(E_i+2E_i'),\\
K_Y+L&=(n-3)(H-E_0)-\sum_{i=1}^tE_i'.
\end{aligned}
\]

Here the coefficient \(2E_i'\) is important: after the first odd triple blow-up the new branch also includes \(E_i\), making the second branch multiplicity four. Consequently
\[
K_{\widetilde X}^2=-2t,\qquad \chi(\mathcal O_{\widetilde X})=n-1-t.
\]

The strict transform \(H-E_0-E_i-E_i'\) of each branch line and the strict transform \(E_i-E_i'\) are disjoint branch \((-2)\)-curves. Their \(2t\) lifts are \((-1)\)-curves. Contracting them gives \(K_X^2=0\). The resulting pencil has \(t\) multiple fibres of multiplicity two. For the examples in the text, the canonical adjoint calculation gives \(q=0\), hence \(p_g=n-2-t\). Formula (VI-F) becomes
\[
P_m=\max\{0,\ 1+m(n-3-t)+t\lfloor m/2\rfloor\}.
\tag{VI-I}
\]

This computation both verifies the numerical examples and makes their genericity assumptions explicit.

\begin{center}
\begin{tabular}{lrrrrr}
\hline
Branch & $p_g$ & Double fibres & $P_2$ & $P_3$ & $P_6$\\
\hline
$D_8$, $O^4$, $t=1$ & $1$ & $1$ & $2$ & $2$ & $4$\\
$D_8$, $O^4$, $t=2$ & $0$ & $2$ & $1$ & $0$ & $1$\\
$D_{10}$, $O^6$, $t=2$ & $1$ & $2$ & $3$ & $3$ & $7$\\
$D_{10}$, $O^6$, $t=3$ & $0$ & $3$ & $2$ & $1$ & $4$\\
\hline
\end{tabular}
\end{center}

In each row \(q=0\). The octics occur on pp.~225--226; the two decics occur on pp.~226--227.

Entries not explicitly computed by Enriques are consequences of (VI-I), included as our extension of his checks.

\textbf{The first octic (pp.~225--226).} Bézout forces the line \(r=OA\) into the branch curve: its required intersection multiplicities exceed eight. The residual septic has \(O^3A^2A_1^2\). The canonical adjoint is the unique line \(r\) through \(O,A\), so \(p_g=1\), and (VI-DC) gives \(\chi=2\), hence \(q=0\). After the two exceptional curves are contracted, the canonical divisor is the reduced half-fibre \(E\), with \(2E\sim F\). Thus \(|2K_X|=|F|\), \(P_2=2\), and \(p^{(1)}=1\). The apparent disconnected rational canonical image on the singular plane model is not the canonical divisor on the smooth minimal model.

For completeness, the conics through \(A,A_1\) have class \(\Gamma=2H-E_A-E_{A_1}\), \(\Gamma^2=2\), and \(\Gamma B=10\). Their double covers have genus \(4\) by Riemann--Hurwitz, self-intersection \(4\), and canonical intersection \(2\); bicanonical intersection is \(4\). They form the stated \(\infty^3\), mapping to a double quadric cone with branch degree ten. These numerical claims check. The further construction projects \(D_{10}\) from a triple point \(P\) to the residual septic \(D_7\), while an infinitely near triple point \(P_1\) maps to \(O\). The direction \(PP_1\) lies in the tangent plane along the relevant ruling, and planes through it cut the bicanonical images. This is a geometric construction sketched on p.~226; it is not independently developed there into a full resolution diagram.

\textbf{The second octic and its characters (p.~226).} With two clusters, Bézout gives
\[
B=r+s+D_6(O^2A^2A_1^2B^2B_1^2).
\]

There is no canonical adjoint line through \(O,A,B\) when these are not collinear, so \(p_g=0\); \(\chi=1\), \(q=0\), and \(2K_X\sim0\) with \(K_X\not\sim0\). Thus \(P_2=1,P_3=0\), exactly as Enriques says. His bicanonical ``impure'' divisor consists of twice the four exceptional curves before contraction; afterwards it is zero.

The four exceptional curves in the canonical resolution used here include two extra resolution \((-1)\)-curves over the clusters. Contracting these first leaves the two exceptional branch-line curves counted in Enriques's description; the difference in the number of curves comes from the intermediate models.

The next sentence is internally inconsistent. The text says that the \(\infty^4\) of cubics through \(O,A,A_1,B,B_1\) gives genus \(4\), degree \(6\), and a \textbf{double cubic} surface, normal in \(\mathbb P^4\), with branch degree \(10\). The indicated full cubic system has instead
\[
\begin{aligned}
\Gamma&=3H-E_0-E_A-E_{A_1}-E_B-E_{B_1}=-K_Y,\\
\Gamma^2&=4,\qquad p_a(\Gamma)=1,\qquad \Gamma B=8.
\end{aligned}
\]

Its pullback descends after contracting the four exceptional curves and has square \(8\) and genus \(5\). It has five sections, so its projective dimension is indeed four. The image of \(Y\) is a four-nodal \textbf{quartic} del Pezzo surface in \(\mathbb P^4\), and the one-dimensional branch curve has degree \(8\), with the nodes also involved in the double-cover construction. Thus, for the construction actually named, the consistent tuple is
\[
(\text{genus},\text{degree},\text{image degree},\text{branch degree})
=(5,8,4,8),
\]
not \((4,6,3,10)\). This agrees with Dolgachev (2016, §4, p.~13 in the author PDF), who describes exactly the anticanonical map from the blow-up of the five singular points of an Enriques octic, the four-nodal quartic, and branching in \(|\mathcal O_D(2)|\). The correction concerns the construction named in the text; where the printed numbers come from is not known.

The promised sextic model with double tetrahedral edges is a forward reference, not proved on p.~226. Its birational construction is deferred beyond the present chapter.

\textbf{Two decic examples (pp.~226--227).} For \(D_{10}\) with \(O^6\) and two clusters, the forced lines \(r,s\) leave \(D_8(O^4A^2A_1^2B^2B_1^2)\). The canonical adjoint is the conic \(r+s\); after removing exceptional contributions the canonical divisor consists of the two reduced double fibres. With \(2E_A\sim2E_B\sim F\),
\[
K_X\sim E_A+E_B,\qquad 2K_X\sim2F.
\]

Hence \(p_g=1\), \(P_2=3>p+p^{(1)}=2\), and the bicanonical net corresponds to pairs of lines through \(O\). Linear equivalence must be retained: although \(K_X\equiv F\), it does not follow that \(K_X\sim F\); the latter would give \(p_g=2\).

Adding a third cluster forces the third branch line. There is no conic with a double point at \(O\) passing through three distinct directions \(A,B,E\): such a conic is a union of two lines through \(O\). Thus \(p_g=0\) and, by \(\chi=1\), \(q=0\). With three double fibres, the canonical formula is
\[
K_X\sim-F+E_A+E_B+E_E.
\]

It follows that \(2K_X\sim F\), \(3K_X\sim E_A+E_B+E_E\), and \(6K_X\sim3F\). These identities establish \(P_2=2,P_3=1,P_6=4\), and explain the three double members of the bicanonical pencil and the image by triples of lines. They verify every plurigenus asserted in this paragraph.

\subsection{Halphen covers and the endpoint case (pp. 227–229)}

Let \(Y\) be a Halphen surface of index \(h\), with \(J=-K_Y\) represented by its distinguished cubic. Then \(J^2=0\), the pencil is \(|hJ|\), and for \(a\geq0\),
\[
h^0(Y,aJ)=\lfloor a/h\rfloor+1;
\qquad h^0(Y,aJ)=0\quad(a<0).
\tag{VI-H}
\]

One proof is to use the unique multiple fibre \(hJ\), strip off the fixed remainder of \(aJ\), and identify the movable part with the pullback of the line bundle of degree \(\lfloor a/h\rfloor\) on \(\mathbb P^1\). This is exactly the feature recorded by the normal bundle of \(J\), of order \(h\) in \(\operatorname{Pic}^0(J)\); merely knowing the branch degree and nine multiplicities without the irreducibility and pencil information is not enough to fix all plurigenera. In the source's examples, however, the stated irreducibility actually forces the required index, so this is not an additional hypothesis missing from these particular examples. Indeed, write \(a=qh+r\) with \(0\leq r<h\). Every member of \(|aJ|\) is the sum of \(q\) fibres and the fixed divisor \(rJ\). An irreducible reduced member with \(a>1\) therefore forces \(q=1,r=0\), hence \(a=h\). Applied to the irreducible \(D_{6n}\) and \(D_{6n-3}\), this gives \(h=2n\) and \(h=2n-1\), respectively.

\textbf{First family: an irreducible \(D_{6n}\), \(n>1\).} The nine prescribed points have ordinary multiplicity \(2n\). Here \(h=2n\), \(B\sim2nJ\), and the covering line bundle is \(nJ\). Therefore
\[
K_X=(n-1)\pi^*J,\qquad \chi(\mathcal O_X)=2,
\] \[
P_m=h^0(Y,m(n-1)J)+h^0(Y,(m(n-1)-n)J)
=\left\lfloor\frac{m(n-1)}n\right\rfloor+1.
\tag{VI-H1}
\]

In particular \(p_g=1,q=0,K_X^2=0,P_2=2\). The inverse image \(E=\pi^*J\) is the connected étale double cover of the distinguished cubic: the restriction of \(nJ\) to \(J\) is its nontrivial order-two line bundle. A general fibre of the genus-one pencil on \(X\) has class \(F=nE\). General fibres on \(Y\) split into pairs on \(X\), which is the geometric point of the Comessatti remarks in the footnotes. This splitting follows from the degree-two Stein factor on the base, or equivalently from the square criterion for the restricted cover; parity of intersection multiplicities alone is insufficient.

Thus \(2K_X\sim F+(n-2)E\), exactly explaining the moving elliptic component and fixed part of multiplicity \(n-2\) described on p.~228. The text calls the fixed component the \((n-1)\)-th part of \(L\) (``\((n-1)\)-ma''); it is the \(n\)-th part. Moreover,
\[
P_3=\begin{cases}2,&n=2,\\3,&n\geq3.\end{cases}
\]

The displayed \(P_3=3\) on p.~228 does not hold for \(n=2\), which is also allowed. More precisely, \(3K_X=2F+(n-3)E\) only when \(n\geq3\); at \(n=2\) one has \(3K_X=F+E\). Even for \(n>3\), ``pairs of curves \(L\)'' describes the movable part and leaves a fixed \((n-3)E\) unmentioned. These values come from our computation with the double cover.

\textbf{Second family: \(D_{6n-3}+D_3\).} The irreducible component has multiplicity \(2n-1\) at the nine Halphen points. Now the Halphen index is \(2n-1\), the branch divisor is \(G+J\sim2nJ\), and \(J\) itself is branched. If \(E\) is its reduced inverse image, then \(\pi^*J=2E\), a general fibre is \(F=(2n-1)E\), and
\[
K_X=2(n-1)E,\qquad
P_m=\left\lfloor\frac{m(2n-2)}{2n-1}\right\rfloor+1.
\tag{VI-H2}
\]

For \(n>1\), this gives \(p_g=q+p_a=1\) with \(q=0\), \(K_X^2=0\), and \(P_2=2\), verifying the claims actually printed at the bottom of p.~228. Here \(2K_X=F+(2n-3)E\). The final sentence of the printed paragraph describes only the moving fibre and the doubled image \(D_3^{n-2}\), accounting for \(F+2(n-2)E\); it omits one reduced ramification cubic \(E\). This is visible already in the preceding construction: the ramification divisor is \(C_G+E\), and adding \(\pi^*((n-2)J)\) gives \(C_G+(2n-3)E\). At \(n=2\), the fixed part is still \(E\), whereas the final printed exponent would leave no fixed part. The preceding ramification construction and the value \(P_2=2\) are correct.

\textbf{The irregular extensions.} The sentence on p.~229 allows branch divisors composed of several Halphen fibres and says that in general \(p_a=1,p_g>1,p^{(1)}=1\). Under the stated vertical-cover assumptions, (VI-DC) still gives \(\chi=2\), and the Stein base of the lifted pencil can have genus \(b>0\). Then \(q=b\), \(p_g=1+b\), and \(K_X^2=0\). The source makes a broad structural remark, not a classification of every possible singular fibre configuration.

\subsection{The decic with a nonic and a line (pp. 229--230)}

Enriques cites two papers of L. Campedelli in the \emph{R. Accademia dei Lincei} (1932), whose titles are recorded in the references. The earlier existence and classification are assumed here. The stated branch is a Halphen nonic with nine triple points, three pairs infinitely near and the other three on \(r\), together with \(r\). The points \(A,B,E\) are not collinear. Enriques describes this model as falling outside the stated second-category form because of its exceptional branch line; that component must be removed before comparing the minimal forms. Any candidate canonical conic through the six specified proper points would contain \(r\), leaving an impossible line through \(A,B,E\); hence \(p_g=0\). The branch line has self-intersection \(-2\) on the resolved base and lifts to an exceptional \((-1)\)-curve. Removing it is necessary for the absolute genus calculation. The hypothetical line through \(A,B,E\) used in the virtual canonical discussion would have four branch points, the three odd contributions and the intersection with \(r\), so its double would have genus one by Riemann--Hurwitz; its actual nonexistence is the point of the noncollinearity argument. A direct invariant calculation supplies the other needed information: a smooth decic double plane starts with \(\chi=7,K_X^2=8\). The three proper triple points of the nonic on \(r\) are quadruple points of the total branch, and the second point in each of the three \([3,3]\) clusters also has total branch multiplicity four after the first odd blow-up. These six multiplicity-four steps each lower \(\chi\) by one and \(K_X^2\) by two. The intervening multiplicity-three steps change neither. Hence the smooth canonical resolution has \(\chi=1,K_{\widetilde X}^2=-4\). The branch line and the three first exceptional branch \((-2)\)-curves lift to four \((-1)\)-curves; contracting them gives \(K_X^2=0\). With \(p_g=0\), this also proves \(q=0\).

On the minimal surface, let \(C_2\) be the irreducible bicanonical elliptic curve represented by the cubic \(D_3\), and \(C_3\) the tricanonical elliptic curve represented by \(D_9\). The geometric description yields
\[
2K_X\sim C_2,\qquad3K_X\sim C_3,\qquad
6K_X\sim3C_2\sim2C_3=F.
\]

Thus the fibration has a triple fibre \(3C_2\) and a double fibre \(2C_3\), with \(\chi=1\). Formula (VI-F) gives
\[
P_m=\max\{0,\;1-m+\lfloor m/2\rfloor+\lfloor2m/3\rfloor\},
\]
so \(P_2=P_3=1,P_6=2\), in agreement with the stated invariants. These numbers provide a concrete example of the positive-order case distinguished in §2. The isolation of \(C_3\) can also be justified without invoking the whole formula: if \(|3K_X|\) moved and a member passed through a point of \(C_2\), the zero intersection \(C_2(3K_X)=0\) would force containment of \(C_2\), leaving an effective canonical divisor, a contradiction.

The sentence near the end of p.~230 calls the unique tricanonical image \(D_3\), where \(D_9\) is meant: \(D_3\) has just been identified as bicanonical, while \(D_9\) is tricanonical. The claimed \(P_3=1,P_6=2\) is unaffected. The statements about irreducibility of the lifted cubic and nonics rely on Comessatti's criterion, cited through Enriques--Chisini, Book V, Chapter IV, §38, vol.~III, p.~445. The commentary checks their compatibility with the divisor and fibration calculation; it does not supply new equations for the branch curve or independently re-prove the existence of the required nine-point configuration.

\section{Condizioni di razionalit\`a di una superficie}
\label{cp1-vi-4}
\BookPages{sec.VI.4}{230}{Conditions for a surface to be rational}

\subsection{Exact statement and what the excerpt establishes}

For a smooth projective surface over an algebraically closed field of characteristic zero,
\[
X\text{ is rational}\quad\Longleftrightarrow\quad q(X)=0,\ P_2(X)=0.
\]

Equivalently, in Enriques's notation, \(p_a=P_2=0\). Indeed a nonzero canonical section has a nonzero square, so \(P_2=0\) implies \(p_g=0\); hence \(p_a=p_g-q=0\) then implies \(q=0\). Rationality gives the converse vanishing by birational invariance and the direct calculation on \(\mathbb P^2\). Vanishing of \(p_g,q\) alone is insufficient, as the preceding Enriques examples show.

The source credits Castelnuovo's \emph{Sulle superficie di genere zero} (1896), citing \emph{Memorie scelte}, p.~307. It explicitly uses earlier rationality theorems of Noether and Clebsch--Noether, referring to Enriques--Conforto. The present argument is substantial: it divides into two cases, analyses the last adjoints, and treats a fixed-component case. It is not merely an assertion of the criterion. Nevertheless some residual-system and irreducibility steps are compressed into assertions, so the historical proof should not be labelled fully expanded in modern foundations.

\subsection{Case I: a system of negative canonical intersection (pp. 231–234)}

Take an irreducible moving system \(C\) with \(n=C^2>2\pi-2\); equivalently \(K_X C<0\). After making it a suitable hyperplane system, put \(d=n-(2\pi-2)>0\). The adjoints \(C+jK_X\) have degrees against \(C\)
\[
2\pi-2,\quad2\pi-2-d,\quad2\pi-2-2d,\ldots.
\]

A positive ample degree cannot become negative for an effective divisor, so this process terminates. The proof assumes that the last system of positive dimension can be tracked through removing fixed components and, if necessary, replacing a system by its moving part.

If the last irreducible system has no positive-dimensional adjoint, its genus is zero or one. The relevant cohomological fact is
\[
0\longrightarrow\mathcal O_X(K_X)\longrightarrow
\mathcal O_X(K_X+D)\longrightarrow\omega_D\longrightarrow0.
\]

For \(p_g=q=0\) and a smooth irreducible \(D\), it yields \(h^0(K_X+D)=g(D)\). Thus an adjoint of projective dimension at most zero means \(g(D)\leq1\). This fills in the numerical step on p.~231.

If the genus is zero, a pencil of rational curves makes the surface rational. On resolving its base points, the generic fibre is a genus-zero curve over \(\mathbb C(t)\); the Noether--Enriques theorem, or the existence of a rational section over this field, gives a birational ruled surface over \(\mathbb P^1\). Enriques assumes that result from earlier work.

For an elliptic complete system of dimension \(r\geq2\), the sequence \(0\to\mathcal O_X\to\mathcal O_X(D)\to\mathcal O_D(D)\to0\) and \(q=0\) show that its characteristic series is complete. Since \(D^2>0\), curve Riemann--Roch gives \(r=D^2\). Imposing \(r-2\) general simple base points leaves a net of degree two on the blown-up surface. Its general member has genus one, so the resulting double-plane branch has degree four. This is the classical Clebsch case, whose rationality is imported. ``Containing a net of degree two'' includes the imposed base points; merely taking an arbitrary three-dimensional subspace would not lower \(D^2\).

If the final elliptic system is a pencil, Enriques passes to the preceding genus-two system, of dimension at least two. He argues that the hyperelliptic conjugate of a point remains fixed as the curve varies through that point; otherwise it traces a rational component of the elliptic pencil. This is a geometric sketch of the existence of a surface involution. For an adjoint \(D=K_X+C\), \(p_g=q=0\) and smooth connected \(C\), the same cohomology sequence gives \(H^1(X,D)=0\): the map \(H^1(\omega_C)\to H^2(K_X)\) is the trace isomorphism. Hence its characteristic series is not only complete but nonspecial.

On a hyperelliptic curve of genus \(g\), a complete series composed with the hyperelliptic \(g^1_2\) is a multiple \(a g^1_2\) only while no extra anti-invariant sections appear. If it is also nonspecial, the borderline value is \(a=g\), giving degree \(2g\) and projective dimension \(g\). For a surface system of dimension \(r\), the characteristic projective dimension is \(r-1\), so
\[
g=r-1,\qquad D^2=2(r-1).
\]

For \(g=2\), this gives \(r=3,D^2=4\), exactly the \(\infty^3\) printed on p.~232. The map has degree two onto a quadric. In the branch configuration retained after excluding rational pencils, the quadric is a cone; its ruling has three moving branch points and the vertex supplies the fourth. A smooth quadric would have branch bidegree \((a,b)\) with even entries and \(a+b=6\); one ruling then has at most two branch points, returning to a rational pencil already disposed of. This gives the missing qualification behind the short parity argument in the text: degree six alone does not force bidegree \((3,3)\). The double-cone model is birational to Noether's double plane with a sextic having an infinitely near pair of triple points. Its rationality is again assumed, not established anew in this subsection. The source also assumes the earlier existence of the particular double-plane models; the divisor calculation is not an independent construction of their defining equations.

\subsection{Fixed parts and composite adjoints (pp. 232–234)}

If an adjoint has fixed part \(\theta\) and an irreducible moving part of dimension at least two, Enriques says that one can continue after stripping \(\theta\). This requires control of the cohomology and arithmetic genus of the new system; a fixed-part removal does not automatically preserve all the vanishing statements just proved for an actual adjoint. The excerpt does not supply that control in full generality. Under the required completeness and nonspeciality hypotheses, the moving rational and elliptic systems have degree \(r-1\) and \(r\), respectively, by curve Riemann--Roch. These numerical assertions survive; the missing point is their applicability after arbitrary fixed parts have been removed.

For a moving part composed with a pencil \(|L|\), regularity makes the base rational. Rational members settle rationality immediately. Otherwise, let their genus be \(\rho>0\). The fixed part is fundamental for the preceding irreducible system: the restricted canonical series has no base points, so \(\theta\) cannot meet a general preceding member. Restriction of the complete canonical series to that member is composed with the pencil. A degree-one restriction would return to the rational case already treated; in the remaining situation its degree \(\nu>1\) is necessarily two, since a canonical map of a nonhyperelliptic curve is birational. The preceding curves are therefore hyperelliptic, and the pencil consists of their bisecants.

Using completeness and nonspeciality again, the text obtains
\[
n_{h-1}=2(r_{h-1}-1),\qquad
\pi_{h-1}=r_{h-1}-1.
\]

Subtracting \(L\) is said to impose two conditions and to lower the genus by one. If the residual curve has the required connectedness and arithmetic genus, the addition formula
\[
\pi_{h-1}=(\pi_{h-1}-1)+\rho+i-1
\]
with \(i=L\cdot(\text{residual})\geq1\) gives \(\rho+i=2\), hence \(\rho=i=1\). These numerical deductions are correct. The omitted issue is establishing those residual hypotheses and the asserted behaviour after all fixed parts have been removed. Connectedness of the original member alone should not be substituted for an argument about every residual system.

On an elliptic curve a degree-one complete linear series is fixed. Identifying that fixed point with the pencil base point is part of the compressed incidence argument. Enriques uses it to conclude that residual curves split into members of the pencil and that the degree-two image is a cone of degree \(m=r_{h-1}-1\) in \(\mathbb P^{m+1}\). The hyperelliptic branch degree on a general hyperplane section is \(2+2\pi_{h-1}=2m+2\). Each ruling must contain at least three moving branch points if its double cover has positive genus. Therefore
\[
3m\leq2m+2,
\]
so \(m\leq2\). The excluded plane/rational cases leave \(m=2\), the quadric-cone case already treated. This verifies the arithmetic of pp.~233--234 while identifying the geometric assertions that remain sketched.

\subsection{Case II and the minimal-model proof}

If every relevant irreducible moving system satisfies \(K_X C\geq0\), Enriques uses §2 to deduce \(P_2\geq p^{(1)}\). Since \(P_2=0\), \(p^{(1)}\leq0\), so \(K_X^2\leq-1\). Successive adjoints decrease intersection with \(K_X\) by \(K_X^2\); either an adjoint violates the assumed nonnegativity, or the process terminates and returns to Case I. His final assertion that an appropriate multiple of a reducible system can be combined with a regular system to produce an irreducible system is another indicated construction rather than a proof in the excerpt.

A modern proof avoids these residual-system choices. Contract \((-1)\)-curves. The surface minimal-model theorem gives a minimal model with \(K_X\) nef, or a geometrically ruled/rational model. Suppose \(K_X\) were nef. Because \(P_2=0\), \(p_g=0\); together with \(q=0\), this gives \(\chi=1\). Riemann--Roch for \(-K_X\) and Serre duality yield
\[
h^0(-K_X)+h^0(2K_X)=1+K_X^2+h^1(-K_X)\geq1.
\]

Thus \(-K_X\) is effective. A nef \(K_X\) has nonnegative intersection with an ample class, whereas a nonzero effective \(-K_X\) has positive ample degree, a contradiction. If the divisor is zero instead, then \(K_X\sim0\), contradicting \(P_2=0\). Hence the minimal model is ruled or rational. For a ruled model over \(B\), \(q=g(B)\); therefore \(B\simeq\mathbb P^1\), and the surface is rational.

This is a complete proof \textbf{relative to the surface minimal-model theorem}, which is cited here and not proved again. Hassett (2009, Theorem 2.26, p.~178, with Corollary 2.20) supplies this modern formulation; Kumar (2008a, Lecture 9, Theorem 1 and its reductions) supplies an alternative proof closer to the classical adjunction method. Zariski's \emph{On Castelnuovo's criterion of rationality \(p_a=P_2=0\) of an algebraic surface} (1958) is the precise later reference for the characteristic-\(p\) rationality theorem, as explicitly recorded by Hassett (2009, Remark 2.29). It extends the theorem and treats its foundations. The accompanying \emph{The problem of minimal models in the theory of algebraic surfaces} (1958) addresses the minimal-model foundations.

The field must be algebraically closed. For example, a smooth anisotropic quadric over \(\mathbb R\) can have \(q=P_2=0\) and no real point, hence cannot be \(\mathbb R\)-rational. The classical criterion concerns geometric rationality, not arbitrary-field rationality. In positive characteristic the cohomological \(q=h^1(\mathcal O)\) must also be distinguished from the dimension of a possibly nonreduced Picard scheme; the complex-analytic identifications do not carry over by themselves.

The contrast between the two principal arguments is precise. The component proof of \(K_X^2\ge0\) and the distinct-products proof of \(P_6\ge2\) are complete once their stated hypotheses are imposed. The adjoint-system proof of rationality additionally needs the geometric and cohomological control of moving and residual systems identified above. The method is Castelnuovo's, with details simplified by Enriques; we have not compared every step with the paper of 1896.

\begin{remark}[Further calculations already determined by the examples]
The four category-I configurations, both Halphen families, and the final
$(2,3)$-multiple-fibre example determine every $P_m$ through the displayed
floor-function formulas. They give periodic corrections to linear growth,
and identify the exceptional $n=2$ value in the first Halphen family. A
resolution graph recording branch parity at each blowup and the contraction
of each lifted branch $(-2)$-curve would make the different intermediate
exceptional-curve counts explicit; the existence and genericity of any
chosen branch equation would remain a separate task. Where the numbers printed on p. 226 come from remains open: the named cubic system determines the quartic construction given above, but these pages do not show whether they belong to another construction or are misprints.
\end{remark}

\clearpage\section*{Works cited in the Introduction and in Chapters~I--VI}\markboth{Works cited}{}\addcontentsline{toc}{section}{Works cited in the Introduction and in Chapters I–VI}

The list contains the works cited in the Introduction and in Chapters I--VI. The notes say how far each work was consulted for this commentary. Older works that the book cites in a short form are given as in the book, where we could not find out more; a title in square brackets is a description. Where two editions, an offprint and a journal, or two works with similar titles could be confused, the entry says which is meant.

\begin{sloppypar}
\begin{itemize}
\item Albanese, G. (1924). Trasformazione birazionale di una superficie algebrica qualunque in un'altra priva di punti multipli. \emph{Rendiconti del Circolo Matematico di Palermo}. Cited on p.~6 as here, without volume and pages.

\item Alzati, A., \& Tortora, A. (2002). On connected divisors. \emph{Advances in Geometry, 2}(3), 243--258. \href{https://doi.org/10.1515/advg.2002.012}{doi:\nolinkurl{10.1515/advg.2002.012}}. Used for terminology; the commentary gives its own proof for exceptional divisors.

\item Baker, H. F. (1936). On the proof of a lemma enunciated by Severi. \emph{Mathematical Proceedings of the Cambridge Philosophical Society, 32}(2), 253--259. \href{https://doi.org/10.1017/S0305004100001808}{doi:\nolinkurl{10.1017/S0305004100001808}}. We have seen the abstract, not the proof.

\item Barber, S. F., \& Zariski, O. (1935). Reducible exceptional curves of the first kind. \emph{American Journal of Mathematics, 57}(1), 119--141. \href{https://doi.org/10.2307/2372025}{doi:\nolinkurl{10.2307/2372025}}. We have not read the whole paper.

\item Bauer, I., \& Catanese, F. (2021). \(\mathfrak S_5\)-equivariant syzygies for the Del Pezzo surface of degree 5. \emph{Rendiconti del Circolo Matematico di Palermo, Series 2, 70}, 97--120. \href{https://doi.org/10.1007/s12215-020-00483-9}{doi:\nolinkurl{10.1007/s12215-020-00483-9}}. Published online in 2020. Section 2 has the anticanonical model and its automorphism group.

\item Beauville, A. (1978). \emph{Surfaces alg\'ebriques complexes}. Ast\'erisque, 54. Soci\'et\'e Math\'ematique de France. Especially I.12--I.16, III.20, VIII.2--VIII.5, and VIII, Exercise 11. \href{https://www.numdam.org/item/AST_1978__54__R1_0/}{NUMDAM record}. Also Theorems I.11--I.12, Sections I.14--I.17, and Chapter II.

\item Beauville, A. (1996). \emph{Complex algebraic surfaces} (2nd ed.). Cambridge University Press. \href{https://doi.org/10.1017/CBO9780511623936}{doi:\nolinkurl{10.1017/CBO9780511623936}}. For the formulas, blowups, and contractions we used the author's lecture slides below. The commentary on Chapter IV uses Theorems I.11--I.12 and Remarks I.13, which stand in the \href{https://assets.cambridge.org/97805214/95103/excerpt/9780521495103_excerpt.pdf}{publisher excerpt}.

\item Beauville, A. (2020, July). \emph{Algebraic surfaces} {[}Lecture slides{]}. Université Côte d'Azur. \href{https://math.univ-cotedazur.fr/~beauvill/conf/Shanghai.pdf}{Full text}. Lecture I, slides 2--12, has the intersection and genus formulas; Lecture II, slides 18--27, blowups and minimal surfaces.

\item Bertini, E. (1882). Sui sistemi lineari. \emph{Rendiconti del Reale Istituto Lombardo, Series 2, 15}, 24--28. Enriques gives December 1880; on the two dates see Kleiman (1998).

\item Bertini, E. (1894). La geometria delle serie lineari sopra una curva piana secondo il metodo algebrico. \emph{Annali di Matematica Pura ed Applicata}, series II, \emph{22}. Enriques cites Section 21(b), (g), on pp. 64--65. We have not compared the originals on the question of priority.

\item Bonnesen, T. (1906). Sur les s\'eries lin\'eaires triplement infinies de courbes alg\'ebriques sur une surface alg\'ebrique. \emph{Bulletin de l'Acad\'emie Royale des Sciences et des Lettres de Danemark}, no. 4. As cited on p. 173, where the footnote has the initial P. and the text T.

\item Brill, A., \& Noether, M. (n.d.). Work on the curve-theoretic Restsatz cited in \emph{Mathematische Annalen}, volume 7. As cited on p.~28.

\item Bronowski, J. (1938). {[}Title not given.{]} \emph{Journal of the London Mathematical Society}. Cited by Enriques at p.~146 in connection with Hodge's base theorem.

\item Brosnan, P. (n.d.). \emph{UMD 808J: Algebraic surfaces} {[}Course notes{]}. University of Maryland. \href{https://math.umd.edu/~pbrosnan/notes/Surfaces/index.html}{Online record}. Cited are Section 3.1, Proposition 3.1; Section 3.2, Theorem 3.4; Section 4.2 for adjunction, Riemann--Roch, and blowups; Sections 4.6 (elimination of indeterminacy) and 4.10 (Castelnuovo contraction), Theorems 2.1 and 3.15 (Nakai--Moishezon and Hodge index), and Theorem 3.4 in \href{https://math.umd.edu/~pbrosnan/notes/Surfaces/sect0017.html}{sect0017.html}. Also cited are the author's pages \href{https://math.umd.edu/~pbrosnan/notes/Surfaces/sect0016.html}{sect0016.html}, \href{https://math.umd.edu/~pbrosnan/notes/Surfaces/sect0028.html}{sect0028.html} and \href{https://math.umd.edu/~pbrosnan/notes/Surfaces/sect0007.html}{sect0007.html}.

\item Burniat, P. (1952). Surfaces algébriques à système canonique pur dégénéré. \emph{Bulletin de la Classe des sciences, Académie Royale de Belgique, 38}, 1030--1043. \href{https://doi.org/10.3406/barb.1952.69760}{doi:\nolinkurl{10.3406/barb.1952.69760}}. Page 1030 discusses Pompilj's examples of 1948. We have not read the whole article.

\item Calabri, A., \& Ciliberto, C. (2010). Birational classification of curves on rational surfaces. \emph{Nagoya Mathematical Journal, 199}, 43--93. \href{https://doi.org/10.1215/00277630-2010-003}{doi:\nolinkurl{10.1215/00277630-2010-003}}. We have not read the paper.

\item Calabri, A., \& Ferraro, R. (2002). Explicit resolutions of double point singularities of surfaces. \emph{Collectanea Mathematica, 53}(2), 99--131. \href{https://arxiv.org/abs/math/9911183}{arXiv:math/9911183}. We cite version 3, which has two authors: Section 3, equations (3.2)--(3.3); Theorem 7.4; Section 9 and Theorem 9.7; Sections 10--11; Section 14, especially Theorem 14.13. The journal has other page numbers.

\item Campedelli, L. (1931). Sulla postulazione di una curva \(i\)-pla. \emph{Rendiconti del Circolo Matematico di Palermo, 55}. Cited by Enriques at p.~114; we have not seen the original.

\item Campedelli, L. (1932). Sui piani doppi con curve di diramazione del decimo ordine. \emph{Rendiconti dell'Accademia Nazionale dei Lincei}, series VI, \emph{15}, 358--362. Listed in a bibliography of the university of Rome, \href{https://www.mat.uniroma3.it/users/sernesi/BIBLIOGRAFIA/campedelli.htm}{online}. The commentary checks the construction from Enriques's account; we have not read the original.

\item Campedelli, L. (1932a). Sopra alcuni piani doppi notevoli con curva di diramazione del $10^\circ$ ordine. \emph{Reale Accademia dei Lincei}. As cited on pp. 204 and 229.

\item Campedelli, L. (1932b). Sui piani doppi con curva di diramazione del $10^\circ$ ordine. \emph{Reale Accademia dei Lincei}. As cited on pp. 204 and 229.

\item Campedelli, L. (1932c). Sui piani doppi con curva di diramazione dell'ottavo ordine. \emph{Reale Accademia dei Lincei}. As cited on p. 204.

\item Campedelli, L. (1934a). Sul computo dell'invariante di Zeuthen--Segre per una superficie algebrica. \emph{Rendiconti dell'Accademia dei Lincei}, series 6, \emph{XIX}. As cited on p. 172.

\item Campedelli, L. (1934b). \emph{Ancora sul computo ecc.} \emph{Rendiconti dell'Accademia dei Lincei}, series 6, \emph{XIX}. Abbreviated title as cited on p. 172.

\item Campedelli, L. (1936). {[}Work on surfaces of degree \(2n\) with eight \(n\)-fold points.{]} \emph{Atti della Reale Accademia di Torino}. Enriques gives no title or pages at p.~123. The title is probably \emph{Sulle superficie di ordine 2n con otto punti n-pli}. We have not seen the article.

\item Campedelli, L. (1940a). La classificazione dei piani doppi con tutti i generi uguali all'unit\`a. \emph{Atti del 2$^\circ$ Congresso dell'Unione Matematica Italiana}. Bologna. As cited on p. 204.

\item Campedelli, L. (1940b). Le superficie con i generi uguali all'unit\`a, rappresentabili in infiniti modi sul piano doppio. \emph{Rendiconti del Seminario Matematico della Reale Universit\`a di Roma}, series V, \emph{I}. As cited on p. 204.

\item Campedelli, L. (1940c). Sopra i piani doppi con tutti i generi uguali all'unit\`a. \emph{Rendiconti del Seminario Matematico di Padova, XI}. As cited on p. 204.

\item Cantat, S., \& Dolgachev, I. (2012). Rational surfaces with a large group of automorphisms. \emph{Journal of the American Mathematical Society, 25}(3), 863--905. \href{https://doi.org/10.1090/S0894-0347-2012-00732-2}{doi:\nolinkurl{10.1090/S0894-0347-2012-00732-2}}. Proposition 2.2 and Section 2.2.

\item Caporali, E. (n.d.). [Work on the Jacobian of a net of Jacobians; title not given]. Named on p.~180, without a title.

\item Casas-Alvero, E. (2000). \emph{Singularities of plane curves}. Cambridge University Press. \href{https://doi.org/10.1017/CBO9780511569326}{doi:\nolinkurl{10.1017/CBO9780511569326}}. Chapter 3, ``Infinitely near points,'' pp.~67--118, \href{https://doi.org/10.1017/CBO9780511569326.005}{doi:\nolinkurl{10.1017/CBO9780511569326.005}}; chapter 4, ``Virtual multiplicities,'' pp.~119--158, \href{https://doi.org/10.1017/CBO9780511569326.006}{doi:\nolinkurl{10.1017/CBO9780511569326.006}}. We have seen the publisher's summaries of the chapters, not the book.

\item Castelnuovo, G., \& Enriques, F. (1900/1901). Sopra alcune questioni fondamentali nella teoria delle superficie algebriche. \emph{Annali di Matematica, Serie 3, 6}, §4. Enriques cites it on p.~142 with two slightly different titles and the year 1900, on p.~58, for the elimination of exceptional curves, without a title, and on pp.~170 and 172 in short form. We have not seen the original.

\item Castelnuovo, G. (1891). Osservazioni intorno alla geometria sopra una superficie. Nota I. \emph{Rendiconti dell'Istituto Lombardo}. Reprinted in \emph{Memorie scelte}, item XVII. Cited by Enriques at p.~122.

\item Castelnuovo, G. (1891). Ricerche generali sopra i sistemi lineari di curve piane. \emph{Memorie della Reale Accademia delle Scienze di Torino, Series 2, 42}. Reprinted in \emph{Memorie scelte di geometria algebrica}, pp.~137 ff., Zanichelli, 1937. Named on p.~19 for the characteristic series.

\item Castelnuovo, G. (1893). Sui multipli di una serie lineare di gruppi di punti appartenente ad una curva algebrica. \emph{Rendiconti del Circolo Matematico di Palermo, 7}. \href{https://doi.org/10.1007/BF03012436}{doi:\nolinkurl{10.1007/BF03012436}}. Enriques cites \emph{Memorie scelte}, p.~95 and item VIII (pp.~103 and 120). We have not seen the original.

\item Castelnuovo, G. (1896). Alcuni risultati sui sistemi lineari di curve appartenenti ad una superficie algebrica. \emph{Memorie della Società Italiana delle Scienze (detta dei XL), Serie 3, 10}, 82--123. \href{https://media.accademiaxl.it/memorie/S3-VX-1896/Castelnuovo82-123.pdf}{Academy scan}. Enriques cites \emph{Memorie scelte}, p.~335 and item XXII (pp.~115 and 140). We have not read the whole proof in the original.

\item Castelnuovo, G. (1896). Sulle superficie di genere zero. \emph{Memorie della Societ\`a Italiana delle Scienze}, series III, \emph{10}. Cited on p.~93. We have not seen the original. Chapter VI cites the reprint in \emph{Memorie scelte}, p.~307, on p.~230.

\item Castelnuovo, G. (1897). Alcune proprietà fondamentali dei sistemi lineari di curve tracciati sopra una superficie algebrica. \emph{Annali di Matematica, Serie 2, 25}. Reprinted in \emph{Memorie scelte}, item XXIII. Cited by Enriques at pp.~118 and 140.

\item Castelnuovo, G. (1897). Sul genere lineare di una superficie e sulla classificazione a cui esso d\`a luogo. \emph{Rendiconti della Reale Accademia dei Lincei}, Vol. VI. Enriques's p. 55 footnote also points to \emph{Memorie scelte}, p. 443. The footnote on p.~142 also names \emph{Memorie scelte}, item XXIV.

\item Castelnuovo, G. (1898, December 25). Communication to F. Enriques, no. 4. \emph{Rendiconti del Circolo Matematico di Palermo}. As cited on p.~40. We have not found the letter itself.

\item Catanese, F. (2013). A superficial working guide to deformations and moduli. In \emph{Handbook of moduli} (Vol. I, pp. 161--215). International Press. \href{https://arxiv.org/abs/1106.1368}{arXiv:1106.1368}. Section 1.3, p. 13 of the preprint, for the Enriques--Kuranishi inequality and its attribution.

\item Catanese, F., Franciosi, M., Hulek, K., \& Reid, M. (1999). Embeddings of curves and surfaces. \emph{Nagoya Mathematical Journal, 154}, 185--220. \href{https://doi.org/10.1017/S0027763000025381}{doi:\nolinkurl{10.1017/S0027763000025381}}. Theorem 3.3, pp.~194--195; §6, p.~206. The numerically 2-connected dualizing-sheaf theorem is distinct from the constant-functions lemma for 1-connected divisors.

\item Cayley, A. (1870). {[}Spatial-curve postulation formulas; title and publication not given at the cited passage.{]} Attributed by Enriques at p.~102.

\item Cayley, A. (1871). On the deficiency of certain surfaces. \emph{Mathematische Annalen, 3}. Cited by Enriques at pp.~121 and 137. On p.~102 Enriques also names Cayley (1870) for the postulation of space curves, without a title.

\item Chisini, O. (1921). La risoluzione delle singolarità delle superficie mediante trasformazioni birazionali dello spazio. \emph{Memorie dell'Accademia delle Scienze di Bologna}. Cited on p.~6. We have not seen the original.

\item Chisini, O. (1934). Un teorema di esistenza dei piani multipli (Notes I and II). \emph{Atti dell'Accademia dei Lincei}, series VI, \emph{19}. As cited on p. 199.

\item Chisini, O. (1938). Un pi\`u generale teorema di esistenza dei piani multipli. \emph{Atti dell'Accademia dei Lincei}, series VI, \emph{27}. As cited on p. 199.

\item Chisini, O. (1939). Altre curve di diramazione dei piani $n$-pli. \emph{Atti dell'Accademia dei Lincei}, series VI, \emph{29}. As cited on p. 199.

\item Chisini, O. (1944). Sulla identit\`a birazionale delle funzioni algebriche di due variabili dotate di una medesima curva di diramazione. \emph{Rendiconti dell'Istituto Lombardo di Scienze e Lettere}. As cited on p. 193.

\item Ciliberto, C., \& Flamini, F. (2011). On the branch curve of a general projection of a surface to a plane. \emph{Transactions of the American Mathematical Society, 363}(7), 3457--3471. \href{https://doi.org/10.1090/S0002-9947-2011-05401-2}{doi:\nolinkurl{10.1090/S0002-9947-2011-05401-2}}. We used the authors' preprint \href{https://arxiv.org/abs/0811.0467}{arXiv:0811.0467} (v2, 2010), especially §2, Definitions 2.1 and 2.3, Remark 2.2, and Theorems 2.4--2.6. The theorem used here is the one on the double curve in \(\mathbb P^3\), quoted in that paper.

\item Clebsch, A. (1868). [Note on everywhere finite double integrals of the first kind, cited by Enriques on p. 62.] \emph{Comptes rendus}. The citation gives no title.

\item Clebsch, A. (1870; frequently cited as 1871 by bound volume). Ueber den Zusammenhang einer Klasse von Fl\"achen-abbildungen mit der Zweitheilung der Abel'schen Functionen. \emph{Mathematische Annalen, 3}, 45--75. \href{https://doi.org/10.1007/BF01443905}{doi:\nolinkurl{10.1007/BF01443905}}. The publisher dates the issue to March 1870; the book has 1861.

\item Conforto, F. (1939). \emph{Le superficie razionali}. Zanichelli. Based on Enriques's lectures; on p.~26 the book also cites the edition of 1945. This is the work cited as Enriques--Conforto. Cited are Book II, chapter II, Section 7, p.~273; Book I, chapter VIII; pp.~196, 204, and 206--207; Section 27, p.~489; and chapter VI, Section 37, p.~496.

\item De Franchis, M. (n.d.). {[}General theorem on irregular double planes; title, date, and publication not given.{]} Attribution in Enriques's footnote at p.~157. The commentary constructs the irregular example anew.

\item De Jonqui\`eres, E., and Beck (1878, as cited). [Observation on infinitesimal intersections at nodes and cusps]. \emph{Mathematische Annalen, 14}. Page 207 associates this observation with both names and gives no article title; it also refers to Enriques--Chisini, Book II, Chapter II. Whether they wrote a paper together we do not know.

\item Deligne, P. (1981). Le groupe fondamental du compl\'ement d'une courbe plane n'ayant que des points doubles ordinaires est ab\'elien (d'apr\`es W. Fulton). \emph{S\'eminaire Bourbaki, 1979--1980}, Expos\'e 543, 1--10. \href{https://www.numdam.org/item/SB_1979-1980__22__1_0/}{NUMDAM record}. Introduction and Theorem 1.

\item Dolgachev, I. V. (2012). \emph{Classical algebraic geometry: A modern view}. Cambridge University Press. \href{https://doi.org/10.1017/CBO9781139084437}{doi:\nolinkurl{10.1017/CBO9781139084437}}. Cited for the year 1871 that its bibliography gives for Clebsch's paper in volume 3.

\item Dolgachev, I. V. (2016). A brief introduction to Enriques surfaces. In \emph{Development of moduli theory---Kyoto 2013} (Advanced Studies in Pure Mathematics, Vol. 69, pp. 1--32). Mathematical Society of Japan. \href{https://arxiv.org/abs/1412.7744}{arXiv:1412.7744}. The conductor and the tetrahedral sextic are treated in Section 2, pp.~3--4, equation (1), of version 2 of the preprint. Chapter VI also uses Section 4, especially p.~13 of the author manuscript, for the corrected quartic del Pezzo model.

\item Du Val, P. (1936). Reducible exceptional curves. \emph{American Journal of Mathematics, 58}(2), 285--289. \href{https://doi.org/10.2307/2371038}{doi:\nolinkurl{10.2307/2371038}}.

\item Ein, L., \& Lazarsfeld, R. (1997). Singularities of theta divisors and the birational geometry of irregular varieties. \emph{Journal of the American Mathematical Society, 10}(1), 243--258. Proposition 3.1 and equation (3.1.1), p. 254. \href{https://www.math.stonybrook.edu/~cschnell/pdf/references/EinLazarsfeld.pdf}{Full text}.

\item Enriques, F., \& Chisini, O. (1915, 1918, 1924, 1934). \emph{Lezioni sulla teoria geometrica delle equazioni e delle funzioni algebriche} (4 vols.; also cited in abbreviated form without \emph{Lezioni sulla}). Zanichelli. Enriques builds on these lectures throughout the book. The Introduction and Chapter I cite Book I, Section 23; Book II, chapter I, Sections 3 and 5, volume I, pp.~167 and 180; Books III--IV, volume II, including p.~289 and pp.~327 ff.; and Book V, volume III, including pp.~78, 399, 405, and 485. The reference on p.~39 is to Book IV in volume II, printed as Book I. Chapter II cites volume II (1918), Book III, chapter I, Section 5, and Book IV, chapter IV, Section 39, pp.~634 ff., printed as Book XV. Chapter III cites Book IV; Book V, Section 12, volume III, pp.~90 and 93; Book V, chapter I, note to Section 10, volume III, pp.~73 and 485; and Book V, chapter IV, Section 42, volume III, p.~482. Chapter IV chiefly invokes Book V, volume III, for curve theory, and cites the work again at p.~164. Chapters V--VI also cite Book II, chapter II, volume I, p.~331 and volume II, p.~286; Book V, Section 3, volume III, p.~18; Book V, chapter III, Section 33, volume III, p.~355; Book V, chapter IV, Section 38, volume III, p.~445; and Book VI, Section 40, volume IV, p.~246.

\item Enriques, F., \& Fano, G. (n.d.). [Result concerning continuous projective automorphisms.] On p.~206 Enriques cites the result after Conforto (1939), chapter VI, Section 37, p.~496, without naming the paper.

\item Enriques, F., \& Severi, F. (1909, as cited). M\'emoire sur les surfaces hyperelliptiques. \emph{Acta Mathematica}. As cited on p. 190, without pages.

\item Enriques, F. (1893). Una questione sulla linearità dei sistemi di curve appartenenti ad una superficie algebrica. \emph{Rendiconti della Reale Accademia dei Lincei, Series 5, 2}, 3--8. Official collected-works scan: \href{https://www.federigoenriques.org/wp-content/uploads/opere/pdf/GM_Enriques_1893_3.pdf}{National-edition scan}. The statement, the counterexample, and the proof stand on pp.~4--7.

\item Enriques, F. (1893/1894). \emph{Ricerche di geometria sulle superficie algebriche}. Clausen (1893 offprint); \emph{Memorie della Reale Accademia delle Scienze di Torino}, series II, \emph{44}, 171--232 (1894 journal publication). The official \href{https://www.federigoenriques.org/indice-cronologico-delle-opere/}{chronological archive} distinguishes the two versions. The book cites the 1893 work at pp.~21, 142, 150, and 186, including IV, Section 4; the offprint and the journal volume have different years. This is a different work from Enriques's 1893 paper on the linearity criterion.

\item Enriques, F. (1895). [Rational divisor-family criterion, attributed without a work title on p. 100.] The commentary gives a modern proof with the Picard variety.

\item Enriques, F. (1896). Introduzione alla geometria sopra le superficie algebriche. \emph{Memorie della Società Italiana delle Scienze detta dei XL}, Series 3, \emph{10}, 1--81. \href{https://www.federigoenriques.org/indice-cronologico-delle-opere/}{National-edition record}. The book cites §§15--16. We have not read the whole article.

\item Enriques, F. (1896). Sui piani doppi di genere uno. \emph{Memorie della Societ\`a Italiana delle Scienze}. Cited on p.~79. We have not seen the original. On p.~203 the title has the numeral 1 in place of \emph{uno}.

\item Enriques, F. (1898, April--May). Sui piani doppi di genere lineare $p^{(1)}=1$. \emph{Rendiconti della Reale Accademia dei Lincei}. As cited on pp. 203 and 224. We have not seen the original.

\item Enriques, F. (1899). Una proprietà delle serie continue di curve appartenenti ad una superficie algebrica regolare. \emph{Rendiconti del Circolo Matematico di Palermo, 13}. Cited at p.~137. We have not seen the original.

\item Enriques, F. (1899). Universit\`a di Bologna. Programma del corso di Geometria superiore per l'anno 1897--98. \emph{Bollettino di Bibliografia e Storia delle Scienze Matematiche, 2}, 76--78.

\item Enriques, F. (1901). Intorno ai fondamenti della geometria sopra le superficie algebriche. \emph{Atti della Reale Accademia delle Scienze di Torino, 37}, 19--40. For the year of the lectures its opening and the book of 1949 differ; the title of the programme gives 1897--98.

\item Enriques, F. (1904). [Algebraic proof of the theorem on the irregularity, mentioned in Castelnuovo's preface without a title.] We give the claim and its criticism as the preface reports them.

\item Enriques, F. (1908, June). Sui moduli delle superficie algebriche. \emph{Rendiconti dei Lincei}. As cited on p. 214.

\item Enriques, F. (1908). Un'osservazione relativa alle superficie di bigenere uno. \emph{Rendiconti dell'Accademia di Bologna}. As cited on p. 192.

\item Enriques, F. (1912). Sui moduli di una classe di superficie algebriche e sul teorema d'esistenza per le funzioni algebriche di due variabili. \emph{Atti della Reale Accademia di Torino}. As cited on p. 214.

\item Enriques, F. (1914). Sul teorema d'invarianza della serie canonica \(g_{2p-2}^{p-1}\) ecc. \emph{Memorie della Reale Accademia di Bologna}. Title as abbreviated on p.~65.

\item Enriques, F. (1923). Sulla costruzione delle funzioni algebriche di due variabili possedenti una data curva di diramazione. \emph{Annali di Matematica}, series IV, \emph{I}. As cited on p. 199; p. 214 gives the Annali year range 1923--1924.

\item Enriques, F. (1932). \emph{Lezioni sulla teoria delle superficie algebriche, raccolte dal Dott. Luigi Campedelli}. CEDAM. Named in the prefaces as a forerunner of the book.

\item Enriques, F. (1934). Sulla classificazione delle superficie algebriche, particolarmente di genere zero: Lezioni raccolte dal Dott. Luigi Campedelli. \emph{Rendiconti del Seminario Matematico della R. Università di Roma}. Named in the prefaces as a forerunner of the book.

\item Enriques, F. (1936). Sulle singolarità che nascono per proiezione di una superficie o varietà algebrica. In \emph{Scritti matematici offerti a Luigi Berzolari} (p.~351 ff.). Pavia. Cited on p.~7 for the projections. We have not read the paper.

\item Enriques, F. (1940). Sur l'extension du théorème de Riemann-Roch aux systèmes linéaires de courbes appartenant à une surface algébrique. \emph{Bulletin des Sciences Mathématiques}. Cited at pp.~141 and 147, especially §5.

\item Enriques, F. (1949). \emph{Le superficie algebriche}. Nicola Zanichelli. Page citations throughout this commentary refer to the printed book.

\item Esnault, H., \& Viehweg, E. (1992). \emph{Lectures on vanishing theorems} (DMV Seminar, Vol. 20). Birkh\"auser. \href{https://page.mi.fu-berlin.de/esnault/books/esvibuch.pdf}{Full text}. Corollary 5.12(c), pp. 48--49.

\item FederigoEnriques.org. (n.d.). \emph{Indice cronologico delle opere}. \href{https://www.federigoenriques.org/indice-cronologico-delle-opere/}{National-edition record}. Used for the titles and dates of Enriques's papers and lectures.

\item Franchetta, A. (1940). Sulle curve eccezionali riducibili di prima specie. \emph{Bollettino dell'Unione Matematica Italiana}, 332--341. Cited on p. 58. Later works give different volume numbers, and we have not seen the original. The commentary proves the discrepancy formula by induction on the blowups.

\item Franchetta, A. (1941). Sulla caratterizzazione delle curve eccezionali riducibili di prima specie. \emph{Bollettino dell'Unione Matematica Italiana}, 372--375. Cited on p. 60. Cited again on p.~153. Later works give different volume numbers, and we have not seen the original; so we cannot say how far its statement goes when \(p_g=0\).

\item Franchetta, A. (1941). Sulla curva doppia della proiezione di una superficie generale dell'\(S_4\), da un punto generico su un \(S_3\). \emph{Atti della Reale Accademia d'Italia. Rendiconti della Classe di Scienze Fisiche, Matematiche e Naturali}, ser. 7, \emph{2}, 282--288. The year 1941 agrees with Enriques and Lopez--Ran; some later bibliographies give 1940. We have not seen the original issue.

\item Franchetta, A. (1946). Sui punti doppi isolati delle superficie algebriche. Nota I; Nota II. \emph{Atti dell'Accademia Nazionale dei Lincei, Rendiconti, Classe di Scienze Fisiche, Matematiche e Naturali}, series VIII, \emph{1}, 49--57; 162--168. Year, volume, and pages after Calabri and Ferraro (2002), item 13 of their bibliography; on p.~89 Enriques has 1945. We have not seen the original.

\item Franchetta, A. (1947). Sulla curva doppia della proiezione di una superficie generale dell'\(S_4\), da un punto generico su un \(S_3\). \emph{Rendiconti dell'Accademia Nazionale dei Lincei}, ser. 8, \emph{2}, 276--279. We have not seen the original.

\item Friedman, M., Lehman, R., Leyenson, M., \& Teicher, M. (2012). On ramified covers of the projective plane II: Generalizing Segre's theory. \emph{Journal of the European Mathematical Society, 14}, 971--996. \href{https://doi.org/10.4171/JEMS/324}{doi:\nolinkurl{10.4171/JEMS/324}}. Section 2 treats the ordinary singularities of projections and the double curve. The numbers for the quintic are the commentary's own calculation.

\item Fulton, W. (1980). On the fundamental group of the complement of a node curve. \emph{Annals of Mathematics, 111}(2), 407--409. \href{https://doi.org/10.2307/1971204}{doi:\nolinkurl{10.2307/1971204}}.

\item Fulton, W. (1998). \emph{Intersection theory} (2nd ed.). Springer. \href{https://doi.org/10.1007/978-1-4612-1700-8}{doi:\nolinkurl{10.1007/978-1-4612-1700-8}}. Chapter 14, §14.4, Thom--Porteous formula; publisher chapter preview: \href{https://doi.org/10.1007/978-1-4612-1700-8_15}{doi:\nolinkurl{10.1007/978-1-4612-1700-8_15}}.

\item Godeaux, L. (1920). Sur le calcul de l'invariant de Zeuthen--Segre. \emph{M\'emoires de la Soci\'et\'e des Sciences du Hainaut, 66}. As cited on p. 172.

\item Godeaux, L. (1931). Sur une surface alg\'ebrique de genre z\'ero et de bigenre deux. \emph{Rendiconti dei Lincei}, Vol. XIV. Cited on p.~95. We have not seen the original.

\item Godeaux, L. (1934, October 13). [Communication cited without title]. \emph{Bulletin de l'Acad\'emie Royale de Belgique}. As cited on p. 172.

\item Grothendieck, A. (1961). Techniques de construction et théorèmes d'existence en géométrie algébrique IV : Les schémas de Hilbert. \emph{Séminaire Bourbaki, 6}, Exposé 221, 249--276. \href{https://www.numdam.org/item/SB_1960-1961__6__249_0.pdf}{Original text}. Corollary 5.4 and §§5.5--5.6 treat the tangent spaces, the characteristic homomorphism, and the cases of vanishing.

\item Grothendieck, A. (1962a). Technique de descente et théorèmes d'existence en géométrie algébrique. V. Les schémas de Picard : Théorèmes d'existence. \emph{Séminaire Bourbaki, 7}, Exposé 232, 143--161. \href{https://numdam.org/book-part/SB_1961-1962__7__143_0/}{Bibliographic record and original text}. On the construction. For the details we used Kleiman (2005).

\item Grothendieck, A. (1962b). Technique de descente et théorèmes d'existence en géométrie algébrique. VI. Les schémas de Picard : Propriétés générales. \emph{Séminaire Bourbaki, 7}, Exposé 236, 221--243. \href{https://numdam.org/item/SB_1961-1962__7__221_0.pdf}{Original text}. Proposition 2.10(iii), on the tangent dimension and on smoothness in characteristic zero. There is a published erratum; the more general statements on relative families, which need further hypotheses, are not used here.

\item Grothendieck, A. (Ed.). (2003). \emph{Rev\^etements \'etales et groupe fondamental (SGA 1)} (Documents Math\'ematiques, Vol. 3; revised reissue of Lecture Notes in Mathematics, Vol. 224, 1971, including two expos\'es by M. Raynaud). Soci\'et\'e Math\'ematique de France. \href{https://arxiv.org/abs/math/0206203}{arXiv:math/0206203}. Expos\'e XII, Theorem 5.1, original pp. 332--333.

\item Guffroy, S. (2003). Sur l'incompl\'etude de la s\'erie lin\'eaire caract\'eristique d'une famille de courbes planes \`a n\oe uds et \`a cusps. \emph{Nagoya Mathematical Journal, 171}, 51--83. \href{https://doi.org/10.1017/S0027763000025514}{doi:\nolinkurl{10.1017/S0027763000025514}}. The publisher's abstract distinguishes the generically nonreduced example of Wahl from examples whose reduction is singular.

\item Hartshorne, R. (1977). \emph{Algebraic geometry} (Graduate Texts in Mathematics, Vol. 52). Springer. \href{https://doi.org/10.1007/978-1-4757-3849-0}{Publisher record}. Chapter III has coherent cohomology and duality; Chapter V, §§1, 3, and 5, has intersection theory, blowups, and birational geometry of surfaces, including surface Riemann--Roch at Theorem V.1.6. The commentary on Chapters II--III also cites II, Proposition 8.20, and V, Propositions 3.1--3.4. We did not have the book at hand; the formulas and elementary proofs that we use are written out in the commentary, and the places were compared with Brosnan's notes and the other works listed here.

\item Hartshorne, R. (2010). \emph{Deformation theory}. Springer. \href{https://doi.org/10.1007/978-1-4419-1596-2}{doi:\nolinkurl{10.1007/978-1-4419-1596-2}}. Chapters 1--2 provide the normal-sheaf interpretation of embedded first-order deformations and their obstruction theory.

\item Hassett, B. (2009). Rational surfaces over nonclosed fields. In H. Darmon, D. A. Ellwood, B. Hassett, \& Y. Tschinkel (Eds.), \emph{Arithmetic geometry} (Clay Mathematics Proceedings, Vol. 8, pp. 155--209). American Mathematical Society. \href{https://www.claymath.org/wp-content/uploads/2022/03/cmip08c.pdf}{Full text}. Corollary 2.20, Theorem 2.26, and Remark 2.29.

\item Hodge, W. V. D. (1937). {[}Theorem on a base; article title not given.{]} \emph{Journal of the London Mathematical Society, 12}. Cited at p.~146.

\item Humbert, G. (n.d.). {[}Irregular-surface examples; exact title and date not given in the Chapter IV discussion.{]} Named on p.~138.

\item Kleiman, S. L. (1973). Completeness of the characteristic system. \emph{Advances in Mathematics, 11}(3), 304--310. The theorem is on p.~307 (see Kleiman 2005, Remark 5.18). The page range is that of the author's bibliography of 2014, reference 37; the preprint of 2005 begins it at 305. We have not read the whole article.

\item Kleiman, S. L. (1998). Bertini and his two fundamental theorems. \emph{Rendiconti del Circolo Matematico di Palermo, Series 2, Supplement 55}, 9--37. \href{https://arxiv.org/abs/alg-geom/9704018}{arXiv:alg-geom/9704018}. We used the preprint of 1997, §§4--5, especially Theorems 4.1 and 5.3 and what it says of van der Waerden. Year and pages are taken from the bibliography of the Stacks Project: \href{https://stacks.math.columbia.edu/bibliography/Kleiman-Bertini}{Online record}.

\item Kleiman, S. L. (2005). The Picard scheme. In B. Fantechi, L. Göttsche, L. Illusie, S. L. Kleiman, N. Nitsure, \& A. Vistoli, \emph{Fundamental algebraic geometry: Grothendieck's FGA explained} (Mathematical Surveys and Monographs, Vol. 123, pp.~235--321). American Mathematical Society. \href{https://arxiv.org/abs/math/0504020}{Author preprint}. We used the historical introduction, Theorems 5.4 and 5.11, Corollaries 5.13--5.14, and Remark 5.18, with the numbers of the preprint. Semiregular means here that the semiregularity map is injective. The commentary on Chapter IV also uses Definition 6.1, Theorems 6.3 and 6.16, and Corollary 6.17 of the same arXiv text.

\item Kleiman, S. L. (2014). \emph{The Picard scheme} {[}Author preprint{]}. arXiv. \href{https://arxiv.org/abs/1402.0409}{Text}. A historical account, different from the chapter of 2005 with the same title. Used for the pages of the paper of 1973.

\item Kodaira, K. (1952). On the theorem of Riemann-Roch for adjoint systems on Kählerian varieties. \emph{Proceedings of the National Academy of Sciences, 38}(6), 522--527. \href{https://doi.org/10.1073/pnas.38.6.522}{doi:\nolinkurl{10.1073/pnas.38.6.522}}.

\item Kulikov, V. S., \& Kulikov, Vik. S. (2010). On complete degenerations of surfaces with ordinary singularities in $\mathbb P^3$. \emph{Sbornik: Mathematics, 201}(1), 129--158. \href{https://doi.org/10.1070/SM2010v201n01ABEH004068}{doi:\nolinkurl{10.1070/SM2010v201n01ABEH004068}}. Equation (24), p. 138.

\item Kulikov, V. S. (2008). On Chisini's conjecture. II. \emph{Izvestiya: Mathematics, 72}(5), 901--913. \href{https://doi.org/10.1070/IM2008v072n05ABEH002423}{doi:\nolinkurl{10.1070/IM2008v072n05ABEH002423}}. Theorem, p. 902, concerning generic linear projections and its Veronese exception.

\item Kumar, A. (2008a). \emph{Algebraic surfaces, Lecture 9: Castelnuovo's criterion for rationality}. MIT OpenCourseWare, 18.727. Notes prepared by K. Venkatram in collaboration with A. Kumar. \href{https://ocw.mit.edu/courses/18-727-topics-in-algebraic-geometry-algebraic-surfaces-spring-2008/01d543f81d0b743f06deed68d9eec77d_lect9.pdf}{MIT lecture notes}. Theorem 1 and its reductions.

\item Kumar, A. (2008b). \emph{Algebraic surfaces, Lecture 17: Enriques surfaces}. MIT OpenCourseWare, 18.727. Notes prepared by K. Venkatram in collaboration with A. Kumar. \href{https://ocw.mit.edu/courses/18-727-topics-in-algebraic-geometry-algebraic-surfaces-spring-2008/9fa718160b9c9c0ecc0dceeaa339e644_lect17.pdf}{MIT lecture notes}. Proposition 1.

\item Lazarsfeld, R., with the assistance of G. Fern\'andez del Busto. (1994). \emph{Lectures on linear series} (arXiv:alg-geom/9408011). Vanishing Theorem 5.2, p. 26. \href{https://www.math.stonybrook.edu/~roblaz/Reprints/Lazarsfeld.LLS.pdf}{Full text}.

\item Lefschetz, S. (n.d.). Work on the topological interpretation of virtual curves, cited historically on p.~30. Enriques does not name a work at that point.

\item Levi, B. (1897). Risoluzione delle singolarità puntuali delle superficie algebriche. \emph{Atti dell'Accademia delle Scienze di Torino}; compare \emph{Annali di Matematica} (1897). As cited on p.~6; the statement on priority is Enriques's.

\item Libois, P. (1934). [Work on biquadratic degree-four covers; title not given]. \emph{Rendiconti dell'Accademia dei Lincei}. As cited on p. 204.

\item Liedtke, C. (2008). \emph{A note on non-reduced Picard schemes} {[}Preprint, version 2{]}. arXiv. \href{https://arxiv.org/abs/0805.0848}{arXiv:0805.0848}. We used the Introduction and Section 2. Published in 2009 in \emph{Journal of Pure and Applied Algebra, 213}(5), 737--741, \href{https://doi.org/10.1016/j.jpaa.2008.09.001}{doi:\nolinkurl{10.1016/j.jpaa.2008.09.001}}. Cited as 2008, after the preprint.

\item Lipman, J. (1978). Desingularization of two-dimensional schemes. \emph{Annals of Mathematics, 107}, 151--207. \href{https://doi.org/10.2307/1971141}{doi:\nolinkurl{10.2307/1971141}}. We used the theorem on p.~151 and the introduction in the author's copy: \href{https://www.math.purdue.edu/~jlipman/papers-older/\%5B1978\%5D\%20Desingularization\%20of\%20two-dimensional\%20schemes.pdf}{Full text}.

\item Lopez, A., \& Ran, Z. (2003). On the irreducibility of secant cones, and an application to linear normality. \emph{Duke Mathematical Journal, 117}, 389--401. \href{https://doi.org/10.1215/S0012-7094-03-11731-7}{doi:\nolinkurl{10.1215/S0012-7094-03-11731-7}}. We used the proof in the authors' preprint \href{https://arxiv.org/abs/math/0111147}{arXiv:math/0111147} (2001), pp.~2 and 7. The numbers of the theorems can differ in the journal.

\item Mendes Lopes, M. (1996). Adjoint systems on surfaces. \emph{Bollettino dell'Unione Matematica Italiana, Serie 7, 10-A}, 169--179. \href{https://www.math.tecnico.ulisboa.pt/~mmlopes/ADJOINT.pdf}{Author manuscript}. Fact 1 on manuscript p.~2, Lemma 2.6, and Theorem 4.1; manuscript and journal pagination differ.

\item Mezzetti, E., \& Portelli, D. (1997). A tour through some classical theorems on algebraic surfaces. \emph{Analele Ştiinţifice ale Universităţii Ovidius Constanţa, Seria Matematică, 5}(2), 51--78. We have not seen the paper; its Theorems 3, 5, and 8 are cited after Ciliberto and Flamini.

\item Milne, J. S. (2008). \emph{Abelian varieties} (Version 2.00) {[}Course notes{]}. \href{https://www.jmilne.org/math/CourseNotes/AV.pdf}{Full text}. Part I, Propositions 3.9--3.10: rational maps from rational curves and unirational varieties to abelian varieties are constant.

\item Moishezon, B. (1977). \emph{Complex surfaces and connected sums of complex projective planes} (Lecture Notes in Mathematics, Vol. 603). Springer. \href{https://doi.org/10.1007/BFb0063355}{doi:\nolinkurl{10.1007/BFb0063355}}. Cited is the chapter ``Generic projections of algebraic surfaces into \(\mathbf{CP}^3\),'' pp.~72--115. That p.~115 credits Mumford is taken from Lopez and Ran; we have not read the chapter.

\item Mumford, D. (1966). \emph{Lectures on curves on an algebraic surface} (with a section by G. M. Bergman; Annals of Mathematics Studies, No.~59). Princeton University Press. \href{https://stacks.math.columbia.edu/bibliography/Mum}{Bibliographic record}. Pages 154 and 157--159, on tangent spaces and obstructions, are cited after Kleiman (2005, Remark 5.18); we have not read the book.

\item Noether, M. (1870). Zur Theorie des eindeutigen Entsprechens algebraischer Gebilde. \emph{Mathematische Annalen, 2}. Enriques's footnote on p.~62 gives this title for volumes 2 and 8. The book has 1869 for volume 2; the usual year is 1870. We have not seen the original. The continuation in volume 8 is listed under 1875.

\item Noether, M. (1871). {[}Spatial-curve postulation formulas; title and publication not given at the cited passage.{]} Attributed by Enriques at p.~102. The modern proof of the relevant formula is given in Chapter IV.

\item Noether, M. (1875). Zur Theorie des eindeutigen Entsprechens algebraischer Gebilde. \emph{Mathematische Annalen, 8}, 495--533. Publisher issue record: \href{https://link.springer.com/journal/208/volumes-and-issues/8-4}{Online record}. The issue is of 1875; the footnote on p.~62, which gives the title, has 1874. What p.~138 says of Noether's view of the genera is Enriques's report; we have not compared it with the paper. Page 173 cites only volume VIII and \emph{op. cit.}

\item Noether, M. (1878). Ueber die Einzweideutigen Ebenentransformationen. \emph{Sitzungsberichte der Physikalisch-medizinischen Societ\"at zu Erlangen}, Vol. 10. As cited on p.~79. We have not seen the original.

\item Noether, M. (1886). Extension du théorème de Riemann-Roch aux surfaces algébriques. \emph{Comptes Rendus de l'Académie des Sciences, Paris, 103}. Enriques criticizes it on p.~139.

\item Noether, M. (1888). Announcement on ordinary models of algebraic surfaces, cited without a title on p.~8. We could not identify the original.

\item Noether, M. (1888). Anzahl der Moduln einer Classe algebraischer Fl\"achen. \emph{Sitzungsberichte der Akademie}, Berlin. As cited on p. 213.

\item Pannelli, M. (1905). Sui sistemi lineari triplamente infiniti di curve tracciati sopra una superficie algebrica. \emph{Rendiconti del Circolo Matematico di Palermo, XX}. As cited on p. 180.

\item Pardini, R. (2010, October 21--24). \emph{Abelian covers and complete moduli of varieties of general type} {[}Lecture slides; joint work with V. Alexeev{]}. University of Georgia. \href{https://pagine.dm.unipi.it/pardini/files/UGA10B.pdf}{Slides}. PDF pp.~4 and 10 give the eigensheaf decomposition and Hurwitz formula; the explicit branch constructions in Chapter IV are separate calculations.

\item Pedoe, D. (1937). On the canonical systems of certain algebraic surfaces. \emph{Mathematical Proceedings of the Cambridge Philosophical Society, 33}(3), 311--314. \href{https://doi.org/10.1017/S030500410001968X}{doi:\nolinkurl{10.1017/S030500410001968X}}. We have seen only the abstract.

\item Picard, E., \& Simart, G. (n.d.). \emph{Traité des fonctions algébriques de deux variables indépendantes} (Vol. II), p.~437. Cited on p.~139 without a year.

\item Picard, E. (1905). Sur quelques questions se rattachant à la connexion linéaire dans la théorie des fonctions algébriques de deux variables indépendantes. \emph{Journal für die reine und angewandte Mathematik, 129}. Cited at p.~139.

\item Piene, R. (1978). Some formulas for a surface in \(\mathbb P^3\). In \emph{Algebraic geometry, Tromsø 1977} (Lecture Notes in Mathematics, Vol. 687, pp.~196--235). Springer. Cited after Friedman et al.~(2012); we have not seen it.

\item Pompilj, G. (1939a). Sulla rappresentazione algebrica dei piani tripli. \emph{Rendiconti del Seminario Matematico della Reale Universit\`a di Roma}. As cited on p. 204.

\item Pompilj, G. (1939b). Sui piani multipli diedrici. \emph{Rendiconti del Seminario Matematico della Reale Universit\`a di Roma}. As cited on p. 204.

\item Pompilj, G. (1941). Osservazioni sui piani tripli. \emph{Reale Istituto Lombardo}. As cited on p. 204.

\item Pompilj, G. (1948). Alcuni esempi di superficie algebriche a sistema canonico puro degenere. \emph{Rendiconti dell'Accademia dei Lincei, Serie 8, 4}. Cited on p.~158; see also Burniat (1952, p.~1030). We have not seen the original.

\item Ramanujam, C. P. (1972). Remarks on the Kodaira vanishing theorem. \emph{Journal of the Indian Mathematical Society, 36}, 41--51. Reprinted in \emph{C. P. Ramanujam---A tribute} (1978, pp.~123--134), Tata Institute of Fundamental Research/Springer. \href{https://mathweb.tifr.res.in/Documents/Publications/Studies/CP-Ramanujam-A-Tribute.pdf}{Institutional reprint}. Lemma 3, reprint p.~127; the introduction explicitly discusses the missing lemma in Franchetta's approach.

\item Ramanujam, C. P. (1974). Supplement to the article ``Remarks on the Kodaira vanishing theorem.'' \emph{Journal of the Indian Mathematical Society, 38}, 121--124. Reprinted in \emph{C. P. Ramanujam---A tribute} (1978), beginning at p.~159, Tata Institute of Fundamental Research/Springer. \href{https://mathweb.tifr.res.in/Documents/Publications/Studies/CP-Ramanujam-A-Tribute.pdf}{Institutional reprint}. The theorem on reprint p.~160 gives characteristic-zero vanishing for the inverse of a nef line bundle of positive square.

\item Reid, M. (1996). \emph{Chapters on algebraic surfaces} {[}Preprint{]}. arXiv:alg-geom/9602006. \href{https://arxiv.org/pdf/alg-geom/9602006}{Full text}. Lemmas 3.10--3.11, pp.~72--73, and Theorem 3.13, p.~74, in this version. The commentary on Chapters V--VI also uses Sections A.10--A.12, B.9, D.2.2--D.2.3, and E.4--E.7, especially E.7.3 and E.7.7, in the same preprint.

\item Segre, B. (1930). Sulla caratterizzazione delle curve di diramazione dei piani multipli generali. \emph{Reale Accademia d'Italia, I}. As cited on p. 204.

\item Segre, B. (1934). Sui moduli delle superficie algebriche irregolari. \emph{Rendiconti dell'Accademia dei Lincei, XIX}. As cited on p. 215.

\item Segre, B. (1937). {[}Title not given.{]} \emph{Annali di Matematica}. Cited by Enriques at p.~146 in connection with Hodge's base theorem.

\item Segre, C. (1889). Recherches générales sur les courbes et les surfaces réglées algébriques (II partie, Surfaces réglées algébriques). \emph{Mathematische Annalen, 34}, 1--25. \href{https://bdim.dma.unina.it/item?id=GM_Segre_1889_1}{Institutional record}. Enriques's short reference on p.~136 has 1892; the volume is of 1889.

\item Segre, C. (1894). Introduzione alla geometria sopra un ente algebrico semplicemente infinito. \emph{Annali di Matematica Pura ed Applicata, Series 2, 22}. Cited on p.~19, and on p.~64 with Section 75. We have not compared the originals on the question of priority.

\item Segre, C. (1896). \emph{Intorno ad un carattere delle superficie ecc.} \emph{Atti dell'Accademia delle Scienze di Torino}. Title abbreviated as cited on p. 167.

\item Serre, J.-P. (1955). Faisceaux algébriques cohérents. \emph{Annals of Mathematics, 61}(2), 197--278. \href{https://doi.org/10.2307/1969915}{doi:\nolinkurl{10.2307/1969915}}.

\item Severi, F. (1902). Il genere aritmetico ed il genere lineare in relazione alle reti di curve tracciate sopra una superficie algebrica. \emph{Atti dell'Accademia di Torino, XXXVII}. As cited on p. 180; the print reads \emph{tracciate}.

\item Severi, F. (1903). Sulla serie caratteristica di un sistema lineare di curve appartenente ad una superficie algebrica. \emph{Rendiconti della Reale Accademia dei Lincei, Serie 5, 12}. Cited by Enriques at p.~140.

\item Severi, F. (1903). Sulle relazioni che legano i caratteri invarianti di due superficie in corrispondenza algebrica. \emph{Rendiconti del Reale Istituto Lombardo di Scienze e Lettere}, series 2, \emph{36}, 495--511. The title is abbreviated on p. 186. Listed in the bibliography of the university of Rome, \href{https://www.mat.uniroma3.it/users/sernesi/BIBLIOGRAFIA/severi.htm}{online}, entry 17. We have not seen the original.

\item Severi, F. (1904). Osservazioni sui sistemi continui di curve appartenenti ad una superficie algebrica. \emph{Atti della Reale Accademia delle Scienze di Torino, 39}, 376--392. Also in Tannenbaum (1984), reference 9. Enriques cites it again on p.~137. We have not seen the original.

\item Severi, F. (1905). Sul teorema di Riemann-Roch e sulle serie continue di curve appartenenti ad una superficie algebrica. \emph{Atti dell'Accademia delle Scienze di Torino, 40}. Cited by Enriques at p.~140.

\item Severi, F. (1905). Sulle curve algebriche virtuali appartenenti ad una superficie algebrica. \emph{Rendiconti dell'Istituto Lombardo, Serie 2, 38}. Cited by Enriques at p.~146. We have not seen the original.

\item Severi, F. (1906; announcement 1905). Il teorema d'Abel sulle superficie algebriche. \emph{Annali di Matematica Pura ed Applicata}, series III, \emph{12}, 55--79. \href{https://doi.org/10.1007/BF02419496}{doi:\nolinkurl{10.1007/BF02419496}}. Enriques gives 1905; the issue is of December 1906, after an earlier announcement. We have not seen the original.

\item Severi, F. (1906). Osservazioni varie di geometria sopra una superficie algebrica. \emph{Atti dell'Istituto Veneto}, \emph{65}, part II. Cited by Enriques in the footnote on p.~96 with the date 1906, and on p.~100 with 1905. We have not consulted its proof.

\item Severi, F. (1906). {[}Title not given in Enriques's citation.{]} \emph{Mathematische Annalen, 62}, 194. Cited at p.~146 for the equivalence discussion.

\item Severi, F. (1908, November 8). Sulla regolarità del sistema aggiunto. \emph{Rendiconti della Reale Accademia dei Lincei}. On p.~139 Enriques notes that it depends on the theorem on the completeness of the characteristic series of continuous systems.

\item Severi, F. (1909). Fondamenti per la geometria sulle varietà algebriche. \emph{Rendiconti del Circolo Matematico di Palermo}. Cited by Enriques at p.~164 for higher-dimensional inclusion--exclusion.

\item Severi, F. (1911). Alcune relazioni di equivalenza ecc. \emph{Atti dell'Istituto Veneto}, \emph{70}. Title as abbreviated on p.~96.

\item Severi, F. (1921). [Criticism of the step on completeness in an earlier argument on the irregularity; title not given]. Named on p.~214, with a reference to Chapter IX, Section 6.

\item Severi, F. (1942). \emph{Serie, sistemi di equivalenza e corrispondenze algebriche sulle variet\`a algebriche}. Cremonese. As cited on p. 180.

\item Tannenbaum, A. (1984). On the classical characteristic linear series of plane curves with nodes and cuspidal points: Two examples of Beniamino Segre. \emph{Compositio Mathematica, 51}(2), 169--183. \href{https://www.numdam.org/item/CM_1984__51_2_169_0/}{NUMDAM record}. Its reference 9 is Severi (1904). Chapter V uses the Introduction, Definition 1.1, and Remarks 1.2 for characteristic systems of nodal and cuspidal plane curves.

\item The Stacks Project Authors. (2026). \emph{The Stacks Project}. \href{https://stacks.math.columbia.edu/}{Online record}. The tags are those of November 7, 2026. Curve genus, Riemann--Roch, and duality: \href{https://stacks.math.columbia.edu/tag/0BY6}{0BY6}, \href{https://stacks.math.columbia.edu/tag/0B5B}{0B5B}, and \href{https://stacks.math.columbia.edu/tag/0BS6}{0BS6} (Lemma 53.5.2). Ample twists and vanishing: \href{https://stacks.math.columbia.edu/tag/0B5U}{0B5U} and \href{https://stacks.math.columbia.edu/tag/01XO}{01XO} (Lemma 30.17.1). Projective-space cohomology and linear series: \href{https://stacks.math.columbia.edu/tag/01XS}{01XS}, \href{https://stacks.math.columbia.edu/tag/01ND}{01ND}, and \href{https://stacks.math.columbia.edu/tag/0CCM}{0CCM}. Bertini: \href{https://stacks.math.columbia.edu/tag/0FD4}{0FD4} and \href{https://stacks.math.columbia.edu/tag/0G4C}{0G4C}. Surface resolution: \href{https://stacks.math.columbia.edu/tag/0ADX}{0ADX} and \href{https://stacks.math.columbia.edu/tag/0BGP}{0BGP} (Theorem 54.14.5). Exceptional-curve contraction: \href{https://stacks.math.columbia.edu/tag/0C2I}{0C2I}, \href{https://stacks.math.columbia.edu/tag/0C2L}{0C2L}, and \href{https://stacks.math.columbia.edu/tag/0C2M}{0C2M} (Lemma 54.16.8). Normal bundles and effective divisors: \href{https://stacks.math.columbia.edu/tag/0C4S}{0C4S} and \href{https://stacks.math.columbia.edu/tag/0B3P}{0B3P}. Finite and Cartier-divisor duality: \href{https://stacks.math.columbia.edu/tag/0AU5}{0AU5} and \href{https://stacks.math.columbia.edu/tag/0B4A}{0B4A}. Principal parts: \href{https://stacks.math.columbia.edu/tag/09CQ}{09CQ}. Descent of a fiberwise trivial bundle: \href{https://stacks.math.columbia.edu/tag/0EX7}{0EX7}. Tsen's theorem: \href{https://stacks.math.columbia.edu/tag/03RD}{03RD}. Euler characteristic in proper flat families: \href{https://stacks.math.columbia.edu/tag/0B9T}{0B9T}. Normal crossings: \href{https://stacks.math.columbia.edu/tag/0CBN}{0CBN}.

\item Todd, {[}printed as ``A. Todd''{]}. (1939, March 23). {[}Title not given.{]} \emph{Proceedings of the Cambridge Philosophical Society}. Cited as printed on p.~146.

\item Torelli, R. (1907). Sui sistemi algebrici di curve appartenenti ad una superficie algebrica. \emph{Atti della Reale Accademia delle Scienze di Torino, 42}, 86--99. Listed in this \href{https://www.mat.uniroma3.it/users/sernesi/BIBLIOGRAFIA/torelli.htm}{online record}. Enriques does not write out the inequality on p.~100, and we have not seen the original.

\item Vakil, R. (2002). \emph{Complex algebraic surfaces, Class 5} {[}Lecture notes{]}. Stanford University. \href{https://math.stanford.edu/~vakil/02-245/sclass5A.pdf}{Notes}. PDF p.~1: curve Riemann--Roch, Serre duality, and adjunction.

\item Vakil, R. (2002). \emph{Complex algebraic surfaces: Class 6} {[}Course notes{]}. Stanford University. \href{https://math.stanford.edu/~vakil/02-245/sclass6A.pdf}{Full text}. §2, surface Riemann--Roch and the genus formula.

\item Vakil, R. (2006). Murphy's law in algebraic geometry: Badly-behaved deformation spaces. \emph{Inventiones Mathematicae, 164}, 569--590. \href{https://arxiv.org/abs/math/0411469}{arXiv:math/0411469}. Main Theorem 1.1, parts M5a--M5b.

\item van der Waerden, B. L. (1937). Zur algebraischen Geometrie. X. Über lineare Scharen von reduziblen Mannigfaltigkeiten. \emph{Mathematische Annalen, 113}, 705--712. Reprinted in \emph{Zur algebraischen Geometrie: Selected papers} (1983), pp.~225--232, \href{https://doi.org/10.1007/978-3-642-61782-9_17}{doi:\nolinkurl{10.1007/978-3-642-61782-9_17}}. We have seen the statement in the reprint; for how the proof was repaired we follow Kleiman (1998).

\item Voight, J., \& Zureick-Brown, D. (n.d.). \emph{The canonical ring of a stacky curve} {[}Author manuscript with errata incorporated{]}. \href{https://jvoight.github.io/articles/stacky-canonical-rings-final-fixederrata.pdf}{Manuscript}. §2.4, Lemma 2.4.1, the basepoint-free pencil trick.

\item Wahl, J. M. (1974). Deformations of plane curves with nodes and cusps. \emph{American Journal of Mathematics, 96}(4), 529--577. \href{https://doi.org/10.2307/2373706}{doi:\nolinkurl{10.2307/2373706}}. The examples are described after Guffroy (2003) and later works; we have not read the paper.

\item Walker, R. J. (1935). Reduction of the singularities of an algebraic surface. \emph{Annals of Mathematics, 36}(2), 336--365. \href{https://doi.org/10.2307/1968575}{doi:\nolinkurl{10.2307/1968575}}. Cited by Enriques on p.~6. We have not read the proof.

\item Zariski, O. (1929a). On the problem of existence of algebraic functions of two variables possessing a given branch curve. \emph{American Journal of Mathematics, 51}. As cited on p. 199.

\item Zariski, O. (1929b). On the linear connection index of the algebraic surfaces $z^n=f(xy)$. \emph{Proceedings of the National Academy of Sciences of the U.S.A., 15}. As cited on p.~199.

\item Zariski, O. (1931). On the irregularity of cyclic multiple planes. \emph{Annals of Mathematics}, series II, \emph{32}. As cited on p. 199.

\item Zariski, O. (1935). \emph{Algebraic surfaces}. Springer. Chapter V, Section 8, is cited on p.~214 for the criticism of the completeness of the characteristic system.

\item Zariski, O. (1939). The reduction of the singularities of an algebraic surface. \emph{Annals of Mathematics, 40}(3), 639--689. \href{https://doi.org/10.2307/1968949}{doi:\nolinkurl{10.2307/1968949}}. Cited by Enriques on p.~6. We have not read the proof.

\item Zariski, O. (1941). [Further paper on the resolution of singularities, title not given.] \emph{Annals of Mathematics}. The footnote on p.~6 adds ``Cfr. Annals of Math., 1941.'' We do not know which paper is meant. It is not Zariski's 1941 paper on Bertini's theorem in the \emph{Transactions of the American Mathematical Society}.

\item Zariski, O. (1941). Pencils on an algebraic variety and a new proof of a theorem of Bertini. \emph{Transactions of the American Mathematical Society, 50}(1), 48--70. \href{https://doi.org/10.1090/S0002-9947-1941-0004241-4}{doi:\nolinkurl{10.1090/S0002-9947-1941-0004241-4}}. We have not seen the full text.

\item Zariski, O. (1944). The theorem of Bertini on the variable singular points of a linear system of varieties. \emph{Transactions of the American Mathematical Society, 56}, 130--140. The argument is given after Kleiman (1998), §4 and reference 46; we have not seen the full text.

\item Zariski, O. (1958a). On Castelnuovo's criterion of rationality $p_a=P_2=0$ of an algebraic surface. \emph{Illinois Journal of Mathematics, 2}(3), 303--315. \href{https://doi.org/10.1215/ijm/1255454536}{doi:\nolinkurl{10.1215/ijm/1255454536}}. On its role in positive characteristic see Hassett (2009, Remark 2.29). We have not read the proof.

\item Zariski, O. (1958b). The problem of minimal models in the theory of algebraic surfaces. \emph{American Journal of Mathematics, 80}, 146--184. Cited after Hassett (2009).

\item Zariski, O. (1971). \emph{Algebraic surfaces} (2nd supplemented ed.). Springer. \href{https://doi.org/10.1007/978-3-642-92450-7}{doi:\nolinkurl{10.1007/978-3-642-92450-7}}. Named as the classical account; we have not read it anew for this commentary.

\item Zeuthen, H. G. (1871). \emph{\'Etudes g\'eom\'etriques etc.} \emph{Mathematische Annalen, IV}. Title abbreviated as cited on pp. 167 and 180.

\item Zeuthen, H. G. (n.d.). {[}Work on invariance of numerical genus; exact title and date not given in the Chapter IV historical discussion.{]} Named on pp.~137--138.
\end{itemize}
\end{sloppypar}
\input{enriques_commentary_2}

%% file: enriques_commentary_2.tex
\Entry{comm}{11}\chapter[Superficie di genere lineare uno]{Classificazione delle superficie di genere lineare \texorpdfstring{$p^{(1)}=1$}{p(1) = 1}}
\label{cp2-ch-vii}\ChapterEnglish{Classification of the surfaces of linear genus $p^{(1)}=1$}

Chapter VII (pp.~237--266) continues the alternatives established in Chapter VI, Section \ref{cp1-vi-2}. The absolute linear genus is computed on the smooth minimal model. Thus \(p^{(1)}=1\) means \(K_X^2=0\) in the nonruled cases here, while \(p=p_g=p_a(X)\) in the regular cases and \(P=P_2\). Enriques first treats the two numerically trivial canonical classes, then the surfaces whose pluricanonical systems yield a genus-one fibration. The genus of a divisor is always its arithmetic genus; a half-fibre may be reducible and need not be a smooth elliptic curve.

The double-plane and tetrahedral models are singular projective presentations. A double plane is normalized and resolved before its invariants are computed; the sextic double along the edges of a tetrahedron is nonnormal, and its invariants belong to its normalization and any necessary minimal resolution. These conventions are those of the earlier chapters, especially Chapter V, Section \ref{cp1-v-7}, and are essential to the following comparisons.

\section[Superficie di genere zero e bigenere uno]{Superficie di genere zero e bigenere 1, con curva bicanonica d'ordine zero}\label{cp2-vii-1}
\BookPages{sec.VII.1}{237}{Surfaces of genus zero and bigenus 1, with a bicanonical curve of order zero}

\subsection{The eight preliminary propositions (pp.~237--239)}\label{cp2-vii-1-1}

The minimal surfaces under discussion have \(q=p_g=0\), \(K_X\not\sim0\), and \(2K_X\sim0\). They are complex Enriques surfaces. Their plurigenus sequence is \(P_{2r}=1\), \(P_{2r+1}=0\). Indeed the even powers of the canonical line bundle are trivial, and a nontrivial numerically trivial line bundle has no nonzero section: a nonzero effective divisor numerically equivalent to zero would have zero intersection with an ample divisor. This proves the displayed values \(P_3=0\) and \(P_6=1\) once the classification criterion imported from Chapter VI is accepted. The converse criterion is assumed here, not proved afresh.

Adjunction and surface Riemann--Roch give, for a nonzero effective divisor \(D\),
\[
D^2=2p_a(D)-2,\qquad
\chi(\mathcal O_X(D))=1+\frac{D^2}{2}=p_a(D),\qquad
h^2(D)=h^0(K_X-D)=0.
\]

Consequently \(\dim\vert D\vert \ge p_a(D)-1\). If \(D\) is nef and big, vanishing applied to \(K_X+(D-K_X)\) gives \(h^1(D)=0\), so equality holds. An irreducible moving positive-square class has the required nefness: it has nonnegative intersection with every other irreducible curve, and positive self-intersection. This gives the exact scope of propositions 2--3. ``Virtually without basepoints'' does not by itself mean that the linear system is generated by its sections.

For these positive-square systems, adjunction sends \(D\) to \(D+K_X\); the two classes are distinct, have equal numerical invariants and equal dimensions, and have the same double; applying the adjunction operation twice returns the original class. Proposition 4 must retain this positive-square context. Taken for every effective divisor it contradicts proposition 7: a \((-2)\)-curve \(R\) has \(\vert R\vert \ne\varnothing\) but \(\vert R+K_X\vert =\varnothing\).

An irreducible arithmetic-genus-one curve has square zero by adjunction; it is either an isolated half-fibre or a moving fibre in the genus-one-pencil structure. For a primitive nef isotropic class \(E\), the standard Enriques theorem gives a genus-one pencil \(\vert 2E\vert \), with exactly two double fibres \(2E\) and \(2E'\), where \(E'=E+K_X\). Its adjoint fibre class is \(2E+K_X=E+E'\). The effective half-fibres can be reducible; they are not necessarily smooth elliptic curves. The terse argument on p.~238 identifies the expected vertical classes but relies on this structure theorem for effectivity, primitiveness, and completeness. It does not establish the entire fibre classification from the numerical equality alone. A horizontal curve meets \(2E\) in an even number of points, because \(E\) is an integral divisor. These standard facts are treated in Cossec et al. (2025, Generalities and Linear Systems) and Dolgachev (2016, \S\S~3--4).

Proposition 7 is correct. If \(R\) is an irreducible genus-zero divisor, then \(R^2=-2\). Were \(R+K_X\) effective, its negative intersection with \(R\) would force \(R\) to be a component, leaving an effective divisor in class \(K_X\), which is impossible. The argument needs this component-and-residual reasoning; negative intersection alone does not literally make two arbitrary effective divisors equal.

\textbf{Proposition 8 does not hold for every Enriques surface.} It excludes an irreducible rational bisection of any genus-one pencil on \(X\). A pencil \(\vert 2E\vert \) with a smooth rational curve \(R\) satisfying \(E R=1\) is precisely a special genus-one fibration. Such fibrations exist on nodal Enriques surfaces: Dolgachev and Kond\=o's 2024 author draft, Definition 6.3.2 and Theorem 6.3.3, printed p.~29, states that every nodal Enriques surface admits one. These theorem numbers refer to the 2024 author draft.

One can say at which step the argument stops. Put \(C=2E\) and \(D=C+R\). Then
\[
D^2=0+4-2=2,\quad p_a(D)=2,\quad
D+K_X=R+E+E',\quad\chi(D+K_X)=2.
\]

The restrictions of members of \(\vert D+K_X\vert \) to the half-fibres have degree one, and therefore fixed intersection points when the half-fibres are smooth. Enriques infers that the remaining moving curves have no intersection with a general fibre. This does not follow: fixed intersections with two distinguished fibres do not make a horizontal moving part vertical. Moreover \(\vert C+R\vert \) need not be an irreducible pencil; fixed components must be tracked. Riemann--Roch is entirely compatible with the displayed effective adjoint. So the contradiction on p.~239 does not arise. On an unnodal Enriques surface the statement is vacuous; the general argument is not saved by this restriction.

\subsection{The splitting argument and descent to low genus (pp.~239--243)}\label{cp2-vii-1-2}

For a nef big class \(C\) with \(p_a(C)=\pi\), the numerical calculations for \(2C\) are correct:
\[
(2C)^2=8\pi-8,\quad p_a(2C)=4\pi-3,\quad
\dim\vert 2C\vert =4\pi-4.
\]

The locus \(\Sigma\) of unordered sums of two members of \(\vert C\vert \) has dimension \(2\pi-2\), and the same holds for the locus \(\Sigma'\) from \(\vert C+K_X\vert \). Under the expected generic injectivity of factorization into members, their degree is
\[
i=\frac12\binom{2\pi-2}{\pi-1}.
\]

One modern derivation pulls the hyperplane class back to \(\mathbb P^{\pi-1}\times\mathbb P^{\pi-1}\), where it is \(h_1+h_2\), and divides the top intersection by the degree two of the ordered-to-unordered map. The map is generically two-to-one because a general member of either original system is irreducible. This justifies the degree computation in its intended situation.

In \(\mathbb P^{4\pi-4}\), two complementary-dimensional projective varieties of degree \(i\) have intersection degree \(i^2\) if the intersection is proper, and positive-dimensional intersection otherwise. This is a statement about cycle-theoretic length with multiplicities. It does not produce \(i^2\) distinct decompositions. A common divisor gives two different partitions of its components, yielding the relations written on pp.~239--240, including \(C_3\sim C_2+K_X\) and \(C_4\sim C_1+K_X\) after a compatible labelling. Excluding a rational irreducible component with an effective adjoint uses proposition 7 correctly. But arbitrary pieces in the partitions need not themselves be irreducible, so each later use of a genus or a moving system requires component control.

The proposed descent either finds a moving system of smaller positive genus or reduces to genus-one components. Its composed-system case is \(\vert C_1\vert=\theta+\vert sK\vert\), where \(K\) here denotes an elliptic fibre, not the canonical class. The argument that adding a horizontal rational component of \(\theta\) enlarges the moving system uses proposition 8 to replace a possible intersection two by an intersection at least four. Since proposition 8 does not hold in general, this exclusion is not available. The descent has to keep the fixed components, and one has to prove that the successive decreases of the genus terminate. Its intended conclusion is a genus-two system or half-fibres \(E_1,E_2\) with \(1\le E_1E_2=s\le\pi-1\). On p.~241 Enriques expressly allows a configuration \(C_1=\theta+\theta_1\), \(C_2=\theta+\theta_2\) with rational common component \(\theta\). Bilinearity gives \(C_1C_2=\theta^2+\theta\theta_1+\theta\theta_2+\theta_1\theta_2\); omitting the negative self-intersection changes the calculation. Thus the bound concerns virtual intersections. The text does not assume that the surface is unnodal.

The next step starts with half-fibres \(E_1,E_2\) satisfying \(E_1E_2=s>1\). Their sum has arithmetic genus \(s+1\). Since the degree calculation gives \(i^2\ge9\), the text seeks another decomposition beyond the displayed factorizations and thereby smaller \(s\). When the four half-fibres are integral, in particular in the unnodal case, regularity, infinitesimal rigidity, and uniqueness of factorization give the required local intersection calculation. These facts supply the omitted explanation in that setting.

\textbf{A cohomological completion, with its exact hypotheses.} For any effective isolated half-fibre \(E\), the exact sequence
\[
0\longrightarrow\mathcal O_X\longrightarrow\mathcal O_X(E)
\longrightarrow N_{E/X}\longrightarrow0
\]
and \(q=0\), \(h^0(E)=1\) give \(H^0(N_{E/X})=0\). Write the sections of the four half-fibres as \(a,a',b,b'\), where \(E_1\cap E'_1=E_2\cap E'_2=\varnothing\), and assume no two of the four divisors have a common component. At the common divisor \(D=E_1+E'_1+E_2+E'_2\), the affine tangent spaces of the two pair loci are
\[
 ab\,H^0(L)+a'b'\,H^0(L),\qquad
 ab'\,H^0(L+K_X)+a'b\,H^0(L+K_X),
 \quad L=E_1+E_2.
\]

If \(\delta\) lies in both, restriction to \(E_1\), followed by cancellation of the nowhere-zero \(a'\), gives \(b'u=bv\) for suitable restricted sections. Since \(b\) and \(b'\) never vanish simultaneously, the local quotients \(u/b=v/b'\) glue to a section of \(N_{E_1/X}\). It is zero, so \(\delta\) vanishes on \(E_1\). Repeating this for all four half-fibres shows that \(\delta\) is a multiple of the defining section of \(D\). Projectivizing leaves zero intersection between these two tangent branches. To conclude that these are the entire local pair loci, one must also exclude additional factorization preimages. This is automatic when all four half-fibres are integral: the only partition into two members of \(\vert L\vert \) is the first displayed pairing, and the only partition into two members of \(\vert L+K_X\vert \) is the cross-pairing. The finite addition maps are immersive at these unique preimages, so the image branches are smooth and the common point is transverse of length one. Hence this point cannot absorb the intersection degree \(i^2\ge9\). If the global intersection is positive dimensional, additional points exist anyway.

The printed phrase ``due punti'' refers to one point of the parameter space: the two displayed pairings have the same total divisor \(D\), so they are the two factorizations of one common point in the ambient \(\vert 2L\vert \), not two distinct common divisors. Counting one transverse point only strengthens the conclusion.

This completion applies in particular to the unnodal configuration. With reducible half-fibres, even when they share no components, one must check that further partitions of their rational components do not create extra local image branches. If half-fibres share rational components, as the text explicitly permits on p.~241, vanishing on each divisor does not imply divisibility by their product with the required multiplicities; the tangent calculation itself then stops at that step. Separate analysis of the local ideals and factorization branches is needed for these configurations, and the general reduction still uses proposition 8. These steps remain to be done in this particular descent; the existence of the models is known by modern proofs. Even the additional common divisor obtained above must be examined before asserting that its partitions decrease \(s\).

The \textbf{modern replacement} for this descent is the lattice-and-linear-system theory of Enriques surfaces: one uses nef isotropic sequences and the associated low-degree polarizations, allowing configurations of \((-2)\)-curves explicitly. In characteristic zero there are sufficiently long nef isotropic sequences to obtain the sextic and double-octic models; Dolgachev (2016, \S~5, pp.~15--16 of the author version) records the nondegeneracy result and its model consequence. This lattice-theoretic result establishes the model theorem independently of Enriques's descent.

Once suitable half-fibres with \(E_1E_2=1\) have been secured, the arithmetic of the proposed genus-three net is coherent. For
\[
L=E_1+E_2+E_2'=E_1'+2E_2,
\]
one has \(L^2=4\), \(p_a(L)=3\), and, when nef and big, \(h^0(L)=3\). The text locates the two simple basepoints at \(E'_1\cap E_2\) and \(E_1\cap E'_2\). Blowing them up lowers the moving self-intersection to two, producing a degree-two rational map to the plane. Their locations and simplicity require the relevant basepoint theorem or the generic configuration assumed by the construction; they are not consequences of the numerical equalities alone. Restricting the pencil \(\vert 2E_2\vert \) to a general member of \(\vert L\vert \) gives its degree-two map to \(\mathbb P^1\), explaining the hyperelliptic genus-three sections. The two basepoints are ramification points of this curve-theoretic map in the proposed generic model. The octic branch is \(D_8=D_6+p+q\): the contracted \(E'_1\) gives its quadruple point \(O=p\cap q\), which is a node of the residual sextic; the other two half-fibres give the two \([3,3]\)-clusters of the total branch, or tacnodes of \(D_6\) with tangents \(p,q\). The pencil of lines through \(O\) represents the genus-one pencil. This branch calculation is sketched and refers back to Chapter V, \S~7; it must be made on the resolved cover, rather than treating the singular plane branch as smooth. Its numerical invariants and the ten-parameter count do not prove its claimed exhaustive model theorem.

\subsection{Parameter counts, the tetrahedral sextic, and Comessatti's construction (pp.~244--247)}\label{cp2-vii-1-3}

The count on p.~244 has a misprint. Plane sextics form \(\mathbb P^{27}\). The written subtraction \(27-5\cdot3=12\) counts \textbf{five}, not four, assigned double points: the node \(O\), each of the two tacnodes, and one infinitely-near double point at each tacnode. The tacnodal directions are prescribed by the lines to \(O\). After allowing \(O,M,N\) to vary, six parameters are restored; subtracting \(\dim\operatorname{PGL}_3=8\) gives ten. Independence of these conditions and finite generic stabilizers are assumptions to verify on the appropriate open locus. The count is not, by itself, a proof that every Enriques surface has that model.

For the tetrahedral sextic, the space with a fixed coordinate tetrahedron has projective dimension thirteen. Its diagonal stabilizer has dimension three, giving ten parameters. The nonnormal model has degree six and ordinary double edges. A general transversal to two opposite edges has used four of its six intersection points and leaves two; this accounts for the double projection. A generic plane choice produces the stated degree-ten branch model, while the special choice through an adjacent edge yields the degree-eight version. Quadrics through three relevant edges induce genus-three hyperelliptic curves on the normalization. The inverse image of an ordinary double edge is a double cover of that line branched at four pinch points, hence is elliptic by Riemann--Hurwitz. Thus ``the neighbourhood of the double line'' must be interpreted through normalization; the singular line itself is rational.

A useful direct modern check of the general model is the conductor formula. If \(\nu:X\to Y\subset\mathbb P^3\) normalizes an ordinary tetrahedral sextic and \(\Delta\) is its conductor divisor, then
\[
\omega_X\simeq\nu^*\mathcal O_Y(2)(-\Delta).
\]

There is no quadric through all six edges, so \(p_g=0\); the standard conductor exact sequence gives \(q=0\); and the union of the four faces trivializes \(2K_X\). This verifies the Enriques invariants without confusing the hypersurface dualizing sheaf with the canonical bundle of its normalization. Dolgachev (2016, \S~2) gives this normalization calculation. Special degenerations require checking that the normalization or minimal resolution remains in the desired class.

The ten-dimensional conclusion also has an intrinsic proof. The canonical étale double cover of a complex Enriques surface is a K3 surface. Pullback shows \(H^0(T_X)=0\) and \(H^0(\Omega_X^1\otimes K_X)=0\). Therefore \(H^2(T_X)=0\) by duality. The tangent-bundle Riemann--Roch formula \(\chi(T_X)=2K_X^2-10\chi(\mathcal O_X)=-10\) gives \(h^1(T_X)=10\); the local deformation space is smooth of dimension ten. Global irreducibility requires the period/moduli theorem, not this local calculation. It is stated in Dolgachev (2016, \S~4). The discreteness of divisor classes when \(q=0\), invoked on p.~245, is relevant to comparing a fixed polarization family with abstract surfaces, but it does not alone prove every parameter-count quotient is faithful or finite.

The footnote about infinitely many birational automorphisms must remain generic. Translation along an elliptic pencil by the difference of multisection classes can give an infinite group if the resulting Jacobian section is nontorsion. Intersection of the original curves is not a general substitute for a nontorsion proof. Some special Enriques surfaces have finite automorphism group; the modern theory explicitly treats this distinction (Dolgachev \& Kond\=o, 2025). Since an Enriques surface is minimal with nonnegative Kodaira dimension, its birational self-maps are regular automorphisms.

The construction of Comessatti described on pp.~245--246 needs a change. With the incidences as they are printed, the cubic has a \textbf{connected} inverse image under the double cover with the full branch \(D_8=D_6+p+q\), and not a split one. The following divisor calculation shows this.

Let \(E=K_3\) be the smooth plane cubic and \(H=\mathcal O_E(1)\). The two distinct points \(P,Q\) have the same tangential point \(O\), so
\[
 p\vert _E=2P+O\sim H,\qquad q\vert _E=2Q+O\sim H.
\]

Put \(T=A_1+\cdots+A_4\). The stipulated second cubic \(K'_3\) gives
\[
3H\sim O+2P+2Q+T.
\]

The residual sextic therefore restricts with divisor \(2O+4P+4Q+2T\), the double of the divisor of \(K'_3\vert _E\). Up to a nonzero complex scalar its restriction is a square. But the actual branch section is the product of that sextic with \textbf{both} tangent lines. Its half-intersection divisor on \(E\) is
\[
D=2O+3P+3Q+T\sim3H+O+P+Q.
\]

Since the plane octic cover uses the line bundle \(\mathcal O_{\mathbb P^2}(4)\), normalization of its restriction to \(E\) gives the unramified quadratic algebra governed by
\[
\eta=\mathcal O_E(4H-D)
      =\mathcal O_E(H-O-P-Q)
      =\mathcal O_E(P-Q).
\]

This is nontrivial two-torsion: \(2(P-Q)\sim0\) follows from the two tangencies, while \(P-Q\not\sim0\) for distinct points on a smooth elliptic curve. Thus the normalized inverse image is the connected étale double cover associated with \(\eta\), itself of genus one. It is not two elliptic curves each mapping isomorphically to \(E\). Blow-ups and resolution cannot turn this nontrivial generic quadratic field extension into a split algebra. To obtain a split cubic, the residual half-contact divisor must be shifted by this nonzero two-torsion class; the printed condition gives the other class. This concerns the construction as the book gives it; the modern theorem on the tetrahedral sextic model does not depend on it.

The asserted \(\infty^5\) family for the \textbf{printed}, nonsplitting incidence is nevertheless correct and has a direct construction. Fix equations \(e,e'\) for \(E,K'_3\). Every compatible sextic has the form
\[
f=c(e')^2+e g,
\]
where \(g\) is a cubic through \(O\) and tangent to \(E\) at \(P,Q\), allowing higher order as a closed condition. These five linear conditions cut a five-dimensional vector space of cubics. More intrinsically, restriction to \(E\) has the one-dimensional kernel spanned by \(e\), while \(\mathcal O_E(3H-O-2P-2Q)\) has degree four and hence four sections. Adding the coefficient \(c\) gives six independent sextic sections, a projective space of dimension five. Conversely the prescribed contacts force \(f\vert _E=c(e'\vert _E)^2\), so the difference is divisible by \(e\), and the same singularity constraints force precisely these conditions on \(g\).

The singularities also have the intended generic type. In local coordinates at \(P\), write \(e=y+a x^2+\cdots\), \(e'=b y+c_2x^2+\cdots\), and \(g=d y+e_2x^2+\cdots\). Then \(f\) starts with a nonzero multiple of \(y^2\), a possible \(yx^2\) term, and an \(x^4\) term. A general choice gives two smooth tangent branches with intersection multiplicity two, an ordinary tacnode; the same calculation holds at \(Q\). The quadratic part at \(O\) is generically nondegenerate, giving a node, and the four \(A_i\) are ordinary contacts with \(E\). Bertini applies away from this finite base scheme. This repairs the dimension and nonemptiness of the specified incidence family while confirming, rather than removing, the global two-torsion obstruction.

Even after correcting that class, a proof that the corrected incidence construction dominates the branch family would require nonemptiness, independent tangency conditions, and a dominance calculation. Enriques's presentation does not establish these conditions for a corrected split cubic.

For a correctly chosen split cubic, the subsequent divisor construction would be numerically clear: add an elliptic bisection to the genus-two pencil induced by lines through one tacnode. The latter genus follows by Riemann--Hurwitz after resolving the fixed branch cluster. If its classes are \(A\) and \(B\), with \(A^2=2\), \(B^2=0\), \(AB=2\), then \((A+B)^2=6\), \(p_a(A+B)=4\), and \(h^0(A+B)=4\) under nefness. This yields the proposed sextic map. Its hyperplane sections are represented by plane sextics through the prescribed five-point cluster, with a variable double point and eight residual contacts with the branch. The printed dimension of this family is \(\infty^3\), not \(\infty^2\). Three suitable half-fibres meeting pairwise once account for one triangular set of double edges; their partners account for the complementary edges. This is a sketch of projective realization, not a complete verification of birationality and the entire conductor scheme. The resulting sextic theorem is attributed in the source to Enriques's 1906 \emph{Sopra le superficie algebriche di bigenere uno}; this historical reference does not repair the preceding split-cubic calculation. The Comessatti criterion invoked on p.~245 must be applied to the full branch, as in Chapter V, Section \ref{cp1-v-8}.

The concurrent-face degeneration on p.~246 and the infinitely-near opposite-edge degeneration on p.~247 are also sketches. In the first, the four tetrahedral faces become concurrent and the proposed sextic acquires a quadruple vertex; projection gives a degree-ten branch curve said to reduce to the octic form by a quadratic transformation. In the second, the proposed surface has a triple line, an infinitely-near skew double line, and two further skew double lines; in the plane one tacnode of the residual sextic becomes infinitely near its node \(O\). These are separate geometric assertions. A rigorous treatment needs explicit equations or a flat family, the branch clusters of the indicated Cremona transformation, and normalization and resolution of the limiting nonnormal surface. Enriques does not construct such a family, and the correct invariants of the generic model do not establish these degeneration assertions.

\section{Le superficie con tutti i generi uguali ad 1}\label{cp2-vii-2}
\BookPages{sec.VII.2}{247}{The surfaces with all genera equal to 1}

\subsection{The exact dimension formula and its exceptions (p.~247)}\label{cp2-vii-2-1}

The second case of Chapter VI, Section \ref{cp1-vi-2}, has \(K_X\sim0\); its minimal regular complex surface is a K3 surface in the present complex projective setting. Every \(P_m=1\). For a divisor \(D\), adjunction gives \(D^2=2p_a(D)-2\); for a smooth member \(C\), its normal bundle is \(\mathcal O_C(C)=\omega_C\). This explains the canonical characteristic series without presupposing an embedding of \(X\).

The word \emph{connessa} in the displayed theorem on p.~247 must retain the numerical meaning used in Chapter IV, Section \ref{enriques-iv-17}, which the theorem explicitly cites. With this inherited convention the theorem is correct. Ordinary connected support is insufficient for a nonreduced divisor. The printed cross-reference to Chapter IV, \S~17 identifies numerical 1-connectedness as the intended hypothesis; the example below distinguishes that hypothesis from ordinary connected support. The exact result, for a nonzero effective \(D\), is
\[
h^1(\mathcal O_X(D))=h^0(\mathcal O_D)-1,
\qquad
\dim\vert D\vert =p_a(D)+h^0(\mathcal O_D)-1.
\]

To prove it, use \(0\to\mathcal O_X(-D)\to\mathcal O_X\to\mathcal O_D\to0\), the vanishings \(H^0(\mathcal O_X(-D))=H^1(\mathcal O_X)=0\), and Serre duality \(h^1(-D)=h^1(D)\). Surface Riemann--Roch then gives the second equality. A reduced connected proper curve has only constant global functions, so the desired equality holds in that case. It also holds for a 1-connected effective divisor. Huybrechts (2016, Chapter 2, Proposition 3.1 and Remark 3.2) explains the stronger connectedness/vanishing argument.

\textbf{A counterexample to the connected-support interpretation.} Take an elliptic K3 with fibre \(F\) and section \(R\). Then \(F^2=0\), \(R^2=-2\), and \(FR=1\). The connected nonreduced divisor \(D=4F+3R\) has \(D^2=6\), \(p_a(D)=4\), and \(DR=-2\). Thus \(R\) is fixed. The class \(D-R=4F+2R=2(2F+R)\) is nef and big: \((2F+R)R=0\), and every other irreducible curve has nonnegative intersection with both \(F\) and \(R\). Its square is eight, so vanishing gives \(h^0(D-R)=6\). Hence \(\dim\vert D\vert =5\), not four. Equivalently \(h^0(\mathcal O_D)=2\). It shows exactly why numerical connectedness cannot be weakened to connected support.

The example \(sF\), \(s>1\), is correct: \(p_a(sF)=1\), but \(h^0(sF)=s+1\), so \(\dim\vert sF\vert =s\). The claim that systems with a fixed rational component are always superabundant needs a convention. For \(D=sF+R\), \(s\ge1\), the restriction to the generic fibre has degree one and its unique effective divisor is the section point. Therefore every member contains \(R\), and \(h^0(D)=h^0(sF)=s+1\). But \(p_a(D)=s\), so \(h^1(D)=0\). For \(s>1\) it is superabundant only relative to the genus-one moving part, not relative to the arithmetic genus of the full divisor. Enriques's following exception about adding a rational unisection to a multiple fibre system is consistent with this same calculation. A general assertion about enlarging a linear system upon adding a component requires the restriction exact sequence and its connecting map, not just the number of intersection points.

The family \(aF+bR\) is useful for testing the scope of the assertion: the two fully computed cases above separate nontrivial functions on a nonreduced divisor from the mere presence of a fixed rational component. They provide no general rule that every fixed component causes nonzero \(H^1\).

\subsection{Low-genus projective models (pp.~248--249)}\label{cp2-vii-2-2}

For a nef big generated class \(H\), set \(H^2=2g-2\). Then \(h^0(H)=g+1\). The map has degree two onto \(\mathbb P^2\) for genus two, with branch sextic in the smooth generic case. The double-cover formula gives \(K_X=f^*(K_{\mathbb P^2}+\mathcal O(3))=0\) and \(q=0\). A nonhyperelliptic genus-three polarization gives a quartic in \(\mathbb P^3\); genus four gives a \((2,3)\) complete intersection in \(\mathbb P^4\); and the appropriate nontrigonal genus-five case gives an intersection of three quadrics in \(\mathbb P^5\). Smooth complete intersections of those degrees have trivial canonical bundle by adjunction and irregularity zero by their Koszul resolutions.

The genus-four calculation can be completed without assuming restriction-map surjectivity in advance. Once the image is known to be an integral nondegenerate degree-six surface in \(\mathbb P^4\), the inequality \(15>h^0(2H)=14\) gives at least one containing quadric. It is irreducible, since a reducible quadric would force the integral surface into a hyperplane. Two independent quadrics would intersect in a degree-four surface, which cannot contain this degree-six surface, so the quadric is unique. Likewise \(35-h^0(3H)=6\) gives at least six independent cubic equations. The linear multiples of the quadric span only five dimensions, so an independent cubic exists. Its complete intersection with the irreducible quadric has degree six and contains the image; Bézout and unmixedness identify the two surfaces. The Koszul resolution then verifies the exact dimensions and projective normality. Thus the genuine prerequisites are the birational, nondegenerate degree-six model and the cohomology values, not a separately assumed restriction-surjectivity theorem.

For genus five, \(h^0(2H)=18\), against twenty-one quadrics, gives at least three independent equations; projective normality makes this exactly a net. Having three equations does not alone prove a complete intersection: one must exclude a containing scroll or other exceptional base locus. The minimum-genus premise is intended to exclude smaller pencils, but its connection to these projective exceptions needs proof. For modern projective-model theory, see Saint-Donat (1974) and Huybrechts (2016, Chapter 2); the projective-normality statement used here is Huybrechts's Corollary 2.5.

One must keep the map and the embedded model distinct. Even an ample class may have a degree-two map in a special case. For example a genus-two class \(L\) has \(L^2=2\); \(2L\) has square eight and six sections, but maps two-to-one onto the Veronese surface of degree four in \(\mathbb P^5\). The same numerical self-intersection as a complete intersection of three quadrics does not force the same map.

\subsection{The conic induction and the count of nineteen (pp.~249--251)}\label{cp2-vii-2-3}

Enriques proposes an induction using a conic \(R\) on a model of degree \(2g-2\). Such a conic is rational, with \(R^2=-2\) and \(HR=2\). Then
\[
(H+R)^2=2g,\qquad p_a(H+R)=g+1,\qquad (H+R)R=0.
\]

A suitable generated \(H+R\) contracts \(R\) to an ordinary double point on a model of the next degree. Conversely projection from such a node recovers the conic model. These numerical identities are correct. Generation, the identification of the singularity as an ordinary double point, and smoothing inside a complete family need additional geometric arguments.

The count via hyperplanes with multiple tangencies predicts codimension one for the conic locus. Hyperplanes through its plane form \(\mathbb P^{g-3}\), and \(R(H-R)=2-(-2)=4\); substituting \(x=g-3\) into the printed expected codimension \(x-g+4\) does give one. These correct numerical equalities do not establish independence of the tangency conditions. In the period space, a realized additional conic class imposes a proper hyperplane, which supplies the local eighteen-dimensional interpretation. The text then uses triple-point rational models to argue that the full family has nineteen parameters and the nodal locus has eighteen. Its first count for triple points is off by one, already in the quartic case: a triple point at a fixed point of \(\mathbb P^3\) imposes ten linear jet conditions, and a moving point restores three parameters, giving codimension seven. Quartic equations form \(\mathbb P^{34}\); modulo \(\operatorname{PGL}_4\), smooth quartics have nineteen parameters, and the ordinary triple-point locus has twelve. The later number six, for making an already nodal quartic triple, is correct as a relative codimension \(7-1\). So only the first of the two numbers has to be changed to seven.

The plane representation of a rational triple-point model uses twelve base points on a cubic subject to one divisor-class relation; its eleven independent points and the cubic's modulus motivate the twelve-parameter count. The source cites du Val's 1932 \emph{On rational surfaces whose prime sections are canonical curves}, and Enriques--Conforto, \emph{Le superficie razionali}, Book I, \S~41, p.~184, and \S~46, pp.~220, 223. These references identify the historical antecedents of the construction. The count does not prove that every surface in a proposed higher-genus family can be specialized to that rational model with independent conditions. On p.~251 Enriques explicitly admits that the reducible-section parameter argument, derived from Noether, is not rigorous. For a transverse union \(C_1+C_2\) meeting in \(m\) points, the correct arithmetic genus is \(g_1+g_2+m-1\). The subsequent ``number of parameters minus number of conditions'' calculation presumes independence and a dominating incidence map. Neither follows from arithmetic genus. The book presents this as a sketch; the Noether--Lefschetz statement itself is true.

Here is a modern proof of the main dimension assertion. A nowhere-zero holomorphic two-form identifies \(T_X\) with \(\Omega_X^1\). Thus \(h^1(T_X)=h^{1,1}(X)=20\) and \(H^2(T_X)=H^0(\Omega_X^1)^*=0\). The Kuranishi space is smooth of dimension twenty. Requiring a fixed nonzero integral polarization class to stay of type \((1,1)\) cuts out one smooth equation: in the period domain it is one nontrivial orthogonality condition. Therefore the locally polarized deformation space has dimension nineteen. The global period theorem gives an irreducible nineteen-dimensional moduli space for each primitive positive degree. Huybrechts (2016, Chapter 6, \S~2 and Corollary 4.4) treats these period and moduli statements. The period argument establishes the dimension without assuming independence in the historical condition counts.

The source assigns dimension \(g_1+g_2\) to the two component systems and obtains an expected parameter deficit of \(-1\) for its reducible sections. That arithmetic uses the preceding genus formula, but the dimensions require the appropriate Riemann--Roch vanishing for both component systems, and the predicted deficit requires independent incidence conditions. By itself it does not prove generic nonexistence.

The period method proves the required Noether--Lefschetz assertion. In the polarized period domain, every additional independent integral \((1,1)\)-class imposes a proper hyperplane condition. There are countably many integral classes. Outside their union the Picard group is \(\mathbb Z H\). Accordingly ``general'' must mean \textbf{very general}, not all members of one Zariski-open set. With \(H\) primitive and \(H^2=2g-2\), every effective positive-square class is a positive multiple of \(H\), so the minimum genus of a moving positive-square system is \(g\). On a quartic, projective normality realizes each such multiple as an actual hypersurface section; the Picard statement alone is a statement of classes. Existence for every \(g\ge2\) follows from the existence and period theory of primitive degree-\(2g-2\) polarized K3 surfaces. A birational map between smooth minimal K3 surfaces is an isomorphism; their Picard lattices then distinguish the very general rank-one examples of different primitive degree.

\subsection{Franchetta's degeneration as reproduced by Enriques (pp.~251--254)}\label{cp2-vii-2-4}

The reproduced argument specializes a smooth quartic to a monoid \(\Phi_4\) with a triple point. Its twelve lines through that point correspond, under projection, to twelve points \(A_i\) on a plane cubic \(C_3\); the resolution is presented by blowing up these points. Let \(H\) be the pullback of a line and \(E_i\) the exceptional classes. The quartic hyperplane class is \(4H-\sum E_i\), with square four, while the cubic class \(3H-\sum E_i\) is contracted in the model. A curve in the limit is allowed to contain a moving plane part, the cubic with multiplicity \(s\), and exceptional components with multiplicities \(h_i\). Writing its resulting plane degree as \(n\) and multiplicities as \(a_i=r_i+s-h_i\), the two equalities printed on p.~252 are
\[
n^2-\sum a_i^2=2\pi-2,
\qquad n(n-3)-\sum a_i(a_i-1)=2\pi-2.
\]

Subtracting gives \(3n=\sum a_i\), equivalently zero intersection with the cubic class. These formal intersection calculations are correct provided the chosen total-transform classes, arithmetic genus, and degree are in fact preserved in the specialization.

The preceding opening argument on p.~252 also needs its exact conditional reading. If a specialized curve is a complete intersection with a degree-\(m\) surface, Enriques compares \(\vert C\vert \) with \(\vert mH\vert \), then invokes the impossibility of a \(g^{\pi}_{2\pi-2}\) on a smooth genus-\(\pi\) curve. The curve-theoretic statement is valid for \(\pi\ge2\): RR gives \(h^0(A)=\pi-1+h^0(K_C-A)\le\pi\) for a degree-\(2\pi-2\) line bundle \(A\). The unresolved part is the comparison of the original and limiting systems and their numerical intersections. If the degeneration has already established \(H C=mH^2\) and \(C^2=m^2H^2\) on the original quartic, the Hodge index theorem provides a clean modern route: \(C-mH\) has square zero and is orthogonal to the ample class \(H\), hence is numerically zero; torsion-freeness of the K3 Picard group then gives \(C\sim mH\). That is a conditional completion, not a substitute for proving the specialization hypotheses.

In the first case, with no added cubic or exceptional pieces, restricting the plane divisor to the cubic gives \(\sum r_iA_i\sim nG\), while the quartic base relation gives \(\sum A_i\sim4G\). Subtracting \(r_1\) times the latter gives
\[
\sum_{i=2}^{12}(r_i-r_1)A_i\sim(n-4r_1)G.
\]
For very general points subject to the one quartic relation, no other integral relation holds, so \(r_i=r\) and \(n=4r\). The class is then \(r(4H-\sum E_i)\), and its complete system is the corresponding multiple quartic system. The required genericity is stronger than arbitrary distinct points: special points on an elliptic curve can satisfy additional torsion or divisor relations.

The second case appends exceptional curves but no cubic: \(s=0\), some \(h_i>0\). If the cubic is fundamental for the moving system, the text reduces the non-enlarging possibility to one simple exceptional component and \(r=1\), then calls its impossibility as a limit ``obvious.'' If the cubic is not fundamental, it asserts regularity and enlargement upon adding an exceptional component. Neither alternative receives a flat-family or relative-Hilbert-scheme justification in Enriques's account. In the third case, \(s>0\), the allowed exceptional multiplicities satisfy \(h_i\le s\); if there are \(t\) of them and \(\ell=C_mC_3\), the printed inequality is \(\ell+ts-3s\ge0\). The argument that \(\ell+t\ge4\) enlarges \(C_m+C_3+\sum A_i\), whereas \(\ell+t<4\) forces \(s\le1\) and a loss of one dimension, relies on the specialized system remaining complete and on control of fixed parts. Upper semicontinuity alone does not preserve completeness of a selected limiting subspace of sections, nor does it prevent vertical components. The missing ingredients are a specified family, a relative line bundle or appropriate cycle, constancy of the relevant Hilbert polynomial, and a comparison of the actual limiting section spaces.

The gap concerns \textbf{the proof reproduced on these pages}. The period argument above establishes the modern very-general conclusion independently of the specialization argument attributed to Franchetta.

The concluding formula \(n=s\nu\), \(\pi-1=s(\gamma-1)\) is ambiguous because the text moves between multiples of divisor systems and multiple coverings of projective models. If \(H=mL\), then
\[
H^2=m^2L^2,\qquad p_a(H)-1=m^2(p_a(L)-1).
\]

If instead a map defined by \(H\) has degree \(s\) onto a surface of projective degree \(\nu\), then \(H^2=s\nu\). These are different integers. No blanket replacement of \(s\) by \(s^2\) can repair every interpretation. The following claim of two nineteen-parameter families, a multiple and a simple one, consequently needs a specified polarized moduli problem and a specified divisibility type. This distinction also governs the examples on p.~257.

\section{Notizia storica}\label{cp2-vii-3}
\BookPages{sec.VII.3}{254}{Historical note}

The historical notice occupies pp.~254--257. Enriques credits Castelnuovo's 1893 work, his own 1896 double-plane paper, his 1908 study of genus-one surfaces, Severi's 1909 work on a canonical curve of order zero, Franchetta's 1942 argument, and d'Orgeval's 1945 volume. He mentions Noether's 1883 method, Rohn's 1897 discussion, Fano's 1909 argument, Lefschetz's 1921 and 1923 treatments, and du Val's two 1932 notes. The transcendental input is referred to Enriques and Severi's \emph{M\'emoire sur les surfaces hyperelliptiques}, \emph{Acta Mathematica}, vol.~32, no.~27; what ``no.~27'' refers to is not said. The alternative projective constructions refer also to Enriques--Campedelli's \emph{Lezioni}, p.~311. These are \textbf{historical attributions made by Enriques}. The list of works says which of them we could identify. 

The reported 1896 characterization concerns the birational class described by its invariants; it does not say that every K3 surface has a genus-two polarization or that its given polarization defines a sextic double plane. The Kummer-surface argument starts with three moduli and sixteen nodes: principally polarized abelian surfaces have three moduli, and quotienting by inversion gives ordinary double points at the sixteen two-torsion points. It predicts nineteen after smoothing the nodes independently. Independence is the issue to prove, not something obtained by adding sixteen to three. Simultaneous resolution, lattice-polarized deformation theory, and the period description give the appropriate modern setting. The analogous argument using a quartic with four disjoint rational curves also requires independent deformation conditions. Enriques himself notes a small gap in Severi's proof; the passage gives neither its precise location nor a repair.

The elliptic examples on p.~255 are a useful construction of polarizations. If \(F\) is an elliptic fibre and \(H F=3\), then \((H+sF)^2=H^2+6s\), so the genus rises by \(3s\). Starting from genera two, three, and four supplies the three residue classes modulo three. This does not show that the general polarized K3 of those genera carries an elliptic pencil. It gives special examples and possible starting points for deformation. Generation and contraction of any \((-2)\)-classes must still be checked for the chosen divisor.

The projective examples on p.~257 distinguish two questions. A degree-eight polarized map may be a complete intersection of three quadrics, or may be the degree-two map associated with \(2L\), \(L^2=2\), onto the Veronese surface. The branch sextic has degree twelve after the Veronese embedding. Likewise a quartic with hyperplane class \(H\) has \((2H)^2=16\) and \(h^0(2H)=10\), giving a degree-sixteen embedding in \(\mathbb P^9\); this is not a four-sheeted cover of a quartic. The printed model is \(F_{16}\), not \(F_{18}\).

The final ``one family'' assertion is correct in a modern formulation with a fixed \textbf{primitive} polarization degree and the appropriate moduli space; Huybrechts's Chapter 6, Corollary 4.4 verifies irreducibility. It cannot be taken to say that primitive and imprimitive integral polarizations of the same square are automatically joined in a smooth family of polarized K3 surfaces. Divisibility in the integral cohomology lattice is locally constant under parallel transport. Nor do distinct maps on one K3 automatically give distinct unpolarized surfaces. For the two nodal degree-ten examples mentioned by du Val, a common smoothing would require a separate argument in their stated setting.

\section[Superficie di genere lineare uno con bigenere maggiore di uno]{Superficie di genere lineare \texorpdfstring{\(p^{(1)}=1\)}{p(1) = 1} con \texorpdfstring{\(P>1\)}{P > 1}}\label{cp2-vii-4}
\BookPages{sec.VII.4}{257}{Surfaces of linear genus $p^{(1)}=1$ with $P>1$}

\subsection{From linear genus one to a genus-one pencil (pp.~257--259)}\label{cp2-vii-4-1}

On a minimal surface of nonnegative Kodaira dimension with \(K_X^2=0\), there are two possibilities relevant here: \(\kappa(X)=0\) or \(\kappa(X)=1\). In the latter case abundance for surfaces makes a positive multiple of \(K_X\) semiample. Its Stein factorization is a morphism \(f:X\to B\) with connected fibres. A general fibre \(F\) has \(F^2=0\) and \(K_XF=0\), hence genus one by adjunction. The sketch in the text is in this direction, but needs semiampleness, removal of fixed components, and Stein factorization. Matsuki (2002, ``Birational Geometry of Surfaces,'' pp.~9--108) gives the general minimal-model framework. A regular surface has \(g(B)=0\), since pullback injects \(H^1(\mathcal O_B)\) into \(H^1(\mathcal O_X)\).

The regular \(\kappa=0\) cases are Enriques and K3. Enriques surfaces have genus-one pencils by the theorem used in \S~1. K3 surfaces may or may not have one: for instance a K3 with \(\operatorname{Pic}(X)=\mathbb Z H\), \(H^2>0\), has no nonzero isotropic divisor. Thus the exception in the italic conclusion on p.~258 means that an elliptic pencil is not automatic for K3 surfaces, not that no K3 surface can be elliptic.

For an effective pluricanonical divisor on a minimal \(K_X^2=0\) surface, \(p_a(mK_X)=1\), but this does not make its support a single smooth elliptic curve. It is usually a sum of vertical components. The distinction between arithmetic genus, reducibility, and support is indispensable.

Noether's formula gives \(e(X)=12\chi(\mathcal O_X)=12(p+1)\). For a genus-one fibration, the Euler number is the sum of the Euler contributions of singular fibres, since the smooth fibre has Euler number zero. Enriques's count \(S=12p+12\) can be read as the number of nodal singularities after an appropriate generic deformation, or as a weighted singular-fibre count. It is not the number of singular fibres for an arbitrary fibration: an \(I_n\)-fibre contributes \(n\), and the other Kodaira types have their own contributions. This is the necessary interpretation of the Zeuthen formula \(I=S-4=12p+8\) imported from Chapter V. Schütt and Shioda (2010, \S\S~4 and 6) supply the modern elliptic-surface context.

Enriques's determinant \(d\) is the minimum positive degree of a multisection, equivalently the index of the generic genus-one curve over \(\mathbb C(B)\). It belongs to the specified fibration: different genus-one fibrations on one surface can have different indices. It is not its discriminant or the determinant of the Néron--Severi lattice. A degree-one multisection gives a rational point of the generic fibre, and properness extends it to a section of the smooth model. A section excludes multiple fibres, since \(1=\theta\cdot(mF_0)=m(\theta F_0)\) forces \(m=1\); reducible fibres remain possible.

On the generic genus-one curve, a degree-\(d\) line bundle has \(d\) sections by Riemann--Roch. For \(d\ge3\) it separates every length-two subscheme: subtracting such a subscheme lowers the dimension by exactly two, since the residual degree is positive. It therefore embeds the curve in \(\mathbb P^{d-1}\). A genuine degree-two line bundle gives a degree-two map to \(\mathbb P^1\); when only a conic quotient has initially been constructed, its splitting over \(\mathbb C(t)\) follows from the vanishing of the conic obstruction over that field. The images globalize in a projective bundle using relative evaluation after a sufficiently positive twist on the base. Their union is a ruled family of projective spaces, not automatically a smooth scroll in an arbitrary projected image. In degree two the ruled quotient is rational, and birationally passing to the plane gives a double-plane presentation. Existence of that presentation or of a genus-one curve with a given index does not make the pair \((p,d)\) a complete birational invariant.

One number in the Riemann--Roch step on p.~259 has to be changed. If \(L F=d\), then
\[
(L+F)^2-L^2=2d,\quad
p_a(L+F)-p_a(L)=d,\quad
\chi(L+F)-\chi(L)=d.
\]

Only the first increment is \(2d\). For a rigorous eventual statement, let \(E=f_*\mathcal O_X(L)\), a torsion-free coherent sheaf of rank \(d\), hence a vector bundle on the smooth base curve. The projection formula gives \(H^0(X,L+sF)=H^0(\mathbb P^1,E(s))\); for large \(s\) the dimension grows by exactly \(d\) with each increment. Also \((L+sF)F=d\), so this twist preserves the required relative degree. This proves eventual section growth. It does not itself prove irreducibility; that follows by the generic-fibre map and an appropriate generated moving system of dimension two. In the degree-one case \(\vert L+sF\vert \) retains the section as a fixed horizontal part; one uses a higher multiple such as \(3L+sF\) to obtain the Weierstrass model.

For a section \(\theta\), \(\vert3\theta\vert\) on the generic fibre is its plane cubic embedding. Lines through the distinguished point cut the residual degree-two series \(\vert2\theta\vert\), giving the relative double cover. The printed spatial construction chooses a three-dimensional subsystem of \(\vert3\theta+sF\vert\): its surface of degree \(m\) has an \((m-3)\)-fold line, and the cubic fibres have a common flex at an \((m-2)\)-fold point on that line. Projection from the point is said to give a branch curve of degree \(2n\) with a \((2n-3)\)-fold point. These special projective incidences require the chosen subsystem and its base scheme to be checked; the generic-fibre argument proves the existence of some double plane, not the completeness of the subsequent two normal forms. In the footnote on p.~259 Enriques himself notes a calculation error in no.~3 of his \emph{Sulle superficie algebriche con un fascio di curve ellittiche} (1912), and refers to Enriques--Chisini, \emph{Lezioni}, vol.~III, p.~345; he does not say which calculation is meant.

\subsection{Types I and II, and the other surfaces of determinant one (pp.~259--262)}\label{cp2-vii-4-2}

The two stated plane branch forms have the asserted invariants under their generic singularity assumptions. Type I has a branch curve of degree \(2n\) with an ordinary \((2n-3)\)-fold point. Blow up that point to obtain \(\mathbb F_1\), with negative section \(S\) and fibre \(F\), \(S^2=-1\), \(SF=1\). The total branch divisor for the normalized double cover is
\[
B=S+(3S+2nF)=4S+2nF=2(2S+nF).
\]

Since \(K_{\mathbb F_1}=-2S-3F\), the double-cover formula gives \(K_X\sim(n-3)F\) after resolving the ordinary branch crossings, and
\[
\chi(\mathcal O_X)=2+\tfrac12(2S+nF)((n-3)F)=n-1.
\]
Thus \(p_g=n-2\) and \(P_m=m(p-1)+1\) for \(p\ge1\). Here and below the displayed canonical fibre class on \(X\) is the pullback of the ruling fibre. There is a ramification section, so the index is one. Type II contains the branch line \(OB\) and an additional ordinary quadruple branch point \(B\). Removing that line leaves degree \(2n-1\), multiplicity \(2n-4\) at \(O\), and multiplicity three at \(B\). Resolving the quadruple point lowers \(\chi\) by one and produces \(p_g=n-3\), with the same minimal canonical and plurigenus formulas in terms of \(p\). The footnote's letters \(OP,P\) must be \(OB,B\). Varying \(n\) varies the birational invariant \(p_g\), so different resulting genera certainly give different birational classes.

The exceptional curves in type II can also be checked explicitly. \textbf{The resolution calculation for ordinary branch tangents.} Blow up \(O\), then the ordinary quadruple point \(B\), and resolve all the ordinary branch crossings of the exceptional section over \(O\) with the residual branch. One of those crossings is on the strict transform of \(OB\); call its exceptional curve \(E_1\). In total-transform notation, the relevant branch line is
\[
\ell=H-E_O-E_B-E_1,\qquad \ell^2=-2.
\]

It is a branch component, so \(\pi^*\ell=2R\) and \(R^2=-1\). The inverse image \(V\) of \(E_B\) is a smooth elliptic curve of square \(-2\), since it is a double cover branched at four distinct points. The inverse image \(W\) of \(E_1\) is rational of square \(-2\), branched at two points. Their fibre is
\[
2R+V+W,\qquad R V=R W=1,\qquad V W=0.
\]

Contracting \(R\) makes \(W\) a rational \((-1)\)-curve, gives \(V^2=-1\), and makes \(V W=1\). Contracting \(W\) then makes \(V^2=0\): it is the smooth fibre on the relatively minimal model. There are \textbf{two successive rational contractions}, not two disjoint lifts of the branch line, and not two rational curves both of square \(-1\) on the first resolved cover. This is the coherent interpretation of the footnote's compressed wording.

As a consistency check, after the first two base blow-ups,
\[
K_Y+L=(n-3)(H-E_O)-E_B,
\]
whose square is \(-1\). Ordinary branch-node resolutions do not change the cover's canonical square, so the resolved cover has \(K_X^2=-2\). The two contractions raise it to zero. The quadruple-point correction to \(\chi\) is \(\lfloor4/2\rfloor(\lfloor4/2\rfloor-1)/2=1\), while ordinary branch-node corrections are zero; hence \(\chi=n-2\) and \(p_g=n-3\). This resolves the geometric issue in the footnote under the stated genericity assumptions. Collisions or nonordinary branch tangents require a different local calculation. The compressed wording of the printed footnote does not justify counting two initial rational \((-1)\)-curves.

The claimed \textbf{completeness} of these two forms is the serious issue. There is a concrete test, not just a disagreement of formal counts.

\textbf{A fibre-theoretic test of the asserted completeness.} In generic type I, the residual branch curve \(3S+2nF\) meets \(S\) transversely in \(2n-3=2p+1\) points. At each crossing the double cover has an \(A_1\) singularity. In a local fibre coordinate \(u\) with section \(u=0\), the cover has the form \(w^2=u(u-t)\) up to units and the remaining nonvanishing branch factors. The special fibre's normalization is rational; resolving the surface node adds another rational component joining its two branches, yielding an \(I_2\)-fibre. These fibres persist on the relatively minimal model for \(p\ge1\). Type I therefore imposes \(2p+1\) reducible fibres.

In contrast a general Weierstrass surface over \(\mathbb P^1\), with \(\chi=p+1\), is given by
\[
y^2=x^3+A(t)x+B(t),\quad
A\in H^0(\mathcal O(4\chi)),\quad B\in H^0(\mathcal O(6\chi)).
\]

For general coefficients its discriminant has \(12\chi\) simple zeros and all singular fibres are \(I_1\). The coefficient dimension, minus one scaling and three base automorphisms, is
\[
(4\chi+1)+(6\chi+1)-1-3=10\chi-2=10p+8.
\]

Type I's printed count \(8p+7\) is lower by \(2p+1\), exactly the number of imposed \(I_2\)-fibres. This identifies a useful interpretation as a prescribed-fibre or lattice-polarized locus; matching the numbers alone is not a proof of a scheme-theoretic codimension or a complete stratification. For \(p>1\), the genus-one fibration is the Iitaka fibration and is determined birationally. A general Jacobian surface with only \(I_1\)-fibres cannot be birationally changed into this type-I fibration. Type II likewise retains branch-section crossings away from its distinguished quadruple-point fibre, and thus does not supply the omitted general surfaces. So the Cremona reduction to minimal degree leaves out some infinitely near or other singularities, or it holds for a smaller class only. The text does not contain a proof that would settle the complete list.

The individual plane parameter calculations are still useful descriptions of their loci. Type I with fixed \(O\) has \(8n-3\) coefficients projectively; subtracting the six-dimensional stabilizer gives \(8n-9=8p+7\). Type II gives the printed \(8n-13\) and \(8n-19=8p+5\), conditional on the stated transformation group and condition independence. Those calculations cannot be promoted to the dimension of all index-one surfaces.

The Chapter V lower bound quoted here is \(M\ge9p-2p^{(1)}+12=9p+10\). Type I and II fall below it by \(p+3\) and \(p+5\), respectively. A bound for a full deformation family cannot be applied to an arbitrary special plane locus. The source responds that an index can drop on special members of a degree-two model family. This phenomenon is reasonable, but requires an actual family and does not supply the generic Jacobian models. Type \(\mathrm I'\) has a \((2n-4)\)-fold point and no forced branch section: on \(\mathbb F_1\) its branch is \(4S+2nF\). It has \(p=n-2\) and projective coefficient count \(10n-6\), hence quotient count \(10n-12=10p+8\). Type \(\mathrm{II}'\) adds an ordinary quadruple point, has \(p=n-3\), and gives \(10n-22=10p+8\). For \(p\ge2\), the difference \((10p+8)-(9p+10)=p-2\) is nonnegative. Their agreement with the natural genus-one parameter dimension does not prove dominance. With the generic branch conditions these are described as index-two families; a degree-two ruled-cover presentation proves only that the index divides two, since special members can have sections.

\subsection{Multiple fibres, the canonical bundle formula, and the printed constants (pp.~262--264)}\label{cp2-vii-4-3}

For a relatively minimal complex genus-one fibration \(f:X\to B\), write its multiple fibres as \(m_jF_j\), with primitive fibre divisors \(F_j\), and put \(\mathcal L=(R^1f_*\mathcal O_X)^{-1}\). Then
\[
K_X\sim f^*(K_B+\mathcal L)+\sum_j(m_j-1)F_j,
\qquad \deg\mathcal L=\chi(\mathcal O_X).
\]

This formula is for a relatively minimal smooth surface. Blow-ups add exceptional divisors to the canonical class. It is also specifically characteristic zero; wild fibres in positive characteristic require further terms. For the regular case \(B=\mathbb P^1\), \(\deg(K_B+\mathcal L)=p-1\), and taking pushforward of the pluricanonical sheaf yields
\[
P_m=\max\left\{0,\,1+m(p-1)+\sum_j
\left\lfloor\frac{m(m_j-1)}{m_j}\right\rfloor\right\}.
\]

The floor appears because \(m_jF_j\) is the pullback of a base point, whereas a residual coefficient strictly between zero and \(m_j\) remains fixed. This gives both the variable and fixed parts and proves all the required dimension formulas. The source's local-Jacobian argument recognizes the fixed multiplicity \(r-1\) along a primitive fibre of multiplicity \(r\); the global canonical bundle formula supplies the needed line bundle and rules out an inference based only on local vanishing orders. For the formula over an arbitrary base curve, see Bombieri and Mumford (1977, \S~1, Theorem~2, pp.~27--29); in characteristic zero there are no wild-fibre terms. Dolgachev (1981, Chapter II, \S~1, canonical-divisor theorem and first corollary, author-PDF pp.~32--35) treats the regular case over \(\mathbb P^1\); the corollary is on PDF p.~35. Schütt and Shioda's (2010) Theorem 6.8 is the section case and is not used alone to justify the multiple-fibre terms.

If there are \(s\) double fibres and no other multiples, the formula becomes
\[
P_{2i}=\max\{0,1+2i(p-1)+si\},\qquad
P_{2i+1}=\max\{0,1+(2i+1)(p-1)+si\}.
\]

Under the positivity assumptions of pp.~262--263 the maxima can be omitted. In particular \(P_2=2(p-1)+s+1\). The minus-one constant on p.~262 is a misprint. The missing \(+1\) in \(P=2(p-1)\) for \(\mathrm I',\mathrm{II}'\) on p.~263 is another. Finally \(p=n-2-s\) implies \(p-1=n-3-s\), not the printed \(n-3\). All three readings are visible in the print; their corrections follow from the canonical bundle formula.

Type III adds \(s\) branch lines through \(O\) and \(s\) \([3,3]\)-clusters. The residual curve has degree \(2n-s\), multiplicity \(2n-s-4\) at \(O\), and the stated tacnodes. The double-cover/canonical-resolution calculation gives \(p=n-2-s\), and these clusters correspond to double fibres. These calculations describe the intended generic configuration; they do not establish completeness of the normal-form list.

For degree \(a=2n-s\) and an assigned \((a-4)\)-fold point, the projective coefficient count is
\[
\binom{a+2}{2}-1-\frac{(a-4)(a-3)}2=5a-6.
\]
Counting each prescribed tacnodal incidence as six conditions gives \(5(2n-s)-6-6s\); this retains the source's generic incidence assumptions rather than asserting their independence in all degenerations. Allowing the \(s+1\) points and quotienting by \(\operatorname{PGL}_3\) gives the formal contribution \(2(s+1)-8=2(s-3)\), not \(2s-3\). Equivalently one varies the \(s\) points with \(O\) fixed and subtracts its six-dimensional stabilizer. The following printed total already uses the correct value:
\[
M=10n-9s-12=10p+s+8=8p+P_2+9.
\]

For \(s=1,2\), a negative formal contribution is not literally a negative-dimensional moduli space of configurations: the point configuration has a positive-dimensional stabilizer, which must act on the curve coefficients in the combined calculation. As always, independence and finite generic stabilizer of the full object are required. The specialization \(p=0,s=2\) gives \(P_2=1\) and \(M=10\), agreeing with Enriques surfaces and providing an internal check on the corrected constants.

For general determinant \(d\), every fibre multiplicity divides \(d\), because \(d=L\cdot(m_jF_j)=m_j(LF_j)\). This is a genuine necessary condition. A multiplicity-\(r\) fibre contributes \((r-1)F_0\), or \((r-1)/r\) of a full fibre, to the rational canonical class. If \(s_r\) counts such fibres, its rational base degree is
\[
p-1+\sum_{r\ge2}s_r\frac{r-1}{r}.
\]
The counts \(s_r\), together with \(p\), determine the displayed plurigenera via the floor formula. Moving the multiple-fibre locations and torsor data explains why the displayed locus dimensions can exceed \(10p+8\). These integers do not classify the surface: a Jacobian elliptic surface, a torsor class over its generic fibre, and global gluing, special-fibre positions and local monodromy remain necessary. Enriques acknowledges the difficulty of the arithmetic description for \(d>2\); the phrase that the classification is substantially solved should not be read as a theorem that these integers are complete birational invariants.

\subsection{The Jacobian and the irregular extension (pp.~265--266)}\label{cp2-vii-4-4}

Let \(C\) be the generic genus-one curve over \(K=\mathbb C(B)\), and \(J=\operatorname{Pic}^0(C)\). A degree-\(d\) divisor class identifies \(\operatorname{Pic}^d(C)\) with \(J\) by translation. This does not identify \(C\) with \(J\) over \(K\) unless the torsor has a \(K\)-rational point. They become isomorphic over an algebraic closure. The relatively minimal surface with generic fibre \(J\) is the Jacobian fibration and has a section.

The text's \([d,d]\) correspondence can be made precise without assuming a rationally varying choice of effective divisors over the whole Picard variety. \textbf{An explicit construction of the correspondence.} Fix a separable degree-\(d\) multisection divisor \(p_1+\cdots+p_d\) on \(C\). Over a splitting field take the union of the graphs of the maps
\[
x\longmapsto[x-p_i]\in J.
\]

The union is Galois invariant and descends to a correspondence \(C\dashrightarrow J\). Each projection has generic degree \(d\), and its closure gives the surface correspondence over the base. This is a multivalued correspondence, not a claimed single birational map. It avoids the descent and universal-divisor issue concealed in selecting representatives of all \(g_d^{d-1}\)'s at once.

A genus-one fibration and its Jacobian have corresponding reduced singular-fibre Euler contributions and the same \(\chi(\mathcal O)\). In particular their arithmetic genera agree. When they are regular, their geometric genera agree as well. Multiple smooth fibres contribute zero Euler number; multiple singular fibres are not smooth. In characteristic zero a multiple fibre of multiplicative type \(mI_b\) has underlying reduced Euler number \(b\), equal to the corresponding Jacobian contribution. Dolgachev (1981, Chapter II, \S~1, Propositions 1--2, author-PDF pp.~24--25) verifies the local comparison with the Jacobian; the Euler and \(\chi\) comparison is developed on author-PDF pp.~36--37. Its treatment also exhibits the torsor data omitted by numerical invariants alone.

For irregular surfaces with \(\chi>0\), the genus of the base equals \(q\). Indeed the fundamental line bundle has positive degree, so the \(H^0(B,R^1f_*\mathcal O_X)\) term in Leray vanishes, leaving \(h^1(\mathcal O_X)=g(B)\). In Enriques's notation this is \(g(B)=p_g-p_a\). The chapter refers this extension to continuous systems and to Chapter IX; it does not prove all of it here.

The \(p_a=-1\), equivalently \(\chi=0\), case needs care. An abelian surface has \(q=2,p_g=1\), and a bielliptic surface has \(q=1,p_g=0\). An abelian surface has an elliptic fibration only when it has an elliptic quotient; a simple abelian surface need not have one. The class also includes properly elliptic surfaces such as \(E\times B\) with \(g(B)\ge2\). For this product, \(K_X=\operatorname{pr}_B^*K_B\), \(K_X^2=0\), \(p_g=g(B)\), \(q=g(B)+1\), and translation in \(E\) gives a one-dimensional connected automorphism group. An abelian surface gives a two-dimensional translation group. The degree-zero higher direct image may now have sections, so the positive-\(\chi\) Leray argument does not imply \(q=g(B)\). Thus Enriques's historical words ``elliptic and hyperelliptic'' should not be equated with only the modern Kodaira-dimension-zero classes. The group statement is treated in Chapter XI.

The historical notice on p.~265 assigns these regular classification results chiefly to Enriques's notes of 1898 and 1914; the irregular extension on p.~266 refers to his Bologna note of December 1906. These are citations reported by the book. The corrections that the notice mentions do not by themselves show that the remaining normal forms are complete.

\Entry{comm}{12}\chapter{Superficie regolari canoniche e pluricanoniche}
\label{cp2-ch-viii}\ChapterEnglish{Regular canonical and pluricanonical surfaces}

Chapter VIII (pp.~267--324) studies canonical and pluricanonical models of regular surfaces, beginning with canonical images in three-dimensional projective space and ending with small values of the absolute linear genus. We retain the dictionary of the earlier chapters: on a smooth minimal complex surface of general type,
\[
p=p_g=p_a,\qquad q=0,\qquad p^{(1)}=K_X^2+1,\qquad
P=P_2=h^0(X,2K_X).
\]
An image in projective space must be normalized and resolved before its invariants are identified with those of \(X\). The degree of the image, the square of the moving divisor, and \(K_X^2\) are distinct unless the relevant map is birational and the fixed and base contributions have been removed. Here, as before, a simple system means a system defining a birational map, rather than a free or very ample system.

\section{Introduzione}
\label{cp2-viii-1}
\BookPages{sec.VIII.1}{267}{Introduction}

\textbf{The scope of the reduction (pp.~267--268).}
Enriques initially supposes \(p>3\). The canonical map then has a surface as image in the cases he first constructs, but this is not a consequence of the dimension \(p-1\) alone: the system might be composed with a pencil, possess fixed components or base points, or define a map of degree greater than one. These possibilities are explicitly acknowledged, although not uniformly treated in the ensuing classification. The case \(p^{(1)}=1\), referred to the preceding classification, belongs to the elliptic discussion under its additional hypotheses; the equation \(K_X^2=0\) alone is not a characterization of an elliptic surface. See Chapter VI, Sections~\ref{cp1-vi-1} and~\ref{cp1-vi-2}, for the distinction between numerical triviality, linear triviality, and properly elliptic behavior.

The assertion that sufficiently high pluricanonical systems give simple models is correct in this general-type setting. A precise uniform statement is that \(|mK_X|\) defines the canonical model for \(m\geq5\); it contracts the \(K_X\)-trivial exceptional configurations and need not embed the smooth minimal surface. Bombieri (1973, Main Theorem, p.~173) supplies this result. The more specific claims about third and fourth canonical multiples made at the end of the chapter require separate correction.

\textbf{The calculations used throughout the chapter.}
The Riemann--Roch, adjunction, and vanishing statements already discussed in the earlier chapters give
\begin{equation}
P_m=p+1+\frac{m(m-1)}2K_X^2\quad(m\geq2),
\qquad
p_a(mK_X)=1+\frac{m(m+1)}2K_X^2.
\label{cp2-viii-plurigenera}
\end{equation}
The latter is an arithmetic-genus identity, whether or not a member is smooth. If \(\sigma:\widetilde X\to X\) resolves a system and \(\sigma^*D=M+Z\), where \(|M|\) is free and \(Z\) is its total fixed divisor, then a generically finite induced map satisfies
\begin{equation}
M^2=\deg(\varphi)\deg\bigl(\varphi(\widetilde X)\bigr).
\label{cp2-viii-moving-degree}
\end{equation}
The contribution of a sequence of point blow-ups is the sum of the squares of the successive base multiplicities, not merely the number of visible points.

For the repeated double-plane checks, let \(\pi:W\to Y\) be a smooth double cover with branch divisor \(B\sim2L\). Then
\begin{equation}
\pi_*\mathcal O_W=\mathcal O_Y\oplus\mathcal O_Y(-L),\quad
K_W=\pi^*(K_Y+L),\quad
\chi(\mathcal O_W)=2\chi(\mathcal O_Y)+\frac{L(L+K_Y)}2.
\label{cp2-viii-double-cover}
\end{equation}
This is the cover calculation used in Chapter V, Sections~\ref{cp1-v-7} and~\ref{cp1-v-8}. A branch point of multiplicity \(m\), blown up during canonical resolution, replaces \(L\) by its pullback minus \(kE\), where \(k=\lfloor m/2\rfloor\). It lowers \(\chi\) by \(k(k-1)/2\) and the square of the canonical divisor of the resolved cover by \(2(k-1)^2\). Odd exceptional components must be included in the new branch divisor. Subsequent contractions of \((-1)\)-curves raise \(K^2\) by one each. Consequently an ordinary quadruple branch point lowers \((\chi,K^2)\) by \((1,2)\), and an ordinary sextuple point by \((3,8)\). A standard \([3,3]\) point lowers \(\chi\) by one and, after the relevant exceptional \((-1)\)-curve is contracted, lowers the minimal \(K^2\) by one. These statements assume the indicated ordinary or infinitely near singularities and the absence of additional ones.

For a plane branch curve of degree \(2d\) without singularities the starting values are
\[
p_g=\frac{(d-1)(d-2)}2,\qquad
\chi=p_g+1,\qquad K^2=2(d-3)^2.
\]
Subtracting corrections to \(\chi\) gives a correction to \(p_g\) only after regularity is justified, usually through the corresponding adjoint system. Similarly, for a generic projection of a smooth surface of degree \(d\) with section genus \(g\), an ordinary double curve has degree
\[
\frac{(d-1)(d-2)}2-g.
\]
One cannot apply this formula to arbitrary nonordinary projections without verifying the singularity hypotheses.

\textbf{Independence of the invariants.}
Enriques invokes Noether's work of 1870 to emphasize that the superficial and linear genera are independent parameters, rather than universally linked by one equation. This does not say that every pair is realized. His local modifications of spatial models use an ordinary triple point, with corrections \((\Delta p_g,\Delta K^2)=(-1,-3)\), and the specified ordinary tacnodal configuration, with corrections \((-1,-2)\). The geometric genus calculations require independent adjoint conditions; the numbers cannot be transferred to a different singularity bearing the same informal name. The doubts on p.~268 about canonical pencils and fixed components are those of the book and its earlier Chapter IV discussion, not assertions that these questions remain unresolved today. The relevant qualifications appear in Chapter IV, Sections~\ref{enriques-iv-18}--\ref{enriques-iv-20}.

\section{Superficie canoniche di genere \texorpdfstring{$p=4$}{p=4} e genere lineare \texorpdfstring{$p^{(1)}=6,5$}{p(1)=6,5}}
\label{cp2-viii-2}
\BookPages{sec.VIII.2}{268}{Canonical surfaces of genus $p=4$ and linear genus $p^{(1)}=6,5$}

\textbf{The quintic and its alternative spatial models (pp.~268--270).}
A smooth quintic \(X\subset\mathbb P^3\) has \(K_X\sim H\), \(p_g=4\), \(q=0\), and \(K_X^2=5\). Thus it realizes \(p^{(1)}=6\). Enriques's assertion that a simple canonical surface in \(\mathbb P^3\) first occurs in degree five concerns the complete canonical map with the indicated adjoint behavior; it does not say that every numerical quintic is an embedded quintic.

The three septic models recalled from Noether are a septic with a triple conic and an additional triple point, a septic with a double sextic of genus three, and a septic with a double rational quintic together with its quadrisecant exceptional line. The first is reduced by a quadratic transformation of the first kind; the other two use cubic spatial Cremona transformations. Enriques describes the transforming systems and their residual curves. A complete proof must resolve their base schemes and verify which curves are contracted. The degrees of the systems alone do not prove that they are homaloidal.

The residual calculation in the second model can nevertheless be checked exactly. On the blow-up of the six points defining a smooth cubic surface, write \(H=3h-\sum_{i=1}^6E_i\). The displayed sextic has class
\[
A=6h-3E_1-2E_2-2E_3-2E_4-2E_5-E_6.
\]
Then \(HA=6\), \(A^2=10\), and \(K_YA=-6\), so \(p_a(A)=3\). The residual curve cut by another cubic has class
\[
B=3h-E_2-E_3-E_4-E_5-2E_6,
\]
with \(HB=3\), \(B^2=1\), \(K_YB=-3\), and \(p_a(B)=0\). These are precisely the numerical data of the residual twisted cubics used by Enriques. Their effectivity, the dimensions of the systems, and the Cremona property require the stated positions of the six points. In the third construction the quadrisecant line belongs to the base scheme of the cubic transformation; omitting it would change the transformation.

\textbf{A second class of surfaces with \(p_g=4\) and \(K^2=5\) (pp.~269--270).} According to p.~269, every surface with \(p=4\), \(p^{(1)}=6\) and an irreducible moving canonical system can be transformed into a quintic. There is a second class, found by Horikawa (1973, Theorem~1): the canonical system has one base point, and the canonical map has degree two onto a quadric. When the base point is blown up, the moving square is \(4=2\cdot2\).

The book comes close to these surfaces. It sees that the only other possibility is a double quadric, that \(|K|\) must then have a base point, and that the branch curve on the quadric has the order 12 or 14. It excludes the order 14 by a double plane whose branch curve \(C_{14}\) has an 8-fold and a 6-fold point. This is the double covering of \(\mathbb P^1\times\mathbb P^1\) with a branch curve that meets the lines of the two systems in 8 and in 6 points. Its canonical system is the inverse image of \(|\mathcal O(2,1)|\), so \(p_g=6\), as the book says, and \(K^2=8\). But this supposes that the branch curve has no further singular points. The branch curve may contain a line \(r\) that meets the rest of it in two triple points. These are two quadruple points of the whole curve. Each of them lowers \(p_g\) by one and \(K^2\) by two; and \(r\), freed from the two points, gives an exceptional curve, whose contraction raises \(K^2\) by one:
\[
(p_g,K^2)=(6,8)-2(1,2)+(0,1)=(4,5).
\]
The curves of \(|\mathcal O(2,1)|\) through the two points contain \(r\), and what remains are the plane sections of the quadric. So this is a double quadric with \(p=4\) and \(p^{(1)}=6\), and the exceptional curve comes from the base point of \(|K|\). The quadric can also be a cone.

Smooth quintics have \(55-15=40\) moduli: their equations form a \(\mathbb P^{55}\), and \(\operatorname{PGL}_4\) has dimension 15. The second class has 40 moduli too. The moduli space has two irreducible components of dimension 40, which meet in a subvariety of dimension 39, the surfaces over a quadric cone (Bauer, Catanese, and Pignatelli 2006b, Theorem~18, after Horikawa). By Horikawa's Theorem~3 every surface of the second class is still a deformation of a smooth quintic.

\textbf{The case \(p^{(1)}=5\).}
The lower possibility \(p_g=4\), \(K_X^2=4\) is realized by a double quadric. A clean check is to take \(Y=\mathbb P^1\times\mathbb P^1\), \(L=\mathcal O_Y(3,3)\), and a smooth branch divisor of bidegree \((6,6)\). Formula~\eqref{cp2-viii-double-cover} gives
\[
K_X=\pi^*\mathcal O_Y(1,1),\qquad K_X^2=4,\qquad
p_g=4,\qquad q=0.
\]
The canonical system is free and the canonical map is the degree-two map to the Segre quadric. The spatial branch curve has degree twelve. So the canonical base point that p.~270 gives for this case is not forced.

The equivalent double-plane construction has a degree-twelve branch curve with two ordinary sextuple points. Starting from \((p_g,K^2)=(10,18)\), the resolution gives \((4,2)\). The joining line is unbranched on the resolved base and its inverse image splits into two \((-1)\)-curves; their contraction gives the minimal value \(K_X^2=4\). This is an explicit instance in which the resolved double cover is not yet the minimal surface.

The sextic with two skew double lines \(a\) and \(b\) (p.~271) is another model of the same surface. The line that joins a point \(P\) of \(a\) with a point \(Q\) of \(b\) meets it in two further points, given by an equation
\[
A(P,Q)\,s^2+B(P,Q)\,st+C(P,Q)\,t^2=0,
\]
where \(A,B,C\) have the bidegrees \((4,2)\), \((3,3)\), \((2,4)\) in the coordinates of \(P\) and \(Q\). So the sextic is a double covering of \(\mathbb P^1\times\mathbb P^1\) with the branch curve \(B^2=4AC\) of bidegree \((6,6)\), and the quadrics through \(a\) and \(b\) cut out its canonical curves. The lower bound \(K^2\geq4\) for \(p_g=4\) is proved in Section~\ref{cp2-viii-11}.

\section{Superficie con \texorpdfstring{$p=4$}{p=4} e \texorpdfstring{$p^{(1)}=7$}{p(1)=7}}
\label{cp2-viii-3}
\BookPages{sec.VIII.3}{271}{Surfaces with $p=4$ and $p^{(1)}=7$}

\textbf{The simple sextic and the double cubic (pp.~271--273).}
A canonical sextic with double plane cubic has the latter plane as the fixed part of its adjoint quadrics; the residual planes give four canonical sections. With the stated ordinary singularities it has \(p_g=4\) and \(K^2=6\). The alternative sextic with six ordinary triple points has the same numbers: a smooth sextic has \((p_g,K^2)=(10,24)\), and six independent ordinary-triple-point corrections give \((4,6)\). Neither calculation by itself proves existence for arbitrarily assigned singular points.

For the double cubic, let \(Y\subset\mathbb P^3\) be a smooth cubic, \(K_Y=-H\), and branch along \(B\sim4H\). Taking \(L=2H\) gives
\[
K_X=\pi^*H,\qquad K_X^2=6,\qquad
\chi(\mathcal O_X)=5,\qquad p_g=4,\qquad q=0.
\]
The branch curve has degree twelve and is a complete intersection with a quartic. In the plane representation of the cubic this becomes a degree-twelve curve with six ordinary quadruple points; the same numbers follow from the branch corrections. The completeness assertion is supported in the source by intersecting with the conic pencils on the cubic: a different branch class would produce the unwanted genus-two pencils. A modern proof must make that divisor-class argument on the resolved cubic, rather than infer a class from its degree alone.

The pencil \(F_3^2+\lambda F_6=0\) is a flat family of sextic equations, with a double cubic at \(\lambda=0\). On the cubic, the sextic cuts degree eighteen; subtracting twice the double plane cubic leaves residual branch degree \(18-2\cdot3=12\). This gives the specialization that the book asserts, provided that not only the equations but also the normalizations of the surfaces form a family. Horikawa (1978, Theorem~7.2) shows this with a coordinate \(\theta\) of degree two. Write the sextic as \(g^2+Agh+Bh^2=0\), where \(h=0\) is the plane of the double cubic. The equations
\[
\theta^2+A\theta+B=0,\qquad t\,h\,\theta=g
\]
define the normalization of the sextic \(g^2+tAgh+t^2Bh^2=0\) for \(t\neq0\) and the double covering of the cubic \(g=0\) for \(t=0\).

The count on p.~272 concerns the \emph{class} of the dual of a general plane sextic. Its value is \(6\cdot5=30\). A doubled cubic contributes twice the class six of a smooth cubic, leaving eighteen pencils of lines through branch points; three ordinary nodes reduce the count by six, leaving twelve branch points on a plane section of the cubic. This agrees with \(B\sim4H\).

\textbf{The families (pp.~271--273).} The book finds three families: the simple sextics with the double cubics as limits, the double quadrics, and the triple quadric cones studied by Pompilj. Horikawa (1978) has classified the surfaces with \(p_g=4\), \(q=0\), \(K^2=6\) and compared his results with these pages. The three families are confirmed, and there is a fourth.

\begin{itemize}
\item The simple sextics (his type Ia) have 38 moduli, and the double cubics (Ib) are limits of them (Theorems~7.1 and~7.2).
\item The double planes with a branch curve of order ten that has two \([3,3]\) points are his type IIIa. They have
\[
(p_g,K^2)=(6,8)-2(1,1)=(4,6),
\]
and the canonical system has two base points, so its moving part has the degree four and gives a double quadric. These surfaces have 39 moduli (Theorem~9.2), as the book counts. A family with 39 moduli does not lie in the closure of a family with 38, so the conclusion of the book is right.
\item The triple quadric cones (type II) have 38 moduli, and every small deformation of such a surface is again one (Theorem~8.1).
\item The fourth family, with 38 moduli too, consists of surfaces with a pencil of curves of genus two (type IVa--1). They are also represented by double quadrics, and the book does not have them.
\end{itemize}

So the moduli space has four irreducible components. Bauer, Catanese, and Pignatelli (2006, Introduction and Theorem~0.1) prove that it has at most two connected components, by showing that certain double quadric cones (type IIIb) can be deformed into triple ones.

\textbf{The argument for the triple cones (p.~273).} To show that the triple cones are not limits of the simple sextics, the book compares plane sections: a plane sextic with three double points on a line, and a conic counted three times with 18 branch points. In a limit the three double points would come together at one point of the conic. Horikawa (1978, p.~237) has examined this argument. If two of the three branches near this point meet in two of the double points, the third branch would have to be reducible, and this is the contradiction. But the three double points can also be the points in which the three branches meet in pairs, and the book does not mention this case. Horikawa could not complete the proof along this line; his own proof uses the theory of deformations.

\section{Superficie con \texorpdfstring{$p=4$}{p=4} e \texorpdfstring{$p^{(1)}=8$}{p(1)=8}}
\label{cp2-viii-4}
\BookPages{sec.VIII.4}{273}{Surfaces with $p=4$ and $p^{(1)}=8$}

\textbf{The double curve and the first parameter count (pp.~273--275).}
For a simple canonical septic, Enriques proposes a double curve \(C_7\) of degree seven and genus four on a quadric cone, passing triply through its vertex. The construction takes a half of the indicated degree-fourteen divisor class on the cone. Divisibility must hold in the appropriate divisor class group on the resolution; even degree alone does not establish such a half-class.

In the degree-seven plane representation of the curve on the cone, the putative multiplicity pattern with a quadruple point and an infinitely near triple point is excluded because a ruling would have eight intersections with a curve of degree seven. The proposed pattern is instead a quintuple point followed by a double point. The genus and intersection calculation is consistent with the required hyperelliptic curve, provided the infinitely near conditions and their proximity relations are respected.

The count is seventeen parameters for the curves on the cone, minus seven for the automorphisms of the cone, giving ten projectively distinct curves. For a fixed \(C_7\), removing the cone from a septic leaves a quintic through \(C_7\), counted in a projective system of dimension twenty-five; one additional septic gives a system of dimension twenty-six. Thus the claimed family has dimension \(10+26=36\). At this point the source presents the residual-system dimension inductively and assumes that an appropriate septic exists outside the reducible subsystem. The sextic with five ordinary triple points and the prescribed tacnode provides a separate numerical witness:
\[
(10,24)-5(1,3)-(1,2)=(4,7).
\]
It does not by itself establish the asserted incidence statement for every \(C_7\).

\textbf{Franchetta's auxiliary rational surface.}
The construction attributed to Franchetta (1939) is usefully expressed on a blown-up plane. With the proper and infinitely near points situated as in the construction, put
\[
D=11h-5E_A-3\sum_{i=1}^9E_{B_i}-\sum_{j=1}^8E_{D_j},
\qquad
T=7h-3E_A-2\sum_{i=1}^9E_{B_i}-\sum_{j=1}^8E_{D_j}.
\]
The numerical checks are
\[
D^2=7,\quad K_YD=7,\quad p_a(D)=8,\qquad
T^2=-4,\quad K_YT=8,\quad p_a(T)=3,\quad DT=0,
\]
and
\[
D\sim2T+K_Y.
\]
Thus, if \(T\) is contracted by the map defined by \(D\), the restriction of \(D\) is self-residual in the manner required for the auxiliary septic with an isolated quadruple point. The equality of divisor classes is exact; the construction of that map still requires effectivity, freedom of the moving system, birationality, and a local description of the contracted curve.

The source gives nineteen parameters for these rational septics. For a fixed double curve and fixed quadruple point it counts six parameters; allowing the point to vary raises this to nine, and hence suggests at least ten parameters for the double curves. This is not, by itself, a proof of dominance onto the entire proposed family of \(C_7\)'s. In particular, the conclusion that every assigned curve occurs needs an incidence argument and cannot be recovered simply by adding the dimensions of source and fiber.

The general parameter count for complete nonspecial \(g^3_7\)'s on hyperelliptic curves of genus four is
\[
\dim\mathcal H_4+\dim\operatorname{Pic}^7(C)+\dim\operatorname{PGL}_4
=7+4+15=26.
\]
A triple point corresponds to a neutral triple for the series; the source describes the condition as the containment of twice the hyperelliptic \(g^1_2\), leaving a degree-three divisor. This explains the expected one-condition count, but its use for dominance still requires the appropriate incidence calculation.

\textbf{The special triple-line model and the asserted degeneration (pp.~276--277).}
A septic with a triple line \(a\) and two double conics in planes through \(a\) is an explicit special configuration. Its limiting double-curve cycle is \(3a+C_2+C'_2\); the coefficient three records the contribution of the triple line to that cycle. Removing the two planes leaves quintics through the line and the conics, in a system of dimension thirty-one; restoring the planes gives thirty-three parameters, and the cross-ratio contributes one further parameter after the configuration is allowed to vary. The resulting count is thirty-four.

Enriques seeks to put these septics in the closure of the thirty-six-dimensional family. His construction projects a degree-eight curve in \(\mathbb P^4\) from a simple point and lets it split into two quartics, each double at the same point and sharing a tangent plane. The claimed nine conditions, the resulting triple line, and the asserted codimension two are consistent with the intended picture. They do not determine a flat family of the required embedded curve schemes or prove that the projected surfaces admit compatible normalizations. The proposed component inclusion therefore requires a flat family satisfying these incidence and normalization conditions.

\textbf{One canonical base point and a fixed exceptional line (pp.~277--279).}
The second simple model is a sextic with a double conic and a tacnode whose tangent plane is prescribed. For a minimal surface with \(K^2=7\), one simple canonical base point leaves moving square six. The source constructs sextic equations from a squared quadric times a squared plane and from the plane of the conic times a quintic with the indicated biplanar singularity.

In the intermediate nonminimal model, the fixed line \(a\) occurs twice in the canonical system. Write \(a^2=-\nu\). Adjunction gives
\[
p_a(2a)=-\nu-1,\qquad (2a)^2=-4\nu.
\]
The source obtains square \(10-4\nu\) and arithmetic genus \(8-\nu\) for the impure canonical divisor. The canonical identity relating them gives \(10-4\nu=(8-\nu)-1\), hence \(\nu=1\). Thus the relative linear genus is seven, whereas the absolute one is eight. The difference is an exceptional \((-1)\)-curve, not a change in the minimal invariant. The footnote's quadratic transformation gives the corresponding septic with triple conic and an infinitely near tacnodal condition; its exceptional genus-one contribution and its \((-1)\)-curve must be tracked on the resolved model.

The count of thirty-seven quintics, then thirty-eight sextics and a three-dimensional stabilizer, gives thirty-five parameters for this construction. These are parameters of the specified canonical sextic model; they are unrelated to the forty-dimensional moduli calculation for smooth canonical quintics in Section~\ref{cp2-viii-2}.

The proposed specialization from septics to this sextic plus a plane includes an infinitely near line in the limiting double curve. A projected degree-eight curve degenerates into a degree-six genus-three curve double at a point on the cone, together with a chord and a line through that point. Its projected limit is described by three times the conic, a line, and an embedded point at the projection center. Those scheme-theoretic features are essential to the arithmetic genus. Ignoring the embedded or infinitely near part would invalidate the proposed limit. The source does not supply a flat normalization or smoothing argument.

\textbf{The multiple canonical models and the explicit limitation (pp.~279--280).}
A double cubic with branch degree fourteen is represented by a double plane with degree-twelve branch curve, five ordinary quadruple points, and one \([3,3]\) point. The numerical check is
\[
(10,18)-5(1,2)-(1,1)=(4,7).
\]
Its canonical system has one base point and moving square six. In the pencil \(F_3^2+\lambda F_6=0\), the cubic section initially has degree eighteen; removing the contribution of the double conic leaves branch degree fourteen, including the line described in the source. As before, a pencil of equations is not yet a proof that the minimal surfaces belong to the same deformation family.

The double-quadric construction has a branch curve \(r+C_{11}\), an infinitely near pair of quadruple points \(A,A_1\) on \(r\), and \([3,3]\) points \(B,D\), with \(B\) on \(r\) and its first infinitely near point off \(r\). The canonical moving conics pass through \(A,D\), with \(r\) fixed in the indicated adjoint description. The printed collinearity \(A,A_1,D\) conflicts with the configuration just specified. Replacing the printed \(D\) by \(B\) is a proposed repair of this collinearity condition. The resulting double quadric has moving square four, leaving total canonical base contribution three, and the source counts thirty-three parameters. The independence of the cluster conditions and the proposed inclusion in a larger family remain unproved in this presentation.

Pompilj's exclusion of a triple quadric is invoked under its specific hypotheses on canonical curves and their trigonal series; it is not derived here. Enriques finally acknowledges that fixed canonical components have not been fully examined. That acknowledgement prevents the preceding list from being read as an exhaustive classification of all regular surfaces with \(p_g=4\), \(K^2=7\).

\section{Superficie con \texorpdfstring{$p=4$}{p=4} e \texorpdfstring{$p^{(1)}=9$}{p(1)=9}}
\label{cp2-viii-5}
\BookPages{sec.VIII.5}{281}{Surfaces with $p = 4$ and $p^{(1)} = 9$}

\textbf{The octic construction (pp.~281--282).}
The proposed simple canonical octic has four triple points and a double curve \(C_{12}\) of degree twelve and genus ten on a cubic surface with four nodes. The divisor is obtained by halving the intersection of that cubic with an octic having multiplicity three at its four nodes. The text on p.~281 prints \(F_9\) at this step; \(F_8\) is required, since the complete intersection has degree \(3\cdot8=24=2\cdot12\). This is a misprint.

In the plane representation used by Enriques, the half-system is a system of nonics with multiplicities \(4,1\) at each of the three pairs \(P,P_1\), \(Q,Q_1\), \(R,R_1\). The six proper and infinitely near points lie on the indicated conic; these conditions must be understood on the resolved cubic. A divisor of the correct degree is insufficient: the half-class must be integral in its Picard lattice and effective.

The book counts twenty-one parameters for \(C_{12}\). A cubic with four nodes is projectively unique in the specified class, and a fixed admissible \(C_{12}\) is expected to lie doubly on a thirteen-dimensional projective system of octics: removing the cubic leaves a twelve-dimensional system of quintics, and one additional octic completes the system. The resulting thirty-four parameters agree with
\[
10p-2p^{(1)}+12=40-18+12=34.
\]
The agreement is evidence for the intended construction, not proof that every proposed half-curve occurs as the double curve of an irreducible octic. The latter is precisely the missing incidence and existence assertion.

The second Franchetta construction has plane classes
\[
D=11h-3\sum_{i=1}^{12}E_{A_i}-\sum_{j=1}^{5}E_{B_j},
\qquad
T=7h-2\sum_{i=1}^{12}E_{A_i}-\sum_{j=1}^{5}E_{B_j}.
\]
They satisfy
\[
\begin{gathered}
D^2=8,\qquad K_YD=8,\qquad p_a(D)=9,\\
T^2=-4,\qquad K_YT=8,\qquad p_a(T)=3,\\
DT=0,\qquad D\sim2T+K_Y.
\end{gathered}
\]
These identities verify the numerical mechanism of the auxiliary rational octic with a quadruple point. The claimed seventeen parameters and the assertion that a quadruple point imposes seventeen conditions do not prove that the contraction has the required analytic type or that the resulting incidence map is dominant. Enriques himself marks the comparison as probable. A modern completion would require the linear system, its contracted divisor, and the relevant deformation space, rather than only the expected counts.

\textbf{The two double-cover families (pp.~282--283).}
A double quartic whose general section has genus two has spatial branch degree twelve and is represented by a degree-fourteen plane branch curve with one ordinary sextuple point and eight ordinary quadruple points. The corrected minimal invariants are
\[
(p_g,K^2)=(15,32)-(3,8)-8(1,2)=(4,8).
\]
The canonical adjoints are plane quartics double at the sextuple point and simple at the other eight points. The source's count
\[
119-19-64-8=28
\]
subtracts the conditions for the singular points and the projective equivalences. Every irreducible component of the moduli space has at least the dimension \(10\chi(\mathcal O_X)-2K_X^2=34\) (Chapter~V, Section~\ref{cp1-v-13}). So these double quartics do not form a family of their own; they lie in the closure of a larger one. That the larger family is the one of the simple octics does not follow from the count.

The double cubic has degree-sixteen branch curve on the cubic and a plane branch curve of degree twelve, with four ordinary quadruple points and two \([3,3]\) points:
\[
(10,18)-4(1,2)-2(1,1)=(4,8).
\]
There are two canonical base points, leaving moving square six, as required for a double cubic. The number of moduli is \(90-4\cdot8-2\cdot9-8=32\). The book does not decide whether these surfaces belong to the family of the simple octics. Since \(32<34\), they too lie in the closure of a larger family; which one it is, the count does not say.

\section{Superficie con \texorpdfstring{$p=4$}{p=4} e \texorpdfstring{$p^{(1)}>9$}{p(1)>9}}
\label{cp2-viii-6}
\BookPages{sec.VIII.6}{283}{Surfaces with $p = 4$ and $p^{(1)} > 9$}

For canonical degree \(n>8\), the construction on p.~283 calls for a half of a divisor on an adjoint surface of degree \(n-5\), with the appropriate multiplicities at its nodes. The first example is \(n=9\): the adjoint is a quartic with ten nodes, and on its resolution the candidate class is
\[
\frac{9H-3\sum_{i=1}^{10}E_i}{2}.
\]
Its numerical degree is compatible with the proposed double curve, but an arbitrary nodal quartic need not carry that integral half-class. Even when it exists, its effectivity, the dimension of its complete system, and the existence of an irreducible nonic with the prescribed double curve remain separate questions.

The source asks, rather than answers, whether the needed bisection exists on the nonrational adjoint, whether it is unique, and whether its curves are actually double curves of irreducible canonical surfaces. Different lattice or incidence types could lead to different families. The count \(50-2n\) is an expected moduli count for canonical degree \(n\), not an existence theorem. Here \(n=p^{(1)}-1\) is the canonical degree. The node count is a separate number, ten in the first example \(n=9\).

\textbf{The limits on p.~284.} If the formula \(M=50-2n\) holds for the larger values of \(n\), the book says, then \(n\) is at most 25 and \(p^{(1)}\) at most 26; and it adds at once that nothing shows that these limits are reached or that they cannot be exceeded. They can be exceeded. In modern terms \(50-2n=10\chi(\mathcal O_X)-2K_X^2\) is a lower bound for the number of moduli (Chapter~V, Section~\ref{cp1-v-13}), and a negative lower bound excludes nothing. What holds is the inequality \(K_X^2\leq9\chi(\mathcal O_X)=45\), proved by Miyaoka (1977) and Yau (1977). Surfaces with \(p_g=4\) and a birational canonical map are known for every \(K_X^2\) from 5 to 28 and for \(K_X^2=45\) (Bauer, Catanese, and Pignatelli 2006b, p.~23). The last one is a covering of the plane with the group \((\mathbb Z/5)^2\); it is rigid, so it has no moduli at all, and its canonical system has a fixed part.

\textbf{The numbers \(m\) and \(s\).} The relation \(nm+s=p^{(1)}-1\) says that \(K_X^2\) is the product of the degree \(m\) of the canonical map and the degree \(n\) of its image, increased by the number \(s\) of the base points, if these are simple. The book expects that multiple canonical surfaces can bring in \(m\) or \(s\) as a new character. They do not always separate the families: for \(p=4\), \(p^{(1)}=7\) there are two families of double quadrics with \(m=2\) and \(s=2\) (Section~\ref{cp2-viii-3}).

\section{Superficie canoniche con \texorpdfstring{$p=5$}{p=5} e \texorpdfstring{$p^{(1)}=9$}{p(1)=9}}
\label{cp2-viii-7}
\BookPages{sec.VIII.7}{284}{Canonical surfaces with $p=5$ and $p^{(1)}=9$}

\textbf{The theorem (p.~285).} Let $X$ be a minimal regular surface with $p_g=5$ and $K_X^2=8$ whose canonical system is simple and has no base points. The book finds that the canonical image $F_8\subset\mathbb P^4$ is the complete intersection of a quadric and a quartic. This can be proved without the projection to $S_3$. We have $\chi(\mathcal O_X)=6$, hence
\[
h^0(2K_X)=6+8=14,\qquad h^0(4K_X)=6+6\cdot8=54.
\]
The quadratic forms on $\mathbb P^4$ have dimension 15, so there is a quadric through $F_8$. It is irreducible, because $F_8$ lies in no hyperplane, and it is the only one, because two different irreducible quadrics meet in a surface of degree 4. The quartic forms have dimension 70, so those that vanish on $F_8$ have dimension at least 16. The multiples of the equation of the quadric have dimension 15 only. Hence there is a quartic through $F_8$ that does not contain the quadric. The two meet in a surface of degree 8, and this is $F_8$ itself.

Conversely, a complete intersection of a quadric and a quartic with at most rational double points has the canonical bundle $\mathcal O(2+4-5)=\mathcal O(1)$ and the invariants $p_g=5$, $q=0$, $K^2=8$. Its canonical curves are the hyperplane sections.

\textbf{The construction in $S_3$ (pp.~284--285).} Project $F_8$ from a point $O$ that does not lie on the quadric. The plane sections of the image $F'_8$ have order 8 and genus 9, so the double curve has order $21-9=12$. A triple point of $F'_8$ would come from a line through $O$ that meets $F_8$ in three points; such a line would lie on the quadric. So there is none, which is the $t=0$ of the book. The surface of order $8-5=3$ through the double curve is a cubic $\Phi_3$, in general without singular points. The group of divisor classes of a smooth cubic surface has no torsion. Therefore the system cut out by the surfaces of order 8 has only one half, the system cut out by the quartics, and $C_{12}$ is the complete intersection of $\Phi_3$ with a quartic $F_4$. The forms of degree 8 that vanish twice along $C_{12}$ are
\[
q\,\Phi_3^2+\ell\,\Phi_3F_4+c\,F_4^2
\]
with a quadratic form $q$, a linear form $\ell$, and a constant $c$. They have $10+4+1=15$ coefficients, so through $C_{12}$ there pass $\infty^{14}$ surfaces $F'_8$, as the count of the moduli requires; the print has $\infty^4$.

\textbf{The monoid.} The quartics through $C_{12}$ are given by $y_i=x_i\Phi_3(x)$ for $i=0,\ldots,3$ and by $y_4=F_4(x)$. They map $S_3$ birationally onto the monoid
\[
F_4(y_0,\ldots,y_3)=y_4\,\Phi_3(y_0,\ldots,y_3),
\]
which has the triple point $O=(0:0:0:0:1)$ and there the tangent cone $\Phi_3=0$. The surface $F'_8$ with the coefficients $q,\ell,c$ is the image of the section of the monoid by the quadric
\[
q(y_0,\ldots,y_3)+\ell(y_0,\ldots,y_3)\,y_4+c\,y_4^2=0.
\]
The quartics through $F_8$ form a system $\infty^{15}$: one of them and the products of the quadric with all quadrics generate it. If $O$ does not lie on the quadric, then $c\neq0$, and division by the equation of the quadric removes the powers of $y_4$ above the first. So exactly one quartic of the system has a triple point at $O$. This is the last remark of the book before the theorem.

\textbf{The moduli.} The quadric has 14 parameters, the quartic has 54 after the multiples of the quadric are taken off, and the projective group has 24. This gives
\[
14+54-24=44=10\chi(\mathcal O_X)-2K_X^2 .
\]

\textbf{The sextic with a double conic.} Now let $O$ be a point of the quadric $V_3^2$. Projection from $O$ identifies the quadric blown up at $O$ with $S_3$ blown up along a conic $C$. Let $h$ and $H$ be the classes of a plane of $S_3$ and of a hyperplane section of $V_3^2$, and let $E_C$ and $E_O$ be the two exceptional divisors. Then $H=2h-E_C$ and $E_O=h-E_C$, so that
\[
6h-2E_C=4H-2E_O .
\]
The sextics with the double conic $C$ are therefore the images of the sections of $V_3^2$ by quartics that have a double point at $O$. The divisor $E_O$ is mapped onto the plane of $C$; this plane, counted twice, completes $F_6$ to a surface of order 8 that passes four times through $C$.

\textbf{The other surfaces with the same characters.} The theorem is about surfaces whose canonical system is simple and has no base points. Horikawa (1979, Section~5) has determined all minimal surfaces with $p_g=5$, $q=0$, $K^2=8$. Those of the book are his type Ia. The others are of three kinds.

\begin{itemize}
\item The canonical map can be a double covering of a surface of degree 4 in $\mathbb P^4$, an intersection of two quadrics, branched along its section by a quartic (type Ib). These surfaces are limits of the first: the equations
\[
Q_1=0,\qquad \lambda y=Q_2,\qquad y^2=G_4
\]
give the complete intersection $Q_1=0$, $Q_2^2=\lambda^2G_4$ for $\lambda\neq0$ and the double covering of $Q_1=Q_2=0$ for $\lambda=0$. They depend on $2+40=42$ parameters.
\item The canonical map can be a double covering of a cubic surface in $\mathbb P^4$, with base points or a fixed component of the canonical system. If the surface has no pencil of curves of genus two, it belongs to a family with 47 moduli (type II).
\item If it has such a pencil, it belongs to a family with 45 moduli (type III).
\end{itemize}

The moduli space has three irreducible components, of the dimensions 44, 45, and 47. The first two meet; the third is disjoint from them (Horikawa 1979, Theorem~5.1). So $p$ and $p^{(1)}$ do not determine the family of a surface here, and two of the three families have more moduli than the number $10p-2p^{(1)}+12=44$ of the book.

\section{Superficie con \texorpdfstring{$p=5$}{p=5} e \texorpdfstring{$p^{(1)}=10$}{p(1)=10}}
\label{cp2-viii-8}
\BookPages{sec.VIII.8}{286}{Surfaces with $p = 5$ and $p^{(1)} = 10$}

\textbf{A complete intersection of two cubics (pp.~286--287).}
The sextic with five ordinary triple points has \((p_g,K^2)=(5,9)\). Quadrics through its five triple points map the ambient three-dimensional space to the Segre cubic threefold; the ten joining lines are contracted to its ten nodes. The resulting canonical surface in \(\mathbb P^4\) has degree nine.

The assertion that it is the intersection of the Segre cubic with a second cubic has a short rigorous repair that does not assume projective normality. There are thirty-five ambient cubic forms, whereas
\[
h^0(X,3K_X)=\chi(\mathcal O_X)+3K_X^2=6+27=33.
\]
The kernel of restriction therefore has dimension at least two. One element is the Segre cubic, so there is an independent cubic through the image. The irreducible Segre cubic and this independent cubic have no common three-dimensional component. Their complete intersection has pure dimension two and degree nine. Since it contains the irreducible degree-nine canonical image, it is that image, with no residual component or extra generic multiplicity. This verifies the claimed complete intersection on the locus where the canonical map has the stated degree.

The Grassmannian of pencils in the thirty-five-dimensional space of cubics has dimension \(2(35-2)=66\). Subtracting \(\dim\operatorname{PGL}_5=24\) gives forty-two parameters for general \((3,3)\) complete intersections. This is a valid family calculation; it does not classify all surfaces with \(p_g=5\), \(K^2=9\).

\textbf{Projection and the even-node condition (pp.~287--288).}
A generic projection gives a nonic in \(\mathbb P^3\) with section genus ten and double curve of degree
\[
\binom{8}{2}-10=18.
\]
The six lines of the cubic threefold through the projection center give six triple points of the projected surface. Their tangent directions lie on the indicated quadric, so their projected points lie on a conic. The quartic adjoint consequently has six nodes lying on a trope conic. This special configuration carries divisor-class information that six arbitrary nodes on a quartic do not possess.

On the minimal resolution of the quartic, let \(H^2=4\) and \(E_i^2=-2\), with \(HE_i=0\). The class
\[
D_{16}=4H-\sum_{i=1}^{6}E_i
\]
has square fifty-two and arithmetic genus twenty-seven. If \(C\) is the trope conic, then \(C^2=-2\) and \(D_{16}C=2\). The resulting degree-eighteen class \(D_{18}=D_{16}+C\) has square fifty-four and genus twenty-eight. This checks the genus of the proposed half-system. Its projective dimension equals its genus when the required vanishing holds, for example for a nef and big divisor on the K3 resolution.

The more general assertion that every free linear system on a K3 surface has dimension equal to its arithmetic genus needs a positivity hypothesis. If \(F\) is an elliptic pencil and \(m>1\), then \(p_a(mF)=1\) but \(\dim|mF|=m\). Also, the matching twenty-eight-dimensional counts for six-nodal quartics with and without the trope condition do not establish that an arbitrary such quartic admits the relevant even class.

Enriques writes \(x\leq28\) for the actual dimension of admissible degree-eighteen double curves, counts five surfaces for a fixed curve and twenty-eight quartics, and subtracts nineteen parameters for the ambient and projection choices:
\[
28+x+5-(15+4)=x+14.
\]
Comparison with forty-two gives \(x=28\) only if the incidence spaces have the asserted dimensions, dominate the relevant families, and have the stated generic fibers. This calculation does not prove that every abstract member of the complete half-system is the double curve of a canonical nonic.

\textbf{The questions on p.~288.} The first question can be answered: a simple canonical system with \(p_g=5\), \(K^2=9\) has no base point, and no fixed part either. Suppose that it had. Blow up the base points, \(\sigma\colon Y\to X\), until the moving part \(M\) is free of them. Then \(\sigma^*K_X=M+D\) and \(K_Y=M+Z\) with effective divisors \(Z\geq D>0\). Here \(MD>0\): a base point of multiplicity \(m\) contributes \(m^2\), and if there is none, this holds because the canonical divisors of \(X\) are connected. Since \(K_X\) is nef, \(9\geq\sigma^*K_X\cdot M=M^2+MD\), so \(d=M^2\) is at most 8. A general member of \(|M|\) has the genus
\[
1+\frac{M(M+K_Y)}2=1+d+\frac{MZ}2\geq d+2,
\]
because \(MZ\geq MD>0\) and \(MZ\) is even. The canonical map is birational, so it takes this curve birationally onto a curve of order \(d\) in \(\mathbb P^3\) that lies in no plane. By Castelnuovo's bound the genus of such a curve is at most \(0,1,2,4,6,9\) for \(d=3,4,5,6,7,8\), and this is never more than \(d+1\). With one simple base point, the case of the question, the order is 8, the genus 10 and the bound 9. Hence there are no canonical surfaces \(F_8\) of this kind, and no \(F'_8\) with a double curve \(C_{11}\).

The second question is about the double plane whose branch curve \(C_{12}\) has four quadruple points and one \([3,3]\) point:
\[
(10,18)-4(1,2)-(1,1)=(5,9).
\]
Its canonical system has one base point and gives a double quartic. It has 41 moduli, one less than \(10\chi(\mathcal O_X)-2K_X^2=42\). So these surfaces lie in the closure of a larger family (Chapter~V, Section~\ref{cp1-v-13}). The count does not tell whether this is the family of the \(F_9\).

\textbf{The surfaces with \(p^{(1)}=11\) (p.~289).} Here the branch curve \(C_{12}\) has three quadruple points \(A_1,A_2,A_3\) and two \([3,3]\) points \(B_1,B_2\), which gives \((5,10)\). There are two canonical base points, so the moving square is 8 and the canonical surface is a double quartic. The cubics through the five points map the plane onto this quartic, a surface with elliptic plane sections in \(S_4\). The image of \(C_{12}\) has the order
\[
3\cdot12-3\cdot4-2\cdot3=18,
\]
the number in the text. The whole branch curve has the order 20: \(C_{12}\) has the odd multiplicity three at \(B_1\) and \(B_2\), so the two lines of the quartic that come from these points belong to it as well. This agrees with the genus of the canonical curves, \(2\cdot11-2=2\cdot0+20\). On p.~283, for the double cubic, the book counts the two lines in: there the image of \(C_{12}\) has the order 14 and the branch curve the order 16. The double planes have 40 moduli, and so have the simple surfaces \(F_{10}\) if the formula of the book holds for them. The equality of the two numbers excludes that one family contains the other in its closure, but both numbers have to be known for this. The simple canonical decic is numerically supported by a sextic with four ordinary triple points and the specified tacnode:
\[
(10,24)-4(1,3)-(1,2)=(5,10).
\]
Existence of that model and completeness of an exhaustive classification are different assertions.

\section{Le superficie sopra una varietà a 3 o più dimensioni}
\label{cp2-viii-9}
\BookPages{sec.VIII.9}{289}{The surfaces on a variety of 3 or more dimensions}

\textbf{What is being extended (pp.~289--291).}
Enriques distinguishes general properties that extend formally from surfaces, properties that require new proofs, and genuinely new higher-dimensional phenomena. His references to Noether, Severi (1909), Rosenblatt (1928), and B.~Segre (1936) are historical sources for that program; their complete arguments are not reproduced here. In particular, this section does not license an unrestricted extension of surface regularity, rationality, or contraction criteria to threefolds.

For a smooth threefold \(V\), choose four sufficiently general sections of a divisor \(D\) defining a generically finite map to \(\mathbb P^3\), with no unresolved base contribution. The determinant of the differential gives the Jacobian divisor
\[
J(D)\sim K_V+4D.
\]
Consequently
\[
J(D+E)\sim J(D)+4E\sim J(E)+4D,\qquad
K_V\sim J(D)-4D,\qquad D'\sim D+K_V.
\]
These identities express the modern content of the Jacobian construction. If a chosen subsystem has a base locus or the model is singular, one must resolve it and include the discrepancy and ramification corrections before applying the displayed formulas.

A smooth hypersurface \(V_n\subset\mathbb P^4\) has \(K_V\sim(n-5)H\); the adjoint of a hyperplane section is therefore cut by hypersurfaces of degree \(n-4\). For a nonnormal threefold with an ordinary double locus, the adjoint condition is a conductor condition. Enriques lists the vanishing multiplicities \(i-1\), \(i-2\), and \(i-3\) along an ordinary multiplicity-\(i\) surface, curve, and point. These are statements about the indicated ordinary local models, not a formula for all singularities of the same multiplicity. On a resolution the precise replacement uses the conductor and the discrepancies.

\textbf{Adjunction, restriction, and the three genera.}
For a smooth divisor \(S\subset V\),
\[
K_S\sim(K_V+S)|_S.
\]
The converse assertion that a relation detected on a moving \(S\) determines a divisor on \(V\) needs injectivity of the relevant restriction on divisor classes. The assertion that all sections on \(S\) arise by restriction also needs the corresponding cohomological surjectivity. The absence of visible fundamental components alone proves neither. The exact sequence
\[
0\longrightarrow\mathcal O_V(D-S)\longrightarrow
\mathcal O_V(D)\longrightarrow\mathcal O_S(D)\longrightarrow0
\]
separates these issues.

The three historical genera singled out are the geometric genus \(P_g=h^0(V,K_V)\), the geometric genus of a canonical surface section, and the linear genus of that section. The text also introduces the numerical principal and superficial genera \(P_a\) and \(p_a\), referring to Severi for their definitions. These selected numerical and geometric characters are not a complete list of the modern Hodge or birational invariants of a threefold.

The numerical example on pp.~291--292 is correct under smoothness and effectivity assumptions. If \(S\in|K_V|\), put \(y=K_V^3\), and let \(C\) be the smooth intersection of two canonical divisors, of genus \(x\). Then
\[
K_S\sim2K_V|_S,\qquad K_C\sim3K_V|_C,\qquad
2x-2=3y.
\]
Thus
\[
K_S^2=4y,\qquad p^{(1)}(S)=4y+1=2x+y-1.
\]
In particular \(y\) is even whenever this construction has the indicated smooth complete-intersection curve. The arithmetic identities do not supply the existence of such a smooth \(S\) or \(C\).

For a smooth complete intersection of degrees \(m,n\) in \(\mathbb P^4\), adjunction gives \(K_S=(m+n-5)H\). In general, a smooth complete intersection of multidegree \((n_1,\ldots,n_c)\) in \(\mathbb P^r\) has
\[
K_S\sim\left(\sum_i n_i-r-1\right)H.
\]
For a residual intersection \(F+F^x\), the source's adjoint condition is vanishing along the residual component. A rigorous formulation requires the scheme-theoretic residual, its locally Cohen--Macaulay or suitable duality hypotheses, and the corresponding linkage exact sequence. Merely subtracting degrees from an arbitrary reducible intersection does not prove the adjunction statement.

\section{Esempii di superficie canoniche iperspaziali}
\label{cp2-viii-10}
\BookPages{sec.VIII.10}{292}{Examples of canonical surfaces in hyperspace}

\textbf{The complete-intersection list (pp.~292--293).}
For a nondegenerate canonical complete intersection, \(K_X\sim H\) gives
\[
\sum_i n_i=r+2,\qquad n_i\geq2.
\]
There are \(r-2\) equations; hence \(2(r-2)\leq r+2\), or \(r\leq6\). With smoothness and completeness of the hyperplane system understood, the possibilities are
\[
\begin{array}{c|c|c|c}
\text{ambient space}&\text{multidegree}&p_g&K^2\\ \hline
\mathbb P^3&(5)&4&5\\
\mathbb P^4&(2,4)&5&8\\
\mathbb P^4&(3,3)&5&9\\
\mathbb P^5&(2,2,3)&6&12\\
\mathbb P^6&(2,2,2,2)&7&16 .
\end{array}
\]
This is a classification within the complete-intersection hypothesis. It is not a list of all canonical surfaces in these projective spaces.

\textbf{Sections of threefolds with prescribed anticanonical class (pp.~293--294).}
Let \(V\subset\mathbb P^{n+1}\) be a suitable threefold of degree \(n\) with \(K_V\sim-2H\). A cubic section \(X\in|3H|\) has \(K_X\sim H\). Assuming the stated complete hyperplane restriction,
\[
p_g=n+2,\qquad K_X^2=3n=3p_g-6,\qquad p^{(1)}=3p_g-5.
\]
The printed relation \(n=p-1\) is inconsistent with both the ambient dimension and these formulas; it must be \(n=p-2\). The source's rationality statement for the appropriate threefolds of degree greater than three does not say that a smooth cubic threefold is rational.

Similarly, for a threefold of degree \(2r-4\) in \(\mathbb P^r\) with \(K_V\sim-H\), a quadric section is canonical and, with the same completeness hypotheses,
\[
p_g=r+1,\qquad K_X^2=4p_g-12,\qquad
p^{(1)}=4p_g-11,\qquad \deg V=2p_g-6.
\]
The existence and classification of the ambient threefolds are imported results, not consequences of these intersection computations. Enriques cites work of Fano, Godeaux, Bourniat, and Maxwell from 1936--1944 for the constructions. The book cites these constructions without proving their existence and classification results.

Cones over K3 surfaces require separate treatment at the vertex. The source itself warns that the preceding formulas need modification in that setting. Adjunction on a smooth threefold cannot be applied at a cone vertex without examining the relevant dualizing sheaf and the resolution.

\section{Minimo valore del genere lineare rispetto al genere superficiale}
\label{cp2-viii-11}
\BookPages{sec.VIII.11}{294}{The least value of the linear genus in relation to the surface genus}

\textbf{Noether's inequality and the scope of the source proof (pp.~294--296).}
For a smooth minimal complex surface of general type,
\[
K_X^2\geq2p_g-4,
\qquad\text{equivalently}\qquad p^{(1)}\geq2p_g-3.
\]
Enriques proves the irreducible canonical case by applying Clifford's theorem to the characteristic series, and sketches the reduction when the moving part is reducible. The printed inequality \(p^{(1)}-1\leq2p-4\) on p.~295 has its sign reversed; the immediately preceding Clifford inequality and the subsequent argument require \(\geq\). The same page later prints \(2p+1\) where the preceding composed-pencil bound gives \(2p-1\), and changes the name of the base-point count from \(r\) to \(s\). These are misprints.

For a smooth canonical member \(C\), adjunction makes the characteristic bundle self-residual: \(2K_X|_C\sim K_C\). In the composed case the source obtains \(p^{(1)}\geq(p_g-1)(\pi-1)+1\geq2p_g-1\) under its hypothesis \(\pi\geq3\). Here is the complete regular-surface argument, including the cases not covered by that restriction. Resolve \(|K_X|\), writing
\[
\sigma^*K_X=M+Z
\]
with \(M\) free and \(Z\) effective. Suppose first that the image is a surface. For a smooth general \(C\in|M|\), the restriction sequence and \(q=0\) give \(h^0(C,\mathcal O_C(M))=p_g-1\). This series is special, since
\[
K_C-M|_C=K_{\widetilde X}|_C
\]
is effective. Clifford therefore gives \(M^2\geq2p_g-4\). Since \(M\) and \(\sigma^*K_X\) are nef,
\[
K_X^2-M^2=Z(M+\sigma^*K_X)\geq0.
\]
This proves the inequality without assuming that the original system was free or had no fixed curves.

If the canonical system is composed with a pencil, regularity makes the base of its Stein factorization rational. On \(X\), write its moving part as \(aF\), where \(a=p_g-1\) and \(F\) is a general irreducible member of the pencil. The divisor \(F\) is nef. If \(F^2=0\), then \(K_XF=2g(F)-2\), and general type forces \(g(F)\geq2\); hence
\[
K_X^2\geq aK_XF=2(p_g-1)(g(F)-1)\geq2p_g-2.
\]
If \(F^2\geq1\), nefness and the fixed-part intersections give
\[
K_X^2\geq a^2F^2\geq(p_g-1)^2\geq2p_g-4.
\]
This also treats pencils with base points. The cases \(p_g\leq1\) are immediate from \(K_X^2>0\). Thus genus-two pencils do not form an omitted exception to the theorem.

\textbf{Equality, freedom, and the double canonical image.}
Assume \(p_g\geq3\) and \(K_X^2=2p_g-4\). The pencil case above is excluded. In the surface-image argument all inequalities are equalities, so
\[
ZM=Z\sigma^*K_X=0,\qquad Z^2=0.
\]
The Hodge index theorem, since \(M^2>0\), implies that \(Z\) is numerically zero; a nonzero effective divisor cannot be numerically zero on a projective surface. Thus \(Z=0\): there are neither fixed components nor base points. This is the precise repair for the source's compressed passage from the Clifford equality to a free canonical system. Merely obtaining \(K_XZ=0\) would not suffice, because a minimal surface may contain \((-2)\)-curves.

For \(p_g\geq4\), the birational bound proved below excludes a simple canonical map on the Noether line. For \(p_g=3\), a birational canonical map to \(\mathbb P^2\) would make \(X\) rational and is likewise excluded. A nondegenerate surface in \(\mathbb P^{p_g-1}\) has degree at least \(p_g-2\); equation~\eqref{cp2-viii-moving-degree} now forces canonical degree two and image degree \(p_g-2\). The Clifford equality gives hyperelliptic general canonical curves. The \(S_{p-2}\) printed on p.~296 must therefore be \(S_{p-1}\), the canonical ambient space.

The image is a surface of minimal degree: a plane, the Veronese surface, or an appropriate rational scroll or cone. Its plane systems are respectively lines, conics, or curves of degree \(n\) with an \((n-1)\)-fold point and the specified additional simple points, including infinitely near ones. The passage to a complete list of double-plane branch models uses the classification of those rational systems and parity of the cover, not only Clifford's inequality.

Several numbers in the listed branch models have to be changed. A smooth octic branch gives \((p_g,K^2)=(3,2)\), and a smooth decic gives \((6,8)\), where the text has \(p=7\). For a degree-\(2n+6\) branch curve with one ordinary \(2n\)-fold point, the correct values are
\[
p_g=2n+1,\qquad K^2=4n-2,\qquad p^{(1)}=4n-1.
\]
The printed \(4n-2\) is the square \(K^2\), not the linear genus. Adding an ordinary sextuple point first gives \(p_g=2n-2\) and resolved \(K^2=4n-10\); the joining line lifts to two \((-1)\)-curves, whose contraction gives
\[
K_{\min}^2=4n-8,\qquad p^{(1)}=4n-7.
\]
Adding instead an ordinary quadruple point gives
\[
p_g=2n,\qquad K_{\min}^2=4n-4,\qquad p^{(1)}=4n-3.
\]
Thus the two further printed values \(4n-8\) and \(4n-4\) also omit the final \(+1\) in \(p^{(1)}\). The stated \([5,5]\) and \([3,3]\) configurations introducing canonical base points are excluded from this free equality case. All these branch calculations remain conditional on existence, the ordinary singularity type, independent adjoint conditions, and the stated contractions.

\textbf{Castelnuovo's inequality (pp.~296--298).}
If the canonical map is birational, then
\[
K_X^2\geq3p_g-7,
\qquad\text{equivalently}\qquad p^{(1)}\geq3p_g-6.
\]
The source invokes Bertini's lemma for a simple self-residual series \(g_n^r\) on a curve of genus \(\pi\). Two general divisors \(G,G'\) are chosen with \(r-1\) general points in common. The assertion that they have no further common points needs the general-position and simplicity hypotheses. Counting conditions on canonical divisors gives
\[
2n-3r+1\geq\pi-1.
\]
Since self-residuality gives \(n=\pi-1\), this yields \(\pi\geq3r\), and the characteristic series has \(r=p_g-2\), \(\pi=p^{(1)}\). The calculation is sound once those curve-theoretic hypotheses and completeness of the characteristic series are supplied.

The following repair handles fixed parts and canonical base points uniformly. Resolve the canonical system as above and take a smooth general \(C\in|M|\). Set
\[
n=M^2,\qquad r=p_g-2.
\]
The restriction series defines a birational map of \(C\) into \(\mathbb P^r\), while
\[
2g(C)-2=M(M+K_{\widetilde X})\geq2M^2
\]
because \(K_{\widetilde X}=M+Z+E\), with \(E\) effective and \(M\) nef. Thus \(g(C)\geq n+1\). Castelnuovo's genus bound for a nondegenerate birational curve of degree \(n\) in \(\mathbb P^r\) is strictly smaller than \(n+1\) when \(n\leq3r-2\). Hence \(n\geq3r-1\), and
\[
K_X^2\geq M^2\geq3p_g-7.
\]
Here \(r\geq2\); a birational series into \(\mathbb P^1\) would make \(C\) rational and contradict the genus estimate. This proves the form of the inequality actually used throughout the chapter, without assuming a free canonical embedding. The curve-theoretic input is the classical Castelnuovo bound; the surface steps are adjunction, nefness, and the restriction sequence.

\textbf{The equality examples and the scroll calculation (pp.~298--299).}
The quintic \((p_g,K^2)=(4,5)\) and the \((2,4)\) complete intersection \((5,8)\) attain equality. The second example is printed as \(F_8\), rather than \(F_6\). The third example lies on the degree-four \emph{threefold} cone over the Veronese surface in \(\mathbb P^6\): a quartic section containing a two-dimensional quadric cone leaves a residual surface of degree fourteen, with the asserted \((p_g,K^2)=(7,14)\). The degree computation is \(4\cdot4-2=14\). Enriques explicitly leaves the verification that the residual surface is canonical to the reader; its behavior at the vertex and the completeness of its canonical system require resolution.

For the general scroll construction, let \(V=\mathbb P(\mathcal E)\to\mathbb P^1\) have rank-three bundle \(\mathcal E\), tautological class \(H\), fiber-plane class \(F\), and \(\deg\mathcal E=p_g-3\). Then
\[
H^3=p_g-3,\qquad H^2F=1,\qquad
K_V\sim-3H+(p_g-5)F.
\]
For
\[
X\sim4H-(p_g-5)F,
\]
adjunction gives \(K_X\sim H|_X\), and
\[
K_X^2=H^2X=4(p_g-3)-(p_g-5)=3p_g-7.
\]
The splitting of \(\mathcal E\) matters: effectivity, smoothness, freedom, and completeness of the hyperplane system must be verified for the chosen scroll. The formula is not an existence assertion for an arbitrary rank-three bundle of that degree.

The surface that represents it in \(S_3\) (p.~299) has degree \(2p_g-3\). It has a line \(r\), which is \((2p_g-7)\)-fold (the print says \((p-4)\)-fold), and \(p_g-4\) triple lines \(t\) that meet \(r\). The adjoint surfaces of degree \(2p_g-7\) have \(r\) as a \((2p_g-8)\)-fold line and the lines \(t\) as double lines. They contain each plane \(rt\), because \((2p_g-8)+2>2p_g-7\). When the \(p_g-4\) planes are taken off, there remain surfaces of degree \(p_g-3\) that pass \(p_g-4\) times through \(r\) and once through the lines \(t\). This is the system of p.~298 that represents the hyperplane sections, as the book says. The printed ambient space \(S_{p-7}\) is \(S_{p-1}\).

\section{Limite superiore del genere lineare \texorpdfstring{$p^{(1)}$}{p(1)} rispetto al genere superficiale}
\label{cp2-viii-12}
\BookPages{sec.VIII.12}{299}{Upper bound for the linear genus $p^{(1)}$ in relation to the surface genus}

On p.~299 Enriques quotes Rosenblatt's bound
\[
p^{(1)}\leq16p_a+27
\]
from a 1912 note, without reproducing its proof. The attribution identifies the historical source of the quoted bound. The subsequent Severi--Hodge bound has the transparent modern derivation
\[
p^{(1)}\leq2p_g+8p_a+11-\rho,
\]
where \(\rho\) is the Néron--Severi rank. Indeed, Noether's formula and Hodge decomposition give
\[
c_2=12\chi(\mathcal O_X)-K_X^2,\quad
b_2=c_2-2+4q,\quad
h^{1,1}=b_2-2p_g
=2p_g+8p_a+10-K_X^2.
\]
Since \(\rho\leq h^{1,1}\), the displayed inequality follows. This is a bound on the smooth minimal surface, with \(\rho\) interpreted as the rank of numerical divisor classes; the historical number of independent continuous systems is not itself a new topological definition.

The moduli expression
\[
M=10p-2p^{(1)}+12+\omega
=10\chi(\mathcal O_X)-2K_X^2+\omega
\]
continues Chapter V, Sections~\ref{cp1-v-13} and~\ref{cp1-v-14}. Its first term is the deformation-theoretic expected dimension:
\[
\chi(T_X)=2K_X^2-10\chi(\mathcal O_X).
\]
For a minimal general-type surface \(h^0(T_X)=0\), and the local deformation space has dimension at least \(h^1(T_X)-h^2(T_X)=10\chi-2K^2\). Actual dimensions depend on obstruction equations; a single symbol \(\omega\) does not automatically encode a globally defined unobstructed excess or determine the number of components. Enriques's proposed interpretation through conditions imposed by cuspidal points on adjoints requires precisely the independence and deformation comparisons missing from several earlier counts. His statement that the geometric question remains open describes the state of his exposition, not the present state of geographical inequalities.

\section{Sistemi canonici appartenenti ad un'involuzione}
\label{cp2-viii-13}
\BookPages{sec.VIII.13}{300}{Canonical systems that belong to an involution}

\textbf{Double covers and the distinction between an obstruction and a converse (p.~300).}
If a surface is a double cover of a rational surface \(Y\), then
\[
\pi_*\omega_X=\omega_Y\oplus\omega_Y(L).
\]
Because \(h^0(Y,K_Y)=0\), all canonical sections come from the second summand, and ratios of canonical sections are invariant under the deck transformation. Thus the canonical map factors through the double cover. This proves the claim under the smooth-cover or resolved-cover hypotheses, including the correct branch corrections.

The inequality \(K^2<3p_g-7\) obstructs a birational canonical map, but the converse does not hold. A smooth double plane with branch degree \(2n\) has
\[
p_g=\frac{(n-1)(n-2)}2,\qquad K^2=2(n-3)^2,
\]
so \(K^2/p_g\) tends to four while the canonical map remains of degree two. A numerical region in which birationality is permitted is not a guarantee of birationality.

\textbf{The even twenty-node quintic (pp.~300--301).}
The proposed double quintic with twenty branch nodes must be interpreted on the resolution \(Y\) of a nodal quintic. If its exceptional curves form an even set,
\[
2L\sim\sum_{i=1}^{20}E_i,
\]
then \(L^2=-10\), \(K_YL=0\), \(K_Y^2=5\), and \(\chi(\mathcal O_Y)=5\). The double cover has \(\chi=5\) and resolved canonical square \(-10\); contracting the twenty ramification \((-1)\)-curves gives minimal \(K^2=10\). The conclusion \(p_g=4\) also requires \(q=0\). Twenty nodes alone do not provide the even divisor class or the vanishing needed for regularity. The proposed degeneration of a canonical decic to a doubled quintic is therefore an invitation to construct this particular even-node cover, not a proof that every twenty-nodal quintic supports it.

\textbf{The degree-four and degree-three canonical maps of B.~Segre.}
The sextic with two specified oscnodes is assigned \((p_g,K^2)=(4,8)\) and a canonical map of degree four to a quadric. Its local singularity corrections are imported from the cited construction, rather than proved from the word \emph{oscnodo}. An independent double-plane calculation uses a degree-eighteen branch curve with eight ordinary sextuple points:
\[
(28,72)-8(3,8)=(4,8).
\]
The canonical plane sextics double at those eight points belong to the Bertini involution, giving a canonical map of degree four to a quadric cone. For this case p.~301 has \(p^{(1)}=11\); \(K^2=8\) gives \(p^{(1)}=9\), in agreement with the first sextic. The assertion that the two constructions lie in the same family remains a question in the source.

The sextic with an oscnode and a triple point accompanied by an infinitely near double line gives \((p_g,K^2)=(4,6)\) and a triple quadric. The congruence of conics explains the three-to-one map, subject to the stated singularity calculation. This is the geometric realization of the quoted Castelnuovo observation about trigonal canonical curves.

\textbf{Pompilj's three cases (pp.~302--303).}
Under the specified irreducibility and trigonal hypotheses, the source imports Pompilj's list: a triple plane with \((p_g,K^2)=(3,3)\) and branch degree twelve; a triple quadric cone with \((4,6)\) and branch degree eighteen; and a triple rational cubic cone with \((5,9)\) and branch degree twenty-four. The classification is not proved in the book. Enriques cites the 1940--1941 papers as the historical sources for this classification.

Their displayed equations have the common form
\[
z^3+3p_{2d}z+q_{3d}=0,\qquad d=2,3,4,
\]
with discriminant
\[
-27\bigl(4p_{2d}^{\,3}+q_{3d}^{\,2}\bigr).
\]
Thus the reduced branch equation is \(4p_{2d}^{\,3}+q_{3d}^{\,2}=0\), with the appropriate cluster corrections. In the degree-eighteen case the specified multiplicities are \(p_6(O^3O_1^3)\) and \(q_9(O^5O_1^4)\); in the degree-twenty-four case they are \(p_8(O^5O_1^2O_2^2)\) and \(q_{12}(O^8O_1^4O_2^4)\). Their proximity data are part of the construction. In the third printed cubic equation on p.~303 the factor \(z\) after \(3p_8\) is missing; it is required by both the cubic equation and its displayed discriminant.

\textbf{The trigonal characteristic-series argument.}
Let a curve of genus \(g>3\) carry a \(g^1_3\) and a self-residual series. Choose a pencil of degree \(n=g-1\) in that series. If it is not composed with the trigonal pencil, Enriques proposes a plane model of degree \(m=n+3\), with an \(n\)-fold point \(A\) and a triple point \(B\). Lines through \(A\) cut the \(g^1_3\), while lines through \(B\) cut the \(g^1_n\). A pair of lines through \(B\), belonging to a canonical adjoint of degree \(m-3\), would leave a curve of degree \(m-5\) with multiplicity \(n-1=m-4\) at \(A\), an impossibility. This proves the intended contradiction once the birationality of the plane model and its adjoint interpretation are justified; they are assumptions in the compressed presentation.

The closing examples with further ordinary triple points use the already established correction \((-1,-3)\): they lower \(p_g\) to three in multiple-plane cases, or to two in pencil cases, while lowering \(K^2\) accordingly. They require independent adjoint conditions and do not classify all canonical pencils. Their role is to show that the construction survives beyond the initial \(p_g>3\) range, which motivates the pluricanonical models in the remaining sections.

\section{Superficie di genere lineare \texorpdfstring{$p^{(1)}=2$}{p(1)=2}: primo caso \texorpdfstring{$p=2$}{p=2}}
\label{cp2-viii-14}
\BookPages{sec.VIII.14}{303}{Surfaces of linear genus $p^{(1)}=2$: first case, $p=2$}

\textbf{The numerical reduction and the double cone (pp.~303--305).}
When \(K_X^2=1\), Noether's inequality gives \(p_g\leq2\). For \(p_g=2,1,0\), respectively, equation~\eqref{cp2-viii-plurigenera} gives
\[
P_2=4,3,2,\qquad P_3=6,5,4.
\]
These are dimensions of spaces of sections; the corresponding projective spaces have dimensions one smaller. This distinction will matter in Sections~\ref{cp2-viii-20} and~\ref{cp2-viii-21}.

For \(p_g=2\), the canonical system is a genus-two pencil. In the standard canonical model it has one simple base point. If \(C\) is a smooth canonical member, then
\[
2K_X|_C\sim K_C.
\]
The degree-one divisor cut by another canonical member is therefore a Weierstrass point: its double is the hyperelliptic \(g^1_2\). The bicanonical system maps doubly to a quadric cone in \(\mathbb P^3\). Its branch curve has spatial degree ten, with additional special behavior at the vertex corresponding to the canonical base point. The vertex is not an ordinary branch point of a double cover of a smooth surface. A rigorous treatment either resolves the cone or uses the canonical ring.

\begin{example}[An explicit canonical model]
\label{cp2-viii-weighted-example}
Let
\[
X=\{w^2=f_{10}(x,y,z)\}\subset\mathbb P(1,1,2,5)
\]
be a general quasismooth hypersurface, with nonzero \(z^5\) and \(w^2\) coefficients. It avoids the isolated quotient singularities of the ambient weighted projective space and is smooth in its smooth locus. Weighted adjunction and the intersection calculation give
\[
K_X\sim\mathcal O_X(1),\qquad
K_X^2=\frac{10}{1\cdot1\cdot2\cdot5}=1,\qquad
H^0(X,K_X)=\langle x,y\rangle.
\]
The hypersurface cohomology calculation gives \(q=0\); hence \(p_g=2\). The bicanonical sections are
\[
x^2,\quad xy,\quad y^2,\quad z.
\]
Their first three coordinates satisfy the quadric-cone relation, and the omitted generator \(w\) gives the double cover.

The equation \(x=y=0\) defines one point on \(X\). On the chart \(z\ne0\), the two nonzero values of \(w\) are exchanged by the residual sign action; the stabilizer at either representative is trivial. The coordinates \(x,y\) are therefore local parameters. Thus the canonical pencil has exactly one simple base point. This calculation verifies both the claimed base point and its multiplicity, rather than inferring them only from \(K_X^2=1\).
\end{example}

The plane branch curve of degree ten with a \([5,5]\) point is a birational description of this geometry. Its parity resolution is not obtained by subtracting two independent ordinary quintuple-point corrections. The source's fixed-component argument says that a moving genus-two pencil and its adjoint lead back to the same canonical model. On a smooth resolution, any fixed components and \(K_X\)-trivial curves must be tracked; nefness alone does not make all such curves disappear. Bombieri (1973, Main Theorem, p.~173) gives the modern exceptional-case statement used below. The \(p=1\) at the end of the discussion on p.~305 is a printed slip for \(p=2\).

\section{Superficie con \texorpdfstring{$p^{(1)}=2$}{p(1)=2} e \texorpdfstring{$p=1$}{p=1} (\texorpdfstring{$P=3$}{P=3}, \texorpdfstring{$P_3=5$}{P3=5})}
\label{cp2-viii-15}
\BookPages{sec.VIII.15}{305}{Surfaces with $p^{(1)}=2$ and $p=1$ ($P=3$, $P_3=5$)}

\textbf{The restriction argument and the projected sextic (pp.~305--307).}
Here \(K_X^2=1\), \(p_g=1\), \(P_2=3\), and \(P_3=5\). The unique canonical divisor has arithmetic genus two; Enriques first assumes it irreducible. A smooth member \(C\in|2K_X|\) has square four and genus four. Its complete characteristic series has projective dimension one, since regularity and restriction give
\[
h^0(C,\mathcal O_C(C))=h^0(X,2K_X)-1=2.
\]
The source uses this completeness to exclude the proposed hyperelliptic composite system. The restriction of \(|3K_X|\) to \(C\) is its complete canonical system: the restriction sequence has kernel \(H^0(K_X)\) and vanishing obstruction \(H^1(K_X)=0\). To deduce birationality on \(X\), one must also separate different bicanonical members and control fixed and base parts. Nonhyperellipticity of one smooth curve is not alone a global separation theorem. The true pluricanonical conclusion is covered by Bombieri's analysis.

When the indicated tricanonical map is free and birational, its image has degree nine in \(\mathbb P^4\), with section genus seven. The canonical curve maps to a triple line. Projection from a point of that line has degree \(9-3=6\), and the resulting sextic has three exceptional lines and three coplanar cuspidal double lines through the image point \(O\). A general plane section has genus seven, while a plane through \(O\) cuts a genus-four curve after normalization. The source excludes a single triple line because it would give the unwanted elliptic pencil.

The singularity in a plane through \(O\) is described on p.~306 as two branches with fifth-order contact, followed by the expression \emph{contatto sestipunto}. A modern analytic local equation has not been established from that phrase alone.

The adjoint quadric is the plane of the three double lines counted twice. The source counts a projective seven-dimensional system of adjoint cubics, with fourth-order contact along the two local branches, and concludes \(p_g=p_a=1\). To justify regularity, the cubic adjoints must cut the complete adjoint series on a section; this is a conductor and restriction statement, not a consequence of the number of equations written down. Once it is established, \(P_2=3=\chi+K^2=2+K^2\) indeed gives \(K^2=1\). The projected degree check \(6=9K^2-3\) agrees.

The constructive pencil begins with two cubic surfaces \(F_3,F'_3\) containing the three concurrent coplanar lines. The four-parameter contact system of second cubics has the stated contact at \(O\), is tangent along the three lines, and cuts an additional plane cubic on the first cubic. Their union is a sextic. It is combined with the sextic formed by three times the plane of the lines and a cubic cone with vertex \(O\). This is an actual construction sketch, but the preservation of the local singularity, the transition from tacnodal to cuspidal double lines, and the completeness of the adjoints still need local verification. In equations, the union \(F_3+F'_3\) is represented by the product of the two cubic forms, not by their polynomial sum.

\textbf{The fixed-part calculation (pp.~307--308).}
Write \(|2K_X|=Z+|M|\), with \(M^2=n\) and \(p_a(M)=\pi\). The displayed identities become
\[
K_XM=2\pi-2-n\leq2,\qquad
MZ=4\pi-4-3n.
\]
The inequality \(MZ\geq2\) for nonzero \(Z\) uses two-connectedness, stronger than connectedness, from the earlier canonical-divisor theory. Together with the separate premise \(n>1\), these give
\[
(MZ)+n=2K_XM\leq4,\qquad n=2,\qquad \pi\leq3.
\]
This numerical step is valid under those hypotheses. The final exclusion, by representing the surface as a double plane branched in an octic with two elementary singularities and obtaining \(K^2=0\), requires the omitted analysis of the exact branch clusters and subsequent contractions. The inequalities alone are not an exhaustive double-plane classification. So the proof on these pages gives less than the complete classification that the book announces.

\section{Superficie con \texorpdfstring{$p^{(1)}=2$}{p(1)=2} e \texorpdfstring{$p=0$}{p=0} (\texorpdfstring{$P=2$}{P=2}, \texorpdfstring{$P_3=4$}{P3=4})}
\label{cp2-viii-16}
\BookPages{sec.VIII.16}{308}{Surfaces with $p^{(1)} = 2$ and $p = 0$ ($P = 2,\ P_3 = 4$)}

\textbf{The tricanonical image of the surfaces with \(K^2=1\), \(p_g=0\) (pp.~308--311).}
A regular surface with \(K^2=1\), \(p_g=0\) is a numerical Godeaux surface. Equation~\eqref{cp2-viii-plurigenera} gives \(P_2=2\), \(P_3=4\). If its tricanonical system is free and birational, its image in \(\mathbb P^3\) has degree nine, section genus seven, and ordinary double-curve degree
\[
\binom{8}{2}-7=21.
\]
The absence of quintic adjoints expresses \(p_g=0\), and the biadjoints of degree ten cut out a pencil of bicanonical sextics of genus four after the double curve is removed. These biadjoints form a vector space of dimension six: four dimensions come from the products of \(F_9\) with the planes and two from the bicanonical pencil. The \(\infty^4\) printed on p.~308 is one too small. These are conditional model calculations; they depend on the normalization, conductor, and completeness of the biadjoint restriction.

The system \(|3K_X|\) can have base points, which the text excludes. That the tricanonical map is birational is true, as proved by Miyaoka (1976). Catanese (1981, Section V, Proposition~9, Proposition~11, Corollary~12, and Theorem~3, pp.~260--264) gives an accessible account of both statements. The base points are simple, are not infinitely near, and are governed by torsion classes \(t\ne-t\). Their number is half the number of such classes. For cyclic torsion of orders one or two there are none; for orders three or four there is one; for order five there are two. The resulting tricanonical image degrees are nine, eight, and seven, respectively.

The step of the restriction argument that does not go through is a change of quantifier. A \emph{general} bicanonical member may be smooth and irreducible, while the \emph{special} member through a tricanonical base point is reducible. In Catanese's description it is \(D_t+D_{-t}\), and the base point is their transverse intersection. The restriction argument needs a smooth curve of genus four and does not apply to that special member. The remark in the text that a similar analysis excludes base points does not supply this step. In the preceding argument on the fixed components, the printed \((K_2-|\theta|)'\) stands for \(|K_2-\theta|'\). The following calculation gives an example that satisfies the stated hypothesis of irreducibility.

\begin{example}[An explicit septic tricanonical image]
\label{cp2-viii-godeaux-example}
Let
\[
Y=\{x_1^5+x_2^5+x_3^5+x_4^5=0\}\subset\mathbb P^3,
\]
and let \(G=\mu_5\) act with weights \(1,2,3,4\). Every nonidentity element has distinct eigenvalues, so its projective fixed points are the four coordinate points. None belongs to \(Y\). Thus \(X=Y/G\) is smooth and \(Y\to X\) is étale. Since \(K_Y^2=5\), one has \(K_X^2=1\). The canonical linearization has determinant weight \(1+2+3+4=10\equiv0\pmod5\), so the four canonical sections have the four nontrivial characters and \(p_g(X)=0\). Also \(q(X)=0\), because \(q(Y)=0\); equivalently, étale multiplicativity gives \(\chi(X)=\chi(Y)/5=1\).

The invariant quadrics are exactly
\[
x_1x_4,\qquad x_2x_3.
\]
A general nonzero linear combination defines a smooth quadric. Its intersection with \(Y\) is smooth by Bertini away from the base locus. At a base point, the differential of the quadric has a nonzero component transverse to the coordinate line containing that point, while the differential of the Fermat equation has its nonzero components along that line; hence the intersection is also smooth there. On the quadric the curve has class \((5,5)\), so it is ample and connected. A smooth connected curve is irreducible. Its étale quotient is therefore a smooth irreducible general bicanonical member on \(X\).

The invariant cubic sections are exactly
\[
s_0=x_1^2x_3,\quad s_1=x_1x_2^2,\quad
s_2=x_2x_4^2,\quad s_3=x_3^2x_4.
\]
Their common zero set on \(Y\) is the intersection with the two coordinate lines \(\langle x_1,x_4\rangle\) and \(\langle x_2,x_3\rangle\). Each line meets \(Y\) in five points forming one free \(G\)-orbit. Hence \(|3K_X|\) has two base points. On the first line, two displayed sections have independent linear terms in \(x_2,x_3\); on the second, they have independent linear terms in \(x_1,x_4\). Both base points are simple.

Birationality can also be checked directly. On \(x_1=1\), write \(u=x_2\), \(v=x_3\), \(w=x_4\). The image ratios satisfy
\[
r=\frac{u^2}{v},\qquad s=\frac{uw^2}{v},\qquad t=vw,
\]
and conversely
\[
u^5=\frac{t^2r^3}{s},\qquad
v=\frac{u^2}{r},\qquad w=\frac{tr}{u^2}.
\]
The five choices of \(u\) form exactly one \(G\)-orbit. The induced map is therefore generically one-to-one on \(X\). After blowing up the two simple base points its moving square is \(9-2=7\), so its tricanonical image is a septic. This example is not a construction attributed to Enriques.
\end{example}

\textbf{The Campedelli example: its numbers, its history, and a later construction.}
The double plane invoked on p.~308 has branch degree ten, one ordinary quadruple point, and five \([3,3]\) points. The intended invariant calculation is
\[
(6,8)-(1,2)-5(1,1)=(0,1).
\]
The canonical forms are represented by conics through the six proper singular points, so \(p_g=0\) requires that those points not lie on a conic. It also requires the specified singularities and absence of additional ones. The bicanonical plane quartics are double at the quadruple point and pass through the five pairs of infinitely near triple points. Controlling that system and further exceptional curves is necessary to obtain the asserted minimal model. Werner (1994, Section~2, Proposition~1) makes these hypotheses explicit, including that the appropriate quartic system is exactly a pencil.

The existence does not follow from Campedelli's original construction. Bombieri (1973, Section~13, p.~218) says that the analogous construction with \(K^2=1\), \(p_g=0\) is not correct. Dolgachev's account identifies the obstruction in the proposed three-conic-plus-quartic branch configuration: it would yield two independent order-two torsion classes, impossible for a numerical Godeaux surface. Catanese (1981, p.~263) confirms the exclusion of \((\mathbb Z/2\mathbb Z)^2\), citing Reid's lemma and Dolgachev's lectures. Enriques does not reproduce Campedelli's particular configuration, so the correction concerns the historical existence argument, rather than a proof that the numerical branch type is impossible.

Werner (1994, Sections~2--4) supplies a valid later octic-plus-conic construction with the required branch and adjoint conditions and free tricanonical system. Together with Miyaoka's birationality theorem it gives a tricanonical nonic: \(P_3=4\) and \((3K)^2=9\). Thus such nonics do exist. It does not follow that every surface with these invariants is such a nonic. The book's four-parameter count
\[
65-8-5\cdot9-8=4
\]
still requires independence of the conditions and a valid quotient count, and lies below the deformation baseline eight; Werner's construction does not establish that count. The \(F_6\) printed in the comparison on p.~308 is a slip for the nonic \(F_9\) being discussed. Modern terminology reserves \emph{numerical Campedelli surface} for \(K^2=2\), \(p_g=q=0\), not this \(K^2=1\) case.

\textbf{The conditional exclusion of a triple cubic (pp.~309--311).}
If \(|3K_X|\) is assumed to be free, a nonbirational tricanonical map has degree three onto a cubic, since its moving square would be nine and the nondegenerate image has degree at least three. A general tricanonical curve has genus seven and maps triply to an elliptic cubic; Hurwitz gives total ramification degree twelve. Calling it the degree of a reduced branch curve requires the corresponding simple-branch hypothesis.

For a smooth cubic target, the source chooses complementary twisted-cubic systems \(C_3,L_3\) with \(C_3+L_3\sim2H\). Their pullbacks have self-intersection three. The argument that both have genus four uses the total branch intersection twenty-four and excludes a lower genus: genus below three would force vanishing plurigenera, while genus three would force a hyperelliptic pencil incompatible with a free trigonal pencil. Those assertions need the completeness and fixed-part hypotheses of the earlier adjoint theory.

The characteristic \(g^1_3\) on the genus-four pullback curves is then asserted to be self-residual. Otherwise the projected adjoint curve has genus seven and adjunction gives
\[
7=4+p^{(1)}+3-1,
\]
forcing \(p^{(1)}=1\), contrary to \(p^{(1)}=2\). The printed reference to the genus of \(C\) at this point must be to the adjoint \(C'\). The calculation is valid once the proposed high-degree spatial model and the genus-seven projected adjoint have been established.

Next, the complete \(|2C|\) is assigned projective dimension six while the minimal system of products has dimension five. The inference that exactly one bicanonical member belongs to that subsystem, and also to the complementary subsystem \(|2L|\), requires a cohomological intersection argument; the difference of dimensions alone does not prove that particular uniqueness statement. In the plane representation, one subsystem is represented by conics and the other by decics quadruple at six points not on a conic. The claimed impossible common conic is a further incidence and cluster assertion, not a consequence of the total degrees alone.

For a singular cubic target, the plane sections through a double point are again assigned genus-four pullbacks. The argument uses their intersection with bicanonical curves to produce a fundamental curve \(\theta\), and then identifies the residual tricanonical system with the curves in question. It obtains the genus \(7-1=6\), instead of four. This step needs a resolution of the target, its branch, and the adjoint restriction across \(\theta\); those data are not supplied for every possible singular double point. So the exclusion of a cubic does not supply the missing argument on the base points. Miyaoka's theorem supplies the true birationality conclusion independently. The final word \emph{bicanoniche} on p.~311 is a printed slip for \emph{tricanoniche}.

\section{Superficie di genere lineare \texorpdfstring{$p^{(1)}=3$}{p(1)=3}: primo caso \texorpdfstring{$p=3$}{p=3}}
\label{cp2-viii-17}
\BookPages{sec.VIII.17}{311}{Surfaces of linear genus $p^{(1)} = 3$: first case, $p = 3$}

Noether's inequality gives \(p_g\leq3\) when \(K^2=2\), leading to the four cases \(p_g=3,2,1,0\) on pp.~311--324. The historical classification for the positive-genus cases is attributed to Enriques's note of May 1897, with the simple \(p_g=2\) model of the next section added here.

For \(p_g=3\), a smooth double plane branched in an octic has
\[
K_X=\pi^*\mathcal O_{\mathbb P^2}(1),\qquad
K_X^2=2,\qquad p_g=3,\qquad q=0,\qquad P_2=6.
\]
Its general canonical curve has genus three. The free canonical system and double-plane map also follow from the Noether-equality argument in Section~\ref{cp2-viii-11}.

The source's direct fixed-part calculation is more conclusive than an isolated reading of \(K_XZ=0\) suggests. Write \(K_X=M+Z\), \(M^2=n\), \(p_a(M)=\pi\). Nefness and adjunction give
\[
K_XM=2\pi-2-n,\qquad MZ=2\pi-2-2n\geq0,\qquad K_XZ\geq0.
\]
For the net under discussion \(n\geq2\). The displayed inequalities force
\[
n=2,\quad \pi=3,\quad K_XM=2,\quad MZ=0,\quad K_XZ=0.
\]
Since \(K_X^2=M^2=2\), they also give \(Z^2=0\). The Hodge index theorem applied to \(M\) now implies \(Z\equiv0\), and effectivity gives \(Z=0\). Moreover, after resolving any base points the nonrational surface must still map with degree at least two onto \(\mathbb P^2\); the moving square is at least two and already \(M^2=2\), so there is no base contribution. This completes the freedom argument. This excludes the fixed divisor, without excluding other \(K_X\)-trivial curves on the surface.

\section{Superficie con \texorpdfstring{$p^{(1)}=3$}{p(1)=3} e \texorpdfstring{$p=2$}{p=2} (\texorpdfstring{$P=5$}{P=5})}
\label{cp2-viii-18}
\BookPages{sec.VIII.18}{312}{Surfaces with $p^{(1)} = 3$ and $p = 2$ ($P = 5$)}

\textbf{The canonical ring.} What this section says about the two types of surfaces can be read off from the canonical ring.

\begin{theorem}\label{cp2-viii-18-ring}
The canonical models of the regular surfaces with $p_g=2$ and $K^2=2$ are the complete intersections
\begin{equation}\label{cp2-viii-18-eq}
g(x_0,x_1,y_1,y_2)+\ell(x_0,x_1)\,z=0,\qquad z^2=c(x_0,x_1,y_1,y_2)
\end{equation}
in the weighted projective space $\mathbb P(1,1,2,2,3)$ that have at most rational double points. The coordinates $x_i,y_i,z$ have the degrees $1,2,3$; the forms $g$, $\ell$, $c$ have the degrees $4,1,6$, and $\ell$ may be zero.
\end{theorem}

\begin{proof}
Let $S$ be the minimal model and $X$ the canonical model of such a surface. Write $|K_S|=|M|+Z$ with a fixed part $Z$. Then $0<K_SM\leq2$. If $K_SM=1$, then $M^2$ is odd and $0\leq M^2\leq1$, so $M^2=1$, and $K_S^2M^2=2>(K_SM)^2$ contradicts the Hodge index theorem. So $K_SM=2$ and $K_SZ=0$: the fixed part consists of $(-2)$-curves, which are contracted on $X$. The general member of the pencil $|M|$ is irreducible, since otherwise $M$ would be a multiple of a pencil and $p_g$ would be greater than two. Hence a general canonical curve $C$ of $X$ is reduced and irreducible, of arithmetic genus three, and $\theta=\mathcal O_C(K_X)$ satisfies $2\theta=K_C$.

Let $x_0$ and $x_1$ be sections of $K_X$ that span the pencil, $x_0$ the equation of $C$, and let $D$ be the divisor of $x_1$ on $C$, a scheme of length two. All groups $H^1(X,nK_X)$ vanish. So the canonical ring $R$ satisfies $R/(x_0)=\bigoplus_nH^0(C,n\theta)$, and $R/(x_0,x_1)$ is its image in $\bigoplus_nH^0(D,n\theta|_D)$. The dimensions of $H^0(C,n\theta)$ are $1,1,3,4,6,8,\ldots$, so those of $R/(x_0,x_1)$ are $1,0,2,1,2,2,2,\ldots$. In degree two the image is all of $H^0(D,2\theta|_D)$; let $y_1,y_2$ be a basis. In degree three it is a line, the kernel of the trace
\[
H^0(D,3\theta|_D)=H^0(D,\omega_D)\longrightarrow H^1(C,\omega_C)=\mathbb C .
\]
The trace vanishes on no nonzero submodule of $\omega_D$. Therefore a generator $z$ of the line generates $\omega_D$ as a module; it vanishes nowhere on $D$. It follows that $y_1,y_2,z$ generate $R/(x_0,x_1)$, with one relation $q(y_1,y_2)=0$ in degree four and one relation in degree six that expresses $z^2$ by $y_1,y_2$. Since $x_0,x_1$ is a regular sequence in $R$, generators and relations can be lifted. In degree four, $z$ occurs only with a factor of degree one in $x_0,x_1$; in degree six the terms linear in $z$ are removed by completing the square. This gives (\ref{cp2-viii-18-eq}).

Conversely, a complete intersection of the degrees 4 and 6 has the canonical sheaf $\mathcal O(4+6-9)=\mathcal O(1)$, and $K^2=24/12=2$, $p_g=2$, $q=0$. A general one is smooth.
\end{proof}

The bicanonical map is given by $x_0^2,x_0x_1,x_1^2,y_1,y_2$. It has no base points, and it takes $X$ into the cone
\[
Q:\quad uw=v^2\qquad(u=x_0^2,\ v=x_0x_1,\ w=x_1^2)
\]
in $\mathbb P^4$, the cone with the axis $a$ of the book. The planes of $Q$ cut out the canonical curves.

\textbf{The simple type (pp.~312--313).} If $\ell\neq0$, the first equation determines $z$ by the other coordinates. So the bicanonical map is birational, and its image is the intersection of $Q$ with the quartic
\begin{equation}\label{cp2-viii-18-octic}
g^2=\ell^2c ,
\end{equation}
as Horikawa (1979, Theorem~1.1) also found. This is the $F_8$ of the book. It is double along the conic $g=\ell=0$, which lies in the plane $\ell=0$ of $Q$; the double conic lowers the genus of the hyperplane sections from nine to seven. The canonical curves are plane quartics that touch the axis $a$ in the same two points. Projection from a point of $Q$ gives the surface $F'_8$ of p.~313. The pencil that the book writes down there, a quartic counted twice combined with the planes $\omega$, $\gamma$ and a quadric, is equation (\ref{cp2-viii-18-octic}) with a special form $c$.

\textbf{Two special models of the simple type (pp.~313--314).}
A degree-twelve plane branch curve with eight ordinary quadruple points gives
\[
(p_g,K^2)=(10,18)-8(1,2)=(2,2).
\]
The canonical pencil is represented by cubics through the eight points. The full bicanonical system has five sections. The invariant subsystem represented by plane sextics double at the eight points has only four sections and is not complete. The double-cover splitting supplies the additional section; equivalently, the full system contains the degree-twelve contact curves described in the text, while the four-section subsystem is composed with a map of degree four. Thus projection of the full octic from an external point can have a quadruple quadric-cone image without making the complete bicanonical map degree four.

For the K3 construction on p.~314, let \(Y\) be the resolution of a quartic with a trope conic and six nodes on it. Require
\[
2L\sim H+\sum_{i=1}^6E_i.
\]
Then \(L^2=-2\), and a double cover has
\[
\chi=3,\qquad K_{\mathrm{resolved}}^2=-4.
\]
The six ramification exceptional curves are \((-1)\)-curves, whose contraction gives \(K_{\min}^2=2\). The trope makes \(L\) effective with \(h^0(L)=1\), yielding \(p_g=2\), \(q=0\). Integrality of \(L\) and this section count are real hypotheses; six arbitrary nodes do not supply them.

The source writes the cover by adjoining \(\sqrt{\alpha\beta}\), with \(\alpha\) the trope plane and \(\beta\) the plane of the branch quartic. The conic is an apparent critical curve, while the six exceptional node curves carry the additional odd branch contribution. The involution pairs the general canonical members and fixes two: one above the branch quartic, and a hyperelliptic one above the conic, with its two intersections with the quartic and the six nodes giving eight branch points. These details explain why the cover lies in the simple bicanonical case even though it admits a second degree-two projection.

\textbf{The second type and its double planes (pp.~314--315).} If $\ell=0$, the bicanonical map has degree two. Its image is the surface $F_4$ with the equation $g=0$ in $Q$, an intersection of two quadrics, and $z=\pm\sqrt c$ shows that the branch curve $C_{12}$ is cut out by a cubic. The axis $a$ meets $F_4$ in two points, given by $q(y_1,y_2)=0$. They are the two double points of $F_4$ and the base points of the canonical pencil, whose curves are double coverings of conics with $6+2=8$ branch points.

The double plane with a branch curve $C_{10}$ that has two quadruple points and two points $[3,3]$ has the right characters,
\[
(6,8)-2(1,2)-2(1,1)=(2,2).
\]
So has the one in the second note on p.~314, with a line $r$ and a curve $C_9$ that has three triple points on $r$ and two infinitely near triple points elsewhere:
\[
(6,8)-3(1,2)-(1,1)+(0,1)=(2,2),
\]
where the last term comes from $r$, which gives an exceptional curve. The note offers the second form as another way of writing the first. But they are not equivalent. The form of the note depends on
\[
54-13-9-8=24
\]
projective invariants and represents the general surface of this type. The first form has only $65-2\cdot8-2\cdot9-8=23$. In it the line through the two quadruple points meets the branch curve in two more points, so on the surface it gives a rational curve with the self-intersection $-2$. The general surface of the type has no such curve. The double planes with a $C_{10}$ belong to the case in which the curve $C_{12}$ on $F_4$ has a double point.

\textbf{One family, not two (p.~315).} The book closes with the statement that there are two distinct families of surfaces with $p=2$ and $p^{(1)}=3$. There is only one. The pairs of equations (\ref{cp2-viii-18-eq}) form an irreducible set, and those that define a surface with at most rational double points form an open part of it. The surfaces with $\ell=0$ lie in the closure of the others: replace $\ell$ by $t\ell$ and let $t$ tend to zero. In $\mathbb P^4$ the octics $g^2=t^2\ell^2c$ then tend to the quartic $g=0$ counted twice.

The number of moduli is 26. The two equations have $16-1$ and $39-5-1$ parameters, 48 in all: a factor of each equation does not count, and multiples of the first can be added to the second. The automorphisms of $\mathbb P(1,1,2,2,3)$ form a group of dimension $4+10+9-1=22$. The difference is
\[
48-22=26=10\chi(\mathcal O_X)-2K_X^2 .
\]
For $\ell=0$ there remain 24. Horikawa (1979, Theorem~1.5) has proved the same in another way: one deformation type, 26 moduli, and the surfaces of the second type as limits of those of the first.

The book gives two reasons for its statement. The first is that both kinds have $24=9p-2p^{(1)}+12$ moduli. This is right for the double quartics. For the simple surfaces the formula $10p-2p^{(1)}+12$, which the book uses elsewhere in this chapter (pp.~282, 285, and~317), gives the right number, 26. The second reason compares two projections. The octic is projected from a point of the cone $Q$, and its limit is a quartic with two infinitely near double lines, while ``usually'' the projection of the Segre surface $F_4$ has an irreducible double conic. But $F_4$ itself lies on $Q$, because the planes of its canonical conics form this cone. From a point of $Q$ it is projected into a quartic with two infinitely near double lines, from any other general point into a quartic with an irreducible double conic. The two quartics are projections of the same surface from different centers.

\textbf{The fixed part of the canonical system (pp.~315--316).} Let $K_X$ stand here for the canonical class of the minimal model, and write $K_X=M+Z$ as above, with $M^2=n$ and $p_a(M)=\pi$. The inequalities of the book leave the cases
\[
(\pi,n)=(2,0),\quad(2,1),\quad(3,2).
\]
The second is excluded by the Hodge index theorem, as shown in the proof above; the numbers 4 and 7 that the book gives for the genus and the degree of the adjoint system in this case should both be 5. In the third case $MZ=0$ and $Z^2=0$, so the same theorem gives $Z=0$.

The first case, which the book rules out ``at once'', does occur. It is the case in which $\ell=0$ and $q(y_1,y_2)$ is a square, so that the two base points of the canonical pencil have come together. Take
\[
g=y_1^2+y_1a(x_0,x_1)+y_2b(x_0,x_1)+d(x_0,x_1)
\]
with a quadratic form $b$ of rank two and general $a$, $d$, $c$. The canonical model then has one double point, over $(0:0:0:1)$. On the minimal model it becomes a rational curve $Z$ with $Z^2=-2$ and $K_XZ=0$, and
\[
M^2=(K_X-Z)^2=0,\qquad K_XM=2,\qquad MZ=2 .
\]
So $|M|$ is a pencil of curves of genus two without base points, and $Z$ is the fixed part of $|K_X|$. These surfaces have 23 moduli. They are Horikawa's type III (1979, Theorem~1.3). In the double plane with a $C_{10}$ they arise when a quadruple point and the two points $[3,3]$ lie on a line, which then gives the curve $Z$.

The argument of the book is that the adjoint system $|k'|=|K_X+M|$, of dimension three and degree six, would represent the surface as a double cubic ruled surface, which is not normal in $S_3$. The dimension and the degree are right. But $|k'|=|2K_X-Z|$ has two base points, which lie on $Z$. It is given by $x_0^2,x_0x_1,x_1^2,y_1$ and represents the surface as a double quadric cone, and the cone is normal.

\section{Superficie con \texorpdfstring{$p^{(1)}=3$}{p(1)=3} e \texorpdfstring{$p=1$}{p=1} (\texorpdfstring{$P=4$}{P=4})}
\label{cp2-viii-19}
\BookPages{sec.VIII.19}{316}{Surfaces with $p^{(1)} = 3$ and $p = 1$ ($P = 4$)}

\textbf{The birational octic and its contact surfaces (pp.~316--318).}
For \(p_g=1\), \(q=0\), \(K^2=2\), the bicanonical system has four sections. In the birational case its free map has degree-eight image in \(\mathbb P^3\), section genus seven, and ordinary double-curve degree
\[
\binom{7}{2}-7=14.
\]
The source identifies a degree-seven biadjoint \(\Phi_7\) and a quartic adjoint \(\Phi_4\), with the latter cutting the unique canonical curve of degree \(4\cdot8-2\cdot14=4\) away from the double curve. Its equation is of the form
\[
F_8=\Phi_4^2+\alpha\Phi_7.
\]
The degree-fourteen curve is described as the double curve of the rational degree-seven surface \(\Phi_7\), whose general hyperplane section is elliptic. This imports the earlier theory of rational surfaces with elliptic sections and its adjoint completeness hypotheses.

The phrase that \(C_{14}\) is the complete intersection of \(F_8\) and \(\Phi_7\) must be interpreted with its multiplicity. Their intersection has degree \(8\cdot7=56\), so the cycle is \(4C_{14}\), rather than a reduced complete intersection of degree fourteen. The book's own division by four records this fact. Scheme structure along the double curve remains relevant to the normalization and the canonical ring.

The source counts twelve invariants for \(C_{14}\) or \(\Phi_7\) and four parameters for octics with that curve, obtaining sixteen. This agrees with the dimension of the component constructed rigorously later, but the old parameter count alone does not prove completeness, smoothness, or irreducibility of a moduli component.

\textbf{Bicanonical maps of degree four.} According to the book, every multiple bicanonical image in this case is a double quartic, also when the unique canonical curve is assumed irreducible. There are further cases. Catanese and Debarre (1989, pp.~1--3) point this out and list five cases, all of which occur:
\[
\begin{array}{c|c}
\text{degree of the bicanonical map}&\text{image}\\ \hline
4&\text{quadric cone}\\
4&\text{smooth quadric}\\
2&\text{rational quartic}\\
2&\text{K3 quartic}\\
1&\text{octic}.
\end{array}
\]
The torsion-\(\mathbb Z/2\mathbb Z\) case forms an irreducible rational sixteen-dimensional family and has degree-four cone image. The smooth-quadric degree-four locus is an eleven-dimensional unirational family of simply connected surfaces. It is therefore not enough to append a reducible-canonical-divisor qualification to Enriques's list.

\begin{example}[A degree-four bicanonical map with irreducible canonical curve]
\label{cp2-viii-bidouble-example}
On \(Y=\mathbb P^1\times\mathbb P^1\), choose smooth transverse divisors, with no triple intersection, of types
\[
D_1=(1,1),\qquad D_2=(3,1),\qquad D_3=(1,3).
\]
Form the smooth bidouble cover \(\pi:X\to Y\), assigning the three distinct nonzero inertia elements of \((\mathbb Z/2\mathbb Z)^2\) to the three branch divisors. The character line bundles are
\[
L_1=(2,2),\quad L_2=(1,2),\quad L_3=(2,1),
\qquad 2L_i\sim D_j+D_k.
\]
Its algebra is
\[
\pi_*\mathcal O_X=
\mathcal O_Y\oplus L_1^{-1}\oplus L_2^{-1}\oplus L_3^{-1}.
\]
The local covers at a transverse intersection of two branch curves have independent square-root coordinates, so the stated branch hypotheses give a smooth surface. The character decomposition and Riemann--Roch give
\[
p_g(X)=\sum_{i=1}^3h^0(Y,K_Y+L_i)=1,
\]
\[
\chi(\mathcal O_X)=4+\frac12\sum_{i=1}^3 L_i(L_i+K_Y)=2,
\qquad q(X)=0.
\]
The ramification formula gives
\[
2K_X\sim\pi^*\mathcal O_Y(1,1),\qquad K_X^2=2.
\]
In particular \(K_X\) is ample and this surface is minimal.

The three nontrivial summands in \(H^0(X,2K_X)\) are the spaces of sections of \((-1,-1)\), \((0,-1)\), and \((-1,0)\), all zero. Thus
\[
H^0(X,2K_X)=H^0(Y,\mathcal O_Y(1,1)),
\]
and the complete bicanonical map is the degree-four cover followed by the Segre embedding.

Let \(R_1\) be the reduced ramification divisor above \(D_1\). Since \(K_Y+L_1\sim0\), the canonical section is represented by \(R_1\); hence \(K_X\sim R_1\). The map \(R_1\to D_1\simeq\mathbb P^1\) has degree two and is branched at the eight transverse intersections with \(D_2+D_3\):
\[
D_1(D_2+D_3)=(1,1)(4,4)=8.
\]
It is connected, smooth, and of genus three. The unique canonical curve is therefore irreducible. This directly verifies a counterexample satisfying the source's own hypothesis, using the branch types listed by Catanese and Debarre.
\end{example}

\textbf{The double K3 quartic and its even nodes (pp.~318--320).}
For the first double-quartic case, the target has surface geometric genus one and smooth plane sections of genus three. The printed assertion on p.~318 that it is a quartic of genus two is a slip for surface genus one.

On the K3 resolution \(Y\) of the quartic, the needed branch data are
\[
2L\sim H+\sum_{i=1}^{10}E_i,\qquad L^2=-4.
\]
The double cover has \(\chi=2\) and resolved \(K^2=-8\). Contracting its ten ramification \((-1)\)-curves gives \(K_{\min}^2=2\). The asserted \(p_g=1\), \(q=0\) additionally requires \(h^0(Y,L)=0\). The ten nodes must have the indicated parity with \(H\); they are not interchangeable with any ten nodes of an arbitrary quartic. This cover calculation also explains the source's number \(t=10\) of the relevant triple points in the octic construction.

The pencil \(\lambda F_8+F_4^2=0\) gives a doubled quartic as a limiting equation. The apparent contact curve \(C_{14}\) contributes even multiplicity, while the plane branch quartic and the exceptional curves over the nodes contribute odd multiplicity. The square-root expression \(\sqrt{\alpha\Phi_7}\), and its replacement by \(\sqrt{\alpha F_3}\), must be interpreted in the function field using an actual equality of contact divisors modulo twice a divisor. Merely replacing a polynomial by another of the same degree does not preserve the cover.

The numerical contact calculation can be made precise. With \(H^2=4\), \(E_i^2=-2\), and \(HE_i=0\), put
\[
D_{14}=\frac{7H-\sum_{i=1}^{10}E_i}{2}.
\]
Then
\[
\begin{array}{c|c|c}
\text{class}&\text{square}&\text{arithmetic genus}\\ \hline
D_{14}&44&23\\
D_{14}-H&20&11\\
D_{14}-2H&4&3 .
\end{array}
\]
The degree-fourteen and degree-ten restrictions to a smooth plane quartic have respectively twelve and eight sections by curve Riemann--Roch. To subtract these numbers from the dimensions of surface systems, as Enriques does, requires surjectivity of restriction; this follows from an appropriate vanishing statement or direct calculation for the stated nef and big classes, not from arithmetic genus alone. With these hypotheses the successive projective dimensions are \(23,11,3\), yielding the genus-three contact sextics of the cubic surfaces.

The complementary-sextic calculation also needs the distinction between the singular quartic and its resolution. Write
\[
D_6=D_{14}-2H=\frac{3H-\sum E_i}{2}.
\]
The total residual divisor in a cubic section is \(3H-D_6=D_6+\sum E_i\). Its intersection with \(D_6\) is fourteen, of which ten arise from the exceptional node contributions; the intersection with the proper residual sextic has degree \(D_6^2=4\). On a smooth member \(C_6\), adjunction identifies those four residual points with its canonical series \(g^2_4\). The actual spatial contact sextic must be distinguished from a plane section of the quartic. Its nonhyperelliptic canonical model is a plane quartic, but that is a different presentation. The count fourteen includes the exceptional contributions, while the proper residual curves meet in four points.

The source assigns one condition to the existence of a genus-three sextic and nine further conditions to the ten fixed points with canonical residual series, for ten conditions in total. It then obtains
\[
34-10+3-15=12
\]
parameters after choosing the branch plane and taking projective equivalence. Catanese and Debarre confirm dimension twelve for this degree-two K3-quartic locus. The old count by itself does not establish independence of the conditions or its claimed inclusion in a specified family.

\textbf{The double rational quartic and the actual inclusion result (pp.~320--321).}
The second degree-two case has a rational quartic target whose normalized plane sections have genus two; the spatial model has a double line. The branch curve on the quartic has degree eight, not twelve as p.~320 has it: the bicanonical curves have genus seven and cover plane sections of genus two twice, and \(2\cdot7-2=2(2\cdot2-2)+8\). It corresponds on a plane model to a decic with one ordinary quadruple point and four \([3,3]\) points. The numerical check is
\[
(p_g,K^2)=(6,8)-(1,2)-4(1,1)=(1,2).
\]
The unique canonical curve is represented by the conic through the five proper singular points and is hyperelliptic. The bicanonical system is represented by quartics double at the quadruple point and satisfying the four infinitely near tangency conditions. The source counts
\[
65-8-36-8=13
\]
parameters, in agreement with the thirteen-dimensional unirational locus described by Catanese and Debarre.

The inequalities \(12<15\) and \(13<15\) printed in the book do not prove inclusion in the birational-octic family. The relevant deformation lower bound is sixteen, and a family of smaller dimension might lie in several different components. Catanese and Debarre prove a precise replacement: the degree-two K3-quartic and rational-quartic loci, together with the degree-four smooth-quadric locus, belong to a sixteen-dimensional irreducible component \(\mathcal M_E\) with a birational-bicanonical open locus. In their 1989 paper, irreducibility of the \emph{entire} torsion-zero moduli space is expressly a conjecture; their theorem concerns \(\mathcal M_E\).

The inclusion stated in the book also leaves out the torsion-\(\mathbb Z/2\mathbb Z\) family with degree-four cone image; Enriques says expressly that he does not examine all reducible canonical divisors. The bidouble example shows that a further case already occurs with an irreducible canonical curve. The constructed double-quartic loci and their later inclusion in \(\mathcal M_E\) are valid, but they do not exhaust the possibilities.

\section{Superficie con \texorpdfstring{$p=0$}{p=0} e \texorpdfstring{$p^{(1)}=3$}{p(1)=3}}
\label{cp2-viii-20}
\BookPages{sec.VIII.20}{321}{Surfaces with $p = 0$ and $p^{(1)} = 3$}

\textbf{Numerical Campedelli surfaces, and three numbers on p.~321.}
For \(p_g=q=0\), \(K^2=2\), the plurigenera are \(P_2=3\), \(P_3=7\). If the bicanonical net is free, its map has degree eight to \(\mathbb P^2\). The complete tricanonical system takes values in \(\mathbb P^6\), since seven sections give projective dimension six; the text has \(S_7\). The arithmetic genus of a tricanonical member is
\[
p_a(3K_X)=1+6K_X^2=13,
\]
where the text has \(6p^{(1)}-2=16\). A general ordinary spatial projection of the degree-eighteen birational image therefore has double-curve degree
\[
\binom{17}{2}-13=123,
\]
where the text has \(120\).

The proposed double plane has degree-ten branch curve and six \([3,3]\) points whose proper points lie on no conic. Under the stated branch and minimality hypotheses,
\[
(p_g,K^2)=(6,8)-6(1,1)=(0,2).
\]
The no-conic condition is the canonical-adjoint condition needed to obtain \(p_g=0\). Existence is invoked from Campedelli, rather than proved on this page. The count \(65-54-8=3\) describes a proposed special construction and is smaller than the local deformation lower bound \(10\chi-2K^2=6\); it does not compute the dimension of a whole component.

\textbf{The characteristic series and the tricanonical map today.}
For a smooth \(C\in|2K_X|\), regularity gives
\[
h^0(C,\mathcal O_C(C))=P_2-1=2.
\]
The complete characteristic series is therefore \(g^1_8\), not the printed \(g^2_8\). Since \(g(C)=7\), curve Riemann--Roch gives
\[
h^0(C,\mathcal O_C(2K_X))-h^1(C,\mathcal O_C(2K_X))
=8-7+1=2,
\]
so it is \emph{nonspecial}. Hyperellipticity of \(C\), even together with freedom of this complete series, does not by itself force the series to be composed with the hyperelliptic pencil. If that additional composition were established, freedom would identify the line bundle with four times the hyperelliptic pencil, giving five sections and contradicting the dimension two. The missing step is therefore a global argument establishing the asserted composition, together with the necessary fixed-part control. Freeness and irreducibility alone do not establish this composition.

Catanese proves that the tricanonical map of a numerical Campedelli surface is birational, following the earlier work with Bombieri (Catanese, 1981, Section IV, Theorem~2, pp.~258--259). His proof explicitly uses the absence of tricanonical base points and then excludes degrees two and three. Thus the degree-eighteen tricanonical model is valid. This modern theorem repairs the conclusion; it does not retroactively validate the incomplete restriction argument printed on p.~321.

\section{Superficie pluricanoniche semplici e multiple}
\label{cp2-viii-21}
\BookPages{sec.VIII.21}{321}{Simple and multiple pluricanonical surfaces}

\textbf{The three recalled bicanonical types and the double-plane reduction (pp.~321--323).}
The summary recalls:
\[
\begin{array}{c|c|c}
\text{type}&(p_g,K^2)&\text{plane branch description}\\ \hline
\mathrm I&(3,2)&\text{octic}\\
\mathrm{II}&(2,1)&\text{decic with a }[5,5]\text{ point}\\
\mathrm{III}&(2,2)&\text{decic with two quadruple and two }[3,3]\text{ points}.
\end{array}
\]
The \(C_{12}\) printed for the plane branch in type III on p.~322 is a slip for \(C_{10}\). The curve of order twelve is the branch curve on the bicanonical quartic. The double planes of type III as they are described here do not give all surfaces with a double bicanonical map, but those of a subfamily (Section~\ref{cp2-viii-18}).

For types I and II, the bicanonical members are hyperelliptic and the tricanonical map is composite, as the explicit rings below verify. In general, canonical restriction to a nonhyperelliptic bicanonical member separates its points, but concluding birationality on the surface additionally requires separation of distinct members and control of fixed and base parts. The source then attempts to prove that types I and II are the only regular surfaces with \(p_g>0\), \(K^2>0\) having a multiple tricanonical map. Its strategy reduces the images of hyperelliptic bicanonical curves on a rational double-plane quotient to systems of lines, conics, or curves of degree \(n\) with an \((n-1)\)-fold point and \(s\) further simple points. The dimension of the last plane system is
\[
\binom{n+2}{2}-1-\frac{n(n-1)}2-s=2n-s,
\]
provided the conditions are independent and the infinitely near cluster is admissible. The permitted configurations of distinct and infinitely near simple points belong to the classical classification of rational plane systems; this is an imported ingredient.

The line case would give \(P_2=3\), \(p_g=1\), \(K^2=1\), excluded by the preceding analysis of the tricanonical map in Section~\ref{cp2-viii-15}. The conic case gives the double octic. In the third case, the \(n=2\) model with an octic branch and a \([3,3]\) point is quadratically related to a special decic with a \([5,5]\) point and an additional node. This is a relation between the specified special branch models, not a statement that an arbitrary decic is quadratically transformed to an octic.

For the general calculation, write the fixed part as
\[
\sum_i h_i\,OO_i,\qquad d=\sum_i h_i.
\]
The second-adjoint degree condition gives \(2m=n+d+6\). The branch curve must have multiplicity \(2m-5\) at \(O\), while the naive second-adjoint multiplicity is \(2m-8\), one less than required. The source therefore introduces a further infinitely near point of multiplicity \(2m-5\). This inference needs the full proximity and adjoint calculation for the cluster. If the joining line is not itself a branch component, Bézout gives
\[
2(2m-5)\leq2m,\qquad m\leq5.
\]
The positivity assumptions in this case leave \(m=4,5\), recovering the two branch degrees. If the line is a branch component, it must first be accounted for; the displayed Bézout inequality cannot simply be applied unchanged. This is a useful outline of the exceptional cases, but fixed divisors, branch parity, and completeness prevent it from replacing the modern global theorem.

\textbf{The two tricanonical exceptions and their models.}
For type I, \(K_X=\pi^*\mathcal O_{\mathbb P^2}(1)\), and all tricanonical sections are pullbacks of plane cubics. Thus \(P_3=10\), the map has degree two, and its image is the degree-nine Veronese plane in \(\mathbb P^9\). A general hyperplane section of that image is elliptic. This part of the summary is correct.

For type II, use Example~\ref{cp2-viii-weighted-example}. The complete tricanonical basis is
\[
x^3,\quad x^2y,\quad xy^2,\quad y^3,\quad xz,\quad yz.
\]
The target is \(\mathbb P^5\). The sole base point \(x=y=0\) is simple, since the last two sections have independent linear terms there. The moving square is therefore \(9-1=8\). The map has degree two, and its image is the rational normal scroll \(S(1,3)\), of degree four, isomorphic to the Hirzebruch surface \(\mathbb F_2\). Its general hyperplane section is rational. The text has a sextic in \(S_6\) with elliptic sections here, so the degree, the ambient space, and the genus of the sections have to be changed. Bombieri (1973, Main Theorem, p.~173(iii)(a)) gives the scroll of degree four.

A general tricanonical member in this model is smooth at the simple base point and has genus seven. Its degree-two map to a rational hyperplane section makes it hyperelliptic. The argument on p.~324 assumes that the tricanonical curves under discussion are never hyperelliptic; here they are.

\textbf{The tetracanonical map of the same surface.}
The same canonical ring is generated in degrees \(1,1,2,5\), with its relation in degree ten. Its degree-four part has the basis consisting of five binary quartics in \(x,y\), the three products of \(z\) with binary quadratics, and \(z^2\). Hence \(P_4=9\). None of those sections involves \(w\), so the tetracanonical map still factors through the involution \(w\mapsto-w\). It is free, has degree two, and has image degree
\[
\frac{(4K_X)^2}{2}=\frac{16}{2}=8
\]
in \(\mathbb P^8\). Bombieri describes the underlying quadric cone in this higher embedding; it is not a degree-two surface in \(\mathbb P^8\).

At degree five the new generator \(w\) appears. On \(x\ne0\), the sections \(x^5,x^4y,x^3z,w\) recover
\[
y/x,\qquad z/x^2,\qquad w/x^5,
\]
so \(|5K_X|\) is birational for this explicit model. So for this surface neither the premise, that the tricanonical curves are not hyperelliptic, nor the tetracanonical conclusion for \(p_g>0\) holds; a change of the printed degree of the tricanonical image is not enough.

\textbf{The uniform theorem, and an adjoint proof of birationality.}
For every smooth minimal complex surface of general type, \(|mK_X|\) is free and birational for \(m\geq5\); on the canonical model it gives an embedding. Bombieri (1973, Main Theorem) is the primary source. The following birationality argument uses Reider (1988), in the precise formulation of Peters (n.d., Theorem~7.2, p.~18).

Set \(L=(m-1)K_X\). It is nef, with \(L^2\geq16\). Reider's base-point criterion would produce an effective divisor \(D\) with
\[
(LD,D^2)=(0,-1)\quad\text{or}\quad(1,0).
\]
The second possibility is excluded because \(LD\) is divisible by \(m-1\geq4\). In the first, \(K_XD=0\), and \(D(D+K_X)\) would be odd, contrary to adjunction. Thus \(|K_X+L|=|mK_X|\) has no base points.

If two general points were not separated, Reider's separation criterion, valid for \(L^2\geq10\), would give an effective \(D\) through them with
\[
\begin{array}{c|c}
LD&D^2\\ \hline
0&-1\text{ or }-2\\
1&-1\text{ or }0\\
2&0 .
\end{array}
\]
Divisibility excludes \(LD=1,2\). If \(LD=0\), every irreducible component of \(D\) is \(K_X\)-trivial and lies in the exceptional locus of the canonical contraction. General pairs of points avoid that finite union of curves. Hence the map separates general points and is birational. This argument uses smoothness, characteristic zero, and nefness and bigness of \(K_X\); it does not assert very ampleness on a minimal resolution containing \((-2)\)-curves. The stronger canonical-model embedding statement is supplied by Bombieri's theorem.

\textbf{The separate \(p_g=0\) conjecture.}
At the end of p.~324 Enriques explicitly marks extension to \(p_g=0\) as probable and leaves it unproved. The tetracanonical assertion in that case is true: if \(p_g=q=0\), then \(|4K_X|\) is birational. For \(K^2\geq2\), this follows from Bombieri's Main Theorem. For the remaining numerical Godeaux case \(K^2=1\), Catanese (1981, Section III, Theorem~1, pp.~254--255) proves injectivity on a nonempty Zariski open subset, hence birationality in characteristic zero. So the statement that Enriques thought probable is true, by a separate argument. The preceding assertion for \(p_g>0\) is not affected by this.

\begin{remark}[What the examples show]
\label{cp2-viii-limits}
The three worked examples above isolate different geometric phenomena. The Fermat quotient separates irreducibility of a general member from freedom of its linear system. The bidouble cover separates the degree of the complete bicanonical map from a proposed classification based only on restrictions to one canonical curve. The weighted hypersurface separates the self-intersection of a divisor from the moving square after base points are resolved, and shows exactly which graded generator first makes the pluricanonical map birational.

A way to test the older half-curve dimension arguments is to identify the precise lattice-polarized K3 locus on which the half-class is integral, nef, and effective, then determine the image, fibers, and boundary of the incidence map to surface moduli. This specifies the additional lattice and deformation problems required by those particular classical arguments, without asserting that they are open problems in current research.

The intersection, cohomology, and graded-ring calculations establish the examples and numerical comparisons just given. The projected sextic and septic constructions still require local analytic and conductor calculations; the Franchetta incidence constructions require dominance and compatible deformations. An abbreviated construction must be assessed through those specific requirements, independently of the truth of the modern classification theorem.
\end{remark}

\Entry{comm}{13}\chapter[Superficie irregolari e sistemi continui]{Superficie irregolari e sistemi continui di curve disequivalenti}\label{cp2-ix}\ChapterEnglish{Irregular surfaces and continuous systems of inequivalent curves}


\section{Introduzione}\label{cp2-ix-1}
\BookPages{sec.IX.1}{325}{Introduction}

The modern setting is a smooth, connected, projective surface \(X\) over \(\mathbb C\). A singular projective model in Enriques's examples is replaced by a smooth model, and assigned multiple points are incorporated by blowing up when intersection numbers or characteristic systems require this. Neither the analytic arguments with periods nor the equality between the numerical irregularity and the dimension of the Picard variety are statements in arbitrary characteristic. Page references follow the original printed pagination.

The chapter's principal valid conclusion is
\[
q=h^1(X,\mathcal O_X)=p_g-p_a=\dim\operatorname{Pic}^0(X).
\]
There is a complete algebraic family of sufficiently positive effective divisors whose linear-equivalence classes fill a \(q\)-dimensional Picard component. This theorem does \textbf{not} assert that every effective divisor belongs to such a dominant family with complete characteristic system. The chapter itself shows, especially in \S\S~7--8, that this stronger assertion does not hold.

Three distinct smoothness/completeness questions must therefore be kept separate.

\begin{enumerate}
\item The Picard scheme parametrizes line bundles. Its tangent space at the identity is \(H^1(\mathcal O_X)\); in characteristic zero its identity component is smooth.
\item The divisor scheme parametrizes effective Cartier divisors together with their sections up to scalar. At \(C\), its tangent space is \(H^0(C,\mathcal O_C(C))\), and it can be singular or nonreduced even when the Picard variety is smooth.
\item A chosen classical family has a characteristic linear series given by the image of its tangent space in \(H^0(\mathcal O_C(C))\). Completeness requires surjectivity of this characteristic map. A tangent vector is not automatically the derivative of an actual curve in that chosen reduced family.

\end{enumerate}
This is the modern formulation of the gap recognized on pp.~331--333. The revisers' footnote on p.~333 expressly says that the following argument was left incomplete and contains many lacunae. The passage therefore presents an incomplete argument for the algebraic theorem. Kleiman's historical and scheme-theoretic accounts distinguish the original theorem, overextended completeness assertions, and later rigorous approaches (Kleiman, 2005, \S~5, especially Remark 5.18; Kleiman, 2014, author's manuscript dated 2013).

\subsection{Notation dictionary and exact sequence}\label{cp2-ix-1-1}

For a smooth effective irreducible curve \(C\subset X\), put \(L=\mathcal O_X(C)\), \(N=\mathcal O_C(C)\), \(n=C^2\), and \(\pi=p_a(C)\). Enriques's index of speciality is \(i=h^2(X,L)=h^0(X,K_X-C)\), his superabundance is \(\omega=h^1(X,L)\), and the complete linear-system dimension is \(r=h^0(X,L)-1\). Surface Riemann--Roch and adjunction give
\[
\chi(L)=\chi(\mathcal O_X)+\frac{C(C-K_X)}2
       =p_a+n-\pi+2,\qquad
r=p_a+n-\pi+1-i+\omega.
\]
Here \(p_a=\chi(\mathcal O_X)-1\), and is allowed to be negative. It is not the genus of a curve.

The sequence
\begin{equation*}\label{cp2-ix-eq1}
0\longrightarrow\mathcal O_X\longrightarrow L\longrightarrow N\longrightarrow0
\tag{IX.1}
\end{equation*}
gives the exact tangent sequence
\begin{equation*}\label{cp2-ix-eq2}
0\longrightarrow H^0(L)/\mathbb C
\longrightarrow H^0(N)
\overset{\partial}{\longrightarrow}H^1(\mathcal O_X)
\overset{s}{\longrightarrow}H^1(L).
\tag{IX.2}
\end{equation*}
Thus the deficiency of the characteristic series cut by the complete linear system is
\begin{equation*}\label{cp2-ix-eq3}
\delta=h^0(N)-r
       =\dim\ker s
       =q-\operatorname{rank}s,\qquad 0\leq\delta\leq q.
\tag{IX.3}
\end{equation*}
The projective characteristic series cut by \(\vert C\vert \) has dimension \(r-1\), whereas the complete normal series has dimension \(h^0(N)-1\). The subtraction of one is essential throughout the dimension counts. For a family \(T\) of dimension \(R\), an injective characteristic map at a general point gives a series of dimension \(R-1\). In characteristic zero one may take a reduced, generically immersive parameter space; inseparability makes this automatic identification unavailable in characteristic \(p\).

\subsection{The numerical bound and the reduction to positive systems}\label{cp2-ix-1-2}

On a regular surface \(q=0\), (IX.2) says that the characteristic series of a complete linear system is complete. More generally, a family containing complete linear systems of general dimension \(r\), with \(d\) parameters of distinct linear-equivalence classes, has dimension \(r+d\). Its characteristic series has dimension \(r+d-1\), provided the tangent map has the expected rank. Castelnuovo's deficiency bound then gives \(d\leq q\). The argument is sound for the stated general smooth members and separable families; it is not a proof that an arbitrary divisor scheme is smooth.

The passage from reducible curves to irreducible residual curves uses a sufficiently positive auxiliary system. Modernly, if the original divisors form a bounded algebraic family, one chooses a high tensor power of an ample line bundle uniformly over its parameter space. Relative Serre vanishing and relative generation provide residual systems, and Bertini gives smooth irreducible general residual members. This is the missing explicit quantifier behind ``sufficiently high order.'' It is a useful reduction, not a claim that all individual residual members are irreducible.

Enriques distinguishes the numerical quantity \(p_g-p_a\) from a geometric maximum of the number of parameters of inequivalent complete systems. Over \(\mathbb C\), the latter is \(\dim\operatorname{Pic}^0\). The fundamental theorem identifies the two. The birational invariance used in changing projective models is correct for smooth surfaces: \(h^1(\mathcal O)\), \(h^2(\mathcal O)\), and hence \(\chi(\mathcal O)\), are unchanged by point blowups.

\subsection{Characteristic and hypothesis boundary}\label{cp2-ix-1-3}

The identities from Riemann--Roch, adjunction, and the cohomology of (IX.1) remain valid over an algebraically closed field for a smooth projective surface. The identification
\[
\dim\operatorname{Pic}^0_{\mathrm{red}}=h^1(\mathcal O_X)
\]
does not hold in arbitrary positive characteristic: the Picard scheme may be nonreduced. Its tangent dimension is still \(h^1(\mathcal O_X)\), while its reduced dimension measures actual class parameters. Characteristic-zero smoothness, Hodge symmetry, \(b_1=2q\), and integration of complex periods do not carry over unchanged to characteristic \(p\). Kleiman (2005, Corollaries 5.13--5.14 and Remark 5.15) explicitly separates these facts and examples.

Even in characteristic zero, smoothness of the Picard variety does not imply smoothness of the divisor scheme, and semiregularity of one divisor does not establish completeness for every family on the surface. Nor does generic vanishing apply to Albanese dimension one without additional hypotheses. These are distinct limitations on the three theorems.

\section{Condizione aritmetica perchè una curva, sopra una superficie d'irregolarità geometrica \texorpdfstring{\(q\)}{q}, appartenga ad una serie continua \texorpdfstring{\(\infty^q\)}{infinity to q} di curve disequivalenti}\label{cp2-ix-2}
\BookPages{sec.IX.2}{326}{The arithmetic condition for a curve on a surface of geometric irregularity $q$ to belong to a continuous series $\infty^q$ of inequivalent curves}

The displayed inequality is
\begin{equation*}\label{cp2-ix-eq4}
p_a+n-\pi+1-i\geq0,
\quad\text{equivalently}\quad
\chi(L)-h^2(L)\geq1.
\tag{IX.4}
\end{equation*}
It has a clean proof \textbf{at the level of effective line-bundle classes}. For \(\alpha\in\operatorname{Pic}^0(X)\), the Euler characteristic \(\chi(L\otimes\alpha)\) is constant. Upper semicontinuity gives \(h^2(L\otimes\alpha)\leq h^2(L)\) in a neighborhood of the origin. Consequently
\[
h^0(L\otimes\alpha)
=\chi(L)+h^1(L\otimes\alpha)-h^2(L\otimes\alpha)
\geq\chi(L)-h^2(L)\geq1.
\]
Thus a neighborhood of the original class consists of effective classes. The image of the relevant proper divisor parameter space in the Picard component is closed; an image containing an open subset of the irreducible Picard variety contains the whole component. Equivalently, effective twists exist in every class after taking the closure of the dominant family.

The theorem holds for series of complete linear systems, that is, of effective classes. A separate question is whether a prescribed section \(s\in H^0(L)\), and hence its particular divisor, extends along such a family. If \(h^0\) jumps at the original class, many sections need not extend. Section \S~8 recognizes this explicitly for canonical divisors. The stronger assertion about extending every prescribed section is not part of the theorem in \S~2.

\section{La varietà di Picard corrispondente ad una superficie irregolare}\label{cp2-ix-3}
\BookPages{sec.IX.3}{328}{The Picard variety of an irregular surface}

Choose an ample \(H\) sufficiently positive that
\[
H^j(X,H\otimes\alpha)=0\quad(j>0,\ \alpha\in\operatorname{Pic}^0(X)).
\]
Uniformity follows by relative Serre vanishing for the Poincaré line bundle on \(X\times\operatorname{Pic}^0(X)\). Its direct image \(E\) after tensoring with \(H\) is locally free, of rank \(\chi(H)\). The projective bundle \(\mathbb P(E)\) parametrizes all effective divisors in these classes and has dimension \(\chi(H)-1+q\). Its characteristic map at a smooth divisor is the full tangent space \(H^0(N)\). This constructs the desired complete continuous system and proves the numerical/geometric equality once the Picard scheme and characteristic-zero smoothness have been established. It does not use the unproved all-order construction of \S~5.

On p.~328, the quotient by linear equivalence is a Picard component \(\operatorname{Pic}^L\), a torsor under \(\operatorname{Pic}^0\). Choosing \(L\) as origin identifies the torsor with the group. Taking the residual with respect to a fixed large divisor corresponds to \(M\mapsto H\otimes M^{-1}\), hence to inversion followed by translation. The operation is algebraic on the Picard scheme. The original discussion anticipates this structure, but existence, representability, and properness are substantive theorems, not consequences of set-theoretic quotienting alone.

Nor is the image of every continuous curve family an abelian variety. For example, on \(X=B\times\mathbb P^1\) with \(g(B)>1\), the fiber family is parametrized by \(B\), whose image in \(\operatorname{Pic}^1(B)\) is a curve rather than a group. Sums of independently varying members may generate a larger abelian subvariety. Merely multiplying every class by a fixed integer does not increase image dimension. This distinction clarifies the language about multiples on p.~328.

\section{Proprietà caratteristica delle superficie algebriche irregolari: teorema fondamentale per \texorpdfstring{\(p_g=0\)}{pg = 0}}\label{cp2-ix-4}
\BookPages{sec.IX.4}{328}{The characteristic property of irregular algebraic surfaces: the fundamental theorem for $p_g=0$}

For \(p_g=0\), write \(p_a=-p\). Take regular nonspecial systems \(\vert C\vert \), \(\vert D\vert \), with invariants \((n,\pi,r)\), \((\nu,\rho,r')\), and transverse intersection number \(m\). Then
\[
r=-p+n-\pi+1,\qquad r'=-p+\nu-\rho+1.
\]
For the sum \(E=C+D\),
\[
N=n+\nu+2m,\qquad
\Pi=\pi+\rho+m-1,
\]
and hence
\begin{equation*}\label{cp2-ix-eq5}
R=\dim\vert E\vert =-p+N-\Pi+1=r+r'+p+m.
\tag{IX.5}
\end{equation*}
Near an ordinary transverse union, requiring \(m\) unspecified nodes imposes at most \(m\) conditions. The connectedness argument rules out an irreducible \(m\)-nodal curve specializing, with exactly those \(m\) persistent nodes, to the disjoint normalization \(C\sqcup D\). A modern proof simultaneously normalizes the persistent nodes after appropriate base change: proper connected fibers cannot acquire a disconnected special normalization in such an equinodal family. Thus the relevant equinodal component stays split. Its dimension is at least \(R-m=r+r'+p\), giving at least \(p\) parameters of linear-equivalence classes after allowing the linear motions of the two summands. Combined with the upper bound \(d\leq p_g-p_a=p\), this gives equality.

The argument needs the transverse nodal setup, an actual flat family, and a normalization/connectedness theorem. It is a geometric sketch with a valid modern completion; it is not the unrestricted assertion that imposing nodes always gives independent conditions. On p.~330 the printed inequality is \(q\geq-p\), although \(p=-p_a>0\). The argument proves \(q\geq p\). The sign is a misprint.

There is an especially short independent modern proof in this case. If \(C\) is sufficiently ample, \(H^1(L)=H^2(L)=0\), and (IX.1) gives \(H^1(N)=0\) because \(H^2(\mathcal O_X)=0\). The divisor scheme is therefore smooth at \(C\); (IX.2) gives tangent dimension \(r+q\). In addition, \(H^2(\mathcal O_X)=0\) kills the obstruction space for the Picard functor, so the Picard scheme is smooth even in positive characteristic. This special argument is stronger in characteristic than the general complex-period proof (Kleiman, 2005, Proposition 5.19).

The last paragraph's lower bound for arbitrary \(p_g\) with \(p_a<0\) is only \(q_{\mathrm{geo}}\geq-p_a\). It is not the full equality \(q_{\mathrm{geo}}=p_g-p_a\).

\section{Teorema fondamentale per \texorpdfstring{\(p_g>0\)}{pg > 0}}\label{cp2-ix-5}
\BookPages{sec.IX.5}{330}{The fundamental theorem for $p_g>0$}

\subsection{The first-order calculation and its precise limitation}\label{cp2-ix-5-1}

For general \(p_g\), the sum-system count becomes
\[
R=r+r'+m-p_a.
\]
To produce \(q=p_g-p_a\) additional class parameters by splitting, the desired codimension is \(m-p_g\), rather than \(m\). The curves through the intersection group \(G=C_0\cap D_0\) supply infinitesimal splitting directions. In modern terms this is information in a tangent or normal space. Enriques correctly stops on p.~331 to distinguish differential existence from integral existence.

A local calculation shows why. At a node \(xy=0\), a first-order deformation
\[
xy+t(ax+by)
\]
is first-order equivalent to a split product. But
\[
(x+tb)(y+ta)=xy+t(ax+by)+t^2ab,
\]
so the original deformation has a second-order smoothing term unless an additional correction is made. First-order factorization does not imply persistence of a node to all orders. Likewise, the scheme \(y^2=0\) has a larger tangent space than the dimension of its reduced support. Tangent excess is not evidence of a missing reduced family.

The desired tower \(C_1,C_2,\ldots\) on p.~332 must consist of \textbf{compatible} lifts through all infinitesimal thickenings. Constructing a second-order neighbor for some choice at each stage does not by itself establish compatibility, unobstructedness, convergence, or algebraization. A convergent analytic Lie flow does integrate a tangent vector on an already constructed smooth abelian variety. It cannot establish the smoothness and existence of that variety by assuming the group on which it is to flow.

\subsection{The branched-cover construction, pp.~333--335}\label{cp2-ix-5-2}

Projecting a suitably embedded curve to a line gives the familiar branch count
\[
b=2N+2\Pi-2.
\]
For a nodal union \(C+D\), the counts from \(C\) and \(D\), together with two branch points for each of the \(m\) nodes after smoothing, add correctly:
\[
(2n+2\pi-2)+(2\nu+2\rho-2)+2m
=2(n+\nu)+2(\pi+\rho+m-1)-2.
\]
An ordinary branch point has transposition monodromy; the pair coalescing at an apparent node has product the identity. The existence theorem for branched covers allows one to separate such branch points and construct nearby abstract covers. With a sufficiently positive embedding and the necessary deformation theory, this also supplies an ambient spatial picture.

It does \textbf{not} show that the deformed curve remains on the fixed surface \(X\). Nor does the branch count prove that every first-order section of its normal sheaf on \(X\) integrates. The distinction between ambient deformations and deformations constrained to \(X\) is the principal missing bridge. The claimed dimensions \(R\) and \(R-m\) require unobstructed ambient deformations and a surjective map to the chosen node-smoothing parameters, hypotheses that the Riemann-existence discussion alone does not establish. The printed \(r=p+n-\pi+1\) on p.~335 also leaves out the subscript \(a\).

\subsection{A degree in the construction with an auxiliary curve}\label{cp2-ix-5-3}

The difficulty on pp.~335--337 can be stated exactly. Let the auxiliary curve \(L\) have genus \(P\), let \(M=C\cdot L\), and let the restricted complete series \(\vert C\vert _L\) have dimension \(r>0\), as in the text. Choose an imposed divisor \(A\) of degree \(r\) that makes \(C_0\) unique.

If one adds \(S\) of degree \(P-M\) to the \textbf{whole} divisor \(C_0\cap L\), the result \(G\) has degree \(P\). However,
\[
h^0(L,\mathcal O_L(G))
\geq h^0(L,\mathcal O_L(C_0))=r+1>1.
\]
Riemann--Roch on \(L\) says that a nonspecial degree-\(P\) divisor has exactly one section. Therefore this \(G\) cannot be nonspecial as claimed. If one first removes the \(r\) imposed points \(A\), the residual divisor has degree \(M-r\), and a degree-\(P\) completion requires
\[
\deg S=P-M+r,
\]
not \(P-M\). The text alternates between referring to the removed group and counting the full intersection, and later changes the added group's letter. With a consistent notation this contradiction disappears; the transversality and the integrability that are used afterwards still need a proof.

\subsection{Independence, nodal auxiliary curves, and descent}\label{cp2-ix-5-4}

The assertion that speciality of \(G\) and of its infinitesimally adjacent \(G_1\) imposes two independent conditions requires a transversality statement. Two nearby equations may have the same differential; first-order adjacency is precisely a situation in which their dependence needs analysis. Dimension subtraction alone is insufficient. If the auxiliary curve degenerates to a nodal curve, one must work with its arithmetic genus and dualizing sheaf, or normalize and impose the appropriate gluing condition at the two preimages of the node. These requirements cannot be replaced by counting free points on the normalization.

The pencils \(C_0+D_0+\lambda E\) appearing on p.~337 usually have irreducible general members. Their infinitesimal splitting does not provide an actual factorization of the pencil. Finally, \S~5 acknowledges possible exchange of the two components under monodromy. To obtain a well-defined algebraic locus \(G''\), one must establish descent through that monodromy, independence from the auxiliary \(D\), constant degree, and compatibility with the proposed iteration. These are not supplied.

The displayed addition rule in the p.~338 footnote is valid as \textbf{linear equivalence of divisors}. On a Picard torsor, the proposed parallelogram construction becomes \([G'']=2[G']-[G]\). This clarifies the geometric idea but does not establish the existence of every effective representative invoked in the argument.

\subsection{Rigorous replacement and the role of semiregularity}\label{cp2-ix-5-5}

For \(H^1(L)=H^2(L)=0\), the projective-bundle construction in IX.1 supplies a full replacement of the chapter's fundamental theorem. More generally, the semiregularity homomorphism is
\[
\sigma:H^1(C,N)\longrightarrow H^2(X,\mathcal O_X).
\]
A divisor is semiregular when this map is injective. By (IX.1), this is equivalent to the surjectivity of \(H^1(\mathcal O_X)\to H^1(L)\). The semiregularity theorem gives smoothness of the divisor space at the expected dimension
\[
R=h^0(L)-1+h^1(\mathcal O_X)-h^1(L)
  =r+q-\omega.
\]
It does not say that every divisor is semiregular, nor that semiregularity is necessary for every accidental smooth point. Kodaira and Spencer's 1959 completeness theorem and the later algebraic treatments belong here, with their hypotheses retained (Kodaira \& Spencer, 1959; Kleiman, 2005, Remark 5.18). A different modern integration criterion is the transversality theorem of Mendes Lopes, Pardini, and Pirola (2013, Theorem 1.1), which states explicit cup-product exactness conditions; it is not an unconditional validation of first-order splitting.

One instructive classical counterexample can be expressed without any period calculation. Let \(E\) be an elliptic curve and \(V\) a nonsplit extension \(0\to\mathcal O_E\to V\to\mathcal O_E\to0\). In the ruled surface \(\mathbb P(V)\), the section \(D\) defined by the quotient has normal bundle \(\mathcal O_E\). Hence \(h^0(N_D)=1\), but the section is isolated among the corresponding algebraically equivalent sections: a distinct such section would be disjoint from it and split the extension. The nonzero first-order motion does not integrate. Kleiman (2005, Remark 5.18) identifies this as the Severi--Zappa example and points to Mumford's treatment. So smoothness of \(\operatorname{Pic}^0\) alone does not make every characteristic system complete.

\section{Storia della teoria dei sistemi continui}\label{cp2-ix-6}
\BookPages{sec.IX.6}{339}{History of the theory of continuous systems}

The historical section gives Enriques's retrospective account of the competing priority claims. Its references document a chain of ideas: rationally parametrized systems; the relation between inequivalent curves and irregularity; integrals of the first and second kind; the 1904 characteristic-system announcement; criticisms and attempted repairs; and Poincaré's analytic proof.

A rationally parametrized family of divisor classes is constant because every morphism \(\mathbb P^1\to A\) to an abelian variety is constant. Thus such a family is contained in one complete linear system. This is the precise modern statement behind the opening observation. A family may be a proper subfamily of that linear system.

The trace construction of first-kind integrals from an incidence correspondence is a valid route to holomorphic one-forms. Over \(\mathbb C\),
\[
h^0(X,\Omega_X^1)=h^1(X,\mathcal O_X)=q,
\qquad b_1(X)=2q.
\]
Second-kind integrals modulo exact ones describe the relevant de Rham cohomology; arbitrary meromorphic primitives count only modulo exact differentials. The equality of the two Hodge summands and the period-lattice statement are characteristic-zero ingredients.

The genus-two example on p.~341 has two distinct models. A theta divisor on the abelian surface \(J(B)\), \(g(B)=2\), has genus two and self-intersection two. Its translates provide a two-dimensional family with complete normal series \(K_B=g^1_2\), although \(\vert \Theta\vert \) has dimension zero. The symmetric square \(B^{(2)}\), however, is the blowup of \(J(B)\) at the canonical class; its coordinate curves \(B+b\) have self-intersection one. The example must be placed on the abelian model when the characteristic degree is two.

The intrinsic construction \((C+D)\vert _C-D\vert _C=\mathcal O_C(C)\) correctly explains why the complete normal series is independent of the chosen residual divisor \(D\). That independence does not imply its integrability. Pages 342--343 acknowledge that the original completeness argument exceeded what had been demonstrated. The later statement on p.~347 that the construction completes the geometric proof cannot override the revisers' p.~333 warning or the explicit missing steps described above.

The sentence on p.~344 that surfaces with \(p_g=1,p_a=0\) always have a ``pencil of elliptic curves'' needs careful interpretation. Such a surface has \(q=1\), hence has a pencil \textbf{over an elliptic base}, as \S~12 correctly says, with fibers of arbitrary genus. If the sentence means fibers of genus one, it needs a further hypothesis: general-type surfaces with \(p_g=q=1\) and genus-two Albanese fibers exist. Lewis and Lyons (2018, \S~2 and Theorem 2.1) explicitly describe examples with \(K_X^2=2\) as double covers of \(E^{(2)}\) and identify their Albanese fibers as genus two. So the two phrasings in the book are not interchangeable. The claim that a surface with trivial canonical bundle and \(p_g=1\) cannot have \(q=1\) is valid and is examined separately on p.~357.

The historical references preserve Enriques's account of his and Castelnuovo's communications. The modern Picard-scheme and completeness theorems cited below establish the mathematical statements with their stated hypotheses; they do not by themselves settle the priority questions raised in this historical notice.

\section{Su diversi tentativi di dimostrazione e d'estensione del teorema fondamentale}\label{cp2-ix-7}
\BookPages{sec.IX.7}{347}{On various attempts to prove the fundamental theorem and to extend it}

\subsection{The dimension paradox and what it proves}\label{cp2-ix-7-1}

Segre's attempted argument retains \(m-p_g\) nodes while smoothing a union \(C+D\). The normalization's characteristic series is assigned dimension
\[
2p_g+(n-\pi)+(\nu-\rho)+1.
\]
The naïve product of the two component characteristic series has dimension one less:
\[
2p_g+(n-\pi)+(\nu-\rho).
\]
That discrepancy is a contradiction only if the \textbf{entire} limiting linear series has been identified. It is not enough to compute the limits of a preferred set of cutting curves that remain proper intersections.

The plane-octic example is decisive. A degree-eight curve with fifteen nodes has normalization genus \(21-15=6\); its canonical series is \(g^5_{10}\), obtained from quintics through the nodes. Degenerate it to two smooth plane quartics meeting in sixteen points, retaining fifteen nodes and leaving one connecting point \(O\). Each quartic has genus three, and the connected nodal normalization has genus six. A quintic through fifteen points of the \((4,4)\) complete intersection passes through the sixteenth as well, by Cayley--Bacharach. Restricting only proper quintic intersections therefore seems to lose a parameter.

The missing limits arise when the cutting quintic acquires one quartic as a component. In a modern limit-linear-series description, the aspects may be represented by \(K_C+2O\) on one component and \(K_D\) on the other, or the reverse, with the requisite gluing and scaling. The residual base point at \(O\) is not present in every limiting aspect. The source's hyperbola example makes the same point in elementary form: for \(xy=t\), a line tending an asymptote can produce residual points on that asymptote, which are absent if one substitutes \(t=0\) before taking the closure of the intersections.

The sentence on p.~349 about curves \(C_8\) through fifteen of the points, which are not forced to pass through \(O\), is correct with \(C_8\), although the curves on p.~348 are quintics \(C_5\): quintics through fifteen of the sixteen points are forced through \(O\), whereas forms of degree eight with those simple vanishing conditions are not. The \(C_8\) are the deformations of degree eight of the union of the two quartics, not the quintics that cut out the canonical groups. For example, restriction of degree-eight forms to \(C_4\), after the fifteen imposed points, has degree \(32-15=17\); it is not forced to vanish at the sixteenth point. This distinction is independent of the need to include all limiting canonical divisors.

On p.~350, the disputed differential lemma is asked to force all \(p_g\) connecting points to remain fixed in every limit, including limits with a common component. The passage does not prove that property. Enriques explicitly withdraws his own proposed solution using irreducible cutters. His criticism is a warning about nonproper intersection and specialization; it does not claim to prove another lemma in its place.

\subsection{A verifiable modern splitting statement}\label{cp2-ix-7-2}

Felisetti and Fontanari (2022, Theorem 1.1) give a precise version. The family is flat over a normal base, all curves are nodal, the general member is irreducible, and the special member is \(C+D\) with irreducible components. Write \(\Gamma=C\cap D=\Gamma_1\sqcup\Gamma_2\), with \(\Gamma_1\) the persistent nodes. Assume the complete system \(\vert \mathcal O_D(D)\vert \) is nonempty and the stated generality of \(C\) relative to \(D\), in particular that \(\vert C(-\Gamma_1)\vert \) has no base point on \(D\). Then either \(\vert \Gamma_2\vert \geq p_g+1\), or \(\Gamma_2\) imposes dependent conditions on \(H^0(K_X)\).

The conclusion concerns the actual connecting nodes and canonical dependence. It does not identify every classical limiting characteristic series and does not validate every hypothesis-free version historically called the splitting principle. The article explicitly notes the missing nodality and generality assumptions in the original formulation.

\subsection{Cohomological meaning of the three cases, pp.~351--352}\label{cp2-ix-7-3}

Set \(\epsilon=\operatorname{rank}[H^1(\mathcal O_X)\to H^1(L)]\). Then
\[
\delta=q-\epsilon,\qquad 0\leq\epsilon\leq\min(q,\omega).
\]
Under the \textbf{express hypothesis} that the chosen complete continuous family has complete characteristic system, its dimension is \(r+q-\epsilon\). The cases are:

\begin{enumerate}
\item \(i>0,\omega=\epsilon=0\): the family dimension is \(r+q\), with \(q\) parameters of complete linear systems. Generic constancy of the fiber dimension gives the same speciality index.
\item \(i=0,\omega>0,\epsilon=0\): the family dimension is again \(r+q\). The image in the Picard variety has dimension at most \(q\); semicontinuity gives generic fiber dimension at most \(r\). Equality of total dimensions forces both bounds to be equalities, so the generic superabundance remains \(\omega\).
\item \(i=0,\omega=\epsilon>0\): the family dimension is \(r+q-\epsilon\). Its image dimension can lie between \(q-\epsilon\) and \(q\), while generic linear-system dimension lies between \(r-\epsilon\) and \(r\). The extreme alternatives described by Enriques are compatible with this formula.

\end{enumerate}
The family-completeness premise on p.~351 is indispensable. This passage does not assert it for all families; it explicitly retreats from the earlier universal claim.

\subsection{The ruled quintic and the two components}\label{cp2-ix-7-4}

On the normalization of the ruled quintic \(F_5\), the base has genus two, so \(p_g=0,p_a=-2,q=2\). The hyperplane divisor \(C\) has \(C^2=5\), genus two, \(K_XC=-3\), and \(\chi(\mathcal O_X(C))=3\). The displayed \(r=3\) gives \(h^0=4\) and \(\omega=1\). Its normal degree is five, so \(h^1(N)=0\) and \(h^0(N)=4\); thus \(\delta=1\), exactly as stated. The divisor family has dimension four, although its general members lie in two-dimensional complete linear systems varying over a two-dimensional Picard component. A three-dimensional special linear system is a jumping fiber, not evidence for a one-dimensional class parameter.

Adding two ruling fibers produces the degree-nine model \(F_9\) in \(\mathbb P^6\). The special pair of incident generators produces the node used in the projection back to \(F_5\). A second four-dimensional family arises from hyperplanes through this node and one ruling generator: it has one parameter of classes and three-dimensional linear systems. The pair of preimages \(A,B\) of the node imposes only one condition on the special system and two on a general twist. This is the mechanism of ``neutral'' conditions and the meeting of distinct divisor components.

There is a visible omission in the p.~353 residual formula. The prose says to subtract a ruling generator after imposing \(A,B\), but the displayed expression \(\vert C+\bar a+\bar b-A-B\vert \) omits that generator. On the blowup at \(A,B\), its displayed square is \(9-2=7\); subtraction of a ruling fiber is needed to get square five and the stated \(g^3_5\). Thus the displayed residual system lacks the ruling generator required by the stated dimension and degree.

\subsection{The cone examples and the precise meaning of exorbitance}\label{cp2-ix-7-5}

Let \(B\subset\mathbb P^2\) be a smooth plane curve of degree \(n\geq3\), genus \((n-1)(n-2)/2\), and \(L=\mathcal O_B(1)\). On the standard ruled resolution of its cone, let \(E\) be the negative section with \(E^2=-n\). The hyperplane class is \(H=E+f^*L\), with \(H^2=n\) and \(h^0(H)=h^0(L)+h^0(\mathcal O_B)=4\). For a nontrivial degree-zero twist \(\alpha\), the section contributed by \(H^0(\alpha)\) disappears; effective divisors are the vertex section plus the fibers over a divisor in \(\vert L\otimes\alpha\vert \).

For \(n=3\), the generic fiber linear system has dimension two and the class locus dimension one. For \(n=4\), these dimensions are one and three. For \(n\geq5\), the effective class locus \(W_n(B)\) has dimension \(n\) and its general system is zero-dimensional. These are exactly the counts on p.~353. ``Contained'' is correct for the class of \(H\) in the closure of effective classes; it does not say that every hyperplane section belongs to the closure of the generic effective divisors. This is the geometric content of an exorbitant linear system.

\section{Il sistema paracanonico}\label{cp2-ix-8}
\BookPages{sec.IX.8}{354}{The paracanonical system}

\subsection{The general formula and the extension of a section}\label{cp2-ix-8-1}

The paracanonical component is \(\operatorname{Pic}^{K_X}(X)\). For \(\alpha\ne\mathcal O_X\) in \(\operatorname{Pic}^0(X)\),
\[
h^2(K_X\otimes\alpha)=h^0(\alpha^{-1})=0.
\]
Indeed, an effective nonzero divisor with numerically trivial class would have positive intersection with an ample divisor, a contradiction. Hence
\begin{equation*}\label{cp2-ix-eq6}
h^0(K_X\otimes\alpha)=\chi(\mathcal O_X)+h^1(K_X\otimes\alpha),\qquad
\dim\vert K_X\otimes\alpha\vert =p_a+h^1(K_X\otimes\alpha).
\tag{IX.6}
\end{equation*}
If \(p_a\geq0\), every nontrivial twist is effective. At the canonical class itself, \(h^2(K_X)=1\), so the inequality of \S~2 does not apply there with \(i=0\). Formula (IX.6), rather than that substitution, establishes the p.~354 effectivity assertion.

For the sufficiently positive auxiliary \(C\), the adjoint system has dimension \(p_a+\pi-1\), and its image on \(C\) is a canonical subseries of dimension \(\pi-1-q\). The group \(G=C\cap K_X\) has degree \(2\pi-2-n\). The older proof assumes that every canonical divisor can be reached as a limit from any nearby paracanonical linear system, so that arbitrary normal directions are represented by nearby residual canonical curves. Pages 354--355 correctly reject this: a smaller nearby linear system can specialize to a proper subsystem of \(\vert K_X\vert \). The predicted universal dimension \(2p_g-p_a-1\) is therefore not established.

\subsection{What generic vanishing proves, and what the source conjectures}\label{cp2-ix-8-2}

The source calls the alternative dimension \(p_g\) probable under \(q>1,p_a\geq0\), and smooth irreducible canonical curves. It is not stated as a proved theorem. Under the additional hypothesis of \textbf{maximal Albanese dimension}, generic vanishing gives
\[
h^i(K_X\otimes\alpha)=0\quad(i>0)
\]
for general \(\alpha\). The main paracanonical component then has dimension
\[
\chi(\mathcal O_X)-1+q=p_g.
\]
This is an appropriate modern theorem explaining the symmetric-square examples, with the Albanese hypothesis retained (Green \& Lazarsfeld, 1987; Mendes Lopes et al., 2013). Generic vanishing is not a theorem for all irregular surfaces merely because their canonical system has a smooth irreducible member.

\textbf{A counterexample to the conjecture as literally phrased.} Let \(B\) have genus \(b>1\), put \(Y=B\times\mathbb P^1\), and choose
\[
L=A\boxtimes\mathcal O_{\mathbb P^1}(d),\qquad
a=\deg A\gg0,\quad d\geq3.
\]
Let \(\pi:X\to Y\) be the smooth double cover branched over a general member of \(\vert 2L\vert \). The standard double-cover algebra is
\[
\pi_*\mathcal O_X=\mathcal O_Y\oplus L^{-1},\qquad
K_X=\pi^*(K_Y+L).
\]
Künneth gives \(H^1(Y,L^{-1})=0\), hence \(q(X)=b\). Also
\[
p_g(X)=h^0(Y,K_Y+L)=(a+b-1)(d-1).
\]
The bundle \(K_Y+L=(K_B+A)\boxtimes\mathcal O(d-2)\) is ample and globally generated; a general member of its pullback canonical system is smooth, and connectedness of an ample divisor makes it irreducible. The pullback identifies \(\operatorname{Pic}^0(B)\) with \(\operatorname{Pic}^0(X)\): it is injective, and dimensions are equal. For every \(\alpha\in\operatorname{Pic}^0(B)\),
\[
h^0(X,K_X\otimes f^*\alpha)=(a+b-1)(d-1)=p_g(X).
\]
The dimensions are constant because \(\deg(K_B+A)\) is above the special range. Consequently the paracanonical family has dimension \(p_g+b-1>p_g\). These examples have \(p_a=p_g-b\geq0\) and the source's stated irreducibility properties. The missing maximal-Albanese-dimension hypothesis is therefore substantive, not cosmetic.

\subsection{Symmetric squares: the cases \texorpdfstring{$q=3,4,5$}{q=3,4,5} are computable}\label{cp2-ix-8-3}

Let \(X=B^{(2)}\), where \(B\) is a smooth curve of genus \(g\geq3\). Then
\[
q=g,\quad p_g=\binom g2,\quad
p_a=\frac{g(g-3)}2,\quad
\chi(\mathcal O_X)=\binom{g-1}{2},\quad
K_X^2=(g-1)(4g-9).
\]
For a degree-zero line bundle \(\alpha\) on \(B\), the determinant-tautological description gives
\begin{equation*}\label{cp2-ix-eq7}
H^0(X,K_X\otimes\alpha^{(2)})
\cong\bigwedge\nolimits^2 H^0(B,K_B\otimes\alpha).
\tag{IX.7}
\end{equation*}
For \(\alpha\ne\mathcal O_B\), curve Riemann--Roch gives \(h^0(K_B\otimes\alpha)=g-1\) and \(h^1=0\). Thus the paracanonical linear systems have dimension \(p_a\), and their total main component has dimension \(p_g\). This directly answers the source's questions about completeness of the trace constructions. Sheridan (2022; author manuscript, \S~1 and Example 1.3) supplies the determinant construction and a modern description of these divisor components.

For \(g=3\), the general paracanonical system consists of one divisor, with a three-dimensional family of classes; \(\vert K_X\vert \) has dimension two. The source's \(K_X^2=6\), canonical-curve genus seven, and Clifford obstruction to a nonhyperelliptic \(g^3_6\) are consistent. For \(g=4\), the general system is \(\mathbb P^2\), with four parameters of classes, giving dimension six. The canonical \(\mathbb P^5\) is an extra component; its intersection with the main component is the Plücker quadric \(\operatorname{Gr}(2,4)\). Nondecomposable two-forms explain why a general canonical divisor does not deform out of \(\vert K_X\vert \). For \(g=5\), the general paracanonical system is \(\mathbb P^5\), with five class parameters, giving dimension ten. Pencils in a four-dimensional space of sections form \(\operatorname{Gr}(2,4)\), a quadric that spans \(\mathbb P(\bigwedge^2\mathbb C^4)=\mathbb P^5\); the complete system is larger than just its decomposable trace divisors.

There is a separate slip in the explanation on p.~356: the printed text says that the chord surface belonging to a ``special linear complex'' cannot occur as a paracanonical limit. With the standard classical identification of a linear complex with an alternating form on the four-dimensional canonical section space, a special complex has rank two, hence is decomposable. These are exactly the points of \(\operatorname{Gr}(2,4)\), the limit locus just described. It is the general \textbf{nonspecial}, rank-four complex that lies outside the main component. Thus the asserted exorbitance of the whole canonical system is correct, but the special/nonspecial description of the excluded members is reversed. The correction concerns that explanation, not the dimension six or the existence of the extra canonical component.

One can also see the parity phenomenon directly. A canonical two-form \(s\) induces, by cup product and duality, an alternating map \(H^1(\mathcal O_X)\to H^1(K_X)\). Its kernel determines the normal-series deficiency. An odd-dimensional alternating matrix has nontrivial kernel; an even-dimensional one may be invertible. This explains why deficiency one is plausible in the odd-\(q\) examples but cannot be asserted for every canonical divisor with even \(q\).

\subsection{Elliptic surfaces: two numbers on pp.~356--357}\label{cp2-ix-8-4}

On p.~356 a canonical curve is said to be composed of \(p_g-1\) elliptic fibers; this is the projective dimension, not the degree on the base. A simple subclass shows the difference. Let \(f:X\to B\) be a relatively minimal elliptic surface with section, \(\chi(\mathcal O_X)>0\), and fundamental line bundle \(\mathcal L\) of degree \(\chi(\mathcal O_X)\). Then
\begin{equation*}\label{cp2-ix-eq8}
K_X=f^*(K_B+\mathcal L),\qquad
q=g(B),\qquad
\deg(K_B+\mathcal L)=2q-2+\chi(\mathcal O_X)=p_g+q-1.
\tag{IX.8}
\end{equation*}
For every \(\eta\in\operatorname{Pic}^0(B)\), this base line bundle has degree greater than \(2q-2\), so
\[
h^0(K_X\otimes f^*\eta)=p_g,\qquad
\dim\vert K_X\otimes f^*\eta\vert =p_g-1.
\]
The total dimension is therefore \(p_g-1+q=2p_g-p_a-1\), including when \(p_a=0\). Formula (IX.8) is the canonical-bundle formula, not an inference from the desired dimension (Schütt \& Shioda, 2010, Theorems 6.8 and 6.12).

Page 357 instead puts \(2q-2=2p_g-2\) fibers in the \(p_a=0\) canonical divisor and lowers the generic linear-system dimension to \(p_g-2\). This leaves out the fundamental line bundle \(\mathcal L\), of degree one. For example, take an elliptic base \(B\), \(\deg\mathcal L=1\), and a general Weierstrass equation with coefficients in \(\mathcal L^4,\mathcal L^6\). Its minimal smooth surface has \(p_g=q=1,p_a=0\), canonical divisor one fiber, and a one-dimensional family of unique paracanonical divisors. The count on p.~357 gives total dimension zero. This example has no multiple fibers; in a more general elliptic fibration, multiple fibers add further terms to the canonical bundle and have to be treated separately.

The final observation on p.~357, that \(K_X\cong\mathcal O_X\) and \(p_g=1\) cannot coexist with \(q=1\), is correct. Choose an ample smooth \(C\). Then \(N_C=K_C\), and for a nontrivial \(\alpha\in\operatorname{Pic}^0(X)\), vanishing gives \(h^0(C+\alpha)=\pi\) if \(q=1\). Restriction is injective because \(h^0(\alpha)=0\). For sufficiently ample \(C\), restriction of \(\alpha\) remains nontrivial, so \(K_C\otimes\alpha\vert _C\) is a noncanonical degree-\(2\pi-2\) line bundle with only \(\pi-1\) sections. This contradiction makes the source's short curve-theoretic proof rigorous.

\section{Digressione sulle varietà abeliane}\label{cp2-ix-9}
\BookPages{sec.IX.9}{357}{Digression on abelian varieties}

A modern abelian variety is a connected projective algebraic group. Analytically it is a complex torus \(\mathbb C^q/\Lambda\), with \(\Lambda\) a lattice of rank \(2q\), admitting a positive integral Riemann form. The polarization/algebraicity condition matters: a general complex torus is not projective. Enriques includes algebraicity and nondegeneracy in his definition, but the phrase ``\(2q\)-periodic functions'' alone would not be a sufficient modern definition.

Translations form a simply transitive group: exactly one translation sends a specified point to another. On a Picard torsor, residual involutions have the form \(x\mapsto a-x\), and their even products are translations. The \textbf{mixed} group containing translations and these inversions is not simply transitive in the literal modern sense. Both a translation and an inversion send any given point to a prescribed target; inversions have fixed points satisfying \(2x=a\). Thus ``simply transitive'' on p.~357 is accurate for the connected translation subgroup, not for the whole mixed group.

The variety of effective degree-\(g\) divisors \(B^{(g)}\) is birational to \(\operatorname{Pic}^g(B)\); it is not generally itself an abelian variety. The Abel map contracts special complete linear systems. Enriques's ``exceptional variety'' belongs to the symmetric-product model, whereas the nonsingular Jacobian has no such exceptional divisor and has a regular translation action. Keeping these models separate resolves much of the apparent tension between ``without exception'' and later contractions.

The reducible-period discussion expresses the existence of an abelian subvariety of a Jacobian and its complementary factor \textbf{up to isogeny}. For a polarized abelian variety \(A\) and subvariety \(B\), the connected kernel of the dual map associated to the polarization supplies a complementary \(B'\) such that \(B\times B'\to A\) is finite and surjective. It need not be a product isomorphism (Milne, 2008, I, Proposition 10.1).

Restriction from \(X\) to a sufficiently ample smooth curve embeds \(\operatorname{Pic}^0(X)\) in its Jacobian. Every complex abelian variety also arises as a Picard variety of a smooth projective surface: for dimension at least two take a smooth complete-intersection surface in its dual and apply weak Lefschetz; in dimension one take the dual elliptic curve times \(\mathbb P^1\). Cutting further to a sufficiently ample curve and dualizing the resulting Jacobian quotient gives an embedding into a Jacobian. This supplies the content of the ``Torelli theorem'' named here; it is not the modern Torelli assertion that a polarized Jacobian determines its curve.

The proof on p.~359 is a geometric precursor of the polarization map
\[
\phi_L:A\longrightarrow\widehat A,\qquad
a\longmapsto t_a^*L\otimes L^{-1}.
\]
For ample \(L\), this is an isogeny. Thus the translation orbit of a sufficiently general divisor maps finitely to its linear-equivalence classes, and the number \(s\) in the text is the order of the finite kernel. A positive-dimensional connected subgroup cannot act nontrivially through projective transformations on a fixed complete linear system: a homomorphism from a proper connected group to the affine group \(\operatorname{PGL}\) is constant. The source's fixed-point argument gestures toward this fact but presupposes algebraicity and regularity of the action. More explicitly, \(\deg\phi_L=(L^q/q!)^2\); for an elliptic curve and a degree-\(d\) line bundle it is \(d^2\).

Pages 360--361 prove that a connected finite unramified cover of an abelian variety is again abelian. In the complex setting, this has a direct complete proof: if \(A=\mathbb C^q/\Lambda\), a connected finite covering corresponds to a finite-index sublattice \(\Lambda'\subset\Lambda\). Its total space is \(\mathbb C^q/\Lambda'\); pullback of a polarization makes it projective. Choosing an origin makes the covering an isogeny. All translations lift, and the deck group is finite abelian.

The source's monodromy argument is sound in outline once this covering-space setup is supplied. Its final commutator calculation is also correct: if \(T\Pi T^{-1}=\Pi\Omega\) and \(\Omega\) lies in a finite deck group, then \(\Omega\) is constant as \(T\) varies in a connected group. At the identity it is \(1\); therefore the lifted translations commute. This does not establish connectedness or a group law from a bare multivalued rational correspondence without the earlier covering assumptions.

\section{Segue: il genere delle varietà abeliane}\label{cp2-ix-10}
\BookPages{sec.IX.10}{361}{Continued: the genus of abelian varieties}

Let \(B\) be a smooth curve of genus \(p\), and let \(B^{(q)}\) denote its \(q\)-th symmetric product. The claim concerns \(1\leq q\leq p\), and the notation \(J_q\) in the source here denotes this symmetric product, not an abelian variety of dimension \(q\).

For a \(q\)-dimensional subspace \(W\subset H^0(B,K_B)\), evaluate sections on a divisor \(\xi\) of degree \(q\). The determinant of
\[
W\longrightarrow H^0(\xi,K_B\vert _\xi)
\]
vanishes exactly when \(\xi\) lies in a member of the associated \(g^{q-1}_{2p-2}\). Its divisor is the determinant-tautological divisor \(N_{K_B}\), and
\begin{equation*}\label{cp2-ix-eq9}
N_{K_B}=K_{B^{(q)}},\qquad
H^0(B^{(q)},K_{B^{(q)}})\cong\bigwedge\nolimits^qH^0(B,K_B).
\tag{IX.9}
\end{equation*}
One can verify the canonical identification locally off the diagonals by writing the determinant of the differentials at the \(q\) points; the alternating determinant cancels the quotient ramification along the diagonals and extends across collisions. This provides a precise construction of the canonical divisor described in the text.

For \(q=2\), the coordinate curve \(M_A=A+B\) is isomorphic to \(B\), has normal bundle \(\mathcal O_B(A)\), and self-intersection one. Adjunction gives
\[
K_{B^{(2)}}\vert _{M_A}=K_B-A.
\]
The divisor cut by the chosen canonical pencil consists of the \(2p-3\) points other than \(A\) in its member through \(A\). The missing point \((A,A)\) is the characteristic point of the moving coordinate curves. Thus the source's intersection calculation correctly identifies the adjunction residual.

For the induction, \(M_{q-1}=A+B^{(q-1)}\) has normal divisor \(M_{q-2}\), and
\[
K_{B^{(q)}}\vert _{M_{q-1}}=K_{M_{q-1}}-M_{q-2}.
\]
This is the clean line-bundle statement behind the generalization of the ``third equivalence criterion.'' The source gives a sketch of that generalization, not a proof of the criterion in every dimension. Two letters have to be changed: on p.~362 the variety called the image of \(g^{q-1}_{2p-2}\) should be \(K_{q-1}\), although it prints \(M_{q-1}\); on the first line of p.~363 the restriction is to \(M_{q-1}\), not the printed \(M_{q-2}\).

For \(q=p\), (IX.9) gives \(h^0(K_{B^{(p)}})=1\). Its canonical divisor is the exceptional divisor of the Abel map \(B^{(p)}\to J(B)\). The canonical bundle on the Jacobian itself is trivial. These are compatible statements on different birational models.

The extension to all abelian varieties has an immediate proof independent of the symmetric-product model. Translation identifies every tangent space with \(T_0A\), so
\[
T_A\cong\mathcal O_A^{\oplus q},\qquad
\Omega_A^1\cong\mathcal O_A^{\oplus q},\qquad
K_A\cong\mathcal O_A.
\]
Because \(A\) is connected and projective, \(h^0(\mathcal O_A)=1\), hence its geometric genus \(h^0(K_A)\) is one. An étale isogeny preserves this canonical triviality. This validates the conclusion on p.~363 without treating contractions on a symmetric product as if they occurred on an abelian variety.

The alternative genus-two argument on p.~364 is geometrically informative but abbreviated. A base-point-free degree-four pencil on a genus-two curve has ten simple branch points. Its unordered-pair trace curve is a degree-six cover of \(\mathbb P^1\); a transposition of four letters acts on their six two-element subsets as two transpositions, so it gives two simple ramification points. Riemann--Hurwitz yields
\[
2g(L)-2=-12+20=8,\qquad g(L)=5.
\]
On the minimal abelian surface, its divisor class is a translate of \(2\Theta\), with square eight. The net in the construction has two simple base points, leaving effective intersection degree six. The complete normal line bundle on a smooth \(L\) is \(K_L\). These statements justify the source's genus and degree counts. They should not be read as saying that a two-dimensional linear net by itself cuts the entire four-dimensional canonical series: its tangent image and the complete normal series are distinct. The auxiliary \(g^2_6\) completed in \(A+B+g^2_6\subset g^4_8\) likewise must be distinguished from the pencil cut by the net's other members. The source invokes Zeuthen's correspondence formula rather than writing this ramification calculation.

\section{Fascio irrazionale sopra le superficie di genere geometrico nullo}\label{cp2-ix-11}
\BookPages{sec.IX.11}{365}{The irrational pencil on surfaces of geometric genus zero}

\subsection{Surfaces in abelian varieties, and the hypothesis that a generalization needs}\label{cp2-ix-11-1}

If a smooth surface maps generically finitely onto a two-dimensional subvariety of an abelian variety, it has a nonzero holomorphic two-form. At a point where the differential has rank two, choose two invariant one-forms whose restrictions are independent. Their wedge pulls back nontrivially. After resolving a singular subvariety, the same argument applies. This proves the p.~365 conclusion \(p_g>0\) directly.

The translation orbit of a surface in a \(q\)-dimensional abelian variety has dimension at least \(q-2\), since its stabilizer has dimension at most two. This dimension estimate is correct. The broader assertion that a family of surfaces of dimension at least \(q-2\) in \textbf{any} \(q\)-fold of positive geometric genus must have members of positive geometric genus requires an additional coverage/characteristic-rank hypothesis.

\textbf{A counterexample to the unrestricted generalization.} Let \(V=S\times T\), where \(S,T\) are projective K3 surfaces and \(S\) contains a smooth rational curve \(R\). Let \(D\) vary in a sufficiently large complete linear system on \(T\). The surfaces \(R\times D\) form a family of dimension at least two, while \(p_g(R\times D)=0\). Yet \(h^0(K_V)=1\). The family fills only \(R\times T\), not \(V\). This violates the general statement as literally phrased.

A sufficient corrected hypothesis is that the evaluation map of a family of smooth surfaces dominates the ambient smooth \(q\)-fold and has normal characteristic rank \(q-2\) at a general point. Contract a nonzero ambient \(q\)-form with \(q-2\) independent characteristic sections. Adjunction gives a nonzero two-form on a general member. Translation families satisfy this condition; an arbitrary large family need not. The source's induction uses this rank when it assumes the one-parameter subfamilies sweep genuine threefolds and the successive families sweep the ambient variety.

\subsection{A complete modern proof of the \texorpdfstring{$p_g=0$}{pg=0} pencil theorem}\label{cp2-ix-11-2}

Suppose \(p_g(X)=0\) and \(q>0\). Let \(a:X\to A=\operatorname{Alb}(X)\). Its image cannot be two-dimensional, by the preceding wedge-of-one-forms argument. It cannot be a point, because pullback identifies invariant one-forms on \(A\) with all holomorphic one-forms on \(X\). Thus its image is a curve. Stein factorization gives a morphism
\[
f:X\longrightarrow B
\]
with connected fibers and smooth projective base \(B\).

Pullback of one-forms gives \(g(B)\leq q\). Conversely, the Albanese image generates \(A\), so the induced \(J(B)\to A\) is surjective, giving \(q\leq g(B)\). Therefore
\begin{equation*}\label{cp2-ix-eq10}
g(B)=q=-p_a.
\tag{IX.10}
\end{equation*}
This proves the required irrational pencil. The genus in the theorem is the genus of the base, not the genus of its moving curves. If there were two independent connected pencils over positive-genus curves, the product map would be generically finite onto the product of the bases. Pullback of the tensor products of their one-forms would give nonzero two-forms on \(X\), contrary to \(p_g=0\). Thus the Albanese pencil is unique up to an isomorphism of its base.

The converse sentence on p.~366 prints \(p_a=0\); it must read \(p_g=0\). With \(p_a=0\) and \(p>0\), the stated conclusion \(p_a=-p\) could not hold. Under \(p_g=0\), a connected irrational pencil is the Albanese pencil and has genus \(q\), so the converse is correct.

\subsection{The original incidence proof, pp.~366--368}\label{cp2-ix-11-3}

For a one-parameter family of curves of index \(i>2\), let \(C_i(x)\) be the sum of the \(i\) members through \(x\). The source distinguishes the dimension of the image of \(x\mapsto[C_i(x)]\) in the appropriate Picard/Jacobian variety:

\begin{itemize}
\item Dimension zero: the sums are linearly equivalent. The cited Severi--Castelnuovo correspondence criterion implies that the original family has constant linear class, so it is contained in a linear system.
\item Dimension one: fibers of the class map give an irrational pencil. Restrictions of the original curves to a general fiber have constant class; their differences are vertical, and the earlier equivalence criterion expresses them as differences of fibers.
\item Dimension two: the map is generically finite onto a surface in an abelian variety, forcing \(p_g>0\).

\end{itemize}
For \(p_g=0\), an inequivalent family therefore yields the middle case. The rank-zero and vertical-equivalence steps are applications of the earlier chapter's equivalence criteria, not proved afresh here. In particular, reducible singular fibers require care: their components form a discrete lattice of divisor classes. A connected algebraic family cannot vary its discrete component class, but this does not by itself make two named effective components literally identical. The \(K_1=\bar K_1\) line on p.~367 abbreviates this cancellation in a class calculation.

The displayed equalities in this argument are statements of linear equivalence, even where the book uses an ordinary equals sign. Modern notation \(C+\sum K\sim C_0+\sum K'\) prevents confusion with equality of effective divisors.

On p.~368 the book excludes a base of genus $p<-p_a$ by constructing a second irrational pencil, and a surface with two irrational pencils by means of their canonical groups. Both steps agree with (IX.10) and with the argument on two independent pencils above. In the historical note that follows, the transcendental argument is the same wedge obstruction: functionally independent first-kind integrals would produce a nonzero two-form; otherwise their level sets yield the Albanese pencil.

\section{Nota sulle superficie di irregolarità uno}\label{cp2-ix-12}
\BookPages{sec.IX.12}{369}{Note on surfaces of irregularity one}

For every smooth projective complex surface with \(q=1\), the Albanese variety is an elliptic curve and its image is the whole curve. The Albanese morphism has connected fibers. To see this, factor through a smooth curve \(B\). Since \(g(B)\leq q=1\) and \(B\to\operatorname{Alb}(X)\) is nonconstant, \(B\) has genus one. The universal property yields a reverse homomorphism from \(\operatorname{Alb}(X)\) to \(B\) splitting the finite map; this forces that finite map to be an isomorphism. Thus the pencil is over an elliptic base, with fiber genus \(\pi\geq0\) unrestricted.

Moreover \(f^*:\operatorname{Pic}^0(B)\to\operatorname{Pic}^0(X)\) is an isomorphism. If \(C,C_0\) are algebraically equivalent divisors, their difference is
\begin{equation*}\label{cp2-ix-eq11}
\mathcal O_X(C-C_0)=f^*\mathcal O_B(b-b_0),
\qquad C\sim C_0+F_b-F_{b_0}.
\tag{IX.11}
\end{equation*}
Fibers here mean the full scheme-theoretic fibers, including multiplicities. This is the exact content of the final assertion about continuous systems. It does not say that every twist is effective or that all effective representatives belong to one irreducible divisor component. The formula concerns line-bundle classes and is compatible with exorbitance.

Printed p.~370 is blank apart from marks and a handwritten folio. It contributes no mathematical claim.

\Entry{comm}{14}\chapter{Le superficie di genere geometrico nullo}
\label{cp2-x}\ChapterEnglish{Surfaces of geometric genus zero}

\section{Introduzione}
\label{cp2-x-1}
\BookPages{sec.X.1}{371}{Introduction}

The programme on pp.~371--372 has two logically different outcomes. The criteria for ruledness, and the description of the seven bielliptic families at the end of the chapter, are valid with the hypotheses and repairs explained below. The assertion between them, that every nonruled surface with $p_g=0$ and $p_a=-1$ has a one-dimensional elliptic group of automorphisms, does not hold in general: Section~11 does not take into account the elliptic fibrations whose monodromy does not consist of translations. A free quotient constructed in Section~\ref{cp2-x-11} has $p_g=0$, $q=1$, $K_X^2=0$, and Kodaira dimension one, but no nonzero vector field. So Sections~11--13 do not describe all of these surfaces; the plurigenus criterion in Section~14 is not affected.

As before, $X$ denotes a smooth connected projective surface over $\mathbb C$, $p_g=h^0(X,K_X)$, $q=h^1(X,\mathcal O_X)$, $p_a=p_g-q$, and $P_m=h^0(X,mK_X)$. We use $\sim$ for linear equivalence and $\equiv$ for numerical equivalence. Enriques's $p^{(1)}$ is $K_{X_{\min}}^2+1$ when it is the absolute linear genus; his relative linear genus belongs to the particular model. His fibre letter $K$ will generally be replaced by $H$ or $F$, so that it cannot be mistaken for $K_X$. A ``fascio ellittico'' means a pencil with an elliptic \emph{parameter curve}; its members can have any genus. Conversely, a ``fascio lineare di curve ellittiche'' has base $\mathbb P^1$ and genus-one general fibre. These two uses of ``elliptic'' govern nearly every distinction below.

The input from Chapter~IX is precise: if $p_g=0$ and $q>0$, the Albanese map has one-dimensional image, its connected-fibre factorization has base genus $q$, and two independent irrational pencils would force $p_g>0$. These are the Albanese and independence-of-pencils results of Chapter~IX. Enriques proposes to use them first to show that $q>1$ forces ruledness, and then to handle $q=1$ by constructing a second pencil. The first conclusion is valid. The second is valid when the Albanese fibres have genus greater than one, but fails in the genus-one case as printed.

\section{Le superficie contenenti un sistema di curve di genere \texorpdfstring{$\pi$}{π} e di grado \texorpdfstring{$n>2\pi-2$}{n>2π−2}}
\label{cp2-x-2}
\BookPages{sec.X.2}{372}{The surfaces that contain a system of curves of genus $\pi$ and degree $n>2\pi-2$}

\subsection{The criterion and the successive adjoints, pp.~372--374}

Let $C$ be a general integral member of a moving system, with $C^2=n$ and arithmetic genus $p_a(C)=\pi$. Adjunction gives
\[
 K_X\cdot C=2\pi-2-n.
\]
Thus the numerical hypothesis is $K_X\cdot C<0$. The intersections of $C$ with its successive adjoint classes are
\[
 (C+jK_X)\cdot C=n+j(2\pi-2-n),\qquad j\geq1,
\]
which yields exactly the printed sequence $2\pi-2$, $4\pi-4-n$, $6\pi-6-2n$, and so on. Since $C$ is nef, an effective class cannot have negative intersection with it. The adjoint sequence must therefore terminate. For the same reason $mK_X$ cannot be effective for any $m>0$, so all plurigenera vanish. This last point supplies the justification for the passage to $p_g=0$ that is compressed in the text.

The regular case is Castelnuovo's rationality criterion, already treated in Chapter~VI, ``Il criterio di razionalit\`a''. Enriques's citation on p.~372 points to Chapter~V, \S~4, although the developed criterion belongs to the later discussion as well. In the irregular case one has an Albanese pencil $f:X\to B$ with $g(B)=q$. The text studies the last nonempty adjoint and distinguishes $q>1$ from $q=1$.

For $q>1$, an integral horizontal component $D$ mapping to $B$ with degree $d\geq2$ satisfies Riemann--Hurwitz:
\[
 g(\widetilde D)\geq d(q-1)+1>q.
\]
This is a correct obstruction to the proposed terminal adjoint. However, the preceding assertions that $C\cdot H>1$, and that a reducible terminal adjoint has a component meeting $H$ at least twice, do not follow from the twists $C+f^*\alpha$, $\alpha\in\operatorname{Pic}^0(B)$, alone. One must control effectivity, dimensions, and the horizontal components throughout the adjunction process. The text gives the classical continuous-system argument in compressed form; it does not give those controls.

For $q=1$, the residual possibility is a family of elliptic curves. Enriques says that a family of positive self-intersection gives rational curves by taking intersections of equivalent pairs, and reduces self-intersection $\nu>1$ to $\nu=1$ by imposing $\nu-1$ points. The intended parameter curve for the pairs is a complete $g^1_2$ on an elliptic curve, hence $\mathbb P^1$. It is not the whole symmetric square of the elliptic parameter curve. Existence and irreducibility after the point conditions, and the assertion that the intersection construction sweeps the surface, require justification. The recollection on p.~376 identifies the intended $g^1_2$ argument but does not fill all of these family-theoretic steps. The proof should consequently be classified as a sketch of a correct theorem.

\begin{theorem}
\label{cp2-x-negative-canonical}
If a smooth projective complex surface contains an integral curve $C$ which is not a $(-1)$-curve and satisfies $K_X\cdot C<0$, then it is birational to a ruled surface. In particular, the moving-system criterion of pp.~372--374 is valid.
\end{theorem}

Here the genus in the equivalent inequality $C^2>2p_a(C)-2$ is arithmetic genus. Replacing it by the geometric genus of a singular curve is not legitimate. The hypothesis excluding an exceptional curve is also essential: blowing up a nonruled surface supplies a $(-1)$-curve with negative canonical intersection.

A short modern proof uses the minimal-model result established in Chapter~VI, \S~1, rather than trying to complete every moving-system construction. Suppose that $X$ is nonruled, and contract it to a minimal surface $\mu:X\to Y$. Then $K_Y$ is nef and
\[
 K_X=\mu^*K_Y+E
\]
with $E$ an effective exceptional divisor. Any integral curve outside $\operatorname{Supp}E$ has nonnegative intersection with both terms. A curve in the exceptional locus is smooth rational and has negative self-intersection. By adjunction, its canonical intersection is $-2-C^2$, which is negative only when $C^2=-1$. This proves the assertion. The minimal-model input, including the nefness of $K_Y$ in the nonruled case, is the substantive modern theorem; the argument is not an independent proof of it. See the treatment of minimal models in the earlier chapters and Beauville (1978).

\subsection{A single curve, exceptional curves, and the historical outline, pp.~374--376}

The extension from a system of dimension at least two to a single curve is explicitly made in the book. For $sC$ the arithmetic quantities are
\[
 p_a(sC)=s\pi+\frac{s(s-1)}2n-s+1,\qquad (sC)^2=s^2n,
\]
and
\[
 (sC)^2-2p_a(sC)+2=s(n-2\pi+2)>0.
\]
The Riemann--Roch estimate printed on p.~374 follows once $h^2(\mathcal O_X(sC))=0$. When $C^2>0$, the curve is nef and big, and this vanishing holds for sufficiently large $s$: an ample intersection excludes the effectivity of $K_X-sC$. The growing spaces of sections then produce moving divisors. Riemann--Roch alone does not prove that every $|sC|$ is irreducible or has no fixed components. The modern proof of Theorem~\ref{cp2-x-negative-canonical} avoids that unnecessary strengthening.

If $\pi=0$, the inequality gives $n\geq-1$. Excluding a $(-1)$-curve leaves $n\geq0$. The borderline case $n=0$ consists of a smooth rational curve of self-intersection zero; its deformation or linear-system argument gives a rational fibration. This is the exact reason that the exceptional-curve exclusion matters. If there are infinitely many exceptional curves, the surface is ruled. Indeed, a nonruled surface has only finitely many $(-1)$-curves, since they belong to the finite exceptional locus over its minimal model. It does not say that every ruled surface has infinitely many of them.

The book itself calls the outline on p.~375 incomplete. For a terminal adjoint of genus $\pi$, dimension $r$, degree $n$, and nodal-fibre number $\delta$, the displayed relation and Riemann--Roch give
\[
 \delta-n-4\pi=-12q-p^{(1)}+9,
 \qquad r\geq n-\pi+1-q,
\]
whence
\[
 5\pi+r\geq11q+p^{(1)}-8+\delta.
\]
Here $p^{(1)}$ is the relative linear genus of the surface, as the note on p.~375 says, and the same number has to be used throughout the calculation.

The subsequent bound $r\geq3\pi-5$ is part of an omitted case analysis, not a freestanding rationality criterion for arbitrary systems. Without that context it does not hold: a genus-two polarization on a K3 surface has $r=2\geq1=3\pi-5$. The book itself warns that the cases $q<3$ need special treatment. Consequently one should retain the argument as a historical sketch with its stated restrictions, and use the proved negative-canonical-intersection criterion for the conclusion.

Enriques attributes the original adjunction criterion to Castelnuovo--Enriques (1901), the simpler pencil-based presentation to Enriques--Campedelli (1934), and the single-curve extension to Campedelli (1933), with the titles given on pp.~374--376. The terminal conclusion, $p^{(1)}\geq1$ for the minimal nonruled model, means precisely $K_{X_{\min}}^2\geq0$.

\section{Lemma sulle curve riducibili di un fascio}
\label{cp2-x-3}
\BookPages{sec.X.3}{376}{Lemma on the reducible curves of a pencil}

\subsection{The local contribution, pp.~376--378}

Let $f:X\to B$ be a fibration with connected fibres and smooth general fibre of genus $g$. For a possibly nonreduced fibre $F$, define
\[
 \delta(F)=e(F_{\mathrm{red}})-(2-2g).
\]
This is the local contribution to the topological Euler characteristic, hence to the Zeuthen--Segre invariant. On a minimal nonruled surface, Enriques asserts $\delta(F)\geq0$, with equality for a degenerate fibre only when it is a multiple of a smooth elliptic curve. The assertion is correct. The restriction to a minimal nonruled model, or an equivalent relative-minimality hypothesis with the appropriate positivity argument, is doing work here.

For a simple normal crossings fibre $F=\sum m_iD_i$ with smooth components of genus $g_i$, the expression underlying the calculation on p.~377 is
\[
 \delta(F)=\sum_i(m_i-1)(2g_i-2)
 +\sum_{i<j}(m_i+m_j-1)D_i\cdot D_j.
\]
This is the Godeaux calculation recalled from Chapter~V. A node on a component can either be counted separately, using its geometric genus, or absorbed into arithmetic genus with the corresponding local correction. The two conventions differ. In particular, the inequality obtained from adjunction is
\[
 D_i^2\leq2p_a(D_i)-2,
\]
not the corresponding inequality with the genus of the normalization unless singularity corrections are retained.

The book mentions higher intersections and singular components as possible complications and replaces an equality by an inequality. It does not give a complete local computation for arbitrary fibre singularities. A uniform repair is available directly on the smooth surface. Write $D=F_{\mathrm{red}}$. Since $F^2=0$, adjunction gives $2g-2=K_X\cdot F$. For a reduced complex curve with isolated singularities,
\[
 e(D)=2-2p_a(D)+\sum_{x\in\operatorname{Sing}D}\mu_x(D),
\]
where $\mu_x$ is the plane-curve Milnor number. Therefore
\begin{equation}
\label{cp2-x-defect}
 \delta(F)=K_X\cdot(F-D)-D^2+
 \sum_x\mu_x(D).
\end{equation}
Every term on the right is nonnegative: $K_X$ is nef, $F-D$ is effective, $D^2\leq0$ by the intersection form on vertical divisors, and $\mu_x\geq0$. This proves the lemma, including non-normal-crossings fibres.

For the equality case, all Milnor numbers vanish, so $D$ is smooth. Since fibres are connected, $D$ is a single smooth component. Its square is zero. If $F=mD$ with $m>1$, equality also gives $(m-1)K_X\cdot D=0$, and adjunction then gives $g(D)=1$. A reduced smooth fibre, of course, also has contribution zero; the book's exception concerns a \emph{degenerate} fibre. So a fibre with zero contribution need not have genus one.

The alternative proof attributed to Franchetta uses the negative semidefiniteness of the intersection matrix. If a vertical effective divisor had positive square, Riemann--Roch would make its multiples grow quadratically, whereas divisors supported in fibres come from a linear series on the base and have at most linear growth. One must include the eventual vanishing of $h^2$ when using that argument. Two terms in the dimension estimate on p.~378 have to be changed. If $D^2=i>0$ and $p_a(D)=\rho$, surface Riemann--Roch gives, for sufficiently large $r$,
\[
 \dim|rD|\geq p_a(X)+r^2i-r\rho-\frac{r(r-1)}2i+r
 =p_a(X)+\frac{r^2i}{2}-\frac r2(2\rho-2-i).
\]
Thus the printed $-r$ must be $+r$, and the final $+1$ must be removed from both expressions: it belongs to the bound for $h^0$, not to the projective dimension. Neither affects the quadratic leading term, which is what the contradiction needs. The intersection-form proof of \eqref{cp2-x-defect} avoids the growth argument entirely.

The same footnote prints $\bar\delta=(t+1)(2\varrho-2)$ for a multiple smooth component. The correct coefficient is $t-1$, as follows from the preceding general formula or directly from adjunction. At $\varrho=1$, the case under discussion, both expressions vanish.

The historical footnote cites Castelnuovo--Enriques (1901), Godeaux (1920), and Campedelli (1934). The journal name is printed ``Hainart''; the correct bibliographic place-name is Hainaut. The place-name is a misprint in the book. The Milnor-number argument above is a separate modern proof.

\section{Superficie di genere \texorpdfstring{$p_g=0$}{pg=0} con \texorpdfstring{$p_a<-1$}{pa<−1}}
\label{cp2-x-4}
\BookPages{sec.X.4}{378}{Surfaces of genus $p_g=0$ with $p_a<-1$}

The argument on pp.~378--379 is complete using the pencil theorem and the preceding local lemma. Set $q=-p_a>1$. The Albanese fibration has base genus $q$. If its general fibre is rational, $X$ is ruled over that base. Suppose instead that its genus is $g\geq1$ and that $X$ is minimal nonruled. Noether's formula and $p_g=0$ give
\[
 e(X)=12(1-q)-K_X^2<0.
\]
On the other hand, the fibration formula is
\[
 e(X)=4(q-1)(g-1)+\sum_{b\in B}\delta(F_b)\geq0,
\]
by Section~\ref{cp2-x-3}. This contradiction proves ruledness. The identities are Noether's formula and the Zeuthen--Segre fibration formula from Chapter~V. The ruling has base genus $q$, because irregularity is a birational invariant and equals the base genus for a ruled surface.

In the book's notation the comparison forces the absolute $p^{(1)}$ into an impossible range; the Euler-characteristic formulation shows the sign directly. No assumption of general singular fibres is necessary. Multiplicities and nonreduced fibres have already been accounted for by $\delta(F_b)$. Nor does the proof assert that all surfaces with $p_g=0$ are ruled: the case $q=0$ and the nonruled part of $q=1$ remain.

\section{Superficie con \texorpdfstring{$p_g=0$}{pg=0}, \texorpdfstring{$p_a=-1$}{pa=−1} e un fascio ellittico di curve di genere \texorpdfstring{$\pi>1$}{π>1}: lemma I}
\label{cp2-x-5}
\BookPages{sec.X.5}{379}{Surfaces $F$ with $p_g=0$ and $p_a=-1$ that have an elliptic pencil of curves $K$ of genus $\pi>1$: Lemma I}

\subsection{What the numerical calculation establishes, pp.~379--381}

Let $f:X\to B$ be the Albanese fibration, where $B$ is elliptic and the general fibre $H$ has genus $\pi>1$. On a minimal nonruled model,
\[
 0=12\chi(\mathcal O_X)=K_X^2+e(X),\qquad
 e(X)=\sum_b\delta(F_b).
\]
Both summands are nonnegative. Hence $K_X^2=e(X)=0$, equivalently $p^{(1)}=1$ and $\Delta=0$ in the book. Section~\ref{cp2-x-3} then shows that \emph{every} fibre is smooth and reduced. Indeed, for a multiple fibre $F=mD$ with smooth reduced support $D$, adjunction gives $2\pi-2=m(2g(D)-2)$ and its local contribution is $(m-1)(2g(D)-2)$. If $m>1$ and $\pi>1$, this contribution is positive. Thus $f$ is a smooth family, not merely a fibration without nodal fibres. This calculation is complete.

Lemma~I asserts the existence of an effective parabicanonical divisor, and more generally an effective para-$m$-canonical divisor for $m\geq2$, whose components are disjoint elliptic curves. In modern notation it asks for
\[
 0\ne D_m\in|mK_X+\alpha_m|,
 \qquad\alpha_m\in\operatorname{Pic}^0(X),
\]
with $D_m\cdot H=m(2\pi-2)$, $D_m^2=0$, and $p_a(D_m)=1$. Here ``paracanonical'' has the Picard-variety meaning of Chapter~IX: the twisting class belongs to $\operatorname{Pic}^0(X)$, so linear equivalence to $mK_X$ is not asserted.

For $A_m=H+mK_X$, direct calculation gives
\[
 A_m^2=4m(\pi-1),\qquad
 p_a(A_m)=1+(2m+1)(\pi-1),
\]
and Riemann--Roch gives
\[
 h^0(X,A_m)\geq(2m-1)(\pi-1),\qquad
 \dim|A_m|\geq(2m-1)\pi-2m.
\]
The vanishing $h^2(A_m)=0$ follows by intersecting $K_X-A_m$ with the nef fibre $H$. For $m=2$ this is $A_2^2=8\pi-8$, $p_a(A_2)=5\pi-4$, and $\dim|A_2|\geq3\pi-4$. The genus $3\pi-2$ printed on p.~380 belongs to the \emph{first} adjoint $H+K_X$, not to $A_2$; the text uses it to calculate the dimension of the next adjoint and is consistent on that point.

The restriction of $A_m$ to $H$ is $mK_H$, whose complete series has dimension $(2m-1)(\pi-1)-1$ for $m\geq2$. If the restriction map has a kernel, an effective divisor in $|mK_X|$ follows. Otherwise Enriques varies $A_m$ through its twists by $\operatorname{Pic}^0(B)$ and claims a limiting member containing $H$. This needs a proper incidence family and an argument that its positive-dimensional fibre actually meets the boundary in the required way. A dimension count alone does not imply that a member acquires $H$ as a component. Furthermore, the number on p.~381 is the lower bound for each projective linear system; the continuous family has one additional parameter when its distinct twists are all effective. Confusing those two dimensions obscures the intended argument.

The effective divisor, once obtained, has the stated component structure. Every rational curve maps constantly to $B$, and a smooth fibre of genus greater than one has no rational component. Thus $X$ has no rational curves. Write $D_m=\sum a_iC_i$. Since $K_X$ is nef and $K_X\cdot D_m=0$, one has $K_X\cdot C_i=0$. The Hodge index theorem gives $C_i^2\leq0$, whereas adjunction and the absence of rational curves give $C_i^2=2p_a(C_i)-2\geq0$. Hence each $C_i$ is a smooth elliptic curve of square zero, and the equality $D_m^2=0$ makes distinct components disjoint. Arithmetic genus one alone would not justify this conclusion without these additional arguments.

\subsection{A modern existence proof and its scope}

The smooth family $f$ is isotrivial; a complete proof is given in Section~\ref{cp2-x-10}. After a finite \emph{étale} cover $E'\to B$ it becomes $H\times E'$, with a finite abelian group $G$ acting on $H$ and by translations on $E'$. Decompose $H^0(H,mK_H)$ into characters of $G$. A nonzero eigensection becomes invariant after twisting by the corresponding torsion line bundle on $B$, and descends to a nonzero section of $mK_X+f^*\alpha_m$. Its divisor upstairs is the product of a zero-divisor on $H$ with $E'$, so downstairs it has exactly the disjoint elliptic components required by Lemma~I. This proves the lemma for every $m\geq2$, with no assumption that the untwisted $P_m$ is positive.

The warning at the end of p.~381 is therefore justified: different such divisors can have the same reduced support. Lemma~I by itself does not provide the two different supports demanded in Lemma~II. The latter requires further work.

\section{Lemma II: disegno della dimostrazione}
\label{cp2-x-6}
\BookPages{sec.X.6}{381}{Lemma II: outline of the proof}

The exact statement on pp.~381--384 is that there are two elliptic divisors with different reduced supports, suitable multiples of which are para-pluricanonical and restrict to equivalent divisors on every $H$. Enriques tries to obtain the second divisor from a nontrivial torsion twist on the fibres. The distinction between a torsion \emph{class}, a line bundle representing it over the function field, and an effective divisor in that line bundle is correctly recognized in his two simplifying hypotheses.

For even $\pi$ he chooses $0\ne\eta\in\operatorname{Pic}^0(H)[2]$ and sets $L_H=K_H+\eta$. Then
\[
 2L_H\sim2K_H,\qquad
 h^0(H,L_H)=\pi-1,
\]
whereas $h^0(H,K_H)=\pi$. The equality for $L_H$ follows from Riemann--Roch and $h^0(H,-\eta)=0$. A divisor restricting to $L_H$ has an adjoint restricting to $2K_H+\eta$, which is half of $4K_H$ without being bicanonical. For odd $\pi$ the same construction uses a prime $s\mid\pi$ and a nonzero $s$-torsion class. The point of this choice is
\[
 \gcd(s,\pi-1)=1.
\]

Hypothesis~I asks for a rational choice of the torsion class along the family. The finite étale group scheme $\operatorname{Pic}^0(X/B)[s]$ may have monodromy, so it need not have a nonzero global section. Passing to a connected component of its cover kills that obstruction. Hypothesis~II asks for a divisor representing the chosen series over $\mathbb C(B)$. Over a general field this is a question of descent. Over the present function field it is resolved by Tsen's theorem and the vanishing of its Brauer group; see Section~\ref{cp2-x-7}.

Once the fibre restrictions are equivalent, their difference is vertical by the second equivalence criterion of Chapter~III. Because $f$ is smooth with irreducible fibres, vertical divisors are pullbacks from $B$. The parity or $s$-divisibility calculation in Sections~7--8 is then needed to replace a vertical divisor by $s$ times a divisor from the base. Equality of numerical characters yields a Riemann--Roch lower bound; it does not automatically give equality of actual dimensions. The text's ``same genus, degree, and hence dimension'' should be read with that qualification.

Several formulas in the outline need a small change. On p.~382, a divisor pushed down through a degree-$m$ étale cover has intersection $m(4\pi-4)$ with $H$; it cannot be compared with the original parabicanonical divisor of intersection $4\pi-4$ without also multiplying that divisor. On p.~383 the expression $sK$ in the comparison with the $\pi$th adjoint must be $sK^\pi$, and ``para-$s$-canonical'' must be ``para-$s\pi$-canonical''. On p.~384 the fibres $K^*$ are called ``ellittiche'', although their genus remains $\pi>1$; it is their parameter curve that is elliptic. These are slips of notation.

More substantially, a nontrivial torsion class on a covering family can have trivial norm downstairs. Pushing down the constructed divisor therefore does not preserve the claimed non-paraequivalence without an additional norm calculation. Nor does non-paraequivalence by itself force different reduced supports. These are gaps in the proposed proof of Lemma~II. They do not invalidate the lemma in the present $\pi>1$ setting: the quotient description in Section~\ref{cp2-x-10} supplies an elliptic pencil, and sufficiently divisible pluricanonical systems contain two divisors supported on distinct fibres of that pencil. This is a replacement proof, not a claim that the printed torsion construction already establishes descent.

\section{Primo caso: il genere \texorpdfstring{$\pi$}{π} delle curve \texorpdfstring{$K$}{K} sia pari}
\label{cp2-x-7}
\BookPages{sec.X.7}{384}{First case: the genus $\pi$ of the curves $K$ is even}

\subsection{The torsion cover and the parity argument, pp.~384--387}

The $2^{2\pi}$ square roots of $2K_H$ are exactly $K_H+\eta$ for $\eta\in\operatorname{Pic}^0(H)[2]$. Only $\eta=0$ is special: it has projective dimension $\pi-1$, whereas the remaining roots have dimension $\pi-2$. The roots form a finite étale local system because the family is smooth and the characteristic is zero. A connected monodromy-orbit cover $B'\to B$ is étale, hence $B'$ is again elliptic. Its base change $X'\to X$ is also étale.

The invariants which are automatically preserved in this situation are $K_{X'}^2=0$ and $\chi(\mathcal O_{X'})=0$, since both multiply by the degree. The individual values $p_g=0$ and $q=1$ need not be preserved. For example, the product cover in Section~\ref{cp2-x-10} has $q=\pi+1$ and $p_g=\pi$. So ``the same characters'' does not mean that all the original invariants are preserved. Where the later proof uses $p_a=-1$ and $p^{(1)}=1$ only, this makes no difference; where it uses a construction with stronger hypotheses, these have to be checked again.

The parity argument itself can be made exact. After subtracting complete fibres and using the divisibility of $\operatorname{Pic}^0(B)$, suppose a divisor $A$ satisfies $2A\sim tH$ with $t\in\{0,1\}$. Then $A^2=0$ and adjunction gives
\[
 2p_a(A)-2=K_X\cdot A=t(\pi-1).
\]
If $t=1$, the right side is odd because $\pi$ is even, a contradiction. Thus $t=0$. More generally, if $sA\sim tH$, $0\leq t<s$, then
\[
 s\bigl(p_a(A)-1\bigr)=t(\pi-1),
\]
and $\gcd(s,\pi-1)=1$ forces $t=0$. This is the numerical core of the construction; it remains valid even when the effective-divisor and descent arguments surrounding it need repair.

The formula on p.~386 that compares the doubled adjoint systems contains an extra unindexed fibre term; the corrected comparison must have the same degree of the vertical divisor on the base on both sides. An extra whole fibre cannot disappear by passing to paracanonical equivalence. The printed comparison is $|2L'-2H''-2(H+H_1+\cdots+H_r)|=|H_0|$, whereas the half-divisor in the next line is $L'-H''-(H_1+\cdots+H_r)$. The unindexed $H$ must be deleted from the first expression.

\subsection{Representing a rationally given linear series}

Enriques's plane-quartic example on p.~385 is meant to show that a rationally specified family of divisor classes need not come with a rational choice of one divisor. In modern language its complete linear series can be a Brauer--Severi variety over the field of definition. Over an arbitrary field the obstruction is real. Over $k=\mathbb C(B)$, however,
\[
 \operatorname{Br}(k)=0
\]
by Tsen's theorem. The Stacks Project, Theorem~59.67.10 (Tag~03RD) and Lemma~59.67.11 (Tag~03RF), state precisely the needed facts. A Galois-invariant Picard class on the generic curve therefore lifts to a line bundle. A positive-dimensional space of sections over $k$ then contains a nonzero $k$-section, whose divisor closes up on the surface. This settles Hypothesis~II after Hypothesis~I has been achieved.

The book instead constructs a divisor in an odd multiple of the given series using quadrics. For $i=\pi-1$, the class
\[
 i(K_H+\eta)=iK_H+\eta
\]
still differs from $iK_H$, while its double is $2iK_H$. The parity of $i$ is exactly what preserves the nontrivial $2$-torsion twist. This algebra is correct. The geometric construction on pp.~387--388 invokes a pencil of quadrics and its conjugate $(\pi-1)$-gon. It needs the appropriate restriction map for quadrics, the claimed codimension of the subsystem, and control of degenerate pencils. These conditions are not proved in the text. In particular, the asserted codimension two does not follow without the required surjectivity of the multiplication or restriction map. The reference to the harmonizing invariant of Battaglini and Rosanes explains the construction for a suitable pencil; it does not verify that the curve supplies such a pencil in all cases.

On p.~387 the phrase ``semibicanonica'' for $\overline g+g$ should be ``semiquadricanonica'': its class is $2K_H+\eta$, of degree $4\pi-4$. For the later odd multiple $i\overline g$, the divisor $D$ restricts to $iK_H+\eta$, so $2D$ and $iC$ do have the same degree and class on the fibre when $C$ is parabicanonical. That doubled comparison is arithmetically consistent. What does not follow is the assertion that $D$ has a component absent from $iC$; a change in coefficients on the same support can account for nonequivalence. The next example isolates this issue.

\subsection{Different classes and different supports, pp.~388--389}

Even linear nonequivalence need not change the reduced support. On a product $E\times B$ of elliptic curves, choose fibres $F_p,F_q$ with $p-q$ of order four in $\operatorname{Pic}^0(B)$. The divisors $3F_p+F_q$ and $F_p+3F_q$ have the same reduced support, square zero, and arithmetic genus one; their difference $2(F_p-F_q)$ is nonzero two-torsion. They remain paraequivalent, since that difference belongs to $\operatorname{Pic}^0(E\times B)$.

Nonequivalence does not imply different components, even in the numerical setting of the lemma. Let $H$ be a genus-two curve with hyperelliptic involution $\iota$, let $E'$ be elliptic, and choose a nonzero point $a\in E'[2]$. The action generated by $(\iota,T_a)$ on $H\times E'$ is free. Its quotient $X$ has $p_g=0$, $q=1$, and a smooth genus-two Albanese fibration over $E'/\langle T_a\rangle$. The other projection gives an elliptic fibration $h:X\to H/\langle\iota\rangle=\mathbb P^1$ with six double fibres $2E_i\sim F$, one for each Weierstrass point $P_i$ of $H$. The canonical bundle formula gives
\[
 K_X\sim-2F+\sum_{i=1}^6E_i,\qquad 2K_X\sim2F.
\]
Now put
\[
 C=2E_1+2E_2\in|2K_X|,\qquad D=3E_1+E_2.
\]
These effective divisors have identical reduced support, square zero, arithmetic genus one, and degree four on an Albanese fibre. Yet $2(D-C)\sim0$, while $(D-C)|_H=P_1-P_2$ is a nonzero two-torsion class. Every class in $\operatorname{Pic}^0(X)$ comes from the Albanese base and restricts trivially to $H$. Hence $D$ and $C$ are not even paraequivalent. Their different coefficients supply the nonequivalence without supplying a new irreducible component. So that step of the argument does not hold, while the elliptic pencil itself confirms the conclusion of Lemma~II in this example.

The last step, pushing an elliptic divisor from the torsion cover down to $X$, also needs attention. Its image is elliptic if it is a nonconstant étale multisection of $f$, because the image maps to the elliptic base and Riemann--Hurwitz excludes a rational image. But its torsion class can become trivial under norm, and coefficients on common components can change. Neither issue is settled by the phrase that it ``responds'' to the desired divisor downstairs.

For $\pi=2$ the six Weierstrass points of each fibre provide a concrete divisor without a Brauer--Severi construction. Their relative locus is finite étale over $B$, because the family is smooth; its connected components are elliptic curves. On a genus-two curve the Weierstrass divisor is linearly equivalent to $3K_H$, hence its double is $6K_H$. This verifies the special ``semiparasesticanonical'' construction on p.~389, with the possible splitting into several elliptic components understood. It does not by itself settle the general distinct-support descent problem.

\section{Secondo caso: il genere \texorpdfstring{$\pi$}{π} delle curve \texorpdfstring{$K$}{K} sia dispari}
\label{cp2-x-8}
\BookPages{sec.X.8}{389}{Second case: the genus $\pi$ of the curves $K$ is odd}

On pp.~389--392 take an odd prime $s\mid\pi$ and a nonzero class $\eta\in\operatorname{Pic}^0(H)[s]$. The noncanonical root $K_H+\eta$ has the same nonspecial dimension $\pi-2$ as in the even case. The étale torsion cover again handles the rational choice of the class, and the divisibility computation of Section~\ref{cp2-x-7} applies because $s$ is coprime to $\pi-1$.

The distinguished combination of series is
\begin{align*}
 \overline{\overline g}
  &=(2\pi-2)\overline g-(\pi-2)g\\
  &=\pi K_H+(2\pi-2)\eta.
\end{align*}
It has degree $\pi(2\pi-2)$, and its $s$-fold multiple is $s\pi K_H$. Since $s\mid\pi$ is odd, $s$ does not divide $2\pi-2$; hence the twist $(2\pi-2)\eta$ is nonzero. This is the exact algebraic reason that the constructed series is not pluricanonical. The arithmetic is sound.

Enriques tries to extract a rational divisor in this class by making a member of $\overline g$ have contact of order $\pi-2$ at a moving point and summing the residual intersections. The class computation gives the displayed combination. What is missing is a proof that the required jet conditions are independent and yield a rationally varying residual divisor in all cases, including special or ramified configurations. The construction is a sketch of a covariant, not a complete existence proof. Over $\mathbb C(B)$ the Tsen argument already supplies a divisor in $K_H+\eta$ itself, so this more elaborate multiple is unnecessary for the modern proof.

The system comparisons on pp.~390--391 are governed by the same formula $sA\sim tH$ and the same arithmetic-genus obstruction. The argument that equal numerical characters ensure sufficiently many sections uses Riemann--Roch as a lower bound, not equality of actual dimensions. The final cover on p.~392 makes \emph{Hypothesis~I} hold; the text refers to Hypothesis~II. After that cover, the norm and support issues noted in the preceding section remain. Consequently this section establishes the torsion and divisibility calculations, while its global proof of Lemma~II remains incomplete. Section~\ref{cp2-x-10} supplies a complete replacement for the lemma in the stated setting.

\section{Lemma III}
\label{cp2-x-9}
\BookPages{sec.X.9}{392}{Lemma III}

Lemma~III, pp.~392--393, starts with a para-$i$-canonical divisor $C$ whose components are disjoint elliptic curves, and an effective divisor $D$ with equivalent restrictions to every fibre $H$. Apart from common components, $D$ is assumed disjoint from $C$. It concludes that $D$ is also para-$i$-canonical and has the same elliptic component structure. The conclusion that $D^2=0$ is not an additional hypothesis. The horizontal intersection $C\cdot H>0$ and the smooth irreducible fibres are essential. The second equivalence criterion of Chapter~III gives
\[
 D-C\sim f^*L
\]
for a line bundle $L$ on $B$. One way to see this is to trivialize the difference on the generic fibre, take the divisor of a rational trivializing section, and observe that the remaining divisor is vertical. Irreducibility and reducedness of the fibres make it a pullback from $B$.

The degree of $L$ is not automatically zero from fibrewise equivalence alone. It is zero here because
\[
 0=C\cdot(D-C)=(C\cdot H)\deg L,
\]
because every component of $C$ has square zero and distinct components of $C$ are disjoint. Thus $L\in\operatorname{Pic}^0(B)$, so $C$ and $D$ are paraequivalent. It follows that $D^2=0$ and $p_a(D)=1$; the component argument in Section~\ref{cp2-x-5} gives the asserted elliptic structure. On an elliptic curve every degree-zero line bundle is represented by a difference of two points, explaining the book's expression $K_1-K_2$.

The alternative proof in the text describes the same vertical difference by moving fibres. Its numerical conclusion is correct, but the intermediate degree-zero calculation should be made explicit. If reducible or multiple fibres were allowed, vertical components could appear which are not whole pullbacks, and the statement would require modification. In the present $\pi>1$ case their absence was proved in Section~\ref{cp2-x-5}; it is not a newly imposed genericity assumption.

\section{Conclusione: un fascio lineare di curve ellittiche}
\label{cp2-x-10}
\BookPages{sec.X.10}{393}{Conclusion: the surfaces $F$ also have a linear pencil of elliptic curves}

\subsection{The printed construction, pp.~393--394}

For Albanese fibre genus $\pi>1$, the theorem is correct: $X$ has a base-point-free pencil over $\mathbb P^1$ whose general fibre is elliptic. Enriques uses the two divisors of Lemma~II to define a pencil of degree $n=i(2\pi-2)$ on each $H$. After removing common components and base points, Riemann--Hurwitz bounds the number of branch values by $2n+2\pi-2$. The union of the corresponding divisors on the fibres is then compared with multiples of $C$ and $D$ using Lemma~III.

Several steps need more than the numerical bound. The relative branch divisor must be constructed with its multiplicities; its claimed avoidance of the two chosen divisors uses the unramifiedness of a nonconstant map between smooth elliptic curves. The resulting ruled model must carry the two sections with the claimed complementarity. Finally, scaling the two sections by a $\mathbb G_m$-action on that ruled model does not by itself prove that its inverse images on the branched cover stay elliptic. One needs control of the branch divisor under the action. These arguments on families and liftings are missing in the text. The earlier support and norm gaps in Lemma~II also enter here. Accordingly the displayed geometric construction is a sketch, although its conclusion in this case is valid.

If a moving elliptic system has disconnected members, one must take its connected-fibre factorization. Its base cannot be an additional irrational curve because $p_g=0$, by the independence-of-pencils result of Chapter~IX. Thus the irreducible components form a pencil with rational base. The Euler calculation then gives total fibre defect zero. The constancy of the elliptic modulus follows because the $j$-map has no poles and extends across the multiple smooth fibres; a regular function on the complete base is constant. Absence of nodes by itself would not be a definition of constant modulus, but the extension supplies the missing justification.

\subsection{A complete modern proof}

The smooth genus-$\pi$ family $f:X\to B$ from Section~\ref{cp2-x-5} is isotrivial. Here is the analytic reason, valid over $\mathbb C$. Pull it back to the universal cover $\mathbb C\to B$ and trivialize the integral first-cohomology local system. Its period map lands in Siegel upper half-space, which has a bounded realization. Liouville's theorem makes this period map constant. Torelli then makes the isomorphism class of the curve constant. Since a curve of genus greater than one has a finite automorphism group, the relative isomorphism torsor is finite étale; after a finite étale base change the family is a product. See Del Padrone and Mistretta (2006, Theorem~1.3) for this argument.

Choose the connected Galois cover $E'\to B$ which kills the monodromy. Since $B$ is elliptic and the cover is étale, $E'$ is elliptic and its deck group $G$ consists of translations. In particular $G$ is abelian. We obtain
\begin{equation}
\label{cp2-x-translation-quotient}
 X\cong(H\times E')/G,
\end{equation}
where the diagonal action is free. Kernels can be divided out so that the action on $H$ is faithful. Taking invariant holomorphic one-forms gives
\[
 q(X)=g(H/G)+g(E'/G)=g(H/G)+1.
\]
Since $q(X)=1$, the quotient $H/G$ is $\mathbb P^1$. The first projection therefore descends to
\[
 h:X\longrightarrow H/G\cong\mathbb P^1
\]
with elliptic general fibre $E'$. Its exceptional fibres are smooth elliptic curves with multiplicity equal to the stabilizer order on $H$. Translations of $E'$ commute with the diagonal action and descend to a one-dimensional elliptic group of automorphisms of $X$.

This proves the theorem and all the existence conclusions required from Lemmas~I--III in this case. For example, choose a sufficiently divisible $m$ which kills every inertia denominator. Then $mK_X$ is pulled back from a positive-degree line bundle on $\mathbb P^1$. Two different effective divisors of that line bundle give para-pluricanonical divisors with different reduced supports, as required by Lemma~II. This proof imports isotriviality and Torelli explicitly; it does not disguise them as consequences of the elementary dimension counts in the book.

\section{Il caso di un fascio ellittico di curve di genere uno}
\label{cp2-x-11}
\BookPages{sec.X.11}{394}{Surfaces of genera $p_g=0$ and $p_a=-1$ with an elliptic pencil of curves of genus $\pi=1$}

\subsection{What holds, and which step needs a change, pp.~394--397}

For a minimal nonruled surface with $p_g=0$, $q=1$ and genus-one Albanese fibres, the calculation still gives $K_X^2=e(X)=0$. Every fibre is therefore either smooth and reduced or a multiple of a smooth elliptic curve. The fibration is isotrivial. None of these facts excludes multiple fibres, nor do they imply that the monodromy acts by translations on the fibre.

Enriques embeds the general fibres as elliptic normal curves of degree $m$. The number of projective isomorphisms between two such polarized curves is $2m^2$, $4m^2$, or $6m^2$, according as the elliptic curve has general, harmonic, or equianharmonic modulus. This count is correct: $m^2$ translations preserve a degree-$m$ polarization, and the automorphism group fixing the origin has order $2$, $4$, or $6$. An orbit of a point under these identifications defines a multisection. It is elliptic only if its cover of the elliptic base is unramified. The very degeneration to a multiple fibre that the text discusses can introduce ramification into that multisection. The proof cannot assume its genus before excluding that degeneration.

On p.~395 the printed $n=6$ must be $m=6$. The subsequent counts $36$ and $18$ also do not match the preceding total $2m^2=72$ for a general degree-six polarized elliptic curve. They might count one chosen species of isomorphisms, but no such restriction is stated. This does not matter for the main point: the proof sets out to exclude a class of multiple fibres that does exist.

On p.~396 it represents the surface as a cover of a cubic cylinder with branch divisors in two transverse directions. If their inertia orders are $r,s>1$, Enriques adds the numbers
\[
 (s-1)\frac ns,\qquad(r-1)\frac nr
\]
of transpositions in minimal factorizations of the two monodromies, and infers that their product needs at least $n$ transpositions. Minimal transposition length is not additive under multiplication. Even if each factor has a specified cycle structure, their product can have much smaller length; for example a permutation multiplied by its inverse is the identity. Thus the stated lower bound does not follow.

There is a second, independent local problem. A singular inverse image of an oblique curve does not force the covering surface to be singular. The finite map
\[
 (u,v)\longmapsto(u^s,v^r)
\]
has a smooth total space and branch along two transverse axes. The inverse image of a general line through their crossing has equation $u^s+\lambda v^r=0$ and is singular at the origin for $r,s>1$. It is a singular curve of this kind that the argument takes for a singularity of the surface. So the local inference does not hold, and neither does the theorem that it is used to prove.

\subsection{An explicit example under the stated hypotheses}

\begin{example}
\label{cp2-x-counterexample}
Let $B$ be an elliptic curve. Choose a connected double cover $D\to B$ branched at two distinct points $b_1,b_2$, and a connected étale double cover $B'\to B$. Such a branched cover exists: choose $L\in\operatorname{Pic}^1(B)$ with $L^2\cong\mathcal O_B(b_1+b_2)$ and take the usual double-cover algebra. Set
\[
 C=D\times_B B'.
\]
The two quadratic extensions are distinct, one ramified and one unramified, so their fibre product is connected. It is smooth of genus three: it is an étale double cover of the genus-two curve $D$. Write $G=\langle t,c\rangle\cong(\mathbb Z/2)^2$, where $t$ is the branched-cover involution and $c$ the étale-cover involution. Only $t$ has fixed points on $C$; both $c$ and $tc$ act freely because they move the $B'$ coordinate.

Let $E$ be another elliptic curve, and choose $0\ne a\in E[2]$. Let
\[
 t(x)=x+a,\qquad c(x)=-x
\]
on $E$. These involutions commute. The diagonal action of $G$ on $C\times E$ is free: the only nonidentity element with fixed points on $C$ is $t$, and $t$ has no fixed points on $E$. Therefore
\[
 X=(C\times E)/G
\]
is a smooth projective surface with an étale product cover of degree four.

Since $K_{C\times E}$ is the pullback of $K_C$, it is nef and has square zero. Its Kodaira dimension is one. These properties descend through the finite étale cover, so $X$ is minimal, $K_X^2=0$, and $\kappa(X)=1$. Furthermore,
\[
 \chi(\mathcal O_X)=\tfrac14\chi(\mathcal O_{C\times E})=0,
 \qquad
 q(X)=g(C/G)+g(E/G)=1+0=1.
\]
Thus $p_g(X)=0$ and $p_a(X)=-1$, exactly as required in the statement on p.~396.

Nevertheless,
\[
 H^0(X,T_X)
 =H^0(C\times E,T_{C\times E})^G
 =H^0(E,T_E)^G=0,
\]
because $g(C)=3$ gives $H^0(C,T_C)=0$ and $c$ acts as $-1$ on the one-dimensional space $H^0(E,T_E)$. Hence $\operatorname{Aut}^0(X)$ is trivial.

The Albanese fibration $f:X\to B$ has elliptic general fibre and exactly two double smooth elliptic fibres, over $b_1,b_2$. The other quotient map $X\to E/G\cong\mathbb P^1$ has general fibre of genus three, not one. There cannot be an additional transverse genus-one fibration: two independent fibre classes of square zero have a sum of positive square, and a nef $K_X$ orthogonal to both would be numerically trivial by the Hodge index theorem. That would contradict $\kappa(X)=1$ here. Thus the second elliptic pencil promised by the book does not exist.
\end{example}

This quotient belongs to the nontranslation case in Catanese, Frapporti, Glei\ss ner, Liu, and Sch\"utt (2025, Lemma~1.1(2)). Their Appendix~B includes exactly the group $\mathbb Z/2\times\mu_2$ with elliptic-base monodromy $(\epsilon,0;t,t)$.

The example also makes the missing line-bundle datum visible. Let $\eta\in\operatorname{Pic}^0(B)[2]$ be the nontrivial line bundle defining $B'\to B$, and write the two double fibres as $2F_1,2F_2$. The canonical formula is
\[
 K_X\sim f^*\eta+F_1+F_2.
\]
The Hodge line $\eta$ is nontrivial because the involution $c$ acts by $-1$ on the elliptic differential. Pushing forward its multiples gives
\[
 P_m=h^0\!\left(B,\eta^m\otimes
 \mathcal O_B\bigl(\lfloor m/2\rfloor(b_1+b_2)\bigr)\right).
\]
Consequently $P_1=0$ and
\[
 P_m=2\lfloor m/2\rfloor\quad(m\geq2).
\]
In particular $(P_2,P_3,P_4,P_6,P_{12})=(2,2,4,6,12)$. The nonzero higher plurigenera are consistent with the ruledness criterion proved later. The counterexample targets the asserted group action and second elliptic pencil, not that criterion.

\subsection{The two paraelliptic examples, p.~397}

The first example is the double cover
\[
 u^2=(z-a)(z-b)(z-c)(z-d)\psi(x,y),\qquad f(x,y)=0,
\]
where $f=0$ is an elliptic plane cubic and the quadric $\psi=0$ cuts it in six simple points. Compactify the cylinder as $B\times\mathbb P^1$. The branch divisor has six vertical components and four horizontal components. If $M$ denotes its half class, then $M$ has degrees $(3,2)$ on the two factors. The double-cover formula, already treated in Chapter~V, \S~7, gives
\[
 \chi(\mathcal O_X)=2\chi(\mathcal O_{B\times\mathbb P^1})
 +\tfrac12 M\cdot(K_{B\times\mathbb P^1}+M)=3.
\]
The $24$ crossings of branch components produce ordinary double points, whose resolutions do not change $p_g$ or $q$. One has $q=1$, and hence
\[
 p_g=3,\qquad p_a=2.
\]
The text has $p_a=3$, $p_g=4$. Equivalently, the surface is birational to a diagonal quotient of a genus-four double cover of $B$ and an elliptic double cover of $\mathbb P^1$; the invariant space of two-forms has dimension three.

In the second example
\[
 u^3=(z-a)(z-b)(z-c)\psi(x,y),\qquad f(x,y)=0,
\]
the stated cubic $\psi$ has three triple contacts, one double contact, and one simple intersection with the cubic $f$. Their total intersection multiplicity is $3\cdot3+2+1=12$, contradicting B\'ezout's value nine. One possible repair is to replace ``three'' triple contacts by ``two''; another is to make $\psi$ a quartic. The printed text says three and cubic; the two proposed changes are alternative mathematical repairs.

With either repair the residual cyclic-cover branching on $B$ has weights two and one at two points. The corresponding cyclic triple cover has genus three. Its two nontrivial holomorphic-differential eigenspaces each have dimension one; the cyclic triple cover of $\mathbb P^1$ branched at $a,b,c$ is elliptic. Taking the diagonal quotient therefore gives $q=1$, $p_g=1$, and $p_a=0$, agreeing with the stated invariants after the contact-count correction. The quotient singularities are rational, so resolving them does not alter these Hodge numbers.

The proposed classification problem for ``paraelliptic'' surfaces on pp.~397--398 should be read historically. The counterexample above shows that $p_a=-1$ does not separate the two monodromy behaviours in the way suggested by the terminology. Modern isotrivial quotient data provide the appropriate distinction.

\section{Superficie ellittiche}
\label{cp2-x-12}
\BookPages{sec.X.12}{398}{Elliptic surfaces}

\subsection{The translation class and the summary, pp.~398--400}

The summary at the beginning, on p.~398, repeats the conclusion of Section~11. It has to be restricted to the translation class constructed in Section~\ref{cp2-x-10}, together with the bielliptic case discussed below. It is not an exhaustive description of all irregular surfaces with $p_g=0$.

Within that class the broader calculation is correct. If
\[
 X=(C\times E)/G
\]
with $G$ acting freely diagonally and by translations on the elliptic factor $E$, and if $\rho=g(C/G)$, then invariant differentials give
\[
 q(X)=\rho+1,\qquad
 p_g(X)=\rho,\qquad
 \chi(\mathcal O_X)=0.
\]
The second equality follows because the holomorphic differential on $E$ is invariant, so invariant two-forms are precisely invariant one-forms on $C$ multiplied by that differential. This proves the equality $p_g=\rho$ more directly than the canonical-series comparison in the book. It also makes clear why the equality can fail after introducing nontranslation monodromy: that differential then carries a nontrivial character.

The book calls these surfaces ``ellittiche'', calls the nonruled ones ``proprie'', and includes elliptic ruled surfaces as ``improprie''. Its ``proper'' includes the bielliptic surfaces of Kodaira dimension zero. Modern ``properly elliptic'' means Kodaira dimension one; the two expressions do not mean the same. The determinant $n=C\cdot H$ is the degree of the finite map to the product of the two pencil bases. It belongs to the chosen pair of pencils or a normalized quotient presentation. A claim that it is independent of every possible presentation needs an additional minimality convention.

Translations of $E$ descend and give the elliptic group whose orbits are the elliptic fibres. The pointwise proof on p.~399 chooses an isomorphism of fibres respecting the intersection groups. The assertion of uniqueness requires a marking: special elliptic automorphisms and the stabilizer of the isogeny data otherwise leave choices. The quotient construction avoids this ambiguity and works uniformly for general, harmonic, and equianharmonic modulus.

Conversely, a nontrivial elliptic group acting birationally on a projective surface leads, after regularizing the action, to this product-quotient description up to birational equivalence. A useful justification uses an ample line bundle. Its restrictions to the elliptic orbits define a morphism to a Picard variety of the acting elliptic curve, and translation on an orbit induces multiplication by the positive degree of that line bundle. Taking a fibre of this morphism produces a transverse curve; the finite kernel of the multiplication isogeny gives a presentation as a finite quotient of the product of that curve with an elliptic curve. This explains both the second pencil and the rank-at-most-two translation group. Projectivity is essential to this argument, through the ample line bundle. On a minimal nonruled surface the birational action is already regular.

The printed converse proof invokes the transverse pencil before fully constructing it and compresses this equivariant geometry into a continuous-system argument. Its invariant calculation has \[
 \Delta=13-12p_a-p^{(1)}
\]
on p.~400. The sign of $12p_a$ has to be plus, that is, $13+12p_a-p^{(1)}$, as follows immediately from Noether's formula; the subsequent inequality for $p_a$ uses this sign. In the ruled case $p^{(1)}\geq1$ is not available; that case must be handled separately, as the product-quotient argument does.

\subsection{The determinant-one model, p.~401}

The simultaneous intersections of the two pencils form the fibres of a finite abelian cover of their product. Its group is a finite subgroup of an elliptic translation group, hence has at most two generators. A determinant-one model is birational to the product of an elliptic curve with the other pencil base; in the $p_g=0$ case it is $E\times\mathbb P^1$, the cubic-cylinder model. A cyclic group leads to one Kummer radical, and a two-generator group to two independent radicals. This is a statement about the translation subgroup, not about every finite subgroup of the full automorphism group of an elliptic curve: the latter can be nonabelian and is crucial in the omitted family.

The construction in the next section is valid for this class. Further choices of the same abelian radicals do not give the remaining surfaces.

\section{Costruzione delle superficie ellittiche di genere \texorpdfstring{$p_g=0$}{pg=0}}
\label{cp2-x-13}
\BookPages{sec.X.13}{401}{Construction of the elliptic surfaces of genus $p_g=0$}

\subsection{Connectedness in both directions, pp.~401--403}

The two conditions on p.~402 are necessary and distinct. The cover of a ruling line must be connected, and the cover of a transverse elliptic section must also be connected. Connectedness of the total surface does not imply connectedness of both sets of fibres. Enriques's example illustrates this correctly:
\[
 u^2=(z-a)(z-b)(z-d)(z-e)\psi(x,y)^2,
 \qquad f(x,y)=0.
\]
After replacing $u$ by $u/\psi$, this is birational to the product of the elliptic curve $f=0$ with the elliptic double cover of $\mathbb P^1$ branched at $a,b,d,e$. It is irreducible and has $p_g=1$, $q=2$. The fibres over a fixed $z$ split into two elliptic components, and the connected pencil has elliptic base. Its determinant is one, despite the degree-two map to the original cylinder. This example is sound.

For an unramified cyclic cover of an elliptic curve $B$ one should formulate the Kummer construction with a rational function $\varphi$ and
\[
 \operatorname{div}(\varphi)=nD,
 \qquad\eta=\mathcal O_B(D)\in\operatorname{Pic}^0(B)[n].
\]
Here $D$ is a degree-zero divisor; in the plane model it is the difference between a degree-three contact divisor and a line section. Divisibility of \emph{all} valuations, including poles and points at infinity, is what makes the normalization unramified. Counting only affine contact points is insufficient.

The cover $w^n=\varphi$ is connected of degree $n$ if and only if $\eta$ has exact order $n$. The text's criterion that the contact triple not belong to the plane-line series says only $\eta\ne0$. It is sufficient when $n$ is prime, but not for composite $n$. For instance, let $n=4$ and let $\eta$ have order two. One can arrange $\varphi=h^2$ with $\operatorname{div}(h)=2D$. Then
\[
 w^4-\varphi=(w^2-h)(w^2+h)
\]
is reducible although the degree-three contact divisor is not a line section. Exact order repairs the asserted irreducibility criterion on pp.~403--405.

For two radicals of orders $p,q$, connectedness of degree $pq$ means that the corresponding character data are independent: the homomorphism from $\mathbb Z/p\oplus\mathbb Z/q$ to $\operatorname{Pic}^0(B)$ determined by the two torsion classes is injective. Requiring both classes to be nonzero, or merely different, is not enough. This is the precise meaning needed for the source's unspecified ``dissomiglianza''. In the later order-nine case, for example, $\eta$ and $-\eta$ are distinct nonzero $3$-torsion classes but generate only a cyclic group of order three.

\subsection{Ramification and the abelian constraint, pp.~403--405}

In the cyclic case write
\[
 u^n=\varphi(x,y)\prod_{i=1}^t(z-a_i)^{r_i}.
\]
The assertion that infinity is unramified is equivalent to $\sum r_i\equiv0\pmod n$. Put $h_i=\gcd(n,r_i)$ and $s_i=n/h_i$. Above $a_i$ there are $h_i$ points, each of ramification index $s_i$. Therefore
\begin{equation}
\label{cp2-x-rh}
 2g(C)-2=n\left(t-2-\sum_{i=1}^t\frac1{s_i}\right),
\end{equation}
where $C$ is the connected curve over the ruling line. This is the correct equality on p.~404. The repeated equality on p.~405 prints $2n-2\pi-2$ instead of $2n+2\pi-2$ on its right-hand side; the minus sign is a misprint.

Connectedness of this cyclic curve also requires that its local monodromies generate the full cyclic group, equivalently $\gcd(n,r_1,\ldots,r_t)=1$. It is not supplied by the sum-zero condition. Together with exact order of the elliptic torsion datum, these conditions ensure the intended two connected pencils.

For an abelian cover of $\mathbb P^1$, let $S_i$ be its inertia elements. They satisfy
\[
 S_1\cdots S_t=1.
\]
If $M=\operatorname{lcm}(s_j:j\ne i)$, commutativity gives
\[
 S_i^M=\left(\prod_{j\ne i}S_j^{-1}\right)^M=1,
\]
so $s_i\mid M$. This proves the least-common-multiple condition on p.~404. It is only a necessary condition: one must still choose inertia elements of the prescribed orders, with product one, generating a group which embeds into the torsion of an elliptic curve. The printed calculation with the product of the orders does not alone yield the sharper least-common-multiple conclusion; the argument above does.

Finally, the degree normalization of $\varphi$ on p.~405 is valid at the level of divisor classes and function fields. For a fixed torsion class $\eta$, choose an effective divisor of degree three in the class of a line section plus $\eta$. Its $n$-fold multiple is cut by a degree-$n$ plane curve. Changing the chosen divisor within the same class changes the Kummer function by an $n$th power, hence gives a birationally identical cover. This justifies the admissible continuous variation within a fixed torsion class. It does not say that arbitrary variation of branch points or of torsion data preserves the surface. Nor must a polynomial of higher degree literally factor as $\varphi_1^n\varphi$ in the ambient polynomial ring: the corresponding relation is a rational-function identity on the cubic, after the necessary change of coordinate $u$. This is the precise repair of the ``si riconosce facilmente'' reduction.

\section{Superficie coi plurigeneri nulli: caratterizzazione delle rigate}
\label{cp2-x-14}
\BookPages{sec.X.14}{405}{Surfaces whose plurigenera are zero: characterization of the ruled surfaces}

\subsection{The canonical divisor and the exact floor formula, pp.~405--408}

For the translation class with $p_g=0$, let $h:X\to\mathbb P^1$ be the elliptic pencil and write its multiple fibres as $s_iF_i$, $i=1,\ldots,t$. Let $F$ be a general fibre, so $s_iF_i\sim F$. The canonical formula is
\begin{equation}
\label{cp2-x-canonical}
 K_X\sim-2F+\sum_{i=1}^t(s_i-1)F_i.
\end{equation}
It follows either by ramification from the product cylinder or by descending differentials from the quotient model. It is a linear-equivalence formula, including the reduced multiple fibres. Replacing every $F_i$ by $F/s_i$ yields only a rational numerical relation and loses the information needed for the plurigenera.

The book removes exceptional components from a singular cylinder model and calls the result the ``pure'' canonical curve. The modern interpretation is the canonical class on the smooth minimal model, not the arbitrary deletion of fixed components from a canonical system. On that model \eqref{cp2-x-canonical} is exact. The assertion that $\sum(s_i-1)F_i$ has only one section follows rigorously from connected fibres and the pushforward calculation below; the degeneration argument invoking connectedness of fibres is an intuitive version of it. In the preliminary subtraction on p.~406, the bound obtained for the coefficients is $0\leq k_i\leq s_i-1<s_i$, rather than the unnecessarily strict printed $k_i<s_i-1$. The weaker, justified bound is exactly what the pushforward argument needs.

For any integers $c_i\geq0$,
\[
 h_*\mathcal O_X\left(\sum_i c_iF_i\right)
 \cong\mathcal O_{\mathbb P^1}\left(\sum_i\left\lfloor\frac{c_i}{s_i}\right\rfloor b_i\right),
\]
where $b_i\in\mathbb P^1$ is the point under $F_i$. Equivalently, a rational function pulled back from the base has valuation divisible by $s_i$ along $F_i$, so a pole of order at most $c_i$ allows a base pole of order at most $\lfloor c_i/s_i\rfloor$. Thus
\begin{equation}
\label{cp2-x-plurigenus}
 P_m=\max\left\{0,\ 1-2m+
 \sum_i\left\lfloor m\left(1-\frac1{s_i}\right)\right\rfloor\right\}
 =\max\left\{0,\ 1+m(t-2)-\sum_i\left\lceil\frac m{s_i}\right\rceil\right\}.
\end{equation}
This is the printed formula with its necessary zero truncation. The residual coefficient of $F_i$ is the unique $0\leq h_i<s_i$ for which $m+h_i$ is divisible by $s_i$, so $(m+h_i)/s_i=\lceil m/s_i\rceil$. The ceiling calculation, rather than treating the $F_i$ as fractional copies in the Picard group, explains the formula.

For a nonruled member of this class, Riemann--Hurwitz gives
\[
 t-2-\sum_i\frac1{s_i}\geq0,
\]
so $t\geq3$. Consequently $P_2=t-3$. If $t>3$, a nonzero bicanonical section has nonzero powers, and both $P_4$ and $P_6$ are positive. If $P_2=0$, then $t=3$.

The display on p.~408 omits the factors $1/s_i$ from the ramification sum. The next inequalities give the weaker bound $\sum(1-1/s_i)\geq1$, and hence $\sum1/s_i\leq t-1$. Those weaker inequalities are true but do not imply the following bound $\sum1/s_i\leq1$ when $t=3$. The required stronger bound is $\sum(1-1/s_i)\geq2$, yielding $t-2$.

\subsection{The small plurigenera and the table of cases, pp.~409--410}

For $t=3$, let $a_j$ denote the number of multiplicities equal to $j$. The exact formulas are
\begin{align*}
 P_3&=\max(0,1-a_2),\\
 P_4&=\max(0,2-a_2-a_3),\\
 P_6&=\max(0,4-2a_2-a_3-a_4-a_5).
\end{align*}
They follow immediately from \eqref{cp2-x-plurigenus} and take the place of the table with four cases in the book. The partition on p.~409 should have $s_1=3$ in its third case, since the fourth treats $s_1\geq4$. Even then, $P_4$ and $P_6$ are not constant on the whole cases, as the table has them.

For a valid concrete example take a cyclic degree-twelve cover of $\mathbb P^1$ with exponents $4,3,5$ at three branch values. Their sum is twelve and they generate $\mathbb Z/12$. The inertia orders are $(3,4,12)$, and Riemann--Hurwitz gives genus three. Pair it with an étale cyclic degree-twelve cover of an elliptic curve, using the diagonal free action. The resulting surface is in Enriques's translation class and has
\[
 P_3=1,\qquad P_4=1,\qquad P_6=2.
\]
It belongs to the third case of the table, which has $P_4=0$ and $P_6=1$. So the difference occurs on actual surfaces, not only on triples of integers that belong to no surface. Similarly, $(2,5,10)$ gives a cyclic example with $P_4=P_6=1$, where the second case of the table has $P_6=0$.

The conclusion needed for ruledness nevertheless follows from the corrected formulas. The inequality $\sum1/s_i\leq1$ allows at most one multiplicity two. If $P_4=0$, either the triple is $(2,3,s)$ with $s\geq6$, or it is $(3,3,s)$ with $s\geq3$. In the former case $P_6=1$; in the latter $P_6\geq1$. Therefore every nonruled surface in the translation class satisfies
\[
 P_4+P_6\geq1.
\]
This argument does not even require the abelian least-common-multiple condition. That condition becomes indispensable for the finer $P_{12}>1$ distinction.

\subsection{The twelfth plurigenus and the existence condition, pp.~410--412}

For $t$ multiple fibres,
\[
 P_{12}=\max\left(0,12t-23-\sum_i\left\lceil\frac{12}{s_i}\right\rceil\right).
\]
The floor brackets are missing in the printed first formula on p.~411. They cannot be omitted: $\lceil12/s_i\rceil$ is generally not $(s_i+11)/s_i$.

If $t\geq5$, each ceiling is at most six, so
\[
 P_{12}\geq6t-23\geq7.
\]
The text bounds the sum by $24$, independently of $t$, and from this obtains the bound $12t-47$. But six multiplicities equal to two already give a sum of $36$. If $t=4$, the minimum is one, attained exactly for $(2,2,2,2)$; if one multiplicity is at least three, then $P_{12}\geq3$. This portion of the source's argument is correct after the earlier floor correction.

For $t=3$, suppose the orbifold degree in \eqref{cp2-x-rh} is positive and impose the abelian least-common-multiple condition. Order $s_1\leq s_2\leq s_3$. If $(s_1,s_2)=(2,3)$, divisibility forces $s_3=6$, which has degree zero and is excluded. If $(s_1,s_2)=(2,4)$, it forces $s_3=4$, also excluded. In particular the triple $(2,4,8)$ of the text does not occur: $8$ does not divide $\operatorname{lcm}(2,4)=4$.

The remaining cases give the required bound transparently. For $(2,5,s_3)$, divisibility and positive orbifold degree force $s_3=10$, and the ceiling sum is $6+3+2=11$. For $s_1=2$, $s_2\geq6$, the sum is at most ten. For $s_1=3$, the pair $s_2=3$ would force $s_3=3$ and degree zero, so $s_2\geq4$ and the sum is at most ten. If $s_1\geq4$, it is at most nine. Therefore $P_{12}>1$ in every positive-degree case. The last line of the book's enumeration also prints $s_1>4$, omitting equality; it should read $s_1\geq4$.

The footnote about Geppert is mathematically useful. The formal triple $(2,5,5)$ has positive orbifold degree but $P_{12}=1$. It violates the abelian condition because two does not divide five. Thus the strict inequality cannot be deduced from the floor formula and positive degree alone. Enriques explicitly says that his 1914 presentation did not make this condition clear, and attributes the criticism to Geppert (1931) and the explicit correction to Enriques--Campedelli (1934, \S~15).

When the orbifold degree is zero, the only multiplicity lists are $(2,2,2,2)$, $(2,3,6)$, $(2,4,4)$, and $(3,3,3)$. Their canonical indices divide twelve, and $P_{12}=1$. In the translation class this is exactly the bielliptic case. Positive degree gives Kodaira dimension one and $P_{12}>1$.

\subsection{A complete ruledness criterion}

\begin{theorem}
\label{cp2-x-ruled-criterion}
For a smooth projective complex surface $X$, the following are equivalent:
\[
 X\text{ is birational to a ruled surface},\qquad
 P_4(X)=P_6(X)=0,\qquad P_{12}(X)=0.
\]
\end{theorem}

The book's proof is incomplete because it applies the translation-class calculation to every nonruled irregular $p_g=0$ surface. The missing case can be supplied without altering the theorem. If $P_4=P_6=0$, powers of sections give $p_g=P_2=0$. When $q=0$, Castelnuovo's criterion applies; when $q>1$, Section~\ref{cp2-x-4} applies. Suppose $q=1$ and $X$ is minimal nonruled. Then $K_X^2=e(X)=0$. If the Albanese fibres have genus greater than one, Sections~\ref{cp2-x-10} and \ref{cp2-x-14} give the contradiction $P_4+P_6\geq1$.

If the Albanese fibres have genus one, write $f:X\to B$ with $B$ elliptic. The canonical bundle formula is
\[
 K_X\sim f^*L+\sum_i(m_i-1)F_i,
 \qquad \deg L=\chi(\mathcal O_X)=0.
\]
Here $L$ is the Hodge line and the multiple fibres are $m_iF_i$. For the general canonical bundle formula, see Bombieri--Mumford (1977, \S~1, Theorem~2, pp.~27--29). In the present characteristic-zero setting its multiple-fibre term follows locally from the ramification coordinate, and its base term from the relative dualizing sheaf. The monodromy character on the elliptic differential is retained in $L$; this is the datum that the argument with translations leaves out.

If there is any multiple fibre, then
\[
 P_4=h^0\!\left(B,L^4\otimes
 \mathcal O_B\left(\sum_i\left\lfloor4\left(1-\frac1{m_i}\right)\right\rfloor b_i\right)\right)>0,
\]
because the line bundle has positive degree, at least two. If there are no multiple fibres, the fibration is a smooth isotrivial elliptic bundle. Its differential monodromy has order $r\in\{1,2,3,4,6\}$. Thus $L^r\cong\mathcal O_B$. The case $r=1$ gives $p_g=1$ and is excluded; for each remaining order, either $r\mid4$ or $r\mid6$, again giving $P_4+P_6>0$. This covers nontranslation monodromy as well as the bielliptic examples.

Ruled surfaces have all positive plurigenera zero, as established earlier. Finally, a nonzero section of $4K_X$ or $6K_X$ has a nonzero power in $12K_X$. Hence $P_{12}=0$ implies $P_4=P_6=0$, and the reverse implication follows through ruledness. This completes the proof. For the same reason, among minimal surfaces with $p_g=0,q=1$, the condition $P_{12}=1$ still singles out the bielliptic case: a multiple fibre over the elliptic Albanese base contributes at least six to the degree defining $P_{12}$, while the translation case was handled above.

\section{Nota storica}
\label{cp2-x-15}
\BookPages{sec.X.15}{412}{Historical note}

The historical discussion on pp.~412--414 speaks openly about gaps. It identifies the original 1905 argument for Lemma~II as incomplete: the special members through a fixed bicanonical group could all coincide, counted with multiplicity. It then attributes the torsion-root strategy to Enriques's 1930 note and its exposition to Enriques--Campedelli (1934). It also acknowledges the rational-divisor selection problem called Hypothesis~II. So the book itself names both points.

The proposed covariant constructions do not, as printed, resolve every restriction-map, degeneration, and descent issue identified in Sections~\ref{cp2-x-6}--\ref{cp2-x-8}. Tsen's theorem repairs the function-field representability issue; isotriviality and the product quotient give a complete proof of the geometric conclusion when the Albanese fibres have genus greater than one.

The historical paragraph also presents the exclusion of multiple Albanese fibres in the genus-one case as a refinement based on Chisini's analysis of crossing branch curves, and attributes it to Enriques--Campedelli (1934, \S~12). Example~\ref{cp2-x-counterexample} shows that this refinement does not hold in the stated generality. The criterion for ruled surfaces and the constructions of the translation surfaces do not depend on it.

Finally, the book attributes the noncyclic examples to Bagnera--De Franchis (1907) and the general two-radical construction to Chisini (1921). For a modern presentation of the seven bielliptic families, see Nuer (2025, \S~2.1, Table~2 and Theorem~2.2).

\section{Superficie con curve pluricanoniche d'ordine zero: il modulo generale}
\label{cp2-x-16}
\BookPages{sec.X.16}{414}{Surfaces with pluricanonical curves of order zero: types with elliptic curves $K$ of general modulus}

\subsection{Numerical triviality and the two ordinary types, pp.~414--417}

The final classification concerns the minimal surfaces with $p_g=0$, $q=1$, and $K_X\equiv0$, now called bielliptic surfaces. It does not classify all minimal surfaces with $p_g=0,q=1,K_X^2=0$: Example~\ref{cp2-x-counterexample} has these latter invariants and $\kappa=1$. In the translation class, the distinction is the genus of the transverse curve in the product quotient. The phrase ``canonical curve of order zero'' must be read as numerical triviality on the minimal surface, with a nontrivial torsion canonical line bundle, not as $K_X\sim0$.

Adjunction gives $D^2=2p_a(D)-2$ for every divisor when $K_X\equiv0$. In the Kodaira-dimension-one class it gives $D^2\leq2p_a(D)-2$, with strict inequality only when $K_X\cdot D>0$. The strict inequality in the parenthesis on p.~415 does not hold for vertical elliptic fibres, for which both sides are zero. It is correct for a moving divisor transverse to the canonical elliptic fibration. Likewise, ``order $2\pi-2$'' on p.~414 means intersection with the selected genus-$\pi$ fibre, not a degree independent of the chosen polarization.

Write a bielliptic surface as
\[
 X=(E_0\times E_1)/G,
\]
with $G$ acting on $E_0$ by translations and $E_1/G\cong\mathbb P^1$. The group is abelian of rank at most two because it embeds into the torsion of $E_0$. Every automorphism of $E_1$ has the affine form $x\mapsto\lambda x+a$. A translation by $b$ commutes with it precisely when $(\lambda-1)b=0$.

For general modulus the only nontrivial multiplier is $\lambda=-1$, and commuting translations lie in $E_1[2]$. A subgroup with rational quotient must contain such an involution. The rank-at-most-two condition leaves
\[
 G\cong\mathbb Z/2\quad\hbox{or}\quad(\mathbb Z/2)^2.
\]
Without that rank condition the automorphism group of an elliptic curve does contain $(\mathbb Z/2)^3$, generated by all two-torsion translations and inversion. Thus the restriction comes from the surface's translation factor, not from the elliptic curve alone. This makes explicit a hypothesis suppressed in the short group argument on p.~415.

Type $I_a$ has a degree-two map $E_1\to\mathbb P^1$ with four branch points and is represented by
\[
 u^2=(z-a_1)(z-a_2)(z-a_3)(z-a_4)\varphi(x,y),
 \qquad f(x,y)=0.
\]
The printed radical includes $\varphi$. The contact divisor of the quadric $\varphi$ must define nontrivial two-torsion on the base cubic. Since the order is prime, the book's noncollinearity condition is sufficient here. The diagonal quotient construction makes the total surface smooth after normalization and gives determinant two.

For type $I_b$, let
\[
 A=\varphi(x,y)(z-a)(z-b),\qquad
 B=\psi(x,y)(z-d)(z-e),\qquad u=\sqrt A+\sqrt B.
\]
The four branch values have inertia order two, and the degree-four cover has total ramification eight. Riemann--Hurwitz gives genus one. The two quadratic torsion classes on the base cubic must be nonzero and distinct; over $\mathbb F_2$ this is exactly independence. Hence the stated contact condition is sufficient in this case. The printed $(x-b)$ on p.~416 must be $(z-b)$, as the subsequent formulas show.

The two involutions are correctly expressed by
\[
 u\longmapsto\frac{A-B}{u},\qquad
 u\longmapsto\frac{B-A}{u}.
\]
Their product is $u\mapsto-u$, the fixed-point-free translation involution. The displayed identity on p.~417 verifies the first map directly.

The asserted plane-quartic singularity description, however, does not follow from the general displayed equation. Eliminating radicals gives
\[
 u^4-2(A+B)u^2+(A-B)^2=0.
\]
Its coefficient of $z^4$ is $(\varphi-\psi)^2$, so it is generally of degree four in $z$, not degree two. For general coefficients the two nodes occur at $u=0$ and the two roots of $A-B$, rather than as a double point and an infinitely near double point at infinity. Special coordinate and coefficient choices can change that plane model, but they are not imposed in the source. The normalization still has genus one by the already correct ramification computation. This concerns only the description of the auxiliary plane model; surfaces of type $I_b$ exist.

\section{Segue: caso armonico}
\label{cp2-x-17}
\BookPages{sec.X.17}{417}{Continued: the harmonic case}

\subsection{The groups and the cyclic equation, pp.~417--419}

For harmonic modulus, $j(E_1)=1728$ and the multipliers are $1,-1,i,-i$. The composition table on p.~417 is a table of these four multiplier species, with subscripts recording changing translations. It is verified uniformly by
\[
 (a,\lambda)(b,\mu)=(a+\lambda b,\lambda\mu).
\]
A group involving multiplier $i$ contains a cyclic order-four subgroup. The translations commuting with it form $\ker(i-1)$, which has order two. Thus the two new groups are
\[
 \mathbb Z/4,\qquad\mathbb Z/4\oplus\mathbb Z/2.
\]
They yield determinants four and eight, respectively. The earlier ordinary groups remain possible on a harmonic elliptic curve; the cases here are the additional ones.

The order-four quotient has inertia orders $(4,4,2)$ and the cyclic equation
\[
 u^4=(z-a)(z-b)(z-d)^2\varphi(x,y)
\]
is correct. The exponents sum to four, so there is no additional branching at infinity. Riemann--Hurwitz gives genus one. The torsion class attached to $\varphi$ must have exact order four; noncollinearity alone does not suffice for this composite order.

The inverse-monodromy equation with exponents $(3,3,2)$ also gives a harmonic elliptic curve. The statement on p.~418 that it is birationally distinct merely because the permutations are inverted is not justified. For constant coefficients, both curves are elliptic with $j=1728$ and are isomorphic over $\mathbb C$. More explicitly, replacing $u$ by $(z-a)(z-b)(z-d)/u$ changes the first exponent vector to the second and replaces the coefficient by its inverse. In a family, this also changes the torsion marking; distinctions between marked covers or twists over a function field must be stated separately from birational distinctions between unmarked complex surfaces. Inversion of the branch generators alone does not establish the latter.

\subsection{The degree-eight equation and its variants, pp.~419--421}

The first formula on p.~419 is correct:
\begin{equation}
\label{cp2-x-correct-iib}
 u=\sqrt{(z-b)(z-d)\varphi(x,y)}
   +\sqrt[4]{(z-a)(z-b)^3\psi(x,y)},
 \qquad f(x,y)=0.
\end{equation}
In $\mathbb Z/2\oplus\mathbb Z/4$, its inertia elements at $a,b,d$ are
\[
 (0,1),\quad(1,3),\quad(1,0).
\]
They generate the group, have orders $4,4,2$, and sum to zero. These are exactly the three permutations written out on p.~419. Their product is the identity, as stated on p.~420, and the cover is unramified at infinity. Its genus is one.

The ``similar type'' of p.~420 is printed as
\[
 u=\sqrt{(z-a)(z-b)^3\varphi}
   +\sqrt[4]{(z-a)(z-d)\psi}.
\]
Here the signs of the two roots have changed places. As printed, the expression has the inertia orders $4,2,4,2$ at $a,b,d,\infty$, because the radicand of the fourth root has the degree two, and the curve would have
\[
 2g-2=8\left(-2+\tfrac34+\tfrac12+\tfrac34+\tfrac12\right)=4,
\]
so the genus three. What is meant is
\begin{equation}
\label{cp2-x-similar-iib}
 u=\sqrt[4]{(z-a)(z-b)^3\varphi}
   +\sqrt{(z-a)(z-d)\psi}.
\end{equation}
Its inertia elements at $a,b,d$ in $\mathbb Z/2\oplus\mathbb Z/4$ are
\[
 (1,1),\quad(0,3),\quad(1,0).
\]
They have the orders $4,4,2$ and the sum zero, so the genus is one.

But this is no other type. The automorphism $(x,y)\mapsto(x+y,y)$ of the group carries the three elements of \eqref{cp2-x-correct-iib} into these. In terms of functions: the field of \eqref{cp2-x-correct-iib} contains the square of its fourth root, and the product of this square with the square root is
\[
 \sqrt{(z-b)(z-d)\varphi}\cdot\sqrt{(z-a)(z-b)^3\psi}=(z-b)^2\sqrt{(z-a)(z-d)\varphi\psi}.
\]
So the field is also generated by an expression of the form \eqref{cp2-x-similar-iib}, with $\psi$ and $\varphi\psi$ in place of $\varphi$ and $\psi$. The remark of the book that the similar type cannot be reduced to the first by birational transformations does not hold.

The second note on p.~420 describes how the curve touches the lines $z=a$, $z=b$, $z=d$. It fits the expression
\[
 u=\sqrt{(z-b)(z-d)\varphi}+\sqrt[4]{(z-a)^3(z-b)\psi},
\]
which comes from \eqref{cp2-x-correct-iib} when the fourth root is replaced by its inverse. Over $a$ there are two separate points in each of which the tangent $z=a$ has a four-point contact; over $b$ two linear branches touch each other at one point, with $z=b$ as the common tangent; over $d$ there are four simple contacts. For \eqref{cp2-x-similar-iib} the same description holds with $a$ and $b$ exchanged.

In the summary on p.~421 the equation of type $II_b$ is printed as
\[
 u=\sqrt{(z-a)(z-b)^3\varphi(x,y)}
   +\sqrt[4]{(z-b)(z-d)\psi(x,y)}.
\]
Here the factors under the two roots have changed places; the equation meant is \eqref{cp2-x-correct-iib}. As printed, it has the inertia orders $2,4,4,2$ at $a,b,d,\infty$, and again a curve of genus three. With independent elliptic torsion data it would give a surface of Kodaira dimension one in the translation class, with four multiple fibres and $P_{12}=7$, and not a bielliptic surface with $P_{12}=1$.

For the corrected equation, the base-cubic data are a class $\eta$ of exact order two and a class $\theta$ of exact order four, with
\[
 \eta\ne2\theta.
\]
This ensures that the two Kummer extensions are independent. The source's final comparison of the contact sextuples expresses this last inequality correctly. Its preceding noncollinearity test for the order-four root still needs the exact-order strengthening.

The rationality of the deck transformations also needs a different proof from the one printed on p.~420. Two polynomial relations and their resultant show that $u'$ is algebraic over $\mathbb C(z,u)$, not that it is rational in $z,u$. For the independent radicals in \eqref{cp2-x-correct-iib}, the compositum is a Galois field of degree eight. The eight sums $\pm A+i^jB$ are distinct for general $z$, so $u=A+B$ is a primitive element. Hence every deck conjugate belongs to $\mathbb C(z,u)$ and is a rational function of $z,u$. This supplies exactly the conclusion needed, with its field-theoretic reason.

\section{Caso equianarmonico}
\label{cp2-x-18}
\BookPages{sec.X.18}{421}{The equianharmonic case}

\subsection{Classification and multiplier table, pp.~421--423}

For equianharmonic modulus, $j(E_1)=0$ and the multiplier group is $\mu_6$. If a group contains a multiplier of order three, commuting translations lie in $\ker(\zeta_3-1)$, a group of order three. If it contains a primitive sixth root, that kernel is trivial. The three new possibilities are therefore
\[
 G\cong\mathbb Z/3,\qquad\mathbb Z/6,
 \qquad(\mathbb Z/3)^2.
\]
This proves the classification sketched by lifting projectivities of the three branch points on p.~422. The rank restriction from the other elliptic factor remains understood.

The five-row composition array on p.~422 is again verified by multiplying the six linear multipliers. One entry is a misprint: the fourth row repeats $\pi\omega=\pi$ after already giving $\pi\omega=\omega_1$. It must be $\tau\omega=\pi$. All other displayed species products agree with the affine composition rule.

Type $III_a$ is represented by
\[
 u^3=(z-a)(z-b)(z-d)\varphi(x,y),\qquad f(x,y)=0.
\]
Its inertia orders are $(3,3,3)$, and the base-cubic torsion datum must be nonzero of order three. Type $III_b$ is
\[
 u^6=(z-a)(z-b)^2(z-d)^3\varphi(x,y),\qquad f(x,y)=0,
\]
with inertia orders $(6,3,2)$ and a base-cubic torsion class of exact order six. Both exponent sums are divisible by the radical index, so infinity is unramified, and both normalized transverse curves have genus one. For type $III_b$, the source's condition of noncollinearity must again be strengthened: a class of order two or three is nonzero but does not produce a connected degree-six elliptic cover.

\subsection{The two cubic radicals, pp.~423--424}

The degree-nine equation is correct:
\[
 u=\sqrt[3]{(z-a)^2(z-d)\varphi(x,y)}
   +\sqrt[3]{(z-b)(z-d)^2\psi(x,y)},
 \qquad f(x,y)=0.
\]
The inertia elements in $(\mathbb Z/3)^2$ are $(2,0)$, $(0,1)$, and $(1,2)$. They generate the group and sum to zero. The three products of three-cycles displayed on p.~424 give exactly these translations on the two indices. Consequently there is no inertia at infinity, the total ramification is eighteen, and Riemann--Hurwitz gives genus one. The existence of order-three automorphisms fixing points makes the elliptic curve equianharmonic.

On the base cubic, the two nontrivial $3$-torsion classes must be linearly independent over $\mathbb F_3$. The printed requirement that their contact triples be nonequivalent excludes equality but does not exclude negatives. If the second class is the negative of the first, the compositum has degree three rather than nine. This is a real missing connectedness condition in the stated normal form. With independence imposed, the primitive-element argument from Section~\ref{cp2-x-17} applies to the nine sums and verifies that the branch permutations extend to birational deck transformations. No resultant argument is required.

\section{Riassunto}
\label{cp2-x-19}
\BookPages{sec.X.19}{424}{Summary}

\subsection{The seven families and the table of plurigenera, pp.~424--425}

The seven-family classification is correct after repairing the normal forms and connectedness conditions. Every type exists: embed the relevant group $G$ into the torsion translations of an elliptic curve $E_0$, let it act on $E_1$ with the specified multiplier and translation subgroup, and take the free diagonal quotient. Conversely, the commuting-translation calculation in Sections~\ref{cp2-x-16}--\ref{cp2-x-18} gives exactly these seven groups. Nuer (2025, \S~2.1, Table~2 and Theorem~2.2/Table~3) provides a modern presentation of the families, fibre multiplicities, and canonical orders.

\begin{center}
\begin{tabular}{c c c c c}
Type & $G$ & $n$ & Multiple-fibre orders & $\operatorname{ord}(K_X)$\\
\hline
$I_a$ & $\mathbb Z/2$ & $2$ & $(2,2,2,2)$ & $2$\\
$I_b$ & $(\mathbb Z/2)^2$ & $4$ & $(2,2,2,2)$ & $2$\\
$II_a$ & $\mathbb Z/4$ & $4$ & $(2,4,4)$ & $4$\\
$II_b$ & $\mathbb Z/2\oplus\mathbb Z/4$ & $8$ & $(2,4,4)$ & $4$\\
$III_a$ & $\mathbb Z/3$ & $3$ & $(3,3,3)$ & $3$\\
$III_b$ & $\mathbb Z/6$ & $6$ & $(2,3,6)$ & $6$\\
$III_c$ & $(\mathbb Z/3)^2$ & $9$ & $(3,3,3)$ & $3$
\end{tabular}
\end{center}

The modulus restrictions concern $E_1$, namely the book's curves $K$ on which the nontranslation automorphisms act. The summary on pp.~424--425 instead writes $C$ when calling the curves general, harmonic, or equianharmonic. That is a swapped fibre label. The orbit elliptic curve $C$ can have general modulus even in the harmonic and equianharmonic cases.

Let $r=\operatorname{ord}(K_X)$. A torsion line bundle on a projective variety has a nonzero section only if it is trivial: an effective divisor numerically equivalent to zero has zero intersection with an ample divisor, hence is zero. Therefore
\begin{equation}
\label{cp2-x-periodic-plurigenera}
 P_m=\begin{cases}1,&r\mid m,\\0,&r\nmid m.\end{cases}
\end{equation}
This gives the complete table, rather than only selected values:
\[
\begin{array}{c|ccccc}
\text{type}&P_2&P_3&P_4&P_6&P_{12}\\\hline
I_a,I_b&1&0&1&1&1\\
II_a,II_b&0&0&1&0&1\\
III_a&0&1&0&1&1\\
III_b&0&0&0&1&1\\
III_c&0&1&0&1&1
\end{array}
\]
The first two rows of the table in the book agree with this. In the equianharmonic rows, $P_4=1$ has to be $P_4=0$ in all three types, and $III_c$ has $P_3=1$, not the $P_3=0$ that the book gives when it groups this type with $III_b$. The book's own floor formula gives the values of the table above.

The equality $P_{12}=1$ and the numerical condition $K_X\equiv0$ are valid characterizations within the minimal $p_g=0,q=1$ setting explained in Section~\ref{cp2-x-14}. The bare existence of an elliptic Albanese fibration is not such a characterization, because multiple fibres with nontranslation monodromy give the counterexample of Section~\ref{cp2-x-11}.

\subsection{The canonical cover and the final adjoint equation, pp.~425--426}

The historical ``hyperelliptic'' or ``abelian proper'' covering surface is an abelian surface. Its modern construction is the canonical cyclic cover
\[
 \widetilde X=\operatorname{Spec}_X
 \left(\bigoplus_{j=0}^{r-1}\omega_X^{-j}\right),
\]
after choosing a trivialization of $\omega_X^r$. Exact order $r$ makes it connected, and characteristic zero makes it étale. In the product presentation, it is the quotient of $E_0\times E_1$ by the kernel of the multiplier character on the holomorphic two-form. That kernel acts by translations on both factors, so its quotient is an abelian surface. Hence
\[
 p_g(\widetilde X)=1,\qquad q(\widetilde X)=2,
 \qquad\chi(\mathcal O_{\widetilde X})=0,
 \qquad P_m(\widetilde X)=1\quad(m\geq1).
\]
This proves the assertion about the covering surface directly and clarifies that its canonical triviality is linear, whereas the original surface has a nontrivial torsion canonical class.

For type $I_a$, $r=2$. The book describes the cover by extracting a square root of a biadjoint expression on a model $F_m\subset\mathbb P^3$. The biadjoint degree should be $2m-8$, twice the adjoint degree $m-4$, with the usual adjoint conditions along the singular locus of the model. The text prints $\varphi_{2n-8}$ twice although the surface degree is denoted $m$; the index should be $m$. One must take the normalization and interpret the equation on the smooth model: the apparent branch divisor has even multiplicities and the resulting canonical cover is étale. Merely adjoining a square root of an arbitrary polynomial of that degree would not establish this.

The closing historical notes attribute the seven families to Bagnera--De Franchis and independently to Enriques--Severi, and the algebraic presentation here to Enriques's 1934 note using Chisini's work. The chapter's lasting results are the ruledness criterion and the bielliptic classification; their modern proofs require the explicit corrections above, and the asserted exhaustion of all $p_g=0,q=1$ surfaces by the translation class must be discarded.

\Entry{comm}{15}\chapter{Classificazione generale delle superficie}
\label{cp2-ch-xi}\ChapterEnglish{General classification of surfaces}

Chapter XI (pp.~427--464) assembles the numerical classification, the geometry of continuous transformation groups, and the distinction between canonical divisors of positive and zero order. Its four principal classes survive as the four Kodaira dimensions. A substantial subsidiary identification does not: a surface with \(p_a=-1\), equivalently \(\chi(\mathcal O_X)=0\), need not have a positive-dimensional group of birational transformations. The missing case is an isotrivial elliptic surface whose finite monodromy acts nontrivially on the elliptic differential. This distinction, already necessary in Chapter X, must be retained throughout the present chapter. Here ``abelian surface'' translates Enriques's \emph{superficie iperellittica}; his \emph{superficie ellittica}, when defined by an elliptic transformation group, is a narrower notion than a modern surface admitting a genus-one fibration.

\section{Introduzione}
\label{cp2-xi-1}
\BookPages{sec.XI.1}{427}{Introduction}

The opening quotation from Castelnuovo's Bologna lecture of 1928 describes a method of constructing examples, testing conjectures, and only then seeking proofs (pp.~427--428). It supplies historical evidence about that method, not a proof of the classifications subsequently announced. Enriques's comparison between ordering surfaces by degree and ordering them by sectional genus is likewise an observation about the choice of parameter problem. There is no single parameter space in which the two informal uses of ``more general'' are being compared.

For a smooth member \(H\) of a base-point-free system on a specified smooth model, adjunction, already established earlier, gives
\[
2p_a(H)-2=H^2+K_XH.
\]
Thus \(n>2\pi-2\), \(n=2\pi-2\), and \(n<2\pi-2\) express respectively \(K_XH<0\), \(K_XH=0\), and \(K_XH>0\), when \(n=H^2\) and \(\pi=p_a(H)\). The distinction concerns the moving system after its base points have been resolved. For ample \(H\) on a minimal surface with \(K_X\) nef, equality forces \(K_X\equiv0\) by the Hodge index theorem. Equality for an arbitrary fibre of a pencil does not force this: an elliptic fibre has \(H^2=K_XH=0\) on many surfaces of Kodaira dimension one. Consequently the sectional descriptions in the classification must concern sufficiently positive systems, not every base-point-free divisor indiscriminately.

The four families announced on p.~429 become
\[
\kappa(X)=-\infty,\quad0,\quad1,\quad2.
\]
The first consists of rational and ruled surfaces; the second has torsion canonical bundle on its minimal model; the third has a pluricanonical genus-one fibration; the fourth has a canonical model with ample canonical divisor and at worst rational double points. These are announcements at this point, justified by the preceding chapters together with the qualifications below. The phrase about infinitely many exceptional curves does not say that every minimal ruled surface contains infinitely many \((-1)\)-curves: \(\mathbb P^2\) and \(\mathbb P^1\times\mathbb P^1\) contain none. The older language also concerns rational moving curves and their behaviour under birational changes. The distinction made earlier between a contractible exceptional curve and a fibre of square zero remains essential.

\section[Trasformazioni e rigate]{Superficie che ammettono una serie continua di trasformazioni birazionali in se stesse: casi che conducono alle rigate}
\label{cp2-xi-2}
\BookPages{sec.XI.2}{429}{Surfaces that admit a continuous series of birational transformations into themselves: the cases that lead to ruled surfaces}

\subsection{The four criteria and the meaning of a continuous group}

On pp.~429--430 Enriques states four ruledness criteria: an effective rational one-dimensional transformation group; a connected group acting nontrivially on the members of a positive-dimensional linear system; a group of dimension at least two with one-dimensional general orbits, or of dimension at least three with two-dimensional general orbits; and families whose iterated products have unbounded dimension. The footnote to the second criterion explicitly interprets ``transitively'' as permuting the curves in infinitely many ways. It does not require a transitive action on the entire projective parameter space.

These criteria have clean modern proofs. Work birationally on the minimal model when \(X\) is not ruled. Birational self-maps of this model are regular. Its connected automorphism group is an abelian variety: by Chevalley's theorem a nonproper connected automorphism group would contain \(\mathbb G_a\) or \(\mathbb G_m\), whose general orbit closures give a uniruling. This is Brion's Proposition~7.1.4 in \emph{Some structure theorems for algebraic groups}; the representability and tangent-space statements are in Theorem~7.1.1. For complex surfaces, uniruledness implies ruledness. A connected affine one-dimensional group is therefore impossible on a nonruled surface, proving the first criterion.

For the second criterion a connected group fixing a line-bundle class acts projectively on its sections. An abelian variety has no nonconstant algebraic homomorphism to the affine group \(\operatorname{PGL}\), so this action is trivial. Passing to the graph of the linear system gives the same conclusion for a rationally defined system. The finite stabilizer of an ample line bundle on an abelian variety is a particularly transparent instance; it is not the connected group that preserves its numerical class. The distinction is the one already made in Chapter IX between linear equivalence and numerical equivalence.

For the dimension criterion, an effective action of an abelian variety on a smooth projective variety has finite stabilizers after passing to the induced Albanese action. Equivalently, the homomorphism from the acting abelian variety to \(\operatorname{Alb}(X)\) has finite kernel; a positive-dimensional kernel fixing a point would act trivially. Therefore the dimension of an effective connected group is at most the dimension of its general orbit. On a nonruled surface the possibilities are dimension one with elliptic orbits, and dimension two with an open orbit. This proves exactly the exclusions in criterion~3.

Finally a connected algebraic family through the identity lies in the finite-dimensional group \(\operatorname{Aut}^0(X)\); its product families have bounded dimension. This proves criterion~4 in the sense actually used on p.~433. One must retain that meaning. An automorphism group can have infinitely many discrete components, and translating a connected family into a nonidentity component may generate infinitely many components without unbounded dimension. Such a phenomenon does not meet the dimension-growth hypothesis of Enriques's proof.

\subsection{What the original arguments supply}

The first proof imports the Noether--Enriques ruledness theorem, citing Conforto, Book~II, Chapter~I, \S\S4--6, and attributes an earlier group-action argument to Painlev\'e. The second imports the finiteness theorem for automorphisms of a curve of genus at least two, called Schwarz's theorem, and the fact that an elliptic curve has only finitely many automorphisms preserving a positive-degree line bundle. Both facts are adequate for the one-dimensional orbit argument. The book's further reduction of a general linear system to an invariant pencil (p.~432) is a sketch: a centralizer need not fix each point fixed by a chosen element, and the existence of the required nontrivially acted-on invariant line is not supplied by the sentence about centralizers. The projective-representation argument above replaces that reduction.

The stabilizer and infinitely-near-point arguments on pp.~432--433 similarly require independence of imposed point conditions, algebraicity of the stabilizers, and eventual detection of a nontrivial transformation by a finite jet. A formal automorphism acting identically at every order is indeed the identity, but the claimed one-dimensional stabilizer does not follow merely by counting the chosen points. These are gaps in the local proof of a correct criterion, not counterexamples to it. The preceding abelian-group argument supplies the missing structure.

Picard's observation on p.~431 needs a further argument: the transformations of one fixed degree are parametrized by algebraic conditions, but this set is generally not a group, since composition can increase degree. On a fixed projective minimal nonruled model the automorphism scheme and its identity component give the required algebraic group. The argument cannot be transplanted unchanged to arbitrary bounded-degree pieces of the Cremona group.

The numerical calculation in the fourth proof is valid after resolving the base cluster. If the birational transforms of a general curve have fixed moving square \(n\), fixed geometric genus \(\pi\), and multiplicities \(h_i\), then
\[
N_r=n+\sum_i h_i^2,\qquad
\Pi_r=\pi+\sum_i\frac{h_i(h_i-1)}2,
\]
and hence
\[
N_r-2\Pi_r=n-2\pi+\sum_i h_i.
\]
If the image curves form a genuinely \(r\)-dimensional family, the characteristic-system estimate \(h^0(N_{C/X})\ge r\), together with \(h^0(L)\le\deg L+1\) for an effective line bundle on an integral curve, gives \(N_r\ge r-1\). The source does not justify that the chosen curve has finite stabilizer in every product family; this is the missing premise of its dimension growth. Conditional on that premise, its inequalities
\[
\sum h_i^2>(2\pi-n)^2,\qquad
\sum h_i\ge\sqrt{\sum h_i^2}>2\pi-n
\]
do imply \(N_r>2\Pi_r-2\), even with more strength than needed. Chapter X's negative-canonical-intersection criterion then applies. The numerical identities themselves are correct.

\section{Superficie ellittiche e iperellittiche}
\label{cp2-xi-3}
\BookPages{sec.XI.3}{433}{Elliptic and hyperelliptic surfaces}

\subsection{Surfaces which actually possess the group}

The forward classification on pp.~433--438 starts with an existing positive-dimensional group. Subject to this hypothesis, its central conclusion is correct. A two-dimensional connected group acting effectively on a nonruled minimal surface is an abelian surface acting by translations, and the surface itself is an abelian surface after choosing an origin. Its open orbit is already closed because the group is proper. A stabilizer is finite; quotienting the group by that stabilizer yields the effective translation group. In an effective transitive commutative action a stabilizer fixes every point and is therefore trivial. This proves simple transitivity more directly than the auxiliary parameter surface of p.~436.

The calculation of invariants is immediate from translation-invariant differential forms:
\[
\Omega_A^1\simeq\mathcal O_A^{\oplus2},\quad
K_A\sim0,\quad q(A)=2,\quad p_g(A)=1,
\quad p_a(A)=-1,\quad P_m(A)=1.
\]
These are geometric facts about the minimal abelian surface. Blowing up a point introduces a positive exceptional canonical divisor, without changing \(p_g,q\), or any plurigenus. Thus ``canonical curve of order zero'' always requires the pure, minimal-model convention of the earlier chapters.

For a one-dimensional elliptic group acting on a nonruled surface of Kodaira dimension one, the modern description is a free diagonal quotient
\[
X=(C\times E)/G,
\]
where \(g(C)\ge2\), \(E\) is elliptic, and the finite group \(G\) acts on \(E\) by translations. Let \(B=C/G\) have genus \(b\). The two projections give the elliptic-orbit fibration over \(B\) and a fibration over the elliptic curve \(E/G\). Cohomology of the finite \'etale quotient gives
\[
q=b+1,\qquad p_g=b,\qquad\chi(\mathcal O_X)=0,
\qquad K_X^2=0.
\]
The cases of Kodaira dimension zero with a one-dimensional group are the bielliptic surfaces, already treated in Chapter X; abelian surfaces can also contain one-dimensional elliptic translation subgroups. This proves the forward assertions of p.~434 without using the converse stated later. The quotient description and its translation/nontranslation distinction are explicitly recorded in Catanese, Frapporti, Glei\ss ner, Liu, and Sch\"utt (2025, Lemma~1.1).

The source's computation \(\Delta=0\), \(12p_a-p^{(1)}+13=0\) is consistent with these invariants. To conclude the two separate equalities \(p_a=-1\) and \(p^{(1)}=1\), however, one also needs the prior nonruled inequalities or the quotient structure; a single equation alone does not determine two integers. If a transverse curve \(T\) maps to \(B\) with degree \(n\) and the orbit fibration has multiple fibres of orders \(s_i\), Riemann--Hurwitz gives
\[
g(T)=1+n(b-1)+\frac n2\sum_i\left(1-\frac1{s_i}\right).
\]
This is the formula on p.~435. It presupposes the described ramification and no additional branch points. The letters \(C\) and \(K\), used consistently for the two fibrations on p.~434, are interchanged in the explanatory list on p.~435; the invariant interpretation removes that ambiguity. The determinant and the multiplicities do not determine the complex structure or the monodromy representation by themselves. The strict comparison \(\pi>\varrho\) later printed on p.~439 also needs qualification: Riemann--Hurwitz gives only \(\pi\ge\varrho\) in the stated range. The determinant-one product \(B\times E\) has transverse fibres isomorphic to \(B\), so equality occurs.

\subsection{Irregularity of Jacobians and abelian varieties}

The assertion \(q(A)=\dim A\) on pp.~437--438 is correct. The successive restriction argument, extending the third equivalence criterion to arbitrary dimension, is only sketched. It needs an actual injectivity theorem for restriction on \(\operatorname{Pic}^0\), rather than the claim that every pair of inequivalent divisors stays inequivalent on each special coordinate subvariety. Chapter~III, ``Criteri d'equivalenza'', and Chapter IX's treatment of Picard varieties and equivalence give the earlier dependencies. For a complex torus \(A=\mathbb C^g/\Lambda\), invariant \((0,1)\)-forms give \(h^1(\mathcal O_A)=g\); equivalently its dual abelian variety has dimension \(g\). This supplies a complete modern calculation without the restriction induction.

The intermediate claim about the symmetric square is also correct: \(q(C^{(2)})=g(C)\), as follows by taking the symmetric invariant part of the one-forms on \(C\times C\). For a divisor on an abelian subvariety, the source's lower bound from its translation orbit requires a sufficiently ample divisor with finite stabilizer. An arbitrary divisor can have a positive-dimensional translation stabilizer. The claimed increase from \(r\) to \(r+p-q\) independent divisor classes is not proved merely by sweeping a divisor with the complementary group; the dual product isogeny supplies the missing Picard-variety statement.

Poincar\'e reducibility supplies a complement to an abelian subvariety only up to isogeny. After a finite \'etale cover the product calculation is valid, and \(\chi(\mathcal O)\) multiplies by the degree. Thus the printed formula
\[
24(p'_a+1)=24n(p_a+1)
\]
has the expected consequence \(p'_a=-1\) when \(p_a=-1\). The factor 24 is harmless. Two references on p.~438 have to be changed: ``Cap.~X, \S9'' should refer to Chapter IX's abelian-variety discussion, and ``Cap.~V; \S28'' to Chapter V, \S8. The p.~437 dimensions of subgroup and ambient group are also reversed in print; they must be \(q\) and \(p\), respectively.

\section[Caratterizzazione mediante i generi]{Caratterizzazione delle superficie ellittiche e iperellittiche mediante i valori dei generi}
\label{cp2-xi-4}
\BookPages{sec.XI.4}{438}{Characterization of the elliptic and hyperelliptic surfaces by the values of the genera}

\subsection{The monodromy, and an explicit example}

The converse on pp.~438--445 does not hold as stated. It does not follow from \(p_a=-1\) and \(p^{(1)}=1\) that the surface admits an elliptic transformation group. The proof on p.~439 considers two possible genera for the base of the canonical elliptic fibration, namely \(b=q=p_g+1\) and \(b=q-1=p_g\), and excludes the first by omitting a degree-zero factor in the canonical bundle. That first case really occurs.

\begin{example}[A smooth isotrivial fibration with \(p_g=1\), \(q=2\), and no continuous automorphisms]
\label{cp2-xi-monodromy-example}
Let \(B\) be a smooth curve of genus two and choose a nontrivial two-torsion line bundle \(\eta\in\operatorname{Pic}^0(B)\). The associated connected \'etale double cover \(C\to B\) has genus three and a fixed-point-free deck involution \(\sigma\). Let \(E\) be any elliptic curve, and set
\[
X=(C\times E)/\langle(\sigma,[-1])\rangle.
\]
The diagonal action is free because \(\sigma\) is free, so \(X\) is smooth and the quotient map is \'etale of degree two. Since \(K_{C\times E}=\operatorname{pr}_C^*K_C\), one has \(K_X^2=0\), \(K_X\) nef, and \(\kappa(X)=1\). Invariant one-forms come only from \(B\), so \(q=2\). The anti-invariant part of \(H^0(C,K_C)\) is \(H^0(B,K_B\otimes\eta)\), of dimension one; tensoring with the anti-invariant differential on \(E\) gives \(p_g=1\). Consequently \(\chi=0\) and \(p_a=-1\).

The fibration \(f:X\to B\) is smooth, with every fibre isomorphic to \(E\), but
\[
\omega_X\simeq f^*(\omega_B\otimes\eta),\qquad
P_m=h^0(B,\omega_B^{\otimes m}\otimes\eta^{\otimes m}).
\]
Thus \(P_1=1\) and \(P_m=2m-1\) for \(m\ge2\); in particular \(P_4=7\). Finally,
\[
H^0(X,T_X)=H^0(C\times E,T_{C\times E})^{\langle(\sigma,[-1])\rangle}=0,
\]
because \(H^0(C,T_C)=0\) and \([-1]\) negates the one-dimensional space of vector fields on \(E\). In characteristic zero the identity component of the automorphism group is therefore trivial. Since \(X\) is minimal and nonruled, this also excludes a continuous birational transformation group.
\end{example}

So the assertion on p.~442, that a surface with \(q=2\) and a pencil of base genus two has \(p_g\ge2\), does not hold for this surface. The same applies to the equivalences stated on pp.~443 and 460--461, and to the row \(p_a=-1\) on p.~464. Taking \(B\) of any genus \(b\ge2\) gives \(q=b\), \(p_g=b-1\), and the same absence of continuous automorphisms, so the issue includes the \(p_g>1\) case of p.~438. The general distinction between translation and nontranslation monodromy is the one in Catanese, Frapporti, Glei\ss ner, Liu, and Sch\"utt (2025, Lemma~1.1).

For a relatively minimal genus-one fibration in characteristic zero, put \(\mathcal L=(R^1f_*\mathcal O_X)^\vee\). The missing term is visible in the canonical bundle formula
\[
\omega_X\simeq f^*(\omega_B\otimes\mathcal L)
 \otimes\mathcal O_X\left(\sum_i(m_i-1)F_i\right),
\qquad f^{-1}(b_i)=m_iF_i,
\]
where \(\deg\mathcal L=\chi(\mathcal O_X)\). Bombieri and Mumford (1977, \S1, Theorem~2, pp.~27--29) give this formula for an arbitrary nonsingular base. Their line bundle denoted \(L\) is the dual of \(\mathcal L\) used here; in characteristic zero their torsion term vanishes and all multiple fibres have coefficient \(m_i-1\). For a quasi-bundle \(\mathcal L\) is torsion. Trivial \(\mathcal L\) gives \(q=b+1\), \(p_g=b\); nontrivial \(\mathcal L\) gives \(q=b\), \(p_g=b-1\). The vanishing of Euler defects forces constant \(j\), but does not trivialize \(\mathcal L\). This is the step on p.~439 that does not hold; the conclusion that the fibration is isotrivial is correct.

\subsection{The Albanese lemma and the subsequent branch calculation}

The lemma on pp.~440--441 remains correct with its stated hypothesis: if \(q=2\) and there is no pencil with base genus two, the Albanese morphism has two-dimensional image, hence is generically finite onto an abelian surface. Indeed an Albanese image of dimension one has, after Stein factorization, genus exactly \(q\); this is Chapter IX's Picard--Albanese result in modern form. It is preferable to Enriques's incidence construction, whose restriction and equivalence steps require the precise earlier criteria. The source's \(L\)-curves lie on \(\Phi\), not on \(F\).

The next step, that \(p_a=-1,p_g=1\) excludes that genus-two pencil, is the one that does not hold. In the displayed Euler formula on p.~442, the coefficient \(8(\pi-1)\) has to be changed as well: a fibration over a base of genus two contributes \(4(\pi-1)\). The corrected equality is
\[
e(X)=\Delta+4(\pi-1)=12\chi(\mathcal O_X)-K_X^2.
\]
For \(\chi=0\) it still forces \(K_X^2=\Delta=0\) and \(\pi=1\), using nefness on the nonruled minimal model. It does not force trivial elliptic monodromy, and hence gives no lower bound \(p_g\ge2\).

When the Albanese map really is generically finite, the ramification identity \(K_X=a^*K_A+R=R\) explains why absence of ramification leads to an \'etale cover of an abelian surface. Such a cover is again abelian, by the finite-cover result of Chapter IX. If the branch locus is a union of elliptic curves, lifting a connected translation group through a branched cover requires preservation of the covering data, not just of the reduced branch set. The source omits that lifting justification. A finite cover of the acting elliptic group can supply the lift in the appropriate equivariant situation; it does not remedy the missing Albanese-dimension-one surfaces.

For the translation case with base genus one and at least one multiple fibre, the plurigenus calculations on pp.~442--443 are sound. The canonical coefficients are \((m_i-1)F_i\). Squaring makes one whole fibre move for each multiple fibre, with residue \((m_i-2)F_i\). If there are \(r\ge2\) such fibres, the induced base line bundle has degree \(r\) and hence \(r\) sections. If there is just one, the fourth power has base degree at least two and therefore at least two sections. Thus \(P_4>1\). An abelian surface instead has \(P_4=1\). This distinction survives, although \(P_4>1\) does not imply a continuous group: the preceding example has \(P_4=7\).

\subsection{What remains true of \texorpdfstring{$\chi=0$}{χ=0}}

The numerical conclusion \(\chi=0\Rightarrow K_X^2=0\) for a minimal nonruled complex projective surface is correct. The source's p.~445 proof establishes it only in a restricted branch situation and acknowledges the missing case of arbitrary multiple branch components in a footnote. For an ordinary simply branched cover with reduced nodal--cuspidal branch curve of normalization genus \(\varrho>1\), its Severi inequality and characteristic-series estimate read
\[
24\chi(\mathcal O_X)\ge6(\varrho-1)-2\tau,
\qquad
2\delta+3\tau\le2(\varrho+\delta+\tau-1).
\]
The second gives \(\tau\le2(\varrho-1)\), so the first is strictly positive. This numerical deduction is valid under the branch and moving-family hypotheses. It is not a proof for an arbitrary generically finite map with nonreduced discriminant.

A modern replacement uses the classification and Noether's formula: minimal general-type surfaces have \(\chi>0\); the remaining nonruled cases with \(\chi=0\) are abelian surfaces, bielliptic surfaces, and properly elliptic quasi-bundles. The last class has both translation and nontranslation monodromy. The correct automorphism criterion within that class is that the finite group act by translations on the elliptic factor. Simple abelian surfaces have no elliptic subgroup; those containing an elliptic curve are isogenous to a product of two elliptic curves. The product decomposition is up to isogeny, not generally an isomorphism. These facts explain the discussion on p.~444 and give its precise form. The forward summary on p.~443 also needs the bielliptic case: these surfaces have \(p_g=0,q=1\) and an elliptic automorphism group, so the printed restriction \(p_g\ge1\) omits cases already present in Chapter X.

The historical note on p.~446 attributes the analytic group classification to Picard and Painlev\'e and the geometric formulations to Enriques and Severi. It specifically acknowledges that Picard's omission of the canonical-divisor condition had been encouraged by an error of Noether. These are historical attributions, distinct from the modern monodromy correction required by the numerical converse.

\section[Superficie con genere geometrico e lineare uno]{Superficie coi generi \texorpdfstring{\(p_g=1\)}{pg = 1} e \texorpdfstring{\(p^{(1)}=1\)}{p(1) = 1}}
\label{cp2-xi-5}
\BookPages{sec.XI.5}{447}{Surfaces with the genera $p_g=1$ and $p^{(1)}=1$}

\subsection{The trichotomy, with its overlaps made explicit}

On pp.~447--450 the three families are K3 surfaces, abelian surfaces, and surfaces with a genus-one fibration. They are not disjoint as written: some K3 and abelian surfaces have such fibrations. A disjoint birational classification under \(p_g=1\), \(K_X^2=0\) is obtained by separating \(\kappa=0\) from \(\kappa=1\). In the former case the minimal surface is K3, with \(q=0\), or abelian, with \(q=2\). In the latter case it is properly elliptic and \(q\in\{0,1,2\}\). For \(q=2\), both monodromy cases of the preceding section must be allowed.

The assertion \(p_a\ge-1\), equivalently \(q\le2\), is true. The lengthy construction in an ambient Picard variety on pp.~448--449 does not prove it: the chosen intermediate varieties need not be smooth, their incidence dimensions are assumed, and restriction of the claimed characteristic system need not have the asserted rank. In particular, the displayed calculation of a dimension at least three is conditional on these unproved incidence statements. A precise replacement is the Castelnuovo--de Franchis argument in Section~\ref{cp2-xi-8}. If \(q>2\) and \(p_g=1\), it produces a fibration over a base of genus at least two. Its fibres cannot be rational, since then \(p_g=0\). For a relatively minimal such fibration both \(K_X^2\) and its topological Euler number are nonnegative, contradicting
\[
12\chi(\mathcal O_X)=12(2-q)<0.
\]
The same argument validates the weaker assertion on p.~449 that a surface with \(p_g<3\) and \(q>2\) has an irrational pencil.

The printed three-line inequality at the bottom of p.~449 needs more than one change. For a fibration of fibre genus \(g\) over base genus \(b\), the correct formula is
\[
e(X)=\Delta+4(g-1)(b-1),\qquad
12(p_a+1)-p^{(1)}+1=e(X)\ge0
\]
when \(g,b\ge1\). Thus \(12(p_a+1)\ge p^{(1)}-1\ge0\). The source reverses the first comparison; in the middle expression it both reverses the inequality and omits the final \(+1\); and in the equality case it prints \(p_a=1\) instead of \(-1\). Thus all three printed lines require correction. The intended conclusions \(p_a\ge-1\) and \(p_a=-1\Rightarrow p^{(1)}=1\) do follow from the corrected formula.

The regular assertion imported from Chapter VII is that \(p_g=q+1=1\), \(P_2=1\), and \(K_X^2=0\) characterize the K3 case; positive canonical order instead gives a genus-one fibration and \(P_2>1\). The abelian criterion \(p_g=1,q=2,P_4=1\) also survives. Proposition~c), as printed across pp.~447--448, first assumes canonical order zero and then allows an elliptic alternative with \(P_4>1\). Those two conditions are incompatible: a trivial canonical bundle has every \(P_m=1\). The second alternative belongs to the positive-canonical-order case. The wording can be corrected in more than one way. In the remaining case \(p_g=q=1\), one has \(\chi=1\), so the canonical fibration has elliptic base and \(\deg\mathcal L=1\). The canonical formula gives
\[
P_2=h^0\left(B,\mathcal L^{\otimes2}\otimes
 \mathcal O_B\left(\sum_i\left\lfloor2(1-1/m_i)\right\rfloor b_i\right)\right)\ge2.
\]
The nontrivial paracanonical classes have one moving fibre, together with the fixed fractional-fibre contributions. This proves the conclusion on p.~450. It also explains why a special adjoint system cannot be handled merely by its virtual dimension: in the source's argument the auxiliary curve must be sufficiently positive for the displayed adjoint dimension and deficiency to have the claimed values.

For the \(p_g=q=1\) example referred to on p.~450, one must use the corrected branch description in Chapter X, \S11. The text's invitation to classify all such surfaces is a historical research invitation; it is not an assertion that their classification remains unchanged or entirely open today.

\subsection{Canonical torsion and the twelfth plurigenus}

The last paragraph of p.~450 supplies the four classes with torsion canonical bundle: Enriques, bielliptic, K3, and abelian surfaces. Their invariants on the minimal model are
\[
\begin{array}{c|c|c|c|c}
\text{type}&p_g&q&\chi&\operatorname{ord}(K_X)\\\hline
\text{Enriques}&0&0&1&2\\
\text{bielliptic}&0&1&0&2,3,4,6\\
\text{K3}&1&0&2&1\\
\text{abelian}&1&2&0&1
\end{array}
\]
For a torsion canonical bundle of order \(r\),
\[
P_m=\begin{cases}1&r\mid m,\\0&r\nmid m.\end{cases}
\]
Indeed a nontrivial numerically trivial line bundle cannot have a nonzero section: its effective zero divisor would have positive intersection with an ample divisor. Every listed order divides 12, so \(P_{12}=1\). The converse belongs to the effective plurigenus classification, not just to this elementary torsion calculation. The corrected arguments in Chapter X and the canonical formula supply the Kodaira-dimension-one part; general type gives \(P_{12}=\chi+66K_X^2>1\), and ruled surfaces give zero.

\section[Teoria geometrica delle superficie iperellittiche]{Nota sulla teoria geometrica delle superficie iperellittiche}
\label{cp2-xi-6}
\BookPages{sec.XI.6}{450}{Note on the geometric theory of hyperelliptic surfaces}

\subsection{Polarizations, periods, and moduli}

The moduli counts on pp.~450--451 refer to specified algebraic families: 10 for Enriques surfaces, two for the two general bielliptic types and one for each special elliptic-modulus type, 19 for polarized K3 surfaces, and three for polarized abelian surfaces. Chapter VII already supplies the required qualifications to the K3 count. None of these numbers asserts that an unpolarized surface has a unique projective model, or that discrete polarization data classify its complex structure.

An ample line bundle on an abelian surface has polarization type \((d_1,d_2)\), with \(d_1\mid d_2\), and
\[
L^2=2d_1d_2,\qquad h^0(A,L)=d_1d_2,\qquad
p_a(L)=1+d_1d_2.
\]
The primitive type \((1,\delta)\) is the setting of Enriques's divisor \(\delta\) and of his normal-period display. The period matrix additionally satisfies the Riemann bilinear relations, including positive-definite imaginary part; three complex period parameters remain. The integer \(\delta\) belongs to the chosen polarization, and is not an absolute invariant of an unpolarized abelian surface admitting several polarizations. For an ample curve of genus \(\pi\), Riemann--Roch and vanishing give \(\dim|L|=\pi-2\). Very ampleness is an additional condition: small polarizations can define a multiple map or no embedding at all.

A maximal isotropic subgroup of the finite polarization kernel gives an isogeny to a principally polarized abelian surface. In type \((1,\delta)\) its order, and hence this isogeny's degree, is \(\delta\). A principally polarized abelian surface is either the Jacobian of a smooth genus-two curve or a product of elliptic curves with its product polarization. The latter is the compact-type genus-two degeneration which the source itself uses later. These statements take the place of the inference on p.~452, where domination by Jacobians is concluded from equal moduli counts. Isogenies have dual isogenies; composing with the dual gives multiplication by an integer, explaining the source's passage between quotients by finite translation groups and unramified multiple covers. This argument uses the actual polarization and isogeny structure, not a comparison of parameter counts. Polarization descent is stated precisely by Milne (2008), Part~I, Proposition~13.8, Remark~13.9, and Corollary~13.10. The Jacobian/product dichotomy is Voight (2021), Theorem~43.5.1.

\subsection{The Jacobian and Kummer constructions}

For a genus-two curve \(C\), the Abel map \(C^{(2)}\to J(C)\) is birational and contracts its unique canonical pencil. It does not make the symmetric square identical to the minimal abelian model at every point. A residual involution associated with a degree-four divisor acts on \(\operatorname{Pic}^2(C)\) as \(x\mapsto a-x\). Its fixed points solve \(2x=a\), so there are \(2^4=16\). On the principally polarized Jacobian, the quotient by such an involution is the quartic Kummer surface; the 16 fixed points become ordinary double points. Products of two residual involutions are translations. These are the geometric mechanisms described on pp.~451--452 and developed in Chapter~V, Section~\ref{cp1-v-8}, and Chapter IX's discussion of Kummer surfaces and translation groups.

The geometric genus-two-curve argument on pp.~452--453 is only a sketch. A linear system of dimension \(\pi-2\) has expected dimension zero after imposing \(\pi-2\) unspecified nodes, but an expected dimension does not prove existence, finiteness, irreducibility, or nodality. The product principal polarization shows this: its only theta divisor is reducible. The later argument also needs a curve whose actual translation stabilizer is trivial; otherwise its orbit is an isogenous quotient of \(A\), not automatically \(A\) itself. For a smooth genus-two curve, a nonidentity translation preserving it would induce a free automorphism; Riemann--Hurwitz excludes a nontrivial free finite action on a genus-two curve. With that hypothesis the orbit argument works. The same argument applies to an integral singular curve of geometric genus two: translations preserving it lift to its normalization, and a fixed point upstairs would give a fixed point on the abelian surface. Thus, once irreducibility and geometric genus two are proved, the stabilizer assertion needs no extra exception for nodes. The isogeny argument in the preceding subsection supplies the classification without presupposing an unproved nodal-curve existence theorem.

An abelian variety of dimension \(g\) has polarized moduli dimension \(g(g+1)/2\), whereas smooth genus-\(g\) curves have dimension \(3g-3\) for \(g\ge2\). The strict inequality used on p.~452 holds for \(g\ge4\), not for every \(g\). It proves that a general abelian variety of dimension at least four cannot be a Jacobian; allowing isogenies adds countably many correspondences and still does not fill the moduli space. This is a statement about general abelian varieties, not about the existence of a Jacobian containing a particular abelian variety up to isogeny. The latter is a different theorem, already separated in Chapter IX.

\subsection{The genus-three illustration and the last quotient remarks}

For a genus-three curve mapping with degree \(n\) to an elliptic curve, four simple branch points satisfy Riemann--Hurwitz. The branch choices must also satisfy transitivity and the global monodromy relation; arbitrary permutations do not necessarily define a connected cover. For fixed admissible discrete monodromy, the expected Hurwitz-space dimension is
\[
1+4-1=4:
\]
one elliptic modulus, four branch positions, and subtraction of simultaneous translation. The elliptic factor of \(J(C)\) has a complementary abelian surface up to isogeny. The addition map from the product of the two factors has finite kernel equal to their intersection. The corresponding finite quotient of the ambient Jacobian is a product of isogenous factors. Identifying its abelian-surface factor with a genus-two Jacobian requires a principal polarization, which is not supplied merely by taking the intersection subgroup. After a suitable additional isogeny to a principally polarized surface, one obtains either a genus-two Jacobian or a product of elliptic curves. The former product with the elliptic factor is the Jacobian of a compact-type degeneration with genus-two and elliptic components. The latter requires a further decomposed compact-type interpretation. This distinguishes the valid isogeny construction from the source's stronger identification of its particular quotient.

Subtracting the elliptic modulus from four does not, by itself, prove that the complementary surfaces vary in three independent moduli or fill a prescribed polarization space. One would need a dominance statement for the Prym map. The source does not establish it. Its valid contribution is the construction of a complementary abelian surface and the isogeny relation, not a complete proof of a moduli theorem.

On p.~455 ``rank'' means the generic number of points in a period fundamental domain representing one point of the quotient; it is the degree of the finite quotient map. A nontranslation free quotient in the special product situation can give a bielliptic surface. The quotient by inversion gives a singular Kummer K3 surface, whose resolution has 16 disjoint exceptional \((-2)\)-curves. Changing the polarization changes the available projective models, not the number of two-torsion fixed points. The displayed degrees \(2\pi-2\) and dimensions \(\pi\) belong to suitable polarized K3 models and need the same base-point-free and birationality conditions as Chapter VII.

The claimed complete classifications of regular exceptional quotients by Enriques--Severi and Bagnera--De Franchis are imported from the cited 1908 memoirs; no proof or complete group list is supplied on this page. Likewise the reference to Godeaux's school reports earlier work, rather than proving that every finite correspondence on a K3 surface is a quotient by automorphisms. A quotient must be Galois before that conclusion is warranted. The assertion depends on the precise family hypotheses and group lists of those memoirs; the abbreviated citation on this page does not supply them. The printed ``Cap.~XII, \S2'' on p.~451 should be ``Cap.~VII, \S2''; the cited book has no Chapter XII. The other reference on p.~451, to Enriques--Chisini's \emph{Lezioni}, should read Book~VI, Chapter~III, \S40, Volume~IV, p.~246; the relevant theorem is on p.~250. The print has Book~V and p.~24.

\section{Classificazione generale delle superficie algebriche}
\label{cp2-xi-7}
\BookPages{sec.XI.7}{455}{General classification of the algebraic surfaces}

\subsection{The four classes and the twelfth plurigenus}

The classification on pp.~455--458 is a synthesis, not a new proof of its constituent theorems. With the absolute linear genus interpreted on the minimal model, its four alternatives become
\[
\begin{array}{c|c|c|l}
\text{class}&P_{12}&K_X^2&\text{birational type}\\\hline
A&0&\text{not prescribed}&\kappa=-\infty:\ \text{rational or ruled}\\
B&1&0&\kappa=0:\ \text{torsion canonical bundle}\\
C&>1&0&\kappa=1:\ \text{genus-one fibration}\\
D&>1&>0&\kappa=2:\ \text{general type}
\end{array}
\]
In the first row a minimal ruled surface can have negative canonical square, and the square of a chosen nonminimal model is not a birational invariant. In the remaining rows the square is that of the minimal surface. The effective assertion that the single index 12 distinguishes these classes requires the characteristic-zero plurigenus results of Chapter X; it is stronger than the definition of Kodaira dimension by eventual growth. It is not inferred from \(K_X^2=0\) alone.

For class \(A\), the rationality criterion \(p_a=P_2=0\) is the Castelnuovo criterion of Chapter~VI, Section~\ref{cp1-vi-4}, and Chapter X. An irrational ruled surface over a curve of genus \(b\) has
\[
p_g=0,\quad q=b,\quad p_a=-b,\quad P_m=0\quad(m>0).
\]
The extra criterion \(p_a<-1\) is established in the next section. When \(p_a=-1\), the conditions \(P_4=P_6=0\), equivalently \(P_{12}=0\) in this classification, distinguish the ruled case from the nonruled cases. Its statements about infinitely many exceptional curves and continuous transformation families carry the interpretation and qualifications of Section~\ref{cp2-xi-2}.

For class \(B\), numerical triviality of \(K_X\) gives \(H^2=2p_a(H)-2\) by adjunction. For an ample \(H\), vanishing and Riemann--Roch give
\[
h^0(X,H)=\frac{H^2}{2}+\chi(\mathcal O_X),\qquad
\dim|H|=\pi+\chi(\mathcal O_X)-2.
\]
Thus the dimensions in the book are \(\pi\), \(\pi-1\), and \(\pi-2\) for K3, Enriques, and abelian or bielliptic surfaces respectively. These are complete ample systems; a low-degree polarization can fail to embed the surface, as the examples in Chapters VII and X already show. The canonical-section condition also has a precise meaning. Adjunction gives \(K_H=(K_X+H)|_H\), so if \(K_X\) is trivial the hyperplane bundle restricts to \(K_H\). If \(K_X\) has order \(s>1\), only
\[
\mathcal O_H(sH)\simeq K_H^{\otimes s}
\]
is automatic. This explains the distinction \(B'\), consisting of K3 and abelian surfaces, and \(B''\), consisting of Enriques and the seven bielliptic types. It does not imply that each torsion restriction has exactly the same order as \(K_X\).

The two last paragraphs concerning \(B'\) and \(B''\) on p.~457 interchange their labels. The eight families are the Enriques family and the seven bielliptic deformation types, hence belong to \(B''\). These surfaces possess genus-one pencils. A general polarized K3 or abelian surface in \(B'\) need not possess such a pencil. The dimensions 10, two, and one are the previously stated dimensions of the appropriate families; the infinitely many polarized K3 and abelian families are distinguished by discrete polarization data and have dimensions 19 and three. A single underlying surface can admit several polarizations, so this is not a partition of unpolarized surfaces by an absolute degree invariant. The stronger assertion that all the indicated projective models have been constructed by the displayed equations is not proved by these moduli counts.

\subsection{The genus-one class and the data it requires}

For class \(C\), the pluricanonical map of a sufficiently divisible order is a fibration \(f:X\to B\) with connected genus-one fibres. The existence of this fibration follows from the arguments in Chapters VII and X, interpreted on a relatively minimal model. The relevant formula is
\[
\omega_X\simeq f^*(\omega_B\otimes L)\otimes
\mathcal O_X\left(\sum_i(m_i-1)F_i\right),\qquad
\deg L=\chi(\mathcal O_X),
\]
where \(m_iF_i\) are the multiple fibres. It retains the line bundle \(L\), not only its degree. For \(\chi>0\), Leray gives \(q=g(B)\), which is the source's \(\varrho=p_g-p_a\). For \(\chi=0\),
\[
q=g(B)+h^0(B,L^{-1}),
\]
so \(g(B)=q-1=p_g\) when \(L\simeq\mathcal O_B\), and \(g(B)=q=p_g+1\) when \(L\) is nontrivial. The latter case is omitted on p.~458 and in the final table. The degree-zero line bundle is torsion in the isotrivial projective situation, but torsion does not mean trivial. Section~\ref{cp2-xi-monodromy-example} gives a smooth example with no multiple fibres in which the second alternative is indispensable.

Enriques's determinant \(n\) is the least degree of a rationally defined effective point group on the generic genus-one fibre, equivalently the least degree of a multisection. Over \(\mathbb C(B)\) it is the index of the genus-one curve; the standard index interpretation uses that the index is realized by a rational effective divisor in this setting. It is not the degree of an arbitrary projective model and does not assert the existence of a section. The number and multiplicities of multiple fibres, \(\chi\), the base genus, and this index are useful discrete organizing data. They do not determine a complex surface up to isomorphism. Branch positions, the Jacobian fibration, its monodromy, the Hodge line, and the torsor class may vary. Likewise equal plurigenera are not a complete isomorphism invariant. The source calls extension of its regular-case classification to the irregular case an object of research; this is an explicitly stated programme, not an established theorem.

\subsection{General type and bounded families}

For class \(D\), the finite-family assertion on p.~458 is correct after replacing the unspecified pluricanonical model by a uniformly controlled one. Enriques's argument does not supply a uniform exponent or a fixed Hilbert polynomial; merely observing that each surface has some projective model does not prove boundedness. Bombieri's Main Theorem (1973, p.~173) supplies a uniform exponent: \(5K_X\) defines the canonical model, contracting precisely the canonical exceptional configurations, and the resulting model has only rational double points. Its Hilbert polynomial with respect to \(5K\) is
\[
\chi\bigl(\mathcal O_{X_{\rm can}}(5tK)\bigr)
=\chi(\mathcal O_X)+\frac{25t^2-5t}{2}K_X^2.
\]
Rational singularities preserve this polynomial and \(\chi\). Fixing \(K_X^2\) and \(\chi\) therefore places the canonical models in a Hilbert scheme of finite type, with only finitely many irreducible components. This proves finite bounded algebraic families, not finitely many isomorphism classes. Within a component moduli may vary in positive dimension.

The stronger wording on p.~464, finitely many types for fixed \(p^{(1)}\), can be interpreted in the same bounded-family sense. Noether's inequality gives \(p_g\le(K_X^2+4)/2\), and general type gives \(\chi\ge1\). Since \(\chi=1-q+p_g\le1+p_g\), there are only finitely many possible positive \(\chi\) for a fixed \(K_X^2\). The preceding Hilbert-scheme argument applies to each value. This repairs the conclusion without pretending that a full classification of those components or their points is available.

The observations that regular surfaces predominate among the examples constructed in Chapter VIII, and that some small-square constructions appear necessarily regular, are observations about those constructions. They are not proofs of regularity for every surface with the same numerical invariants. The two inequalities in the footnote on p.~459 need further hypotheses. The footnote assumes only that the canonical system is not composed with a pencil, and states \[
K_X^2\ge6\chi(\mathcal O_X)-3\quad(q\ge3),
\qquad
K_X^2\ge3\chi(\mathcal O_X)\quad(q=2).
\]
Neither holds for all smooth double covers with a two-dimensional canonical image, as the following constructions show.

\begin{example}[A double cover with \(q=2\)]
\label{cp2-xi-bound-q2}
Let \(B\) be a curve of genus two, let \(A\) be a line bundle of degree \(a\ge4\), and put
\[
Y=B\times\mathbb P^1,\qquad
L=\operatorname{pr}_B^*A\otimes\operatorname{pr}_{\mathbb P^1}^*\mathcal O(3).
\]
Choose a smooth divisor in \( |2L|\) and form its double cover \(\pi:X\to Y\). Both \(2L\) and \(K_Y+L\) are very ample, so Bertini supplies a smooth branch divisor and \(K_X=\pi^*(K_Y+L)\) is ample. The double-cover identities of Chapter~V, Section~\ref{cp1-v-7}, give
\[
\chi(\mathcal O_X)=2\chi(\mathcal O_Y)+\tfrac12 L(L+K_Y)=2a+1,
\qquad K_X^2=2(K_Y+L)^2=4a+8.
\]
Indeed \(\chi(\mathcal O_Y)=-1\), \(L^2=6a\), and \(K_YL=6-2a\). By K\"unneth, \(H^1(Y,L^{-1})=0\), since the two summands each contain the space of sections of a negative-degree line bundle. Thus \(q(X)=2\) and \(p_g(X)=2a+2\). As \(p_g(Y)=0\), the entire canonical system is the pullback of \( |K_Y+L|\), and its map has degree two onto the embedded surface \(Y\). It is not composed with a pencil. For \(a=4\),
\[
(\chi,p_g,q,K_X^2)=(9,10,2,24),\qquad24<3\cdot9.
\]
Equivalently \(p^{(1)}=25<3p_a+4=28\), so the bound stated for \(q=2\) does not hold here.
\end{example}

\begin{example}[A double cover with \(q=3\)]
\label{cp2-xi-bound-q3}
Let \(Y=B\times E\), where \(g(B)=2\) and \(E\) is elliptic. Take \(L=A\boxtimes M\), with \(\deg A=a\ge4\) and \(\deg M=d\ge3\), and again take a smooth double cover branched in \( |2L|\). Here
\[
\chi(\mathcal O_Y)=0,\quad L^2=2ad,\quad K_YL=2d,
\]
and therefore
\[
\chi(\mathcal O_X)=d(a+1),\qquad
K_X^2=4d(a+2),\qquad q(X)=3.
\]
The irregularity follows from \(H^1(Y,L^{-1})=0\), by the same K\"unneth calculation. The canonical system contains the pullback of the very ample system \( |K_Y+L|\), so its image has dimension two. For \(a=4,d=3\),
\[
(\chi,p_g,q,K_X^2)=(15,17,3,72),\qquad72<6\cdot15-3=87.
\]
Thus \(p^{(1)}=73<6p_a+4=88\). So the bound stated for \(q\ge3\) does not hold here.
\end{example}

The calculations use the standard double-cover formulas, also written explicitly by Debarre (1982, \S1.4) and Xiao (1985, \S1.3). A valid general replacement is Debarre's inequality \(K_X^2\ge2p_g\) for minimal irregular surfaces of general type (1982, Theorem~6.1, with the 1983 Addendum completing the canonical-pencil case). Stronger inequalities depend on whether the canonical map is birational, has degree two, has another degree, or is composed with a pencil. The source's weaker phrase ``not composed with a pencil'' does not license a bound that needs more restrictive canonical-map hypotheses. The attribution to an unpublished communication of Castelnuovo in November 1942 does not supply these hypotheses.

\section{Superficie di genere numerico negativo}
\label{cp2-xi-8}
\BookPages{sec.XI.8}{459}{Surfaces of negative arithmetic genus}

\subsection{The Castelnuovo--de Franchis inequality}

The central theorem on p.~459 is correct, with a useful strengthening of its wording: if \(X\) has no irrational pencil of base genus at least two, then
\[
p_g\ge2q-3,
\]
or, equivalently for integral invariants,
\[
p_g>2(q-2),\qquad p_g<2p_a+4.
\]
The numerical contrapositive is
\[
p_g\ge2p_a+4\quad\Longleftrightarrow\quad p_g\le2q-4,
\]
and it forces a fibration over a curve of genus at least two. The book says only ``irrational'', which also permits an elliptic base; the stronger base-genus conclusion matters in its applications.

For completeness, the proof explains exactly what the historical appeal to integrals supplies. Put \(V=H^0(X,\Omega_X^1)\), so \(\dim V=q\), and consider the wedge map
\[
\mu:\bigwedge^2V\longrightarrow H^0(X,K_X).
\]
If independent holomorphic one-forms \(\alpha,\beta\) satisfy \(\alpha\wedge\beta=0\), then \(\alpha=h\beta\) in the function field for a nonconstant meromorphic function \(h\). Holomorphic one-forms on a projective complex variety are closed; differentiating gives \(dh\wedge\beta=0\). Resolve the map defined by \(h\) and take its Stein factorization. The two forms are pulled back from meromorphic differentials on its smooth base curve \(B\). These differentials have no poles: locally, a differential with a pole remains polar after a finite map \(t=z^e\), so it could not pull back to a holomorphic form. They are independent, hence \(g(B)\ge2\). Any exceptional rational curve maps constantly to \(B\), so the fibration descends to \(X\). This is the Castelnuovo--de Franchis theorem, in the formulation of Mendes Lopes and Pardini (2011, Theorem~2.1.1).

If no such fibration exists, the projectivized kernel of \(\mu\) is disjoint from the Pl\"ucker Grassmannian \(\operatorname{Gr}(2,V)\subset\mathbb P(\bigwedge^2V)\), of dimension \(2q-4\). The projective dimension theorem then gives
\[
\operatorname{rank}\mu\ge2q-3,
\]
and \(p_g\ge\operatorname{rank}\mu\) proves the inequality. The cases \(q\le1\) are immediate. Thus the numerical argument is algebraic linear algebra after the closedness of one-forms and the fibration theorem. Enriques's account on pp.~461--462 correctly identifies dependent integrals and their Jacobians as the mechanism, but it omits this dimension calculation. His statement that an algebraic-geometric proof was then unavailable is a historical report, not a continuing limitation of the theorem. The references to De Franchis, Castelnuovo, and Enriques in 1905 record the historical attribution of the theorem.

\subsection{Negative Euler characteristic and the boundary case}

If \(p_a<-1\), then \(\chi(\mathcal O_X)<0\). The inequality forces an irrational pencil \(f:X\to B\) with \(b=g(B)\ge2\). Suppose that \(X\) is not ruled, and replace it by its minimal model. Then \(K_X\) is nef, so \(K_X^2\ge0\), and the general fibre has genus \(g\ge1\). The Euler-characteristic formula is
\[
e(X)=4(g-1)(b-1)+\sum_v\bigl(e(F_v)-e(F)\bigr)
=4(g-1)(b-1)+\Delta\ge0.
\]
Nonnegativity of each fibre contribution is the result treated in Chapter X, with the multiplicities and singular support properly accounted for. Noether's formula now yields
\[
12\chi(\mathcal O_X)=K_X^2+e(X)\ge0,
\]
a contradiction. Therefore \(X\) is ruled, and its base genus is \(b=q=-p_a\). This proves the assertion on pp.~459--460 without assuming \(p_g=0\) beforehand.

The displayed equation \(\Delta-4=12p_a-p^{(1)}+9\) on these pages omits \(4(g-1)(b-1)\) unless that term vanishes or has been absorbed into a differently defined \(\Delta\). The preceding chapter defines \(\Delta\) by fibre defects, so it does not contain this term. The correct inequality still proves the desired ruledness result. Only this intermediate formula has to be changed; the theorem \(p_a<-1\Rightarrow\) ruled stands.

For \(p_a=-1\), the same reasoning, or the minimal classification when the small-\(p_g\) cases do not meet the inequality, gives \(K_X^2=0\) on a nonruled minimal surface. The consequences asserted after this calculation need correction. The full list is:
\begin{enumerate}
\item ruled surfaces over an elliptic curve, with all \(P_m=0\);
\item abelian and bielliptic surfaces, with \(\kappa=0\);
\item properly elliptic surfaces with \(\chi=0\), namely smooth free quotients \( (C\times E)/G\) with \(g(C)\ge2\), including both trivial and nontrivial action on the elliptic differential.
\end{enumerate}
In the third case the fibres are smooth elliptic curves or multiples of smooth elliptic curves. The trivial-differential case has a positive-dimensional elliptic automorphism group and \(g(B)=p_g\); the nontrivial-differential case has \(\operatorname{Aut}^0(X)=0\) and \(g(B)=p_g+1\). The latter surfaces invalidate the identification on pp.~460--461 of all negative-arithmetic-genus surfaces with nonrational surfaces possessing a continuous birational group. Catanese, Frapporti, Glei\ss ner, Liu, and Sch\"utt (2025, Lemma~1.1) explicitly distinguish these two cases. The counterexample in Section~\ref{cp2-xi-monodromy-example} has \(p_g=1\), and its version with a higher-genus base gives \(p_g>1\). Chapter X supplies the \(p_g=0,q=1\) example. Thus none of the three geometric-genus subcases can be protected by the book's asserted exclusion.

There is a correct implication in the direction from groups to invariants. A nonrational ruled surface has negative \(p_a\); a nonruled surface with a positive-dimensional connected birational group is abelian or belongs to the translation case of the elliptic construction, and has \(p_a=-1\). The converse does not hold. Likewise \(p_g=P_4=1\) still characterizes an abelian surface within this nonruled \(\chi=0\) setting, whereas \(p_g=1,P_4>1\) does not imply an elliptic transformation group. On p.~460 the zero-plurigenus equalities describe the ruled cases to be excluded. If read as the conditions to be conjoined with \(p_a=-1\), the signs must instead be \(P_4+P_6>0\) or \(P_{12}>0\). The surrounding wording permits the first reading, so the displayed zero signs are compatible with that reading. Only the reference following ``In questo caso'', concerning the \(p_g=1\) analysis, should point to the present Chapter XI, \S4. The later sentence completing a result of Chapter X, \S4 refers correctly to that earlier chapter.

\subsection{The Rosenblatt--Comessatti range}

The historical note on p.~462 attributes to Rosenblatt and Comessatti a refinement under \(p_g\ge2p_a+4\), equivalently \(p_g\le2q-4\). Its ruled and Kodaira-dimension-one cases require the same monodromy correction as above. For general type the modern result is especially precise: Beauville's appendix to Debarre (1982) proves
\[
p_g\ge2q-4,
\]
with equality precisely for a product of a genus-two curve and a curve of genus at least two. Therefore a general-type surface satisfying the source's reverse inequality lies on the equality line and is such a product. If \(X=C_2\times C_g\), \(g\ge2\), then
\[
p_g=2g,\qquad q=g+2,\qquad
\chi=g-1,\qquad p_a=g-2,\qquad K_X^2=8(g-1).
\]
This verifies the source's third numerical type and supplies its missing modern proof. When \(g=1\), the product has Kodaira dimension one and belongs instead to the elliptic part of the list. The fourth type, \(K_X^2=0\) and \(p_a\ge0\), is a further genus-one-fibration class, not general type.

The note's broader claim about irregular double planes having an irrational pencil is quoted from De Franchis's earlier work; no proof or branch hypotheses are given here. Its use requires the normal model, resolution, and branch assumptions of the double-plane theorems in Chapters~V and VIII. It is not a new proof for arbitrary singular coverings. Beauville's appendix (1982, pp.~343--346) reports that Rosenblatt had left an exceptional case, that the proof by Comessatti was not correct, and that no complete proof was available afterwards. His repair combines Castelnuovo--de Franchis with positivity for a fibration of fibre genus \(g\ge2\) over a base of genus \(b\ge2\):
\[
\chi\ge(b-1)(g-1)=(b-2)(g-2)+b+g-3\ge q-3.
\]
Here \(q\le b+g\); equality in that inequality, for this fibre-genus-at-least-two situation, makes the fibration birationally a product. The hypothesis \(p_g\le2q-4\) says \(\chi\le q-3\), so every inequality is an equality. Hence one factor has genus two and minimality gives the asserted product. Mendes Lopes and Pardini (2011, \S3) present the same later inequality and equality characterization.

\section{Riassunto della classificazione precisata}
\label{cp2-xi-9}
\BookPages{sec.XI.9}{463}{Summary of the refined classification}

\subsection{The bicanonical conclusion and its remaining hypothesis}

On a minimal surface of general type, pluricanonical vanishing and Riemann--Roch give
\[
P_m=\chi(\mathcal O_X)+\frac{m(m-1)}2K_X^2\quad(m\ge2).
\]
Consequently
\[
P_2-1=p_a+p^{(1)}-1.
\]
Since \(\chi\ge1\), \(p^{(1)}>3\), or \(K_X^2>2\), implies \(P_2-1\ge3\). The arithmetic on p.~463 is correct. A linear system of dimension at least three can nevertheless be composed with a pencil. Enriques explicitly marks this doubt and does not claim to have disposed of it on this page. His footnote's ``cap.~IV, \S\S18--20'' should be Chapter VIII, the relevant chapter and section range.

Xiao's Theorem~1 (1985, p.~24) supplies an exact modern repair: the bicanonical map of a minimal complex surface of general type is generically finite unless \(p_g=q=0\) and \(K_X^2=1\). In that exceptional numerical Godeaux case \(P_2=2\), so its image is a curve. Thus the conclusion about a two-dimensional bicanonical image is valid throughout the range \(p^{(1)}>3\), indeed in a larger range. ``A bicanonical model, possibly multiple'' means a generically finite map onto its image; it does not establish a birational embedding. The degree-two and other multiple maps discussed in Chapter VIII must remain visible.

The suggestion that the \(K_X^2=1,2\) surfaces might all be regular is not established by the source's constructions. For \(K_X^2=1\), Debarre's irregularity bound (1982, Theorem~6.1, completed by the 1983 Addendum) does imply regularity: if \(q>0\), then \(\chi\ge1\) implies \(p_g\ge q\ge1\), while \(K_X^2\ge2p_g\ge2\), a contradiction. For \(K_X^2=2\), the same argument permits \(p_g=q=1\), and such surfaces do exist. A precise construction uses \(Y=E^{(2)}\), the symmetric square of an elliptic curve, with section \(D_0\) and Albanese fibre \(G_0\). A general branch divisor in \( |6D_0-2G_0|\) is smooth, and its double cover has \(p_g=q=1,K_X^2=2\). Lewis and Lyons (2018, Theorem~2.1, reproducing the Bombieri--Catanese and Horikawa classification) verifies both smoothness and these invariants. Indeed \(D_0^2=D_0G_0=1\), \(G_0^2=0\), \(K_Y\equiv-2D_0+G_0\), and \(L=3D_0-G_0\), so \(K_X\equiv\pi^*D_0\) and
\[
K_X^2=2,\qquad\chi(\mathcal O_X)=\tfrac12L(L+K_Y)=1.
\]
So the surfaces with \(p^{(1)}=3\) need not all be regular, and the assumption \(q=0\) made in Chapter VIII is needed there. The two bounds in the footnote on p.~459 cannot take its place.

\subsection{Reading the final tables}

The tables on pp.~463--464 restate the four classes, so their entries inherit the hypotheses and repairs above rather than supplying additional proofs. In the ruled row, \(n>2\pi-2\) is an existence criterion for an appropriate moving system, not a requirement on every curve. In the \(P_{12}=1\) row, the integer polarization distinctions organize K3 and abelian models, whereas Enriques surfaces and the seven bielliptic deformation types have the stated finite type list. The second occurrence of \(P_4=0,1\) in the bielliptic subrow is a printed repetition; the intended fourth entry is \(P_6=0,1\). The preceding classifications determine the actual plurigenera from the canonical torsion order, rather than allowing these four zero-or-one entries independently.

For \(P_{12}>1,K_X^2=0,\chi=0\), the table must include both base genera \(p_g\) and \(p_g+1\), according to the Hodge line. Its printed \(p_g\) alone is incomplete. When \(\chi>0\), \(g(B)=q=p_g-p_a\) is correct. The slogan \(n<2\pi-2\) in this row and in general type again concerns a sufficiently positive system: a genus-one fibre always has equality. The general-type assertion about a canonical model for \(p_g>3\) needs a separate hypothesis on the canonical map. The dimension \(p_g-1\) by itself proves neither two-dimensional image nor birationality, and the canonical system may be composed with a pencil. The bicanonical assertion in its stated range is repaired by Xiao's theorem; a uniformly birational model is supplied by \(5K_X\), as explained above.

Finally ``a finite number of types for fixed \(p^{(1)}\)'' has the bounded-family interpretation proved in Section~\ref{cp2-xi-7}. It is not finiteness of individual surfaces. With these qualifications, the fourfold organization by \(P_{12}\) and the minimal canonical square is a durable achievement of the chapter. The closing comparison with a mountain ascent and the quotation concerning mathematical harmony are literary reflections; they make no additional mathematical assertion.

\clearpage\section*{Works cited in Chapters~VII--XI}\markboth{Works cited}{}\addcontentsline{toc}{section}{Works cited in Chapters VII–XI}

The list has the modern and the older works cited in Chapters~VII--XI. Where an entry says ``Cited by Enriques'', the details are those given in the book, and we have not checked them further unless the entry says so; a title in square brackets is a description. Where the year of publication differs from the one in the book, both are given. Places cited from an author's manuscript or a preprint have the numbers of that version, which can differ from those of the printed paper.

\begin{sloppypar}
\begin{itemize}
\item Bagnera, G., \& De Franchis, M. (1907). [Notes on hyperelliptic surfaces; titles not given]. \emph{Rendiconti dell'Accademia dei Lincei}, ser.~5, Vol.~16, first half-year. Cited by Enriques, pp.~414, 425.

\item Bagnera, G., \& De Franchis, M. (1908). Le superficie algebriche le quali ammettono una rappresentazione parametrica mediante funzioni iperellittiche di due argomenti. \emph{Memorie della Società Italiana delle Scienze detta dei XL}. Cited by Enriques, p.~455.

\item Barth, W. P., Hulek, K., Peters, C. A. M., \& Van de Ven, A. (2004). \emph{Compact complex surfaces} (2nd enlarged ed.; Ergebnisse der Mathematik und ihrer Grenzgebiete, 3rd ser., Vol.~4). Springer. \href{https://doi.org/10.1007/978-3-642-57739-0}{doi:\nolinkurl{10.1007/978-3-642-57739-0}}. For the canonical bundle formula over an arbitrary base curve, see the explicit statement in Bombieri and Mumford (1977), Theorem~2, below.

\item Bauer, I. C., Catanese, F., \& Pignatelli, R. (2006). The moduli space of surfaces with $K^2=6$ and $p_g=4$. \emph{Mathematische Annalen, 336}(2), 421--438. \href{https://doi.org/10.1007/s00208-006-0008-8}{doi:\nolinkurl{10.1007/s00208-006-0008-8}}. \href{https://pignatelli.maths.unitn.it/papers/k26pg4.pdf}{Author manuscript}, Introduction and Theorem~0.1. Their notation $\mathrm{II}\to\mathrm{III}_b$ means a deformation of type $\mathrm{III}_b$ to type $\mathrm{II}$.

\item Bauer, I. C., Catanese, F., \& Pignatelli, R. (2006b). Complex surfaces of general type: Some recent progress. In \emph{Global aspects of complex geometry} (pp.~1--58). Springer. \href{https://doi.org/10.1007/3-540-35480-8_1}{doi:\nolinkurl{10.1007/3-540-35480-8\_1}}. \href{https://arxiv.org/abs/math/0602477}{arXiv:math/0602477}; the pages cited are those of the arXiv version.

\item Beauville, A. (1978). \emph{Surfaces algébriques complexes}. Astérisque, No.~54. Société mathématique de France. \href{https://numdam.org/item/AST_1978__54__R1_0/}{NUMDAM edition}. General reference for minimal surfaces and the classification framework.

\item Beauville, A. (1982). L'inégalité $p_g\geq 2q-4$ pour les surfaces de type général. Appendix to O.~Debarre, \emph{Inégalités numériques pour les surfaces de type général}, \emph{Bulletin de la Société Mathématique de France, 110}, 343--346. \href{https://www.numdam.org/article/BSMF_1982__110__319_0.pdf}{Original article and appendix}.

\item Bianchi, L. (1900). \emph{Lezioni sulla teoria dei gruppi di sostituzioni e delle equazioni algebriche secondo Galois}. Pisa [publisher not given]. Cited by Enriques, pp.~404, 416, 419. Enriques cites Chapter~III, \S~30 and Chapter~IV, \S~76.

\item Bombieri, E. (1973). Canonical models of surfaces of general type. \emph{Publications Mathématiques de l'IHÉS, 42}, 171--219. \href{https://doi.org/10.1007/BF02685880}{doi:\nolinkurl{10.1007/BF02685880}}. \href{https://www.numdam.org/article/PMIHES_1973__42__171_0.pdf}{Original text}, Main Theorem, p.~173, and \S~13, p.~218.

\item Bombieri, E., \& Catanese, F. (1978). The tricanonical map of a surface with $K^2=2$, $p_g=0$. In \emph{C.~P. Ramanujam---A tribute} (Tata Institute of Fundamental Research Studies in Mathematics, Vol.~8, pp.~279--290). Tata Institute of Fundamental Research. \href{https://www.mathe8.uni-bayreuth.de/en/team/prof-fabrizio-catanese/pdf/index.html}{Author's publication record}. The detailed argument used here is available in Catanese's 1981 exposition.

\item Bombieri, E., \& Mumford, D. (1977). Enriques' classification of surfaces in char. $p$, II. In W.~L. Baily, Jr., \& T.~Shioda (Eds.), \emph{Complex analysis and algebraic geometry: A collection of papers dedicated to K.~Kodaira} (pp.~23--42). Iwanami Shoten and Cambridge University Press. \href{https://doi.org/10.1017/CBO9780511569197.004}{doi:\nolinkurl{10.1017/CBO9780511569197.004}}. \href{https://www.dam.brown.edu/people/mumford/alg_geom/papers/1976d--EnrClass-II-NC.pdf}{Author-hosted original}, \S~1, Theorem~2, p.~27, and the characteristic-zero specialization on p.~28. The theorem allows an arbitrary nonsingular base curve and includes the multiple-fibre contributions.

\item Bourniat, P. [name as printed by Enriques] (1936). Note sur quelques surfaces canoniques et sur des surfaces de genre un. \emph{Bulletin de l'Académie Royale de Belgique}, ser.~5, Vol.~22. Cited by Enriques, p.~294.

\item Bourniat, P. [name as printed by Enriques] (1936). Note sur quelques surfaces canoniques. \emph{Académie Royale de Belgique}, cited as ser.~3, Vol.~22. Cited by Enriques, p.~294.

\item Bourniat, P. [name as printed by Enriques] (1937). Sur des hypersurfaces et variétés canoniques. \emph{Académie Royale de Belgique}, ser.~5, Vol.~23. Cited by Enriques, p.~294.

\item Brion, M. (2017). Some structure theorems for algebraic groups. \emph{Proceedings of Symposia in Pure Mathematics, 94}, 53--125. \href{https://arxiv.org/abs/1509.03059}{arXiv:1509.03059}. Theorem~7.1.1 and Proposition~7.1.4 in author version~3, pp.~63--64, give the automorphism-scheme statements used here.

\item Campedelli, L. (1932). Sopra alcuni piani doppi notevoli con curva di diramazione del decimo ordine. \emph{Rendiconti della Reale Accademia Nazionale dei Lincei}, ser.~6, \emph{15}, 536--542. Not the same paper as \emph{Sui piani doppi}, which is listed separately; some later works mix up the titles and pages of the two. See \href{https://www.sciencedirect.com/science/article/pii/1385725881900615}{Oort and Peters}.

\item Campedelli, L. (1932). Sui piani doppi con curva di diramazione del decimo ordine. \emph{Rendiconti della Reale Accademia Nazionale dei Lincei}, ser.~6, \emph{15}, 358--362. This is distinct from \emph{Sopra alcuni piani doppi notevoli}, listed separately, and is relevant to the constructions invoked by Enriques, pp.~307--308 and~321. \href{https://www.persee.fr/doc/barb_0001-4141_1959_num_45_1_67638}{Godeaux's 1959 original article distinguishes the two references}.

\item Campedelli, L. (1933). Intorno alle superficie algebriche su cui esistono curve di genere $\pi$ e di grado $n>2\pi-2$. \emph{Rendiconti dell'Accademia dei Lincei}, second half-year. Cited by Enriques, p.~376.

\item Campedelli, L. (1934). Ancora sul computo dell'invariante di Zeuthen--Segre per una superficie algebrica. \emph{Rendiconti dell'Accademia dei Lincei}. Cited by Enriques, p.~377.

\item Campedelli, L. (1934). Sul computo dell'invariante di Zeuthen--Segre per una superficie algebrica. \emph{Rendiconti dell'Accademia dei Lincei}. Cited by Enriques, p.~377.

\item Campedelli, L. (1935). Intorno alle superficie ellittiche con un fascio di curve di genere due. \emph{Rendiconti del Seminario Matematico della Università di Padova}. Cited by Enriques, p.~435.

\item Castelnuovo, G. (1891). Osservazioni intorno alla geometria sopra una superficie. Nota II. \emph{Rendiconti dell'Istituto Lombardo}, ser.~2, Vol.~24; reprinted in \emph{Memorie scelte}, no.~XVIII. Cited by Enriques, p.~297.

\item Castelnuovo, G. (1905, May 14). Sulle superficie aventi il genere aritmetico negativo. \emph{Rendiconti del Circolo Matematico di Palermo}; \emph{Memorie scelte}, no.~XXVII, p.~501. Cited by Enriques, p.~461.

\item Castelnuovo, G. (1905, May--June). Sugli integrali semplici appartenenti ad una superficie irregolare. \emph{Rendiconti dell'Accademia dei Lincei}; reprinted in \emph{Memorie scelte}, pp.~473 ff.. Cited by Enriques, pp.~345, 369. The individual dates given are May~21, June~4, and June~18; no.~10 is located at p.~490 of the collected edition.

\item Castelnuovo, G. (1928). La geometria algebrica e la scuola italiana. Lecture to the International Congress of Mathematicians, Bologna, September. Cited by Enriques, pp.~427--428. Enriques quotes from the lecture without naming a page.

\item Castelnuovo, G. (1942, November). [Unpublished communication on inequalities for irregular surfaces]. Reported by Enriques, p.~459; we know of no publication. Another communication, reported on p.~445, concerns the Zeuthen--Segre invariant.

\item Castelnuovo, G., \& Enriques, F. (1895, July 29). Sur les surfaces algébriques admettant un groupe continu de transformations birationelles en elles-mêmes [title as cited]. \emph{Comptes rendus de l'Académie des Sciences}. Cited by Enriques, p.~432.

\item Castelnuovo, G., \& Enriques, F. (1901). Sopra alcune questioni fondamentali nella teoria delle superficie algebriche. \emph{Annali di Matematica}. Cited by Enriques, pp.~374, 377, 433. The p.~433 citation specifies no.~19.

\item Castelnuovo, G., \& Enriques, F. (1906). Sur les intégrales simples de première espèce d'une surface ou d'une variété algébrique à plusieurs dimensions. \emph{Annales scientifiques de l'École Normale Supérieure}, ser.~3, Vol.~23. Cited by Enriques, p.~358.

\item Catanese, F. (1981). Pluricanonical mappings of surfaces with $K^2=1,2$, $q=p_g=0$. In G.~Tomassini (Ed.), \emph{Algebraic surfaces: C.I.M.E., Cortona 1977} (pp.~247--266). Liguori. \href{https://www.mathe8.uni-bayreuth.de/de/team/prof-fabrizio-catanese-old/pdf/006.pdf}{Author-hosted scan}; \href{https://link.springer.com/book/10.1007/978-3-642-11087-0}{Springer reprint record}. Relevant passages: \S~III, Theorem~1, pp.~254--255; \S~IV, Theorem~2, pp.~258--259; and \S~V, pp.~260--264. The later Springer volume is a reprint of the 1981 publication.

\item Catanese, F., \& Debarre, O. (1989). Surfaces with $K^2=2$, $p_g=1$, $q=0$. \emph{Journal für die reine und angewandte Mathematik, 395}, 1--55. \href{https://www.mathe8.uni-bayreuth.de/de/team/prof-fabrizio-catanese-old/pdf/032.pdf}{Author-hosted original}. The introduction, pp.~1--3, distinguishes the five bicanonical cases and the stated moduli results.

\item Catanese, F., Frapporti, D., Glei\ss ner, C., Liu, W., \& Schütt, M. (2025). On the cohomologically trivial automorphisms of elliptic surfaces I: $\chi(S)=0$. \emph{Taiwanese Journal of Mathematics, 29}(6), 1209--1260. \href{https://doi.org/10.11650/tjm/241106}{doi:\nolinkurl{10.11650/tjm/241106}}. \href{https://arxiv.org/abs/2408.16936v2}{Author version~2, November 22, 2024}, Lemma~1.1, \S~3.3, and Appendix~B. The translation/nontranslation alternatives and monodromy example are cited in that version.

\item Chisini, O. (1921). Le singolarità di un ramo superlineare di curva piana definite mediante un prodotto di sostituzioni. \emph{Atti del Reale Istituto Veneto di Scienze, Lettere ed Arti}, Vol.~LXXX, part~2. Cited by Enriques, pp.~396--397, where the volume is printed as XXX.

\item Chisini, O. (1921). Le superficie ellittiche il cui determinante è un numero composto. \emph{Rendiconti dell'Accademia dei Lincei}, ser.~5, Vol.~30, second half-year. Cited by Enriques, pp.~414, 419.

\item Comessatti, A. (1919). [Note on irregular surfaces; title not given]. \emph{Rendiconti dell'Accademia dei Lincei}. Cited by Enriques, p.~462.

\item Comessatti, A. (1922). Intorno alle superficie algebriche irregolari\ldots{} [title abbreviated by Enriques]. \emph{Rendiconti del Circolo Matematico di Palermo, 46}. Cited by Enriques, p.~462.

\item Cossec, F. R., Dolgachev, I. V., \& Liedtke, C. (2025). \emph{Enriques surfaces I} (2nd ed.). Springer. \href{https://doi.org/10.1007/978-981-96-1214-7}{doi:\nolinkurl{10.1007/978-981-96-1214-7}}. Relevant chapters: Generalities, pp.~199--252; Linear Systems, pp.~253--297; Projective Models, pp.~299--358. Numbering from the earlier edition is not used for this edition.

\item d'Orgeval, B. (1945). \emph{Sur les surfaces algébriques dont tous les genres sont 1}. Gauthier-Villars. Cited by Enriques, p.~257.

\item De Franchis, M. (1903). Sulla varietà $\infty^2$ delle coppie di punti di due curve o di una curva algebrica. \emph{Rendiconti del Circolo Matematico di Palermo}. Cited by Enriques, p.~340.

\item De Franchis, M. (1905, April 25). Sulle superficie algebriche le quali contengono un fascio irrazionale di curve. \emph{Rendiconti del Circolo Matematico di Palermo}. Cited by Enriques, pp.~461--462. Enriques also reports what follows for irregular double planes, and an earlier result of 1904, without naming a paper.

\item Debarre, O. (1982). Inégalités numériques pour les surfaces de type général. \emph{Bulletin de la Société Mathématique de France, 110}, 319--346, with an appendix by A.~Beauville. \href{https://www.numdam.org/article/BSMF_1982__110__319_0.pdf}{Original text}. See \S~1.4 for double covers and Theorem~6.1 for $K^2\geq2p_g$; the 1983 addendum below is part of the reference for that theorem.

\item Debarre, O. (1983). Addendum à «Inégalités numériques pour les surfaces de type général». \emph{Bulletin de la Société Mathématique de France, 111}, 301--302. \href{https://doi.org/10.24033/bsmf.1990}{doi:\nolinkurl{10.24033/bsmf.1990}}. \href{https://www.numdam.org/article/BSMF_1983__111__301_0.pdf}{Original text}. It repairs the canonical-pencil case in the proof of the preceding inequality, using an argument of Xiao.

\item Del Padrone, A., \& Mistretta, E. (2006). Families of curves and variation in moduli. \emph{Le Matematiche, 61}(1), 163--177. \href{https://lematematiche.dmi.unict.it/index.php/lematematiche/article/view/113}{Journal record}; \href{https://www.math.unipd.it/~ernesto/pub/pragmaticum-2.pdf}{Author-hosted text}. Theorem~1.3, pp.~165--166, proves isotriviality for smooth families of curves of genus at least two over an elliptic curve or $\mathbf P^1$, $\mathbf C$, or $\mathbf C^*$.

\item Dolgachev, I. V. (1981). Algebraic surfaces with $q=p_g=0$. In G.~Tomassini (Ed.), \emph{Algebraic surfaces: C.I.M.E., Cortona 1977}. Liguori. \href{https://sites.lsa.umich.edu/idolga-new/wp-content/uploads/sites/1467/2024/08/cortona81.pdf}{Author-hosted scan}; \href{https://link.springer.com/book/10.1007/978-3-642-11087-0}{reprint record}. In the author's PDF, Chapter~II, \S~1, Propositions~1--2 occupy pp.~24--25; the canonical-divisor theorem and first corollary for regular surfaces over $\mathbf P^1$ are on pp.~32--35; the Euler comparison is on pp.~36--37. For the Godeaux torsion obstruction, see Chapter~III, \S~2, Proposition~3, PDF pp.~62--63, and the remark on pp.~75--76. The page numbers are those of the PDF.

\item Dolgachev, I. V. (2016). A brief introduction to Enriques surfaces. In \emph{Development of moduli theory---Kyoto 2013} (Advanced Studies in Pure Mathematics, Vol.~69, pp.~1--32). Mathematical Society of Japan. \href{https://arxiv.org/abs/1412.7744}{arXiv:1412.7744}, version~2. See \S~2 for normalization of the tetrahedral sextic, \S~4 for moduli, and \S~5 for nef isotropic sequences and projective models.

\item Dolgachev, I. V., \& Kond\=o, S. (2024, April 19). \emph{Enriques surfaces II} [Author draft]. \href{https://sites.lsa.umich.edu/idolga/wp-content/uploads/sites/1334/2024/08/EnriquesTwo.pdf}{Dated draft}. Definition~6.3.2 and Theorem~6.3.3, printed p.~29, concern special genus-one fibrations on nodal Enriques surfaces.

\item Dolgachev, I. V., \& Kond\=o, S. (2025). \emph{Enriques surfaces II}. Springer. \href{https://doi.org/10.1007/978-981-96-1513-1}{doi:\nolinkurl{10.1007/978-981-96-1513-1}}. Reference for the broader nodal-surface and automorphism theory; the preceding draft's theorem numbers are not assigned to the final edition.

\item du Val, P. (1932). Osservazioni sulle superficie di genere uno che non sono base per un sistema di quadriche. \emph{Rendiconti della Reale Accademia dei Lincei}, February--March. Cited by Enriques, p.~257.

\item du Val, P. (1932). Superficie di genere uno che non sono base per un sistema di quadriche. \emph{Rendiconti della Reale Accademia dei Lincei}, February--March. Cited by Enriques, p.~257.

\item du Val, P. (1933). On rational surfaces whose prime sections are canonical curves. \emph{Proceedings of the London Mathematical Society}, ser.~2, \emph{35}(1), 1--13. Cited by Enriques, p.~250. Enriques gives 1932. \href{https://doi.org/10.1112/plms/s2-35.1.1}{doi:\nolinkurl{10.1112/plms/s2-35.1.1}} is the paper as it appeared in 1933.

\item Enriques, F. (1893). \emph{Ricerche di geometria sulle superficie algebriche}. Clausen. Cited by Enriques, p.~254. Enriques cites Part~III, no.~6 for Castelnuovo's examples, without naming a paper of his.

\item Enriques, F. (1893). Sui gruppi continui di trasformazioni cremoniane nel piano. \emph{Rendiconti dell'Accademia dei Lincei}, ser.~5, Vol.~2, 468--473. Cited by Enriques, p.~429. Enriques cites it in short form; the title is taken from the list of his works in the national edition.

\item Enriques, F. (1893). Sui sistemi lineari di superficie algebriche ad intersezioni variabili iperellittiche [title as cited]. \emph{Rendiconti dell'Accademia dei Lincei}; further reference to \emph{Mathematische Annalen, 46}. Cited by Enriques, p.~298.

\item Enriques, F. (1894). Sui sistemi lineari di superficie algebriche le cui intersezioni variabili sono curve ellittiche. \emph{Rendiconti dell'Accademia dei Lincei}, May--June; further reference to \emph{Mathematische Annalen, 46}. Cited by Enriques, p.~293.

\item Enriques, F. (1894). Sulla massima dimensione dei sistemi lineari di curve di dato genere appartenenti ad una superficie algebrica. \emph{Atti della Reale Accademia delle Scienze di Torino}. Cited by Enriques, p.~375.

\item Enriques, F. (1896). Un'osservazione relativa alla rappresentazione parametrica delle curve algebriche. \emph{Rendiconti del Circolo Matematico di Palermo}, Vol.~10, 30--35. \href{https://doi.org/10.1007/BF03021453}{doi:\nolinkurl{10.1007/BF03021453}}. Cited by Enriques, p.~339, with the year 1895.

\item Enriques, F. (1896). Sopra le superficie algebriche di cui le curve canoniche sono iperellittiche. \emph{Rendiconti dell'Accademia dei Lincei}, ser.~5, Vol.~5, p.~191. Cited by Enriques, p.~296.

\item Enriques, F. (1896). Sui piani doppi di genere uno. \emph{Memorie della Società Italiana delle Scienze detta dei XL}. Cited by Enriques, p.~254.

\item Enriques, F. (1897, May). Sulle superficie algebriche di genere lineare $p^{(1)}=3$. \emph{Rendiconti dell'Accademia dei Lincei}. Cited by Enriques, p.~311.

\item Enriques, F. (1898, as cited). Sui piani doppi di genere lineare $p^{(1)}=1$. \emph{Rendiconti dell'Accademia dei Lincei}. Cited by Enriques, p.~265. Enriques speaks of two notes, without their dates.

\item Enriques, F. (1899). Una proprietà delle serie continue di curve appartenenti ad una superficie algebrica regolare. \emph{Rendiconti del Circolo Matematico di Palermo}. Cited by Enriques, p.~339.

\item Enriques, F. (1904, December, as cited). Sulla proprietà caratteristica delle superficie algebriche irregolari. \emph{Rendiconti dell'Accademia delle Scienze dell'Istituto di Bologna}. Cited by Enriques, pp.~342, 368.

\item Enriques, F. (1905). Sulle superficie algebriche che ammettono un gruppo continuo di trasformazioni birazionali in se stesse. \emph{Rendiconti del Circolo Matematico di Palermo, 20}, 61--72. Cited by Enriques, p.~446. Enriques's repeated shortened citations refer to the same memoir.

\item Enriques, F. (1905). Sulle superficie algebriche di genere geometrico zero. \emph{Rendiconti del Circolo Matematico di Palermo, 20}, 1--33. \href{https://www.federigoenriques.org/indice-cronologico-delle-opere/}{Collected-works record, 1905\_2}. Enriques cites this memoir in abbreviated form on pp.~412 and~446.

\item Enriques, F. (1906, as cited). Sopra le superficie algebriche di bigenere uno. \emph{Memorie della Società Italiana delle Scienze detta dei XL}. Cited by Enriques, p.~246.

\item Enriques, F. (1906, December 9). Intorno alle superficie algebriche di genere lineare $p^{(1)}=1$. \emph{Rendiconti dell'Accademia delle Scienze dell'Istituto di Bologna}. Cited by Enriques, pp.~266, 357. The date is the one Enriques gives.

\item Enriques, F. (1908, as cited). Le superficie di genere uno. \emph{Rendiconti dell'Accademia delle Scienze dell'Istituto di Bologna}. Cited by Enriques, p.~255. In the national edition it has the year 1909, Vol.~13, pp.~25--28; according to Enriques's note of 1914 it was presented on December~13, 1908.

\item Enriques, F. (1912). Sulle superficie algebriche con un fascio di curve ellittiche. \emph{Rendiconti dell'Accademia dei Lincei}. Cited by Enriques, p.~259. Enriques himself notes a calculation error in no.~3.

\item Enriques, F. (1914). Sulla classificazione delle superficie algebriche, in particolare di genere lineare $p^{(1)}=1$ [title as cited]. \emph{Rendiconti dell'Accademia dei Lincei}, February. Cited by Enriques, pp.~265, 411, 455.

\item Enriques, F. (1930, July). Sopra le superficie algebriche trasformabili in rigate. [Journal not given]. Cited by Enriques, p.~413.

\item Enriques, F. (1934, February 18). Sulle superficie ellittiche di genere zero. \emph{Rendiconti dell'Accademia dei Lincei}, ser.~6, Vol.~19, 195--199. Cited by Enriques, p.~426. Enriques names only the journal and the date.

\item Enriques, F. (1936). Curve infinitamente vicine sopra una superficie algebrica [notes as cited]. \emph{Rendiconti dell'Accademia dei Lincei}, April; and \emph{Rendiconti del Seminario Matematico della Università di Roma}. Cited by Enriques, p.~346.

\item Enriques, F. (1937, October). La proprietà caratteristica delle superficie algebriche irregolari e le curve infinitamente vicine. \emph{Rendiconti dell'Accademia dei Lincei}. Cited by Enriques, p.~346.

\item Enriques, F. (1938, June). Sulla proprietà caratteristica delle superficie algebriche irregolari. \emph{Rendiconti dell'Accademia dei Lincei}. Cited by Enriques, p.~348.

\item Enriques, F. (1939, January 3). Sur la propriété caractéristique des surfaces algébriques irrégulières. \emph{Comptes rendus de l'Académie des Sciences}. Cited by Enriques, p.~349.

\item Enriques, F. (1939, October 19). Des courbes paracanoniques appartenant à une surface algébrique irrégulière. \emph{Société Royale des Sciences de Liège}. Cited by Enriques, p.~354.

\item Enriques, F. (1942, March 20, received). Sui sistemi continui di curve appartenenti ad una superficie algebrica. \emph{Commentarii Mathematici Helvetici}. Cited by Enriques, pp.~349--350, 352. The date is that of the receipt of the manuscript, as Enriques gives it.

\item Enriques, F. (1949). \emph{Le superficie algebriche}. Zanichelli. Chapters~VII--XI, pp.~237--464, are the primary text discussed here.

\item Enriques, F. (lectures collected by L.~Campedelli) (1932). \emph{Lezioni sulla teoria delle superficie algebriche} (Part~I). CEDAM. Cited by Enriques, pp.~255, 376. The second part, on the classification, is listed under 1934. Page 255 refers to p.~311 without saying of which part.

\item Enriques, F. (lectures collected by L.~Campedelli) (1934). \emph{Sulla classificazione delle superficie algebriche particolarmente di genere zero}. \emph{Rendiconti del Seminario Matematico della Università di Roma}, ser.~3, Vol.~1, 7--190. Cited by Enriques, pp.~255, 376, 411--414. This is the second part of the work cited as Enriques--Campedelli, \emph{Lezioni}.

\item Enriques, F., \& Chisini, O. (1915--1934). \emph{Lezioni sulla teoria geometrica delle equazioni e delle funzioni algebriche} (Vols.~I--IV). Zanichelli. Cited by Enriques, pp.~259, 272, 291--297, 329--369, 373--454. Books and physical volumes are distinct divisions. Volume~IV (1934) contains Book~VI; its Chapter~III, \S~40 begins on p.~246, and the Kummer quotient theorem is on p.~250. The citation on p.~451 of \emph{Le superficie algebriche}, Book~V and p.~24, should accordingly read Book~VI and p.~246 for the section beginning.

\item Enriques, F., \& Conforto, F. (1939). \emph{Le superficie razionali}. Zanichelli. Cited by Enriques, pp.~250, 314, 317, 372, 430. It appeared under Conforto's name; the national edition lists it among the works of Enriques. Cited are, among others, Book~I, \S~41, p.~184 and \S~46, pp.~220, 223; and Book~II, Chapters~I--III.

\item Enriques, F., \& Severi, F. (1907). Intorno alle superficie iperellittiche. \emph{Rendiconti dell'Accademia dei Lincei}, ser.~5, Vol.~16, first half-year. Cited by Enriques, p.~425. The abbreviated source cross-reference to 1907 is distinguished from the 1908 note and the Acta memoir.

\item Enriques, F., \& Severi, F. (1908). Intorno alle superficie iperellittiche irregolari. \emph{Rendiconti dell'Accademia dei Lincei}, ser.~5, Vol.~17, first half-year. Cited by Enriques, p.~425.

\item Enriques, F., \& Severi, F. (1909--1910). Mémoire sur les surfaces hyperelliptiques. \emph{Acta Mathematica, 32}, 283--392; \emph{33}, 321--403. \href{https://archive.ymsc.tsinghua.edu.cn/pacm_paperurl/20170108203023008561205}{Institutional archive record for the second installment}. Cited by Enriques, pp.~256, 425, and~455. The published installment dates differ from the 1908 date on p.~455. The ``no.~27'' on p.~256 is a number inside the paper; pp.~425--426 cite \S\S~56--57.

\item Fano, G. (1909). Sulle varietà algebriche che sono intersezioni complete di più forme. \emph{Atti della Reale Accademia delle Scienze di Torino, 44}. Cited by Enriques, p.~256.

\item Fano, G. (1936). Su alcune varietà algebriche a 3 dimensioni aventi curve sezioni canoniche. In \emph{Scritti matematici offerti a L.~Berzolari}, p.~329. Cited by Enriques, pp.~293--294.

\item Fano, G. (1936). Superficie algebriche e varietà a 3 dimensioni a curve sezioni canoniche. \emph{Atti dell'Accademia dei Lincei}. Cited by Enriques, p.~293.

\item Fano, G. (1937). Sulle varietà algebriche a tre dimensioni a curve sezioni canoniche. \emph{Memorie dell'Accademia d'Italia}. Cited by Enriques, p.~294.

\item Felisetti, C., \& Fontanari, C. (2022). On the splitting principle of Beniamino Segre. \emph{Annali di Matematica Pura ed Applicata, 201}(4), 1577--1581. \href{https://doi.org/10.1007/s10231-021-01171-w}{doi:\nolinkurl{10.1007/s10231-021-01171-w}}. \href{https://arxiv.org/abs/2105.00892}{Author manuscript}, Theorem~1.1. The flatness, normal-base, nodality, and generality hypotheses are essential.

\item Franchetta, A. (1939). Su alcuni esempi di superficie canoniche. \emph{Seminario Matematico di Roma}. Cited by Enriques, p.~275.

\item Franchetta, A. (1942). Sulle superficie le cui curve canoniche posseggono una $g^1_3$. \emph{Bollettino dell'Unione Matematica Italiana}. Cited by Enriques, p.~303.

\item Franchetta, A. (1942). Sulle superficie regolari di genere uno con curva canonica d'ordine zero. \emph{Istituto Lombardo}, June~18. Cited by Enriques, pp.~256--257.

\item Geppert, H. (1931, as cited). Die Klassification der algebraischen Flaechen [title as printed by Enriques]. \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung}. Cited by Enriques, p.~411. It concerns the triple of multiplicities $(2,5,5)$; Enriques answers that no elliptic surface has it.

\item Godeaux, L. (1920). Sur le calcul de l'invariant de Zeuthen--Segre. \emph{Mémoires de la Société des Sciences du Hainaut}. Cited by Enriques, p.~377. Enriques's citation misspells Hainaut as ``Hainart.''

\item Godeaux, L. (1936). Sur la construction d'une surface canonique. \emph{Bulletin de la Société Mathématique de Liège, 5}. Cited by Enriques, p.~294.

\item Godeaux, L. (1936). Sur une surface canonique appartenant à la variété de Segre représentant les couples de points de deux plans. \emph{Bulletin de l'Académie Royale de Belgique, 22}. Cited by Enriques, p.~294.

\item Godeaux, L. (1937). Sur les surfaces algébriques dont les sections hyperplanes sont des courbes canoniques (I--III). \emph{Bulletin de la Société Mathématique de Liège, 6}. Cited by Enriques, p.~294.

\item Godeaux, L. (1944). Construction d'une surface canonique du huitième ordre. \emph{Bulletin des Sciences Mathématiques}. Cited by Enriques, p.~294.

\item Godeaux, L. (1944). Construction d'une surface canonique du neuvième ordre. \emph{Bulletin de l'Académie Royale de Belgique}. Cited by Enriques, p.~294.

\item Godeaux, L. (1944). Construction d'une surface canonique du septième ordre. \emph{Bulletin de la Société des Sciences de Liège}. Cited by Enriques, p.~294.

\item Green, M., \& Lazarsfeld, R. (1987). Deformation theory, generic vanishing theorems, and some conjectures of Enriques, Catanese and Beauville. \emph{Inventiones Mathematicae, 90}(2), 389--407. \href{https://doi.org/10.1007/BF01388711}{doi:\nolinkurl{10.1007/BF01388711}}. \href{https://www.math.stonybrook.edu/robert.lazarsfeld/Reprints/Green.Laz.GVT.pdf}{Author-hosted original}. Generic vanishing is applied here only to surfaces of maximal Albanese dimension.

\item Horikawa, E. (1973). On deformations of quintic surfaces. \emph{Proceedings of the Japan Academy, 49}(6), 377--379. \href{https://doi.org/10.3792/pja/1195519286}{doi:\nolinkurl{10.3792/pja/1195519286}}. \href{https://www.jstage.jst.go.jp/article/pjab1945/49/6/49_6_377/_pdf}{Original text}, Theorems~1--3.

\item Horikawa, E. (1978). Algebraic surfaces of general type with small $c_1^2$. III. \emph{Inventiones Mathematicae, 47}, 209--248. \href{https://doi.org/10.1007/BF01579212}{doi:\nolinkurl{10.1007/BF01579212}}. Theorems~7.1, 7.2, 8.1, and~9.2, and the remarks on Enriques on pp.~210, 224, and~237.

\item Horikawa, E. (1979). Algebraic surfaces of general type with small $c_1^2$. IV. \emph{Inventiones Mathematicae, 50}, 103--128. \href{https://doi.org/10.1007/BF01390285}{doi:\nolinkurl{10.1007/BF01390285}}. Theorems~1.1--1.5 and Section~5.

\item Humbert, G. (1893--1894). Sur une propriété d'une classe de surfaces algébriques [1893 note, as cited]. \emph{Comptes rendus de l'Académie des Sciences} (1893); related memoir in \emph{Journal de Mathématiques Pures et Appliquées}, ser.~4, Vol.~10 (1894). Cited by Enriques, pp.~339, 368. The citation gives neither the title nor the pages of the later memoir.

\item Huybrechts, D. (2016). \emph{Lectures on K3 surfaces} (Cambridge Studies in Advanced Mathematics, Vol.~158). Cambridge University Press. \href{https://doi.org/10.1017/CBO9781316594193}{doi:\nolinkurl{10.1017/CBO9781316594193}}. \href{https://www.math.uni-bonn.de/people/huybrech/K3Global.pdf}{Author's prepublication text}. Cited after that text: Chapter~2, Corollary~2.5, Proposition~3.1, and Remark~3.2; Chapter~6, \S~2 and Corollary~4.4.

\item Kleiman, S. L. (2005). The Picard scheme. In \emph{Fundamental algebraic geometry: Grothendieck's FGA explained} (Mathematical Surveys and Monographs, Vol.~123, pp.~235--321). American Mathematical Society. \href{https://arxiv.org/abs/math/0504020}{Author manuscript, arXiv:math/0504020}. Theorem~5.4, Theorem~5.11, Corollaries~5.13--5.14, Remarks~5.15 and~5.18, and Proposition~5.19 refer to the manuscript numbering, not the renumbered Chapter~9 of the book.

\item Kleiman, S. L. (2014). The Picard scheme. In L.~Schneps (Ed.), \emph{Alexandre Grothendieck: A mathematical portrait} (pp.~35--74). International Press. \href{https://dspace.mit.edu/entities/publication/b19e8bf7-8b44-404b-b54c-ddceddc1a5d9}{MIT record and author's final manuscript}. Historical account distinct from the 2005 technical exposition. The author's final manuscript in the MIT repository is dated September~2013; the published book bears the date 2014.

\item Kodaira, K., \& Spencer, D. C. (1959). A theorem of completeness of characteristic systems of complete continuous systems. \emph{American Journal of Mathematics, 81}(2), 477--500. \href{https://doi.org/10.2307/2372752}{doi:\nolinkurl{10.2307/2372752}}. For the semiregularity formulation used here, see Kleiman (2005), Remark~5.18.

\item Lefschetz, S. (1921). On certain numerical invariants of algebraic varieties with application to Abelian varieties. \emph{Transactions of the American Mathematical Society, 22}, 327--406, with continuation 407--482. Cited by Enriques, p.~257. Enriques abbreviates the title.

\item Lefschetz, S. (1923). Concerning Noether's theorem on curves traced on non singular surfaces. \emph{Bulletin of the American Mathematical Society, 29}. Cited by Enriques, p.~257.

\item Lewis, P. D., \& Lyons, C. (2018). Some results on surfaces with $p_g=q=1$ and $K^2=2$. \emph{International Mathematics Research Notices, 2018}(6), 1878--1919. \href{https://doi.org/10.1093/imrn/rnw294}{doi:\nolinkurl{10.1093/imrn/rnw294}}. \href{https://arxiv.org/abs/1508.01863}{Author manuscript}, \S~2 and Theorem~2.1, for smooth double-cover constructions over $E^{(2)}$ and genus-two Albanese fibres.

\item Matsuki, K. (2002). \emph{Introduction to the Mori program}. Springer. \href{https://doi.org/10.1007/978-1-4757-5602-9}{doi:\nolinkurl{10.1007/978-1-4757-5602-9}}. ``Birational Geometry of Surfaces,'' pp.~9--108, has the theory of minimal models of surfaces.

\item Maxwell, E. A. (1937). Regular canonical surfaces of genus three and four. \emph{Proceedings of the Cambridge Philosophical Society, 33}. Cited by Enriques, p.~294.

\item Mendes Lopes, M., \& Pardini, R. (2011). The geography of irregular surfaces. In \emph{Current developments in algebraic geometry} (Mathematical Sciences Research Institute Publications, Vol.~59, pp.~349--378). Cambridge University Press. \href{https://library.slmath.org/books/Book59/files/66pardini.pdf}{MSRI original text}. Theorem~2.1.1, p.~350, is the Castelnuovo--de Franchis theorem; \S~3 discusses the relevant irregularity inequalities.

\item Mendes Lopes, M., Pardini, R., \& Pirola, G. P. (2013). Continuous families of divisors, paracanonical systems and a new inequality for varieties of maximal Albanese dimension. \emph{Geometry \& Topology, 17}(2), 1205--1223. \href{https://doi.org/10.2140/gt.2013.17.1205}{doi:\nolinkurl{10.2140/gt.2013.17.1205}}. \href{https://arxiv.org/abs/1207.4516}{Author manuscript}, Theorem~1.1 and the introductory distinction between main and exorbitant components.

\item Milne, J. S. (2008). \emph{Abelian varieties} (Version~2.00). \href{https://www.jmilne.org/math/CourseNotes/AV.pdf}{Author's course notes}. Part~I, \S\S~7--11, particularly Proposition~10.1 and Theorem~11.1, together with Proposition~13.8, Remark~13.9, and Corollary~13.10 (p.~60); Part~III, \S\S~3--5 and Theorem~10.1. Complements are taken up to isogeny, not as product isomorphisms.

\item Miyaoka, Y. (1976). Tricanonical maps of numerical Godeaux surfaces. \emph{Inventiones Mathematicae, 34}, 99--111. \href{https://doi.org/10.1007/BF01425477}{doi:\nolinkurl{10.1007/BF01425477}}. Theorem~3 gives tricanonical birationality; Theorems~2 and~$2'$ on p.~106 concern base points. \href{https://www.digizeitschriften.de/download/pdf/356556735_0034/log12.pdf}{Digitized primary text}.

\item Miyaoka, Y. (1977). On the Chern numbers of surfaces of general type. \emph{Inventiones Mathematicae, 42}, 225--237. \href{https://doi.org/10.1007/BF01389789}{doi:\nolinkurl{10.1007/BF01389789}}.

\item Mumford, D. (1966). \emph{Lectures on curves on an algebraic surface}, with a section by G.~M. Bergman (Annals of Mathematics Studies, No.~59). Princeton University Press. For the Severi--Zappa example, see the account in Kleiman (2005), Remark~5.18.

\item Noether, M. (1870, as cited). [Work on the independence of the invariants of a surface; title and journal not given]. Cited by Enriques, p.~267.

\item Noether, M. (1883). Zur Grundlegung der algebraischen Raumcurven. \emph{Abhandlungen der Akademie der Wissenschaften}, Berlin. Cited by Enriques, p.~256.

\item Noether, M. (1887). Ueber die totalen algebraischen Differentialausdrücke. \emph{Mathematische Annalen, 29}. Cited by Enriques, p.~369. The footnote has no author; the sentence before it names Noether.

\item Noether, M. (1896). Ueber die reductiblen algebraischen Curven. \emph{Acta Mathematica}. Cited by Enriques, p.~342.

\item Nuer, H. (2025). Stable sheaves on bielliptic surfaces: From the classical to the modern. \emph{Mathematische Zeitschrift, 309}, Article~39. \href{https://doi.org/10.1007/s00209-024-03659-6}{doi:\nolinkurl{10.1007/s00209-024-03659-6}}. \S~2.1, Table~2, Theorem~2.2, and Table~3 give the seven bielliptic types, their multiple fibres, and canonical orders.

\item Painlevé, P. (1897). \emph{Leçons sur la théorie analytique des équations différentielles}. Hermann. Cited by Enriques, pp.~399, 446. On p.~446 Enriques gives Stockholm, 1895, p.~270, the place and year of the lectures.

\item Peters, C. A. M. (n.d.). \emph{Compact complex surfaces} [Notes for the summer meeting of the Canadian Mathematical Society, June 1990]. \href{https://cpeters1.win.tue.nl/ConfsAndSchools/Canada/surface.pdf}{Author's text}. Theorem~7.2, p.~18, gives the Reider criteria; \S~8, p.~19, treats pluricanonical systems.

\item Picard, E. (1889). Mémoire sur la théorie des fonctions algébriques de deux variables indépendantes. \emph{Journal de Mathématiques Pures et Appliquées}. Cited by Enriques, p.~446. Enriques cites Chapter~III and the later exposition in Picard--Simart, Vol.~II.

\item Picard, E. (1905). [Note on the numbers of Picard integrals; title not given by Enriques]. \emph{Comptes rendus de l'Académie des Sciences}. Cited by Enriques, p.~344. Enriques also directs the reader to Picard--Simart, Vol.~II, p.~417.

\item Picard, E., \& Simart, G. (1897--1906). \emph{Théorie des fonctions algébriques de deux variables indépendantes} (Vols.~I--II). Gauthier-Villars. Cited by Enriques, pp.~344, 369, 446. Enriques cites Vol.~I, Chapter~V, \S~15, and Vol.~II, p.~417; on p.~446 he dates Vol.~II 1906.

\item Poincaré, H. (1910). Sur les courbes tracées sur les surfaces algébriques. \emph{Annales scientifiques de l'École Normale Supérieure}, ser.~3, Vol.~27, 55--108. \href{https://doi.org/10.24033/asens.617}{doi:\nolinkurl{10.24033/asens.617}}. Cited by Enriques, pp.~343, 345.

\item Pompilj, G. (1940). Sulle superficie algebriche le cui curve canoniche posseggono una $g^1_3$. \emph{Rendiconti dell'Istituto Lombardo}. Cited by Enriques, p.~273.

\item Pompilj, G. (1941, February 27). Osservazioni sui piani tripli. \emph{Rendiconti dell'Istituto Lombardo}. Cited by Enriques, p.~303.

\item Pompilj, G. (1941, March 27). [Note on the classification of surfaces with trigonal canonical curves; title not given]. \emph{Rendiconti dell'Istituto Lombardo}. Cited by Enriques, p.~302.

\item Pompilj, G. (n.d.). Sulla rappresentazione algebrica dei piani tripli. \emph{Rendiconti del Seminario Matematico della Università di Roma}, ser.~4, Vol.~3. Cited by Enriques, p.~303.

\item Reid, M. (1978). Surfaces with $p_g=0$, $K^2=1$. \emph{Journal of the Faculty of Science, University of Tokyo, Section IA, 25}(1), 75--92. \href{https://mreid.warwick.ac.uk/Reprint/pg0K21.pdf}{Author's reprint with later updates}. The canonical-ring and torsion discussion is distinguished from the explicit examples calculated in the commentary.

\item Reider, I. (1988). Vector bundles of rank 2 and linear systems on algebraic surfaces. \emph{Annals of Mathematics, 127}(2), 309--316. \href{https://doi.org/10.2307/2007055}{doi:\nolinkurl{10.2307/2007055}}. The precise adjoint criterion used in Chapter~VIII is the formulation in Peters's text cited above.

\item Rohn, K. (1897). Die Raumcurven auf der Flaechen vierter Ordnung [title as printed by Enriques]. \emph{Berichte der königlich Sächsischen Gesellschaft der Wissenschaften}, Leipzig. Cited by Enriques, p.~256.

\item Rosenblatt, A. (1912). Sur quelques inégalités\ldots{} [title abbreviated by Enriques]. \emph{Comptes rendus de l'Académie des Sciences, 154}. Cited by Enriques, p.~299.

\item Rosenblatt, A. (1913). Sur les surfaces irrégulières\ldots{} [title abbreviated by Enriques]. \emph{Rendiconti del Circolo Matematico di Palermo}. Cited by Enriques, p.~462.

\item Rosenblatt, A. (1928). Varietà algebriche a tre e più dimensioni. \emph{Atti del Congresso Internazionale dei Matematici}. Cited by Enriques, p.~289.

\item Saint-Donat, B. (1974). Projective models of K-3 surfaces. \emph{American Journal of Mathematics, 96}(4), 602--639. \href{https://doi.org/10.2307/2373709}{doi:\nolinkurl{10.2307/2373709}}. For projective normality and linear systems on K3 surfaces, see also Huybrechts's account cited above.

\item Schütt, M., \& Shioda, T. (2010). Elliptic surfaces. In \emph{Algebraic geometry in East Asia---Seoul 2008} (Advanced Studies in Pure Mathematics, Vol.~60, pp.~51--160). Mathematical Society of Japan. \href{https://arxiv.org/abs/0907.0298}{Author version~3}. See \S\S~3--4 and Theorems~6.8 and~6.12. The survey assumes that there is a section, so its formula for the canonical divisor does not cover multiple fibres.

\item Segre, B. (1932). Determinazione di certi gruppi covarianti di due o più serie lineari. \emph{Rendiconti del Circolo Matematico di Palermo}. Cited by Enriques, p.~364.

\item Segre, B. (1932). Sulle superficie algebriche aventi il sistema canonico composto con un'involuzione. \emph{Rendiconti dell'Accademia dei Lincei}, ser.~6, Vol.~16, p.~316. Cited by Enriques, p.~301.

\item Segre, B. (1936). Quelques résultats nouveaux dans la géométrie sur une $V_3$ algébrique. \emph{Mémoires de l'Académie Royale de Belgique}, ser.~2, Vol.~14. Cited by Enriques, p.~289.

\item Segre, B. (1938). Un teorema fondamentale della geometria sulle superficie algebriche e il principio di spezzamento. \emph{Annali di Matematica}. Cited by Enriques, p.~347.

\item Segre, B. (1939, January 9). Sur un théorème fondamental de géométrie sur les surfaces algébriques. \emph{Comptes rendus de l'Académie des Sciences}. Cited by Enriques, p.~349.

\item Severi, F. (1903). Su alcune questioni di postulazione. \emph{Rendiconti del Circolo Matematico di Palermo, 17}. Cited by Enriques, p.~291.

\item Severi, F. (1903, January 25). Sulle superficie che rappresentano le coppie di punti di una curva algebrica. \emph{Atti della Reale Accademia delle Scienze di Torino}. Cited by Enriques, pp.~340, 355.

\item Severi, F. (1904, February). Osservazioni sui sistemi continui di curve appartenenti ad una superficie algebrica. \emph{Atti della Reale Accademia delle Scienze di Torino}. Cited by Enriques, p.~341.

\item Severi, F. (1904--1905, as cited). Sulle superficie algebriche che posseggono integrali di Picard della seconda specie. \emph{Rendiconti dell'Accademia dei Lincei} (1904); further reference to \emph{Mathematische Annalen} (1905). Cited by Enriques, p.~344. The author is Severi in Enriques's surrounding sentence.

\item Severi, F. (1905). Intorno alla costruzione dei sistemi completi non lineari che appartengono ad una superficie irregolare. \emph{Rendiconti del Circolo Matematico di Palermo}. Cited by Enriques, pp.~342--343.

\item Severi, F. (1905). Sul teorema di Riemann--Roch e sulle serie continue di curve appartenenti ad una superficie algebrica. \emph{Atti della Reale Accademia delle Scienze di Torino}. Cited by Enriques, p.~345.

\item Severi, F. (1905). Sulla differenza fra i numeri degli integrali di Picard della prima e della seconda specie appartenenti ad una superficie irregolare. \emph{Atti della Reale Accademia delle Scienze di Torino}. Cited by Enriques, p.~344.

\item Severi, F. (1905, August, as cited). Il teorema d'Abel sulle superficie algebriche. \emph{Annali di Matematica}. Cited by Enriques, p.~345. The published article is dated 1906, ser.~3, Vol.~12, pp.~55--79, \href{https://doi.org/10.1007/BF02419496}{doi:\nolinkurl{10.1007/BF02419496}}.

\item Severi, F. (1908). Sulle superficie algebriche che ammettono un gruppo continuo permutabile a due parametri di trasformazioni birazionali. \emph{Atti dell'Istituto Veneto}. Cited by Enriques, p.~446.

\item Severi, F. (1909). Fondamenti per la geometria sulle varietà algebriche. \emph{Rendiconti del Circolo Matematico di Palermo, 28}. Cited by Enriques, pp.~289, 291.

\item Severi, F. (1909, as cited). Le superficie algebriche con curva canonica d'ordine zero. \emph{Atti dell'Istituto Veneto}, cited as Vol.~LXV, part~2. Cited by Enriques, pp.~255--256. The volume and the date are those of the book; the catalogues differ.

\item Severi, F. (1911). Sulle superficie e varietà algebriche irregolari di genere geometrico nullo. \emph{Rendiconti dell'Accademia dei Lincei}, ser.~5, Vol.~20. Cited by Enriques, pp.~364, 369.

\item Severi, F. (1916, April 2 and 16). Nuovi contributi alla teoria dei sistemi continui di curve appartenenti ad una superficie algebrica. \emph{Rendiconti dell'Accademia dei Lincei}. Cited by Enriques, pp.~343, 353.

\item Severi, F. (1921). Sulla teoria degli integrali semplici di prima specie appartenenti ad una superficie algebrica [series of notes]. \emph{Rendiconti dell'Accademia dei Lincei}. Cited by Enriques, p.~345.

\item Severi, F. (1941). La teoria generale dei sistemi continui di curve sopra una superficie algebrica. \emph{Memorie dell'Accademia d'Italia, 19}. Cited by Enriques, pp.~349--354.

\item Severi, F. (1942, January 16). [Note correcting a lemma on continuous systems; title not given]. Note presented to the Reale Accademia d'Italia. Cited by Enriques, p.~350.

\item Severi, F. (1942, November 30, as cited). Intorno ai sistemi continui di curve sopra una superficie algebrica. \emph{Commentarii Mathematici Helvetici}. Cited by Enriques, p.~350.

\item Sheridan, J. (2022). Divisor varieties of symmetric products. \emph{International Mathematics Research Notices, 2022}(13), 9830--9863. \href{https://doi.org/10.1093/imrn/rnaa313}{doi:\nolinkurl{10.1093/imrn/rnaa313}}. \href{https://arxiv.org/abs/1906.05465}{Author manuscript}, \S~1 and Example~1.3. Some of its results assume a general curve.

\item The Stacks Project Authors. (2026). \emph{The Stacks Project}. \href{https://stacks.math.columbia.edu/tag/03RD}{Tag~03RD} (Tsen's theorem) and \href{https://stacks.math.columbia.edu/tag/03RF}{Tag~03RF} (vanishing of the Brauer group of a function field of a curve over an algebraically closed field). Accessed November~7, 2026.

\item Torelli, R. (1914). Sulle serie algebriche semplicemente infinite di gruppi di punti appartenenti a una curva algebrica. \emph{Rendiconti del Circolo Matematico di Palermo, 37}. Cited by Enriques, p.~358. Enriques cites \S~II, no.~11.

\item Voight, J. (2021). QM abelian surfaces. In \emph{Quaternion algebras} (Graduate Texts in Mathematics, Vol.~288, pp.~799--830). Springer. \href{https://doi.org/10.1007/978-3-030-56694-4_43}{doi:\nolinkurl{10.1007/978-3-030-56694-4\_43}}. Theorem~43.5.1 gives the genus-two Jacobian or product-of-elliptic-curves alternatives for a principally polarized complex abelian surface.

\item Werner, C. (1994). A surface of general type with $p_g=q=0$, $K^2=1$. \emph{Manuscripta Mathematica, 84}, 327--341. \href{https://doi.org/10.1007/BF02567460}{doi:\nolinkurl{10.1007/BF02567460}}. \href{https://arxiv.org/abs/alg-geom/9408007}{Author manuscript}, \S~2, Proposition~1, and \S\S~3--4. This is an explicit construction, different from Campedelli's.

\item Xiao, G. (1985). Finitude de l'application bicanonique des surfaces de type général. \emph{Bulletin de la Société Mathématique de France, 113}, 23--51. \href{https://doi.org/10.24033/bsmf.2019}{doi:\nolinkurl{10.24033/bsmf.2019}}. \href{https://www.numdam.org/article/BSMF_1985__113__23_0.pdf}{Original text}, Theorem~1, p.~24, and \S~1.3.

\item Yau, S.-T. (1977). Calabi's conjecture and some new results in algebraic geometry. \emph{Proceedings of the National Academy of Sciences, 74}(5), 1798--1799. \href{https://doi.org/10.1073/pnas.74.5.1798}{doi:\nolinkurl{10.1073/pnas.74.5.1798}}.

\item Zariski, O. (1935). \emph{Algebraic surfaces}. Springer. Cited by Enriques, p.~345. Enriques cites Chapter~VII, \S\S~4--5, pp.~128 and~133 of the first edition.
\end{itemize}
\end{sloppypar}

%% file: enriques_appendix.tex
\newgeometry{left=30mm,right=30mm,top=26mm,bottom=24mm,headheight=25pt,headsep=8mm}\setlength{\headwidth}{\textwidth}
\pagestyle{guide}\Division{english}
\Drop{glossary}{0}{Italian–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Italian--English glossary}
\noindent Each Italian term opens the page of the Italian text where it stands, and each English term the same page of the translation. The number is the page of the print. The last column names a \Go{works}{work in English} that has the term, with the place. Where that work has another word, the word stands in parentheses. A dash means that none of these works was found to use the term in this sense. For a translation into another language, the Italian term and its page are the place to start.\par
\medskip
\TermHead
\Term{aggiunta (curva)}{adjoint curve}{52}{B5}{Baker V}{p.~65}
\Term{aggiunta (superficie)}{adjoint surface}{67}{Z}{Zariski}{p.~64}
\Term{aggiunto (sistema)}{adjoint system}{49}{Z}{Zariski}{Ch.~III, \S\,6, p.~60}
\Term{ampio, più ampio (sistema)}{large, larger system}{124}{}{}{---}
\Term{armonico (caso)}{harmonic case}{417}{}{}{---}
\Term{autoresidua (curva)}{self-residual curve}{275}{}{}{---}
\Term{base (punto)}{base point}{3}{Z}{Zariski}{p.~25}
\Term{biaggiunta (superficie)}{biadjoint surface}{89}{}{}{---}
\Term{bicanonica (curva)}{bicanonical curve}{60}{DV}{Du Val}{p.~204}
\Term{bigenere}{bigenus}{61}{Z}{Zariski}{p.~70}
\Term{birapporto}{cross ratio}{276}{B5}{Baker V}{p.~18}
\Term{birazionale (trasformazione)}{birational transformation}{3}{Z}{Zariski}{Ch.~I, \S\,1, p.~1}
\Term{bisezione (di un sistema)}{bisection (of a system)}{283}{}{}{---}
\Term{canonica (serie)}{canonical series}{52}{B5}{Baker V}{p.~77}
\Term{canonica (superficie)}{canonical surface}{267}{DV}{Du Val}{p.~204 (canonical model)}
\Term{canonico (gruppo)}{canonical group}{53}{DV}{Du Val}{p.~204 (canonical set)}
\Term{canonico (sistema), canonica (curva)}{canonical system, curve}{50}{Z}{Zariski}{Ch.~III, \S\,8, p.~66}
\Term{caratteri (di una curva, di un sistema)}{characters}{30}{B6}{Baker VI}{p.~225}
\Term{caratteristica (serie)}{characteristic series}{19}{Z}{Zariski}{pp.~27, 51}
\Term{classe (di una superficie)}{class (of a surface)}{174}{B6}{Baker VI}{p.~158}
\Term{coincidenza}{coincidence}{183}{B6}{Baker VI}{p.~7}
\Term{completa (serie)}{complete series}{40}{B5}{Baker V}{p.~65}
\Term{completo (sistema lineare)}{complete linear system}{25}{Z}{Zariski}{Ch.~II, \S\,3, p.~29}
\Term{connessa (curva)}{connected curve}{151}{Z}{Zariski}{p.~36}
\Term{continuo (sistema)}{continuous system}{325}{Z}{Zariski}{Ch.~V, \S\,1, p.~92}
\Term{cremoniana (trasformazione)}{Cremona transformation}{34}{Z}{Zariski}{p.~5}
\Term{critica apparente (curva)}{apparent critical curve}{193}{}{}{---}
\Term{cuspidale (punto)}{cuspidal point, pinch-point}{8}{Z}{Zariski}{p.~18}
\Term{cuspide}{cusp}{181}{B5}{Baker V}{p.~6}
\Term{deficienza}{deficiency}{134}{Z}{Zariski}{Ch.~IV, \S\,3, p.~80}
\Term{determinante (di un fascio di curve ellittiche)}{determinant}{258}{}{}{\Go{symbols}{notation guide}}
\Term{diramazione (curva di)}{branch curve}{22}{Z}{Zariski}{Ch.~VIII, p.~207}
\Term{diramazione (punto di)}{branch point}{96}{DV}{Du Val}{p.~205}
\Term{direttrice}{directrix}{393}{DV}{Du Val}{p.~209}
\Term{disequivalenti (curve)}{inequivalent curves}{325}{Ca}{Catanese}{p.~28}
\Term{doppia (curva)}{double curve}{2}{FL}{Friedman and Leyenson}{p.~30}
\Term{doppio (piano)}{double plane}{77}{DV}{Du Val}{p.~205}
\Term{doppio (punto)}{double point}{2}{B6}{Baker VI}{p.~185}
\Term{eccezionale (curva)}{exceptional curve}{4}{Z}{Zariski}{Ch.~II, \S\,6, p.~36}
\Term{eccezionale di prima specie}{exceptional of the first kind}{34}{SS}{Schütt and Shioda}{p.~7}
\Term{effettivo (genere, grado)}{effective genus, degree}{19}{Z}{Zariski}{p.~27}
\Term{ellittica (superficie)}{elliptic surface}{397}{SS}{Schütt and Shioda}{p.~7}
\Term{equianarmonico (caso)}{equianharmonic case}{421}{}{}{---}
\Term{equivalenti (curve)}{equivalent curves}{24}{Z}{Zariski}{p.~30 (linear equivalence)}
\Term{falda}{sheet}{2}{}{}{---}
\Term{fascio irrazionale}{irrational pencil}{17}{Z}{Zariski}{p.~25}
\Term{fascio lineare}{linear pencil}{15}{Z}{Zariski}{p.~25}
\Term{fissa (parte, componente)}{fixed part, fixed component}{15}{B6}{Baker VI}{p.~220}
\Term{fondamentale (curva)}{fundamental curve}{34}{Z}{Zariski}{p.~64}
\Term{generatrice (di una rigata)}{generator}{9}{B6}{Baker VI}{p.~26}
\Term{genere geometrico}{geometric genus}{53}{Z}{Zariski}{p.~67}
\Term{genere lineare}{linear genus}{53}{DV}{Du Val}{p.~204}
\Term{genere numerico}{arithmetic genus}{108}{Z}{Zariski}{Ch.~IV, \S\,1, p.~75}
\Term{genere superficiale}{surface genus}{53}{DV}{Du Val}{p.~208 (genus of the surface)}
\Term{generico}{generic}{2}{FL}{Friedman and Leyenson}{p.~1}
\Term{gobba (cubica)}{twisted cubic}{269}{FL}{Friedman and Leyenson}{p.~35}
\Term{gobba (curva)}{space curve}{7}{B5}{Baker V}{p.~34}
\Term{grado (di un sistema lineare)}{degree (of a linear system)}{19}{Z}{Zariski}{p.~27}
\Term{gruppo di punti}{group of points}{3}{B6}{Baker VI}{p.~1 (set of points)}
\Term{indice di specialità}{index of speciality}{102}{Z}{Zariski}{p.~78}
\Term{infinitamente vicino (punto)}{infinitely near point}{2}{Z}{Zariski}{p.~27}
\Term{integrale di prima specie}{integral of the first kind}{339}{B6}{Baker VI}{p.~46}
\Term{integrale doppio}{double integral}{62}{Z}{Zariski}{p.~156}
\Term{integrale semplice}{simple integral}{339}{Z}{Zariski}{Ch.~VII, \S\S\,2--3, p.~157}
\Term{integrità (di una serie)}{completeness}{128}{Z}{Zariski}{Ch.~V, \S\,3, p.~98}
\Term{intorno del primo ordine}{neighborhood of the first order}{23}{}{}{---}
\Term{invariante di Zeuthen-Segre}{Zeuthen-Segre invariant}{167}{Z}{Zariski}{p.~69}
\Term{involutoria (trasformazione)}{involutory transformation}{357}{B6}{Baker VI}{p.~101 (involutory correspondence)}
\Term{involuzione}{involution}{3}{KB}{Kleiman, \emph{Bertini}}{p.~6}
\Term{iperellittica (superficie)}{hyperelliptic surface}{190}{B6}{Baker VI}{p.~227}
\Term{iperpiana (sezione)}{hyperplane section}{11}{Re}{Reid}{p.~4}
\Term{irregolare (superficie)}{irregular surface}{120}{Z}{Zariski}{p.~75}
\Term{irregolarità}{irregularity}{113}{Z}{Zariski}{p.~76}
\Term{irriducibile}{irreducible}{19}{Z}{Zariski}{p.~26}
\Term{Jacobi (varietà di)}{Jacobian variety}{336}{Ca}{Catanese}{p.~8}
\Term{jacobiana (curva, di una rete)}{Jacobian curve (of a net)}{41}{Z}{Zariski}{p.~65}
\Term{jacobiano (gruppo, di una serie)}{Jacobian group (of a series)}{168}{B6}{Baker VI}{p.~8 (Jacobian set)}
\Term{jacobiano (sistema)}{Jacobian system}{42}{Z}{Zariski}{p.~65}
\Term{lineare (serie)}{linear series}{19}{B5}{Baker V}{p.~2}
\Term{lineare (sistema)}{linear system}{18}{Z}{Zariski}{Ch.~II, \S\,1, p.~24}
\Term{moduli}{moduli}{204}{Z}{Zariski}{Ch.~V, \S\,8, p.~113}
\Term{modulo (di una curva ellittica)}{modulus}{394}{B5}{Baker V}{p.~13}
\Term{monodromia (gruppo di)}{monodromy group}{214}{}{}{---}
\Term{multiplo (piano)}{multiple plane}{181}{Z}{Zariski}{Ch.~VIII, p.~207}
\Term{neutra (coppia di punti)}{neutral pair}{67}{B5}{Baker V}{p.~25 (neutral set)}
\Term{nodo}{node}{8}{B5}{Baker V}{p.~6}
\Term{normale (superficie)}{normal surface}{25}{Z}{Zariski}{p.~36}
\Term{omografia}{homography}{20}{B6}{Baker VI}{p.~101 (homographic transformation)}
\Term{omologia armonica}{harmonic homology}{314}{}{}{---}
\Term{ordine (di una curva, di una superficie)}{order}{1}{B6}{Baker VI}{p.~26}
\Term{ordine zero (curva d')}{curve of order zero}{60}{}{}{\Go{symbols}{notation guide}}
\Term{oscnodo}{oscnode}{76}{}{}{---}
\Term{paracanonico (sistema)}{paracanonical system}{354}{Ca}{Catanese}{p.~31}
\Term{paraequivalenti (curve)}{para-equivalent curves}{382}{}{}{---}
\Term{parte variabile (di un sistema)}{variable part (of a system)}{158}{DV}{Du Val}{p.~206}
\Term{permutabili (trasformazioni)}{commuting transformations}{357}{}{}{---}
\Term{pluricanonica (curva)}{pluricanonical curve}{60}{Z}{Zariski}{Ch.~III, \S\,9, p.~70}
\Term{plurigenere}{plurigenus}{62}{Z}{Zariski}{p.~70 (plurigenera)}
\Term{postulazione}{postulation}{102}{Z}{Zariski}{p.~51}
\Term{proprio, improprio (punto multiplo)}{proper, improper multiple point}{68}{Z}{Zariski}{p.~20}
\Term{prossimo (punto)}{proximate point}{39}{Z}{Zariski}{p.~9}
\Term{quadrigenere}{quadrigenus}{406}{}{}{---}
\Term{razionale (superficie)}{rational surface}{26}{Re}{Reid}{p.~58}
\Term{regolare (sistema)}{regular system}{126}{Z}{Zariski}{p.~51}
\Term{regolare (superficie)}{regular surface}{113}{Z}{Zariski}{p.~75}
\Term{residua (curva)}{residual curve}{35}{Z}{Zariski}{p.~32}
\Term{resto (teorema del)}{residue theorem}{26}{Z}{Zariski}{Ch.~III, \S\,7, p.~66}
\Term{rete}{net}{20}{KB}{Kleiman, \emph{Bertini}}{p.~11}
\Term{riferibile (ad una rigata)}{birationally equivalent (to a ruled surface)}{185}{B6}{Baker VI}{p.~145}
\Term{rigata, superficie rigata}{ruled surface}{70}{Z}{Zariski}{Ch.~IV, \S\,4, p.~83}
\Term{satellite (punto)}{satellite point}{38}{Z}{Zariski}{p.~8}
\Term{scaricamento}{unloading}{85}{Z}{Zariski}{p.~28 (discharge)}
\Term{sciogliere (una singolarità)}{to resolve (a singularity)}{5}{FL}{Friedman and Leyenson}{p.~4 (resolution)}
\Term{segare (una serie)}{to cut out (a series)}{19}{KB}{Kleiman, \emph{Bertini}}{p.~17}
\Term{semplice (sistema)}{simple system}{23}{}{}{\Go{symbols}{notation guide}}
\Term{sestigenere}{sextigenus}{230}{}{}{---}
\Term{somma, differenza (di sistemi)}{sum, difference (of systems)}{26}{Z}{Zariski}{p.~31}
\Term{sostituzione (dei rami)}{permutation (of the branches)}{192}{}{}{---}
\Term{sovrabbondante, sovrabbondanza}{superabundant, superabundance}{133}{Z}{Zariski}{p.~51}
\Term{speciale (serie)}{special series}{118}{B5}{Baker V}{p.~78}
\Term{spezzata (curva)}{reducible curve}{27}{Z}{Zariski}{p.~26}
\Term{staccare}{to split off}{43}{}{}{---}
\Term{stella (di piani)}{star (of planes)}{20}{B6}{Baker VI}{p.~60 (star of primes)}
\Term{subaggiunta (curva, superficie)}{subadjoint curve, surface}{74}{Z}{Zariski}{Ch.~III, \S\,3, p.~53}
\Term{superlineare (ramo)}{superlinear branch}{37}{}{}{---}
\Term{tacnodo}{tacnode}{2}{B6}{Baker VI}{p.~220}
\Term{trasformazione in sè stessa}{transformation into itself}{245}{B6}{Baker VI}{p.~147}
\Term{trigenere}{trigenus}{223}{}{}{---}
\Term{triplo (punto)}{triple point}{6}{FL}{Friedman and Leyenson}{p.~31}
\Term{varietà abeliana}{abelian variety}{328}{Z}{Zariski}{p.~104}
\Term{varietà di Picard}{Picard variety}{328}{KP}{Kleiman, \emph{Picard}}{p.~9}
\Term{virtuale (curva)}{virtual curve}{30}{Z}{Zariski}{p.~44}
\Term{virtuali (caratteri)}{virtual characters}{31}{Z}{Zariski}{Ch.~II, \S\,5, p.~34}

\Subhead{Notes on some terms}
\noindent \emph{Genere numerico} is Enriques's usual name for \(p_a\); on p.~108 he also calls it \emph{aritmetico}. The translation has \emph{arithmetic genus} throughout. Baker's name is \emph{numerical genus} (vol.~VI, p.~263). \emph{Genere superficiale}, the surface genus, is another name for the geometric genus. It tells the genus of a surface from the genus of a curve on it.\par\smallskip
\noindent A \emph{superficie iperellittica} is in this book a surface with \(\infty^2\) birational transformations into itself, with \(p_g=1\) and \(p_a=-1\) (pp.~190 and~266), and sometimes also a quotient of such a surface (pp.~425 and~455). Today a \emph{hyperelliptic surface} usually is a bielliptic surface, for which \(p_g=0\) and \(p_a=-1\).\par\smallskip
\noindent Said of curves, \emph{equivalente} and \emph{disequivalente} mean linear equivalence and its negation, \emph{equivalent} and \emph{inequivalent}. Said of surfaces, \emph{equivalente} means birationally equivalent. A surface that is \emph{riferibile ad una rigata} is birationally equivalent to a ruled surface.\par\smallskip
\noindent \emph{Generico} is \emph{generic}, said of a point, a curve or a surface that satisfies no special condition. \emph{In generale} is \emph{in general}.\par\smallskip
\noindent \emph{Ampio}, said of a linear system, is \emph{large}: the system has a high enough dimension for the purpose at hand. This is not the modern word \emph{ample}.\par\smallskip
\noindent \emph{Gruppo} is said of a finite set of points and also of a group of transformations. The English has \emph{group} for both, as the authors of the time wrote.\par\smallskip
\noindent \emph{Regolare} and \emph{irregolare} are said both of surfaces and of linear systems. A surface is regular when \(p_g=p_a\), and a linear system when its dimension has the value given by the Riemann--Roch formula (p.~133).\par\smallskip
\noindent \emph{Linea} is a curve or an arc, not a straight line, which is \emph{retta}.\par

\Subhead{Works cited in the glossary}
\AtKey{works}\begingroup\small
\Work{B5}{H.~F.~Baker, \emph{Principles of Geometry}, vol.~V: \emph{Analytical Principles of the Theory of Curves}, Cambridge University Press, 1933. \href{https://archive.org/details/principlesofgeom05bake}{Internet Archive}.}
\Work{B6}{H.~F.~Baker, \emph{Principles of Geometry}, vol.~VI: \emph{Introduction to the Theory of Algebraic Surfaces and Higher Loci}, Cambridge University Press, 1933. \href{https://archive.org/details/principlesofgeom06bake}{Internet Archive}.}
\Work{Ca}{F.~Catanese, \emph{From Abel's heritage: transcendental objects in algebraic geometry and their algebrization}, \href{https://arxiv.org/abs/math/0307068}{arXiv:math/0307068}.}
\Work{DV}{P.~Du~Val, On surfaces whose canonical system is hyperelliptic, \emph{Canadian Journal of Mathematics} 4 (1952), 204--221. \href{https://doi.org/10.4153/CJM-1952-019-3}{doi:10.4153/CJM-1952-019-3}.}
\Work{FL}{M.~Friedman and M.~Leyenson, On ramified covers of the projective plane I: Interpreting Segre's theory, with an appendix by E.~Shustin, \emph{International Journal of Mathematics} 22 (2011), 619--653. Pages are those of \href{https://arxiv.org/abs/0903.3359}{arXiv:0903.3359}.}
\Work{KB}{S.~L.~Kleiman, \emph{Bertini and his two fundamental theorems}, \href{https://arxiv.org/abs/alg-geom/9704018}{arXiv:alg-geom/9704018}.}
\Work{KP}{S.~L.~Kleiman, \emph{The Picard scheme}, \href{https://arxiv.org/abs/math/0504020}{arXiv:math/0504020}.}
\Work{Re}{M.~Reid, \emph{Chapters on algebraic surfaces}, \href{https://arxiv.org/abs/alg-geom/9602006}{arXiv:alg-geom/9602006}.}
\Work{SS}{M.~Schütt and T.~Shioda, \emph{Elliptic surfaces}, \href{https://arxiv.org/abs/0907.0298}{arXiv:0907.0298}.}
\Work{Z}{O.~Zariski, \emph{Algebraic Surfaces}, second supplemented edition, Springer, 1971; reprinted 1995, \href{https://doi.org/10.1007/978-3-642-61991-5}{doi:10.1007/978-3-642-61991-5}. The places are those given in its table of contents and in its index.}
\par\endgroup
\clearpage
\Drop{symbols}{0}{Notation in the book}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation in the book}
\Subhead{Conventions of this edition}
\noindent Enriques's signs are kept in both texts, with their changes from chapter to chapter. The numbers in the left margin are the pages of the print of 1949, and each leads to the same page in the other language. The notes of the author keep their numbers, which begin anew on every page of the print. The sections are numbered anew in every chapter. A small circle\,\Ring\ stands at a misprint of the print: the Italian text keeps what is printed, the English has what is meant, and the circle opens the \Go{misprints}{list of misprints}. In the Italian, \emph{c.~d.~d.} at the end of a proof stands for \emph{come dovevasi dimostrare}; the English has Q.E.D.\par

\Subhead{Surfaces, spaces and correspondences}
\Sym{\(f(x,y,z)=0,\quad f(x_1,x_2,x_3,x_4)=0\)}{\Pp{1}}{The equation of a surface in Cartesian and in homogeneous coordinates.}
\Sym{\(S_r\)}{\Pp{5}}{The projective space of \(r\) dimensions.}
\Sym{\(\infty^r\)}{\Pp{3}}{A family that depends on \(r\) parameters, today a family of dimension \(r\). The lines of ordinary space are \(\infty^4\).}
\Sym{\(I_n\)}{\Pp{3}, \Pp{20}}{An involution of order \(n\): a family of groups of \(n\) points such that a generic point lies in exactly one group. It is given by a rational map of degree \(n\).}
\Sym{\([1,n],\quad (1,n)\)}{\Pp{3}, \Pp{180}, \Pp{183}}{A correspondence in which one point of the first curve or surface answers to \(n\) points of the second, and one point of the second to one point of the first. Both kinds of brackets occur.}
\Sym{\(F_m^2\)}{\Pp{272}, \Pp{282}}{The surface \(F_m\) counted twice, as the limit of surfaces of order \(2m\). It is a double surface with a branch curve.}
\Sym{\(n,\ \pi,\ \delta,\ d,\ \varrho,\ \Pi,\ \tau,\ t\)}{\Pp{107}, \Pp{174}, \Pp{176}}{The numerical characters of a surface \(F\) in ordinary space, as Chapter~V has them: its order \(n\), the genus \(\pi\) of its plane sections, its class \(\delta\), the order \(d\) and the genus \(\varrho\) of its double curve \(D\), the genus \(\Pi\) of the curve \(\Delta\) that lies two-to-one over \(D\) on a nonsingular model, the number \(\tau\) of cuspidal points and the number \(t\) of triple points. On p.~107 \(\tau\) is the number of double points of the double curve.}

\Subhead{Linear systems}
\Sym{\(|C|\)}{\Pp{19}}{The linear system whose generic curve is \(C\). The letter between the bars names one curve, and the bars the whole system.}
\Sym{\(\{C\}\)}{\Pp{327}}{A continuous system of curves \(C\), which can consist of infinitely many linear systems. Its curves are algebraically equivalent.}
\Sym{\(g^r_n\)}{\Pp{15}, \Pp{19}}{A linear series of order \(n\) and dimension \(r\) on a curve.}
\Sym{\(G_n\)}{\Pp{120}}{A group of \(n\) points, today an effective divisor of degree \(n\) on a curve.}
\Sym{\(n,\ \pi,\ r,\ i\)}{\Pp{19}, \Pp{31}, \Pp{133}}{Degree, genus and dimension of a linear system. The letter \(i\) is the number of intersections of two curves on p.~31, and the index of speciality of a system in the Riemann--Roch theorem on p.~133.}
\Sym{\(\equiv,\ =\)}{\Pp{18}, \Pp{24}}{Between functions, with (mod.~\(F\)), an identity on the surface \(F=0\). Between curves, equivalence: \(C\equiv K\) and \(C=K\) say that the curves belong to one linear system. Today this is linear equivalence, \(C\sim K\).}
\Sym{\(|C+K|,\quad |C-K|\)}{\Pp{27}, \Pp{28}}{Sum and difference of two linear systems. On these pages \(K\) is any curve, not a canonical curve.}
\Sym{\(C_1^2,\quad C_1C_2,\quad (LC)\)}{\Pp{31}, \Pp{111}}{Intersection numbers, on p.~111 written with parentheses. The degree of \(|C_1+C_2|\) is \((C_1+C_2)^2=C_1^2+C_2^2+2C_1C_2\).}
\Sym{\(\delta(C)\)}{\Pp{110}}{The deficiency of the series that the adjoint system \(|C'|\) cuts out on \(C\), so that \(r=p_g+\pi-1-\delta(C)\). In Chapter~V the letter \(\delta\) alone has another meaning, see \(I\) below.}
\Sym{\(\omega\)}{\Pp{34}, \Pp{134}, \Pp{206}}{An exceptional curve on p.~34, the superabundance of a linear system on p.~134, and on p.~206, in the count of moduli, the superabundance of a continuous system of plane curves with nodes and cusps.}
\Sym{Simple system}{\Pp{23}}{A linear system that is not composed with an involution. Its map is birational onto the image.}

\Subhead{Canonical and adjoint systems}
\Sym{\(C_j,\quad |C_j|\)}{\Pp{41}, \Pp{42}}{The Jacobian curve of a net in \(|C|\), and the Jacobian system. In present notation \(C_j\sim 3C+K\).}
\Sym{\(|C'|=|C_j-2C|\)}{\Pp{49}}{The system adjoint to \(|C|\), today \(|C+K|\).}
\Sym{\(|K|=|C'-C|\)}{\Pp{49}, \Pp{50}, \Pp{379}}{The canonical system. The impure system contains the exceptional curves as fixed parts, and the pure system is what remains without them. In Chapter~I the letter \(K\) stands for any curve, and in Chapter~X for the curves of a pencil.}
\Sym{\(\{K\}\)}{\Pp{354}}{The paracanonical system: the continuous system that contains the canonical curves of an irregular surface.}
\Sym{\(|2K|,\quad |iK|=|K_i|\)}{\Pp{60}, \Pp{62}}{The bicanonical and the pluricanonical systems. The letter \(i\) is here the order of the system.}
\Sym{\(\Phi_{n-3},\quad \Phi_{n-4},\quad \Phi_m\)}{\Pp{67}, \Pp{70}, \Pp{107}}{Adjoint surfaces of a surface \(F\) of order \(n\); the index is their order. The surfaces \(\Phi_{n-4}\) cut out the canonical curves.}
\Sym{\(\psi_{2n-8}\)}{\Pp{90}}{Biadjoint surfaces, of order \(2n-8\), which cut out the bicanonical curves.}
\Sym{\(\theta\)}{\Pp{73}, \Pp{80}, \Pp{158}}{A fundamental curve, or a fixed part of a system.}
\Sym{\(N_m\)}{\Pp{107}}{The number of linearly independent adjoint surfaces \(\Phi_m\), given by a formula for large \(m\). Its value for \(m=n-4\) is the arithmetic genus.}
\Sym{Curve of order zero}{\Pp{60}, \Pp{75}}{An effective curve without points: the canonical or pluricanonical divisor is zero. In present notation \(K\sim0\) or \(iK\sim0\).}

\Subhead{Genera and other invariants}
\Sym{\(p,\quad p_g\)}{\Pp{53}}{The geometric genus, called surface genus in the first chapters: the number of linearly independent canonical curves. Today \(p_g=h^0(K)\).}
\Sym{\(p_a\)}{\Pp{108}}{The arithmetic genus, in Italian \emph{genere numerico} or \emph{aritmetico}. In present notation \(p_a=\chi(\mathcal O)-1=p_g-q\).}
\Sym{\(q=p_g-p_a\)}{\Pp{326}}{The irregularity.}
\Sym{\(p^{(1)},\quad p^{(2)}\)}{\Pp{54}, \Pp{55}}{The linear genus, which is the genus of the canonical curves, and the degree of the canonical system, with \(p^{(2)}=p^{(1)}-1\). In present notation \(p^{(1)}=K^2+1\) on the surface that is considered. The absolute linear genus belongs to the pure canonical system; on a surface that is not birationally ruled it is \(K^2+1\) on the minimal model.}
\Sym{\(P=P_2,\quad P_i,\quad P_{12}\)}{\Pp{61}, \Pp{62}, \Pp{410}}{The bigenus and the plurigenera, today \(P_i=h^0(iK)\).}
\Sym{\(I=\delta-n-4\pi\)}{\Pp{167}, \Pp{174}}{The Zeuthen--Segre invariant, computed from a pencil of curves of genus \(\pi\) with \(n\) base points, of which \(\delta\) have a double point. On p.~174 the pencil consists of plane sections, \(n\) is the order of the surface and \(\delta\) its class. In present notation \(I=e-4\), where \(e\) is the topological Euler number.}
\Sym{\(M\)}{\Pp{206}}{The number of moduli on which the surfaces of a class depend. The lower bound of p.~206, \(9p-2p^{(1)}+12\), is not the best one: for regular surfaces of general type the theory of deformations gives \(10p-2p^{(1)}+12=10\chi(\mathcal O)-2K^2\).}
\Sym{\(d,\quad n\)}{\Pp{258}, \Pp{399}, \Pp{457}}{The determinant of a pencil of elliptic curves: the least number of points on a curve of the pencil that can be determined rationally. The letter is \(d\) in Chapter~VII and \(n\) in Chapters~X and~XI.}
\Sym{\(A),\ B),\ C),\ D)\)}{\Pp{456}}{The four families in the classification of surfaces: \(P_{12}=0\); \(P_{12}=1\); \(P_{12}>1\) with \(p^{(1)}=1\); \(P_{12}>1\) with \(p^{(1)}>1\). Today they are told apart by the Kodaira dimension, which is \(-\infty\), \(0\), \(1\) and \(2\).}

\Subhead{Plane curves}
\Sym{\(D_7\) with \(O^3A^2A_1^2\)}{\Pp{225}}{A plane curve of order 7 with a triple point at \(O\) and double points at \(A\) and \(A_1\). The index gives the order of the curve and the exponents give the multiplicities. A point with an index, such as \(A_1\), is often infinitely near to the point without it.}
\Sym{\([3,3]\)}{\Pp{79}, \Pp{88}}{A singular point of a plane curve: a triple point with a second triple point infinitely near to it.}
\Sym{\(N,\ P,\ \delta,\ k,\ i,\ d,\ t\)}{\Pp{181}, \Pp{182}}{The numerical characters of a net of curves, which are those of the branch curve of the multiple plane it represents: the order \(N\) of the branch curve, its genus \(P\), its class \(\delta\), and the numbers of its cusps \(k\), flexes \(i\), nodes \(d\) and double tangents \(t\).}

\Subhead{Elliptic and hyperelliptic surfaces}
\Sym{\(\bar g,\quad \bar{\bar g}\)}{\Pp{381}, \Pp{383}, \Pp{391}}{In Chapter~X, \(\bar g\) is a series of order \(2\pi-2\) and dimension \(\pi-2\) on a curve \(K\) of genus \(\pi\), whose double or \(s\)-fold multiple is the bicanonical or \(s\)-canonical series, but which is not the canonical series. Two strokes mark a series that is formed from it when no group of \(\bar g\) can be determined rationally.}
\Sym{\(K'',\quad K^i,\quad K^\pi\)}{\Pp{382}, \Pp{383}, \Pp{392}}{In Chapter~X, the second, the \(i\)th and the \(\pi\)th adjoint to a curve \(K\) of the pencil.}
\Sym{\(F^*\)}{\Pp{382}, \Pp{384}}{A surface that is represented \(m\)-fold on \(F\) without a branch curve, today an unramified covering of degree \(m\).}
\Sym{\(\Gamma_n\)}{\Pp{394}, \Pp{424}}{The set of the \(n\) homographies that take one curve \(K\) of the pencil into another. On p.~424 \(\Gamma_9\) is a group of nine transformations.}
\Sym{\(I_a,\ I_b,\ II_a,\ II_b,\ III_a,\ III_b,\ III_c\)}{\Pp{424}, \Pp{457}}{The seven families of elliptic surfaces with \(p_g=0\), \(p_a=-1\) and \(P_{12}=1\), today called bielliptic surfaces. In \(I_a\) and \(I_b\) the curves \(K\) have general modulus, in \(II_a\) and \(II_b\) they are harmonic, and in \(III_a\), \(III_b\) and \(III_c\) equianharmonic.}
\Sym{\(F_j,\quad F_\delta,\quad \delta\)}{\Pp{451}, \Pp{452}}{The Jacobian surface of a curve of genus two, and the hyperelliptic surface of divisor \(\delta\), which corresponds to an involution of order \(\delta\) without double points on \(F_j\).}
\clearpage
\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\noindent A small circle\,\Ring\ in the texts leads to this list. The Italian text keeps what is printed, and the English has what is meant. The printed reading below leads back to the Italian, the reading that is meant to the English. Where only the spelling or the grammar of an Italian word is wrong, the English has no circle, and the link opens the page. Every place was looked up in a scan of the book.\par\smallskip
\noindent The list has 341 entries, misprints and slips of the pen that have one right reading. Punctuation, old spellings and letters damaged in the print are not listed. Where a statement of the book is wrong in itself, or could be put right in more than one way, the text is left as it is and the commentary speaks of it.\par
\medskip
{\sffamily\bfseries\footnotesize\color{Ochre}\MisCols{}{Page}{Print}{Meant}{Reason}}
\MisUnit{Introduction}
\MisItem{1}{3}{en-sic-1}{\Division{italian}la trasformata di $F$}{\Division{italian}la trasformata di $f$}{$F$ is itself the transform of $f$.}
\MisItem{2}{11}{en-sic-2}{\Division{italian}$\infty^1$ e non $\infty^3$ iperpiani}{\Division{italian}$\infty^2$ e non $\infty^3$ iperpiani}{Each of the $\infty^1$ tangent planes lies in a pencil of hyperplanes, so these hyperplanes are $\infty^2$. The contradiction with $\infty^3$ remains.}
\MisItem{3}{11}{en-sic-3}{\Division{italian}curva doppia $C$ di $\Phi$}{\Division{italian}curva doppia $\bar{C}$ di $\Phi$}{The double curve of $\Phi$ is $\bar{C}$; $C$ stands for curves on $F$.}
\MisItem{4}{12}{en-sic-4}{\Division{italian}$\bar{K}_3$ della $C$}{\Division{italian}$\bar{K}_3$ della $\bar{C}$}{$\bar{K}_3$ is a component of $\bar{C}$, as under a) and b) just before.}
\MisItem{5}{12}{en-sic-5}{\Division{italian}la curva $\bar{K}_1$ \ldots{} un punto di $\bar{K}_1$}{\Division{italian}la curva $K_1$ \ldots{} un punto di $K_1$}{The curve whose projection must stay the same is $K_1$ on $F$, as the clauses around it say.}
\MisUnit{Chapter I}
\MisItem{6}{19}{en-sic-6}{\Division{italian}Un sistema lineare $C$}{\Division{italian}Un sistema lineare $|C|$}{Linear systems are written between bars.}
\MisItem{7}{22}{en-sic-7}{\Division{italian}di grado $mn$}{\Division{italian}di grado $mn^2$}{Two sections by cones of order $n$ meet on a surface of order $m$ in $mn^2$ points.}
\MisItem{8}{24}{en-sic-8}{\Division{italian}\textsc{E. Barber}}{\Division{italian}\textsc{S. F. Barber}}{The paper of 1935 is by S. F. Barber and O. Zariski.}
\MisItem{9}{24}{en-old:24}{\Division{italian}Journal of Mathematik}{\Division{italian}Journal of Mathematics}{}
\MisItem{10}{27}{en-old:27}{\Division{italian}essere contenuti}{\Division{italian}essere contenute}{It refers to the curves.}
\MisItem{11}{30}{en-sic-11}{\Division{italian}nello $S_r$}{\Division{italian}nello $S_R$}{The image $\Phi$ lies in $S_R$.}
\MisItem{12}{30}{en-sic-12}{\Division{italian}una curva $C$ di $|C|$ \ldots{} una curva $K$ di $|K|$}{\Division{italian}una curva $K$ di $|K|$ \ldots{} una curva $C$ di $|C|$}{By the paragraph before, the spaces of the first series cut the curves $K$ and those of the second the curves $C$.}
\MisItem{13}{30}{en-old:30}{\Division{italian}siano partiti}{\Division{italian}siamo partiti}{}
\MisItem{14}{34}{en-old:34}{\Division{italian}si traformerà}{\Division{italian}si trasformerà}{}
\MisItem{15}{37}{en-old:37}{\Division{italian}ad un sistena}{\Division{italian}ad un sistema}{}
\MisItem{16}{37}{en-sic-16}{\Division{italian}$+\,\omega_3$}{\Division{italian}$+\,\omega_s$}{The curves are $\omega_1$, \ldots{}, $\omega_s$, as in the line before.}
\MisItem{17}{39}{en-sic-17}{\Division{italian}trasformata $\omega_1$}{\Division{italian}trasformata $\omega_2$}{The curve that comes from $O_2$, and counts twice in $\omega+\omega_1+2\omega_2$, is $\omega_2$.}
\MisItem{18}{39}{en-sic-18}{\Division{italian}\textsc{E. Barber}}{\Division{italian}\textsc{S. F. Barber}}{As on p.~24.}
\MisItem{19}{39}{en-sic-19}{\Division{italian}Ann. Journ. of Math.}{\Division{italian}Amer. Journ. of Math.}{The paper of Barber and Zariski is in the \emph{American Journal of Mathematics}.}
\MisItem{20}{39}{en-sic-20}{\Division{italian}\textsc{Enriques}$\,{}^{(2)}$}{\Division{italian}\textsc{Enriques}$\,{}^{(3)}$}{Note 3 names the place in Enriques and Chisini. Note 2 explains the branch at $O_1$.}
\MisItem{21}{39}{en-sic-21}{\Division{italian}Libro I, vol.~II}{\Division{italian}Libro IV, vol.~II}{Volume II contains Books III and IV; for infinitely near points p.~24 cites Book IV.}
\MisUnit{Chapter II}
\MisItem{22}{43}{en-sic-22}{\Division{italian}Libro XV}{\Division{italian}Libro IV}{§~39 of Chapter IV of Book IV begins on p.~634 of volume II. The \emph{Lezioni} have six books.}
\MisItem{23}{44}{en-sic-23}{\Division{italian}$\dfrac{(\partial\varphi\varphi_3)}{\partial x_4}$}{\Division{italian}$\dfrac{\partial(\varphi\varphi_3)}{\partial x_4}$}{As in all the other entries.}
\MisItem{24}{46}{en-sic-24}{\Division{italian}$+\,-n\frac{\partial f}{\partial x_i}$}{\Division{italian}$-n\frac{\partial f}{\partial x_i}$}{The page ends with $+$ and the next one begins with $-$. The minus sign belongs to the expansion by the first row.}
\MisItem{25}{48}{en-sic-25}{\Division{italian}gli intorni dei punti $O$ ed $O'$}{\Division{italian}gli intorni dei punti $O'$ ed $O$}{The formula below adds $O'$ to $|C_j+3L|$ and $O$ to $|3C+L_j|$, as the multiplicities require.}
\MisItem{26}{49}{en-sic-26}{\Division{italian}$|C_j+3L|$ ed $|L_j+3C|$}{\Division{italian}$|L_j+3C|$ ed $|C_j+3L|$}{The same exchange as just before: $O$ belongs to $|L_j+3C|$.}
\MisItem{27}{49}{en-old:49}{\Division{italian}punt base}{\Division{italian}punti base}{}
\MisItem{28}{50}{en-old:50}{\Division{italian}dalle sezioni piane}{\Division{italian}delle sezioni piane}{}
\MisItem{29}{58}{en-old:58}{\Division{italian}la molteplicità}{\Division{italian}le molteplicità}{}
\MisItem{30}{65}{en-old:65}{\Division{italian}Indroduzione}{\Division{italian}Introduzione}{}
\MisUnit{Chapter III}
\MisItem{31}{70}{en-sic-31}{\Division{italian}dello $r$-plo}{\Division{italian}dello $(r-1)$-plo}{The curves $|(rC)'|=|C'+(r-1)C|$ of the same sentence cut the canonical series and $r-1$ times the characteristic series.}
\MisItem{32}{71}{en-sic-32}{\Division{italian}dello $r$-plo}{\Division{italian}dello $(r-1)$-plo}{The degree $2\pi-2+(r-1)n$ in the same sentence asks for it.}
\MisItem{33}{77}{en-sic-33}{\Division{italian}curve $C_4$}{\Division{italian}curve $C_7$}{The quadrics through $a'$ cut $F_4$ in curves of order $8-1=7$, which the same page calls $C_7$.}
\MisItem{34}{77}{en-sic-34}{\Division{italian}delle $C_4$}{\Division{italian}delle $C_7$}{The same curves.}
\MisItem{35}{79}{en-sic-35}{\Division{italian}aventi in $O$}{\Division{italian}aventi in $A$}{The fundamental point of these transformations is the point $A$ of the branch curve.}
\MisItem{36}{79}{en-old:79}{\Division{italian}$i$ volte $A$ per}{\Division{italian}$i$ volte per $A$}{Two words are exchanged.}
\MisItem{37}{79}{en-sic-37}{\Division{italian}Bd. III, 1861}{\Division{italian}Bd. III, 1870}{Clebsch's paper is in volume 3, of 1870. The journal began in 1869.}
\MisItem{38}{84}{en-old:84}{\Division{italian}dal $4^{\mathrm{o}}$ ordine}{\Division{italian}del $4^{\mathrm{o}}$ ordine}{}
\MisItem{39}{84}{en-old:84}{\Division{italian}di questa}{\Division{italian}di questo}{It refers to the point $O$.}
\MisItem{40}{87}{en-sic-40}{\Division{italian}il grado $-\nu$}{\Division{italian}il grado $\nu$}{$\nu=\theta\theta=-1$ (p.~86).}
\MisItem{41}{87}{en-sic-41}{\Division{italian}$-\nu=-\nu_0-\nu_1+2$}{\Division{italian}$\nu=-\nu_0-\nu_1+2$}{$(\theta_0+\theta_1)^2=-\nu_0-\nu_1+2$ is $\theta\theta=\nu$.}
\MisItem{42}{88}{en-sic-42}{\Division{italian}cfr. §~7}{\Division{italian}cfr. §~8}{Double planes are treated in §~8.}
\MisItem{43}{91}{en-sic-43}{\Division{italian}un'aggiunta $\varphi_{n-4}$}{\Division{italian}un'aggiunta $\varphi_{n-3}$}{The section of a $\Phi_{n-4}$, together with a line, has the order $n-3$.}
\MisItem{44}{92}{en-old:92}{\Division{italian}del punto}{\Division{italian}dal punto}{}
\MisItem{45}{92}{en-sic-45}{\Division{italian}le $\psi_{2n-8}$}{\Division{italian}le $\psi_{4n-8}$}{The surface $z^2=f(xy)$ has the order $2n$, so its biadjoints have the order $4n-8$. A surface of order $2n-8$ could not have a point of multiplicity $2n-2$.}
\MisItem{46}{95}{en-old:95}{\Division{italian}supeficie}{\Division{italian}superficie}{}
\MisItem{47}{98}{en-old:98}{\Division{italian}le $C$ di essa}{\Division{italian}le $C$ di esso}{It refers to the pencil.}
\MisItem{48}{99}{en-old:99}{\Division{italian}e suoi poli}{\Division{italian}e i suoi poli}{}
\MisUnit{Chapter IV}
\MisItem{49}{101}{en-old:101}{\Division{italian}contenerle}{\Division{italian}contenerli}{It refers to the double points.}
\MisItem{50}{102}{en-old:102}{\Division{italian}contenerle}{\Division{italian}contenerli}{It refers to the double points.}
\MisItem{51}{102}{en-old:102}{\Division{italian}contenerle}{\Division{italian}contenerla}{It refers to the curve $C$.}
\MisItem{52}{103}{en-sic-52}{\Division{italian}$C$, d'ordine $n$}{\Division{italian}$C$, d'ordine $m$}{The curve has the order $m$ and the surfaces have the order $n$, as in $nm-p+1$ in the same sentence.}
\MisItem{53}{103}{en-old:103}{\Division{italian}alle totalità}{\Division{italian}alla totalità}{}
\MisItem{54}{108}{en-old:108}{\Division{italian}abbiano definito}{\Division{italian}abbiamo definito}{}
\MisItem{55}{109}{en-sic-55}{\Division{italian}sezioni piane di $s$}{\Division{italian}sezioni piane di $F$}{$\pi$ is the genus of the plane sections of $F$; $s$ is the order of the surfaces that cut it.}
\MisItem{56}{109}{en-sic-56}{\Division{italian}$-\dfrac{s(s-1)}{2}n$}{\Division{italian}$+\dfrac{s(s-1)}{2}n$}{The expression for $\pi_s$ just before has the plus sign, and the identity holds only with it.}
\MisItem{57}{111}{en-old:111}{\Division{italian}e dalla serie}{\Division{italian}e della serie}{}
\MisItem{58}{111}{en-sic-58}{\Division{italian}su $|L|$}{\Division{italian}su $L$}{The series is cut out on the curve $L$.}
\MisItem{59}{111}{en-sic-59}{\Division{italian}su $|L|$}{\Division{italian}su $L$}{It is the curve $L$ that was supposed to belong to an irreducible system.}
\MisItem{60}{112}{en-sic-60}{\Division{italian}designare con $|L_s|$}{\Division{italian}designare con $|L'_s|$}{What is named here is the adjoint system. In the next sentence it is $|L'_s|$, and $|L_s|$ is the system of the sections.}
\MisItem{61}{115}{en-sic-61}{\Division{italian}$p_a+\pi_s-1$}{\Division{italian}$p_a+\pi_{s+1}-1$}{The surfaces $\Phi_{n-3+s}$ cut the adjoint of the system $|(s+1)C|$, as the order $2\pi-2+sn$ shows.}
\MisItem{62}{115}{en-old:115}{\Division{italian}della superficie $\Phi$}{\Division{italian}delle superficie $\Phi$}{}
\MisItem{63}{116}{en-sic-63}{\Division{italian}$p_a+\pi_{h-2}-1+\delta_{h-1}$}{\Division{italian}$p_a+\pi_{h-1}-1+\delta_{h-1}$}{The adjoint surfaces of order $n-3+(h-2)$ belong to $|(h-1)C|$ (see p.~115).}
\MisItem{64}{116}{en-sic-64}{\Division{italian}$p_a+\pi_{h-3}+\delta_{h-2}+\delta_{h-1}$}{\Division{italian}$p_a+\pi_{h-2}-1+\delta_{h-2}+\delta_{h-1}$}{The index is shifted in the same way, and the $-1$ of the virtual dimension is missing.}
\MisItem{65}{116}{en-sic-65}{\Division{italian}$s=1,2,\ldots$}{\Division{italian}$s=0,1,2,\ldots$}{The sum just before begins with $\delta_0$.}
\MisItem{66}{117}{en-sic-66}{\Division{italian}$\pi-2+n-1$ anzichè $\pi-2+n$}{\Division{italian}$\pi-2+2n-1$ anzichè $\pi-2+2n$}{Two series of dimension $\pi-2+n$ that share one of dimension $\pi-1$ have a sum of dimension at least $\pi-3+2n$.}
\MisItem{67}{118}{en-sic-67}{\Division{italian}sezioni piane $C$ di $f$}{\Division{italian}sezioni piane $C$ di $F$}{The surface is $F$ everywhere.}
\MisItem{68}{119}{en-old:119}{\Division{italian}se zione}{\Division{italian}sezione}{}
\MisItem{69}{119}{en-sic-69}{\Division{italian}sezione di $f$}{\Division{italian}sezione di $F$}{As on p.~118.}
\MisItem{70}{120}{en-sic-70}{\Division{italian}$n=0$}{\Division{italian}$d=0$}{There is no double curve, so its order $d$ is 0; $n$ is the order of the surface.}
\MisItem{71}{123}{en-sic-71}{\Division{italian}d'un ordine $m$ \ldots{} 8 punti base $s$-pli}{\Division{italian}d'un ordine $4m$ \ldots{} 8 punti base $m$-pli}{$F_{2n}$ cuts the quadric in a curve of order $4n=s\cdot4m$ with points of multiplicity $n=s\cdot m$. Projected from one of the base points, a curve of order $4m$ gives the $C_{3m}$ of the next sentence.}
\MisItem{72}{124}{en-sic-72}{\Division{italian}$\bar{C}=|C-\theta|$}{\Division{italian}$|\bar{C}|=|C-\theta|$}{Linear systems are written between bars, $|\bar{C}|$ too in the next clause.}
\MisItem{73}{124}{en-sic-73}{\Division{italian}$n=\bar{n}-\nu$}{\Division{italian}$n=\bar{n}+\nu$}{$\theta$ is fundamental for $|C|$ and has the degree $-\nu$, so $\bar{n}=(C-\theta)^2=n-\nu$.}
\MisItem{74}{127}{en-old:127}{\Division{italian}addittivo}{\Division{italian}additivo}{}
\MisItem{75}{129}{en-sic-75}{\Division{italian}$|L_1|=|D|$}{\Division{italian}$|L_s|=|D|$}{The large system is $|L_s|=|sL|$, as in §~8.}
\MisItem{76}{130}{en-old:130}{\Division{italian}delle serie completa}{\Division{italian}della serie completa}{}
\MisItem{77}{130}{en-sic-77}{\Division{italian}$\dfrac{s^2}{2}n-s\pi-\dfrac{s}{2}n+s-1$}{\Division{italian}$p_a+\dfrac{s^2}{2}n-s\pi+\dfrac{s}{2}n+s$}{This is $p_a+n_s-\pi_s+1$ with the values of $n_s$ and $\pi_s$ just found.}
\MisItem{78}{133}{en-old:133}{\Division{italian}RiemannRoch}{\Division{italian}Riemann-Roch}{}
\MisItem{79}{133}{en-sic-79}{\Division{italian}genere e grado}{\Division{italian}grado e genere}{$n_1$ is the degree and $\pi_1$ the genus.}
\MisItem{80}{136}{en-sic-80}{\Division{italian}$(CD)$ maggiore di $n-\pi$}{\Division{italian}$(CD)$ maggiore di $\pi-n$}{§~8 adds $D$ to $|C|$ under the condition $(CD)\geq\varrho-\nu$; here $|C|$ is added to $|D|$.}
\MisItem{81}{136}{en-sic-81}{\Division{italian}Math. Annalen, 1892}{\Division{italian}Math. Annalen, 1889}{Segre's paper, the second part of the \emph{Recherches générales}, is in volume 34, of 1889.}
\MisItem{82}{139}{en-sic-82}{\Division{italian}$g_{2\pi-2-n}^{p-i}$}{\Division{italian}$g_{2\pi-2-n}^{p-i-1}$}{The series cut by $|K|$ has the dimension $p-1-i$. The formula $r=p+n-\pi+1-i$ that follows needs this.}
\MisItem{83}{142}{en-old:142}{\Division{italian}della teoria}{\Division{italian}nella teoria}{}
\MisItem{84}{145}{en-old:145}{\Division{italian}non sia abbia}{\Division{italian}non si abbia}{}
\MisItem{85}{146}{en-old:146}{\Division{italian}indipendenti dal sistema residuo}{\Division{italian}indipendenti del sistema residuo}{}
\MisItem{86}{146}{en-sic-86}{\Division{italian}e quindi l'indice di specialità della serie segata}{\Division{italian}e quindi la serie segata}{The subject is the series. Its index of speciality comes later in the sentence.}
\MisItem{87}{148}{en-sic-87}{\Division{italian}quella segata da questo stesso sistema}{\Division{italian}quella di questo stesso sistema}{What is meant is that the series has the same dimension as the system $|C+K|$.}
\MisItem{88}{149}{en-sic-88}{\Division{italian}$m=st+2\varrho-2-r$}{\Division{italian}$m=st+2\varrho-2-\nu$}{$L$ has the degree $\nu$, and it meets $K$ in $2\varrho-2-\nu$ points.}
\MisItem{89}{150}{en-sic-89}{\Division{italian}diminuisce \ldots{} e quindi di $\varrho-1$ la sua dimensione virtuale}{\Division{italian}\ldots{} e quindi aumenta di $\varrho-1$ la sua dimensione virtuale}{The virtual dimension $p_a+n-\pi+1$ changes by $-\nu+(\nu+\varrho-1)=\varrho-1$, so it grows. Only in this way is $\omega=\omega'+\varrho$.}
\MisItem{90}{154}{en-old:154}{\Division{italian}sia $A_1$, un numero}{\Division{italian}sia $A_1$, ha un numero}{The verb is missing.}
\MisItem{91}{155}{en-sic-91}{\Division{italian}della serie $(CL')$}{\Division{italian}della serie $(DL')$}{The canonical series of $D=C+L$ is cut by $C+L'$, so what remains of it after $CD$ is cut by $L'$ on $D$.}
\MisItem{92}{157}{en-old:157}{\Division{italian}del fascio}{\Division{italian}dal fascio}{}
\MisItem{93}{158}{en-old:158}{\Division{italian}Le possibilità}{\Division{italian}La possibilità}{}
\MisItem{94}{159}{en-old:159}{\Division{italian}i sistema}{\Division{italian}il sistema}{}
\MisItem{95}{159}{en-sic-95}{\Division{italian}$P_i=p+\frac{i(i-1)}{2}p^{(1)}$}{\Division{italian}$P_i=p+\frac{i(i-1)}{2}(p^{(1)}-1)+1$}{So on p.~223. For $i=2$ both forms give $p+p^{(1)}$; for $i=3$ the printed one is too large by 2 (on p.~305 $p=1$, $p^{(1)}=2$ and $P_3=5$).}
\MisItem{96}{160}{en-sic-96}{\Division{italian}con $n$ e $k$}{\Division{italian}con $n$ e $\pi$}{The formulas that follow have $\pi$ for the genus.}
\MisItem{97}{160}{en-old:160}{\Division{italian}addittivo}{\Division{italian}additivo}{}
\MisItem{98}{160}{en-sic-98}{\Division{italian}$n<\pi-1$}{\Division{italian}$n\leq\pi-1$}{From $p+n-\pi+1\leq1$ and $p\geq1$ only this follows. The argument is not affected.}
\MisItem{99}{164}{en-sic-99}{\Division{italian}$\delta_1\delta_2$ e $\delta$}{\Division{italian}$\delta_1,\delta_2$ e $\delta$}{Three numbers are listed.}
\MisItem{100}{165}{en-sic-100}{\Division{italian}$m_1+m_2+4$}{\Division{italian}$m_1+m_2-4$}{The order of the adjoint surfaces is $m_1+m_2-4$ everywhere else in this calculation.}
\MisUnit{Chapter V}
\MisItem{101}{169}{en-sic-101}{\Division{italian}segata dalle $C_2$}{\Division{italian}segata dalle $C_1$}{The curve with the $r$-fold point belongs to $|C_1|$ and meets each branch in $r$ points there.}
\MisItem{102}{170}{en-old:170}{\Division{italian}serie segata}{\Division{italian}serie segate}{}
\MisItem{103}{170}{en-sic-103}{\Division{italian}$(C_2L)$}{\Division{italian}$(C_2L_1)$}{$m_2=2s+2\pi_2-2-\sigma$ counts the points in which $C_2$ meets the residual curve $L_1$.}
\MisItem{104}{172}{en-old:172}{\Division{italian}dato dalla}{\Division{italian}data dalla}{}
\MisItem{105}{173}{en-sic-105}{\Division{italian}$(\pi-2)(2n+2\varrho-2)$}{\Division{italian}$(2\pi-2)(2n+2\varrho-2)$}{A curve $C$ that counts twice stands for $2\pi-2$ curves with a node, as the sentence before says.}
\MisItem{106}{173}{en-sic-106}{\Division{italian}\textsc{P. Bonnesen}}{\Division{italian}\textsc{T. Bonnesen}}{The text of the same page has T. Bonnesen. (In the title of the journal, \emph{Royal} should be \emph{Royale}.)}
\MisItem{107}{174}{en-old:174}{\Division{italian}segato su $F$ delle polari}{\Division{italian}segato su $F$ dalle polari}{}
\MisItem{108}{175}{en-sic-108}{\Division{italian}della formula (2)}{\Division{italian}dalla formula (3)}{The expression for $d$ is formula (3) on p.~174.}
\MisItem{109}{175}{en-sic-109}{\Division{italian}$2n^2-7n+15+2\pi(n-7)$}{\Division{italian}$2n^2-7n+15+2\pi(n-7)-p^{(1)}$}{With $C^2=n$, $CK=2\pi-2-n$ and $K^2=p^{(1)}-1$ the product has the term $-p^{(1)}$, which (6) has too.}
\MisItem{110}{175}{en-sic-110}{\Division{italian}$2n^2+n+14+2\pi(n-7)-p^{(1)}$}{\Division{italian}$2n^2-7n+15-\tau+2\pi(n-7)-p^{(1)}$}{From $(C_jD)=\alpha+\tau$ and the value of $(C_jD)$ just found. The values of $t$ and $\tau$ on p.~176 satisfy the equation only in this form.}
\MisItem{111}{176}{en-sic-111}{\Division{italian}di un fascio $|C|$}{\Division{italian}di un sistema $|C|$}{The characters are those of the $\infty^3$ system $|C|$ chosen in §~4, not of a pencil.}
\MisItem{112}{176}{en-sic-112}{\Division{italian}$\delta$, $I$, $\varrho$, \ldots{}}{\Division{italian}$\delta$, $I$, $d$, $\varrho$, \ldots{}}{Seven characters are announced and six are printed. The missing one is $d$.}
\MisItem{113}{176}{en-sic-113}{\Division{italian}le (1) e (2)}{\Division{italian}le (1) e (3)}{$I$ is given by (1), and $d$ by (3).}
\MisItem{114}{182}{en-sic-114}{\Division{italian}$3(n+6\pi-k)$}{\Division{italian}$3(n+6\pi)-k$}{By the fourth of the formulas A) the invariant is $3(n+6\pi)-k=12p_a-3p^{(1)}+33$.}
\MisItem{115}{182}{en-sic-115}{\Division{italian}\textsc{G. H. Zeuthen}}{\Division{italian}\textsc{H. G. Zeuthen}}{As on pp.~167 and 180.}
\MisItem{116}{184}{en-sic-116}{\Division{italian}Cap.~III, §~7}{\Division{italian}Cap.~III, §~8}{Double planes are treated in §~8.}
\MisItem{117}{185}{en-sic-117}{\Division{italian}diramazione $D$ \ldots{} la $D$}{\Division{italian}diramazione $d$ \ldots{} la $d$}{Here $d$ is the branch curve on $f$, and $D$ the curve of the coincidences on $F$.}
\MisItem{118}{187}{en-sic-118}{\Division{italian}$+4\chi-3$}{\Division{italian}$+4\chi-3\nu$}{$s=2(\varrho+\varepsilon+\chi)-2-\nu$ brings $-3\nu$ into the formula for $24(P_a+1)$. On p.~188 its place is taken by $-3N^2$.}
\MisItem{119}{187}{en-old:187}{\Division{italian}i valore}{\Division{italian}il valore}{}
\MisItem{120}{190}{en-old:190}{\Division{italian}punti di concidenza}{\Division{italian}punti di coincidenza}{}
\MisItem{121}{190}{en-old:190}{\Division{italian}hyperellitpiques}{\Division{italian}hyperelliptiques}{}
\MisItem{122}{191}{en-sic-122}{\Division{italian}§~II, 8}{\Division{italian}Cap.~II, §~8}{As at the top of the same page.}
\MisItem{123}{194}{en-sic-123}{\Division{italian}$\pi=\dfrac{m}{2}-n+1$}{\Division{italian}$\pi=m-n+1$}{A line covered $n$ times, with $2m$ simple branch points, has the genus $m-n+1$.}
\MisItem{124}{199}{en-old:199}{\Division{italian}passessing}{\Division{italian}possessing}{}
\MisItem{125}{199}{en-sic-125}{\Division{italian}Proc. Mat. Accad.}{\Division{italian}Proc. Nat. Acad.}{Proceedings of the National Academy of Sciences.}
\MisItem{126}{199}{en-old:199}{\Division{italian}cu sui $F$}{\Division{italian}su cui $F$}{}
\MisItem{127}{205}{en-sic-127}{\Division{italian}$-\Sigma i^2$ (three times)}{\Division{italian}$-\Sigma i$}{A base point of order $i$ takes $i$ from the number $2\pi-2-n$, because the exceptional curve that comes from it belongs to the canonical curves and meets $L$ in $i$ points. The argument is not affected.}
\MisItem{128}{206}{en-old:206}{\Division{italian}Toveremo}{\Division{italian}Troveremo}{}
\MisItem{129}{208}{en-sic-129}{\Division{italian}$m=n-2d-3k$}{\Division{italian}$m=n^2-2d-3k$}{Two plane curves of order $n$ meet in $n^2$ points.}
\MisItem{130}{208}{en-sic-130}{\Division{italian}$\geq r+\omega=m-\pi+\omega$}{\Division{italian}$\geq r+\omega-1=m-\pi+\omega$}{A system of dimension $r+\omega$ cuts a series of dimension $r+\omega-1$ on one of its curves, and $r=m-\pi+1$.}
\MisItem{131}{212}{en-old:212}{\Division{italian}sulla su $K_j$ dalle curva}{\Division{italian}sulla $K_j$ dalle curve}{}
\MisItem{132}{212}{en-old:212}{\Division{italian}con curva una $L$}{\Division{italian}con una curva $L$}{}
\MisItem{133}{214}{en-sic-133}{\Division{italian}per $\omega=0$}{\Division{italian}per $\omega'=0$}{The formula is written with $\omega'$.}
\MisUnit{Chapter VI}
\MisItem{134}{218}{en-sic-134}{\Division{italian}$(K\cdot K_j)$}{\Division{italian}$(K\cdot K_i)$}{The derivative is taken with respect to $s_i$.}
\MisItem{135}{218}{en-old:218}{\Division{italian}sussite}{\Division{italian}sussiste}{}
\MisItem{136}{222}{en-old:222}{\Division{italian}curve canonica}{\Division{italian}curva canonica}{}
\MisItem{137}{222}{en-sic-137}{\Division{italian}$-d=n-(2\pi-2)$}{\Division{italian}$-d=(2\pi-2)-n$}{The canonical curves meet $C$ in $2\pi-2-n$ points, a negative number here. The order $2\pi-2-d$ in the next sentence needs this sign too.}
\MisItem{138}{223}{en-sic-138}{\Division{italian}$|C'''|=|C''|$}{\Division{italian}$|C'''|=|C'|$}{Twice a canonical curve is zero here, so the third adjoint coincides with the first.}
\MisItem{139}{226}{en-old:226}{\Division{italian}un'altro}{\Division{italian}un altro}{}
\MisItem{140}{228}{en-sic-140}{\Division{italian}una parte $(n-1)$-ma}{\Division{italian}una parte $n$-ma}{The canonical curve is the elliptic component taken $n-1$ times, and $L$ together with $n-2$ times this component is bicanonical.}
\MisItem{141}{230}{en-old:230}{\Division{italian}definite}{\Division{italian}definita}{It refers to the involution.}
\MisItem{142}{230}{en-sic-142}{\Division{italian}curva tricanonica $D_3$}{\Division{italian}curva tricanonica $D_9$}{The tricanonical curve is the branch curve $D_9$, as the same paragraph says.}
\MisItem{143}{233}{en-old:233}{\Division{italian}dedurebbe}{\Division{italian}dedurrebbe}{}
\MisUnit{Chapter VII}
\MisItem{144}{243}{en-sic-144}{\Division{italian}$C_1$ e $C'_2$}{\Division{italian}$C'_1$ e $C'_2$}{The curves $C'_1+|2C_2|$ belong to $|K|$, so both base points lie on $C'_1$.}
\MisItem{145}{244}{en-sic-145}{\Division{italian}con 4 punti doppi}{\Division{italian}con 5 punti doppi}{They are $O$, the two tacnodes and the double points infinitely near to these. So $\frac{6\cdot9}{2}-5\cdot3=12$, and p.~245 names all five.}
\MisItem{146}{245}{en-sic-146}{\Division{italian}$q=QO$ e tangenti a $K_3$ in $A_1$, $A_2$, $A_3$, $A_4$}{\Division{italian}$q=QO$}{Repeated from the lines before. With $K_3$ the curve $D_6$ varies in the whole system of the sextics that have the two tacnodes and the double point.}
\MisItem{147}{247}{en-old:247}{\Division{italian}connesssa}{\Division{italian}connessa}{}
\MisItem{148}{248}{en-old:248}{\Division{italian}sisema}{\Division{italian}sistema}{}
\MisItem{149}{250}{en-sic-149}{\Division{italian}6 condizioni}{\Division{italian}7 condizioni}{One condition for a double point, and six more to make it triple. The 6 further on is right, because there the surface already has a double point.}
\MisItem{150}{251}{en-old:251}{\Division{italian}siano valsi}{\Division{italian}siamo valsi}{}
\MisItem{151}{252}{en-sic-151}{\Division{italian}le $C_m$ hanno il genere $\pi$}{\Division{italian}le $C_n$ hanno il genere $\pi$}{The equations that follow are formed with the characters of $C_n$.}
\MisItem{152}{256}{en-old:256}{\Division{italian}auf der Flaechen}{\Division{italian}auf den Flaechen}{}
\MisItem{153}{257}{en-old:257}{\Division{italian}algebraics Varieties}{\Division{italian}algebraic Varieties}{}
\MisItem{154}{258}{en-sic-154}{\Division{italian}per $p>1$}{\Division{italian}per $p\geq1$}{In Chapter VI, §~2, $P\geq2$ is found for $p=1$ too, and the case $p=0$ follows here.}
\MisItem{155}{259}{en-sic-155}{\Division{italian}di $2d>d>1$}{\Division{italian}di $d>1$}{The degree increases by $2d$ and the genus by $d$, so the dimension increases by $d$.}
\MisItem{156}{260}{en-sic-156}{\Division{italian}Sulla retta $OP$ \ldots{} cioè $P$, $O$}{\Division{italian}Sulla retta $OB$ \ldots{} cioè $B$, $O$}{In type II, to which the note belongs, the fourfold point is $B$ and the exceptional line is $OB$.}
\MisItem{157}{262}{en-sic-157}{\Division{italian}$P=2(p-1)+s-1$}{\Division{italian}$P=2(p-1)+s+1$}{So on the next page, and as $M=10p+s+8=8p+P+9$ asks.}
\MisItem{158}{263}{en-sic-158}{\Division{italian}$P=2(p-1)$}{\Division{italian}$P=2(p-1)+1$}{This is the case $s=0$ of $P=2(p-1)+s+1$.}
\MisItem{159}{263}{en-sic-159}{\Division{italian}$p-1=n-3$}{\Division{italian}$p-1=n-3-s$}{For type III the same page has $p=n-2-s$.}
\MisItem{160}{263}{en-sic-160}{\Division{italian}$2s-3$}{\Division{italian}$2(s-3)$}{$s+1$ points of the plane have $2(s+1)-8$ projective invariants, and the sum that follows has $2(s-3)$.}
\MisItem{161}{265}{en-sic-161}{\Division{italian}$A'+G_{d-1}$ \ldots{} omologa ad $A$}{\Division{italian}$A+G_{d-1}$ \ldots{} omologa ad $A'$}{$A$ is the point of $C$, and $A'$ the point of $c$ that stands for the series.}
\MisUnit{Chapter VIII}
\MisItem{162}{270}{en-sic-162}{\Division{italian}$\infty^3$ cubiche \ldots{} $p=5$}{\Division{italian}$\infty^5$ cubiche \ldots{} $p=6$}{A double point at $O$ and a passage through $O_1$ impose four conditions on the $\infty^9$ cubics.}
\MisItem{163}{274}{en-sic-163}{\Division{italian}$C_7$ $(O^5O_1^2)$}{\Division{italian}$C'_7$ $(O^5O_1^2)$}{In this paragraph the images in the plane have a stroke, and the curves of $\Phi_2$ have none.}
\MisItem{164}{275}{en-old:275}{\Division{italian}fuori di esso}{\Division{italian}fuori di essa}{It refers to the double curve.}
\MisItem{165}{275}{en-old:275}{\Division{italian}ccaratterizzare}{\Division{italian}caratterizzare}{}
\MisItem{166}{277}{en-old:277}{\Division{italian}dal sistema}{\Division{italian}del sistema}{}
\MisItem{167}{277}{en-sic-167}{\Division{italian}il piano $\alpha$ tocca $F_6$}{\Division{italian}il piano $\gamma$ tocca $F_6$}{The plane $\gamma$ of the conic $C$ meets $F_6$ in $2C+2a$, as p.~280 says.}
\MisItem{168}{277}{en-sic-168}{\Division{italian}dal piano fisso $\alpha$}{\Division{italian}dal piano fisso $\gamma$}{The adjoint quadrics contain $C$ and $O$, which both lie in $\gamma$; so it is $\gamma$ that splits off.}
\MisItem{169}{278}{en-old:278}{\Division{italian}costituicsano}{\Division{italian}costituiscano}{}
\MisItem{170}{280}{en-sic-170}{\Division{italian}$AA_1D$}{\Division{italian}$AA_1B$}{The exceptional line goes through $A$, $A_1$ and $B$; $D$ does not lie on it.}
\MisItem{171}{281}{en-sic-171}{\Division{italian}le $F_9$}{\Division{italian}le $F_8$}{The canonical surface is $F_8$. It cuts the cubic $\Phi_3$ in $2C_{12}$, a curve of order $24=3\cdot8$.}
\MisItem{172}{284}{en-sic-172}{\Division{italian}$M=48-2n$ \ldots{} $n=24$ \ldots{} $p^{(1)}=25$}{\Division{italian}$M=50-2n$ \ldots{} $n=25$ \ldots{} $p^{(1)}=26$}{So on p.~283, from $M=10p-2p^{(1)}+12$ with $p=4$ and $p^{(1)}=n+1$. The two limits follow from it.}
\MisItem{173}{285}{en-sic-173}{\Division{italian}$\infty^4$ superficie $F'_8$}{\Division{italian}$\infty^{14}$ superficie $F'_8$}{These surfaces answer to the quadrics of $S_4$, as the text says a few lines further on, and the quadrics are $\infty^{14}$. Only so does one find the 44 moduli.}
\MisItem{174}{285}{en-sic-174}{\Division{italian}$F_8$}{\Division{italian}$F'_8$}{These surfaces lie in $S_3$, where the text writes $F'_8$. The letter $F_8$ stands for the normal surface of $S_4$.}
\MisItem{175}{286}{en-old:286}{\Division{italian}varietà cubiche $S_4$}{\Division{italian}varietà cubiche di $S_4$}{}
\MisItem{176}{287}{en-sic-176}{\Division{italian}$\infty^2$ quadriche spezzate}{\Division{italian}$\infty^3$ quadriche spezzate}{The second plane is arbitrary, and the planes of space are $\infty^3$.}
\MisItem{177}{287}{en-old:287}{\Division{italian}delle superficie}{\Division{italian}dalle superficie}{}
\MisItem{178}{288}{en-sic-178}{\Division{italian}$F'_8$}{\Division{italian}$F'_9$}{The surfaces are the projections of $F_9$; the lines that follow have $F'_9$.}
\MisItem{179}{288}{en-sic-179}{\Division{italian}$\infty^{28+x+5}F'_8$}{\Division{italian}$\infty^{28+x+5}F'_9$}{The same surfaces $F'_9$ as in the lines before and after.}
\MisItem{180}{290}{en-sic-180}{\Division{italian}contenuto in $F$}{\Division{italian}contenuto in $|F|$}{What contains it is the system $|F|$.}
\MisItem{181}{293}{en-old:293}{\Division{italian}nelle nota}{\Division{italian}nella nota}{}
\MisItem{182}{293}{en-sic-182}{\Division{italian}$|(3F)'|=F$}{\Division{italian}$|(3F)'|=|F|$}{An equality of complete systems, as $|(2F)'|=|F|$ just before.}
\MisItem{183}{293}{en-sic-183}{\Division{italian}$n=p-1$}{\Division{italian}$n=p-2$}{The $V_3^n$ of $S_{n+1}$ lies here in $S_{p-1}$.}
\MisItem{184}{295}{en-sic-184}{\Division{italian}$p^{(1)}-1\leq2p-4$}{\Division{italian}$p^{(1)}-1\geq2p-4$}{This is Clifford's $n\geq2r$ with $n=p^{(1)}-1$ and $r=p-2$.}
\MisItem{185}{295}{en-sic-185}{\Division{italian}$p^{(1)}\geq2p+1$}{\Division{italian}$p^{(1)}\geq2p-1$}{The bound just found, $(p-1)(\pi-1)+1$ with $\pi\geq3$, is $2p-1$.}
\MisItem{186}{295}{en-sic-186}{\Division{italian}$2p-3+s$}{\Division{italian}$2p-3+r$}{The number of the base points is $r$.}
\MisItem{187}{296}{en-sic-187}{\Division{italian}nello $S_{p-2}$}{\Division{italian}nello $S_{p-1}$}{A canonical system of dimension $p-1$ has its image in $S_{p-1}$.}
\MisItem{188}{296}{en-sic-188}{\Division{italian}$p=7$}{\Division{italian}$p=6$}{The canonical curves are the images of all the $\infty^5$ conics, and $p^{(1)}=2p-3=9$.}
\MisItem{189}{296}{en-sic-189}{\Division{italian}$p^{(1)}=4n-2$}{\Division{italian}$p^{(1)}=4n-1$}{$p^{(1)}=2p-3$ with $p=2n+1$; $4n-2$ is the degree of the canonical system.}
\MisItem{190}{296}{en-sic-190}{\Division{italian}$p^{(1)}=4n-8$}{\Division{italian}$p^{(1)}=4n-7$}{$p^{(1)}=2p-3$ with $p=2n-2$; $4n-8$ is the degree of the canonical system.}
\MisItem{191}{296}{en-sic-191}{\Division{italian}$p^{(1)}=4n-4$}{\Division{italian}$p^{(1)}=4n-3$}{$p^{(1)}=2p-3$ with $p=2n$; $4n-4$ is the degree of the canonical system.}
\MisItem{192}{297}{en-old:297}{\Division{italian}la serie $g_n^r$}{\Division{italian}le serie $g_n^r$}{}
\MisItem{193}{297}{en-old:297}{\Division{italian}appartenenere}{\Division{italian}appartenere}{}
\MisItem{194}{299}{en-sic-194}{\Division{italian}retta $(p-4)$-pla}{\Division{italian}retta $(2p-7)$-pla}{The planes through $r$ cut $F_{2p-3}$ in quartics besides $r$, and $2p-3-4=2p-7$. The line is $(p-4)$-fold for the surfaces $\Phi_{p-3}$.}
\MisItem{195}{299}{en-sic-195}{\Division{italian}dello $S_{p-7}$}{\Division{italian}dello $S_{p-1}$}{$F$ is a canonical surface of $S_{p-1}$, as the page before says.}
\MisItem{196}{301}{en-sic-196}{\Division{italian}$p^{(1)}=11$}{\Division{italian}$p^{(1)}=9$}{They are the characters of Segre's sextic.}
\MisItem{197}{303}{en-sic-197}{\Division{italian}$z^3+3p_8+q_{12}=0$}{\Division{italian}$z^3+3p_8z+q_{12}=0$}{The two equations beside it have the factor $z$.}
\MisItem{198}{305}{en-sic-198}{\Division{italian}$p=1$}{\Division{italian}$p=2$}{The double quadric cone with the branch curve $C_{10}$ belongs to $p=2$ (§~14).}
\MisItem{199}{307}{en-old:307}{\Division{italian}addittivo}{\Division{italian}additivo}{}
\MisItem{200}{308}{en-sic-200}{\Division{italian}$\infty^4$ superficie biaggiunte}{\Division{italian}$\infty^5$ superficie biaggiunte}{They cut out on $F_9$ the bicanonical curves, which are $\infty^1$. Those that contain $F_9$ consist of it and a plane and are $\infty^3$. Together this makes $3+1+1=5$.}
\MisItem{201}{308}{en-sic-201}{\Division{italian}della superficie $F_6$}{\Division{italian}della superficie $F_9$}{The tricanonical surface of §~16 is $F_9$.}
\MisItem{202}{309}{en-sic-202}{\Division{italian}$(K_2-|\theta|)'$}{\Division{italian}$|(K_2-\theta)'|$}{The system meant is the adjoint of the curve $K_2-\theta$, named just before.}
\MisItem{203}{310}{en-sic-203}{\Division{italian}il genere delle $C$}{\Division{italian}il genere delle $C'$}{$7=4+p^{(1)}+3-1$ is the genus of the adjoint curves $C'$. The curves $C$ have the genus 4.}
\MisItem{204}{311}{en-sic-204}{\Division{italian}triple bicanoniche}{\Division{italian}triple tricanoniche}{The remark is about a cubic, counted three times, as a tricanonical model.}
\MisItem{205}{312}{en-old:312}{\Division{italian}in generele}{\Division{italian}in generale}{}
\MisItem{206}{313}{en-sic-206}{\Division{italian}della conica $C'$}{\Division{italian}della conica $C'_2$}{The conic is called $C'_2$ a few lines before.}
\MisItem{207}{318}{en-old:318}{\Division{italian}la la quartica}{\Division{italian}la quartica}{}
\MisItem{208}{318}{en-sic-208}{\Division{italian}di genere 2}{\Division{italian}di genere 1}{The quartic has the genus 1 just above and on the next page.}
\MisItem{209}{318}{en-sic-209}{\Division{italian}al posto di una superficie}{\Division{italian}al suo posto una superficie}{The surface described here is the one that is put in place of the other.}
\MisItem{210}{320}{en-sic-210}{\Division{italian}per la serie $g_{14}^{11}$}{\Division{italian}per la serie $g_{14}^{3}$}{The sextics of one system are only $\infty^3$. The complete series of order $14$ has the dimension $11$.}
\MisItem{211}{320}{en-sic-211}{\Division{italian}$C_{12}$ d'ordine 12}{\Division{italian}$C_8$ d'ordine 8}{The bicanonical curves have the genus $7$, and they cover plane sections of genus $2$ twice: $12=2\cdot2+8$.}
\MisItem{212}{321}{en-sic-212}{\Division{italian}una $g_8^2$}{\Division{italian}una $g_8^1$}{The characteristic series of a net has the dimension 1.}
\MisItem{213}{321}{en-old:321}{\Division{italian}ciò orta}{\Division{italian}ciò porta}{}
\MisItem{214}{322}{en-sic-214}{\Division{italian}$C_{12}$ d'ordine 12}{\Division{italian}$C_{10}$ d'ordine 10}{Type III is the double plane of pp.~314 and 315, with a branch curve of order 10.}
\MisUnit{Chapter IX}
\MisItem{215}{328}{en-sic-215}{\Division{italian}§~2}{\Division{italian}§~1}{The theorem is stated at the end of §~1 (p.~326).}
\MisItem{216}{330}{en-sic-216}{\Division{italian}$q\geq-p$}{\Division{italian}$q\geq p$}{The sentence before has $\infty^p$ inequivalent curves, and the next line has $p_g-p_a=p$.}
\MisItem{217}{332}{en-old:332}{\Division{italian}fade}{\Division{italian}falde}{}
\MisItem{218}{333}{en-old:333}{\Division{italian}e dir vero}{\Division{italian}a dir vero}{}
\MisItem{219}{333}{en-old:333}{\Division{italian}un questione}{\Division{italian}una questione}{}
\MisItem{220}{333}{en-old:333}{\Division{italian}trasfornazione}{\Division{italian}trasformazione}{}
\MisItem{221}{335}{en-sic-221}{\Division{italian}$r=p+n-\pi+1$}{\Division{italian}$r=p_a+n-\pi+1$}{As in $r'=p_a+\nu-\varrho+1$ beside it.}
\MisItem{222}{336}{en-sic-222}{\Division{italian}$G=S+LC$}{\Division{italian}$G_1=S+LC_1$}{This is the second of the two groups, as the end of the sentence shows.}
\MisItem{223}{337}{en-sic-223}{\Division{italian}$m$ punti base}{\Division{italian}$m$ punti doppi}{The fundamental lemma speaks of $m$ double points; the $m$ base points are there for every $\lambda$.}
\MisItem{224}{338}{en-sic-224}{\Division{italian}successiva a $C$ e $C_1$}{\Division{italian}successiva a $C_0$ e $C_1$}{The curves are $C_0$, $C_1$, $C_2$; $C$ is the variable curve.}
\MisItem{225}{339}{en-sic-225}{\Division{italian}Palermo, 1895}{\Division{italian}Palermo, 1896}{The note is in volume X, of 1896, the year that the text gives too.}
\MisItem{226}{341}{en-old:341}{\Division{italian}in mamiera esplicita}{\Division{italian}in maniera esplicita}{}
\MisItem{227}{343}{en-sic-227}{\Division{italian}pag. 3 (27)}{\Division{italian}(3) 27}{Third series, volume 27, of 1910, pp.~55--108.}
\MisItem{228}{349}{en-sic-228}{\Division{italian}$G_6^3$}{\Division{italian}$g_6^3$}{The series is called $g_6^3$ at the end of the sentence.}
\MisItem{229}{350}{en-sic-229}{\Division{italian}serie $G$}{\Division{italian}serie $g$}{The characteristic series is called $g$.}
\MisItem{230}{354}{en-sic-230}{\Division{italian}(§~4)}{\Division{italian}(§~5)}{Here $p_g>0$, and that case of the theorem is in §~5.}
\MisItem{231}{355}{en-sic-231}{\Division{italian}serie canonica di $|K|$}{\Division{italian}serie caratteristica di $|K|$}{The deficiency in question is that of the characteristic series, as at the end of the paragraph.}
\MisItem{232}{356}{en-sic-232}{\Division{italian}complesso lineare speciale}{\Division{italian}complesso lineare non speciale}{The chords of a special complex meet a line. They join the pairs of the $g_6^1$ cut by the planes through this line, which is a limit of non-special ones. The argument is about the other complexes.}
\MisItem{233}{362}{en-sic-233}{\Division{italian}della $J_q$}{\Division{italian}della $J_2$}{It is the case $q=2$ that has been proved here.}
\MisItem{234}{362}{en-sic-234}{\Division{italian}alla $M_{q-1}$}{\Division{italian}alla $K_{q-1}$}{The image of the $g^{q-1}_{2p-2}$ was called $K_{q-1}$ in the same paragraph.}
\MisItem{235}{363}{en-sic-235}{\Division{italian}sulla $M_{q-2}$}{\Division{italian}sulla $M_{q-1}$}{The varieties are cut on $M_{q-1}$, as the paragraph before says.}
\MisItem{236}{366}{en-sic-236}{\Division{italian}di genere $p_a=0$}{\Division{italian}di genere $p_g=0$}{The converse is about surfaces of geometric genus zero. With $p_a=0$ the conclusion $p_a=-p$ would contradict the assumption.}
\MisItem{237}{368}{en-sic-237}{\Division{italian}${}^{(1)}$}{\Division{italian}${}^{(3)}$}{The note on Humbert is the third on the page.}
\MisItem{238}{368}{en-old:368}{\Division{italian}Journal del Math.}{\Division{italian}Journal de Math.}{}
\MisUnit{Chapter X}
\MisItem{239}{373}{en-sic-239}{\Division{italian}$|K|$}{\Division{italian}$(K)$}{The curves $K$ form an irrational pencil, not a linear system.}
\MisItem{240}{377}{en-old:377}{\Division{italian}Hainart}{\Division{italian}Hainaut}{}
\MisItem{241}{377}{en-sic-241}{\Division{italian}$(t+1)(2\varrho-2)$}{\Division{italian}$(t-1)(2\varrho-2)$}{The general formula has the factor $t_i-1$. The value is 0 with either sign.}
\MisItem{242}{378}{en-sic-242}{\Division{italian}$\frac{r(r-1)}{2}i-r+1$ \ldots{} $+1$}{\Division{italian}$\frac{r(r-1)}{2}i+r$ \ldots{}}{This is what $r\geq p_a+n-\pi+1$ gives with $n=r^2i$ and $\pi=r\varrho+\frac{r(r-1)}{2}i-r+1$.}
\MisItem{243}{378}{en-sic-243}{\Division{italian}$|rC|$}{\Division{italian}$|r\bar{C}|$}{The same system has the bar two lines above.}
\MisItem{244}{378}{en-old:378}{\Division{italian}è quindi}{\Division{italian}e quindi}{}
\MisItem{245}{381}{en-sic-245}{\Division{italian}di dimensione $(2i-1)\pi-2i$}{\Division{italian}di dimensione $(2i-1)\pi-2i+1$}{$(2i-1)\pi-2i$ is the dimension of the linear systems that make up $\{K^i\}$, and there are $\infty^1$ of them. For $i=2$, p.~382 has $3\pi-3$.}
\MisItem{246}{382}{en-old:382}{\Division{italian}memmeno}{\Division{italian}nemmeno}{}
\MisItem{247}{382}{en-sic-247}{\Division{italian}le ipotesi II e 1}{\Division{italian}le ipotesi II e I}{The hypotheses are called I and II.}
\MisItem{248}{382}{en-sic-248}{\Division{italian}curva ellittica $D$}{\Division{italian}curva ellittica $D^*$}{The curve on $F^*$ is called $D^*$ from §~7 on; $D$ is the curve on $F$.}
\MisItem{249}{383}{en-old:383}{\Division{italian}delle serie}{\Division{italian}della serie}{}
\MisItem{250}{383}{en-sic-250}{\Division{italian}$|sK+s(K_1+\ldots)|$}{\Division{italian}$|sK^\pi+s(K_1+\ldots)|$}{The curves are compared with the $\pi$-th adjoint, as in the next sentence and on p.~392.}
\MisItem{251}{383}{en-sic-251}{\Division{italian}para-$s$-canoniche}{\Division{italian}para-$s\pi$-canoniche}{$C$ is para-$\pi$-canonical, so $sC$ is para-$s\pi$-canonical (p.~392).}
\MisItem{252}{384}{en-sic-252}{\Division{italian}le curve ellittiche $K^*$}{\Division{italian}le curve $K^*$}{The curves $K^*$ correspond to the curves $K$ and have, like them, the genus $\pi>1$. It is their pencil that is elliptic.}
\MisItem{253}{386}{en-sic-253}{\Division{italian}$-2(K+K_1+\ldots+K_r)$}{\Division{italian}$-2(K_1+\ldots+K_r)$}{What is taken away is the double of $K_1+\ldots+K_r$, as the next formula shows.}
\MisItem{254}{387}{en-sic-254}{\Division{italian}semibicanonica}{\Division{italian}semiquadricanonica}{The series $\bar{g}+g$ has the order $4\pi-4$, and on pp.~381 and 385 it is called semiquadricanonica.}
\MisItem{255}{387}{en-sic-255}{\Division{italian}corrispondente $\bar g$}{\Division{italian}corrispondente $\bar{\bar g}$}{The curve $M$ is to cut out groups of the series $\bar{\bar g}=i\bar g$ just introduced.}
\MisItem{256}{388}{en-sic-256}{\Division{italian}$K_{\pi-2}$}{\Division{italian}$K_{2\pi-2}$}{It is $K_{2\pi-2}$ earlier in the paragraph.}
\MisItem{257}{388}{en-sic-257}{\Division{italian}inviluppo $a_u^2=0$}{\Division{italian}inviluppo $\alpha_u^2=0$}{The invariant that follows, $a_\alpha^2$, is formed with $a$ and $\alpha$.}
\MisItem{258}{389}{en-sic-258}{\Division{italian}$K_{\pi-2}$}{\Division{italian}$K_{2\pi-2}$}{The image of a $g^{\pi-2}_{2\pi-2}$ has the order $2\pi-2$.}
\MisItem{259}{389}{en-sic-259}{\Division{italian}le nostre serie $g$}{\Division{italian}le nostre serie $\bar{g}$}{The variety consists of the series $\bar{g}$. There is only one canonical series $g$.}
\MisItem{260}{390}{en-sic-260}{\Division{italian}$K_{\pi-2}$ in $S_\pi$}{\Division{italian}$K_{2\pi-2}$ in $S_{\pi-2}$}{It is the image of a $\bar{g}=g^{\pi-2}_{2\pi-2}$, as on pp.~385 and 389.}
\MisItem{261}{390}{en-old:390}{\Division{italian}sivuole}{\Division{italian}si vuole}{}
\MisItem{262}{391}{en-old:391}{\Division{italian}precdente}{\Division{italian}precedente}{}
\MisItem{263}{392}{en-sic-263}{\Division{italian}l'ipotesi II}{\Division{italian}l'ipotesi I}{The paragraph supposes that hypothesis I fails, and goes over to $F^*$, where it holds (p.~384).}
\MisItem{264}{395}{en-sic-264}{\Division{italian}$n=6$}{\Division{italian}$m=6$}{The order of the curve is $m$; $n$ counts the projectivities.}
\MisItem{265}{396}{en-sic-265}{\Division{italian}un cammino chiuso $\nu$}{\Division{italian}un cammino chiuso $\gamma$}{Further down the same path is called $\gamma$.}
\MisItem{266}{397}{en-sic-266}{\Division{italian}t. XXX}{\Division{italian}t. LXXX}{The volume of 1920--21 is the eightieth.}
\MisItem{267}{397}{en-sic-267}{\Division{italian}$p_a=3$, $p_g=4$}{\Division{italian}$p_a=2$, $p_g=3$}{A branch curve made up of four cubics and six generators gives $p_g=3$, and the irregularity is 1.}
\MisItem{268}{397}{en-old:397}{\Division{italian}un contratto tripunto}{\Division{italian}un contatto tripunto}{}
\MisItem{269}{399}{en-old:399}{\Division{italian}differentielles}{\Division{italian}différentielles}{}
\MisItem{270}{400}{en-sic-270}{\Division{italian}su una $K$}{\Division{italian}su una $C$}{The group moves the points along its trajectories $C$; the curves $K$ are only constructed here.}
\MisItem{271}{400}{en-sic-271}{\Division{italian}$13-12p_a-p^{(1)}$}{\Division{italian}$13+12p_a-p^{(1)}$}{As on p.~395. Only in this way does $p_a\geq-1$ follow.}
\MisItem{272}{405}{en-sic-272}{\Division{italian}$(z-a)^{r_1}$}{\Division{italian}$(z-a_1)^{r_1}$}{It is the first of the values $a_i$.}
\MisItem{273}{405}{en-sic-273}{\Division{italian}$2n-2\pi-2$}{\Division{italian}$2n+2\pi-2$}{As on p.~404.}
\MisItem{274}{406}{en-sic-274}{\Division{italian}$k_s<s-1$}{\Division{italian}$k_s\leq s-1$}{$k_s=s-1-h_s$ with $0\leq h_s\leq s-1$.}
\MisItem{275}{408}{en-sic-275}{\Division{italian}$\Sigma n(s-1)$}{\Division{italian}$\Sigma\frac{n}{s}(s-1)$}{Over a branch value lie $\frac{n}{s}$ points where $s$ sheets meet (pp.~404 and 410).}
\MisItem{276}{408}{en-sic-276}{\Division{italian}$\geq1$}{\Division{italian}$\geq2$}{The equation before, divided by $n$, gives 2, because $\pi\geq1$. The bound 1 is true, but too weak for the next step.}
\MisItem{277}{408}{en-sic-277}{\Division{italian}$\geq1$}{\Division{italian}$\geq2$}{The same bound.}
\MisItem{278}{408}{en-sic-278}{\Division{italian}$\leq t-1$}{\Division{italian}$\leq t-2$}{The same bound. For $t=3$ the next line needs $\Sigma\frac{1}{s}\leq1$.}
\MisItem{279}{409}{en-sic-279}{\Division{italian}$s_1\geq3$}{\Division{italian}$s_1=3$}{The next case has $s_1\geq4$.}
\MisItem{280}{411}{en-sic-280}{\Division{italian}$s=2$}{\Division{italian}$s_1=2$}{It is the first of the three numbers.}
\MisItem{281}{411}{en-sic-281}{\Division{italian}$\Sigma\dfrac{s+11}{s}$}{\Division{italian}$\Sigma\left[\dfrac{s+11}{s}\right]$}{The general formula for $P_m$ has the greatest integer.}
\MisItem{282}{411}{en-sic-282}{\Division{italian}$\leq24$}{\Division{italian}$\leq6t$}{There are $t$ terms, and each is at most 6.}
\MisItem{283}{411}{en-sic-283}{\Division{italian}$12t-47\geq12(t-4)+1$}{\Division{italian}$6t-23\geq6(t-4)+1$}{From the bound $6t$ of the line before.}
\MisItem{284}{412}{en-sic-284}{\Division{italian}$s_1>4$}{\Division{italian}$s_1\geq4$}{Otherwise $s_1=4$ would be left out, for example $(4,4,4)$.}
\MisItem{285}{412}{en-sic-285}{\Division{italian}curve ammettenti un gruppo $\infty^1$ \ldots{} in se stesse, infine $K$}{\Division{italian}curve $K$}{A line of type has got into the wrong place: ``ammettenti \ldots{} in se stesse'' belongs behind ``superficie ellittiche'', and ``infine'' in front of ``la caratterizzazione''.}
\MisItem{286}{414}{en-old:414}{\Division{italian}che danno le coordinate}{\Division{italian}che hanno le coordinate}{}
\MisItem{287}{415}{en-old:415}{\Division{italian}pluricanonice}{\Division{italian}pluricanoniche}{}
\MisItem{288}{415}{en-sic-288}{\Division{italian}di prima serie}{\Division{italian}di prima specie}{The product of two of these involutions of the second kind is a transformation of the first kind.}
\MisItem{289}{416}{en-sic-289}{\Division{italian}$(x-b)$}{\Division{italian}$(z-b)$}{The other factors have $z$.}
\MisItem{290}{418}{en-sic-290}{\Division{italian}i due punti $A$ e $B$}{\Division{italian}i due punti $a$ e $b$}{The points on the quadruple line are $a$, $b$, $d$; $A$ and $B$ are the points of $K$ above $a$ and $b$.}
\MisItem{291}{420}{en-sic-291}{\Division{italian}$\sqrt{(z-a)(z-b)^3\cdot\varphi}+\sqrt[4]{(z-a)(z-d)\cdot\psi}$}{\Division{italian}$\sqrt[4]{(z-a)(z-b)^3\cdot\varphi}+\sqrt{(z-a)(z-d)\cdot\psi}$}{The exponent 3 belongs under the root of order 4, as the sentence before says. Only in this way is there no branch point at $z=\infty$.}
\MisItem{292}{421}{en-sic-292}{\Division{italian}$\sqrt[2]{(z-a)(z-b)^3\cdot\varphi}+\sqrt[4]{(z-b)(z-d)\cdot\psi}$}{\Division{italian}$\sqrt[2]{(z-b)(z-d)\cdot\varphi}+\sqrt[4]{(z-a)(z-b)^3\cdot\psi}$}{So on p.~419. The exponent 3 belongs under the root of order 4; as printed, there would be a branch point at $z=\infty$ as well.}
\MisItem{293}{421}{en-sic-293}{\Division{italian}$\sqrt[2]{(z-a)(z-b)^3\cdot\varphi}$}{\Division{italian}$\sqrt[2]{(z-b)(z-d)\cdot\varphi}$}{The same exchange as in $\mathrm{II}_b$ just before.}
\MisItem{294}{421}{en-sic-294}{\Division{italian}$\sqrt[4]{(z-b)(z-d)\cdot\psi}$}{\Division{italian}$\sqrt[4]{(z-a)(z-b)^3\cdot\psi}$}{The same exchange.}
\MisItem{295}{421}{en-sic-295}{\Division{italian}$\sqrt[2]{(z-a)(z-b)^3\cdot\varphi}$ and $\sqrt[4]{(z-b)(z-d)\cdot\psi}$}{\Division{italian}$\sqrt[2]{(z-b)(z-d)\cdot\varphi}$ and $\sqrt[4]{(z-a)(z-b)^3\cdot\psi}$}{The same exchange.}
\MisItem{296}{421}{en-old:421}{\Division{italian}equinarmonico}{\Division{italian}equianarmonico}{}
\MisItem{297}{422}{en-sic-297}{\Division{italian}$\pi\omega=\pi$}{\Division{italian}$\tau\omega=\pi$}{$\pi\omega$ is already in the same row, with the value $\omega_1$.}
\MisItem{298}{424}{en-sic-298}{\Division{italian}curve ellittiche $C$}{\Division{italian}curve ellittiche $K$}{The moduli of §§~17 and 18 are those of the curves $K$.}
\MisItem{299}{425}{en-sic-299}{\Division{italian}curve $C$ \ldots{} con $C$}{\Division{italian}curve $K$ \ldots{} con $K$}{The same curves $K$ (see p.~422).}
\MisItem{300}{425}{en-sic-300}{\Division{italian}$P_4=1$}{\Division{italian}$P_4=0$}{The formula of §~14 gives 0 when there are three multiple curves of multiplicity 3.}
\MisItem{301}{425}{en-sic-301}{\Division{italian}$P_4=1$}{\Division{italian}$P_4=0$}{The formula of §~14 gives 0 for $III_b$ and for $III_c$.}
\MisItem{302}{425}{en-old:425}{\Division{italian}hyperellyptiques}{\Division{italian}hyperelliptiques}{}
\MisItem{303}{426}{en-sic-303}{\Division{italian}$\varphi_{2n-8}$ (twice)}{\Division{italian}$\varphi_{2m-8}$}{The surface has the order $m$, so its biadjoints have the order $2(m-4)$.}
\MisUnit{Chapter XI}
\MisItem{304}{430}{en-old:430}{\Division{italian}teorema I)}{\Division{italian}teorema 1)}{}
\MisItem{305}{431}{en-old:431}{\Division{italian}\textsc{Schwartz}}{\Division{italian}\textsc{Schwarz}}{}
\MisItem{306}{431}{en-sic-306}{\Division{italian}$\infty^1$ almeno}{\Division{italian}$\infty^2$ almeno}{A group of $\infty^1$ transformations cannot act transitively on the points of a surface.}
\MisItem{307}{431}{en-sic-307}{\Division{italian}per ogni punto $P$ di $f$}{\Division{italian}per ogni punto $P$ di $F$}{The surface is $F$ throughout.}
\MisItem{308}{432}{en-old:432}{\Division{italian}birationelles}{\Division{italian}birationnelles}{}
\MisItem{309}{433}{en-sic-309}{\Division{italian}molteplicità $i$}{\Division{italian}molteplicità $h_i$}{The formulas below use $h_i$.}
\MisItem{310}{435}{en-old:435}{\Division{italian}eccezio. i}{\Division{italian}eccezioni}{}
\MisItem{311}{436}{en-old:436}{\Division{italian}siano partiti}{\Division{italian}siamo partiti}{}
\MisItem{312}{436}{en-sic-312}{\Division{italian}la $F'$}{\Division{italian}la $F$}{The statement concerns the surface $F$, as the end of the sentence shows.}
\MisItem{313}{437}{en-sic-313}{\Division{italian}$\geq0$}{\Division{italian}$\geq p$}{The lower bound $p$ is the part that is clear at once; what remains to be shown is that it is not exceeded.}
\MisItem{314}{437}{en-sic-314}{\Division{italian}sottogruppo $\infty^p$ del gruppo $\infty^q$}{\Division{italian}sottogruppo $\infty^q$ del gruppo $\infty^p$}{$V_q$ lies in $V_p$, and in the next paragraph $\varGamma_q$ is a subgroup of $\varGamma_p$.}
\MisItem{315}{438}{en-sic-315}{\Division{italian}Cap.~X, §~9}{\Division{italian}Cap.~IX, §~9}{As on pp.~436 and 437.}
\MisItem{316}{438}{en-sic-316}{\Division{italian}Cap.~V, §~28}{\Division{italian}Cap.~V, §~8}{Severi's formula is in §~8.}
\MisItem{317}{440}{en-sic-317}{\Division{italian}sopra $F$}{\Division{italian}sopra $\varPhi$}{The curves $L$ lie on $\varPhi$, as the next sentence says.}
\MisItem{318}{442}{en-sic-318}{\Division{italian}$8(\pi-1)$}{\Division{italian}$4(\pi-1)$}{For a pencil of genus 2 the term is $(2\cdot2-2)(2\pi-2)$. What follows from the equation is not affected.}
\MisItem{319}{442}{en-sic-319}{\Division{italian}$(s-1)C_s$ \ldots{} $sC_s=C$ \ldots{} fascio $(C)$}{\Division{italian}$(s-1)K_s$ \ldots{} $sK_s=K$ \ldots{} fascio $(K)$}{The canonical curves are made up of curves $K$, so their fixed parts come from the multiple curves of $(K)$.}
\MisItem{320}{443}{en-old:443}{\Division{italian}aventi}{\Division{italian}avente}{}
\MisItem{321}{444}{en-old:444}{\Division{italian}iperellitiche}{\Division{italian}iperellittiche}{}
\MisItem{322}{448}{en-sic-322}{\Division{italian}per la \textit{b})}{\Division{italian}per la \textit{c})}{Proposition \textit{c}) excludes $p_a=0$ when the canonical curve has order zero.}
\MisItem{323}{448}{en-sic-323}{\Division{italian}§~7}{\Division{italian}§~8}{The general theorem is proved in §~8 (p.~460).}
\MisItem{324}{449}{en-sic-324}{\Division{italian}in una $V_q$}{\Division{italian}in una $V_{q-1}$}{The characteristic system is cut out on a variety $V_{q-1}$ of the system.}
\MisItem{325}{449}{en-sic-325}{\Division{italian}$\Delta-4\geq$}{\Division{italian}$\Delta-4\leq$}{The term left out is not negative, and only in this way does $p_a\geq-1$ follow.}
\MisItem{326}{449}{en-sic-326}{\Division{italian}$12(p_a+1)-p^{(1)}\leq0$}{\Division{italian}$12(p_a+1)-p^{(1)}+1\geq0$}{From the line before, with $\Delta\geq0$. It agrees with the case $p_a=-1$, $p^{(1)}=1$.}
\MisItem{327}{449}{en-sic-327}{\Division{italian}per $p_a=1$}{\Division{italian}per $p_a=-1$}{It is the limiting case of $p_a\geq-1$.}
\MisItem{328}{451}{en-sic-328}{\Division{italian}Cap.~XII, §~2}{\Division{italian}Cap.~VII, §~2}{The book has eleven chapters. Pages 447 and 450 cite Chapter VII.}
\MisItem{329}{451}{en-old:451}{\Division{italian}a quale ordini}{\Division{italian}a quali ordini}{}
\MisItem{330}{451}{en-sic-330}{\Division{italian}L. V. Cap.~III}{\Division{italian}L. VI. Cap.~III}{Volume IV of the \emph{Lezioni} is Book VI.}
\MisItem{331}{451}{en-sic-331}{\Division{italian}pag. 24}{\Division{italian}pag. 246}{§~40 begins on p.~246 of volume IV.}
\MisItem{332}{453}{en-old:453}{\Division{italian}d ordine}{\Division{italian}d'ordine}{}
\MisItem{333}{454}{en-old:454}{\Division{italian}del rimanente}{\Division{italian}dal rimanente}{}
\MisItem{334}{455}{en-old:455}{\Division{italian}hyperellyptiques}{\Division{italian}hyperelliptiques}{}
\MisItem{335}{457}{en-old:457}{\Division{italian}distinti}{\Division{italian}distinte}{}
\MisItem{336}{457}{en-sic-336}{\Division{italian}le superficie $B')$}{\Division{italian}le superficie $B'')$}{The class $B'')$ consists of the finitely many families, as defined above.}
\MisItem{337}{457}{en-sic-337}{\Division{italian}le superficie $B')$ \ldots{} alle $B'')$}{\Division{italian}le superficie $B'')$ \ldots{} alle $B')$}{By the definitions above it is the surfaces $B'')$ that always contain pencils of elliptic curves.}
\MisItem{338}{459}{en-sic-338}{\Division{italian}pag. 463}{\Division{italian}pag. 461}{The remark (\emph{Notizia}) begins on p.~461.}
\MisItem{339}{460}{en-sic-339}{\Division{italian}Cap.~X, §~4}{\Division{italian}Cap.~XI, §~4}{This case was treated in §~4 of the present chapter.}
\MisItem{340}{463}{en-sic-340}{\Division{italian}cap.~IV}{\Division{italian}cap.~VIII}{The bicanonical curves of the regular surfaces are treated in §§~18 to 20 of Chapter VIII.}
\MisItem{341}{463}{en-sic-341}{\Division{italian}$P_4=0,1$}{\Division{italian}$P_6=0,1$}{The seven types are told apart by $P_2$, $P_3$, $P_4$ and $P_6$.}
\clearpage
\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Text, sources and credits}
\noindent \emph{Le superficie algebriche} appeared in Bologna in 1949 with Nicola Zanichelli, three years after the death of its author. Guido Castelnuovo wrote the preface. Giuseppe Pompilj and Alfredo Franchetta made the last corrections of the text. This edition has the whole book. Only the printed table of contents is replaced, by the \Go{sections}{list of all sections} at the front.\par

\Subhead{The two scans}
\noindent Maxim Leyenson scanned the book and gave us the scan, without which this edition would not exist. Pages 284 and 285 and a part of p.~\Go{orig-old:186}{186} are missing in it. They were taken from the scan that the \href{https://www.federigoenriques.org/}{Edizione Nazionale delle Opere di Federigo Enriques} has put online for study and research. It was our second copy for the whole book, and we thank the national edition for it.\par

\Subhead{The Italian text}
\noindent The text is an AI transcription. It gives the book as printed, with its misprints. In December 2026 Claude Opus 5.6 (effort max) went over it once more. A program compared all its words, about 143,000, with three machine readings of the two scans, and the formulas as far as a machine can read them. The places where they differed were looked up in the pictures. Then every page was compared with the print once more, above all the formulas, sign by sign. The readers (Claude Opus 5.6, effort high) were tested: 458 small mistakes had been hidden in their pages, and they found all of them. In about 200 places a letter, a sign or a punctuation mark of ours was not that of the print, and is corrected. All readings that the first scan had left in doubt are settled by the second.\par\smallskip
\noindent The words of a title are divided at the end of a line by the rules of its own language. Quotation marks, dashes and the numbers of the notes have one form throughout.\par

\Subhead{The English text}
\noindent The first English version was made by Claude Opus 5.5 (effort max) in 2026. It was accurate, but often stiff. The running text and the notes are now translated again from the Italian by OpenAI's GPT-6.2 Sol (reasoning effort max), in whole paragraphs, with a glossary, and with the request to let the author speak as he does in his own language. The formulas on lines of their own, the headings and the shortest pieces have the earlier English, edited. Nine readers (Claude Opus 5.6, effort high) then compared the whole of it with the Italian, sentence by sentence. To test them, 68 changes of meaning had been hidden in their copies, and they found 66. In 11 places the English really said something else than the Italian, and it now says the same. In 66 more places a term was made uniform or a sentence clearer.\par

\Subhead{The commentary}
\noindent The commentary was written by AI models. It follows the book section by section, says what is proved there and what is taken from earlier work, and tells what is known today. Where a statement or a step needs a correction, the reason is given in full in the text, so that the reader can check it. The \href{https://github.com/KokunoYumeto/enriques-superficie-algebriche-commentary}{repository of the commentary} also has the notes from the page-by-page reading on which it is based.\par

\Subhead{Who did what}
\begingroup\small
\noindent OpenAI gpt-6-astra (reasoning effort max) transcribed the Italian text from the first scan in November 2026. ChatGPT (Pro mode, OpenAI) typeset and corrected it, and read the whole book against the scan in six parts. This reading corrected 17 errors of the transcription and settled 74 doubtful places. ChatGPT (Pro mode) then wrote the commentary from its notes on the six parts.\par\smallskip
\noindent Anthropic Claude Opus 5.5 (effort max) carried the results of the reading into the Italian text and made the first English version. OpenAI gpt-6-astra (reasoning effort max) read it against the Italian. Claude Opus 5.5 and Claude Opus 5.6 (effort max) revised the wording of the commentary. Anthropic Claude Fable 5.2 (effort max) first joined the two texts into one document, on 16~December 2026.\par\smallskip
\noindent On 23 and 24~December 2026 Claude Opus 5.6 (effort max) compared the Italian text with the two scans, added the missing pages, examined the misprints and made the list of them, wrote the commentary on §§~7 and~18 of Chapter~VIII, on most of §§~2, 3, 6 and~8 of that chapter and on the end of §~17 of Chapter~X, made the glossary and the notation guide, and set this edition. OpenAI GPT-6.2 Sol (reasoning effort max) made the present English. Its remarks on places that looked wrong to it led to 42 entries in the list of misprints. Other instances of Claude Opus 5.6 (effort high) read for it: 22 the formulas and signs beside the print, nine the new English beside the Italian, and one the mathematics of the new parts of the commentary.\par\endgroup

\Subhead{How far to trust it}
\noindent The comparisons are about words, signs and meaning. They do not certify the mathematics. Some mistakes will remain, so look at the print where the exact wording or a formula matters. Corrections are welcome in the \href{https://github.com/KokunoYumeto/enriques-superficie-algebriche/issues}{issues} of the repository.\par

\Subhead{Using the source}
\noindent The \LaTeX{} files are made to be used again. For a translation into another language start from \texttt{enriques\_original.tex}. Keep the formulas, the page marks (\texttt{\textbackslash Pg}) and the marks of the misprints (\texttt{\textbackslash Sic}), and build a glossary from works in your language, with the one here as a guide. The \href{https://github.com/KokunoYumeto/enriques-superficie-algebriche}{repository of the edition} has the sources, and \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/blob/main/editions/METHOD.md}{an account of the method} says how to do the same with another book.\par

\Subhead{Rights}
\begingroup\small
\noindent The original work is in the public domain in the European Union: Federigo Enriques died in 1946 and Guido Castelnuovo, author of the preface, in 1952. In the United States a work first published in 1949 can be protected until the end of 2044. Zanichelli editore, the publisher of the book, has authorized the free publication of this edition and of its English translation on Hexagon (22~December 2026). Our transcription, translation, commentary and typesetting were produced by AI. They have no human author and, in our understanding, are not protected by copyright; where any right of ours exists nonetheless, it is dedicated to the public domain under CC0 1.0. This concerns our own contributions only: nothing here licenses or authorizes any other reproduction, translation or use of the original work where it is protected. This edition is made for education and not for profit, and we claim no rights we do not hold. If you hold rights in this work and object to its publication here, please open an issue on GitHub and we will take it down.\par\smallskip
\noindent The works cited in the glossary and in the commentary keep their own terms.\par\endgroup
\clearpage\restoregeometry